%% file: stacky-ct.tex
\documentclass{amsart}
\input{./preamble.tex}

\newtheorem*{ctremark}{Remark}
\newcommand{\X}{\mathcal X}
\newcommand{\SymSt}{\cS}
\newcommand{\Ak}{\A_k}
\newcommand{\kb}{\ol{k}}
\newcommand{\EB}{\mathrm{\acute et},\Br}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\rescl}[1]{\ol{#1}^{\,\mathrm{res}}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Trn}{\operatorname{Tr}_n}
\newcommand{\olobs}{{\ol\obs}}
\newcommand{\obsm}{{\obs,m}}
\newcommand{\tobs}{{\wt{\obs}}}
\newcommand{\tetBr}{{\wt{\etBr}}}
\newcommand{\clobs}{\tu{cl}}
\newcommand{\tclobs}{{\wt{\clobs}}}
\newcommand{\cohdesnotation}{%
  \let\mathscr\EuScript
  \renewcommand{\N}{\operatorname{N}}%
  \renewcommand{\et}{\tu{\'et}}%
  \renewcommand{\PP}{\mathbb P}%
}
\title[Colliot-Th\'el\`ene's conjecture and descent on stacks]{%
Colliot-Th\'el\`ene's conjecture and descent\\ on algebraic stacks}
\author[C. Lv]{Chang Lv}
\hypersetup{
 pdftitle={Colliot-Th\'el\`ene's conjecture and descent on algebraic stacks},
 pdfauthor={Chang Lv}
}
\address{School of Mathematics, Renmin University of China,
No. 59, Zhongguancun Street, Haidian District, Beijing 100872, China}
\email{lvchang@amss.ac.cn}

\date{\today}
\begin{document}
\begin{abstract}
We formulate two analogues of Colliot-Th\'el\`ene's conjecture
for smooth proper geometrically rationally connected stacks
over a number field, one for Deligne--Mumford stacks and the
other for Artin stacks. We prove that the two conjectures are
equivalent. For this we compute the obstruction on the
classifying stack of an abelian variety and use the finiteness
of Tate--Shafarevich groups due to OpenAI. If we restrict to
stacks whose geometric universal cover has flat inertia, both
conjectures are equivalent to the classical one. In general we
reduce them to simultaneous divisibility conditions on orders
of contact.

By cohomological descent with tensor products we recover
the \'etale Brauer--Manin set. In terms of iterated bar
constructions we characterize descent for the $\infty$-category
of families of finite homotopy types on Postnikov sections. For a geometric
fibration, $E_n$-cochains modulo primes on finite covers of
the fibre detect the boundary in degree $n$. For $n\ge3$
this fails for $E_{n-1}$-cochains. Even for flag bundles
the Steenrod operations on the mapping cone need not detect
a nonzero boundary. Finally we prove density of the diagonal
at the third truncation of the relative \'etale homotopy type
for big opens of smooth complete intersections of fixed
multidegree and sufficiently large dimension.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\begingroup
\raggedbottom
\linespread{0.95}\selectfont
\tableofcontents
\clearpage
\endgroup

\section{Introduction}\label{sec:intro}
Let $k$ be a number field, $\kb$ an algebraic closure and $\Ak$
the ring of ad\`eles of $k$. We recall the following conjecture.

\conj{[Colliot-Th\'el\`ene {\cite[Conjecture~13.1.2]{cts21}}]
\label{conj:classicalct}
Let $X$ be a smooth projective geometrically integral variety
over $k$. Suppose that $\bar X=X\times_k\kb$ is rationally
connected. Then
\eqn{
                    \ol{X(k)}=X(\Ak)^{\Br}.
}
}

Here the closure is taken in $X(\Ak)=\prod_v X(k_v)$ with the
product topology, where $k_v$ is the completion of $k$ at $v$.
The right hand side is the set of adelic points orthogonal to
$\Br X$ under the Brauer--Manin pairing (Section~\ref{sec:reduction}).
For any smooth projective geometrically integral $k$-variety
$X$ we denote this equality by $\mathrm{CT}(X/k)$, whether or
not $\bar X$ is rationally connected.

By the classical conjecture over $k$ we mean
Conjecture~\ref{conj:classicalct} for every $X$ over $k$
satisfying its hypotheses.

Let $X$ be as in Conjecture~\ref{conj:classicalct}. Suppose
$X(\Ak)^{\Br}\ne\varnothing$. By Theorem~\ref{th:single-torsor}
there exists a torsor
$p:Y\to X$ under a connected reductive $k$-group $H$ such
that $Y$ is quasi-affine,
\eqn{
 \kb[\bar Y]^\times=\kb^\times,\qquad
 \pi_1^{\et}(\bar Y)=1,\qquad \Pic\bar Y=\Br\bar Y=0,
}
and, denoting by $p_\sigma:Y_\sigma\to X$ the twist by
$\sigma\in H^1(k,H)$, we have
\eqn{
 X(\Ak)^{\Br}=\bigcup_{\sigma\in H^1(k,H)}
                         p_\sigma(Y_\sigma(\Ak)).
}
Thus to approximate $x\in X(\Ak)^{\Br}$ at finitely many
places, it suffices to approximate a lift of $x$ on one
$Y_\sigma$. We may translate the lift at infinity by the
identity component $H_{\sigma,\infty}^+$ of
$\prod_{v\mid\infty}H_\sigma(k_v)$, where $H_\sigma$ is
the corresponding inner form of $H$.

Conversely, assuming the classical conjecture over $k$, we
obtain strong approximation on \emph{each} $Y_\sigma$. More
precisely, in the restricted product topology we have
\eqn{
                \rescl{Y_\sigma(k)H_{\sigma,\infty}^+}
                         =Y_\sigma(\Ak)
}
(Theorem~\ref{th:classical-projections}{\rm(vi)}).
In particular we can require integrality outside the
prescribed finite set of places. We first apply the classical conjecture to
auxiliary varieties over $k$ to obtain the assertion for
finite gerbes over $X$ (Theorem~\ref{th:norm-ct}). This
argument requires more than $\mathrm{CT}(X/k)$ alone.

By~\eqref{th:intro-single-joint}, the above equalities for
all $\sigma$ amount to density of the diagonal at the second
truncation of the relative \'etale homotopy type of $X$
(Corollary~\ref{cor:joint-two-ct}). As an application of
descent on the base of a fibration, we deduce
$\mathrm{CT}(X/k)$ from the corresponding assertion for
the fibres over a Hilbert subset under the hypotheses of
Theorem~\ref{th:intro-variety-fibration}{\rm(iii)}.

In this paper we consider Colliot-Th\'el\`ene's conjecture
for Deligne--Mumford stacks and, more generally, for Artin
stacks. For Deligne--Mumford stacks, the classical conjecture
suffices for approximation at finitely many places. If the
geometric universal cover has flat inertia, we obtain the
equivalence also for the restricted product topology
(Theorem~\ref{th:classical-projections}). In general, to
impose integrality at the remaining places we reduce to
root stacks (Theorem~\ref{th:intro-root-reduction}).
For the passage to Artin stacks it suffices to consider
the classifying stacks of abelian varieties. By \cite{oai26sha}
we obtain the equivalence of the two conjectures for stacks
over the same field $k$ (Theorem~\ref{th:intro-artin}).

Put $\Gamma_k=\Gal(\kb/k)$. For a $k$-stack $X$ we also
write $\bar X=X\times_k\kb$. For the classifying stack
of a finite group, the approximation assertion depends both
on the adelic topology and on the choice of the obstruction.

We first consider the case where $X$ is a smooth projective
compactification of a homogeneous space $Y$ of a connected
linear algebraic group. Let $H$ be the stabilizer of a geometric
point of $Y$ and $H^\circ$ its identity component.
Borovoi \cite[Corollary~2.5]{borovoi} proved
$\mathrm{CT}(X/k)$ for $H$ connected. Harpaz and Wittenberg
\cite[Corollary~4.7]{hw24sup} proved it when $H/H^\circ$ is
supersolvable with respect to the outer action of $\Gamma_k$.

Let $G$ be a finite \'etale $k$-group and $BG$ its classifying
stack. For a field extension $F/k$ we write $BG(F)$ for the set
of isomorphism classes of $G$-torsors over $F$. Take an embedding
$G\hra\SL_n$ and put $Y=\SL_n/G$. The torsor $\SL_n\to Y$
induces a bijection
\eqn{
       \SL_n(F)\backslash Y(F)\xra{\sim}H^1(F,G)=BG(F)
}
since $H^1(F,\SL_n)=1$. Thus to find a $G$-torsor over $k$
with given localizations at finitely many places amounts to
finding a point of $Y(k)$ in prescribed $\SL_n(k_v)$-orbits.
These orbits are open in $Y(k_v)$ since the orbit maps are
\'etale. For $G(\kb)$ solvable, Demeio \cite[Theorem~1.1]{dem26}
proved that $Y(k)$ is dense in
$\bigl(\prod_v Y(k_v)\bigr)^{\Br_{\nr}Y}$, where
$\Br_{\nr}Y$ is the unramified Brauer group of $Y$, identified
by restriction with $\Br X$ for any smooth projective
compactification $X$ of $Y$.

Suppose now that we prescribe the localizations at the places
of a finite set $S$ and require the torsor to be unramified
outside $S$. Take for $G$ the group $\mu_2$ of square roots of
unity. If $S$ contains the infinite places and the places above
$2$, we are asking for $a\in k^*$ such that
\eqn{
 a\in a_vk_v^{*2}\quad(v\in S),\qquad
 \ord_v(a)\in 2\Z\quad(v\notin S)
}
for given $a_v\in k_v^*$, where $\ord_v$ is the normalized
valuation. Thus, although $BG$ is proper, we
are led to consider the closure of $BG(k)$ in the restricted
product of the $BG(k_v)$.

Let $\X$ be a smooth separated Deligne--Mumford stack of finite
type over $k$. We write $\X(F)$ for the set of isomorphism classes
of objects over a field $F$.
The set $\X(\Ak)$ is the restricted product
of the $\X(k_v)$ with respect to the integral points of a model
of $\X$ outside finitely many places (Section~\ref{sec:reduction}).
We take cohomology for the \'etale topology unless otherwise
stated. As in \cite[\S2.2]{lh23stackbm}, we put
\eqn{
 \Br\X=H^2_{\et}(\X,\Gm),\qquad
 \Br_0\X=\im(\Br k\to\Br\X).
}
For any regular Noetherian algebraic stack with generically
affine stabilizers, Li, Liu, Lv and Zhang
\cite[Situation~B.1 and Theorem~B.12]{lllz26descent}
proved that the Brauer group is torsion. This applies in
particular to $\X$ and its finite \'etale covers.
We recall the Brauer--Manin pairing
of Lv and Wu \cite[\S4.2]{lh23stackbm}
\eqn{
\algn{
 \X(\Ak)\times\Br\X&\longrightarrow\Q/\Z,\\
 ((x_v)_v,\alpha)&\longmapsto\sum_v\inv_v x_v^*\alpha ,
}
}
where $\inv_v:\Br k_v\to\Q/\Z$ is the local invariant map.
We write $\X(\Ak)^{\Br}$ for the left kernel of this pairing
and $\rescl{\X(k)}$ for the closure of the diagonal image of
$\X(k)$ in the restricted product topology of Christensen
\cite[Definition~13.0.1 and Proposition~13.0.2]{christensen20top}.
For a finite set $S$ of places, denote by $\pi_S$ the projection
to $\prod_{v\in S}\X(k_v)$ and by $\ol{\pi_S\X(k)}$ the closure
in this product. To approximate a point of $\rescl{\X(k)}$
one must also respect the integral conditions outside $S$
whenever the point is integral there for the chosen model
over the ring $\cO_{k,S}$ of $S$-integers.

For a torsor $p:\mathcal Y\to\X$ under a finite \'etale $k$-group
$H$, denote by $p_P:\mathcal Y_P\to\X$ its twist by an $H$-torsor
$P$ over $k$ (Section~\ref{sec:twists}). The \'etale Brauer--Manin
set is
\eqn{
 \X(\Ak)^{\EB}=\bigcap_p\ \bigcup_{[P]\in H^1(k,H)}
                      p_P\bigl(\mathcal Y_P(\Ak)^{\Br}\bigr),
}
where $p$ runs through all such torsors. Thus for each $p$ we
must lift the given adelic point to a single twist $\mathcal Y_P$
and the lift must be orthogonal to $\Br\mathcal Y_P$. We have
\eq{\label{eq:intro-incl}
 \rescl{\X(k)}\subseteq\X(\Ak)^{\EB}\subseteq\X(\Ak)^{\Br}.
}
The first inclusion follows from~\eqref{eq:res-in-D} and
the second by taking $p=\id_\X$.

For a linear algebraic group $G$, Dhillon, Lemire, Martin and
Wang \cite[Theorem~1.1]{dlmw26classifying} proved that the \'etale
Brauer--Manin obstruction is the only obstruction to strong
approximation on $BG$ off any finite set containing the infinite
places. For $G$ finite \'etale they also observe that the image
of $BG(k)$ in $BG(\Ak)$ is closed
\cite[Example~4.4]{dlmw26classifying}. In this case
\eqn{
 \rescl{BG(k)}=BG(\Ak)^{\EB}
   =\im\left(H^1(k,G)\longrightarrow\prod_v H^1(k_v,G)\right).
}
Indeed, the twist of the $G$-torsor $\Spec k\to BG$ by $P$
is the map $\Spec k\to BG$ classifying $P$. Thus an adelic
point lifting to this twist is the family of localizations of
$P$. For $G$ commutative the image is $BG(\Ak)^{\Br}$, whereas
for $G(\kb)$ nonabelian it is nowhere dense in $BG(\Ak)^{\Br}$
(Corollary~\ref{cor:bg}).

The integrality condition also occurs for stacky curves.
Bhargava and Poonen \cite[Theorems~1 and~5]{bhargavapoonencurves}
proved the local-global principle for integral points on stacky
curves of genus less than $1/2$ and gave counterexamples in
genus $1/2$. For a stacky curve of genus less than one over $k$
with trivial generic stabilizer, Santens
\cite[Theorem~1.1(1)]{santenscurves} proved that descent by a
single finite \'etale torsor suffices for strong approximation.
In particular the first inclusion in~\eqref{eq:intro-incl} is
an equality for these curves.

We conjecture the same equality for smooth proper
geometrically rationally connected stacks.

\defi{\label{def:stackrc}
Let $\X$ be a smooth proper algebraic stack over a field $k$
of characteristic zero.
We say that $\X$ is \emph{geometrically rationally connected}
if there exist a smooth integral scheme $T$ of finite type over
$\kb$ and a morphism $F:\PP^1_{\kb}\times T\to\bar\X$ such that
\eqn{
  (F_0,F_1):T\longrightarrow\bar\X\times_{\kb}\bar\X
       \quad\text{is dominant},\qquad F_i=F|_{\{i\}\times T}.
}
}

Geometric rational connectedness implies geometric integrality.
Indeed $F_0$ is dominant and $T$ is integral, so $\bar\X$
is irreducible. It is reduced by smoothness.
We do not require a rational curve defined over $k$.
For $\X=BG$ with $G$ finite \'etale
we may take $T=\Spec\kb$
and $F$ the trivial torsor, since $\Spec\kb\to B G_{\kb}\times_{\kb}
B G_{\kb}$ is dominant.

For a Deligne--Mumford stack, the use of $\PP^1$ allows
us to lift the family to a finite \'etale cover after a
finite \'etale base change on $T$
(Proposition~\ref{pr:rc-cover}). We may equivalently allow
families of stacky curves of negative canonical degree
(Proposition~\ref{pr:stacky-sources}).

\conj{[Stacky Colliot-Th\'el\`ene conjecture]\label{conj:stackct}
Let $\X$ be a smooth proper Deligne--Mumford stack over a
number field $k$. If $\X$ is geometrically rationally
connected in the sense of Definition~\ref{def:stackrc}, then
\eqn{
               \rescl{\X(k)}=\X(\Ak)^{\EB}.
}
}

For an Artin stack we use the same restricted product topology
and the same definition of the \'etale Brauer--Manin set.
In particular, we take representable torsors under finite
\'etale $k$-groups and use the full group $H^2_{\et}(-,\Gm)$
on each twist (Section~\ref{sec:artin-ct}).

\conj{[General stacky Colliot-Th\'el\`ene conjecture]\label{conj:artin-ct}
Let $\X$ be a smooth proper Artin stack over a number field
$k$. If $\X$ is geometrically rationally connected in the
sense of Definition~\ref{def:stackrc}, then
\eqn{
               \rescl{\X(k)}=\X(\Ak)^{\EB}.
}
}

On Deligne--Mumford stacks Conjecture~\ref{conj:artin-ct}
coincides with Conjecture~\ref{conj:stackct}. Neither
conjecture requires $\bar\X$ to be simply connected.
For example, if $G$ is a finite constant group, the
geometric fundamental group of $BG$ is $G$.

The distinction between approximation on a proper variety
and on a proper stack concerns the places outside the
prescribed finite set. For a fixed number field $k$ we
shall show that the classical conjecture over $k$ is
equivalent to
\eqn{
       \ol{\pi_S\X(k)}=\pi_S\bigl(\X(\Ak)^{\EB}\bigr)
}
for all $\X$ as in Conjecture~\ref{conj:stackct} and all
finite sets $S$ of places (Theorem~\ref{th:classical-projections}).
But in Conjecture~\ref{conj:stackct}, given a model
$\mathfrak X$ over $\cO_{k,S}$ and $x\in\X(\Ak)^{\EB}$
integral outside $S$, we ask that the same rational object which
approximates it at $S$ belong to $\mathfrak X(\cO_v)$
for every $v\notin S$. Properness of $\X$ does not make
this last condition automatic, as we saw for $B\mu_2$.

For instance, take the $m$th root of a smooth divisor $D$
on a smooth projective variety $Y$. For $y\in(Y\setminus D)(k)$
the condition on the corresponding object of the root stack
at all places of good reduction outside $S$ is
\eqn{
             m\mid\ord_v y^*D\qquad(v\notin S),
}
where we include the bad places and the places dividing $m$
in $S$. The primes at which $y$ meets $D$ depend on $y$.
Enlarging $S$ after finding $y$ does not give the required
approximation. In Theorem~\ref{th:intro-root-reduction} we
reduce the full conjecture to simultaneous divisibilities
of this form, even with trivial geometric fundamental and
Brauer groups. Theorem~\ref{th:classical-projections} gives
the full assertion from the classical conjecture when the
geometric universal cover has flat inertia. Whether the
classical conjecture suffices in general remains open.

\begin{ctremark}[Compatibility with Conjecture~\ref{conj:classicalct}]
Let $X$ be a smooth projective geometrically integral $k$-variety.
In \cite[Definition~13.1.1]{cts21} rational connectedness is
tested over algebraically closed extensions of $k$. In
characteristic zero this is equivalent to the dominance of
the two-point evaluation in Definition~\ref{def:stackrc}
\cite[Chapter~IV, \S3]{kollar96}.

Suppose $X$ is rationally connected in this sense. Its
geometric \'etale fundamental group $\pi_1^{\et}(\bar X)$
is trivial by \cite[Corollary~4.18]{debarre01}.
Thus every torsor on $X$ under a finite \'etale $k$-group
comes from $k$. Twisting by the corresponding torsor over
$k$ gives a section over $X$. For such a torsor $p:Y\to X$
and the corresponding class $\sigma$, by functoriality of
the Brauer--Manin pairing we have a commutative diagram
\eqn{
 \xymatrix@C=3em{
 X(\Ak)^{\Br}\ar[r]^-{s_*}\ar[dr]_{\id}
    &Y_\sigma(\Ak)^{\Br}\ar[d]^{p_{\sigma,*}}\\
    &X(\Ak)^{\Br},
 }
}
where $s$ is the section of $p_\sigma$. By properness the
restricted adelic topology is the product topology. Thus
\eqn{
 X(\Ak)^{\EB}=X(\Ak)^{\Br},\qquad
 \rescl{X(k)}=\ol{X(k)}.
}
For $\X=X$, both Conjectures~\ref{conj:stackct}
and~\ref{conj:artin-ct} therefore coincide with
$\mathrm{CT}(X/k)$ as stated in \cite[Conjecture~13.1.2]{cts21}.
\end{ctremark}

We cannot replace $\X(\Ak)^{\EB}$ by $\X(\Ak)^{\Br}$ in
Conjecture~\ref{conj:stackct}. Indeed, take $k=\Q$ and
$\X=B\mathfrak S_3$, where $\mathfrak S_3$ is the symmetric
group on three letters. By Corollary~\ref{cor:bg} and
Example~\ref{eg:cubic} we have
\eqn{
 \rescl{\X(\Q)}=\X(\A_\Q)^{\EB}\subsetneq\X(\A_\Q)^{\Br}.
}
An object of $\X$ over a field $F$ is given by an \'etale cubic
$F$-algebra. Take the unramified cubic field at one prime and
the split algebra at all other places. This family is orthogonal
to $\Br\X$, but cannot come from a single cubic algebra over
$\Q$ by Chebotarev's theorem.

For a smooth proper algebraic stack in characteristic zero
the Deligne--Mumford condition is equivalent to the affineness
of the generic stabilizers (Lemma~\ref{lem:generic-dm}).
We use the Deligne--Mumford hypothesis in the reduction to
schemes. For an abelian variety $A$ of positive dimension
the trivial torsor on
$\PP^1_{\kb}$ gives a dominant two-point evaluation on $BA$,
but $BA$ has no faithful vector bundle.

There is also a distinction between $\Br$ and its torsion
subgroup $\Br_\tor$ in this case. For $A^\vee(k)$ of positive
rank, Dhillon \cite[Theorem~1.3]{dhillon26} proved the
failure of approximation with $\Br_\tor$ on $BA$.
For the elliptic curve $E/\Q$ in Example~\ref{eg:artin-ct}
we have
\eqn{
 BE(\A_\Q)^{\EB}=BE(\A_\Q)^{\Br}
                 \subsetneq BE(\A_\Q)^{\Br_\tor}.
}
The family of torsors giving the strict inclusion is
obstructed by a class of infinite order in $\Br(BE)$.
For the comparison of the two conjectures with the full
Brauer group see Theorem~\ref{th:intro-artin}.

The comparison of obstructions by cohomological descent also
applies to certain Artin stacks with positive-dimensional
stabilizers (Section~\ref{intro:Br-descent}, in particular
\eqref{th:intro-cohdes-scheme-covers} and~\eqref{pr:intro-cohdes-Br}).

The degree condition in Proposition~\ref{pr:stacky-sources}
is essential. If we allowed all stacky curves with coarse space
$\PP^1$, the resulting conjecture would fail already for
four stacky points of order two (Example~\ref{eg:coarse-rc}).

We prove Conjecture~\ref{conj:stackct} for all geometrically
rationally connected curves, for
finite gerbes over smooth proper retract rational varieties
and for finite gerbes over products of smooth weighted complete
intersections of sufficiently large dimension. In the last
case the bound depends only on the multidegrees
(Corollary~\ref{cor:all-curves}, Theorems~\ref{th:retract-gerbes}
and~\ref{th:main-ci}).

For $\X$ as in Conjecture~\ref{conj:stackct} and $S$ a finite
set of places of $k$, the classical conjecture over $k$ gives
\eqn{
 \ol{\pi_S\X(k)}=\pi_S\bigl(\X(\Ak)^{\EB}\bigr)
                =\pi_S\bigl(\X(\Ak)^{\Br}\bigr)
}
by Theorem~\ref{th:classical-projections}. Conversely, taking
$\X$ to be a variety and varying $S$, we recover the
classical conjecture. In approximating a point
of $\X(\Ak)^{\EB}$ integral outside $S$, we can require
integrality outside $S\cup\Sigma$, where $\Sigma$ has natural
density zero and depends only on $\X$. We may take
$\Sigma=\varnothing$ if the geometric universal cover has
flat inertia (Theorem~\ref{th:classical-projections}) or under
the positivity hypothesis of Theorem~\ref{th:intro-fano-covers}.

Consider the obstruction obtained from the \'etale
Brauer--Manin obstruction on schemes by cohomological descent
in the sense of Lv and Wu \cite{lwcohdes}. For $\X=BH$ with
$H$ finite constant, the two obstruction sets coincide if
$H$ is nilpotent or has a normal Sylow subgroup with abelian
quotient. For $H$ solvable they may differ even if we take
all the coefficient rings $\Z/n\Z$ (Theorems~\ref{th:cohdes-intro}
and~\ref{th:intro-cohdes-solvable}(ii)). With monoidal natural
transformations, $\F_2$ alone suffices
(Theorem~\ref{th:intro-tensor}(i)).

We also consider adelic objects together with a global
section of the relative \'etale homotopy type and paths
from its localizations to the corresponding local sections. At the second truncation, density of the diagonal
with these data amounts to the approximation assertion for
all finite gerbes over all geometrically connected finite
\'etale covers (Theorem~\ref{th:intro-joint}). The third
truncation suffices to recover the components for the full
type (Theorem~\ref{th:intro-joint-three}). We study the
passage from the second to the third truncation in families
and for open subsets of complete intersections
(Theorems~\ref{th:intro-third-family} and~\ref{th:intro-third-ci}).

\subsection{Simply connected stacks and universal gerbes}
Let $\mathcal M$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. We say that
$\mathcal M$ satisfies \emph{arithmetic purity} if
\eq{\label{eq:ap}
               \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
}
for every open substack $\mathcal V\subseteq\mathcal M$
whose complement has codimension at least two. We include
$\mathcal V=\mathcal M$ and take the restricted product for
$\mathcal V$ at all places. For example, even when $\mathcal M$
is proper, the approximating points must have reduction in
$\mathcal V$ outside a prescribed finite set of places,
for given models of the pair.

\thm{[see Theorem~\ref{th:reduction-universal-gerbes}]\leavevmode\label{th:main-reduction}
For a fixed number field $k$, Conjecture~\ref{conj:stackct}
is equivalent to its restriction to stacks with projective
coarse space such that
\eq{\label{eq:intro-reduction}
              \pi_1^{\et}(\bar\X)=1,\qquad \Br\bar\X=0 .
}
Arithmetic purity for all stacks in Conjecture~\ref{conj:stackct}
is equivalent to arithmetic purity for those satisfying
\eqref{eq:intro-reduction}, with arbitrary coarse space in
both assertions.
}

Thus~\eqref{eq:intro-reduction} describes a class of stacks
on which it suffices to prove the conjecture. We recall how
simple connectedness enters the reduction.

Let $\X$ be as in Conjecture~\ref{conj:stackct}.
By Theorem~\ref{th:rc-pi}, $\pi_1^{\et}(\bar\X)$ is finite.
We denote by $\widetilde\X\to\bar\X$ the connected finite
\'etale cover corresponding to the trivial subgroup
(Section~\ref{sec:geometric-cover}). By Lemma~\ref{lem:rc-fin},
$\Pic\widetilde\X$ is finitely generated and $\Br\widetilde\X$
is finite. By
Theorem~\ref{th:universal},
\eqn{
 \rescl{\X(k)}=\bigcup_p p(\rescl{\mathcal Y(k)}),\qquad
 \X(\Ak)^{\EB}=\bigcup_p p(\mathcal Y(\Ak)^{\Br}),
}
where $p:\mathcal Y\to\X$ runs through the $k$-forms of
$\widetilde\X\to\bar\X$. Let $b$ be the exponent of
$\Br\widetilde\X$. If $\mathcal Y(\Ak)\ne\varnothing$, we take
a universal $b$-gerbe on $\mathcal Y$. Its band is dual to
$H^2(\widetilde\X,\mu_b)$, where $\mu_b$ denotes the group of
$b$th roots of unity (Definition~\ref{def:universal-m}).
By Proposition~\ref{pr:universal-m} the gerbe is geometrically
simply connected and the pullback on geometric Brauer groups
is the quotient by the $b$-torsion, hence has trivial target.
Rational connectedness for
these gerbes is checked in Corollary~\ref{cor:intrinsic-purity}.
For the reduction to projective coarse space we also use
\cite[Proposition~6.5]{bls16} and Lemma~\ref{lem:blowup}.

Suppose that the coarse space of $\X$ is projective.
By Theorem~\ref{th:single-torsor} there is a smooth surjection
$a:\X\to\mathcal H$ to an affine gerbe of finite type over $k$,
i.e.\ a gerbe which over $\kb$ is the classifying stack of a
linear algebraic group (Section~\ref{sec:gerbe}). For every
$\mathcal V$ as in~\eqref{eq:ap} we have
\eq{\label{eq:intro-match}
 \mathcal V(\Ak)^{\EB}=\{(x_v)\in\mathcal V(\Ak):\
      \exists\eta\in\mathcal H(k),\
             a(x_v)\simeq\eta_{k_v}\text{ for all }v\}.
}
If $\X(\Ak)^{\EB}\ne\varnothing$, take $\eta\in\mathcal H(k)$
and put $H=\Aut(\eta)$. Then $\mathcal H\simeq BH$ and a
single $H$-torsor suffices for all these opens. Li, Liu, Lv
and Zhang \cite[Theorem~4.5]{lllz26descent} proved equality
of the descent and \'etale Brauer--Manin obstructions for
smooth separated Deligne--Mumford stacks of finite type with
quasi-projective coarse space. To obtain~\eqref{eq:intro-match}
we construct a quasi-affine variety over $\kb$ with trivial
fundamental, Picard and Brauer groups and only constant units.
We descend its classifying morphism and apply
Theorem~\ref{th:gerbe-descent}. For descent by a torsor on
a quotient stack we use \cite[Lemma~5.2]{lwz26comparing}.

\subsubsection*{Finite gerbes and universal torsors}

Let $\mathcal B$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. By a finite
gerbe we mean a morphism which is \'etale locally on the base
the classifying stack of a finite group
(Section~\ref{sec:finite-gerbes}). We consider the following
property of $\mathcal B$.
\eqn{\tag{P}\label{eq:property-P}
\begin{gathered}
 \text{Every finite gerbe over every geometrically connected}\\
 \text{finite \'etale cover of $\mathcal B$ satisfies arithmetic purity.}
\end{gathered}
}
The identity is allowed in both steps. Suppose now that
$\mathcal B$ is as in Conjecture~\ref{conj:stackct}. For its
geometric universal cover $\widetilde{\mathcal B}$ put
\eqn{
 r=\rank\Pic\widetilde{\mathcal B},\qquad
 s=\rank(\Pic\ol{\mathcal B})^{\Gamma_k},\qquad
 b=\exp\Br\widetilde{\mathcal B}.
}
For $t\ge0$ put
\eqn{
 d(t)=\prod_{\ell\ {\rm prime},\ \ell\le t+1}
              \ell^{\lfloor t/(\ell-1)\rfloor},\qquad N=b\,d(r-s).
}
In particular $N=b$ if $s=r$, and $N=2b$ if $s=r-1$.
Let $\mathcal Y$ be a form of $\widetilde{\mathcal B}$ and let
$d\ge1$. A universal $d$-gerbe $q:\mathcal R\to\mathcal Y$
is a gerbe with finite commutative band $C$ killed by $d$ such that
\eqn{
 \Hom_{\kb}(C,\mu_d)\longrightarrow
 H^2(\ol{\mathcal Y},\mu_d),\qquad
           \chi\longmapsto\chi_*[\ol{\mathcal R}]
}
is an isomorphism (Definition~\ref{def:universal-m}). Here
$\chi_*[\ol{\mathcal R}]$ is the pushout of the class of the
gerbe by the character $\chi$.

For a $k$-torus $T$ we denote by $\widehat T$ its character
group and by $T_\infty^+$ the identity component of
$\prod_{v\mid\infty}T(k_v)$, acting trivially at the finite
places. Given $\widehat T=\Pic\ol{\mathcal R}$, a $T$-torsor
on $\mathcal R$ is universal if its type is the identity
(Section~\ref{sec:universal-torsors}).

\thm{[see Theorems~\ref{th:finite-second} and~\ref{th:fixed-torsor}]\label{th:main-gerbes}
Let $p:\mathcal Y\to\mathcal B$ run through the forms of the
geometric universal cover.
\enmt{[(i)]
\item For $\mathcal V\subseteq\mathcal B$ as in~\eqref{eq:ap},
\eqn{
 \mathcal V(\Ak)^{\EB}=\bigcup_{p,q}
           (pq)\bigl(((pq)^{-1}\mathcal V)(\Ak)\bigr),
}
where $q$ runs through the universal $N$-gerbes on $\mathcal Y$.
The same integer $N$ works after any finite succession of
geometrically connected finite \'etale covers and finite
gerbes, taking $p$ and $q$ for the resulting stack.
\item For each $p$ consider all diagrams
\eqn{
 Z\longrightarrow\mathcal R\xrightarrow{q}\mathcal Y
                   \xrightarrow{p}\mathcal B
}
with $q$ a universal $b$-gerbe and $Z$ a universal torsor on
$\mathcal R$ under the torus $T$ with
$\widehat T=\Pic\ol{\mathcal R}$. Then~\eqref{eq:property-P}
is equivalent to
\eqn{
             \rescl{W(k)T_\infty^+}=W(\Ak)
}
for every such $Z$ and every $T$-invariant open $W\subseteq Z$
whose complement has codimension at least two.
}
}

In (i) there is no Brauer condition on the lift. In (ii) $Z$
can itself be a stack. The proofs use second descent in the
sense of Lv \cite[Theorem~4.6 and Definition~5.6]{lv21second}.
Let $p:\mathcal G\to\mathcal B$ be a gerbe banded by a finite
commutative $k$-group $A$. For $\sigma\in H^2(k,A)$ let
$p_\sigma:\mathcal G^\sigma\to\mathcal B$ be the gerbe of class
$[\mathcal G]-\sigma_{\mathcal B}$, where $\sigma_{\mathcal B}$
denotes pullback to $\mathcal B$ (Section~\ref{sec:gerbe-second}).
We prove that
\eqn{
 \mathcal B(\Ak)^{\EB}=\bigcup_{\sigma\in H^2(k,A)}
                 p_\sigma \bigl(\mathcal G^\sigma(\Ak)^{\EB}\bigr),\qquad
 \rescl{\mathcal B(k)}=\bigcup_{\sigma\in H^2(k,A)}
                 p_\sigma\bigl(\rescl{\mathcal G^\sigma(k)}\bigr).
}
For the general band and the integrality of the lifts see
Theorem~\ref{th:second-gerbe}.

Let $\mathcal G$ be a finite gerbe over a geometrically
connected finite \'etale cover of $\mathcal B$, and $A_0$
a geometric relative stabilizer. If $m$ kills
\eqn{
 J=\ker(A_0\longrightarrow\pi_1^{\et}(\ol{\mathcal G}))
                  \subseteq Z(A_0),
}
we may use universal $m$-gerbes on forms of
$\widetilde{\mathcal B}$ to compute both $\mathcal G(\Ak)^{\EB}$ and
$\rescl{\mathcal G(k)}$ (Theorem~\ref{th:intrinsic-gerbes}).
For example, if $X$ is a smooth projective geometrically
rationally connected variety satisfying $\mathrm{CT}(X/k)$,
every finite gerbe over $X$ with centre-free geometric group
satisfies Conjecture~\ref{conj:stackct}.

\subsection{Comparison with the classical conjecture}

Let $X$ be as in Conjecture~\ref{conj:classicalct}.
For a universal torsor $W\to X$ in the sense of
Colliot-Th\'el\`ene and Sansuc \cite[\S2.1]{cs87descente-ii}
we have
\eqn{
           \Pic\bar W=0,\qquad \Br\bar X\xrightarrow{\ \sim\ }\Br\bar W ,
}
the latter by Harari and Skorobogatov
\cite[Theorem~1.6]{hs03brauer}. In particular the geometric
Brauer group may remain nonzero. For descent under a torus
taking account of the unramified Brauer group of the twists,
see Harpaz and Wittenberg \cite[Th\'eor\`eme~2.1]{hw20homogeneous}.
Harari and Skorobogatov \cite[Theorem~4.10]{hs02torsors} use
$\PGL_n$-torsors to detect the obstruction given by Azumaya
algebras. For a torsor under a connected linear group, Cao,
Demarche and Xu \cite[Theorem~1.1]{cdx19comparing} show that
each $x\in X(\Ak)^{\Br}$ lifts to an adelic point on some twist.

In Theorem~\ref{th:single-torsor}, over $\kb$ we take a
connected finite \'etale cover of the fibre product over
$\bar X$ of a universal torsor and projective frame bundles.
For the resulting torsors $Y\to X$ we have $\Br\bar Y=0$
even if $\Br\bar X\ne0$. Assertion {\rm(vi)} below concerns
strong approximation on the twists themselves.
Write $k_\infty=\prod_{v\mid\infty}k_v$ and $H_\infty^+$
for the identity component of $H(k_\infty)$, acting only at
the infinite places.

\thm{[see Theorems~\ref{th:classical-comparison},
\ref{th:norm-ct} and~\ref{th:sparse-ct}]\label{th:classical-projections}
For a fixed number field $k$
the following assertions are equivalent.
\enmt{[(i)]
\item $\mathrm{CT}(V/k)$ holds for every smooth projective
geometrically integral, geometrically rationally connected
variety $V$ over $k$.
\item For every $\X$ as in Conjecture~\ref{conj:stackct} and
every finite set $S$ of places of $k$ we have
\eqn{
 \ol{\pi_S\X(k)}=\pi_S\bigl(\X(\Ak)^{\EB}\bigr)=\pi_S\bigl(\X(\Ak)^{\Br}\bigr)
              \quad\text{in }\prod_{v\in S}\X(k_v).
}
\item Conjecture~\ref{conj:stackct} holds for every $\X$ as in
that conjecture whose geometric universal cover has flat
inertia, in particular for every finite gerbe over a variety
as in {\rm(i)}.
\item For every torsor $W$ under a $k$-torus $T$ over a
variety as in {\rm(i)} one has
\eqn{
                   \rescl{W(k)T_\infty^+}=W(\Ak)^{\EB}.
}
\item For every $\X$ as in Conjecture~\ref{conj:stackct}
there is a set $\Sigma$ of finite places of natural density
zero such that for $x\in\X(\Ak)^{\EB}$ in a basic open
$\prod_{v\in S}\Omega_v\times\prod_{v\notin S}\mathfrak X(\cO_v)$
there exists $a\in\X(k)$ satisfying
\eqn{
 a_v\in\Omega_v\quad(v\in S),\qquad
 a_v\in\mathfrak X(\cO_v)\quad(v\notin S\cup\Sigma).
}
\item Let $Y\to X$ be a torsor under a connected reductive
$k$-group $H$, with $X$ as in {\rm(i)}. Suppose $Y$ is
quasi-affine and
\eqn{
 \kb[\bar Y]^\times=\kb^\times,\qquad
 \pi_1^{\et}(\bar Y)=1,\qquad \Pic\bar Y=\Br\bar Y=0.
}
If $G_i(k_\infty)$ is noncompact for each almost simple
$k$-factor $G_i$ of the simply connected cover of the derived
group of $H$, then
\eqn{
                   \rescl{Y(k)H_\infty^+}=Y(\Ak).
}
}
}

\begin{ctremark}[The torsors in {\rm(vi)}]
To deduce {\rm(i)} from {\rm(vi)} it suffices to take, for each
$X$, the fibres $Y_\eta=X\times_{\mathcal H,\eta}\Spec k$
of the map in~\eqref{eq:intro-match}, for all
$\eta\in\mathcal H(k)$. Indeed $x\in X(\Ak)^{\Br}$ lifts to
some $Y_\eta(\Ak)$ and the action of $\Aut(\eta)$ does not
change its projection to $X$. In the other direction we
must approximate a given lift on a given twist. We apply
{\rm(iii)} to finite gerbes over $X$ obtained from central
isogenies onto $H$ (Theorem~\ref{th:norm-ct}).
\end{ctremark}

In (iii) we allow nonneutral gerbes and noncommutative bands.
For example the gerbe of $m$th roots of $\cO_{\PP^n}(1)$,
$n\ge1$ and $m>1$, is geometrically simply connected by
Proposition~\ref{pr:universal-m} and admits no finite \'etale
cover by a scheme (see also Example~\ref{eg:rc-gerbe}).
In (v) the set $\Sigma$ is independent of $x$ and $S$.
Let $P$ be the set of primes dividing a stabilizer order
on the rigidification of $\widetilde\X$ by the closure of
its generic inertia. For $\ell\in P$ take a finite Galois
$\ell$-extension $K_\ell/k$, with all real places split if
$\ell=2$. Write $k_{\ell,j}$ for the layer of degree $\ell^j$
in the cyclotomic $\Z_\ell$-extension. Given $j\ge1$ and
the $K_\ell$, we may take $\Sigma=\bigcup_{\ell\in P}\Sigma_\ell$
with
\eqn{
 \Sigma_\ell\subseteq
 \{v\text{ finite}\mid v\text{ splits completely in }K_\ell k_{\ell,j}\}.
}
For every other choice of $j$ and $K_\ell$ this inclusion
still holds up to finitely many places. Take a proper tame
model outside $S$. For $v\notin S$ denote by $e_v(a)$ the
least ramification index of
an extension of $k_v$ over which $a_v$ becomes integral
(Proposition~\ref{pr:tensor-ramification}). We may require
\eqn{
                  \ell\mid e_v(a)\ \Longrightarrow\
                       \ell\in P,\quad v\in\Sigma_\ell .
}
For fixed $k$ and $P$ the same sets work for all such stacks,
their successive geometrically connected finite \'etale covers
and finite gerbes. For a torsor $V$ under a torus $T$ over
any of them, (v) holds with $x\in V(\Ak)^{\EB}$ and
$a\in V(k)T_\infty^+$ (Theorem~\ref{th:sparse-ct}).

Suppose that $k$ is totally imaginary or $2\notin P$.
If no prime in $P$ divides
$|\pi_1^{\et}(\bar\X)|\cdot|\Br\widetilde\X|$, then under
{\rm(i)} the closure of $\X(k)$ obtained by imposing the
displayed condition on $e_v$ in place of integrality outside
$S$ is exactly $\X(\Ak)^{\EB}$ (Theorem~\ref{th:sparse-ct}).
For instance, if $\bar\X$ is simply connected with trivial
Brauer group and all its stabilizers are $\ell$-groups for
one odd prime $\ell$, we simply omit integrality at
$\Sigma_\ell$ and the closure is $\X(\Ak)^{\Br}$.
Here we put $\Sigma_\ell=\varnothing$ for $\ell\notin P$.

By properness for varieties, (v) implies (i).
To prove (iii)--(v) from (i)
we impose norm equations on sections of very ample line bundles
(Lemma~\ref{lem:section-norms}). For a torsor over a proper
variety the resulting divisibilities allow us to correct
the valuations of a rational point by a single element of
$T(k)$, using a ray class field. For a general stack we
rigidify the geometric universal cover and apply the norm
equations to a universal torsor over the free open of a
projective bundle. The same equations control the orders of
contact with the boundary and the valuations of the frames
(Lemma~\ref{lem:sparse-frames}).
If (i) holds and Conjecture~\ref{conj:stackct} fails for
$\X$, Corollary~\ref{cor:disjoint-reductions} gives a
Zariski dense sequence of rational objects with pairwise
disjoint sets of nonintegral places outside a fixed finite
set $S$. No two of these objects can be joined by a single
morphism $\PP^1_k\to\X$.

Theorem~\ref{th:classical-projections}(ii) imposes no
integrality condition outside $S$.
For example, let $k=\Q$ and $\X=B\mu_2$. By weak approximation
in $\Q$, for every finite $S$ we have
\eqn{
 \pi_S\X(\Q)=\prod_{v\in S}\Q_v^*/\Q_v^{*2}.
}
On the other hand, let $x=(x_v)\in\X(\A_\Q)$ be given by
$x_3=2$ and $x_v=1$ for $v\ne3$. Then
$x\notin\rescl{\X(\Q)}$. Indeed, take $S=\{\infty,2,3\}$.
Any $a\in\Q^*$ representing $x_v$ for $v\in S$ and unramified
outside $S$ is positive and has even valuation at every prime.
Thus $a\in\Q^{*2}$, whereas $2\notin\Q_3^{*2}$. Conversely,
given finitely many local square classes, we may even prescribe
ramification at one further finite place by weak approximation.

\subsection{Root stacks and finite covers}

We can express the full conjecture in terms of the orders of
contact. Let $Y$ be a smooth projective geometrically integral
$k$-variety, $D=\bigcup_{i=1}^s D_i$ a simple normal crossings
divisor with smooth components over $k$, and $U=Y\setminus D$.
Write $\mathcal R_m=\sqrt[m]{(Y;D_1,\ldots,D_s)}$ for the
stack obtained by taking the $m$th root of each $D_i$
separately (Section~\ref{sec:root-reduction}).

\thm{[see Theorems~\ref{th:root-model} and~\ref{th:root-reduction}]
\label{th:intro-root-reduction}
For a fixed number field $k$, Conjecture~\ref{conj:stackct}
is equivalent to its restriction to the $\mathcal R_m$, $m\ge2$,
for which $\bar U$ contains a very free rational curve and
\eqn{
                   \pi_1^{\et}(\bar U)=1,\qquad \Br\bar U=0 .
}
More precisely, it suffices to prove
\eqn{
      \rescl{\mathcal R_m(k)}=\mathcal R_m(\Ak)
}
when $\Pic\bar Y$, $\Pic\bar U$ and $\Pic\ol{\mathcal R}_m$
are permutation lattices. Equivalently, for every such pair
$(Y,D)$ and order $m$ satisfying these permutation conditions,
take a model outside a finite set $S$ as in
Theorem~\ref{th:root-reduction}. Given $(u_v)\in\prod_v U(k_v)$ satisfying
$m\mid\ord_v u_v^*D_i$ outside $S$ for all $i$, we can
approximate the $u_v$ at $S$ by $y\in U(k)$ such that
\eqn{
        m\mid \ord_v y^*D_i\qquad (v\notin S,\ 1\le i\le s).
}
For any fixed $m\ge1$ the
same criterion with this single order is equivalent to the
conjecture for stacks whose geometric universal cover has
stabilizers of exponent dividing $m$.
}

For a given $\X$ as in Conjecture~\ref{conj:stackct} with
projective coarse space we construct a pair $(Y,D)$ and
a morphism $\mathcal R_m\to\X$ for every sufficiently
divisible $m$. More precisely, the map to the projective
bundle in Theorem~\ref{th:root-model} extends across $D$
if and only if $e_i\mid m$ for each $i$, where $e_i$ is the
order of the inertia image at $D_i$. The conjecture for $\X$
is equivalent to that for any one such $\mathcal R_m$.
We may also take different orders $m_i$ divisible by $e_i$.
Over a geometric point $y$ of $Y$ the stabilizer on the root
stack is $\prod_{i:\,y\in D_i}\mu_{m_i}$.
Here $\bar U$ has the same fundamental and
Brauer groups as $\bar\X$. The divisors are exceptional over the coarse
space of a projective bundle on $\X$.
For $y\in U(k_v)$ at a finite place of good reduction,
the least ramification index needed for integrality on
$\mathcal R_m$ is $\dim L/\dim L^{I_v}$ for a permutation
sheaf $L$ on $\Spec k_v$,
where $I_v$ is inertia (Proposition~\ref{pr:tensor-ramification}).

We give another case where the classical conjecture suffices
at all places. Here the stabilizers may jump along a divisor.

\thm{[see Proposition~\ref{pr:moving-covers} and
Corollary~\ref{cor:cycle-detection}]\label{th:intro-moving}
Let $\X$ be as in Conjecture~\ref{conj:stackct}. Suppose
given a family of $k$-morphisms $f:Y\to\X$ from smooth
projective geometrically integral, geometrically rationally
connected varieties.
Suppose that pullback induces an isomorphism of geometric
Brauer groups and an injection of geometric Picard groups
with permutation lattice cokernel. If
\eqn{
        \rescl{\bigcup_f f(Y(\Ak))}\supseteq\X(\Ak)^{\Br},
}
the classical conjecture over $k$ implies
Conjecture~\ref{conj:stackct} for every finite gerbe over $\X$.
}

If $\X(\Ak)^{\Br}\ne\varnothing$, the approximation
hypothesis alone forces $\pi_1^{\et}(\bar\X)$ to be abelian
(Lemma~\ref{lem:moving-pi}). The injection on Picard groups
then implies $\pi_1^{\et}(\bar\X)=1$ by Kummer. In fact the
maps may be chosen separately at each level of the universal
gerbes. By Tian and Xu
\cite[Theorems~1.6 and~1.7]{tx26} the band at level $m$
on $Y$ is $(B_1(\bar Y)/m)(1)$, where $B_1$ denotes
one-cycles modulo algebraic equivalence. We need surjectivity
on the bands and the two maps in~\eqref{eq:cover-cohomology}.
In particular for a nonempty family as in
Theorem~\ref{th:intro-moving} a fixed finite set of rational
curves on $\bar\X$ detects $H^2(\bar\X,\mu_m)$ for every $m$.

\thm{[see Theorem~\ref{th:fano-covers} and
Corollary~\ref{cor:fano-forms}]\label{th:intro-fano-covers}
Let $\X$ be a smooth proper geometrically integral
Deligne--Mumford stack of dimension at least three over $k$.
Let $L$ be a line bundle on which every geometric stabilizer
acts faithfully. Suppose that for some $a_1,\ldots,a_N\ge1$
there are sections $s_i$ of $L^{a_i}$ whose common zero locus
is empty or a smooth scheme of codimension $N$. Suppose
that each of
\eqn{
               L,\qquad\omega_\X^{-1}\otimes L^{-\sum_i(a_i-1)}
}
has a positive power pulled back from an ample line bundle
on the coarse space. Then $\X$ is geometrically simply
connected and geometrically rationally connected. The classical
conjecture over $k$ implies Conjecture~\ref{conj:stackct}
for every finite gerbe over $\X$, including $\X$ itself.
}

For instance, let $D\subset\PP^n_k$ be a smooth hypersurface
of degree $d$, $n\ge3$. For the stack of $m$th roots of
$(\cO(D),1_D)$, where $1_D$ is the canonical section, and
all finite gerbes over it, the classical conjecture suffices if
\eqn{
                   (m-1)(d-1)<n\gcd(m,d)+1
}
(Example~\ref{eg:root-fano}). On each $k$-form of the
geometric universal cover admitting adelic points we construct
finite flat covers by Fano varieties inducing isomorphisms on
geometric $H^2(-,\mu_l)$ for every $l$. Varying the cover permits us
to lift the local conditions at $S$ and retain integral
objects at every place outside $S$. There is a restriction
on the geometric generic fibre of any proper dominant morphism from
a variety to a smooth separated integral Deligne--Mumford stack.
Every geometric
stabilizer order divides the Euler characteristic of the
structure sheaf of this fibre (Proposition~\ref{pr:inertia-euler}).

Consider now Campana's four lines in the plane with
multiplicities $2,3,7,41$ \cite[Example~8]{campana10cotangent}.
For their root stack the images of all morphisms from smooth
projective geometrically rationally connected varieties
satisfying~\eqref{eq:cover-kummer} lie in a proper closed
substack (Proposition~\ref{pr:four-lines-covers}).

Let $a,b,c,d$ be pairwise coprime positive integers. Let
$W$ be the complement of the origin in the affine hypersurface
\eq{\label{pr:intro-four-lines}
                         ax^2+by^3+cz^7=dw^{41}
}
over $\Q$ and let $\Gm$ act with weights $(861,574,246,42)$.
By Proposition~\ref{pr:four-lines}, $\X=[W/\Gm]$ is
smooth, proper and geometrically
rationally connected, and $\X(\A_\Q)^{\EB}=\X(\A_\Q)$.
Conjecture~\ref{conj:stackct} for $\X$ implies that the
primitive positive integral solutions have dense image in
the positive real solutions modulo $\R_{>0}$. The conjecture
for all finite gerbes over $\X$ is equivalent to
\eqn{
                 \rescl{W(\Q)\R_{>0}}=W(\A_\Q).
}

For a smooth proper retract rational variety $X$ we prove
Conjecture~\ref{conj:stackct} for every finite gerbe over $X$
without assuming the classical conjecture. If $X$ is obtained from projective
space by blowups in smooth centres, we also obtain arithmetic
purity (Theorem~\ref{th:retract-gerbes}). For density with
prescribed lifts to the third type see
Theorem~\ref{th:intro-third-retract}. For a criterion for
arithmetic purity using families of rational curves see
Proposition~\ref{pr:purity-move}.

\subsection{Comparison of the three conjectures}

Let $\X$ be as in Conjecture~\ref{conj:stackct}
or~\ref{conj:artin-ct}. By Theorem~\ref{th:rc-pi} and
Lemma~\ref{lem:artin-cover}, $\pi_1^{\et}(\bar\X)$ is finite.
Thus the geometric universal cover of $\X$ exists.

\thm{[see Theorem~\ref{th:artin-reduction}]\label{th:intro-artin}
Fix a number field $k$. The following assertions are equivalent.
\enmt{[(i)]
\item The classical conjecture {\rm(Conjecture~\ref{conj:classicalct})}
holds over $k$.
\item The stacky conjecture {\rm(Conjecture~\ref{conj:stackct})}
holds over $k$ for Deligne--Mumford stacks whose geometric
universal cover has flat inertia.
\item The general stacky conjecture {\rm(Conjecture~\ref{conj:artin-ct})}
holds over $k$ for Artin stacks whose geometric universal
cover has flat inertia.
}
Without any flatness assumption, Conjectures~\ref{conj:stackct}
and~\ref{conj:artin-ct} over $k$ are equivalent.
}

The equivalence of (i) and (ii) is part of
Theorem~\ref{th:classical-projections}. The implication from
(i) to the unrestricted Conjecture~\ref{conj:stackct} remains
open. In (ii) and (iii) one can equivalently ask that
$\bar\X$ admit a finite \'etale cover with flat inertia
(Lemma~\ref{lem:flat-cover}). For $BG$ with $G$ a nontrivial
finite constant group the cover $\Spec\kb\to B\bar G$ has
this property. On the other hand the weighted projective line
$\mathcal P(1,m)$, $m>1$, is geometrically simply connected
(Section~\ref{sec:weighted}), but its inertia is not flat.
The stabilizer is trivial off $[0:1]$ and is $\mu_m$ there.

The passage from Deligne--Mumford stacks to Artin stacks
reduces to the equality
\eqn{
       \im\bigl(H^1(k,A)\to\bigoplus_v H^1(k_v,A)\bigr)
                    =BA(\Ak)^{\Br}
}
for every abelian variety $A/k$
(Proposition~\ref{pr:artin-reduction}).
More precisely, let $A^\vee$ be the dual abelian variety,
$T_\ell\Sha(A^\vee/k)$ the $\ell$-adic Tate module of its
Tate--Shafarevich group (Section~\ref{sec:artin-ct}) and $D$
the Pontryagin dual. By Proposition~\ref{pr:ba-defect},
\eqn{
 BA(\Ak)^{\EB}=BA(\Ak)^{\Br},\qquad
 \frac{BA(\Ak)^{\Br}}{\rescl{BA(k)}}\simeq
                   \left(\prod_\ell T_\ell\Sha(A^\vee/k)\right)^D .
}
Here $BA(\Ak)=\bigoplus_v H^1(k_v,A)$ is discrete. By the
finiteness result of OpenAI \cite{oai26sha} all the Tate
modules on the right vanish. The equivalence of (i) and (ii)
is independent of this result.

In fact after finite descent we rigidify by the identity
component of the inertia. The resulting gerbe has band an
abelian variety $A$ over $k$. For a suitable finite subgroup
$H\subset A$ we replace this gerbe by an $H$-gerbe over the
same base. To lift an adelic object orthogonal to the Brauer
group we vary the $H$-gerbe by torsors under $A/H$ and use
the Cassels--Tate pairing (Proposition~\ref{pr:artin-lift}).
As an application, let $V$ be a smooth proper geometrically
integral retract rational variety over $k$ and let $\X\to V$
be a gerbe which is \'etale locally of the form $BG$ for a
smooth proper group $G$. Using \cite{oai26sha}, we obtain
Conjecture~\ref{conj:artin-ct} for $\X$ without assuming the
classical conjecture (Corollary~\ref{cor:artin-gerbes}).

\subsection{Towers, complete intersections and fibrations}

Let $\mathcal V$ be a $k$-stack and $F/k$ a field extension.
We denote by $\sim_{\PP^1}$ the equivalence relation on
$\mathcal V(F)$ generated by the pairs $(f(0),f(1))$ for
$f:\PP^1_F\to\mathcal V_F$ (Section~\ref{sec:paths}).

\thm{[see Theorem~\ref{th:simultaneous}]\label{th:main-tower}
Start with $\Spec k$ and take a tower
\eqn{
      \X=\mathcal X_m\longrightarrow\mathcal X_{m-1}
          \longrightarrow\cdots\longrightarrow\mathcal X_0=\Spec k
}
of smooth proper geometrically integral Deligne--Mumford
stacks. We allow the following morphisms in any order.
\enmt{[(i)]
\item A flag bundle, i.e.\ a morphism \'etale locally
isomorphic on the base to the projection of a product with
a split flag variety.
\item A finite gerbe or a representable finite \'etale cover.
\item A bundle as in (i) with the flag variety replaced by
a smooth proper Deligne--Mumford stack $[W/D]$, where $D$
is split diagonalizable and acts linearly on an affine
space and $W$ is an invariant open with complement of
codimension at least two.
}
Then $\X$ is geometrically rationally connected and satisfies
arithmetic purity. For every $\mathcal V$ as in~\eqref{eq:ap}
and every $x\in\mathcal V(k)$ we have
\eqn{
 \rescl{\{y\in\mathcal V(k):y\sim_{\PP^1}x\}}
    =\{(x_v)\in\mathcal V(\Ak):x_v\sim_{\PP^1}x
                                                \text{ for all }v\}.
}
Every element of $\mathcal V(\Ak)^{\EB}$ belongs to the right hand
side for some $x$.

Let $F=k$ or $k_v$, and let $A\subset\PP^1_F$ be a nonempty
finite subscheme. A morphism $u:A\to\mathcal V_F$ extends to
$f:\PP^1_F\to\mathcal V_F$ if and only if there is an
$x\in\mathcal V(F)$ such that
\eqn{
         u(a)\sim_{\PP^1}x_{\kappa(a)}\qquad(a\in |A|).
}
If $\dim\X>0$, we may take $f$ very free, i.e.\ with
$f^*T_{\mathcal V}$ ample (Proposition~\ref{pr:veryfree}).
We may even prescribe a lower bound for the degrees of
all its summands.
}

For arithmetic purity and interpolation the initial stack
need only admit a geometric presentation as in
Section~\ref{sec:positive}.
For varieties Wang \cite[Theorems~1.5 and~1.7]{wang26positive}
proved arithmetic purity and described the classes of
rational curves for linear torsor presentations with a
positive central cocharacter over $k$. We allow presentations
over $\kb$ and disconnected groups which need not be of
multiplicative type. For a flag bundle we
also use the arithmetic purity theorems of Cao and Huang
\cite[Theorem~1.4]{ch20pure} and Cao, Liang and Xu
\cite[Proposition~4.7]{clx19arithmetic}.

In dimension one we obtain Conjecture~\ref{conj:stackct} for
arbitrary generic stabilizer (Corollary~\ref{cor:all-curves}).
Over $\kb$ a simply connected rationally connected Deligne--Mumford curve
is a weighted projective line
$\mathcal P(ma,mb)=[(\A^2\setminus\{0\})/\Gm]$, where $\Gm$
acts with weights $ma,mb$. Here $\gcd(a,b)=1$ and the generic
stabilizer is $\mu_m$
(Proposition~\ref{pr:sc-curve}).

\thm{[see Theorems~\ref{th:ci-finite-quotients}
and~\ref{th:weighted-ci-purity}]\label{th:main-ci}
For each multidegree $\mathbf d=(d_1,\ldots,d_c)$ with
$d_j\ge2$ there is an effective integer $N(\mathbf d)$ with
the following property. Let $\X$ be a smooth
proper geometrically integral Deligne--Mumford stack over $k$.
Suppose that over $\kb$ there are morphisms
\eqn{
 \xymatrix{
 &\mathcal M\ar[dl]_{p}\ar[dr]^{q}&\\
 \bar\X&&\prod_i X_i
 }
}
where $p$ is a connected representable finite \'etale cover,
$q$ is a finite gerbe and
$X_i\subset\mathcal P(w_{i0},\ldots,w_{in_i})$ is a smooth
integral complete intersection of multidegree $\mathbf d_i$
in a weighted projective stack over $\kb$.
If $n_i\ge N(\mathbf d_i)$ for every $i$, then $\X$ is
geometrically rationally connected and satisfies arithmetic purity.
The same holds for every finite gerbe over every geometrically
connected finite \'etale cover of $\X$.

For a smooth cubic hypersurface $X$ of dimension $a\ge3$
over $k$, $\mathrm{CT}(X/k)$ is equivalent to
\eqref{eq:property-P} for $X$ (Theorem~\ref{th:cubic-third}).
In particular every finite gerbe over $X$ satisfies arithmetic
purity if $a\ge15$, or if $k$ is totally imaginary and
$a\ge10$. No hypothesis on the band or on lines on $X$ is
required.
}

\begin{ctremark}
For the cubic hypersurface $X$ itself, Zhang
\cite[Theorem~5.10]{zha26dp} proved that weak approximation
with the Brauer--Manin obstruction implies arithmetic purity
with the same obstruction.
\end{ctremark}

The bound is independent of the weights, $p$ and the band of $q$.
For one ordinary complete intersection, a form of the geometric universal
cover with adelic points is a gerbe of $m$th roots of the
hyperplane bundle (Lemma~\ref{lem:ci-cover}). We apply Zhang's
theorem \cite[Theorem~6.4]{zha26ci} to the complete intersection
and to its inverse images under quadratic endomorphisms. The
latter give approximation on the gerbe of square roots. On
a smooth conic the tautological square root has degree one.
This allows us to treat every $m$ with the same bound.
For a weighted complete intersection we substitute ordinary
forms of degrees $w_i$ for the coordinates. We vary the forms
so as to preserve the integral conditions, including avoidance
of the prescribed closed substack at all places outside $S$.

For a smooth quadric $Q\subset\PP^n_k$, $n\ge2$, we prove
\eqn{
       \sqrt[m]{(\PP^n,Q)}\ \text{satisfies \eqref{eq:property-P}}
                 \qquad(m\ge2)
}
in Theorem~\ref{th:quadric-root}. This includes arbitrary
finite gerbes on the covers, with all places retained.
For odd $m$ the root stack itself satisfies arithmetic
purity without obstruction. We first approximate on an
affine quadric and then use a rational curve to impose
the missing integral conditions.

\thm{[see Theorem~\ref{th:cubic-root}]\label{th:intro-cubic-root}
Let $D\subset\PP^n_k$ be a smooth cubic hypersurface over
a totally imaginary number field. For $n\ge22$ the stack
$\X=\sqrt[2]{(\PP^n,D)}$ satisfies~\eqref{eq:property-P}.
In particular for every open $\mathcal V\subseteq\X$ with
complement of codimension at least two we have
$\rescl{\mathcal V(k)}=\mathcal V(\Ak)$.
}

We use a line tangent to $D$. Its intersection divisor is
$2p+q$, so it suffices to take a square root at $q$ on the
line. The local condition for finding the tangent hyperplane
is~\eqref{eq:cubic-polar}. Over a totally imaginary field
and for $n\ge13$ it suffices to check this condition at the
finite places with residue field of order at most $293$.

For higher orders of contact the same argument involves
two complete intersections, according as we prescribe the
point of contact or a point on the line.

\thm{[see Theorem~\ref{th:contact-root}]\label{th:intro-contact-root}
Assume Conjecture~\ref{conj:classicalct} over $k$. Let
$m\ge5$, $n\ge m(m-1)/2+1$ and $D\subset\PP^n_k$ a
general hypersurface of degree $m+1$. Suppose that at each
place $v$ the $k_v$-lines $\ell$ with $D|_\ell=mp+q$
for distinct $p,q\in\ell(k_v)$ cover a dense
subset of $\PP^n(k_v)$. Then Conjecture~\ref{conj:stackct}
holds for $\sqrt[m]{(\PP^n,D)}$ and every finite gerbe over
it. For $n\ge m(m+3)/2$ the root stack satisfies
\eqref{eq:property-P}.
}

The local condition holds at almost all places. Over any
totally imaginary number field a Zariski dense set of forms
satisfies it at all places (Proposition~\ref{pr:contact-local}).
For comparison, Example~\ref{eg:root-fano} applies to every
smooth $D$ of degree $m+1$ for $n\ge m(m-1)$.

The towers and products above satisfy~\eqref{eq:property-P}
by Corollary~\ref{cor:curve-towers} and Theorem~\ref{th:weighted-ci-purity}.
Theorem~\ref{th:gerbe-products} shows that~\eqref{eq:property-P}
is preserved under products of geometrically rationally
connected stacks. The band on the product need not split as
a product of bands. For the equality on the proper stacks we
can also take Weil restrictions.

\subsubsection*{Fibrations}

For fibrations over varieties, Harari \cite[Th\'eor\`eme~3]{harari07finite}
treats the case where the generic fibre has a rational point
over the function field of the base. In our application of the
fibration method we use~\eqref{eq:property-P} on the
base to approximate after descent. In
Theorem~\ref{th:main-fibration}(iii) it suffices to assume the
classical conjecture for the fibres over a Hilbert subset
of the base. We take Hilbert subsets given
by the connectedness of the fibres of finitely many
connected finite \'etale covers of a dense open
(Section~\ref{sec:fibration}).

\thm{[see Theorem~\ref{th:fibration-components}]
\label{th:intro-fibration-components}
Let $f:\X\to\PP^1_k$ be dominant, with $\X$ smooth, proper,
geometrically integral and Deligne--Mumford. Suppose that the
geometric generic fibre is simply connected and
rationally connected. In each closed fibre choose an irreducible
component of multiplicity one. Let $N$ be the set of points
where this component is not geometrically integral.
Suppose that $N$ has total degree at most two, or at most
four if each chosen component there splits into two geometric
components. We may also take any number of $k$-rational
points for $N$ if at each of them the field of definition
of a geometric component of the chosen component is cyclic
over $k$. If the fibres over a
Hilbert subset satisfy Conjecture~\ref{conj:stackct}, then
\eqn{
       \rescl{\X(k)}=\X(\Ak)^{\EB}=\X(\Ak)^{\Br}.
}
The same implication holds for arithmetic purity.
}

We apply the fibration theorem of Harpaz, Wei and Wittenberg
\cite[Corollary~4.7]{hww22} to an open of a projective bundle.
The use of a nonproper variety here allows us to retain
integrality outside the prescribed places. For arbitrarily many
rational points of $N$ over a number field we use the theorem
of Kai on simultaneous prime values of linear forms
\cite[Proposition~13.2]{kai26}.

Let $\mathcal P=\mathcal P(a_0,\ldots,a_n)=[U/\Gm]$, where
$n\ge1$, $U=\A^{n+1}_k\setminus\{0\}$ and
$\lambda\cdot(u_i)_i=(\lambda^{a_i}u_i)_i$ with $a_i>0$.
For $u\in U(k)$ let $[u]\in\mathcal P(k)$ be its image.
For a morphism $f:\X\to\mathcal P$ put
$\X_{[u]}=\X\times_{\mathcal P,[u]}\Spec k$, the $2$-fibre.

\thm{\label{th:main-fibration}\label{th:purity-fib}
\label{th:intro-variety-fibration}
Let $f:\X\to\mathcal B$ be a proper surjection of smooth
proper geometrically integral Deligne--Mumford stacks over $k$.
Let $\Sigma\subset\mathcal B$ be closed of codimension at
least two. Suppose that over $\mathcal B^0=\mathcal B\setminus\Sigma$
the morphism $f$ is smooth with geometrically integral fibres
and that its geometric generic fibre $F$ is rationally connected.
\enmt{[(i)]
\item Suppose that $\mathcal B$ is geometrically rationally
connected and satisfies~\eqref{eq:property-P}, and that
$f^{-1}(\Sigma)$ has codimension at least two.
If over a dense open of $\mathcal B^0$ the fibre at every
$k$-object satisfies~\eqref{eq:property-P}, then $\X$ satisfies
\eqref{eq:property-P} (Theorem~\ref{th:iterate-fibration}).

\item Let $\mathcal B=\mathcal P$ and suppose that $f^{-1}(\Sigma)$
has codimension at least two. Assume that
$\rescl{\X_{[u]}(k)}=\X_{[u]}(\Ak)^{\EB}$ on a Hilbert subset
of $U(k)$.
Let $E\subset\X$ be a closed substack of codimension at least two
such that $f(E)\ne\mathcal P$. Put $\mathcal V=\X\setminus E$.
Then
\eqn{
 \rescl{\mathcal V(k)}
   =\mathcal V(\Ak)^{\EB}=\mathcal V(\Ak)\cap \X(\Ak)^{\EB}.
}
In particular $\rescl{\X(k)}=\X(\Ak)^{\EB}$
(Theorem~\ref{th:weighted-purity}).

\item Suppose $\X=X$ and $\mathcal B=B$ are projective
varieties, and $B$ is geometrically rationally connected
and satisfies~\eqref{eq:property-P}. If $\mathrm{CT}(X_t/k)$
holds for $t$ in a Hilbert subset of $B(k)$, then
$\mathrm{CT}(X/k)$ holds (Theorem~\ref{th:variety-fibration}).
}
}

In (i) and (ii) we take $2$-fibres and allow $f$ to be
nonrepresentable. In (i) we may thus insert families of
rationally connected Deligne--Mumford curves with degenerations
in the towers above (Corollary~\ref{cor:curve-towers}).
In (iii) the inverse image of $\Sigma$ may contain divisors.
We impose no condition on the multiplicities of the components
of the exceptional fibres.

In Theorem~\ref{th:fib-stack} we use a morphism
$a:\mathcal B\to\mathcal H$ to an affine gerbe. Given an open
$\mathcal V\subseteq\X$ as in that theorem and
$x\in\mathcal V(\Ak)^{\EB}$, we apply Theorem~\ref{th:gerbe-descent}
to lift $x$ to the \'etale Brauer--Manin set of
$\mathcal V\times_{\mathcal B}U$, where
$U=\mathcal B\times_{\mathcal H,\eta}\Spec k$ for some
$\eta\in\mathcal H(k)$. We then twist a $k$-form of the geometric
universal cover of $\X\times_{\mathcal B}U$ to obtain the lift
in~\eqref{eq:family-lift}.
Over $U^0=U\times_{\mathcal B}\mathcal B^0$ we obtain
\eqn{
 \xymatrix{
 \mathcal T^0\ar[r]\ar[dr]_g&
 \X\times_{\mathcal B}U^0\ar[d]\ar[r]&\X\ar[d]^f\\
 &U^0\ar[r]&\mathcal B .
 }
}
The right square is Cartesian and the first horizontal arrow
induces a universal cover on each geometric fibre
by Lemma~\ref{lem:family-cover} and~\eqref{eq:family-pi}.
Over $\kb$ the profinite
\'etale $2$-type $P_2\bar U^0$ is trivial
(see~\eqref{eq:finite-mapping} for the notation).
By Theorem~\ref{th:proper-two}, restriction to
a geometric fibre of $g$ thus induces an isomorphism on
second cohomology with finite coefficients. This gives the
specialization of the Brauer group in Lemma~\ref{lem:spec-atlas}
without a restriction on the dimension or on the exponent
of the geometric Brauer group. In (iii) we need no vanishing
in degree three on a universal torsor of $B$.

For a second proof of (ii) by specialization along polynomial
maps see Section~\ref{sec:poly}. If $\dim F\le1$, the
hypothesis on the fibres over a Hilbert subset holds and
every $E$ of codimension at least two satisfies
$f(E)\ne\mathcal P$ (Theorem~\ref{th:weighted-purity}).
For a root stack whose projection has no smooth point over
a complete intersection of codimension two see
Corollary~\ref{cor:purity-root}.

In (iii), for example, we may take for $B$ a form of a product of
smooth complete intersections of sufficiently large dimension
and for the $X_t$ smooth compactifications of torsors under
tori. Corollary~\ref{cor:variety-bases} gives the assertion
also for towers and for the fibres of
Theorem~\ref{th:intro-third-retract}.

\subsection{Finite descent and symmetric powers}

For $r\ge0$ write $D_r(\X)$ for the set obtained by using only
groups $H$ with $H(\kb)$ of derived length at most $r$ in the
definition of $\X(\Ak)^{\EB}$ (Section~\ref{sec:iteration}).
Thus $D_0(\X)=\X(\Ak)^{\Br}$. By Theorem~\ref{th:iteration},
$D_r$ is obtained by $r$ successive finite abelian descents
starting with the Brauer--Manin set. Let $\X$ be as in Conjecture~\ref{conj:stackct}
with $\X(\Ak)^{\EB}\ne\varnothing$. Write $\Pi^{(i)}$ for the derived
series of $\Pi=\pi_1^{\et}(\bar\X)$, with $\Pi^{(0)}=\Pi$.
By Theorem~\ref{th:derived-top}, $\X(\Ak)^{\EB}$ is open and closed
in $D_r(\X)$ if $\Pi^{(r+1)}=1$ and nowhere dense otherwise.
Even for curves with coarse space $\PP^1$ the least $r$ for
which $D_r(\X)=\rescl{\X(k)}$, when it exists, is unbounded
(Example~\ref{eg:derived-curves}).

Even with trivial generic stabilizer, the degree of the
geometric universal cover is unbounded in dimension one.
Indeed for $[\PP^1/\mu_a]$, with $\mu_a$ acting by homotheties,
this degree is $a$. We can replace the universal cover in
Theorem~\ref{th:universal} by a cover of bounded degree if we
make one finite abelian descent on its forms.

\thm{[see Theorem~\ref{th:bounded-descent}]\label{th:intro-bounded-descent}
Let $\X$ be as in Conjecture~\ref{conj:stackct}, of dimension
$n\ge1$ with trivial generic stabilizer. There is a connected
representable finite \'etale Galois cover of $\bar\X$ with
abelian fundamental group and degree bounded in terms of $n$
alone such that
\eqn{
           \X(\Ak)^{\EB}=\bigcup_f f\bigl(D_1(\mathcal Y)\bigr),
}
where $f:\mathcal Y\to\X$ runs through the $k$-forms of this
cover over $\X$.
}

In general, if the order of the geometric generic stabilizer
is at most $m$, we obtain the bound $c(n)^2m^{n+1}$, where
$c(n)$ is the index bound in the Jordan theorem for rationally
connected varieties recalled in Section~\ref{sec:bounded-descent}.
The bound concerns the first cover. In $D_1(\mathcal Y)$
we allow finite commutative groups of arbitrary order.

For homogeneous spaces $\SL_n/H$ with $H$ a finite constant
nonabelian $p$-group, Demarche \cite[Th\'eor\`eme~2.1]{dem17nil}
gave counterexamples to strong approximation with the
Brauer--Manin obstruction. For quotients by finite groups
we have the following statement on the whole adelic space
of the quotient stack.

Let $Z$ be a smooth projective geometrically integral variety
over $k$ with an action of a finite \'etale $k$-group $G$.
Put $\X=[Z/G]$.

\thm{[see Theorem~\ref{th:nonabelian-quotient}]\label{th:intro}
Suppose that $\Pic\bar Z$ is finitely generated and
$\im(\Br Z\to\Br\bar Z)$ is finite.
If $G(\kb)$ is nonabelian, then $\X(\Ak)^{\EB}$ is nowhere dense in
$\X(\Ak)^{\Br}$ for the restricted product topology. In particular
$\rescl{\X(k)}\ne \X(\Ak)^{\Br}$ whenever $\X(\Ak)^{\Br}\ne\varnothing$.

For $Z=\PP(V)$, where $V\ne0$ is a linear representation of $G$,
we have $\rescl{\X(k)}=\X(\Ak)^{\Br}$ if and only if $G$ is commutative.
}

Even abelian geometric stabilizers do not suffice for
$\rescl{\X(k)}=\X(\Ak)^{\Br}$. Take $G=\mathfrak S_3$ and $V$ its
standard two-dimensional representation. No line of $\bar V$
is $G$-invariant, so all the stabilizers on $\PP(\bar V)$
are proper subgroups of $\mathfrak S_3$, hence cyclic.
Every twist of $\PP(V)$ is a projective line. Thus
$\rescl{\X(k)}=\X(\Ak)^{\EB}\subsetneq \X(\Ak)^{\Br}$ by
Proposition~\ref{pr:tw} and Theorem~\ref{th:intro}.

The same phenomenon occurs on the smooth locus of the
coarse space (Proposition~\ref{pr:coarse-quotient}).
Let $V\ne0$ be a representation of a finite \'etale $k$-group
$G$ with $G(\kb)$ nonabelian. Suppose that $G$ acts freely
on $\PP(V)$ off a closed subset of codimension at least two.
Put $Z=\PP(V)/G$ and $U=Z_{\rm sm}$. Then
\eq{\label{pr:intro-coarse-quotient}
 \rescl{U(k)}=U(\Ak)^{\EB}\subsetneq U(\Ak)^{\Br}.
}
The left hand side is nowhere dense in the right hand side,
although every point of the latter maps into $Z(\Ak)^{\EB}$.

Return to $\X=[Z/G]$ with $Z$ smooth projective.
Suppose that the action extends along a homomorphism
$G\to Q$, where $Q$ is a product of restrictions of scalars
of general linear groups. By Theorem~\ref{th:action} we have
\eqn{
 \rescl{\X(k)}=\X(\Ak)^{\EB}\quad\Longleftrightarrow\quad
 \ol{Z(k)}=Z(\Ak)^{\EB}.
}
If $\pi_1^{\et}(\bar Z)=1$, the latter equality is
$\mathrm{CT}(Z/k)$. As an application, let $X$ be a smooth
projective model of a torsor under a fixed $k$-torus over
a purely transcendental extension of $k$. We construct
a quotient stack with rational coarse space and commutative
stabilizers for which the conjecture is equivalent to
$\mathrm{CT}(X/k)$ (Theorem~\ref{th:torus-coarse}).
For conic bundles we give examples with nonneutral generic
gerbe. If the binary form splits over $k$, we obtain arithmetic
purity for these examples in every even degree and for every
quadratic extension (Corollary~\ref{cor:norm-stack}).
For a fixed separable binary sextic we deduce arithmetic
purity for almost all quadratic extensions from
\cite[Theorems~1.4, 1.5 and~1.7]{lv26sextic}
(Corollary~\ref{cor:norm-stack}).

Let $X$ be a smooth projective geometrically integral variety
of positive dimension with $\pi_1^{\et}(\bar X)=1$,
$\Pic\bar X$ a lattice and $\Br\bar X$ finite, for example
a geometrically rationally connected variety
(Lemma~\ref{lem:rc-fin}). For $n\ge1$ put
$\SymSt_n=[X^n/\mathfrak S_n]$, where $\mathfrak S_n$ permutes
the factors. Its coarse space is the symmetric power $\Sym^n X$
(Section~\ref{sec:sym}).
An object of $\SymSt_n$ over $F/k$ is a pair $(E,x)$ with $E$
an \'etale $F$-algebra of degree $n$ and $x\in X(E)$.
Let $Y_n$ be a smooth projective model of $\Sym^n X$ containing
the open $U_n$ of reduced configurations. We identify $U_n$
with the corresponding open substack of $\SymSt_n$.

\thm{[see Theorem~\ref{th:symmetric-comparison}]\label{th:second}
For every finite set $S$ of places one has
\eqn{
                  \pi_S\bigl(\SymSt_n(\Ak)^{\EB}\bigr)=\pi_S\bigl(\SymSt_n(\Ak)^{\Br}\bigr).
}
Each projected tuple admits a lift in $\SymSt_n(\Ak)^{\EB}$ over a single
degree-$n$ field whose normal closure has group $\mathfrak S_n$
and is disjoint from any given finite Galois extension.
Moreover, the following conditions are equivalent.
\enmt{[(i)]
\item $\mathrm{CT}(Y_n/k)$ holds.
\item For every finite set $S$ of places we have
\eqn{
 \pi_S\bigl(\SymSt_n(\Ak)^{\Br}\bigr)
 \subseteq\ol{\pi_S\SymSt_n(k)}
          \quad\text{in }\prod_{v\in S}\SymSt_n(k_v).
}
}
In (ii) one may replace $\Br$ by $(\EB)$ and require the
approximants to be single closed points of degree $n$ in
$X$ with normal closure as above.
}

For the comparison we use~\eqref{eq:proj}, the calculation of
$\Br Y_n/\Br_0Y_n$ and the pairing on $U_n$ due to Liang, Liu
and Zhang \cite[Theorems~A and~B(a)]{llz26}. For approximation
by closed points with disjointness conditions see also
\cite[Theorem~5.7 and Remark~5.8]{llz26}. Cao and Zhou
\cite[Theorem~1.4 and Corollary~1.5]{cz26} treat the
Brauer--Manin set on a smooth projective model without the
hypothesis on the Picard group. Here we prescribe the local
objects of the symmetric stack, also at cycles with
multiplicities.
For instance, if $X=\PP^1$ and $n\ge3$, then $\SymSt_n(\Ak)^{\EB}$ is
nowhere dense in $\SymSt_n(\Ak)^{\Br}$, although their projections
to every finite set of places coincide. For the least bound
on the orders of the groups required to define $\SymSt_n(\Ak)^{\EB}$
see Theorems~\ref{th:size} and~\ref{th:last}.

As an application, let $X\to\PP^1_k$ be a smooth projective
conic bundle whose singular geometric fibres are pairs of
transverse lines. If all nonsplit fibres lie over rational
points, or if the nonsplit divisor has degree at most four,
then for every $n\ge1$ we have
\eqn{
           \rescl{\SymSt_n(k)}=\SymSt_n(\Ak)^{\EB}
}
by Corollary~\ref{cor:bundle}. In the first case there is
no bound on the number of singular fibres.

\begingroup
\cohdesnotation
\subsection{Cohomological descent}\label{intro:Br-descent}

Here and in Section~\ref{sec:cohdes}
we follow the notation of Lv and Wu \cite{lwcohdes} and write
$X$ also for an algebraic stack. Put $A=\Spec\bfA_k$ and
$\XA=X(A)$. For $X$ as in Theorem~\ref{th:cohdes-intro} below,
restriction to the completions identifies $X(A)$ with the
restricted product, compatibly with the two Brauer--Manin
obstructions (Lemma~\ref{lem:cohdes-atlases}). We write
\eqn{
 \XA^r=\im(\Xk\ra\XA),\qquad \XA^\clobs=\rescl{\Xk}.
}
In equalities of subsets of $\XA$ we also write $\Xk$ for
its image $\XA^r$. For $\obs=\clobs,\Br,(\etBr)$ consider
on smooth $k$-schemes
the assignment $U\mpt U(\bfA_k)^\obs$. We denote by
$\tobs_{\sE,\sF,\sM}$ the obstruction on stacks obtained from
this assignment by cohomological descent
\cite[Theorem~5.7]{lwcohdes}. Here $\sM$ is the class of smooth
morphisms, $\sE$ specifies the atlases used for descent and
$\sF$ the morphisms along which we take pullback and pushforward.
We take $\sE=\sF$. For the construction see
Section~\ref{sec:cohdes-notation}, in particular~\eqref{eq:cohdes-def}.
Throughout we use the discrete diagram of coefficient rings
$\ZZ/n\ZZ$ for all $n\ge2$.

Let $\sQ$ be the family of quasi-torsorial morphisms. A smooth
representable morphism $Y\ra X$ belongs to $\sQ$ if the maps
to $X$ from all the leaves of some torsor tree of finite height
over $X$ factor through $Y$. At each step one takes a torsor
and all its twists (Section~\ref{sec:cohdes-notation}). For
$\obs=(\etBr)$ and $\sE=\sQ$ we obtain the obstruction
$\tetBr_{\sQ,\sQ,\sM}$ of \cite[Proposition~6.15]{lwcohdes}.
Theorem~\ref{th:cohdes-intro} gives sufficient conditions for
\eqn{
             \XA^{\tetBr_{\sQ,\sQ,\sM}}=\XA^\etBr.
}
For $\obs=\clobs$ the surjectivity required in
\cite[Theorem~4.40(5)]{lwcohdes} fails even for an $\SL_2$-torsor
over $\PP^1$ (Example~\ref{eg:frames-R}). We therefore also
consider the family $\sP$ of finite composites of
$V\hra\PP_Y(E)\ra Y$, where $E$ is a vector bundle of positive
rank and $V$ is open with complement of codimension at least
two in every geometric fibre, as in~\eqref{eq:cohdes-P}.

For a smooth scheme $U$ denote by $U(\bfA_k)^{\clobs_\infty}$
the inverse image of the
closure of $U(k)$ in
\eqn{
 U(\bfA_{k,f})\times\prod_{v\mid\infty}\pi_0(U(k_v)),
}
where $\bfA_{k,f}$ denotes the finite ad\`eles. For stacks
we use paths on schemes through the given local objects,
as in Definition~\ref{def:vertical-closure} with
$\mathcal B=\Spec k$.

\thm{[see Theorems~\ref{th:cohdes-comparison}
and~\ref{th:cohdes-infinity}]\label{th:cohdes-intro}
\label{th:intro-cohdes-infinity}
Let $X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. For each
comparison assume a scheme atlas in the indicated family,
which exists in particular for quasi-projective coarse space
(Lemma~\ref{lem:cohdes-atlases}). Suppose that the geometric
stabilizers are abelian or that $X=[V/H]$ for a finite
constant group $H$ acting on an algebraic space $V$, where
$H$ is nilpotent or has a normal Sylow $p$-subgroup with
abelian quotient for some prime $p$.
For $\obs=\Br$ or $(\etBr)$ we have
\eqn{
 \XA^\clobs\subseteq\XA^{\tclobs_{\sP,\sP,\sM}}
 \subseteq\XA^{\tobs_{\sP,\sP,\sM}}=\XA^\obs .
}
If $k$ is totally real, the first inclusion is an equality.
Over any number field $k$ we have
\eqn{
 \XA^\clobs=\XA^\obs\quad\Longleftrightarrow\quad
 \XA^{\tclobs_{\sP,\sP,\sM}}=\XA^{\tobs_{\sP,\sP,\sM}}.
}
Moreover $\XA^{\tetBr_{\sQ,\sQ,\sM}}=\XA^\etBr$.
For $\sE=\sP,\sQ$ we have
\eqn{
 \XA^{\wt{\clobs_\infty}_{\sE,\sE,\sM}}=\XA^{\clobs_\infty}.
}
}

For the comparison let $x\in\XA^{\tetBr_{\sQ,\sQ,\sM}}$. Lemmas~\ref{lem:cohdes-atlas}
and~\ref{lem:cohdes-atlases} give $y\in\XA^\etBr$ and a
natural transformation $x_*\ra y_*$ on complexes with finite
coefficients, compatible with direct image to $\Spec k$.
By Lemma~\ref{lem:cohdes-rigidity} and
Corollary~\ref{cor:cohdes-nilpotent}, $x_v\simeq y_v$ at
every noncomplex place.

For the following quotient stacks the comparison does
not require $x_v\simeq y_v$. Let $X=[V/\GL_d]$ with $V$ a smooth separated scheme of finite
type over $k$. Suppose that $X\to M$ is a good moduli space
with $M$ a separated scheme of finite type over $k$ and that
the geometric stabilizers at closed points are connected. By Theorem~\ref{th:cohdes-scheme-covers},
\eq{\label{th:intro-cohdes-scheme-covers}
 \XA^{\tetBr_{\sQ,\sQ,\sM}}=\XA^\etBr
                     =\XA^{\tetBr_{\sP,\sP,\sM}} .
}

Here we use $X(\Spec\bfA_k)$. It suffices that every
representable finite \'etale cover of $X$ be pulled back
from $M$. In particular $X$ may have positive dimensional
stabilizers.

To recover the Brauer--Manin set by cohomological descent
we need no commutativity assumption on the stabilizers.
For an algebraic stack $X$ we use the Brauer group on the
lisse-\'etale site. An object $x\in X(A)$ belongs to $\XA^{\Br}$
if $x^*\Br X\subseteq\im(\Br k\ra\Br A)$, where
$A=\Spec\bfA_k$ (Section~\ref{sec:cohdes-Br}).
Let $X$ be a smooth algebraic stack
of finite type over $k$ with affine diagonal admitting an
atlas in $\sP$ by a separated $k$-scheme of finite type.
By Proposition~\ref{pr:cohdes-Br},
\eq{\label{pr:intro-cohdes-Br}
       \XA^{\wt{\Br}_{\sP,\sP,\sM}}=\XA^{\Br}.
}

To apply Theorem~\ref{th:cohdes-intro} to the rational closure,
we first use Theorem~\ref{th:main-reduction} to reduce to
$\pi_1^{\et}(\bar X)=1$ and $\Br\bar X=0$. Passing to the
complete flag bundle of a faithful vector bundle, we may
further suppose that the geometric stabilizers are abelian.

By Corollary~\ref{cor:cohdes-flags}, for a fixed number field $k$,
Conjecture~\ref{conj:stackct} over $k$ is equivalent to
\eq{\label{cor:intro-cohdes-flags}
 \XA^{\tclobs_{\sP,\sP,\sM}}=\XA^{\wt{\Br}_{\sP,\sP,\sM}}
}
for every $X$ as in the conjecture with projective coarse
space, abelian geometric stabilizers, $\pi_1^{\et}(\bar X)=1$
and $\Br\bar X=0$. Equivalently, we may test
$\XA^{\tclobs_{\sP,\sP,\sM}}=\XA$ on the root stacks with
permutation Picard groups in Theorem~\ref{th:intro-root-reduction}.

We give an application with stabilizer $\mu_r$. Here the
isomorphism of determinants is part of the data.
Let $C/k$ be a smooth projective geometrically integral curve
of genus $g\ge2$, $L$ a line bundle of degree $d$ on $C$ and
$r\ge2$. Suppose that $(g,r)\ne(2,2)$ or $d$ is odd.
Let $X$ be the stack of geometrically stable bundles $E$ of
rank $r$ on $C$ with an isomorphism $\det E\simeq L$.
For every open $U\subseteq X$ whose complement has codimension
at least two, Theorem~\ref{th:cohdes-bundles} gives
\eq{\label{th:intro-cohdes-bundles}
 \rescl{U(k)}=U(A)^{\tetBr_{\sE,\sE,\sM}}=U(A)
 \qquad(\sE=\sP,\sQ).
}
Moreover, for every projective curve $B/k$ and every finite
closed subscheme $Z\subset B$, each morphism $Z\ra U$ extends
to $B$ up to isomorphism.
If $(r,d)=1$, then $X$ is proper, geometrically rationally
connected and satisfies Conjecture~\ref{conj:stackct}.

\subsubsection*{Noncommutative stabilizers and tensor products}

With $\FF_7$ alone Lv and Wu \cite[Example~6.21]{lwcohdes}
give a counterexample for a finite $3$-group. With all the
coefficients $\ZZ/n\ZZ$, $n\ge2$, an example over $\Q$ is
$B\mathfrak S_{144}$ \cite[Theorem~67]{cohdesindexing}.
We consider $X=BH$ for a finite constant group $H$ over $k$.
Two local objects are isomorphic
if and only if the corresponding homomorphisms
$\Gal(\ol{k_v}/k_v)\ra H$ are conjugate in $H$. For the
equivalence of the adelic direct image functors the condition
is that at each $v$ the homomorphisms be conjugate in
$((\ZZ/n\ZZ)[H])^\times$ for every $n\ge2$
(Proposition~\ref{pr:cohdes-units}).

Let $\mathcal G$ be a finite \'etale gerbe over $k$. Write
$\ol x_*$ for the direct image functor of $x$ over $\Spec k$
as in Theorem~\ref{th:cohdes-units}. For
$\obs=\clobs,\clobs_\infty,(\etBr)$ that theorem gives
\eq{\label{th:intro-cohdes-units}
 \mathcal G(\bfA_k)^{\tobs_{\sP,\sP,\sM}}
   =\{x\in\mathcal G(\bfA_k):\ol x_*\simeq\ol y_*
                    \text{ for some }y\in\mathcal G(k)\}.
}
For $BH$ with $H$ constant this amounts to conjugacy
to the restrictions of one global homomorphism in the
above group algebras. If $H$ is dihedral of order $2m$
with $m$ odd, all three sets equal $BH(k)$
(Corollary~\ref{cor:cohdes-dihedral}).

The distinction between a morphism and an equivalence of
these functors already occurs for the dihedral group of
order $30$ (Example~\ref{eg:cohdes-dihedral}). For $\sP$
we may choose the edge in Lemma~\ref{lem:cohdes-atlas} so that
its adjoint induces isomorphisms on all finite locally
constant sheaves simultaneously
(Proposition~\ref{pr:cohdes-lisse}).

\thm{[see Theorems~\ref{th:cohdes-symmetric}
and~\ref{th:cohdes-solvable}]\label{th:intro-cohdes-symmetric}
\label{th:intro-cohdes-solvable}
\textup{(i)} For $X=B\mathfrak S_n$ over any number field and $n\ge24$,
\eqn{
 \XA^r=\XA^\etBr\subsetneq\XA^{\tobs_{\sE,\sE,\sM}}
       \subsetneq\XA^{\Br}
 \qquad(\sE=\sP,\sQ,\quad\obs=\clobs,\clobs_\infty,(\etBr)).
}
For the first strict inclusion one may start with a degree
$n$ field of Galois closure group $\mathfrak S_n$ and
change its local algebra at any one prescribed $v\mid3$.

The least degree $n$ for which, over every number field $k$,
the finite cardinalities
\eqn{
 \#\{x\in\XA:\ol x_*\simeq\ol y_*\text{ over }\Spec k\},
                 \qquad y\in X(k),
}
are unbounded is $144$.

\textup{(ii)} There is a solvable group $H$ of order $864$ acting generically
freely on $\PP^7$ over $\Q$ such that, over every number field
$k$, for $X=BH$ and $X=[\PP^7_k/H]$ we have
\eqn{
 \XA^\clobs=\XA^\etBr
       \subsetneq \XA^{\tetBr_{\sE,\sE,\sM}}
       \subsetneq \XA^{\Br}
                  \qquad(\sE=\sP,\sQ).
}
Both stacks satisfy Conjecture~\ref{conj:stackct}. The second
has trivial generic stabilizer. Both strict inclusions hold
also for descent of $\clobs$ and of $\clobs_\infty$ in
place of $(\etBr)$.
The middle set is nowhere dense in $\XA^{\Br}$.
Given $a\ge1$ and a finite set of places, we can choose
$a+1$ further places and one $y\in X(k)$ such that at least
$2^{a+1}-2$ distinct points of the first difference agree
with $y$ elsewhere and have point functors equivalent to
that of $y$.
}

The two permutation sets of degree $24$ used in (i) are
due to Webster \cite[\S5, (13)--(14)]{webster07}. We realize
the two actions by local torsors and vary the local objects
while keeping the point functors equivalent.
In (i), for $\sP$ we characterize the degrees in which the
transformed set equals $X(k)$ by a condition on local
Galois groups. We use Conlon's theorem to replace conjugacy
by units by conjugacy on subgroups having a normal
$p$-subgroup with cyclic quotient
(Proposition~\ref{pr:cohdes-conlon}).
In (ii), for the exact count on $BH$ see Proposition~\ref{pr:cohdes-fibres}.
For any noncommutative finite \'etale $k$-group $H$, the
transformed \'etale Brauer--Manin set on $BH$ is nowhere
dense in the Brauer--Manin set
(Proposition~\ref{pr:cohdes-nowhere}).

We now keep the tensor products in cohomological descent.
Write $\wt{\obs}^{\,\otimes}_{\sE}$ for the construction with
$\FF_2$-coefficients and monoidal natural transformations,
and $\wt{\obs}^{\,\otimes,\CC}_{\sE}$ if at each complex $v$
we include also the direct image of $x_v$ on $X_{k_v}$
(Definition~\ref{def:tensor-transform}). On smooth separated
Deligne--Mumford stacks we also allow direct images by all
morphisms, denoted by the additional subscript $\tu{all}$.

For the reconstruction of $X$, let $\sA_X$ be the symmetric
monoidal category of all \'etale sheaves of $\FF_2$-vector
spaces on $X$, $p_X:X\ra\Spec k$ and $J_{X/k}$ the inertia
stack of pairs $(x,\alpha)$ with $\alpha\in\Aut(x)$.
Subobjects of the unit correspond to open substacks.
We call an exact cocontinuous tensor functor $\sA_X\ra\sA_Y$
pinned if the resulting continuous map $|Y|\ra|X|$ preserves
closed points (Section~\ref{sec:tensor-reconstruction}).

\thm{[see Theorems~\ref{th:tensor-comparison},
\ref{th:tensor-reconstruction} and Corollary~\ref{cor:tensor-joint}]
\label{th:intro-tensor}\label{th:intro-reconstruction}
\textup{(i)} Let $X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. We have
\eqn{
 \XA^{\wt{\etBr}^{\,\otimes}_{\sE,\tu{all}}}=\XA^\etBr
 \quad(\sE=\sP,\sQ),\quad
 \XA^{\wt{\Br}^{\,\otimes}_{\sP,\tu{all}}}=\XA^{\Br},\quad
 \XA^{\wt{\clobs}^{\,\otimes,\CC}_{\sP,\tu{all}}}=\rescl{\Xk}.
}
For each family in which $X$ admits a scheme atlas the same
equalities hold for the original tensor construction.
It suffices to add direct images by blowups in smooth centres.
One quasi-projective variety $U$ mapping to $X$ gives all
three images, by~\eqref{eq:cohdes-modification}.

\textup{(ii)} Let $X,Y$ be smooth separated Deligne--Mumford stacks of
finite type over $k$. The groupoid of pinned exact cocontinuous
symmetric monoidal functors $\sA_X\ra\sA_Y$ with a tensor
isomorphism $Fp_X^*\simeq p_Y^*$ is equivalent to
$\Hom_k(Y,J_{X/k})$. After extension of coefficients to
$\ol{\FF}_2$ the corresponding groupoid of linear tensor
functors is equivalent to $\Hom_k(Y,X)$.
Thus $\sA_X$ with $p_X^*$ determines $X$ over $k$.
If $X$ is geometrically integral, it determines in particular
the space $J_2(X)$ of adelic objects with a global section
of the relative \'etale $2$-type and local paths, and the
closure of the diagonal in this space
(Definition~\ref{def:joint-space}).
Corollary~\ref{cor:tensor-stages} describes both spaces by
tensor descent at the finite stages.
}

For (i), the comultiplication and counit on $\FF_2[V]$ for
$V$ \'etale over $X$ recover the geometric fibres of $V$ as
sets. At a noncomplex place this determines the local object
(Proposition~\ref{pr:tensor-rigidity}). At a complex place
equivalent direct images determine only the image in $|X_{\kb}|$.
Example~\ref{eg:tensor-complex} explains
the extra factors in the last equality.

Sampietro Christ \cite[Theorem~A]{sc26topoi} reconstructs
a topos with enough points from its abelian group objects
with their tensor product and a jointly conservative family
of fibre functors. In (ii) we are given only the tensor
category with coefficients in $\FF_2$. We first recover
the \'etale topos by coalgebras after
extension of scalars to $\ol{\FF}_2$. We then apply the
theorem of Carlson, Haine and Wolf \cite{chw24} on the terms
of an \'etale presentation. The automorphism in $J_{X/k}$
comes from Frobenius on the coefficient field.
\par\endgroup

\subsection{Global sections of the \'etale homotopy type}

Harpaz and Schlank \cite[Theorem~9.1]{hs13homotopy} proved
that for a smooth geometrically connected variety the
homotopy obstruction agrees with the \'etale Brauer--Manin
obstruction and is already obtained at the second Postnikov
stage. Pridham \cite[Example~3.27 and Remark~3.28]{pri20reciprocity}
considered the homotopy fibre product of the adelic points
and the global sections over the adelic sections, as well as
variants using the Postnikov tower. For a smooth Deligne--Mumford
stack with a smooth relative compactification he also considers
the unipotent completion of the geometric fundamental group
\cite[Example~3.18]{pri20reciprocity}. For the shift by three in
Poitou--Tate duality see \cite[Lemma~3.13 and Example~3.16]{pri20reciprocity}.
For Deligne--Mumford stacks we consider the closure of the
diagonal in this fibre product, including the paths at all places.

Let $\X$ be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$. Write $P_2\X$ for
the relative profinite \'etale $2$-type over $k$, characterized
by maps to locally constant finite $2$-types
\eqref{eq:finite-mapping}. Put
\eqn{
 \mathcal J_2(\X)=\mathbf X(\Ak)\times^h_{(P_2\X)(\Ak)}(P_2\X)(k),
 \qquad J_2(\X)=\pi_0\mathcal J_2(\X).
}
Here $\mathbf X(\Ak)$ is the groupoid of adelic objects.
We use the restricted product at each finite stage, including
for the paths. For example, for a finite $k$-group $G$ and
a morphism $\X\to BG$ we specify a $G$-torsor $P$ over $k$
and an adelic lift to the
twist by $P$, up to an automorphism of $P$ over $k$. The
topology is given by these lifts at all finite $2$-types
(Definition~\ref{def:joint-space}). Denote by $\delta_\X$
the diagonal map from $\X(k)$ to $J_2(\X)$.

\thm{[see Theorems~\ref{th:joint-obstruction}
and~\ref{th:joint-density}]\leavevmode\label{th:intro-joint}
For the projection $p:J_2(\X)\to\X(\Ak)$ we have
\eqn{
 p(J_2(\X))=\X(\Ak)^{\EB},\qquad
 p\bigl(\ol{\delta_\X(\X(k))}\bigr)=\rescl{\X(k)}.
}
Moreover
\eqn{
                    \ol{\delta_\X(\X(k))}=J_2(\X)
}
if and only if $\rescl{\mathcal G(k)}=\mathcal G(\Ak)^{\EB}$
for every finite gerbe $\mathcal G$ over every geometrically
connected finite \'etale cover of $\X$.
}

We impose no finiteness hypothesis on $\pi_1^{\et}(\bar\X)$.
The projection has the same image if we use the full relative
profinite \'etale homotopy type, or if we ask for a global
section separately for each finite $2$-type. For varieties the
resulting subsets of $\X(\Ak)$ thus agree with those obtained
by Harpaz and Schlank for the homotopy obstruction. For the
continuous Galois action on the geometric type and the
comparison before projection see Theorem~\ref{th:continuous-type}
and Propositions~\ref{pr:hypercover-type} and~\ref{pr:joint-compact}.

For $n\ge2$ define $\mathcal J_n$ and $J_n=\pi_0\mathcal J_n$
as above, using the $n$th truncation $P_n$ of the relative
profinite \'etale homotopy type, and take $n=\infty$ for
the full type. Denote the diagonal by $\delta_{n,\X}$,
so $\delta_{2,\X}=\delta_\X$. For $n=3$ we use the topology
given by the adelic lifts at finite $3$-types
(Section~\ref{sec:third-topology}).

\thm{[see Theorems~\ref{th:joint-truncation}, \ref{th:joint-line},
\ref{th:third-topology}, \ref{th:third-finite},
\ref{th:positive-three} and~\ref{th:third-weighted}]
\label{th:intro-joint-three}\label{th:intro-third-finite}
For every $j\ge0$ we have
$\tau_{\le j}\mathcal J_\infty(\X)\simeq
 \tau_{\le j}\mathcal J_{j+3}(\X)$.
In particular $J_\infty(\X)\to J_3(\X)$ is bijective.
We give $J_\infty(\X)$ the topology induced by this bijection.
The projection $\rho_\X:J_3(\X)\to J_2(\X)$ is an open
and closed surjection with compact fibres. For $\PP^1$
each fibre has as many elements as there are roots of unity
in $k$. The diagonal is dense in $J_3(\X)$ if $\X$ is a
smooth proper geometrically rationally connected curve, or
more generally if its geometric fundamental group is finite
and its geometric universal cover is a product of weighted
projective stacks of positive dimension.

More generally, suppose $\X$ admits the geometric presentation
of Theorem~\ref{th:positive} with a positive cocharacter and
the indicated lifts of the Galois action. For any open
$\mathcal V\subseteq\X$ with complement of codimension at least
two the diagonal is dense in $J_3(\mathcal V)$, also after
taking a finite gerbe over a finite \'etale cover. If the
identity component of the presenting group is a torus, it
suffices that $\kb[\bar\X]=\kb$, by
Corollary~\ref{cor:toric-forms}.

Suppose $\X$ is geometrically integral and
$\pi_1^{\et}(\bar\X)$ is finite. Over a dense open of
$J_2(\X)$ the map $\rho_\X$ is a finite covering.
Fix $d\ge1$. For all extensions $l/k$ of degree at most $d$,
the cardinalities of the fibres of $\rho_{\X_l}$ are bounded
in terms of $\X$ and $d$. There is one finite $3$-type test
$a:\X\to Q$ over $k$ such that for every such $l$ its base
change recovers $J_3(\X_l)$ over $\mathcal J_2(\X_l)$.
For the topology it suffices to pull
this test back along the finite stages of the second type
as in~\eqref{eq:third-recovery} and~\eqref{eq:third-one-tower}.
For arbitrary geometric fundamental group, a single such
test recovering also the relative components exists if and
only if the invariant third characters occurring over these
second stages generate a finite group after transport
(Theorem~\ref{th:third-finite}).
}

We describe the action of loops at the second stage by
relative cohomology. Put $\Gamma=\Gamma_k$,
$T_i=\pi_i(\bar\X,\bar x)$ and
$D=\Hom_{\rm cont}(T_3,\Q/\Z(1))$. Write $A^\vee=\Hom(A,\Q/\Z)$
for a discrete abelian group $A$. For a global section $s$
of the second type write $D_s$ for $D$ with the Galois action
given by $s$. Formula~\eqref{eq:third-character-module}
expresses $D$ in terms of $E_2$-cochains on finite covers.
The comparison with relative cohomology is given by double
suspension (Proposition~\ref{pr:bar-relative}).

\thm{[see Theorems~\ref{th:third-loop-class}
and~\ref{th:third-loop-bound}]\label{th:intro-third-loops}
Assume $\X$ geometrically integral.
Over $\xi=(x,s,\lambda)\in\mathcal J_2(\X)$
the relative components of $\mathcal J_3(\X)$ form a torsor
under $(D_s^\Gamma)^\vee$. The action of loops on this torsor
is given by evaluation of compatible relative classes of
degree four on $(P_2\X,P\X)$ as in~\eqref{eq:relative-third-paths}.
The fibre over $[\xi]$ is the set of orbits. If the geometric
fundamental group is finite, one relative class suffices
over all extensions of bounded degree.

Suppose $X$ is a smooth projective geometrically rationally
connected variety with $\Br\bar X=0$. If $k$ is totally
imaginary, $J_3(X)\to J_2(X)$ is a finite covering of
degree $|D^\Gamma|$. The same holds over any number field
if $\Pic\bar X$ has trivial action at every real place.

More generally, over a totally imaginary field let $\X$
be geometrically simply connected with $\Pic\bar\X$
finitely generated and $\Br\bar\X$ finite. Then $\rho_\X$
is a torsor under $(D^\Gamma)^\vee$ if $|D^\Gamma|$ is
prime to the orders of $\Br\bar\X$ and of all geometric
stabilizers.
}

For $\X$ geometrically simply connected, at a real place
$v$ with complex conjugation $c_v$ the
translation associated to a norm $u+c_vu$ in $T_2$ is
given by the Whitehead product $[u,c_vu]$
(Proposition~\ref{pr:third-real-norm}). On smooth projective
rational varieties over $\Q$ the ratio of the two numbers
of components before and after taking orbits is unbounded
(Example~\ref{eg:third-real-blowup}). For a stack the degree
can jump even over a totally imaginary field
(Example~\ref{eg:third-swap}).

\subsection{Descent for global sections}

\thm{[see Theorems~\ref{th:joint-descent} and~\ref{th:third-descent}]
\label{th:intro-joint-descent}
Let $p:\mathcal V\to\X$ be a composite of the projections
in~\eqref{eq:cohdes-P}, i.e., of opens of projective bundles
of positive rank whose complements have codimension at least
two in every geometric fibre. The induced map
$J_2(\mathcal V)\to J_2(\X)$ is surjective and
\eqn{
 \ol{\delta_{\mathcal V}(\mathcal V(k))}
       =p_*^{-1}\bigl(\ol{\delta_\X(\X(k))}\bigr).
}
For the \Cech\ nerve $\mathcal V_\bu$ we have
$|\mathcal J_2(\mathcal V_\bu)|\simeq\mathcal J_2(\X)$,
where $|-|$ denotes geometric realization in spaces.
If the ranks and the codimensions are at least three, the
same assertions hold for $J_3$ and $\mathcal J_3$.
In particular density of the diagonal in $J_3$ is equivalent
on $\mathcal V$ and $\X$.
}

\thm{[see Theorems~\ref{th:joint-modification} and~\ref{th:root-joint},
Corollary~\ref{cor:joint-modification} and
Proposition~\ref{pr:modification-type}]\label{th:intro-joint-modification}
\label{th:intro-root-joint}
\textup{(i)}
For any smooth separated geometrically integral
Deligne--Mumford stack $\X$ of finite type over $k$ we can
take one smooth quasi-projective variety $g:U\to\X$ such that
\eqn{
 g_*J_n(U)=J_n(\X),\qquad
 g_*\bigl(\ol{\delta_{n,U}(U(k))}\bigr)=
               \ol{\delta_{n,\X}(\X(k))}\qquad(n=2,3,\infty).
}
In the first equality we may prescribe the adelic lift
and its identification over $\X$. Let $q:\mathcal V\to\X$
be a morphism of such stacks which is an isomorphism over an
open of $\X$ with complement of codimension at least two.
An object of $\mathcal J_n(\X)$ lifts to $\mathcal J_n(\mathcal V)$
with any given adelic lift and identification over $\X$
as in~\eqref{eq:root-prescribed}. Moreover $P_2q$
has a section and~\eqref{eq:root-second-twisted} computes
$P_2\mathcal V$ from $P_2\X$ and the prime divisors over
the complement on the finite \'etale covers.

\textup{(ii)} Let $\X$ be as in Conjecture~\ref{conj:stackct}
with projective coarse space. For $m$ divisible by all the
$e_i$ of Theorem~\ref{th:root-model}, the map
$J_n(\mathcal R_m)\to J_n(\X)$ is surjective for $n=2,3,\infty$.
Fix $n=2$ or $3$. The equality
\eqn{
             \ol{\delta_{n,\X}(\X(k))}=J_n(\X)
}
for all $\X$ as in Conjecture~\ref{conj:stackct} over $k$
is equivalent to the same equality for the root stacks with
permutation Picard groups in Theorem~\ref{th:root-reduction}(iv).
For each fixed $m\ge1$ this holds with root order $m$ on
the right and with the stabilizer exponents on the geometric
universal cover dividing $m$ on the left.
}

For $n=2$ this is a reformulation of the conjecture by
Theorem~\ref{th:intro-joint}. For $n=3$ we keep the given
point in the fibre of $\rho_\X$ in making the reduction.

\thm{[see Theorem~\ref{th:joint-torsors} and
Corollaries~\ref{cor:joint-hypercovers} and~\ref{cor:joint-schemes}]
\label{th:intro-joint-torsors}
Let $\mathcal Y\to\X$ be a torsor under a linear $k$-group
$G$, possibly disconnected. For $n=2,\infty$ we have
\eqn{
        \coprod_{\sigma\in H^1(k,G)}
               J_n(\mathcal Y_\sigma)\twoheadrightarrow J_n(\X).
}
Moreover $\mathcal J_n$ takes the pullback of the torsor
along any morphism of smooth separated Deligne--Mumford
stacks of finite type to a homotopy pullback. For every
quasi-torsorial morphism $\mathcal V\to\X$ between such stacks
in the sense of
\cite[Definition~6.7]{lwcohdes} we have
$|\mathcal J_n(\mathcal V_\bu)|\simeq\mathcal J_n(\X)$.

Suppose $\X$ has quasi-projective coarse space. Let
$\mathcal J_\infty^{\clobs}$ be the full subspace of
$\mathcal J_\infty$ on the closure of the diagonal, with
the topology on components given by $J_3$. Then
\eqn{
 \varinjlim_{T\to\X}\mathcal J_\infty(T)\simeq\mathcal J_\infty(\X),
 \qquad
 \varinjlim_{T\to\X}\mathcal J_\infty^{\clobs}(T)
                     \simeq\mathcal J_\infty^{\clobs}(\X),
}
where both colimits are in spaces and $T$ runs through smooth
quasi-projective $k$-schemes over $\X$.
}

Here quasi-torsorial means that the maps from all leaves of
a finite height tree of torsors and their twists factor through
the given smooth representable morphism, as recalled in
Section~\ref{sec:cohdes-notation}. Descent along a single
quasi-torsorial morphism can fail for the rational closure
by Example~\ref{eg:frames-R}.

Let $\mathcal B$ be a smooth separated Deligne--Mumford stack
of finite type over $k$. For $Z\to\mathcal B$ write
$\mathcal J_2^{\clobs/\mathcal B}(Z)$ for the full subspace
obtained by allowing the rational lifts at each finite test
to vary at the infinite places along paths in the fibres over
$\mathcal B$ before taking the closure
(Definition~\ref{def:vertical-closure}). For $Z=\mathcal B$
its components form precisely
$\ol{\delta_{\mathcal B}(\mathcal B(k))}$.

\thm{[see Theorems~\ref{th:vertical-torsors},
\ref{th:vertical-cech} and~\ref{th:vertical-three}]\label{th:intro-vertical}
For $n=2,3,\infty$ and $\xi\in J_n(\X)$ in
Theorem~\ref{th:intro-joint-torsors}, there is exactly one
$\sigma\in H^1(k,G)$ for which $\xi$ lifts to
$J_n(\mathcal Y_\sigma)$.
For any $\sigma\in H^1(k,G)$ write $G_\sigma$ for the
corresponding inner form. Let
$S_\sigma$ be the simply connected cover of the derived group
of a Levi subgroup of $G_\sigma^\circ$, and $S_{\sigma,c}$
the product of its $k$-almost simple factors compact at every
infinite place. Given $\X\to\mathcal B$, for the twist
$p_\sigma:\mathcal Y_\sigma\to\X$ we have
\eqn{
 p_{\sigma,*}^{-1}J_2^{\clobs/\mathcal B}(\X)
    =J_2^{\clobs/\mathcal B}(\mathcal Y_\sigma)
                                  S_{\sigma,c}(\A_{k,f}),
}
where $J_2^{\clobs/\mathcal B}=\pi_0\mathcal J_2^{\clobs/\mathcal B}$
and $S_{\sigma,c}(\A_{k,f})$ acts by translation at the
finite places. The formula holds also for $J_3$ and
$J_\infty$, using transport along the paths at infinity
(Definition~\ref{def:vertical-three}) and replacing
$S_{\sigma,c}(\A_{k,f})$ by its full inverse image in
$J_3(S_{\sigma,c})$ under $\rho_{S_{\sigma,c}}$.
For a linear $k$-group $G$ the following are equivalent.
\enmt{[(i)]
\item $S_{\sigma,c}=1$ for every $\sigma\in H^1(k,G)$.
\item For every $\mathcal B$, every $\X\to\mathcal B$ and every
$G$-torsor over $\X$, the family of twists satisfies
\Cech\ descent for $\mathcal J_2^{\clobs/\mathcal B}$.
\item The same holds for $\mathcal J_\infty^{\clobs/\mathcal B}$.
}
}

This applies in particular to tori. For the corresponding
descent assertion for hypercovers see
Corollary~\ref{cor:vertical-hypercovers}. For the units of
the Hamilton quaternions over $\Q$ even injectivity on
components can fail if we omit the action of $S_{\sigma,c}(\A_{k,f})$
(Example~\ref{eg:compact-cech} and Corollary~\ref{cor:vertical-quotient}).

For a simply connected semisimple group $S$ put
$L=\pi_3(\bar S,1)(-1)$, with $\pi_3$ taken in the profinite
\'etale homotopy type, and write $K=L_\Gamma$ for the
continuous coinvariants under $\Gamma=\Gal(\kb/k)$.

\thm{[see Lemma~\ref{lem:vertical-simple},
Theorem~\ref{th:metaplectic-pushout} and
Corollary~\ref{cor:deligne-three}]\label{th:intro-metaplectic}
We have a central extension of topological groups
\eqn{
           1\to K\to J_3(S)\to S(\Ak)\to1
}
split over $S(k)$. For any finite $\Gamma$-module $A$ and
rigidified morphism $\mu:BS\to B^4A(1)$, Zhao's adelic
extension \cite[\S2.2]{zhao25metaplectic} is its pushout
by $K\to A_\Gamma$ induced by $\pi_3(\Omega\mu)(-1)$,
compatibly with the rational splittings.
For $S=\prod_i\Res_{k_i/k}S_i$ with $S_i$ absolutely almost
simple and simply connected over $k_i$, $J_3(S)$ is the
product of Deligne's extensions \cite[(6.4.8)]{del96central}
by the groups of roots of unity $\mu(k_i)$.
}

Suppose that $\X$ is geometrically integral with
quasi-projective coarse space and satisfies~\eqref{eq:cover-fin}.
For $a:\X\to\mathcal H$ in Theorem~\ref{th:single-torsor}
and any open $\mathcal V\subseteq\X$ with complement of
codimension at least two, put $W_\eta=\mathcal V\times_{\mathcal H,\eta}
\Spec k$, $H_\eta=\Aut(\eta)$ and
$\Delta_\eta=\rescl{H_\eta(k)H_\eta(k_\infty)^+}$, using the
identity component at infinity. By Theorem~\ref{th:single-joint},
\eq{\label{th:intro-single-joint}
 J_2(\mathcal V)\simeq
       \coprod_{[\eta]\in\mathcal H(k)} W_\eta(\Ak)/\Delta_\eta .
}
The diagonal is dense if and only if
$W_\eta(k)H_\eta(k_\infty)^+$ is dense in $W_\eta(\Ak)$
for every $\eta$. For $\mathcal V=\X=X$ as in
Conjecture~\ref{conj:classicalct} these are precisely the
equalities in Theorem~\ref{th:classical-projections}{\rm(vi)}
for the $Y_\eta$. For $J_3$ we replace each $W_\eta(\Ak)$
by a finite covering with a lifted $\Delta_\eta$-action.
If $\mathcal V$ is an algebraic space, $\rho_{\mathcal V}$
is a finite covering everywhere.

\subsubsection*{Rational curves on open varieties}

Fix $k$. By Corollary~\ref{cor:joint-two-ct}(i), the classical
conjecture over $k$ is equivalent to
$\ol{\delta_U(U(k))}=J_2(U)$ for all smooth projective
geometrically integral, geometrically rationally connected
$k$-varieties $U$. For a fixed $U$, density in $J_2(U)$
gives both $\mathrm{CT}(U/k)$ and the
approximation assertion for every finite gerbe over $U$
(Theorem~\ref{th:joint-density}(iii)). For
Conjecture~\ref{conj:stackct} we take the quasi-projective
scheme atlases in Corollary~\ref{cor:joint-two-ct}(ii).
In the latter case $\pi_1^{\et}(\bar U)=1$ and $\Br\bar U=0$.

Let $U$ be a dense open of a smooth projective geometrically
integral, geometrically rationally connected $k$-variety $Y$.
Put $D=Y\setminus U$ and $B=Y^2\setminus(D\times D)$.
Assuming the classical conjecture over $k$, we obtain
\eqn{
                  \ol{\delta_B(B(k))}=J_2(B)
}
by Proposition~\ref{pr:joint-pairs}. At each place outside
$S$ we can thus require at least one of two rational points
to reduce into $U$. If the points lie on a rational curve
in $U$, weak approximation on $\PP^1$ gives a single point
integral outside $S$.

Assume the classical conjecture over $k$. Let $p:M\to B$ be
smooth projective with geometrically integral, geometrically
rationally connected fibres.
Suppose that $p$ admits a rational section over the diagonal
$U\to B$ and that on a dense open $M^0\subseteq p^{-1}(U^2)$
there is a morphism $F:\PP^1\times M^0\to U$ with
$(F_0,F_1)=p|_{M^0}$. Corollary~\ref{cor:pair-evaluation} gives
\eq{\label{cor:intro-pair-evaluation}
             \rescl{U(k)}=U(\Ak)^{\EB}=U(\Ak)^{\Br}.
}

We can also use rational curves through one point. To
retain the global section and the local paths in $J_2$
we use Theorem~\ref{th:boundary-descent}.
Let $U\subset Y$ be a dense open of a smooth separated
Deligne--Mumford stack of finite type over $k$ and $p:V\to Y$
a smooth morphism from another such stack. Suppose
that the geometric generic fibre over each divisor in
$Y\setminus U$ is nonempty and connected. Then for every
finite $2$-type $Q$ over $k$, writing $Q(T)$ for its
space of sections on $T_{\et}$, we have
\eq{\label{th:intro-excision}
       Q(Y)\simeq Q(U)\times^h_{Q(V\times_Y U)}Q(V).
}

\thm{[see Theorem~\ref{th:one-point}]\label{th:intro-one-point}
Assume the classical conjecture over $k$. Let $U$ be a dense
open of a smooth projective geometrically integral,
geometrically rationally connected $k$-variety $Y$.
Let $p:L\to Y$ be smooth separated of finite type with
geometrically integral fibres and a section. Suppose
$L_U=L\times_Y U$ is open in a smooth projective family
over $U$ with geometrically integral, geometrically rationally
connected fibres. Suppose there are an open $V\subseteq L$
meeting every geometric fibre of $p$, a dense open
$M^0\subseteq V\times_Y U$ and morphisms
\eqn{
 F:\PP^1\times M^0\to U,\qquad e:V\to U,\qquad
 F_0=p|_{M^0},\quad F_1=e|_{M^0}.
}
Then $\rescl{U(k)}=U(\Ak)^{\EB}=U(\Ak)^{\Br}$ and
$\delta_U(U(k))$ is dense in $J_2(U)$.
}

Applied to the scheme atlases of
Corollary~\ref{cor:joint-two-ct}(ii), this gives a sufficient
condition for the classical conjecture to imply
Conjecture~\ref{conj:stackct}. Such a family gives a retraction
of $P_2U\to P_2Y$ over $k$ (Corollary~\ref{cor:one-point-retraction}).
For these atlases $\pi_1^{\et}(\bar U)=1$ and $\Br\bar U=0$.
Moreover $\Pic\bar U$ is a quotient of the finitely generated
group $\Pic\bar Y$ and is torsion free by Kummer. Hence by
Proposition~\ref{pr:boundary-pic} the existence of a retraction
is equivalent to a Galois equivariant splitting of
$\Pic\bar Y\to\Pic\bar U$. Density in $J_2(U)$ can hold
even when this map does not split.

Let $l/k$ be quadratic, $P=\Res_{l/k}\PP^n_l$, $n\ge1$,
and $D\subset P$ the divisor of a nondegenerate hermitian
form on $l^{n+1}$. By Proposition~\ref{pr:hermitian-root},
the stack $\X$ of square roots along
$D$ satisfies~\eqref{eq:property-P}. Let $R$ be the reduced
inverse image of $D$ and $U$ the open with trivial stabilizers
in $\PP_\X((\cO\oplus\cO(R))^{\oplus2})$. Then
$\ol{\delta_U(U(k))}=J_2(U)$, whereas for every smooth
projective compactification $j:U\hra Y$ we have
\eq{\label{pr:intro-hermitian-root}
     \rescl{U(k)}=U(\Ak)^{\Br}\subsetneq j^{-1}\rescl{Y(k)}.
}

\subsection{Base change and rational approximation in families}

We now consider base change for the second truncation of
the relative profinite \'etale homotopy type $P$ of
\eqref{eq:finite-mapping}. In general truncation need not
preserve homotopy pullbacks. For geometric fibrations
the obstruction at the second truncation vanishes.

\thm{[see Theorems~\ref{th:two-evaluation}, \ref{th:proper-two}
and~\ref{th:two-direct}]
\label{th:intro-two-evaluation}
Let $p:\mathcal Y\to\X$ be a geometric fibration of smooth
separated Deligne--Mumford stacks of finite type over $k$.
Thus \'etale locally on $\X$ we may delete from a smooth
proper family a finite union of relatively smooth closed
substacks meeting transversally, of arbitrary positive
codimensions (Section~\ref{sec:geometric-fib}).
For every morphism $\mathcal W\to\X$ of such stacks,
\eqn{
 P_2(\mathcal Y\times_\X\mathcal W)\simeq
              P_2\mathcal Y\times^h_{P_2\X}P_2\mathcal W .
}
The same holds for $\mathcal J_2$. In particular, for a
geometric fibre $F$ of $p$ the boundary
\eqn{
   \pi_3\widehat{\rm Et}(\bar\X)
               \longrightarrow\pi_2\widehat{\rm Et}(F)
}
is zero.

Let $R$ be a finite $2$-type over $k$. There are finite
$2$-types $E,Q$ over $k$ and maps $E\to Q$, $\X\to Q$
such that $p_*R$ on $\X_{\et}$ is the pullback of $E\to Q$
along $\X\to Q$. More generally
$p_*$ preserves families obtained in this way and commutes
with base change on them, as in~\eqref{eq:two-families}.
}

The full type $P$ satisfies the same base change formula
by Theorem~\ref{th:proper-homotopy}. For schemes this follows
from Holzschuh, Schmidt and Stix \cite[Theorem~A]{hss26quasi}.
To pass to $P_2$ we
study evaluation on a geometric fibre by a family of
self-maps parametrized by the profinite two-sphere.
The induced derivation on cohomology commutes with the
Steenrod operations. To detect torsion of arbitrary prime
power order we use finite Postnikov sections of twisted
complex $K$-theory and Bott periodicity
(Section~\ref{sec:two-evaluation}). For a connected finite CW complex
with finite fundamental group the same argument recovers the
classical vanishing of its second Gottlieb group
(see \cite[p.~49]{gottlieb72} and \cite{weingram71})
(Corollary~\ref{cor:two-gottlieb}). For $p$ as above, after
a finite gerbe over a finite \'etale cover of a component
of $\bar\X$, restriction to a fixed fibre admits a section
on spaces of maps to any prescribed finite $2$-type
(Corollary~\ref{cor:two-extension}). In Example~\ref{eg:two-gerbe}
the fibre is $\PP^{n-1}$ and the base is geometrically simply
connected. To extend the hyperplane class modulo $n$ the
geometric group of the gerbe must have order divisible by
$n$, and a $\mu_n$-gerbe suffices.

For $n\ge2$ write $\mathcal L_n(P_n\X)$ for the full
$\infty$-category of sheaves on $\X_{\et}$ pulled back
from families of finite $n$-types at finite stages of
$P_n\X$ (Section~\ref{sec:higher-descent}).

\thm{[see Theorems~\ref{th:higher-direct}, \ref{th:higher-images},
\ref{th:steenrod-flag} and~\ref{th:steenrod-sphere}]
\label{th:intro-higher-descent}\label{th:intro-steenrod}
Let $p$ be as in Theorem~\ref{th:intro-two-evaluation},
surjective with geometrically connected fibres $F$.
The following are equivalent.
\enmt{[(i)]
\item The boundaries $\pi_{n+1}\widehat{\rm Et}(\bar\X)
\to\pi_n\widehat{\rm Et}(F)$ vanish at all geometric points.
\item The formula of Theorem~\ref{th:intro-two-evaluation}
holds for $P_n$ and every $\mathcal W\to\X$ as there.
\item $p_*$ carries $\mathcal L_n(P_n\mathcal Y)$ into
$\mathcal L_n(P_n\X)$.
\item $\mathcal L_n(P_n(-))$ satisfies semisimplicial \Cech\
descent along $p$.
}

For any smooth surjection $p:\mathcal Y\to\X$ of smooth
separated Deligne--Mumford stacks of finite type, {\rm(iv)}
holds if and only if the images of the geometric $\pi_{n+1}$
of $\mathcal Y$, transported along all paths in $\bar\X$,
topologically generate the geometric $\pi_{n+1}$ of $\X$
on each component. For a smooth hypercover it suffices to
apply this criterion in degree zero.

Let $p:\operatorname{Fl}(1,r;2r)\to
\operatorname{Gr}(r,2r)$, $r\ge2$, forget the line.
If $n=2r-1$, the boundary in \textup{(i)} has image of
index $(r-1)!$.
For $r=\ell$ prime the Steenrod operation on degree two
classes, $\mathrm{Sq}^2$ for $\ell=2$ and $\mathcal P^1$
otherwise, gives a finite $n$-type~\eqref{eq:power-test}
whose direct image does not descend to the $n$th truncation.

For an open of a vector bundle over $\X$ with complement of
codimension at least $\lceil(n+2)/2\rceil$ in each geometric
fibre, {\rm(iv)} holds for the projection, without assuming
it a geometric fibration. This bound is optimal for every
$n\ge2$ (Corollary~\ref{cor:higher-lw}).
For $n=2r$, descent along the complement of the zero section
holds for every vector bundle of rank $r$ if and only if
$r$ is odd. For even $r$ the operation $\mathrm{Sq}^2$
detects failure already over $\PP^r$. For arbitrary complements
of codimension $r$ descent can fail over $\PP^r$ for every $r$,
even if the complement is smooth over the base with nonempty
geometrically integral fibres.
}

In particular, for lines in planes in $k^4$ over the
Grassmannian of planes the four conditions fail for
$n=3$ (Example~\ref{eg:higher-flag}).
For the flag bundle the boundary of an integral generator before
completion is, up to sign, $(r-1)!$ times the Hopf map
$S^{2r-1}\to\PP^{r-1}(\C)$. For $\ell<r$ its mapping cone
and $\PP^{r-1}(\C)\vee S^{2r}$ have the same mod $\ell$
cohomology with all Steenrod operations, but inequivalent
$E_\infty$-cochains (Corollary~\ref{cor:steenrod-cone}).

We shall detect the boundary by the $E_n$-algebra structure
on cochains. For a pointed geometric
stack $(Z,z)$ let $A_{\FF_\ell}(Z,z)$ denote the filtered
colimit of the $\FF_\ell$-cochains on the pointed connected
finite \'etale covers of the component of $z$, augmented
at the chosen lifts. Write $B^n$ for the iterated bar
construction and $\operatorname{Prim}$ for the primitive
classes for the last bar coproduct
(Theorem~\ref{th:bar-characters}).

\thm{[see Corollary~\ref{cor:bar-descent} and
Theorems~\ref{th:finite-en} and~\ref{th:sharp-en}]
\label{th:intro-en}
Let $n\ge2$ and let $p:\mathcal Y\to\X$ be a smooth
surjection as in Theorem~\ref{th:intro-higher-descent}.
Descent in {\rm(iv)} is equivalent to injectivity of
\eqn{
 \operatorname{Prim}H^1 B^n A_{\FF_\ell}(\bar\X,x)
 \longrightarrow
 \prod_{y,\gamma}\operatorname{Prim}H^1 B^n
                           A_{\FF_\ell}(\ol{\mathcal Y},y)
}
for every prime $\ell$ and one $x$ on each geometric
component. Here $\gamma$ runs through paths from $p(y)$
to $x$.

If $p$ is a geometric fibration with connected geometric
fibres, every nonzero boundary class in $\pi_n(F,z)$
is detected on a pointed finite \'etale cover $F'$ of $F$
by the induced map of $E_n$-algebras
\eqn{
            C^*(F',\FF_\ell)\longrightarrow C^*(S^n,\FF_\ell)
}
for some $\ell$. For every $n\ge3$ there is a Zariski
locally trivial fibration of smooth varieties over $\Q$
with simply connected geometric fibre and nonzero boundary
for which all these maps agree with the constant maps
as $E_{n-1}$-algebra maps.
}

\subsection{The closure of the diagonal in a family}

\thm{[see Theorems~\ref{th:full-relative-image},
\ref{th:relative-general}, \ref{th:third-family}
and Corollary~\ref{cor:relative-flags}]
\label{th:intro-joint-fibres}\label{th:intro-third-family}
Let $p:\mathcal Y\to\X$ be a smooth proper surjection of
smooth separated Deligne--Mumford stacks of finite type
over $k$, with geometrically integral base and rationally
connected geometric fibres, as in the proper case of
Theorem~\ref{th:intro-two-evaluation}.
Let $\mathcal G\to\X$ be the finite gerbe of their universal
covers. The fibres of $\mathcal Y\to\mathcal G$ are the
universal covers $\widetilde F$ of the fibres $F$ of $p$
(Lemma~\ref{lem:relative-pi}). Put $b=\exp\Br\widetilde F$.
All classes of $H^2(\widetilde F,\mu_b)$ extend after a
finite gerbe over a finite \'etale cover of
$\ol{\mathcal G}$ as in~\eqref{eq:extend-universal}.

The image of $J_2(\mathcal Y)$ in $J_2(\X)$ is open.
Membership is determined by lifting
to $\mathcal G$ and then to a single level $N$ in
\eqref{eq:relative-level}. Here $N$ is given by
\eqref{eq:relative-exponent} for $\mathcal Y\to\mathcal G$
and divides $b\,d(t)$, where $d(t)$ is given by
\eqref{eq:lattice-bound} and $t$ is the rank of
$\Pic\widetilde F$ modulo the invariants under
$\pi_1^{\et}(\mathcal G)$.
The image of $J_\infty(\mathcal Y)$ in $J_\infty(\X)$ is
the inverse image of this open under truncation to $J_2(\X)$
(Theorem~\ref{th:relative-general}(ii)).

For $n=2,3$ the map
$p_*:J_n(\mathcal Y)\to J_n(\X)$ is open, and is also closed
with compact fibres if $p$ is representable by schemes.
Let $A\subseteq\X(k)$ and $A'=\mathcal Y(k)\cap p^{-1}(A)$.
If the diagonal is dense in $J_n(\mathcal Y_u)$ for every
$u\in A$, then
\eqn{
 \ol{\delta_{n,\mathcal Y}(A')}
             =p_*^{-1}\bigl(\ol{\delta_{n,\X}(A)}\bigr).
}
In particular, if the diagonal is dense in $J_2(\mathcal Y_u)$
for every $u\in\X(k)$, then
\eqn{
 \ol{\delta_{\mathcal Y}(\mathcal Y(k))}
        =p_*^{-1}\bigl(\ol{\delta_\X(\X(k))}\bigr).
}
For a flag bundle $p$ the last equality holds unconditionally
and we have
\eqn{
 \mathcal Y(\Ak)^{\EB}=p^{-1}\bigl(\X(\Ak)^{\EB}\bigr),
 \qquad \rescl{\mathcal Y(k)}=p^{-1}\bigl(\rescl{\X(k)}\bigr).
}
}

By Theorem~\ref{th:third-image}(i), for $n=3$ it suffices
to assume density in $J_2(F)$ for each $F=\mathcal Y_u$,
$u\in A$, if the boundary is surjective for each such fibre,
\eq{\label{th:intro-third-image}
 \pi_4\widehat{\rm Et}(\bar\X)\twoheadrightarrow
                  \pi_3\widehat{\rm Et}(\bar F).
}

Let $p_i:\mathcal Y\to\X_i$ be finitely many morphisms as
in Theorem~\ref{th:intro-third-family} with dense diagonal
in $J_3$ of all rational fibres. By Theorem~\ref{th:third-image}(ii),
if the diagonal is dense in $J_2(\mathcal Y)$, it
is dense in $J_3(\mathcal Y)$ provided no nonzero Galois
invariant continuous character of $\pi_3\widehat{\rm Et}
(\ol{\mathcal Y})$ with values in $\Q/\Z(1)$ comes from
all the bases. We impose this condition at every
$y\in\mathcal Y(k)$, with the Galois actions given by $y$
and the $p_i(y)$ as in~\eqref{eq:third-intersection}.

For the second truncation we also allow bad reduction
along a divisor of the base.

\thm{[see Theorems~\ref{th:open-two}, \ref{th:open-two-purity}
and Corollary~\ref{cor:open-two-ci}]
\label{th:intro-open-two}
Let $p:\mathcal Y\to\X$ be a smooth surjection of smooth
separated geometrically integral Deligne--Mumford stacks of
finite type over $k$ with geometrically integral fibres.
Suppose that over a dense open $U\subseteq\X$ it is smooth
proper with geometric fibres rationally connected varieties
of Picard rank one and trivial Brauer group. Let $A\subseteq U(k)$.
If the diagonal is dense in $J_2(\mathcal Y_u)$ for every
$u\in A$, then
\eqn{
 \ol{\delta_{\mathcal Y}(\mathcal Y(k)\cap p^{-1}A)}
        =p_*^{-1}\bigl(\ol{\delta_\X(A)}\bigr)
                         \quad\text{in }J_2(\mathcal Y).
}
If $\delta_\X$ has dense image and the fibre hypothesis
holds on $U(k)$, then $\delta_{\mathcal Y}$ has dense image.

Suppose further that $\X$ is proper geometrically rationally
connected and satisfies~\eqref{eq:property-P}. If the
$\mathcal Y_u$ for $u\in U(k)$ satisfy~\eqref{eq:property-P},
so does $\mathcal Y$.
}

In Section~\ref{sec:second-open} we allow a fibrewise
complement of codimension at least two over $U$ and give
the general conditions on the Picard and Brauer groups.
In particular, the towers of Corollary~\ref{cor:curve-towers}
may include flat projective families of geometrically
integral quadrics of dimension at least three or complete
intersections as in Corollary~\ref{cor:open-two-ci}, with
smooth total stack and smooth generic fibre. The singular
fibres may lie over a divisor. We may also take the quotient
of such a family by a finite \'etale group acting over the
base. No density assumption at the third truncation is needed.

There is also a criterion for both truncations when the
family is a product over a dense open
(Theorem~\ref{th:third-stack-product}).
Let $f:\mathcal W\to\mathcal B$ be a smooth surjection of
smooth separated Deligne--Mumford stacks of finite type
over $k$ with geometrically integral fibres.
Assume that $\mathcal B$ is proper and geometrically
rationally connected with projective coarse space. Suppose that
over a dense open $\mathcal U\subseteq\mathcal B$ we have
\eq{\label{th:intro-third-product}
          \mathcal W_{\mathcal U}\simeq Y\times\mathcal U
                         \quad\text{over }\mathcal U
}
for a smooth proper geometrically rationally connected
variety $Y$. Let $n=2$ or $3$. If the diagonals are dense in
$J_n(\mathcal B)$ and $J_n(Y)$, then the diagonal is dense
in $J_n(\mathcal W)$.

We first treat the case where the first two geometric
homotopy groups of the base and of the general fibre vanish.
Here we allow translation along paths at infinity
(Theorem~\ref{th:third-product}). This also applies to the
frames of line bundles on blowups of projective space.

\thm{[see Theorems~\ref{th:third-retract} and~\ref{th:third-homogeneous}]
\label{th:intro-third-retract}
Let $X$ be a smooth proper geometrically integral variety
over $k$. In each of the following cases we have
\eqn{
          \ol{\delta_{3,X}(X(k))}=J_3(X).
}
\enmt{[(i)]
\item $X$ is retract rational.
\item $X$ is a compactification of a torsor under a torus,
or of a homogeneous space of $\SL_n$ with geometric
stabilizer $H$ such that $H/R_uH$ is diagonalizable.
}
Here $R_uH$ is the unipotent radical. The same assertion
holds for every finite gerbe over $X$. In {\rm(i)}, given
a rational map $\PP^n\dashrightarrow X$ with a rational
section, we may replace $X$ by any nonempty open containing
the images of the generic points of all divisors of $\PP^n$.
}

In particular, in Theorem~\ref{th:intro-third-family} we
may take for $\X$ any such $X$ or finite gerbe over $X$,
or a smooth proper geometrically rationally connected
curve. If the fibres over $\X(k)$ are projective varieties,
the classical conjecture over $k$ then implies
$\rescl{\mathcal Y(k)}=\mathcal Y(\Ak)^{\EB}$
by Corollary~\ref{cor:third-stack-ct}. See also
Corollary~\ref{cor:third-towers} for towers of such morphisms.

The equality for $n=3$ in Theorem~\ref{th:intro-third-family}
can fail without properness, even for the complement of
two sections of a projective plane bundle
(Example~\ref{eg:third-collision}). Over a weighted projective
line with coprime weights we obtain density for the complement
of two generically distinct sections, which may meet
(Corollary~\ref{cor:third-sections}).

By Theorem~\ref{th:third-topology} the projection $\rho_\X$
maps the closure in $J_3(\X)$ onto the closure in $J_2(\X)$.
The inverse image of the latter closure can be strictly
larger, even over a rational point, as the same example
shows. For sufficient conditions for density in $J_2(\X)$
to imply density in $J_3(\X)$ see
Corollary~\ref{cor:third-density-test}. For a big open $U$
of a smooth projective geometrically rationally connected
variety $X$, Proposition~\ref{pr:third-cycles} describes the
characters occurring there. After evaluation on Hopf maps,
Whitehead products and small spheres about the boundary,
the remaining characters come from $H^3(\bar X,\Q/\Z(1))$
and are detected on finitely many smooth projective surfaces.

\thm{[see Theorem~\ref{th:third-sources} and
Corollary~\ref{cor:third-degrees}]\label{th:intro-third-sources}
Let $X$ be a smooth projective geometrically rationally
connected variety over $k$ and $U\subseteq X$ a dense open.
Suppose that for each $x\in U(k)$ there are dominant
generically finite morphisms $f_i:V_i\to X$ of relatively
prime degrees from smooth projective retract rational
varieties over $k$, with $x\in f_i(V_i(k))$ for every $i$.
The morphisms may depend on $x$. Then
\eqn{
 \ol{\delta_{3,X}(U(k))}
       =\rho_X^{-1}\bigl(\ol{\delta_{2,X}(U(k))}\bigr).
}
In particular density of the diagonal in $J_2(X)$ implies
density in $J_3(X)$.
}

In fact the greatest common divisor of the degrees need only
be prime to the order of the group $C_X^+$ of invariant
characters of $\pi_3(\bar X)$ annihilating the real
Whitehead products in~\eqref{eq:third-real-characters}.
We may also use several families of rational curves
(Corollary~\ref{cor:third-curves}).

\thm{[see Theorem~\ref{th:one-point-three}]\label{th:intro-one-point-three}
Keep the geometric hypotheses of Theorem~\ref{th:intro-one-point}
with $M^0=V\times_Y U$. Write $M\to U$ for the indicated
smooth projective family containing $L_U$.
Suppose the diagonal is dense in $J_3(Y)$ and
$\mathrm{CT}(M_y/k)$ holds for $y\in U(k)$. Then the diagonal
is dense in $J_3(U)$, also after taking a finite gerbe
over a finite \'etale cover of $U$.
}

Here it suffices to assume the classical conjecture for
the indicated fibres. In the proof one varies the curve
at finitely many split places to cancel the third
obstruction without changing the Brauer evaluations.

For a rational object $x$ put
\eqn{
 D_\ell(\X,x)=
 \left(\operatorname{Prim}H^1B^2 A_{\FF_\ell}(\bar\X,\bar x)
                       \otimes_{\FF_\ell}\mu_\ell\right)^\Gamma ,
}
with the action given by $x$. By Theorem~\ref{th:bar-characters}
we have
\eqn{
 D_\ell(\X,x)\simeq
 \Hom_{\rm cont}(\pi_3(\bar\X,\bar x),\mu_\ell)^\Gamma.
}
This gives the following criterion in terms of $E_2$-cochains.

\thm{[see Theorem~\ref{th:bar-three} and
Corollary~\ref{cor:third-moving}]\label{th:intro-bar-three}
Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$.
Suppose that for every $x\in\X(k)$ and every prime $\ell$
there is a pointed morphism
$f:(Z,z)\to(\X,x)$ from a smooth projective retract rational
variety over $k$ such that
\eqn{
                  D_\ell(\X,x)\longrightarrow D_\ell(Z,z)
}
is injective. Then
\eqn{
 \ol{\delta_{3,\X}(\X(k))}
      =\rho_\X^{-1}\bigl(\ol{\delta_{2,\X}(\X(k))}\bigr).
}
In particular density of the diagonal in $J_2(\X)$ implies
its density in $J_3(\X)$ and $J_\infty(\X)$.
}

In fact it suffices that the images of the dual maps cover
$D_\ell(\X,x)^\vee$ as $f$ varies. We give a weaker condition
using a flag in~\eqref{eq:bar-three-flag}, where one may
discard the translations coming from real norms. For pointed
morphisms varying in the families of
Corollary~\ref{cor:third-moving}, it suffices for each $\ell$
that the images span the dual space on a set of rational
objects dense for the topology induced by $\delta_{2,\X}$,
under the stated hypothesis on the parameter fibres.

\thm{[see Theorem~\ref{th:third-ci}]\label{th:intro-third-ci}
Fix a multidegree $\mathbf d$. Let $X$ be a smooth complete
intersection of multidegree $\mathbf d$ over a number field
$k$, and let $U\subseteq X$ be open with complement of
codimension at least two. If $\dim X$ is sufficiently large
in terms of $\mathbf d$, then
\eqn{
                 \ol{\delta_{3,U}(U(k))}=J_3(U).
}
The same holds for every finite gerbe over $U$.
}

We apply the construction of Zhang \cite[Theorem~6.4]{zha26ci}
to $X$ and then to the space of conics through two points of
$X$. The resulting rational surface meets each component
of codimension two of the boundary transversely. This permits
us to prescribe the lift to $J_3(U)$.

Let $U$ be the complement of a closed subset of codimension
at least two in a smooth cubic hypersurface of dimension
at least three. For a finite gerbe $\mathcal M$ over a
finite \'etale cover of $U$ let $p_i:J_i(\mathcal M)\to U(\Ak)$
be the projection. By Theorem~\ref{th:cubic-third} we have
\eqn{
 \ol{\delta_{i,\mathcal M}(\mathcal M(k))}
     =p_i^{-1}\bigl(\rescl{U(k)}\bigr),\qquad i=2,3 .
}
On a cubic threefold we use a pointed parametrization over
$k$. Two families of curves of degrees two and three give
a Galois-equivariant splitting on the geometric Picard
groups. The family of conics also gives surjectivity on
third homology by the Abel--Jacobi theorem of Clemens and
Griffiths. The equality does not presuppose weak approximation.

\subsubsection*{Organization of the paper}

In Part~\ref{part:stacks} we study rational connectedness
and the iteration of finite descent (Section~\ref{sec:adelic-rc}).
Reduction to the smooth locus of a projective variety with terminal quotient
singularities gives Theorem~\ref{th:classical-comparison}.
We conclude that section with the comparison of the two
stacky versions of the conjecture.
In Section~\ref{sec:gerbes-quotients} we use descent along
a morphism to a gerbe for towers of bundles.

In Part~\ref{part:classical} we first apply the same descent
to finite quotients (Section~\ref{sec:torsors-quotients}).
We also prove Theorem~\ref{th:one-equivalence} for stacks with projective
coarse space and treat complete intersections and symmetric
powers. In Section~\ref{sec:formal-fibrations} we prove the formal
lemma and the fibration and product theorems. We also use
specialization along polynomial maps for weighted projective
stacks, retract rational bases and flag varieties.
In Section~\ref{sec:universal-gerbes} we prove
Theorem~\ref{th:main-gerbes} and remove the projectivity
assumption in the reduction for arithmetic purity.
The study of norm equations and the reduction to root stacks
in Sections~\ref{sec:norm-ct} and~\ref{sec:root-reduction}
complete the proof of Theorem~\ref{th:classical-projections}.
We prove Theorem~\ref{th:intro-fano-covers} in
Section~\ref{sec:fano-covers}.

Part~\ref{part:descent} concerns two descriptions of the
\'etale Brauer--Manin set. In Section~\ref{sec:cohdes} we
study cohomological descent, the counterexamples with finite
stabilizers and reconstruction
by tensor functors. We also prove arithmetic purity for stable
bundles with fixed determinant. In Section~\ref{sec:homotopy}
we compare the homotopy and \'etale Brauer--Manin obstructions
and study the closure of the diagonal.

In Part~\ref{part:higher} we study base change, truncation
and descent by torsors (Section~\ref{sec:joint-families}).
We describe the obstruction to descent by iterated bar
constructions and compare the third truncation for simply
connected groups with Deligne's central extension.
We apply descent by torsors to the closure over a base. This gives
Theorem~\ref{th:cohdes-infinity} on the closure obtained by
keeping the connected components at infinity.
In Section~\ref{sec:families-density}
we determine the closure in smooth proper families and in
the families of Theorem~\ref{th:intro-open-two}. We prove
density at the third truncation for the varieties of
Theorem~\ref{th:intro-third-retract} and for big opens of
the quotients in Theorem~\ref{th:positive}. We conclude with the proof of
Theorem~\ref{th:cubic-third} for cubic hypersurfaces.

\section*{Acknowledgment}
Part of this work was carried out during a visit to the
Morningside Center of Mathematics, Chinese Academy of Sciences.
The author thanks the Center for its hospitality.

\clearpage
\part{Rational points, torsors and gerbes}\label{part:stacks}

\section{Rational connectedness, finite descent and Artin stacks}\label{sec:adelic-rc}

\subsection{Adelic points and finite descent}\label{sec:reduction}

Let $\X$ be a smooth separated Deligne--Mumford stack of finite
type over $k$. For $v$ finite write $\cO_v$ for the valuation
ring of $k_v$. For a finite set $T$ containing the infinite places,
write $\cO_{k,T}$ for the ring of $T$-integers. Choose $T$ so
that $\X$ admits a smooth separated Deligne--Mumford model
$\mathfrak X$ over $\cO_{k,T}$. For $v\notin T$ we identify
$\mathfrak X(\cO_v)$ with its image in $\X(k_v)$, since the
diagonal is finite. By \cite[Proposition~13.0.2]{christensen20top}
we have
\eqn{
 \X(\Ak)=\bigcup_{T'\supseteq T}K_{T'}(\X),\qquad
 K_{T'}(\X)=\prod_{v\in T'}\X(k_v)\times
                \prod_{v\notin T'}\mathfrak X(\cO_v),
}
where $T'$ runs through finite sets and each $K_{T'}(\X)$
has the product topology. Enlarging $T$ we may compare any two
models and extend any given morphism to the models. In particular
the induced maps on adelic points are continuous.

For $x\in K_{T'}(\X)$ a basis of neighbourhoods in $\X(\Ak)$
is given by
\eqn{
 \prod_{v\in S}\Omega_v\times\prod_{v\notin S}\mathfrak X(\cO_v),
}
where $S$ is finite, $S\supseteq T'$ and $\Omega_v$ is an open
neighbourhood of $x_v$ in $\X(k_v)$. We write $\rescl{\X(k)}$
for the closure of the diagonal image in this topology and put
\eqn{
 \X(\Ak)^{\Br}=
 \left\{(x_v)_v\in\X(\Ak)\ \middle|\
  \sum_v\inv_v(x_v^*\alpha)=0\text{ for all }\alpha\in\Br\X\right\}.
}

\subsubsection{Finite \'etale morphisms}

\lemm{\label{lem:finite-closed}
Let $p:\mathcal Y\to\X$ be representable and finite \'etale.
The induced map on restricted adelic points is continuous and
closed. The set $\mathcal Y(\Ak)^{\Br}$ is closed.
}
\pf{
Put $F=k_v$. By \cite[Definition~5.0.10 and
Proposition~11.0.3]{christensen20top}, a subset of $\X(F)$
is closed if and only if its inverse image in $V(F)$ is closed
for every smooth scheme chart $V\to\X_F$. In fact, every
$F$-object $x$ lifts to an $F$-point of an \'etale scheme
chart. To see this, take an affine \'etale atlas $U$ and a
finite Galois extension $L/F$ with a point of $U_x(L)$. Restrict
scalars of $U_L$ relative to $\X_L/\X_F$. Over $L$ this gives a
product of copies of $U_L$ over $\X_L$, finite over their ordinary
product by finiteness of the diagonal. Thus the product is affine
and descends to a scheme. The resulting \'etale chart has a point
above $x$ over $F$.

Let $C\subseteq\mathcal Y(F)$ be closed and let $a:V\ra\X_F$
be such a chart. We have the Cartesian square
\eqn{
 \xymatrix{
 V\times_{\X_F}\mathcal Y_F\ar[r]\ar[d]_{p_V}&
       \mathcal Y_F\ar[d]^p\\
 V\ar[r]_a&\X_F .
 }
}
Let $C_V$ be the inverse image of $C$ in
$(V\times_{\X_F}\mathcal Y_F)(F)$. We have
\eqn{
                 p_V(C_V)=a^{-1}(p(C)).
}
Indeed, if $t$ and $y\in C$ have the same image in $\X(F)$,
an isomorphism between their images defines, together with
$t$ and $y$, an $F$-point of $V\times_{\X_F}\mathcal Y_F$.
Since $p_V$ is finite, $p_V(C_V)$ is closed. In fact, over
an affine open of $V$ the integral coordinates satisfy monic
equations and hence are bounded above a compact neighbourhood.
Thus $p(C)$ is closed. Similarly, for $x\in\X(F)$ the natural
map $(\mathcal Y_x)(F)\ra p^{-1}(x)$ is surjective. In particular
$p^{-1}(x)$ is finite.

Let $v\notin T$ and $x\in\mathfrak X(\cO_v)$. Taking an affine
\'etale atlas of $\mathfrak X$ and applying Hensel's lemma to
its fibre over $x$, we obtain a lift of $x$ over a finite
unramified extension of $\cO_v$. By restriction of scalars as
above, we obtain an affine \'etale chart $V\ra\mathfrak X$
and a lift of $x$ to $V(\cO_v)$. Consider
\eqn{
 \xymatrix{
 V(\cO_v)\ar[r]\ar@{^{(}->}[d]&\mathfrak X(\cO_v)\ar@{^{(}->}[d]\\
 V(k_v)\ar[r]&\X(k_v).
 }
}
The bottom map is open. Indeed, after pullback to a smooth
chart we may apply the inverse function theorem, since the
fibre product of the two charts is a scheme by finiteness
of the diagonal. Thus the image of the open set $V(\cO_v)$
is an open neighbourhood of $x$ contained in $\mathfrak X(\cO_v)$.

Enlarging $T$, we may assume that $p$ extends to a finite
\'etale morphism $\mathfrak Y\ra\mathfrak X$. By properness
of its pullback by $x:\Spec\cO_v\ra\mathfrak X$ we have
\eqn{
 p^{-1}(\mathfrak X(\cO_v))=\mathfrak Y(\cO_v)\quad(v\notin T),
 \qquad p^{-1}(K_{T'}(\X))=K_{T'}(\mathcal Y)\quad(T'\supseteq T).
}
It suffices to prove closedness over each of the open sets
$K_{T'}(\X)$. Here $p$ is a product of closed maps with finite
fibres. Any finite subproduct is closed, since a closed map
with compact fibres remains closed on taking its product with
an identity map, by the tube lemma. Let $C\subseteq K_{T'}(\mathcal Y)$
be closed and $x\notin p(C)$. If one local fibre is empty,
we use closedness of the image at that place. Otherwise $p^{-1}(x)$
is compact. Cover it by finitely many basic open sets disjoint
from $C$. Their union is the inverse image of an open set in
a finite subproduct. By closedness of the corresponding finite
product map, the inverse image of some neighbourhood of $x$
is contained in this union.

Finally each $\beta\in\Br\mathcal Y$ has locally constant evaluation
at every place by passage to smooth charts. A Kummer lift with
finite coefficients extends outside finitely many places. Indeed
one may spread out an affine \'etale atlas and apply continuity
of finite-coefficient \'etale cohomology to its nerve, using the
descent spectral sequence in total degree two. Only finitely many
terms and differentials enter this degree. Integral evaluations
then vanish outside finitely many places. Each sum of invariants
is continuous on every $K_T$, proving the last assertion.
}

\subsubsection{Twists}\label{sec:twists}
Let $p:\mathcal Y\to\X$ be a right torsor under a finite
\'etale $k$-group $H$. For a right $H$-torsor $P$ over $k$, put
\eqn{
 \mathcal Y_P=\underline{\operatorname{Isom}}_{H,\X}
                   (P\times_k\X,\mathcal Y),\qquad
 p_P:\mathcal Y_P\longrightarrow\X .
}
We put
\eqn{
 D_p(\X)=\bigcup_{[P]\in H^1(k,H)}p_P(\mathcal Y_P(\Ak)^{\Br}),
 \qquad \X(\Ak)^{\EB}=\bigcap_p D_p(\X).
}
Here $p$ runs through all such torsors. If we allow all linear
algebraic $k$-groups $H$ and replace $\mathcal Y_P(\Ak)^{\Br}$
by $\mathcal Y_P(\Ak)$ in the above formula, we obtain
the descent set $\X(\Ak)^{\mathrm{desc}}$. Replacing it
instead by $\mathcal Y_P(\Ak)^{\mathrm{desc}}$ gives the iterated
descent set $\X(\Ak)^{\mathrm{desc},\mathrm{desc}}$. For the comparison
with descent and iterated descent see Wu and Lv
\cite[Theorem~4.4]{wl24stackdd} for stacks admitting a smooth
geometrically integral quasi-projective finite \'etale cover,
and Lv, Wu and Zhang \cite[Theorem~5.1(i)]{lwz26comparing} for
quotients of smooth quasi-projective geometrically integral
varieties by linear $k$-groups. If the coarse space is
quasi-projective we have
\eqn{
 \X(\Ak)^{\EB}=\X(\Ak)^{\mathrm{desc}}
      =\X(\Ak)^{\mathrm{desc},\mathrm{desc}}
}
by Li, Liu, Lv and Zhang \cite[Theorem~4.5]{lllz26descent}.

We may assume that $p$ extends to a torsor under a finite
\'etale group over $\cO_{k,T}$. For $T'\supseteq T$ let
$I_{T'}(H)$ be the set of classes of $H$-torsors unramified
outside $T'$. We have
\eqn{
 D_p(\X)\cap K_{T'}(\X)=
 \bigcup_{[P]\in I_{T'}(H)}
 \bigl(p_P(\mathcal Y_P(\Ak)^{\Br})\cap K_{T'}(\X)\bigr).
}
Indeed at $v\notin T'$ the fibre above an integral object is
unramified. The set $I_{T'}(H)$ is finite. The underlying
\'etale algebras have bounded degree and bounded discriminant,
by local finiteness at $T'$. By Hermite--Minkowski there are
only finitely many such algebras and each admits finitely many
$H$-actions. Thus $D_p(\X)$ is closed by
Lemma~\ref{lem:finite-closed}. For $x\in\X(k)$ take
$P=x^*\mathcal Y$. Then $x$ lifts to $\mathcal Y_P(k)$.
By reciprocity we obtain
\eq{\label{eq:res-in-D}
          \rescl{\X(k)}\subseteq\bigcap_p D_p(\X)=\X(\Ak)^{\EB}.
}

\subsubsection{The geometric universal cover}\label{sec:geometric-cover}

We assume in addition that $\X$ is geometrically integral.
By a geometric universal cover we
mean a connected simply connected representable finite \'etale
cover of $\bar\X=\X_{\kb}$, when one exists. A $k$-form of this
cover will always be taken over $\X$.

\thm{\label{th:universal}
Suppose $\Pi=\pi_1^{\et}(\bar\X)$ is finite. Let $f:\mathcal W\to\X$
run through the $k$-forms of the geometric universal cover. Then
\al{
 \rescl{\X(k)}
   &=\bigcup_f f\bigl(\rescl{\mathcal W(k)}\bigr),
       \label{eq:univ-rat}\\
 \X(\Ak)^{\EB}&=\bigcup_f f\bigl(\mathcal W(\Ak)^{\Br}\bigr).
       \label{eq:univ-bm}
}
Both unions are closed. There is a torsor $p$ under a finite
constant group such that $D_p(\X)=\X(\Ak)^{\EB}$. If $\X(\Ak)^{\EB}\ne\varnothing$,
a $k$-form $f$ exists. Each such $f$ is a torsor under a finite
\'etale $k$-group of order $|\Pi|$ and $D_f(\X)=\X(\Ak)^{\EB}$.
}

We first recall a result of Liu and Xu
\cite[Proposition~3.3 of the arXiv version]{lx15approximation}
for a finite \'etale scheme.

\lemm{\label{lem:finite-components}
Let $C$ be a finite \'etale $k$-scheme. If $(c_v)\in C(\Ak)^{\Br}$,
there is a $c\in C(k)$ such that $c_v=c$ at every noncomplex
place.
}
\pf{
Write $C=\coprod_i\Spec K_i$. For each $i$ let $M_i$ be the set
of noncomplex places of $K_i$ selected by the $c_v$ on this
summand. Each selected place $w$ has $K_{i,w}=k_v$. If $M_i$
contains $w$ and omits a noncomplex $w'$, take a class in
$\Br K_i$ with invariant $1/2$ at $w,w'$ and zero elsewhere by
Brauer--Hasse--Noether. Extended by zero to $C$, it contradicts
orthogonality. Thus a nonempty $M_i$ contains all noncomplex
places. At a finite place completely split in $K_i$ only one
place above it can be selected, whence $K_i=k$. This summand
accounts for all the noncomplex places.
}

\pf{[Proof of Theorem~\ref{th:universal}]
Let $\bar f:\ol{\mathcal W}\to\bar\X$ be the connected
finite \'etale cover corresponding to $1\subseteq\Pi$.
It is defined over some finite extension $L/k$, by descent of
finite presentation on an \'etale atlas and its relation.
Compose this cover over $\X_L$ with $\X_L\to\X$ and take the
torsor $p:\mathcal Y\to\X$ of orderings of the resulting
cover of degree $d$. Its group is the constant group
$\mathfrak S_d$. Over $\kb$ the cover to be ordered is a
disjoint union of universal covers. Hence $\Pi$ acts faithfully
on its geometric fibre and freely on the orderings. Thus every geometric connected component of
every twist $\mathcal Y_P$ of $p$ is a universal cover of $\bar\X$.

Let $x\in D_p(\X)$ and lift it to $y\in \mathcal Y_P(\Ak)^{\Br}$.
Let $C$ be the finite \'etale $k$-scheme corresponding to the
$\Gal(\kb/k)$-set $\pi_0(\ol{\mathcal Y_P})$. The decomposition
into geometric components descends to a morphism
$q:\mathcal Y_P\ra C$. Since $q(y)\in C(\Ak)^{\Br}$,
Lemma~\ref{lem:finite-components} gives $c\in C(k)$ such that
$q(y_v)=c$ for every noncomplex $v$. Form the Cartesian square
\eqn{
 \xymatrix{
 \mathcal W\ar[r]\ar[d]&\mathcal Y_P\ar[d]^q\\
 \Spec k\ar[r]_c&C.
 }
}
For $v$ complex we may replace $y_v$ by any lift of $x_v$
to $\mathcal W(k_v)$, since $\mathcal W\ra\X$ is surjective
and $\Br\C=0$. As every element of $\Br\mathcal W$ extends
by zero to $\mathcal Y_P$, we obtain
\eqn{
 \X(\Ak)^{\EB}\subseteq D_p(\X)\subseteq
              \bigcup_f f\bigl(\mathcal W(\Ak)^{\Br}\bigr).
}

Conversely, let $f:\mathcal W\ra\X$ be any such form.
Since $\ol{\mathcal W}$ is connected and simply connected,
every finite \'etale torsor on $\mathcal W$ comes from $k$.
Indeed, after base change to $\kb$ the torsor is constant and
so are its descent isomorphisms. Twisting by the corresponding
$k$-torsor, we obtain a section. Thus by functoriality
\eqn{
 f\bigl(\mathcal W(\Ak)^{\Br}\bigr)
 =f\bigl(\mathcal W(\Ak)^{\EB}\bigr)\subseteq\X(\Ak)^{\EB}.
}
This gives~\eqref{eq:univ-bm} and $\X(\Ak)^{\EB}=D_p(\X)$.

For~\eqref{eq:univ-rat}, let $x\in\X(k)$ and take
$P=x^*\mathcal Y$. A lift to $\mathcal Y_P(k)$ gives a point
of $C(k)$, hence lies on a geometric component defined over $k$.
On each $K_{T'}(\X)$ only $P$ in $I_{T'}(\mathfrak S_d)$ can
occur. Thus the union of the images of the rational closures
on these components is closed by Lemma~\ref{lem:finite-closed}
and contains $\X(k)$. Conversely, for any form $f$ we have
$f(\rescl{\mathcal W(k)})\subseteq\rescl{\X(k)}$ by continuity.

Finally, given one such $f$, the deck group of $\bar f$ acts
simply transitively on its geometric fibres. Conjugation by the
descent isomorphisms of $\bar f$ descends this group and its
action to $k$, so $f$ is a torsor. Every twist is again a form
of the universal cover. Thus $D_f(\X)\subseteq \X(\Ak)^{\EB}$ by the
argument above, and the reverse inclusion holds by definition.
}

\subsection{Rationally connected Deligne--Mumford stacks}\label{sec:rc}

Let $k$ be a field of characteristic zero.

\lemm{\label{lem:generic-dm}
Let $\X$ be a smooth proper algebraic stack over $k$. Then
$\X$ is Deligne--Mumford if and only if the stabilizer at
each geometric generic point of $\X$ is affine.
}
\pf{
The diagonal of a proper Deligne--Mumford stack is finite.
Conversely, we may assume $k$ algebraically closed. The generic
stabilizers are proper and affine, hence finite. By Cartier's
theorem and \cite[0DSN]{sp} it suffices to show that every
stabilizer is zero dimensional.

Otherwise take a smooth chart $U\to\X$ with $U$ an integral
scheme and $u\in U(k)$ such that the stabilizer $G$ of the
image $x$ of $u$ has positive dimension. Let $d$ be the order
of the stabilizer in $\X$ of the image of a geometric generic
point of $U$. Since $G^\circ$ is an abelian variety, we may take
$g\in G^\circ(k)$ of prime order $\ell$ with $\ell\nmid d$.
Put $R=\widehat{\cO}_{U,u}$ with maximal ideal $\mathfrak m$,
$R_i=R/\mathfrak m^{i+1}$, and denote by $x_i$ the object
over $R_i$ induced by $U\to\X$.

We lift $g=g_0$ successively to $g_i\in\Aut(x_i)$ with
$g_i^\ell=1$. Put $J=\ker(R_{i+1}\to R_i)$. The isomorphism
classes of lifts of $x_i$ to $R_{i+1}$ with a fixed
identification of the reduction with $x_i$ form a torsor
under $T_x\X\otimes_k J$ by \cite[0DQW, 06JI]{sp}. Changing the
identification by $g_i$ acts on this torsor with linear part
given by $g$ on the space $T_x\X$ of first order deformations
of $x$, since $\mathfrak m J=0$.

We recall why the action of $G$ on $T_x\X$ is algebraic.
Let $s,t:U\times_\X U\to U$ be the source and target.
For an arrow $b\in G$ we have
\eqn{
 T_x\X=T_uU/dt(\ker ds_{1_u}),\qquad
 b\cdot[ds_b(v)]=[dt_b(v)]\quad(v\in T_b(U\times_\X U)).
}
This follows by lifting a first order deformation along $s$
and changing the identification by $b$. As $ds$ is surjective,
the formula gives a morphism $G\to\GL(T_x\X)$.
It is trivial on $G^\circ$ by properness. Thus $g_i$ acts by a
translation killed by $\ell$, hence trivially. In particular
it fixes the class of $x_{i+1}$, so $g_i$ lifts to an
automorphism $h$ of $x_{i+1}$. We have
\eqn{
 h^\ell\in\ker\bigl(\Aut(x_{i+1})\to\Aut(x_i)\bigr)
             =\operatorname{Lie}(G)\otimes_k J .
}
Writing $a=h^\ell$ in this vector group, we have
$hah^{-1}=a$. Thus $g_{i+1}=(-a/\ell)h$ is the required lift.

Let $I$ be the pullback of the inertia of $\X$ to $\Spec R$.
Choose an affine \'etale chart of $I$ with a $k$-point above
$g$. By formal \'etaleness the $g_i$ lift compatibly to this
chart, hence give $\wt g\in I(R)$ by completeness. Since $I$
is separated, $\wt g^\ell=1$ by reduction modulo all powers of
$\mathfrak m$. The ring $R$ is a domain and its generic point
maps to the generic point of $U$. Thus $\wt g$ is generically
trivial since $\ell\nmid d$. By separatedness $g=1$, a
contradiction.
}

\rk{\label{rk:generic-dm}
Thus in Conjecture~\ref{conj:stackct} the Deligne--Mumford
hypothesis is equivalent to the assumption of generically
affine stabilizers in \cite[Situation~B.1]{lllz26descent}.
For these stacks and their finite \'etale covers we have
$\Br=\Br_\tor$ by \cite[Theorem~B.12]{lllz26descent}.
}

For an abelian variety $A$ of positive dimension, $BA$ is a
smooth proper algebraic stack. Indeed its diagonal is proper
and $\Spec k\to BA$ is a smooth proper surjection. The trivial
torsor gives a dominant map $\Spec\kb\to B\bar A\times B\bar A$
as for a finite group.
However, $BA$ admits no faithful vector bundle, since every
homomorphism $A\to\GL_r$ is trivial. In particular the construction
of the scheme in Theorem~\ref{th:scheme-reduction} does not
apply to $BA$. Its generic stabilizer is $A$, so the
torsion theorem \cite[Theorem~B.12]{lllz26descent} does
not apply either (Example~\ref{eg:artin-ct}).

Let $\X$ be a smooth proper Deligne--Mumford stack over $k$.
Put $K=\kb$ and $\mathcal V=\X_K$. In the criteria below we
assume $\mathcal V$ connected, hence integral by smoothness.
For $T,F$ as in Definition~\ref{def:stackrc}
write $e=(F_0,F_1)$. All finite \'etale covers are understood
to be representable.

\subsubsection{Rational curves}

\prop{\label{pr:veryfree}
If $\dim\mathcal V>0$, Definition~\ref{def:stackrc} is equivalent
to the existence of a morphism $f:\PP^1_K\to\mathcal V$ with
$f^*T_{\mathcal V}$ ample.
}
\pf{
Suppose first that $\mathcal V$ is rationally connected.
By generic smoothness applied in an \'etale chart of $\mathcal V^2$,
we may take $t\in T(K)$ such that $de_t$ is surjective. Writing
$f=F|_{\PP^1\times\{t\}}$, the differential factors through
\eqn{
 H^0(\PP^1,f^*T_{\mathcal V})\longrightarrow
 (f^*T_{\mathcal V})_0\oplus(f^*T_{\mathcal V})_1 .
}
Every line summand in the splitting on $\PP^1$ must have degree at
least one, since otherwise its sections cannot prescribe two values.

Conversely, consider evaluation at $0,1$ on the stack of maps from
$\PP^1_K$ to $\mathcal V$. This stack is algebraic and locally of
finite type by the Hom-stack theorem \cite[Theorem~1.1]{olsson06},
since the source is proper and flat with the identity as a finite
flat scheme cover, and the target is separated with finite diagonal.
For a square-zero extension with prescribed lifts at the two marks,
local lifts exist by smoothness. Their differences are sections of
the pulled-back tangent bundle vanishing at the marks, tensored
with the square-zero ideal. The obstruction to gluing at $f$ thus
lies, for a small extension, in the tensor product of the ideal with
\eqn{
 H^1\bigl(\PP^1,f^*T_{\mathcal V}\otimes
                    \cO_{\PP^1}(-[0]-[1])\bigr)=0.
}
The vanishing follows from the positive degrees of all summands.
Evaluation is smooth at $f$. A smooth scheme chart through $f$,
shrunk to a smooth integral open on which evaluation is smooth,
gives the required family, since its image contains a nonempty open.
}

\subsubsection{Finite covers}

\prop{\label{pr:rc-cover}
Let $q:\mathcal W\to\mathcal V$ be a connected representable finite
\'etale cover. Then $\mathcal W$ is rationally connected if and only
if $\mathcal V$ is.
}
\pf{
If $\mathcal W$ is rationally connected, we compose the family
in Definition~\ref{def:stackrc} with $q$. Conversely, let
$F:\PP^1_K\times T\ra\mathcal V$ be as in that definition.
We have a Cartesian diagram
\eqn{
 \xymatrix{
 \PP^1_K\times T'\ar[r]^-{\widetilde F}\ar[d]&
 \mathcal W\ar[d]^q\\
 \PP^1_K\times T\ar[r]^-F&\mathcal V
 }
}
for some finite \'etale $T'\to T$. Indeed
$\pi_1^{\et}(\PP^1_K\times T)\simeq\pi_1^{\et}(T)$ by
\cite[Expos\'e~X, Corollaire~1.4]{sga1}. On each connected
component of $T'$ the composite of
$(\widetilde F_0,\widetilde F_1)$ with $q^2$ is dominant.
Since $q^2$ is finite and $\mathcal W^2$ is integral, the
evaluation itself is dominant on that component.
}

\cor{\label{cor:rc-quotient}
For $Z$ and $G$ as in Theorem~\ref{th:nonabelian-quotient}, geometric rational
connectedness of $[Z/G]$ is equivalent to that of $Z$. The same
equivalence holds for $[Z^n/\mathfrak S_n]$ and $Z$ for every $n\ge1$.
}
\pf{
Apply Proposition~\ref{pr:rc-cover} to the geometric atlas. For
products take the product of the parameter spaces with the same
source line, and conversely compose with a projection.
}

In particular, if $Z$ is geometrically rationally connected
over a number field $k$, then $\mathrm{CT}(Z_P/k)$ for every
twist $Z_P$ of the atlas $Z\to[Z/G]$ implies
Conjecture~\ref{conj:stackct} for $[Z/G]$ by
Proposition~\ref{pr:tw} below. Rational connectedness of the coarse space alone does
not imply rational connectedness of the stack.
For an elliptic curve $E/K$ the coarse space of $[E/\{\pm1\}]$
is $\PP^1_K$, whereas $E$ admits no nonconstant morphism from
$\PP^1_K$.

\subsubsection{Finiteness of the fundamental group}

\thm{\label{th:rc-pi}
If $\X$ is geometrically rationally connected, then
$\pi_1^{\et}(\mathcal V)$ is finite. Its order divides the
degree of every generically finite multisection of the
two-point evaluation.
}
\pf{
Take an integral scheme $S$ over $T$ such that the composite
\eqn{
                 S\longrightarrow T\xrightarrow{e}\mathcal V^2
}
is finite \'etale of degree $b$ over a dense open $U$. We
replace $S$ by the inverse image of $U$. To construct such
an $S$, take a dominant \'etale chart of $\mathcal V^2$ by
an integral scheme,
then a closed point of the generic fibre of the base change of $e$
to the chart. Its closure gives a generically finite separable map
to the chart. Shrinking the target gives the assertion, since the
chart itself is representable and generically finite.
Here the degree over the stack includes the contribution
of the generic stabilizers.

Let $\mathcal W\to\mathcal V$ be a connected finite \'etale Galois
cover with group $H$. Its pullbacks along $F_0$ and $F_1$ on $S$
are isomorphic as $H$-torsors by the projective-line argument of
Proposition~\ref{pr:rc-cover}. Denote either by $P$. Then
\eqn{
 S\times_{\mathcal V^2}\mathcal W^2
       \simeq P\times_S P\simeq P\times H .
}
As $\mathcal W^2$ is integral, the inverse image $U'$ of $U$
in $\mathcal W^2$ is connected. The action of $H$ on the
second factor of $\mathcal W^2$ permutes the summands
$P\times\{h\}$ simply transitively, covering automorphisms
of $U'$. Hence their degrees over $U'$ are equal and
\eqn{
                 b=|H|\deg(P\times\{1\}\to U').
}
Every finite quotient of the geometric fundamental group arises in
this way. A profinite group with bounded finite quotient orders is
finite, as the kernel of a quotient of maximal order must be trivial.
}

We return to a number field $k$.

\cor{\label{cor:rc-reduction}
Conjecture~\ref{conj:stackct} over $k$ is equivalent to
\eqn{
                 \rescl{\mathcal W(k)}=\mathcal W(\Ak)^{\Br}
}
for the geometrically simply connected stacks $\mathcal W$ in
that conjecture.
}
\pf{
By Theorem~\ref{th:rc-pi} we may apply Theorem~\ref{th:universal}.
If $\bar\X$ is simply connected, the only form of its universal
cover is $\id_\X$ up to isomorphism. Thus
$\X(\Ak)^{\EB}=\X(\Ak)^{\Br}$. Conversely, each $\mathcal W$
in Theorem~\ref{th:universal} is geometrically rationally
connected by Proposition~\ref{pr:rc-cover}. By hypothesis,
\eqn{
 \rescl{\X(k)}
 =\bigcup_f f\bigl(\rescl{\mathcal W(k)}\bigr)
 =\bigcup_f f\bigl(\mathcal W(\Ak)^{\Br}\bigr)
 =\X(\Ak)^{\EB}.
}
}

\eg{[A nonneutral root gerbe]\label{eg:rc-gerbe}
Let $m>1$ and let $\mathcal G$ be the gerbe of $m$th roots of
$\cO_{\PP^1_K}(1)$. An object over $h:B\to\PP^1_K$ consists of a
line bundle $L$ on $B$ and an isomorphism
$L^{\otimes m}\simeq h^*\cO(1)$. Its stabilizer is $\mu_m$.
The gerbe over $\PP^1_K$ is nonneutral by degree.

Put $T=\{(a,b)\in\A_K^2:a\ne b\}$. The family
\eqn{
 ([u:v],a,b)\longmapsto
       [a v^m+(b-a)u^m:v^m]
}
has no base points. It pulls $\cO(1)$ back to
$\operatorname{pr}_1^*\cO(m)$, so $\operatorname{pr}_1^*\cO(1)$
lifts the entire family to $\mathcal G$. The evaluations at $u/v=0,1$
give $a,b$ on the coarse space. They dominate $\mathcal G^2$ since
a gerbe has the same underlying topological space as its base.

There is no finite \'etale surjection from a scheme to $\mathcal G$.
Indeed $\mathcal G=[(\A_K^2\setminus\{0\})/\Gm]$ with scalar
action of weight $m$, as one sees by taking frames of the dual root.
The atlas is simply connected by purity and simple connectedness of
affine space in characteristic zero. A finite \'etale cover becomes
constant there. Its descent permutation on
$\Gm\times(\A_K^2\setminus\{0\})$ is constant by connectedness
and is the identity at $1$. Hence every such cover is a disjoint
union of copies of $\mathcal G$.
}

\subsection{Weighted projective stacks and curves}\label{sec:weighted}

\subsubsection{Forms of weighted projective stacks}
Let $a_0,\ldots,a_r$ be positive integers, $r\ge1$. Put
\eqn{
 \mathcal P=\mathcal P(a_0,\ldots,a_r)
       =[(\A^{r+1}_k\setminus\{0\})/\Gm],\qquad
 \lambda\cdot(x_i)_i=(\lambda^{a_i}x_i)_i .
}
We allow the weights
to have a common divisor. We have $\pi_1^{\et}(\bar{\mathcal P})=1$
by Example~\ref{eg:rc-gerbe} and its proof. Moreover
$\mathcal P$ is geometrically rationally connected. Indeed, take
two points $z,w$ of the atlas over $K=\kb$. The forms
\eqn{
      z_i v^{a_i}+(w_i-z_i)u^{a_i}\quad(0\le i\le r)
}
on $\PP^1_K$ have no common zero for $(z,w)$ in a nonempty
open of the product of the atlases. Evaluation at $u/v=0,1$
gives the required family.

\thm{\label{th:weighted}
Suppose $\X$ is as in Theorem~\ref{th:universal} and its geometric
universal cover is a weighted projective stack of positive dimension.
Then
\eqn{
     \rescl{\X(k)}=\X(\Ak)^{\EB}
       =\bigcup_{f:\mathcal W\to\X}f\bigl(\mathcal W(\Ak)\bigr),
}
where $f$ runs through the forms in Theorem~\ref{th:universal}.
Every $\mathcal W$ contributing a nonempty image is a split
weighted projective stack over $k$.
}

\lemm{\label{lem:weighted-split}
Let $\mathcal W/k$ be a form of $\mathcal P(a_0,\ldots,a_r)$.
If $\mathcal W(k_v)\ne\varnothing$ for every $v$, then
$\mathcal W\simeq\mathcal P(a_0,\ldots,a_r)$ over $k$.
}
\pf{
We first descend $\cO(1)$ to $\mathcal W$. Since the complement
of the atlas in affine space has codimension at least two,
the atlas has trivial Picard group and only constant units.
It follows by linearization that
$\Pic\bar{\mathcal W}=\Hom(\Gm,\Gm)=\Z$. Of the two generators
only $\cO(1)$ has a positive power with a nonzero section.
In particular its class is Galois invariant. Consider the exact
sequence
\eqn{
 0\longrightarrow\Pic\mathcal W\longrightarrow
 (\Pic\bar{\mathcal W})^{\Gal(\kb/k)}
 \xrightarrow{\partial}\Br k\longrightarrow\Br\mathcal W
}
given by Hochschild--Serre. At every place $v$ the last map
over $k_v$ has a retraction given by a local point. Hence
$\partial=0$ by Brauer--Hasse--Noether. Let $L$ be the descent
of $\cO(1)$.

Put
\eqn{
 R=\bigoplus_{n\ge0}H^0(\mathcal W,L^{\otimes n}),\qquad I=R_{>0}.
}
By flat base change $R\otimes_k\kb$ is the graded polynomial
ring of weights $a_i$, since functions on the punctured affine
space extend across the origin. Lift a homogeneous basis of
$I/I^2$ to sections $s_i$ of degrees $a_i$. They generate $R$ by
induction on degree, and there are no relations by comparison of
the dimensions in each degree. Over $\kb$ the $s_i$ thus differ
from the original coordinates by a graded polynomial automorphism.
It preserves the origin and commutes with $\Gm$. Hence the $s_i$
have no common zero and the morphism given by $(L,(s_i))$ to
$\mathcal P(a_0,\ldots,a_r)$ becomes an isomorphism over $\kb$.
It is therefore an isomorphism over $k$.
}

\lemm{\label{lem:weighted-density}
For $\mathcal P=\mathcal P(a_0,\ldots,a_r)$ over $k$ we have
$\rescl{\mathcal P(k)}=\mathcal P(\Ak)$.
}
\pf{
This follows from Wang \cite[Proposition~2.1]{wang26positive}
applied to $\A^{r+1}\setminus\{0\}$, since an adelic object
lifts to this open and the weighted homotheties act trivially
on isomorphism classes in $\mathcal P$. We give a direct proof.
Let $S$ be a finite set of places containing all infinite places.
It suffices to approximate at $S$ and require integrality outside $S$ for
the quotient model. At each $v\in S$ choose a vector
$z_v$ representing the prescribed object, using $H^1(k_v,\Gm)=1$.
By continuity choose a product of open coordinate neighbourhoods
of $z_v$ mapping into the given neighbourhood. At infinity we may
perturb $z_v$ inside this product so that $z_{0,v}\ne0$.

At the finite places of $S$ shrink the coordinate neighbourhoods
to balls. For each coordinate the elements of $k$ in the prescribed
balls and integral outside $S$ form a coset of a fractional ideal
by the Chinese remainder theorem. Its image in
$k_\infty=\prod_{v\mid\infty} k_v$ is a translate of a full lattice.
Thus we may choose a nonzero $b$ in the first coset with
\eqn{
             b=T^{a_0}z_{0,v}+O(1)\qquad(v\mid\infty)
}
for a sufficiently large real $T$, with the errors bounded
independently of $T$. Fix $T$ and $b$ so that $T^{-a_0}b$ lies
in each first coordinate neighbourhood at infinity.

Choose an integer $q>1$ sufficiently close to $1$ at the finite
places of $S$ that multiplication by $q$ preserves the first balls.
Take $x_0=q^N b$. Outside $S$ the primes dividing $x_0$ belong
to the fixed finite set of primes dividing $qb$. For the second
coordinate impose also $x_1\equiv1$ at these primes, modulo their
maximal ideals. This still gives a translate of a full lattice.
Put $T_N=Tq^{N/a_0}$. For every $i\ge1$ choose $x_i$ in its
prescribed coset with
\eqn{
             x_i=T_N^{a_i}z_{i,v}+O(1)\qquad(v\mid\infty),
}
uniformly in $N$. For large $N$ the vector scaled by $T_N^{-1}$
under the weighted action satisfies the archimedean conditions,
since $T_N^{-a_0}x_0=T^{-a_0}b$. The original vector satisfies
the finite conditions and is primitive at every place outside $S$.
Thus it gives the required rational object.
}

\pf{[Proof of Theorem~\ref{th:weighted}]
Each form with an adelic point is split by
Lemma~\ref{lem:weighted-split}. Its rational objects are dense
in its adelic space by Lemma~\ref{lem:weighted-density}, so the
entire space is Brauer-orthogonal by Lemma~\ref{lem:finite-closed}
applied to the identity and reciprocity. Now use
Theorem~\ref{th:universal}.
}

For example the gerbe of $m$th roots of $\cO_{\PP^1_k}(1)$ is
$\mathcal P(m,m)$. Its rational objects are dense in the full
restricted adelic space, although even geometrically it admits
no finite \'etale scheme cover.

\subsubsection{Deligne--Mumford curves}
Let $\mathcal V$ be a smooth proper connected Deligne--Mumford
curve over $K=\kb$. Let $H$ be the schematic closure of its
generic inertia in the inertia of $\mathcal V$. It is finite
and unramified. On an \'etale curve chart its algebra is
torsion-free by schematic closure, hence flat. Thus $H$ is
finite \'etale. The group laws extend from the generic point
by flatness, and transport of objects preserves $H$.

Write $\mathcal V\to\mathcal R$ for the rigidification by
$H$. For an \'etale presentation $R\rightrightarrows V$ of
$\mathcal V$ we take $(R/H)\rightrightarrows V$, where $H$
acts by composition at the source. Invariance under transport
makes composition well defined. The arrow space remains
\'etale over the object space and finite over its square.
Thus $\mathcal R$ is a smooth separated Deligne--Mumford curve
with trivial generic stabilizer. The map is a finite gerbe,
since objects and arrows lift locally with ambiguity $H$ on
arrows. Since it induces a homeomorphism on underlying spaces after
every base change, $\mathcal R$ is proper.

\prop{\label{pr:rc-curves}
Let $C$ be the coarse curve of $\mathcal V$ and
$m_1,\ldots,m_s>1$ the orders of the nontrivial stabilizers
on $\mathcal R$. Then $\mathcal V$ is rationally connected
if and only if
\eqn{
              2g(C)-2+\sum_{i=1}^s(1-1/m_i)<0 .
}
}
\pf{
It suffices to treat $\mathcal R$. Indeed rational
connectedness descends by composition. Conversely, given
a nonconstant map $\PP^1_K\to\mathcal R$, the pullback
gerbe has constant band since $\PP^1_K$ is simply connected.
If $A$ is its geometric group, the obstruction to a
band-preserving equivalence with $BA_{\PP^1}$ belongs to
$H^2(\PP^1_K,Z(A))$ as in the proof of
Theorem~\ref{th:finite-gerbes}. Precomposition with a
power map of degree divisible by the exponent of $Z(A)$
kills this group by Kummer. Thus we obtain a nonconstant
map to $\mathcal V$. Precomposition by $\PGL_2$ gives a
dominant two-point evaluation.

Suppose now that $\mathcal V=\mathcal R$.
Write $\pi:\mathcal V\to C$ and let $p_i$ be the marked points.
At each such point the stabilizer acts faithfully on a local
parameter, since a finite-order automorphism with trivial linear
part is trivial in characteristic zero and the generic stabilizer
is trivial. The cyclic chart $t=u^{m_i}$ gives
$\pi^*p_i=m_i\mathcal D_i$ for the reduced divisor upstairs and
\eqn{
 K_{\mathcal V}=\pi^*K_C+\sum_i(m_i-1)\mathcal D_i .
}
The divisors $\mathcal D_i$ give a map to the iterated root stack of
$(C,p_i,m_i)$, which is an isomorphism by these charts and the
isomorphism away from the marks. A nonconstant member $f$ of a
two-point family has nonzero differential
$\cO(2)\to f^*T_{\mathcal V}$. Hence $\deg f^*K_{\mathcal V}<0$.
Dividing by $\deg(\pi f)$ gives the stated inequality.

Conversely, we have $C\simeq\PP^1_K$ and $s\le3$.
We construct a nonconstant morphism from $\PP^1_K$ to $\mathcal V$.
A nonconstant map to $C$ lifts if the multiplicities over each $p_i$
are divisible by $m_i$, by taking the corresponding roots of the
pulled-back divisors. For at most two marks move them into
$\{0,\infty\}$ and use a power map of exponent divisible by all
orders. For three marks, ordering the $m_i$ and using
$\sum_i1/m_i>1$ gives precisely
\eqn{
 (2,2,r)\ (r\ge2),\qquad (2,3,3),\qquad (2,3,4),\qquad (2,3,5).
}
Use the quotients of $\PP^1$ by the dihedral group of order $2r$
and the rotation groups of the tetrahedron, cube and icosahedron,
respectively. For the dihedral case the function $z^r+z^{-r}$
has the indicated indices. In the other cases the three orbits
are the edge midpoints, face centres and vertices on the sphere,
with stabilizer orders given by the rotations about their axes.
These actions are defined over the algebraic numbers and hence
over $K$. Move the three branch values to the prescribed marks.
}

In particular a single stacky point on $\PP^1$ is allowed at every
order, whereas four points of order two give equality in the
numerical bound and are excluded.

\cor{\label{cor:all-curves}
Conjecture~\ref{conj:stackct} holds in dimension one, with arbitrary
generic stabilizer.
}

Bhargava and Poonen \cite[Theorems~1 and~5]{bhargavapoonencurves}
study the integral local-global principle for stacky curves.
For curves with trivial generic stabilizer,
Corollary~\ref{cor:all-curves} already follows from Santens
\cite[\S3.1 and Theorem~1.1(1)]{santenscurves}. Indeed
Proposition~\ref{pr:rc-curves} gives genus less than one in his
notation. Santens proves density in the set cut out by a single
finite torsor, which contains $\X(\Ak)^{\EB}$ by definition. Now apply
\eqref{eq:res-in-D}. His definition requires a dense open
subscheme.

Behrend and Noohi \cite[Theorem~1.1]{behrendnoohicurves}
classify simply connected analytic Deligne--Mumford curves.
For proper rationally connected curves over $K=\kb$ we give
an algebraic proof which also determines the generic stabilizer.

\prop{\label{pr:sc-curve}
Let $\mathcal C/K$ be a smooth proper connected Deligne--Mumford
curve. If $\mathcal C$ is rationally connected and
$\pi_1^{\et}(\mathcal C)=1$, then
$\mathcal C\simeq\mathcal P(ma,mb)$ for some $m,a,b\ge1$ with
$\gcd(a,b)=1$. Its generic stabilizer is $\mu_m$.
}
\pf{
Let $\mathcal C\to\mathcal R$ be the rigidification by $H$
constructed before Proposition~\ref{pr:rc-curves}.
Since $\mathcal C$ is simply connected, $H$ is constant. Inertia
acts on it by conjugation and acts trivially on a constant sheaf.
Thus $H$ is central at every point and in particular abelian.
The curve $\mathcal R$ is rationally connected by composition,
and is simply connected since a connected finite \'etale cover
remains connected on pullback.

By Proposition~\ref{pr:rc-curves} the coarse curve is $\PP^1$
with at most three marks. In the three-mark case the group action
in that proof presents $\mathcal R$ as $[\PP^1/G]$ by the root
description, giving a nontrivial connected finite \'etale cover.
Hence there are at most two marks. Put them at $0,\infty$, allowing
orders $a,b$ equal to one for absent marks. If $d=\gcd(a,b)>1$,
the line bundle associated with
\eqn{
          (a/d)\mathcal D_0-(b/d)\mathcal D_\infty
}
has trivial $d$th power and is nontrivial by its character at $0$.
Its Kummer torsor contradicts simple connectedness. Thus $a,b$ are
coprime. The coarse map $[x:y]\mapsto[y^a:x^b]$ on $\mathcal P(a,b)$
has stabilizers $\mu_a,\mu_b$ over $0,\infty$, respectively, and trivial generic
stabilizer, so the same root description gives
$\mathcal R\simeq\mathcal P(a,b)$.

Write $U=\A^2_K\setminus\{0\}$. The gerbe is neutral over the
atlas $U$, since $H^2_{\et}(U,H)=0$ by purity at the origin and
homotopy invariance on $\A^2_K$. Here we use the classification
of gerbes banded by an abelian sheaf by its second cohomology
group \cite[IV, 3.1.1 and 3.4.2]{giraud71}. Choose a lift $U\to\mathcal C$. It is a smooth atlas,
as is seen by trivializing the gerbe over $U$. Its arrows form
an $H$-torsor
\eqn{
 U\times_{\mathcal C}U\longrightarrow
 U\times_{\mathcal R}U=U\times\Gm .
}
This torsor is pulled back from an $H$-torsor $E\to\Gm$. Indeed
$H$ is a product of groups of roots of unity, the Picard group
of $U\times\Gm$ vanishes, and all its units come from $\Gm$.
Apply the Kummer sequence to each factor.

We claim that composition of arrows induces a group law on $E$
for which $E\to\Gm$ is a homomorphism. Fix lifts
$e,e'$ of $t,t'$ and consider the composite
\eqn{
             u\xrightarrow{e}t\cdot u
                    \xrightarrow{e'}(t't)\cdot u .
}
Its parameter in $E$ belongs to the finite fibre over $t't$,
hence is independent of $u$ by connectedness of $U$. By
reducedness this equality holds as an equality of morphisms.
Restricting to a fixed $u\in U(K)$ gives the multiplication
morphism. The same applies to identities
and inverses. Thus $E$ is an algebraic group, and
$\mathcal C=[U/E]$ with action through $E\to\Gm$.

If $E$ were disconnected, $[U/E^\circ]\to[U/E]$ would be a
nontrivial connected finite \'etale cover. Thus $E$ is connected.
A connected finite \'etale cover of $\Gm$ over $K$ is a power
map. Indeed on compactifying, Riemann--Hurwitz forces genus zero
and a single point above each of $0,\infty$. Taking the identity
to $1$ gives $t\mapsto t^m$, where $m=|H|$. This identification
respects multiplication since the discrepancy takes values in
$\mu_m$ on a connected product and is trivial at the identity.
The induced weights on $U$ are $ma,mb$, as asserted.
}

\pf{[Proof of Corollary~\ref{cor:all-curves}]
Theorem~\ref{th:rc-pi} gives a finite geometric universal cover.
It is rationally connected by Proposition~\ref{pr:rc-cover}.
Apply Proposition~\ref{pr:sc-curve} and Theorem~\ref{th:weighted}.
}

\subsubsection{Products and Weil restriction}

For a finite extension $l/k$ we denote Weil restriction by
$\Res_{l/k}$. For an $l$-stack $\mathcal P$ and a $k$-scheme
$T$ we have $(\Res_{l/k}\mathcal P)(T)=\mathcal P(T\times_k l)$.

\cor{\label{cor:weighted-products}
Suppose the geometric universal cover in Theorem~\ref{th:universal}
is a product of positive-dimensional weighted projective stacks.
Then $\rescl{\X(k)}=\X(\Ak)^{\EB}$. Each form of the cover having adelic
points is a product of Weil restrictions of split weighted projective
stacks from finite extensions of $k$.
}
\pf{
Write $\bar{\mathcal W}=\prod_{j\in J}\mathcal P_j$ and suppose
$\mathcal W(\Ak)\ne\varnothing$. The complement of the product of
the punctured affine spaces in affine space has codimension at
least two. As in Lemma~\ref{lem:weighted-split}, the geometric
Picard group is freely generated by the pullbacks $L_j$ of the
positive generators. The cone spanned by classes having nonzero
sections is the positive orthant, by the multidegrees of the
coordinates. Thus Galois permutes its primitive ray generators $L_j$.

Choose a set $J_0$ of orbit representatives. For $j\in J_0$ let
$k_j$ be the fixed field of its stabilizer. Since $\mathcal W$
has points at all completions of $k_j$, the exact sequence in the proof of
Lemma~\ref{lem:weighted-split} over $k_j$ gives a descent of
$L_j$. The section ring of $L_j$ over $\kb$ is the polynomial
ring of the $j$th factor, since all
other factors have only constant global functions. Choosing generators
over $k_j$ as before gives a map from $\mathcal W_{k_j}$ to the
split stack with these weights, geometrically the $j$th projection
up to an isomorphism of the target. By adjunction these maps give
\eqn{
 \mathcal W\longrightarrow
       \prod_{j\in J_0}\Res_{k_j/k}\mathcal P_{j,k_j},
}
where $\mathcal P_{j,k_j}$ denotes the split model. Over $\kb$
the conjugate maps give each projection once, up to isomorphism,
so this is an isomorphism. For a finite extension $l/k$, the local
points of a Weil restriction are the product over $w\mid v$ of the
$l_w$-points, with the product topology by restriction of scalars
on smooth charts. The same identification holds for integral
objects outside the ramified places. Thus
Lemma~\ref{lem:weighted-density} over each $k_j$ gives restricted
density on $\mathcal W$. Apply Theorem~\ref{th:universal}.
}

As an application we obtain Conjecture~\ref{conj:stackct} for
$[\mathcal C^n/\mathfrak S_n]$ for every smooth proper
geometrically rationally connected Deligne--Mumford curve
$\mathcal C/k$ and every $n\ge1$. Indeed the quotient
is geometrically rationally connected by Proposition~\ref{pr:rc-cover}.
Over $\kb$ the product of the universal covers of the factors
maps by a finite \'etale cover to this quotient. It is simply connected by the
same atlas argument, using purity for the product of punctured
affine spaces.

\subsubsection{Families of stacky curves}\label{sec:stacky-sources}

We return to Definition~\ref{def:stackrc}. Here we allow
smooth proper connected Deligne--Mumford curves $\mathcal C$
with arbitrary generic stabilizer, of order $h$. With $C$
and $m_i$ as in Proposition~\ref{pr:rc-curves} we have
\eqn{
       h\deg K_{\mathcal C}=2g(C)-2+\sum_i(1-1/m_i).
}
Indeed the canonical bundle is pulled back from the
rigidification, and pullback of a divisor divides its stack
degree by $h$. In particular the degree is negative if
$C=\PP^1$ and the rigidification has at most two stacky points.

\prop{\label{pr:stacky-sources}
Let $\X$ be a smooth proper Deligne--Mumford stack over
a field $k$ of characteristic zero. Then $\X$ is geometrically rationally
connected if and only if there exist a smooth integral scheme
$T$ of finite type over $\kb$, a smooth proper family of
geometrically connected Deligne--Mumford curves $\mathcal C\to T$
with two disjoint sections $s_0,s_1$ and a morphism
$F:\mathcal C\to\bar\X$ such that
\eqn{
 \deg K_{\mathcal C_{\bar t}}<0\quad(\bar t\to T),\qquad
      (Fs_0,Fs_1):T\longrightarrow\bar\X\times_{\kb}\bar\X
                     \quad\text{is dominant}.
}
We may require $F$ to be representable.
}
\pf{
For one implication take $\mathcal C=\PP^1\times T$ with the
constant sections $0,1$. Conversely let $\bar\eta$ be a geometric
generic point of $T$. By the proof of Proposition~\ref{pr:rc-curves}
there is a nonconstant morphism
\eqn{
                   g:\PP^1_{\bar\eta}\longrightarrow
                                     \mathcal C_{\bar\eta}.
}
Its composite with the coarse map is surjective. Choose
preimages of $s_0(\bar\eta)$ and $s_1(\bar\eta)$ and change
coordinates on the line so that these preimages are $0,1$.

By finite presentation $g$ and the identifications at $0,1$
descend to a finite extension of $\kb(T)$ and spread out over
a nonempty smooth open $T'$ of the normalization of $T$ in
this extension. Thus we obtain
\eqn{
 \xymatrix{
 \PP^1\times T'\ar[r]^-{g'}\ar[d]&
       \mathcal C\ar[d]\ar[r]^-F&\bar\X\\
 T'\ar[r]^-a&T
 }
 \qquad g'|_{\{i\}\times T'}\simeq s_i a\quad(i=0,1).
}
The evaluation of $Fg'$ is $(Fs_0,Fs_1)a$, which is dominant
since $a$ is dominant.
}

\subsubsection{Two counterexamples}

\eg{\label{eg:coarse-rc}
Let $k$ be a number field and $h:C\to\PP^1_k$ a double cover
with $C$ smooth, projective and geometrically integral. Let
$\iota$ be the involution and put
\eqn{
       \X=[C/\langle\iota\rangle],\qquad
       f:C\longrightarrow\X,\qquad \pi:\X\longrightarrow\PP^1_k .
}
Here $f$ is a finite \'etale $\Z/2$-torsor, $\pi$ is the
coarse map and $\pi f=h$. At the $2g(C)+2$
geometric branch points the stabilizers have order two. Thus
$\deg K_{\bar\X}=g(C)-1$. Let $U$ be the complement of the
branch locus in $\PP^1_{\kb}$ and $T=(U\times U)\setminus\Delta$.
On the constant family $\bar\X\times T$ take the two sections
given by the projections $T\to U$ and let $F$ be the projection
to $\bar\X$. The evaluation is the open immersion
$T\to\bar\X\times\bar\X$.

Suppose $0<\#C(k)<\infty$. We claim that
\eqn{
                \rescl{\X(k)}\subsetneq \X(\Ak)^{\EB}.
}
Take $P\in C(k)$ and an infinite place $w$ of $k$. Choose
$Q\in C(k_w)$ in the connected component of $P$ with
$h(Q)\ne h(P)$. This is possible since $h$ is finite and
$C$ is smooth of dimension one. Put $z_w=Q$ and $z_v=P$ for
$v\ne w$. Then $z\in C(\Ak)^{\EB}$. Indeed for each finite \'etale torsor on
$C$ take the twist $Y\to C$ on which $P$ has a rational lift
$P'$. The connected component of $P'$ in $Y(k_w)$ maps onto
the component of $P$ in $C(k_w)$, since its image is open by
\'etaleness and closed by compactness. Replacing $P'$ at $w$
by a lift of $Q$ in this component preserves all Brauer
evaluations by local constancy. This proves the assertion
for $z$. By functoriality $x=f(z)\in \X(\Ak)^{\EB}$.

If $x\in\rescl{\X(k)}$, by Proposition~\ref{pr:tw} we have
\eqn{
             x\in f_\xi\bigl(\ol{C_\xi(k)}\bigr)
                   \quad\text{for some }\xi\in H^1(k,\Z/2).
}
Applying $\X\to B(\Z/2)$ at each place gives $\xi_v=0$ for
all $v$, since $x=f(z)$. Thus $\xi=0$ by Chebotarev. Since
$C(k)$ is finite, $x\in f(C(k))$. This contradicts
$\pi(x_w)=h(Q)$ and $\pi(x_v)=h(P)$ for $v\ne w$.

For $g(C)\ge2$ take $C$ with a rational point, for instance
the smooth projective model of $y^2=x^5-x$. By Faltings'
theorem \cite{faltings1983endlichkeitss} every twist has only
finitely many rational points. In this case
Proposition~\ref{pr:tw} gives
\eqn{
      \rescl{\X(k)}=\im(\X(k)\longrightarrow\X(\Ak)).
}

For $g(C)=1$ take $k=\Q$ and $C$ the elliptic curve
$y^2=x^3-x$ with involution $[-1]$. A rational point with
$y\ne0$ would give a rational right triangle of area one with
legs $|(x^2-1)/y|$ and $|2x/y|$, contrary to Fermat's right
triangle theorem. Thus $C(\Q)=C[2](\Q)$. This gives the strict
inclusion already for $\deg K_{\bar\X}=0$. For a criterion in
genus one see Corollary~\ref{cor:genus-one-quotient}.
}

\eg{[The torsion subgroup of $\Br(BE)$]\label{eg:artin-ct}
We compare the obstructions given by the full Brauer group
and by its torsion subgroup in an example of the situation
of \cite[Theorem~1.3]{dhillon26}.
Let $E/\Q$ be the elliptic curve
\eqn{
                y^2=f(x)=x^3-4x+1 .
}
The stack $BE$ is smooth, proper and geometrically integral
and satisfies the dominance condition of
Definition~\ref{def:stackrc} by Section~\ref{sec:rc}. We claim that
\eqn{
 \rescl{BE(\Q)}\subseteq BE(\A_\Q)^{\EB}
     =BE(\A_\Q)^{\Br}\subsetneq BE(\A_\Q)^{\Br_\tor}
     =BE(\A_\Q)^{\et,\Br_\tor}.
}
Here we use the restricted product of the $H^1(\Q_v,E)$
and write $(\et,\Br_\tor)$ for finite descent with the
torsion subgroup of the Brauer group on each twist.
At a prime $p$ of good reduction, for the abelian scheme
$\mathcal E$ over $\Z_p$ extending $E$, we have
$H^1(\Z_p,\mathcal E)=0$ by Lang's theorem and Hensel's lemma.
Thus every adelic family is trivial almost everywhere.
After subtracting the value at the trivial torsor, any
class of $\Br(BE)$ has only finitely many nonzero evaluations
on such a family. The pairing with the full group is
therefore defined and vanishes on $BE(\Q)$ by reciprocity.
Each $H^1(\Q_v,E)$ is discrete in the topology given by
smooth charts. Indeed, for a chart $U\to BE_{\Q_v}$ and an
object $t:\Spec\Q_v\to BE_{\Q_v}$ the inverse image of $[t]$
in $U(\Q_v)$ is open, being the image on local points of the
smooth morphism $U\times_{BE_{\Q_v},t}\Spec\Q_v\to U$.
Thus $BE(\A_\Q)$ is discrete.

Every finite \'etale torsor on $BE$ comes from $\Q$. Indeed,
on pulling back to $\Spec\Q$ its descent datum over $E$ is
constant since $E$ is geometrically connected, and is the
identity at the origin. Twisting by the torsor at the
origin gives a section, proving both equalities.
By \cite[Proposition~6.6]{dhillon26} and the
canonical principal polarization of $E$ we have
\eqn{
 \ker\bigl(H^2(BE,\Gm)\to\Br\Q\bigr)\simeq E(\Q).
}
Here the map to $\Br\Q$ is evaluation at the trivial torsor.
Since $f$ has no rational root, $E(\Q)[2]=0$. Hence every
torsion class in this kernel has odd order. Its value at any
real torsor is zero since $2\Br\R=0$. By reciprocity every
family trivial at all finite places belongs to
$BE(\A_\Q)^{\Br_\tor}$.

Write $a<b<c$ for the roots of $f$, so that $a<0<b<c$.
Let $T=(b,0)$ and let $C_\infty$ be the real $E$-torsor
given by the cocycle sending complex conjugation to $T$.
It has no real point. Indeed such a point would give
$z\in E(\C)$ with $\bar z=z+T$. Neither the origin nor $T$
has this property, and the addition formula gives
\eqn{
 |x(z)-b|^2=(x(z+T)-b)(x(z)-b)=(b-a)(b-c)<0 .
}

Put $P=(0,1)\in E(\Q)$. For an $E$-torsor $C$ over a field
$F/\Q$ with algebraic closure $\bar F$, translation acts
trivially on $\Pic^0(E_{\bar F})$. Thus $\Pic^0\bar C=E(\bar F)$
canonically as Galois modules, where $\bar C=C_{\bar F}$.
Let $\delta_C(P)$ be the image of $P$ under the boundary map
in the Hochschild--Serre exact sequence
\eqn{
 \Pic C\longrightarrow(\Pic\bar C)^{\Gal(\bar F/F)}
        \xrightarrow{\delta_C}\Br F\longrightarrow\Br C .
}
It vanishes if $C(F)\ne\varnothing$. Every line bundle of
degree zero on $C_\infty$ is represented by a divisor over
$\R$. Since $C_\infty(\R)=\varnothing$, such a divisor is of the form
$\sum_i n_i([z_i]+[\bar z_i])$ with $\sum_i n_i=0$.
Fix $z_0\in C_\infty(\C)$. The class of this divisor is
\eqn{
 u+\bar u,\qquad u=\sum_i n_i(z_i-z_0)\in E(\C).
}
This belongs to the identity component $E(\R)^\circ$ since
$E(\C)$ is connected. But $P$ lies on the component
$a\le x\le b$ of $E(\R)$, which does not contain the origin.
Hence $\delta_{C_\infty}(P)\ne0$.
Let $x$ be the family given by $C_\infty$ at the real place
and the trivial torsor at every finite place. Then
$x\in BE(\A_\Q)^{\Br_\tor}$.

We obtain a class $\alpha_P\in\Br(BE)$ as follows.
Over an $E$-torsor $C\to S$
take the gerbe of line bundles on $C$ with relative class
$P$ in $\Pic^0_{C/S}=E_S$. This is a $\Gm$-gerbe on $BE$,
as one sees by trivializing $C$ \'etale locally. Its value
over a field is $\delta_C(P)$. Thus
\eqn{
    \sum_v\inv_v x_v^*\alpha_P
            =\inv_\infty\delta_{C_\infty}(P)=\tfrac12 .
}
Hence $x\notin BE(\A_\Q)^{\Br}$ and $\alpha_P$ has infinite
order. This proves the strict inclusion.
}

\subsection{Iteration of finite solvable descent}\label{sec:iteration}
\label{sec:descent-varieties}

For a profinite group $G$ put $G^{(0)}=G$ and let $G^{(r+1)}$
be the closed commutator subgroup of $G^{(r)}$. Let $F$ assign
a subset $F(\mathcal Y)\subseteq\mathcal Y(\Ak)$ to each smooth
separated Deligne--Mumford stack of finite type over $k$,
compatibly with isomorphisms. With the notation of
Section~\ref{sec:reduction}, put
\eq{\label{eq:solv-functor}
 \mathscr S_r(F)(\X)=
 \bigcap_{H(\kb)^{(r)}=1}\ \bigcap_{p:\mathcal Y\to\X}
       \ \bigcup_{[P]\in H^1(k,H)}p_P\bigl(F(\mathcal Y_P)\bigr),
}
where $H$ runs through finite \'etale $k$-groups and $p$ through
$H$-torsors. We have $\mathscr S_0(F)=F$. Put
$D_0(\mathcal Y)=\mathcal Y(\Ak)^{\Br}$ and
$D_r=\mathscr S_r(D_0)$ for $r\ge1$. Then
\eqn{
 \X(\Ak)^{\EB}\subseteq\cdots\subseteq D_{r+1}(\X)
                    \subseteq D_r(\X)\subseteq\cdots\subseteq \X(\Ak)^{\Br}.
}
We use the full Brauer group at the last step, also for
disconnected twists.

\thm{\label{th:iteration}
Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. Suppose
$F(\mathcal Y)\subseteq\mathcal Y(\Ak)^{\Br}$ is closed for
each $\mathcal Y$ and $f(F(\cZ))\subseteq F(\mathcal Y)$
for every morphism $f:\cZ\to\mathcal Y$. For $r,s\ge0$ we have
\eqn{
        \mathscr S_r(\mathscr S_s(F))(\X)=\mathscr S_{r+s}(F)(\X).
}
In particular $\mathscr S_r(D_s)(\X)=D_{r+s}(\X)$ and
$D_r(\X)=\mathscr S_1^{\,r}(D_0)(\X)$.
}

For smooth projective varieties Stoll
\cite[Proposition~5.17]{stoll07finite} proved a lifting formula
for finite descent and for finite solvable descent, without a
bound on the derived length. See also
\cite[Remark~5.18]{stoll07finite} for the failure of the
analogous assertion for abelian descent. For descent under linear
groups the corresponding formula along a finite torsor was
proved by Skorobogatov \cite[Theorem~1.1]{skorobogatov09descent}
for smooth projective geometrically integral varieties, by
Cao, Demarche and Xu \cite[Proposition~6.6]{cdx19comparing}
for open varieties and by Wu and Lv
\cite[Proposition~4.3 in v1, Proposition~4.2 in the updated
manuscript]{wl24stackdd} for algebraic stacks.

In the construction of Wu and Lv \cite[Proposition~2.3 in v1,
Proposition~2.4 in the updated manuscript]{wl24stackdd},
a tower of torsors under finite groups $H$ and $G$ is dominated
by a torsor with geometric group $G(\kb)^{H(\kb)}\rtimes H(\kb)$.
Thus bounds $r$ and $s$ on the two derived lengths give the bound
$r+s$. For the converse we must pass from a torsor to a tower.
Given a twist of the quotient torsor, we cannot assume that
its twisting class lifts. The Brauer--Manin condition gives the required forms of
the geometric covers.
Neither properness of $\X$ nor finiteness of its geometric
fundamental group is required.

\subsubsection{Forms of geometric covers}
Fix a geometric point and put $\Pi=\pi_1^{\et}(\bar\X)$,
$\Gamma_k=\Gal(\kb/k)$. We use the exact sequence
\eq{\label{eq:arith-pi}
 1\longrightarrow\Pi\longrightarrow\pi_1^{\et}(\X)
     \longrightarrow\Gamma_k\longrightarrow1 .
}
We recall the argument for stacks, using the Galois category
of representable finite \'etale covers \cite[\S4]{noohi04fundamental}.
Geometric connectedness gives surjectivity on the right.
Every finite \'etale cover of $\bar\X$ descends to a finite
extension $l/k$ by finite presentation on an atlas and its
relation. Composing with $\X_l\to\X$ gives a cover whose geometric
pullback contains the given one as a summand. This proves
injectivity on the left. For any finite \'etale cover of $\X$,
the set of geometric connected components is a finite Galois
set. The map to the corresponding finite \'etale $k$-scheme
is obtained by descent. Hence the kernel of the map to
$\Gamma_k$ preserves each $\Pi$-orbit on the fibre. As it
contains the image of $\Pi$, the two subgroups have the same
orbits on every finite $\pi_1^{\et}(\X)$-set. Taking the regular
actions of all finite quotients proves exactness in the middle.

Let $N$ be open in $\Pi$ and normal in $\pi_1^{\et}(\X)$.
Let $p:\mathcal Y\to\X$ run through the $k$-forms over $\X$
of the connected cover of $\bar\X$ corresponding to $N$. Put
\eq{\label{eq:CE}
 C_N(\X)=\bigcup_p p(\mathcal Y(\Ak)),\qquad
 E_N(\X)=\bigcup_p p(\mathcal Y(\Ak)^{\Br}).
}
Both sets are empty if there is no such form. If there is one,
it is a torsor under a finite \'etale group with geometric group
$\Pi/N$, by descent of the deck transformations. Its twists
give all the forms, since their automorphisms over $\bar\X$
are precisely the deck transformations.

For $M\subseteq N$ satisfying the same conditions, each form
$\cZ$ for $M$ has a canonical intermediate cover
\eqn{
 \cZ\xrightarrow{q}\mathcal Y\xrightarrow{p}\X
}
corresponding to $N$. Indeed, by normality in $\pi_1^{\et}(\X)$,
the subgroup $N/M$ of the geometric deck group is stable
under the descent isomorphisms. Equivalently, take the quotient of the
geometric fibre of $\cZ$ by the action of $N$ and use
the induced arithmetic action. Thus $C_M\subseteq C_N$ and
$E_M\subseteq E_N$.

\lemm{\label{lem:geometric-test}
Let $p:\mathcal Y\to\X$ be a torsor under a finite \'etale
$k$-group $H$ and let $N$ be the kernel of the action of $\Pi$
on a geometric fibre. Then $D_p(\X)=E_N(\X)$.
}
\pf{
The action of $\Pi$ on the fibre commutes with right translation
by $H(\kb)$. Hence every point has stabilizer $N$. In particular
$N$ is normal in $\pi_1^{\et}(\X)$ and every geometric component
of every twist of $p$ is the connected cover corresponding to $N$.

Let $x=p_P(y)$ with $y\in\mathcal Y_P(\Ak)^{\Br}$.
By Lemma~\ref{lem:finite-components}, applied to the scheme
of geometric components of $\mathcal Y_P$, there is a component
$\cZ$ defined over $k$ containing $y_v$ for every noncomplex $v$
(cf.\ \cite[\S\S1--2]{stoll17errata}). At the complex places
we replace $y_v$ by a lift of $x_v$ to $\cZ$. As in the proof
of Theorem~\ref{th:universal}, we obtain an element of
$\cZ(\Ak)^{\Br}$ above $x$. Thus $D_p(\X)\subseteq E_N(\X)$.

Conversely, on any form $\cZ$ for $N$ the pullback of
$p$ is geometrically trivial. Since $\bar{\cZ}$ is
connected, the pullback comes from an $H$-torsor $P$ over
$k$. Thus we have a commutative diagram
\eqn{
 \xymatrix{
 \cZ\ar[r]\ar[dr]&\mathcal Y_P\ar[d]^{p_P}\\
 &\X .
 }
}
The reverse inclusion follows by functoriality of the pairing.
}

\subsubsection{An abelian quotient of the geometric fundamental group}

For a finite commutative $k$-group $A$ put
$\widehat A=\Hom(A(\kb),\kb^\times)$. For varieties the following
lemma follows from the exact sequence of extended types and
the surjectivity of the type map in Harari and Skorobogatov
\cite[Proposition~1.1 and Corollary~3.6 of the preprint]{hs13descent}.
Compare \cite[Lemma~7.10]{lh23stackbm}, where the adelic
hypothesis is imposed on a smooth geometrically integral
variety giving an atlas of the stack.
For finite coefficients we deduce the assertion directly from
the theorem of P\'al and Schlank on embedding problems.

\lemm{\label{lem:abelian-injection}
Let $\mathcal Y$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ with
$\mathcal Y(\Ak)^{\Br}\ne\varnothing$. Then for any finite commutative
$k$-group $A$ the map
\eqn{
                H^2(k,A)\longrightarrow H^2_{\et}(\mathcal Y,A)
}
is injective.
}
\pf{
Put $\Lambda=\pi_1^{\et}(\mathcal Y)$ and write
$\pi:\Lambda\to\Gamma_k$ for the natural map. Let $\beta$ belong
to the kernel. Choose a finite
quotient $\rho:\Gamma_k\to J$ through which the action on $A$
factors and a class $c\in H^2(J,A)$ inflating to $\beta$.
Consider the embedding problem $E$
\eqn{
 \xymatrix{
 &&&\Gamma_k\ar[d]^\rho\\
 1\ar[r]&A(\kb)\ar[r]&\widetilde J\ar[r]&J\ar[r]&1
 }
}
where the bottom row represents $c$. A solution is a continuous
lift of $\rho$ to $\widetilde J$, with no surjectivity condition.

We first show that $\rho\pi$ lifts to a homomorphism
$h:\Lambda\to\widetilde J$. Embed $A$ as a $J$-module in
a finite module $I$ coinduced from the trivial subgroup and
put $Q=I/A$. Since $H^2(J,I)=0$, $c$ is the boundary of a
class in $H^1(J,Q)$. Its pullback to $\mathcal Y$ lifts to
$H^1_{\et}(\mathcal Y,I)$ by the assumption on $\beta$. For
$L=I,Q$ we have $H^1_{\et}(\mathcal Y,L)=H^1(\Lambda,L)$ by
the classification of finite \'etale torsors. Thus the image
of $c$ in $H^2(\Lambda,A)$ is zero, giving $h$.

Let $y\in \mathcal Y(\Ak)^{\Br}$. With compatible base points, each
$y_v$ induces a homomorphism $s_v:\Gamma_{k_v}\to\Lambda$
over $\Gamma_k$. Then $(h s_v)_v$ is an adelic solution of $E$.
Indeed $h$ defines a torsor under the constant group
$\widetilde J$ on $\mathcal Y$. Spreading it out shows that
$h s_v$ is unramified at almost all places.

Put $\Gamma(E)=\Gamma_k\times_J\widetilde J$. By
\cite[Definitions~2.1 and~3.5]{ps22embedding} we have
\eqn{
       \Br(E)=H^2(\Gamma(E),\kb^\times)/\im(\Br k).
}
The pairing with $(h s_v)_v$ is given by restriction along
$(\pi,h)s_v$ followed by summation of local invariants.
Each class in the numerator comes from $H^2(\Gamma(E),\mu_n)$
for some $n$, since $\kb^\times/\mu_\infty$ is uniquely
divisible. We pull back along $(\pi,h):\Lambda\to\Gamma(E)$
and apply the maps
\eqn{
 H^2(\Lambda,\mu_n)\longrightarrow H^2_{\et}(\mathcal Y,\mu_n)
                         \longrightarrow\Br\mathcal Y[n].
}
For the first arrow take the classifying map of the torsor
associated to a finite quotient through which the cocycle
and the action on $\mu_n$ factor. Evaluation at $y_v$ is
therefore restriction along $s_v$. Thus $(h s_v)_v$ is
orthogonal to $\Br(E)$. Since the kernel of $\widetilde J\to J$
is abelian, \cite[Theorem~1.1]{ps22embedding} gives a solution
of $E$ over $k$. Hence $\beta=0$.
}

\prop{\label{pr:abelian-step}
Let $M\subseteq N$ be open in $\Pi$ and normal in
$\pi_1^{\et}(\X)$, with $N/M$ abelian. Then
\eq{\label{eq:abelian-step}
 E_N(\X)=\bigcup_{p q:\cZ\to\X}
       (p q)\bigl(\cZ(\Ak)^{q^*\Br\mathcal Y}\bigr)
       \ \subseteq\ C_M(\X),
}
where $\cZ\xrightarrow{q}\mathcal Y\xrightarrow{p}\X$
runs through the forms for $M$ with their intermediate covers
for $N$.
}
\pf{
Let $x=p(y)$ for a form $p:\mathcal Y\to\X$ for $N$ and
$y\in \mathcal Y(\Ak)^{\Br}$. Identify $\pi_1^{\et}(\bar{\mathcal Y})$
with $N$. Conjugation by $\pi_1^{\et}(\mathcal Y)$ acts on
$N/M$ through $\Gamma_k$ since $N/M$ is abelian. Denote the
resulting finite \'etale $k$-group by $A$.
The quotient $N\to N/M$ gives a class in
$H^1_{\et}(\bar{\mathcal Y},A)^{\Gamma_k}$. By
Lemma~\ref{lem:abelian-injection} and the exact sequence
\eqn{
 H^1_{\et}(\mathcal Y,A)\longrightarrow
 H^1_{\et}(\bar{\mathcal Y},A)^{\Gamma_k}
 \longrightarrow H^2(k,A)\longrightarrow H^2_{\et}(\mathcal Y,A),
}
it is represented by an $A$-torsor over $\mathcal Y$. Its
geometric source is connected by surjectivity of $N\to N/M$.

Since $A$ is of multiplicative type, the point $y$ lifts to an
adelic point $z$ of a twist $q:\cZ\to\mathcal Y$ of this
torsor by \cite[Proposition~4.4]{santenscurves} or
\cite[Proposition~4.8]{lh23stackbm}. Indeed, let $\xi$ be the class of the original torsor.
The classes $y_v^*\xi$ are unramified at almost all places. For
$a\in H^1(k,\widehat A)$ the cup product of $\xi$ with the
pullback of $a$ belongs to $\Br\mathcal Y$. Hence
\eqn{
            \sum_v\inv_v(y_v^*\xi\cup a_v)=0
                      \qquad(a\in H^1(k,\widehat A)).
}
By Poitou--Tate the $y_v^*\xi$ come from a global class. Any choice of lifts to the resulting
twist is adelic by Lemma~\ref{lem:finite-closed}.
The composite $p q$ is a form for $M$, and $z$ is orthogonal
to $q^*\Br\mathcal Y$. Conversely every such $z$ maps to
$\mathcal Y(\Ak)^{\Br}$, which proves~\eqref{eq:abelian-step}.
}

\subsubsection{Proof of the iteration formula}

Let $\mathcal N_r$ be the set of subgroups $N$ of $\Pi$ open
in $\Pi$, normal in $\pi_1^{\et}(\X)$ and containing $\Pi^{(r)}$.
For the following proposition we assume
$F(\mathcal Y)\subseteq\mathcal Y(\Ak)^{\Br}$ and
$f(F(\cZ))\subseteq F(\mathcal Y)$ for every morphism
$f:\cZ\to\mathcal Y$. These properties hold for $D_0$
and are preserved by $\mathscr S_s$, by pullback of torsors
and compatibility of twists with base change. If the sets
$F(\mathcal Y)$ are closed, so are the sets
$\mathscr S_s(F)(\mathcal Y)$, also for disconnected
$\mathcal Y$. Indeed for each torsor the union
in~\eqref{eq:solv-functor} is locally finite on the open
sets $K_T(\mathcal Y)$ by the argument preceding
\eqref{eq:res-in-D}, and its terms are closed by
Lemma~\ref{lem:finite-closed}.

\prop{\label{pr:connected-tests}
For $\X$ as in Theorem~\ref{th:iteration} we have
\eq{\label{eq:connected-tests}
 \mathscr S_r(F)(\X)=\bigcap_{N\in\mathcal N_r}
           \ \bigcup_p p(F(\mathcal Y)),
}
where $p:\mathcal Y\to\X$ runs through the forms for $N$.
In particular $D_r(\X)=\bigcap_{N\in\mathcal N_r}E_N(\X)$.
}
\pf{
We first show by induction on $r$ that
$D_r(\X)\subseteq E_N(\X)$ for every $N\in\mathcal N_r$.
For $r=0$ we have $N=\Pi$ and $E_\Pi(\X)=\X(\Ak)^{\Br}$. Let
$r>0$, $x\in D_r(\X)$ and put $L=N\Pi^{(r-1)}$. Since
$x\in D_{r-1}(\X)$ and $L\in\mathcal N_{r-1}$, the
induction hypothesis and Proposition~\ref{pr:abelian-step}
give
\eqn{
                 x\in E_L(\X)\subseteq C_N(\X),
}
where we use that $L/N$ is abelian.
In particular a form for $N$ exists. This form is itself a
torsor under a group of derived length at most $r$. Applying
its defining condition in $D_r(\X)$ gives $x\in E_N(\X)$.

Now $\mathscr S_r(F)(\X)\subseteq D_r(\X)$. If the former is
nonempty, the argument just given supplies a form for each
$N\in\mathcal N_r$. Applying~\eqref{eq:solv-functor} to that
torsor gives the inclusion from left to right
in~\eqref{eq:connected-tests}. Conversely let $p$ be any
torsor occurring in~\eqref{eq:solv-functor}. Its geometric
monodromy is a subgroup of $H(\kb)$, so its kernel $N$ belongs
to $\mathcal N_r$. As in Lemma~\ref{lem:geometric-test}, each
form for $N$ maps over $\X$ to a twist of $p$. The desired
inclusion follows by functoriality of $F$.
}

\pf{[Proof of Theorem~\ref{th:iteration}]
We follow the proof of \cite[Proposition~5.17]{stoll07finite}.
For the reverse inclusion we take the intersection of the
conjugates of the geometric subgroups in order to keep the
bound $r+s$ on the derived length.

Write $E_N^F(\X)=\bigcup_p p(F(\mathcal Y))$ for the union
in~\eqref{eq:connected-tests}. It is closed by the same
argument, since if one form exists all others are its twists.
Also
$E_M^F(\X)\subseteq E_N^F(\X)$ for $M\subseteq N$, by
functoriality for the intermediate covers.

Let $x\in\mathscr S_r(\mathscr S_s(F))(\X)$ and $M\in\mathcal N_{r+s}$.
Put $N=M\Pi^{(r)}$. By Proposition~\ref{pr:connected-tests}
there are a form $p:\mathcal Y\to\X$ for $N$ and
$y\in \mathscr S_s(F)(\mathcal Y)$ above $x$. We have
\eqn{
     (N/M)^{(s)}=((\Pi/M)^{(r)})^{(s)}=1.
}
Under $\pi_1^{\et}(\bar{\mathcal Y})=N$ the subgroup $M$
is normal in $\pi_1^{\et}(\mathcal Y)$. Applying the same
proposition to $\mathcal Y$ gives a form $\cZ\to\mathcal Y$
for $M$ with a lift of $y$ in $F(\cZ)$. Its composite with
$p$ is a form for $M$ over $\X$. Thus $x\in E_M^F(\X)$,
proving the inclusion in $\mathscr S_{r+s}(F)(\X)$.

Conversely, let $x\in\mathscr S_{r+s}(F)(\X)$ and $N\in\mathcal N_r$.
By Proposition~\ref{pr:connected-tests} it suffices to find a
form $p:\mathcal Y\ra\X$ for $N$ such that
$x\in p(\mathscr S_s(F)(\mathcal Y))$.
Since $x\in D_r(\X)$, we have $x\in E_N(\X)$.
Take one representative $p_i:\mathcal Y_i\to\X$ of each
isomorphism class of forms for $N$ admitting an adelic lift
of $x$. The space
\eqn{
             K=\coprod_i\{y\in\mathcal Y_i(\Ak):p_i(y)=x\}
}
is compact. Indeed all the forms are twists of one fixed
torsor, so only finitely many occur by the argument
preceding~\eqref{eq:res-in-D}. Each fibre on adelic points
is a product of finite local fibres by the integral lifting
in Lemma~\ref{lem:finite-closed}.

Denote the $i$th summand by $K_i$. For $L\in\mathcal N_s$
of $\mathcal Y_i$ put
\eqn{
 K_{i,L}=(K\setminus K_i)\cup\bigl(K_i\cap E_L^F(\mathcal Y_i)\bigr).
}
These subsets are closed in $K$. By
Proposition~\ref{pr:connected-tests} we have
\eqn{
 \bigcap_{i,L}K_{i,L}
       =\coprod_i\bigl(K_i\cap\mathscr S_s(F)(\mathcal Y_i)\bigr).
}
It suffices to show that every finite intersection is nonempty.

Let $L_{ij}$ be the finitely many subgroups so obtained.
Choosing base points above the fixed one we identify
$\pi_1^{\et}(\ol{\mathcal Y_i})$ with $N$. Put
\eqn{
 M=N\cap\bigcap_{i,j}\ \bigcap_{\gamma\in\pi_1^{\et}(\X)}
                  \gamma L_{ij}\gamma^{-1}.
}
Each $L_{ij}$ is normalized by the open subgroup
$\pi_1^{\et}(\mathcal Y_i)$ of $\pi_1^{\et}(\X)$, so there are
only finitely many conjugates. They all contain $N^{(s)}$.
Consequently $M$ is open in $\Pi$ and
\eqn{
             \Pi^{(r+s)}\subseteq N^{(s)}\subseteq M,
             \qquad M\in\mathcal N_{r+s}.
}
Take a form $\cZ\to\X$ for $M$ with a lift
$z\in F(\cZ)$ of $x$. The intermediate cover for $N$
is isomorphic over $\X$ to some $\mathcal Y_i$. Over this
$\mathcal Y_i$ the geometric subgroup of $\cZ$ is
$M$ regardless of the choice of isomorphism, by normality.
Denote by $y$ the image of $z$ in $K_i$. Then
\eqn{
 y\in K_i\cap E_M^F(\mathcal Y_i)
 \subseteq K_i\cap\bigcap_j E_{L_{ij}}^F(\mathcal Y_i)
 \subseteq\bigcap_{h,j}K_{h,L_{hj}}.
}
This proves the reverse inclusion.

Taking $F=D_0$ gives $\mathscr S_r(D_s)(\X)=D_{r+s}(\X)$.
By~\eqref{eq:connected-tests}, on geometrically integral
$\X$ the value of $\mathscr S_1(F)$ only uses the values of
$F$ on geometrically integral covers. Thus induction gives
$\mathscr S_1^{\,r}(D_0)(\X)=D_r(\X)$.
}

\subsection{The topology of the descent sets}\label{sec:derived-top}

Let $\X$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. We use the restricted product
topology throughout this subsection. Write $\Pi=\pi_1^{\et}(\bar\X)$.
When $\Pi$ is finite, Theorem~\ref{th:universal} and
Proposition~\ref{pr:connected-tests} give
\eq{\label{eq:solv-finite}
       \X(\Ak)^{\EB}=E_1(\X),\qquad D_r(\X)=E_{\Pi^{(r)}}(\X).
}
Indeed $\Pi^{(r)}$ is then the smallest member of $\mathcal N_r$.

\thm{\label{th:derived-top}
Suppose that $\X$ is geometrically rationally connected and
$\X(\Ak)^{\EB}\ne\varnothing$. For every $r\ge0$ we have the following
alternative.
\enmt{[(i)]
\item If $\Pi^{(r+1)}=1$, then $\X(\Ak)^{\EB}$ is open and closed in
$D_r(\X)$.
\item If $\Pi^{(r+1)}\ne1$, then $\X(\Ak)^{\EB}$ is nowhere dense in
$D_r(\X)$.
}
In particular $\X(\Ak)^{\EB}$ is nowhere dense in $\X(\Ak)^{\Br}$ if and only
if $\Pi$ is nonabelian. If $\Pi$ is not solvable, $\X(\Ak)^{\EB}$ is
nowhere dense in $\bigcap_{r\ge0}D_r(\X)$.
}

\subsubsection{The pullback of the Brauer group}
When $\Pi$ is finite, write $\widetilde{\X}$ for the
geometric universal cover of $\bar\X$. We use the following
weaker hypotheses also in Section~\ref{sec:size}.
\eq{\label{eq:cover-fin}
 \Pi\ \text{is finite},\qquad
 \Pic\widetilde{\X}\ \text{is finitely generated},\qquad
 \Br\widetilde{\X}\ \text{is finite}.
}
The cover in~\eqref{eq:cover-fin} is taken over $\kb$.

\lemm{\label{lem:rc-fin}
If $\X$ is geometrically rationally connected, then
\eqref{eq:cover-fin} holds.
}
\pf{
The first assertion follows from Theorem~\ref{th:rc-pi}.
Put $\mathcal V=\widetilde{\X}$, which is rationally connected
by Proposition~\ref{pr:rc-cover}. As in the proof of
Theorem~\ref{th:rc-pi}, take a restriction of the two-point
evaluation which is finite \'etale of degree $b$ over a dense
open $U\subseteq\mathcal V^2$. Let $p_i:\mathcal V^2\to\mathcal V$
be the projections. For $L\in\Pic\mathcal V$ and
$\alpha\in\Br\mathcal V$ we have
\eqn{
 b(p_1^*L-p_2^*L)|_U=0,\qquad
 b(p_1^*\alpha-p_2^*\alpha)|_U=0.
}
Indeed the two pullbacks coincide on the parameter scheme by the
projective bundle formula for the family of projective lines.
Now take the norm along the finite \'etale map.

Let $D_i$ be the prime divisors in $\mathcal V^2\setminus U$.
The kernel of $\Pic(\mathcal V^2)\to\Pic U$ is generated by the
$\cO(D_i)$. In fact the divisor of a trivialization over $U$ is
computed on a regular \'etale atlas, where its orders agree on
the relation. Fix $v\in\mathcal V(\kb)$ and write
$j=(1,v):\mathcal V\to\mathcal V^2$. By Lemma~\ref{lem:stack-res} the equality for $\alpha$
holds on $\mathcal V^2$. Pulling back by $j$ we obtain
\eqn{
       b\Pic\mathcal V\subseteq\sum_i\Z j^*\cO(D_i),\qquad
       b\Br\mathcal V=0 .
}
The group on the right of the inclusion is finitely generated. Finally $H^i_{\et}(\mathcal V,\mu_b)$ is
finite for $i=1,2$ by cohomological descent on the nerve of
an \'etale atlas and finiteness for schemes
\cite[Th.~finitude, Th\'eor\`eme~1.9]{sga4half}. The Kummer
sequence gives finiteness of $\Pic\mathcal V[b]$ and
$\Br\mathcal V[b]$, proving both assertions.
}

For $N\subseteq\Pi$ normal in $\pi_1^{\et}(\X)$ put
$N'=[N,N]$. We keep the notation $C_N,E_N$ of~\eqref{eq:CE}.

\lemm{\label{lem:commutator-br}
Assume~\eqref{eq:cover-fin}. Let
$\cZ\xrightarrow{q}\mathcal Y\xrightarrow{p}\X$
be a form for $N'$ with intermediate cover for $N$. Then
\eqn{
       \im\bigl(\Br\mathcal Y\xrightarrow{q^*}
                    \Br\cZ/\Br_0\cZ\bigr)
       \quad\text{is finite}.
}
}
\pf{
The map $\widetilde{\X}\to\bar{\mathcal Y}$ is finite \'etale
of degree $|N|$. On the Picard and Brauer groups the kernels of
pullback are killed by $|N|$ by the norm, hence are finite by
Kummer and finiteness with finite coefficients as above. Thus
$\Pic\bar{\mathcal Y}$ is finitely generated and
$\Br\bar{\mathcal Y}$ is finite.

It remains to consider $\Br_1\mathcal Y$, the kernel of restriction
to $\bar{\mathcal Y}$. By Kummer, since all geometric units are
constant,
\eqn{
 T=(\Pic\bar{\mathcal Y})_{\rm tors}
   =\Hom(N,\mu_\infty).
}
The geometric pullback of these classes is restriction of
characters to $N'$, hence is zero. By functoriality of
Hochschild--Serre we have a commutative diagram
\eqn{
 \xymatrix{
 \Br_1\mathcal Y/\Br_0\mathcal Y\ar[r]^-{q^*}\ar@{^{(}->}[d]&
 \Br_1\cZ/\Br_0\cZ\ar@{^{(}->}[d]\\
 H^1(k,\Pic\bar{\mathcal Y})\ar[r]&H^1(k,\Pic\bar{\cZ}).
 }
}
The bottom map factors through $H^1(k,\Pic\bar{\mathcal Y}/T)$.
This group is finite by inflation--restriction for a finite
extension splitting the lattice $\Pic\bar{\mathcal Y}/T$.
}

\subsubsection{Comparison of two covers}

\prop{\label{pr:relative-open}
Assume~\eqref{eq:cover-fin}. Then $E_N(\X)$ is open and closed
in $C_{N'}(\X)$.
}
\pf{
By Lemma~\ref{lem:geometric-test} and
Section~\ref{sec:reduction}, $E_N(\X)$ is closed in $\X(\Ak)$.
By Proposition~\ref{pr:abelian-step} it is contained in
$C_{N'}(\X)$. For a form $f=p q:\cZ\to\X$ as in
Lemma~\ref{lem:commutator-br}, the set
$\cZ(\Ak)^{q^*\Br\mathcal Y}$ is open in $\cZ(\Ak)$
by that lemma, reciprocity and local constancy. In view
of~\eqref{eq:abelian-step} it suffices to show that
\eqn{
                f:\cZ(\Ak)\longrightarrow C_{N'}(\X)
}
is open.

Let $H$ be the group of the torsor $f$. We have
\eqn{
 C_{N'}(\X)=
 \{x\in\X(\Ak):([x_v^*\cZ])_v\in
       \im(H^1(k,H)\to\prod_v H^1(k_v,H))\}.
}
On each $K_T(\X)$, with $T$ sufficiently large, only the
finitely many global classes in $I_T(H)$ can occur. Each local
class is locally constant. Indeed its locus is the image of
a twist of $f$ on local points, which is open by the chart
argument of Lemma~\ref{lem:finite-closed} and the local inverse
function theorem. Thus each tuple of local classes is isolated
among the finitely many tuples occurring on $C_{N'}(\X)\cap K_T(\X)$.
In particular $f(\cZ(\Ak))$, given by the trivial tuple,
is relatively open. Here any choice of local lifts is adelic
by finite \'etaleness and properness over the integral objects
outside $T$. For the same reason the image of a basic open box
in $K_T(\cZ)$ is relatively open in this image. This
proves the assertion.
}

In the following lemma on fibres of a torsor at finite places
we may replace the base by any dense open.

\lemm{\label{lem:split-frobenius}
Let $\mathcal Y$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. Let
$f:\cZ\to\mathcal Y$ be a torsor under a finite \'etale
$k$-group $H$ with $\bar{\cZ}$ connected. Fix models of
the torsor and the group outside a finite set of places.
At every sufficiently large finite place $v$, all unramified
classes in $H^1(k_v,H)$ occur as fibres of $f$ at integral
objects of $\mathcal Y$.
}
\pf{
Over a dense open of $\mathcal Y$ choose a finite \'etale scheme
atlas $a:V\to\mathcal Y$. Indeed start with a dominant integral
affine \'etale chart $V$. The first projection of
$V\times_{\mathcal Y}V$ is finite over a dense open $V_0$ of $V$.
By descent along $V_0$ the original chart is finite over the
image of $V_0$. Restrict the chart to this image.

The action of each stabilizer on the nonempty geometric fibre
of $a$ is free. Hence the frame bundle of $a_*\cO_V$ has trivial
stabilizers and is an algebraic space. Take a dense open affine
scheme $P$ in it. Both $P$ and $P\times_{\mathcal Y}\cZ$
are geometrically integral. Indeed the frame bundle is smooth
with geometrically integral fibres, also after pullback to
$\cZ$, and the pullback of the open is dense.

We now write $V$ for the pullback in the Cartesian square
\eqn{
 \xymatrix{
 V\ar[r]\ar[d]&\cZ\ar[d]^f\\
 P\ar[r]&\mathcal Y .
 }
}
The scheme $V$ is affine and admits an $H$-equivariant closed
immersion into a linear representation. Indeed a finite set of algebra generators
of $k[V]$ is contained in a finite-dimensional subrepresentation,
as is seen by taking translates over a splitting field. Spread
out the immersion and the torsor, with smooth geometrically
integral fibres for $V$. For an unramified $H$-torsor $P_v$,
the twist of $V$ by $P_v$ has smooth reduction, geometrically
isomorphic to that of $V$. The Lang--Weil estimate \cite[Theorem~1]{lw54} is uniform
since the twists are affine of bounded degree in a fixed
dimension, by linear descent. Thus for all sufficiently large
$v$ every such twist has a residue point, hence an integral
point by smoothness. Its image in $\mathcal Y$ has the required
fibre.
}

\subsubsection{Intersections of descent sets}

Let $M\subseteq N_i\subseteq\Pi$, $1\le i\le t$, be normal in
$\pi_1^{\et}(\X)$, and put
\eqn{
               E_M(\X)\subseteq F=\bigcap_{i=1}^t E_{N_i}(\X).
}
We take $t\ge1$. Given $x\in E_M(\X)$, choose by
Proposition~\ref{pr:abelian-step} a form $f:\cZ\to\X$
for $M'$ to which $x$ lifts adelically. Let $H$ be its group
and put
\eqn{
     G=H(\kb)=\Pi/M',\qquad J_i=N_i'/M'\subseteq G,\qquad
     \Delta=\im\bigl(\Gamma_k\to\Aut(G)\bigr).
}
The identification is made using a point of the geometric
fibre. The $J_i$ are normal and $\Delta$-stable. For
$\sigma\in\Delta$ let
\eq{\label{eq:twisted-conjugacy}
 L_\sigma=\{a^{-1}\sigma(a):a\in G\},\qquad
 \Delta_x=\left\{\sigma\in\Delta:
       \bigcap_i J_i L_\sigma\ne L_\sigma\right\}.
}
Here $L_\sigma$ is the twisted conjugacy class of $1$. We do
not assume that it is a subgroup.

\thm{\label{th:compare-kernels}
Assume~\eqref{eq:cover-fin}. Then $E_M(\X)$ is closed in $F$ and
\eqn{
          x\in\operatorname{Int}_F E_M(\X)
                    \quad\Longleftrightarrow\quad \Delta_x=\varnothing.
}
More precisely, the finite places $v$ at which one can replace
$x_v$ by an integral object, keeping all the other components,
to obtain a point of $F\setminus E_M(\X)$ have density
\eq{\label{eq:density-kernels}
                    \delta(x)=\frac{|\Delta_x|}{|\Delta|}.
}
This number is independent of the choices and is locally
constant on $E_M(\X)$. Every neighbourhood in $F$ of a boundary
point contains a copy of $\{0,1\}^{\mathbb N}$ meeting $E_M(\X)$
only at that point.

In particular, for $M\subseteq N$ the set $E_M(\X)$ is open
and closed in $E_N(\X)$ if $M'=N'$, and is nowhere dense in
$E_N(\X)$ otherwise.
}
\pf{
For $z=(z_v)\in\X(\Ak)$ put $c_v(z)=[z_v^*\cZ]$.
The quotient of $f$ by the subgroup corresponding to $J_i$
is a form for $N_i'$. Write $\bar c_{iv}(z)$ for the image
of $c_v(z)$ in $H^1(k_v,H/J_i)$, using $J_i$ also for the
corresponding $k$-group. There is a basic neighbourhood
$\Omega$ of $x$ in $\X(\Ak)$ on which
\eq{\label{eq:germ-kernels}
\algn{
 z\in E_M(\X)&\quad\Longleftrightarrow\quad
                           c_v(z)=1\quad\text{for all }v,\\
 z\in F&\quad\Longleftrightarrow\quad
                           \bar c_{iv}(z)=1\quad\text{for all }i,v .
}
}
Indeed $E_M(\X)$ is open and closed in $C_{M'}(\X)$ by
Proposition~\ref{pr:relative-open}. In the latter set the locus
of the trivial tuple of local classes for $f$ is also open
and closed by the proof of that proposition. Both loci contain
$x$, so they agree in an ambient neighbourhood of $x$. Apply
the same argument to the finitely many quotients. The set
$E_M(\X)$ is closed in $\X(\Ak)$ by Lemma~\ref{lem:geometric-test}
and Section~\ref{sec:reduction}.

Take $T$ large enough for the models, the local conditions in
$\Omega$ and Lemma~\ref{lem:split-frobenius}. For $v\notin T$,
choose a place above $v$ and let $\sigma\in\Delta$ be the image
of arithmetic Frobenius. An integral object gives an unramified
class represented by an element $h\in G$, the value of the
cocycle at Frobenius. Conversely every $h$ gives such a cocycle,
since $(h,\sigma)$ has finite order in $G\rtimes\Delta$, and
the class occurs by Lemma~\ref{lem:split-frobenius}.
If $z_v$ represents the integral object and $z$ agrees with
$x$ away from $v$, then
\aln{
 c_v(z)=1\ \text{in }H^1(k_v,H)
                 &\quad\Longleftrightarrow\quad h\in L_\sigma,\\
 \bar c_{iv}(z)=1\ \text{in }H^1(k_v,H/J_i)
                 &\quad\Longleftrightarrow\quad h\in J_iL_\sigma .
}
Thus we can replace $x_v$ as in the statement precisely when
$\sigma\in\Delta_x$.
The latter subset is stable under conjugation, since
$\tau(L_\sigma)=L_{\tau\sigma\tau^{-1}}$ for $\tau\in\Delta$.
Chebotarev \cite[Theorem~VII.13.4]{neukirch_alnt} now
gives~\eqref{eq:density-kernels}. This description proves
independence of the form and the model. As $f$ works for every
point of $E_M(\X)\cap\Omega$, the density is locally constant
on $E_M(\X)$.

If $\Delta_x=\varnothing$, the second condition
in~\eqref{eq:germ-kernels} implies the first outside $T$.
Shrinking $\Omega$ we may assume $c_v=1$ for $v\in T$.
Hence $x$ is an interior point. Otherwise choose an infinite
sequence of distinct places outside $T$ at which such a
replacement is possible. At each of these places retain the
original component or replace it, independently of the other
places. The resulting map
\eqn{
               \{0,1\}^{\mathbb N}\longrightarrow F\cap\Omega
}
is a topological embedding for the product topology, since
the locally constant map $c_v$ distinguishes the two choices
at each place. Only the original tuple belongs to $E_M(\X)$.

For $t=1$ and $N_1=N$, we have $J_1=1$ if $M'=N'$.
Otherwise $1\in\Delta_x$ since $L_1=\{1\}$. The last
assertion follows.
}

For $0\le r\le s$, under~\eqref{eq:cover-fin} we obtain
\eqn{
 \ary{{ll}
 D_s(\X)\text{ is open and closed in }D_r(\X)
                   &\text{if }\Pi^{(s+1)}=\Pi^{(r+1)},\\
 D_s(\X)\text{ is nowhere dense in }D_r(\X)
                   &\text{if }\Pi^{(s+1)}\ne\Pi^{(r+1)}.
 }
}
Indeed take $M=\Pi^{(s)}$, $N=\Pi^{(r)}$ in
Theorem~\ref{th:compare-kernels} and apply~\eqref{eq:solv-finite}.

\pf{[Proof of Theorem~\ref{th:derived-top}]
By Lemma~\ref{lem:rc-fin} we may similarly take $M=1$ and
$N=\Pi^{(r)}$. The last assertion follows since the derived series of
the finite group $\Pi$ stabilizes at a nontrivial subgroup
if $\Pi$ is not solvable.
}

\subsubsection{The number of abelian descents}

\cor{\label{cor:derived-curves}
Let $\X$ be as in Theorem~\ref{th:derived-top}. Suppose that
$\widetilde{\X}$ is a product of weighted projective stacks
of positive dimension. Then for every $r\ge0$,
\eqn{
 \rescl{\X(k)}=\mathscr S_1^{\,r}(D_0)(\X)
             \quad\Longleftrightarrow\quad \Pi^{(r+1)}=1.
}
In particular this holds for all geometrically rationally
connected Deligne--Mumford curves with $\X(\Ak)^{\EB}\ne\varnothing$.
If $\Pi$ is solvable of derived length $d$, the least such $r$
is $\max\{0,d-1\}$.
}
\pf{
For a curve with trivial generic stabilizer the sufficiency of
the Brauer--Manin obstruction when $\Pi$ is abelian is due to
Santens \cite[Theorem~4.6]{santenscurves}. In general, by
Corollary~\ref{cor:weighted-products} and its proof, rational
points are dense in the adelic space of every form of the
geometric universal cover having adelic points. Thus
$\rescl{\X(k)}=\X(\Ak)^{\EB}=C_1(\X)$ by Theorem~\ref{th:universal}.
If $\Pi^{(r+1)}=1$, we have
\eqn{
 \X(\Ak)^{\EB}\subseteq D_r(\X)=E_{\Pi^{(r)}}(\X)
                     \subseteq C_1(\X)
}
by Proposition~\ref{pr:abelian-step}. If $\Pi^{(r+1)}\ne1$,
then $\X(\Ak)^{\EB}$ is a proper subset of $D_r(\X)$ by
Theorem~\ref{th:derived-top} since it is nonempty. The assertion
follows from Theorem~\ref{th:iteration}. For curves the hypothesis
on the cover follows from Propositions~\ref{pr:rc-cover}
and~\ref{pr:sc-curve}.
}

\eg{\label{eg:derived-curves}
Fix $m>1$. For any finite constant group $G$ take
\eqn{
                \X=\mathcal P(m,m)\times BG .
}
The geometric universal cover is $\mathcal P(m,m)_{\kb}$,
with deck group $G$. By Example~\ref{eg:rc-gerbe} and
Proposition~\ref{pr:rc-cover}, $\X$ is geometrically rationally
connected. It has coarse space
$\PP^1$ and admits no finite \'etale scheme cover even over
$\kb$, by Example~\ref{eg:rc-gerbe}. We have
\eqn{
 \rescl{\X(k)}=\X(\Ak)^{\EB}=\mathcal P(m,m)(\Ak)\times
              \im\left(H^1(k,G)\longrightarrow\prod_v H^1(k_v,G)\right)
}
since all the twists of the cover have source $\mathcal P(m,m)$.

For $d\ge1$ let $G$ be the group of upper unitriangular matrices
of size $2^{d-1}+1$ over $\F_2$. Write $U_i$ for the subgroup
whose entries on the first $i-1$ superdiagonals vanish. We have
$[U_i,U_i]=U_{2i}$ by multiplication of matrices and the identity
$[1+e_{ab},1+e_{bc}]=1+e_{ac}$ for $a<b<c$, where $e_{ab}$
are matrix units. Indeed for $c-a\ge2i$ we may take $b=a+i$,
and the $1+e_{ac}$ with $c-a\ge2i$ generate $U_{2i}$.
Thus $G^{(j)}=U_{2^j}$ and the derived
length is $d$. By Corollary~\ref{cor:derived-curves}, the number
of abelian descents required is unbounded even for these curves.
}

\subsubsection{Finite descent of bounded degree}\label{sec:bounded-descent}

We recall a consequence of the Jordan theorem of Prokhorov
and Shramov \cite[proof of Theorem~1.8]{ps16jordan} and the
boundedness theorem of Birkar \cite{bir21fano}. For $n\ge1$
there exists an integer $c(n)$ such that for every rationally
connected variety $V$ of dimension $n$ over $\kb$, every
finite subgroup of $\operatorname{Bir}(V)$ contains an abelian
subgroup of index at most $c(n)$ generated by at most $n$
elements. For the bound on the number of generators see
\cite[proof of Proposition~3.1 of the arXiv version]{bfms22jordan}.
Indeed on a smooth projective regularization a subgroup of
bounded index fixes a point and acts faithfully on its tangent
space. Apply the linear Jordan theorem and diagonalize the
abelian subgroup.

\lemm{\label{lem:bounded-inertia-group}
Let $K$ be a normal subgroup of a finite group $G$. Suppose
that $G/K$ contains an abelian subgroup of index $a$ generated
by $r$ elements. Then $G$ contains a characteristic abelian
subgroup $N$ with
\eqn{
                     [G:N]\le a^2|K|^{r+1}.
}
}
\pf{
Let $H$ be the inverse image of the abelian subgroup in $G$
and $T$ the subgroup generated by lifts $t_1,\ldots,t_r$ of
the given generators. Since $H=TK$ and the $H$-conjugacy
class of $t_i$ is contained in $t_iK$, we have
\eqn{
 [H:T]\le |K|,\qquad
 [H:C_H(T)]\le\prod_{i=1}^r[H:C_H(t_i)]\le |K|^r .
}
We use the measure of Chermak and Delgado \cite{cd89measure}
\eqn{
                   \mu(U)=|U|\,|C_G(U)|\qquad(U\le G).
}
For $U,V\le G$ we have
\eqn{
 \mu(U)\mu(V)\le\mu(U\cap V)\mu(\langle U,V\rangle),
}
since $UV\subseteq\langle U,V\rangle$,
$C_G(U)C_G(V)\subseteq C_G(U\cap V)$ and
$C_G(U)\cap C_G(V)=C_G(\langle U,V\rangle)$.
Thus the intersection $N$ of the subgroups of maximal
measure also has maximal measure and is characteristic.
Since $N\subseteq C_G(C_G(N))$, we have $\mu(C_G(N))\ge\mu(N)$.
Thus $C_G(N)$ also has maximal measure and contains $N$.
Hence $N$ is abelian and
\eqn{
       |G|\,|N|\ge\mu(N)\ge\mu(T)
          \ge |H|^2/|K|^{r+1}.
}
This gives the assertion.
}

\thm{[cf.~Theorem~\ref{th:intro-bounded-descent}]\label{th:bounded-descent}
Let $\X$ be a smooth proper geometrically rationally connected
Deligne--Mumford stack over $k$ of dimension $n\ge1$. Suppose
that the order of its geometric generic stabilizer is at most
$m$. There is a connected representable finite \'etale Galois
cover $\bar f:\mathcal V\to\bar\X$ such that
\eqn{
 \deg\bar f\le c(n)^2m^{n+1},\qquad
 \pi_1^{\et}(\mathcal V)\ \text{is abelian}.
}
For the $k$-forms $f:\mathcal Y\to\X$ of $\bar f$ over $\X$
we have
\eq{\label{eq:bounded-descent}
            \X(\Ak)^{\EB}=\bigcup_f f\bigl(D_1(\mathcal Y)\bigr).
}
If one such form exists, it is a torsor under a finite
\'etale $k$-group and one may take all its twists in
\eqref{eq:bounded-descent}.
}
\pf{
Put $\Pi=\pi_1^{\et}(\bar\X)$, which is finite by
Theorem~\ref{th:rc-pi}. Let $p:\mathcal W\to\bar\X$ be the
geometric universal cover and $W$ the coarse space of
$\mathcal W$. Identifying $\Pi$ with the deck group of $p$,
we first bound the kernel $K$ of the induced action
\eqn{
                 \Pi\longrightarrow\operatorname{Bir}(W).
} Take a geometric generic
point $w$ of $\mathcal W$ with image $x$ in $\bar\X$ and let
$t=(w,\id_x)$ in the geometric fibre of $p$ at $x$. The action
of $\Pi$ on this fibre is simply transitive. The inertia $I_x$
acts by changing the identification with $x$. We have, for
$g\in\Pi$,
\eqn{
 g\in K\quad\Longleftrightarrow\quad
 g w\simeq w\ \text{in }\mathcal W
 \quad\Longleftrightarrow\quad gt\in I_x\cdot t .
}
Indeed equality on the geometric generic point of $W$ is
equality on its function field, and geometric points of $W$
classify isomorphism classes of geometric objects of
$\mathcal W$. The stabilizer of $t$ in $I_x$ is $I_w$.
Consequently
\eqn{
                     |K|=|I_x|/|I_w|\le m .
}

By Proposition~\ref{pr:rc-cover}, $\mathcal W$ is rationally
connected. Let $V$ be a smooth projective model of $W$. To see
that $V$ is rationally connected, compose a two-point family
for $\mathcal W$ with the rational map to $V$. At the generic
point of the parameter scheme both marked points map to the
common open of $W$ and $V$. The resulting rational map from
the projective line extends by properness of $V$. Spreading
out over an open of the parameter scheme gives a family on
$V$ with dominant two-point evaluation.

Apply the Jordan theorem above to
$\Pi/K\subseteq\operatorname{Bir}(V)$. By
Lemma~\ref{lem:bounded-inertia-group} there is a characteristic
abelian subgroup $N\subseteq\Pi$ of index at most
$c(n)^2m^{n+1}$. Take for $\bar f$ the intermediate cover
$\mathcal V=\mathcal W/N$ over $\bar\X$. Here the quotient
is taken in the category of finite \'etale covers of $\bar\X$.
In particular $\pi_1^{\et}(\mathcal V)\simeq N$.

For every $k$-form $f:\mathcal Y\to\X$ of $\bar f$,
\eqref{eq:solv-finite} gives
\eqn{
                   D_1(\mathcal Y)=\mathcal Y(\Ak)^{\EB}.
}
Thus the right hand side of~\eqref{eq:bounded-descent} is
contained in the left hand side by functoriality. Conversely,
by Theorem~\ref{th:universal} every $u\in\X(\Ak)^{\EB}$ lifts
to $z\in\cZ(\Ak)^{\Br}$ on some $k$-form $\cZ\to\X$ of $p$.
Since $N$ is characteristic in $\Pi$, it is normal in
$\pi_1^{\et}(\X)$. By the construction following~\eqref{eq:CE},
we have a factorization over $k$
\eqn{
       \cZ\xrightarrow{q}\mathcal Y\xrightarrow{f}\X
}
with $f$ a form of $\bar f$. Now $q$ is a form of the
geometric universal cover of $\mathcal Y$, so that
$q(z)\in\mathcal Y(\Ak)^{\EB}$ by Theorem~\ref{th:universal}.
This proves~\eqref{eq:bounded-descent}, including the case
when there is no form of $\bar f$. Given a form $f$, we descend
the deck group $\Pi/N$ and obtain a torsor structure on $f$.
Its twists give all the forms since this group is the full
automorphism group of $\bar f$ over $\bar\X$.
}

\eg{\label{eg:bounded-descent}
By~\eqref{eq:solv-finite} and functoriality we may also take
in~\eqref{eq:bounded-descent} all geometrically connected
representable finite \'etale covers of degree at most
$c(n)^2m^{n+1}$ with abelian geometric fundamental group.
To see that the last condition is necessary, take
$\X=[\PP^4/\mathfrak A_5]$ over $\Q$, with the alternating
group permuting the coordinates. The action is faithful, so that its generic stabilizer is
trivial and $\PP^4_{\ol\Q}$ is its geometric universal cover.
Thus $\X$ is geometrically rationally connected and its
geometric fundamental group is perfect. By
\eqref{eq:solv-finite} and Theorem~\ref{th:derived-top},
since $\X(\Q)\ne\varnothing$, we have
\eqn{
            \X(\A_\Q)^{\EB}\subsetneq D_1(\X)
                              =\X(\A_\Q)^{\Br}.
}
The identity cover already contributes $D_1(\X)$.

Nor can one bound the degree in terms of $n$ alone for all
$\X$ in Theorem~\ref{th:bounded-descent}. Given $b\ge1$,
take $\ell>\max\{b,4\}$ and
$\X=\PP^n\times B\mathfrak A_\ell$ over $\Q$. The geometric
universal cover is $\PP^n_{\ol\Q}$, and both the generic
stabilizer and the geometric fundamental group are
$\mathfrak A_\ell$. Every connected geometric cover
of degree $d\le b$ gives a transitive action of
$\mathfrak A_\ell$ on $d$ letters. Since $\mathfrak A_\ell$
is simple and $\ell!/2>d!$, the action is trivial. Hence
$d=1$. As above $D_1(\X)$ strictly contains $\X(\A_\Q)^{\EB}$.
}

\subsection{Reduction to the smooth locus of a projective variety}
\label{sec:scheme}

Let $\mathcal M$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. We use the
definition of arithmetic purity in~\eqref{eq:ap}. If $\mathcal M$ is geometrically simply
connected, we may replace $(\EB)$ by $\Br$ in~\eqref{eq:ap}.
Indeed the same holds for $\mathcal V$ by purity, and every
finite \'etale torsor on $\mathcal V$ comes from $k$.

\thm{\label{th:scheme-reduction}
Let $\X$ be as in Conjecture~\ref{conj:stackct} and let $c\ge2$.
There exists a normal projective geometrically integral
$k$-variety $Z$ with $\Q$-factorial Gorenstein terminal quotient
singularities in codimension at least $c$ such that, writing
$U=Z_{\rm sm}$, we have the following assertions.
\enmt{[(i)]
\item There is a very free rational curve in $\bar U$, and
\eqn{
 \pi_1^{\et}(\bar U)\simeq\pi_1^{\et}(\bar\X),\qquad
                  \Br U\simeq\Br\X .
}
\item Conjecture~\ref{conj:stackct} holds for $\X$ if and only if
$\rescl{U(k)}=U(\Ak)^{\EB}$.
\item If the coarse space of $\X$ is projective, we may take
$U$ with a smooth morphism $p:U\to\X$ inducing a surjection
on adelic points and satisfying
\eq{\label{eq:compare-p}
 \rescl{U(k)}=p^{-1}\rescl{\X(k)},\qquad
 U(\Ak)^{\Br}=p^{-1}\bigl(\X(\Ak)^{\Br}\bigr),\qquad U(\Ak)^{\EB}=p^{-1}\bigl(\X(\Ak)^{\EB}\bigr).
}
In this case $\X$ satisfies arithmetic purity if and only if
$U$ does.
}
}

Fix $c\ge2$. By Corollary~\ref{cor:rc-reduction} we may
assume that $\bar\X$ is simply connected. Then $\bar U$ is
simply connected by (i). Thus by (ii), to prove
Conjecture~\ref{conj:stackct} it suffices to show that
$\rescl{U(k)}=U(\Ak)^{\Br}$. The integral conditions at
almost all finite places concern $U$. Weak approximation
with the Brauer--Manin obstruction on a smooth compactification
of $U$ would not by itself give these conditions.

\subsubsection{Open substacks and blowups}
We use Lemma~\ref{lem:stack-res} and
Proposition~\ref{pr:open-purity} on purity. Their proofs
are independent of this subsection.

\lemm{\label{lem:open-univ}
Let $\X$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$ with finite geometric
fundamental group. Let $\mathcal V\subseteq\X$
be open with complement of codimension at least two. Then
\eqn{
 \mathcal V(\Ak)^{\EB}=\bigcup_f
          f\bigl((f^{-1}\mathcal V)(\Ak)^{\Br}\bigr)
}
where $f:\mathcal W\to\X$ runs through the forms in
Theorem~\ref{th:universal}. In particular, if all the forms
with $\mathcal W(\Ak)^{\Br}\ne\varnothing$ satisfy arithmetic purity,
so does $\X$.

Suppose further that $\X$ satisfies~\eqref{eq:cover-fin}.
Given $x\in \mathcal V(\Ak)^{\EB}$, a place $v$ and a dense open
$\mathcal V_0\subseteq\mathcal V$, we may replace $x_v$ by
an object of $\mathcal V_0(k_v)$ arbitrarily close to $x_v$
and keep the resulting ad\`ele in $\mathcal V(\Ak)^{\EB}$.
}
\pf{
By Proposition~\ref{pr:open-purity} the image of $x$ belongs
to $\X(\Ak)^{\EB}$. Take a lift $w\in \mathcal W(\Ak)^{\Br}$ by
Theorem~\ref{th:universal}. It belongs to
$(f^{-1}\mathcal V)(\Ak)$ by properness over the integral
objects of $\mathcal V$, and to $(f^{-1}\mathcal V)(\Ak)^{\Br}$ by
purity. The converse follows by the same two results. This
proves the first assertion and its consequence by continuity.

By Lemma~\ref{lem:commutator-br} with $N=1$, the group
$\Br\mathcal W/\Br_0\mathcal W$ is finite. On an \'etale
scheme chart through $w_v$ as in Lemma~\ref{lem:finite-closed},
the inverse image of $f^{-1}\mathcal V_0$ is dense. Its local
points are dense in the local points of this smooth chart by
the inverse function theorem. Thus we may move $w_v$ into
$f^{-1}\mathcal V_0$ without changing the evaluations of a
finite set of representatives. Taking its image under $f$
gives the assertion.
}

\lemm{\label{lem:blowup}
Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ and
$b:\mathcal Y\to\X$ the blowup in a smooth closed substack
of positive codimension. Then $b$ induces isomorphisms on
geometric fundamental groups and Brauer groups, is surjective
on ad\`eles, and
\eqn{
 \mathcal Y(\Ak)^{\Br}=b^{-1}\bigl(\X(\Ak)^{\Br}\bigr),\qquad \mathcal Y(\Ak)^{\EB}=b^{-1}\bigl(\X(\Ak)^{\EB}\bigr).
}
If $\X$ is as in Conjecture~\ref{conj:stackct}, then
$\mathcal Y$ is geometrically rationally connected and the
conjecture holds for $\X$ if and only if it holds for
$\mathcal Y$.
}
\pf{
We may omit components of codimension one. Write $\mathcal X_0$ for the complement of the centre.
If $\X$ is as in Conjecture~\ref{conj:stackct}, the family
of Definition~\ref{def:stackrc} lifts after shrinking its parameter
space. Indeed on the generic projective line the inverse image
of the ideal of the centre is a nonzero ideal, hence invertible.
Apply the universal property of the blowup and spread out.
Dominance follows on the common open $\mathcal X_0$.

Finite \'etale covers of $\mathcal X_0$ extend uniquely to
$\X$ by purity. Their pullbacks give all finite \'etale covers
of $\mathcal Y$ since restriction to a dense open of a normal
stack is fully faithful on such covers. The latter assertion
may be checked on an \'etale atlas by normality and descent.
Similarly
\eqn{
 \Br\X\longrightarrow\Br\mathcal Y\longrightarrow\Br\mathcal X_0
}
has composite an isomorphism and second map injective by
Lemma~\ref{lem:stack-res}. This applies also after base change
by each finite \'etale torsor and its twists. Consequently the Brauer--Manin set
and every $D_p$ pull back to the corresponding sets on
$\mathcal Y$. Indeed, for a twist $p_P:\cZ_P\to\X$ consider
\eqn{
 \xymatrix{
 \mathcal Y\times_\X\cZ_P\ar[r]\ar[d]&\cZ_P\ar[d]^{p_P}\\
 \mathcal Y\ar[r]_b&\X .
 }
}
Local lifts to $\cZ_P$ together with the prescribed objects of
$\mathcal Y$ and isomorphisms over $\X$ give local objects of
the fibre product. These form an ad\`ele by finiteness of the
left vertical map, as in Proposition~\ref{pr:open-purity}.

Every local object lifts along $b$, since above an object of
the centre the fibre is the projective space of its normal
space. Any such lifts give an ad\`ele over an ad\`ele of $\X$
by representable properness. If $\X$ is as in
Conjecture~\ref{conj:stackct}, this proves the implication
from $\mathcal Y$ to $\X$.

Conversely, let $y\in \mathcal Y(\Ak)^{\EB}$ and fix a basic
neighbourhood, prescribing open conditions at a nonempty
finite set $S$ and integrality elsewhere. Enlarge $S$ so that
$b$ extends to a proper representable morphism of models,
keeping the old integral conditions at the added places.
By Lemmas~\ref{lem:rc-fin} and~\ref{lem:open-univ} we may
suppose that $y_v$ belongs to $\mathcal X_0(k_v)$ at $v\in S$.
Use the corresponding open conditions in $\X(k_v)$ and the
integral conditions elsewhere. Conjecture~\ref{conj:stackct}
for $\X$ applied to $b(y)$ gives a rational object meeting
these conditions. It lies in $\mathcal X_0$, and its unique
lift meets the given neighbourhood by properness.
}

\subsubsection{Open subsets of projective bundles}

Let $\mathcal M$ be as at the beginning of Section~\ref{sec:scheme},
$E$ a vector bundle of rank $d\ge2$ on $\mathcal M$,
$\mathcal P=\PP_{\mathcal M}(E)$ the bundle of lines, and
$\mathcal U\subseteq\mathcal P$ open. Write $p$ for the
projection from $\mathcal U$.

\lemm{\label{lem:integral-lines}
Assume that every geometric fibre of $p$ is nonempty. Then
$p$ is surjective on adelic points. More precisely, for fixed
models and every sufficiently large finite place $v$, every
integral object of $\mathcal M$ has an integral lift.
}
\pf{
Spread out the bundle and the closed complement. The projection
is smooth and we may assume after enlarging the exceptional set
that all geometric fibres are nonempty. Indeed the complement
of its image is closed and has constructible image on the base
of the model.

On finitely many affine charts trivializing the bundle choose
homogeneous equations of the complement, of degrees bounded by
$a$. Over the reduction of an integral
object, after extending the residue field and making a linear
change of coordinates, at least one of these equations is
nonzero. In coordinates over the original residue field this
is still a nonzero polynomial, possibly with coefficients in
an extension. By induction on $d$ a nonzero polynomial of degree at most
$a$ cannot vanish on all vectors over a field of more than
$a$ elements, even with coefficients in an extension.
Thus for the fibre above the reduction $\bar x$ of an
integral object $x$, writing $\kappa_v$ for the residue
field, we have
\eqn{
             \#\kappa_v>a\quad\Longrightarrow\quad
             \mathcal U_{\bar x}(\kappa_v)\ne\varnothing .
}
A residue point lifts by smoothness. At the remaining places use the infinitude of
$k_v$ in the projective space of the given object.
}

\prop{\label{pr:big-bundle}
Suppose that the complement of $\mathcal U$ has codimension
at least two in every geometric fibre of $\mathcal P$. Then
$p$ induces an equivalence on finite \'etale covers, an
isomorphism on Brauer groups and the three equalities
of~\eqref{eq:compare-p} with $\mathcal U,\mathcal M$ in place
of $U,\X$. For any finite \'etale torsor $q$ on $\mathcal M$,
\eqn{
          D_{p^*q}(\mathcal U)=p^{-1}D_q(\mathcal M).
}
Moreover $\mathcal U$ satisfies arithmetic purity if and only
if $\mathcal M$ does.
}
\pf{
The complement has codimension at least two in $\mathcal P$.
For finite \'etale covers apply the projective bundle formula
on an \'etale atlas, descent and purity. For Brauer groups use
the Kummer sequence and the decompositions
\aln{
 H^2(\mathcal P,\mu_n)&=H^2(\mathcal M,\mu_n)
                               \oplus(\Z/n)c_1(\cO(1)),\\
 \Pic\mathcal P&=\Pic\mathcal M\oplus\Z[\cO(1)].
}
The first follows from proper base change on the atlas, the
vanishing in degree one on the fibres and the global class
$c_1(\cO(1))$. Apply
Lemma~\ref{lem:stack-res} to restrict to $\mathcal U$.
These arguments commute with finite \'etale base change,
component by component. As in the proof of
Lemma~\ref{lem:blowup}, this gives the assertion for the
Brauer--Manin set and each $D_q$, hence for the \'etale
Brauer--Manin set.

Let $u\in\mathcal U(\Ak)$ with $p(u)\in\rescl{\mathcal M(k)}$.
Take a basic neighbourhood of $u$ with conditions $W_v$ at
$v\in S$ and integral conditions elsewhere. We may take $S$
large enough for Lemma~\ref{lem:integral-lines}. The sets
$p(W_v)$ are open in $\mathcal M(k_v)$. This follows by
pullback to the charts of Lemma~\ref{lem:finite-closed} and
smoothness. Take $x\in\mathcal M(k)$ meeting these open
conditions and integral outside $S$. Choose a representative
of $x$ and form the scheme
\eqn{
              \mathcal U_x\subseteq\PP(E_x).
}
It has an ad\`ele above the prescribed neighbourhood. At $v\in S$
choose a lift in $W_v$ and an isomorphism over $x_v$. Elsewhere
use Lemma~\ref{lem:integral-lines} over an integral extension
of $x_v$. These choices are adelic in the fibre, since outside
finitely many places $x$ extends to the chosen model and integral
extensions are unique up to isomorphism.

It remains to prove
\eqn{
           \rescl{\mathcal U_x(k)}=\mathcal U_x(\Ak),
 \qquad \mathcal U_x=\PP^n\setminus Z,\quad \codim Z\ge2
}
(cf.\ \cite[Theorem~1.5]{wang26positive}).
For a basic neighbourhood in $\mathcal U_x(\Ak)$ take
$a\in\mathcal U_x(k)$ satisfying its conditions at a nonempty
finite set $S$ containing the infinite places, with only
integrality prescribed elsewhere. Such an $a$ exists by weak
approximation in $\PP^n$. Let $T$ be the finite set of places
outside $S$ where $a$ fails the integral condition. If $T$ is
empty we are done.

By weak approximation choose $b\in\mathcal U_x(k)$ integral
at $T$ such that the line $L$ through $a$ and $b$ misses $Z$.
Indeed the projection of $Z$ from $a$ is a proper closed
subset of the space $\PP^{n-1}$ of directions, and we may
impose the corresponding open condition at a place of $S$.
Outside a finite set $S'\supseteq S\cup T$ the inclusion
$L\hookrightarrow\mathcal U_x$ extends to a morphism from
a projective line to the given model. By properness every
point of $L(k)$ is then integral outside $S'$. On $L$ we
approximate $a$ at $S'\setminus T$ and $b$ at $T$.
We thus obtain a point of $\mathcal U_x(k)$ in the prescribed
neighbourhood. Since $p$ is continuous, we have proved
\eqn{
             \rescl{\mathcal U(k)}=p^{-1}\rescl{\mathcal M(k)}.
}

If $\mathcal U$ satisfies arithmetic purity, apply what we
have proved to the inverse image of each open of $\mathcal M$
in~\eqref{eq:ap}, using surjectivity on ad\`eles. For the
converse assume arithmetic purity on $\mathcal M$. Write
$\mathcal V\subseteq\mathcal U$ for an open with complement
of codimension at least two, and put $Q=\mathcal P\setminus
\mathcal V$. For $j=0,1$ put
\eqn{
 C_j=\{x\in|\mathcal M|:\dim Q_x\ge d-1-j\}.
}
These are closed by properness. Since $\codim_{\mathcal P} Q
\ge2$, we have $\codim C_0\ge2$ and $C_1\ne|\mathcal M|$ by
the fibre dimension theorem. Put $\mathcal M_0=\mathcal M
\setminus C_0$.

Let $u\in \mathcal V(\Ak)^{\EB}$ and fix a neighbourhood as above,
using Lemma~\ref{lem:integral-lines} for $\mathcal V\to
\mathcal M_0$. We have $p(u)\in \mathcal M_0(\Ak)^{\EB}$ by
functoriality. At one place of $S$ we may move its component
within $p(W_v)$ to avoid $C_1$, retaining membership in
$\mathcal M_0(\Ak)^{\EB}$. Indeed choose $v$ infinite and take
an \'etale scheme chart through $p(u_v)$ as in
Lemma~\ref{lem:finite-closed}. A small connected open ball
in the chart above $p(W_v)$ meets the complement of $C_1$
by smoothness. Join the chosen lift of $p(u_v)$ to such a
point by a path in the ball.

For each finite \'etale torsor, fix a twist with a
Brauer-orthogonal lift of $p(u)$. On the chart the twist
is finite \'etale, so the path lifts from
the prescribed point above $p(u_v)$ by properness and the
inverse function theorem. All Brauer evaluations are constant
along the lifted path. Keeping the other components therefore
gives the assertion for every torsor at once.

Impose the additional open condition of avoiding $C_1$ at
this place. Arithmetic purity on $\mathcal M$ gives
$x\in\mathcal M_0(k)$ integral in $\mathcal M_0$ outside $S$
and meeting the local conditions. Thus $x\notin C_1$, so
$\mathcal V_x$ has complement of codimension at least two
in $\PP(E_x)$. The same argument on this fibre proves
\eqref{eq:ap}.
}

\subsubsection{The projective variety}

\pf{[Proof of Theorem~\ref{th:scheme-reduction}]
By the Chow lemma of Bergh, Lunts and Schn\"urer
\cite[Proposition~6.5]{bls16}, a succession of ordinary
blowups in smooth centres gives a smooth proper stack with
projective coarse space. Lemma~\ref{lem:blowup} reduces (i)
and (ii) to this case. Henceforth let $\X$ have projective
coarse space.

Choose a vector bundle $F$ on $\X$ faithful on the geometric
stabilizers \cite[Theorem~1.9]{oo25faithful}. Let $b\ge1$
bound their orders, which is possible by finiteness of
inertia. Take $r\ge c$ with $r>b$ and put
\eqn{
 E_0=(F\oplus\cO)^{\oplus r},\qquad
 E=E_0\oplus\bigl(\omega_{\X}\otimes(\det E_0)^{-1}\bigr)
                       \oplus\cO^{\oplus a},
}
where $a\ge0$ is chosen so that $d=\operatorname{rank} E$
is divisible by $b!$. Let $Z$ be the coarse space of
$\mathcal P=\PP_{\X}(E)$, which is projective by
\cite[Lemma~2.8]{bls16}. Denote by $U$ the open of
$\mathcal P$ with trivial stabilizer. It is an open subscheme
of $Z$.

For any geometric object $x$ of $\X$ and any nonidentity
element of its stabilizer, there are at least two distinct
eigenvalues on $(F\oplus\cO)_x$. Thus every eigenspace in $E_x$ has
codimension at least $r$. The complement of $U$ in the fibre
is the union of the projectivizations of these eigenspaces
as the element varies. In particular it has codimension at
least $r$, both fibrewise and in $\mathcal P$. Hence
Proposition~\ref{pr:big-bundle} and
Lemma~\ref{lem:integral-lines} give (iii), (ii) and the two
isomorphisms in (i). For the geometric fundamental group
we use the same argument over $\kb$.

We verify the assertions about $Z$ \'etale locally on the
coarse space over $\kb$. By
\cite[Theorem~3.2 and Corollary~3.3]{aov08} we have a
presentation $[V/H]$ with $V$ smooth and finite over the
chart of $Z$, and $H$ finite. We may take $H$ to be the
stabilizer at a chosen lift of the point. Indeed over the
strict henselization the finite group is constant and the
finite scheme splits into local factors permuted transitively.
Keep one factor and its stabilizer, and descend to an
\'etale neighbourhood. In particular $|H|\le b$.

Write $q:V\to V/H$. The quotient is normal and $q$ is \'etale
away from a closed subset of codimension at least $r$.
Here the action is generically free, and at a point with
nontrivial stabilizer $q$ cannot be \'etale, as the fibre has
fewer than $|H|$ geometric points. Purity of the branch locus
therefore gives $Z_{\rm sm}=U$.

The quotient is $\Q$-factorial. Indeed on the regular
semilocal cover a pulled back Weil divisor is principal and
taking the norm gives a local equation for its multiple by
$|H|$. It is Cohen--Macaulay since parameters in the quotient
are parameters upstairs and the averaging operator splits
the inclusion as a map of modules. At a line $\ell\subset E_x$
the determinant of the tangent representation is
\eqn{
     \det T_{\X,x}\otimes\det E_x\otimes(\ell^\vee)^{\otimes d}.
}
This character is trivial on the stabilizer of $\ell$ by
our choices of $\det E$ and $d$. Averaging a local generator
of the canonical sheaf upstairs gives an invariant generator
near the fixed point. It descends on the free locus and
trivializes the reflexive canonical sheaf of the quotient
since the complement has codimension at least two. Hence
$Z$ is Gorenstein.

For terminality, let $D$ be a divisor over $V/H$ with centre
in the singular locus, and $D'$ an extension of its valuation
to $V$ with ramification index $e$. Denote log discrepancies
by $A$. Then
\eqn{
 A(D',V)=e A(D,V/H),\qquad
 A(D',V)\ge\codim_V\operatorname{cent}_V(D')\ge r .
}
Indeed $K_V=q^*K_{V/H}$. On normalizing a model carrying $D$
in the function field of $V$, the coefficient of the different
at $D'$ is $e-1$, giving the equality. For the inequality,
take local coordinates at a general point of the centre on
$V$ with the first $h$ vanishing along the centre, where $h$
is its codimension. On a smooth model carrying $D'$ the wedge
of their differentials with the remaining differentials has
order at least $h-1$. Only one factor in a nonzero term can
contribute the differential of a uniformizer. Thus
$A(D,V/H)\ge r/b>1$. For exceptional divisors with centre
meeting the regular locus the same smooth calculation gives
log discrepancy at least two.

It remains to find a very free curve in $\bar U$.
Take $f:\PP^1_{\kb}\to\bar\X$ as in
Proposition~\ref{pr:veryfree}, using a constant map if
$\dim\X=0$. For $m$ sufficiently large $f^*E(m)$ is ample
and generated by global sections. A general section is
nowhere zero by the dimension count since $d\ge2$.
It gives a line subbundle $\cO(-m)\subseteq f^*E$ and
a lift $g$ to $\ol{\mathcal P}$. The relative tangent
bundle on $g$ is a quotient of $f^*E(m)$, so the tangent
sequence shows that $g^*T_{\mathcal P}$ is ample.

As in Proposition~\ref{pr:veryfree}, take a smooth scheme
chart $T$ through $g$ in the stack of maps. The evaluation
$\PP^1\times T\to\ol{\mathcal P}$ is smooth along
$\PP^1\times\{g\}$ by the vanishing of
$H^1(\PP^1,g^*T_{\mathcal P}(-1))$. Shrinking $T$ we may
assume it smooth everywhere and all the maps very free.
The inverse image of the complement of $\bar U$ has dimension
at most $\dim T-1$ and its projection to $T$ is closed.
A member outside that projection proves (i).
}

\cor{\label{cor:ap-equivalence}
For a fixed number field $k$ and a fixed $c\ge2$, the following
assertions are equivalent.
\enmt{[(i)]
\item Arithmetic purity holds for every $\X$ as in
Conjecture~\ref{conj:stackct} with projective coarse space.
\item Let $Z$ be a normal projective geometrically integral
$k$-variety with $\Q$-factorial Gorenstein terminal quotient
singularities in codimension at least $c$. Suppose
$U=Z_{\rm sm}$ is geometrically simply connected and $\bar U$
contains a very free rational curve. Then for every open
$V\subseteq U$ with complement of codimension at least two
we have $\rescl{V(k)}=V(\Ak)^{\Br}$.
}
}
\pf{
Suppose (i) holds. Let $\cZ$ be the canonical stack
of $Z$ \cite[2.8--2.9]{vistoli89},
\cite[before Remark~5]{gs17canonical}. It is smooth and
proper, with coarse space $Z$, and agrees with $Z$ over $U$.
The complement has codimension at least two. Thus
$\cZ$ is geometrically simply connected by purity
and geometrically rationally connected by
Proposition~\ref{pr:veryfree}. Apply (i) to $V\subseteq
\cZ$.

Conversely every form of the geometric universal cover of
$\X$ is geometrically rationally connected by
Proposition~\ref{pr:rc-cover} and has projective coarse space
by \cite[Lemma~2.8]{bls16}. Apply
Theorem~\ref{th:scheme-reduction}(iii) to each form and use
(ii). The result follows from Lemma~\ref{lem:open-univ}.
}

\subsubsection{Approximation at finitely many places}

Let $\X$ be as in Conjecture~\ref{conj:stackct}. We write
$\pi_S$ for the projection to $\prod_{v\in S}\X(k_v)$.

\lemm{\label{lem:closed-projections}
For every finite set $S$ of places the sets $\pi_S\bigl(\X(\Ak)^{\Br}\bigr)$
and $\pi_S\bigl(\X(\Ak)^{\EB}\bigr)$ are open and closed in
$\prod_{v\in S}\X(k_v)$.
}
\pf{
Let $K=k_v$ and let $\mathcal V$ be a smooth proper
geometrically rationally connected Deligne--Mumford stack
over $K$. We first show that
$\Br\mathcal V/\Br_0\mathcal V$ is finite. The norm argument
in the proof of Lemma~\ref{lem:rc-fin}, applied to
$\ol{\mathcal V}$ itself over $\bar K$, gives
\eqn{
 \Pic\ol{\mathcal V}\ \text{finitely generated},
 \qquad \Br\ol{\mathcal V}\ \text{finite}.
}
Indeed, for a multisection of degree $b$ of the two-point
evaluation, the norm gives $b\Br\ol{\mathcal V}=0$ and
puts $b\Pic\ol{\mathcal V}$ in a finitely generated
subgroup. Kummer and finiteness with $\mu_b$ coefficients
give the assertions. Put $M=\Pic\ol{\mathcal V}$ and
$T=M_{\rm tors}$. In the exact sequence
\eqn{
 H^1(K,T)\longrightarrow H^1(K,M)\longrightarrow H^1(K,M/T)
}
the first group is finite by \cite[Th\'eor\`eme~6.1]{bs64coh}
and the last by inflation--restriction for a finite Galois
extension splitting the lattice $M/T$. Since the geometric
units are constant, Hochschild--Serre gives an exact sequence
\eqn{
 0\longrightarrow\Br_1\mathcal V/\Br_0\mathcal V
 \longrightarrow\Br\mathcal V/\Br_0\mathcal V
 \longrightarrow\Br\ol{\mathcal V},
 \qquad
 \Br_1\mathcal V/\Br_0\mathcal V\hookrightarrow H^1(K,M).
}
This proves the finiteness.
Choosing representatives modulo constants, we partition
$\mathcal V(K)$ into finitely many open and closed subsets on
each of which all Brauer evaluations are constant. Here we
use local constancy as in Lemma~\ref{lem:finite-closed} and
finiteness of $\Br K[n]$ for every $n$.

Taking $\mathcal V=\X_K$ at the places of $S$, we see that
$\pi_S\bigl(\X(\Ak)^{\Br}\bigr)$ is a union of products of these subsets. Indeed
we may change any component of an ad\`ele within its subset
without changing the pairing.

Suppose $\X(\Ak)^{\EB}\ne\varnothing$. By Theorem~\ref{th:universal}
and Lemma~\ref{lem:rc-fin} there is a form
$f:\mathcal W\to\X$ of the geometric universal cover, a
torsor under a finite \'etale group $G$, and
\eqn{
 \X(\Ak)^{\EB}=\bigcup_{[P]\in H^1(k,G)} f_P\bigl(\mathcal W_P(\Ak)^{\Br}\bigr).
}
For $v\in S$ and $\xi\in H^1(k_v,G)$ fix one representative
$f_\xi:\mathcal W_\xi\to\X_{k_v}$ of the local twist. By
Proposition~\ref{pr:rc-cover} its source is geometrically
rationally connected. Fix the above partition of
$\mathcal W_\xi(k_v)$. The image of each part under $f_\xi$
is open by \'etaleness and closed by the proof of
Lemma~\ref{lem:finite-closed}.

For each $P$ identify $f_{P,k_v}$ with $f_{[P_v]}$ over
$\X_{k_v}$. Every class in $\Br\mathcal W_P$ restricts under
this identification to a class in $\Br\mathcal W_{[P_v]}$.
For $w\in\mathcal W_P(\Ak)^{\Br}$, let $C_v(w_v)$ denote the
part containing $w_v$ under this identification. Replacing
$w_v$ by any element of $C_v(w_v)$ for $v\in S$ preserves
orthogonality. Hence
\eqn{
 \pi_S\bigl(\X(\Ak)^{\EB}\bigr)=
 \bigcup_{[P]\in H^1(k,G)}\;\bigcup_{w\in\mathcal W_P(\Ak)^{\Br}}
          \prod_{v\in S} f_{[P_v]}\bigl(C_v(w_v)\bigr).
}
Since $H^1(k_v,G)$ is finite for every $v\in S$, only finitely
many distinct products occur on the right hand side. Each is
open and closed.
}

\thm{[Projection to finitely many places, cf.~Theorem~\ref{th:classical-projections}{\rm(i),(ii)}
and a special case of {\rm(iii)}]\label{th:classical-comparison}
For a fixed number field $k$ the following assertions are equivalent.
\enmt{[(i)]
\item $\mathrm{CT}(V/k)$ holds for every smooth projective
geometrically integral, geometrically rationally connected
variety $V$ over $k$.
\item For every $\X$ as in Conjecture~\ref{conj:stackct} and
every finite set $S$ of places of $k$ we have
\eqn{
 \ol{\pi_S\X(k)}=\pi_S\bigl(\X(\Ak)^{\EB}\bigr)=\pi_S\bigl(\X(\Ak)^{\Br}\bigr)
              \quad\text{in }\prod_{v\in S}\X(k_v).
}
\item Conjecture~\ref{conj:stackct} holds for every $\X$ as in
that conjecture such that $\bar\X$ admits a finite \'etale
cover by a scheme.
}
}
\pf{
Assume (i). We have
\eqn{
 \ol{\pi_S\X(k)}\subseteq\pi_S\bigl(\X(\Ak)^{\EB}\bigr)
                    \subseteq\pi_S\bigl(\X(\Ak)^{\Br}\bigr)
}
by~\eqref{eq:res-in-D} and Lemma~\ref{lem:closed-projections}.
Let $x\in \X(\Ak)^{\Br}$.
By \cite[Proposition~6.5]{bls16} and Lemma~\ref{lem:blowup}
we may lift $x$ to the Brauer--Manin set of a smooth proper
modification with projective coarse space. By continuity it
suffices to approximate there. We may therefore suppose that
$\X$ has projective coarse space.

Take $p:U\to\X$ as in Theorem~\ref{th:scheme-reduction}(iii)
and a smooth projective compactification $j:U\hookrightarrow V$
by resolution of singularities \cite[Theorem~1.0.2]{wlo05}.
We have
\eqn{
 \xymatrix{
 U\ar@{^{(}->}[r]^j\ar[d]_p& V\\
 \X
 }
 \qquad
 \xymatrix{
 U(\Ak)^{\Br}\ar[r]^{j}\ar@{->>}[d]_p&V(\Ak)^{\Br}\\
 \X(\Ak)^{\Br}.
 }
}
The very free curve in $\bar U$ is still very free in
$\bar V$. Hence $V$ is geometrically rationally connected
by Proposition~\ref{pr:veryfree}. Choose $u\in U(\Ak)^{\Br}$
above $x$. We may assume $S$ nonempty, adding a place if
necessary. For $v\in S$ let $\Omega_v$ be an open neighbourhood
of $x_v$. Then $j(p^{-1}(\Omega_v))$ is an open neighbourhood
of $j(u_v)$ in $V(k_v)$. Since $j(u)\in V(\Ak)^{\Br}$, by
(i) there is a point of $V(k)$ in these neighbourhoods.
Since $S\ne\varnothing$, this point belongs to $U(k)$. Its
image by $p$ proves that $\pi_S(x)\in\ol{\pi_S\X(k)}$.

We next deduce (iii) from (i). Let $f:\mathcal W\to\X$ run
through the forms in Theorem~\ref{th:universal}. Let $Z$ be a
connected component of the given geometric scheme cover.
By universality there is a representable finite \'etale map
$\ol{\mathcal W}\to Z$ over $\bar\X$. In particular
$\ol{\mathcal W}$ is a scheme. Thus $\mathcal W$ has
trivial inertia and is an algebraic space. It is geometrically
rationally connected by Proposition~\ref{pr:rc-cover}.
By \cite[Proposition~6.5]{bls16} a succession of blowups
in smooth centres gives a smooth projective variety over $k$.
Applying (i) to this variety and Lemma~\ref{lem:blowup} to
each blowup, we obtain
\eqn{
 \rescl{\mathcal W(k)}=\mathcal W(\Ak)^{\EB}=\mathcal W(\Ak)^{\Br},
}
where the second equality follows from geometric simple
connectedness. Now apply~\eqref{eq:univ-rat}
and~\eqref{eq:univ-bm}.

Conversely, let $V$ be as in (i). Since $V$ is proper and
$\bar V$ is simply connected, (iii) applied to the identity
cover gives (i). If we assume (ii), the product topology gives
\eqn{
 \ol{V(k)}
 =\bigcap_S\pi_S^{-1}\ol{\pi_S V(k)}
 =\bigcap_S\pi_S^{-1}\pi_S\bigl(V(\Ak)^{\Br}\bigr)
 = V(\Ak)^{\Br},
}
where $S$ runs through the finite sets of places and the last
equality follows from the closedness of $V(\Ak)^{\Br}$.
}

In the proof of (ii), a point of $U(k)$ obtained by
approximation in $V$ may reduce into $V\setminus U$ at a
place outside $S$. To deduce Conjecture~\ref{conj:stackct}
by Theorem~\ref{th:scheme-reduction}(ii) one would have to
control these reductions as well. We return to this question in
Section~\ref{sec:norm-ct}.

\subsection{From Deligne--Mumford stacks to Artin stacks}\label{sec:artin-ct}

Let $k$ be a number field. Let $\X$ be a smooth proper Artin stack
over $k$. As in Conjecture~\ref{conj:artin-ct},
$\X(\Ak)$ denotes the restricted product of the sets of local
isomorphism classes. We use the topology of
\cite[Definition~5.0.10]{christensen20top} at each place.
In the definition of $\X(\Ak)^{\EB}$ in
Section~\ref{sec:twists} we take representable torsors under
finite \'etale $k$-groups and the full Brauer group
$H^2_{\et}(-,\Gm)$ on their twists.

We first give an equivalent form of the flatness assumption
in Theorem~\ref{th:intro-artin}. Write $I_{\X}$ for the
inertia stack of $\X$.

\lemm{\label{lem:flat-cover}
Let $\X$ be a geometrically connected algebraic stack of
finite type over $k$ with finite geometric fundamental group.
The geometric universal cover of $\X$ has flat inertia if
and only if there exists a representable finite \'etale
surjection $\mathcal V\to\bar\X$ with $I_{\mathcal V}$ flat
over $\mathcal V$.
}
\pf{
For a representable finite \'etale morphism $h:Z\to Y$ the map
\eqn{
                 I_Z\longrightarrow Z\times_Y I_Y
}
is an open and closed immersion. Indeed an automorphism of
the image of a lift belongs to $I_Z$ precisely when it fixes
the lift in the finite \'etale fibre. This is the equalizer
of two sections of a finite \'etale morphism. Hence flatness
of inertia passes from $Y$ to $Z$. The geometric universal
cover maps by a finite \'etale morphism to any connected
component of $\mathcal V$. This proves sufficiency. For
necessity take the geometric universal cover itself.
}

The cover in Lemma~\ref{lem:flat-cover} need not be a scheme.
For example $BA$ for an abelian variety $A$ of positive
dimension has flat inertia and has no finite \'etale cover
by a scheme, since every such cover over $\kb$ is split.

\thm{[Comparison of the three conjectures, cf.~Theorem~\ref{th:intro-artin}]
\label{th:artin-reduction}\label{cor:artin-comparison}
Fix a number field $k$. The following assertions are equivalent.
\enmt{[(i)]
\item Conjecture~\ref{conj:classicalct} holds over $k$.
\item For every smooth proper geometrically rationally connected
Deligne--Mumford stack $\X/k$ whose geometric universal cover
has flat inertia we have
\eqn{
                    \rescl{\X(k)}=\X(\Ak)^{\EB}.
}
\item The same equality holds for every smooth proper
geometrically rationally connected Artin stack $\X/k$
whose geometric universal cover has flat inertia.
}
Moreover, the following two assertions are equivalent.
\enmt{[(i)]
\setcounter{enumi}{3}
\item Conjecture~\ref{conj:stackct} holds over $k$.
\item Conjecture~\ref{conj:artin-ct} holds over $k$.
}
In {\rm(iv)} and {\rm(v)} we impose no condition on inertia.
}

After finite descent we construct a torsor under an
abelian variety whose total space is a geometrically simply
connected Deligne--Mumford stack. To apply the conjecture
to a twist of this torsor, we have to lift the given adelic
object to the Brauer--Manin set of the twist
(Proposition~\ref{pr:artin-lift}).

\subsubsection{Adelic points and the geometric universal cover}

\lemm{\label{lem:artin-cover}
For $\X$ as in Conjecture~\ref{conj:artin-ct},
$\pi_1^{\et}(\bar\X)$ is finite. We have
\eqn{
 \rescl{\X(k)}\subseteq\X(\Ak)^{\EB}
     =\bigcup_f f\bigl(\mathcal W(\Ak)^{\Br}\bigr),
}
where $f:\mathcal W\to\X$ runs through the $k$-forms of the
geometric universal cover. Each $\mathcal W$ is geometrically
rationally connected.
}
\pf{
We give the changes in the proofs of Lemma~\ref{lem:finite-closed}
and Theorems~\ref{th:universal} and~\ref{th:rc-pi}.
Take a separated model of finite presentation outside finitely
many places \cite[0CN4,0CPZ]{sp}. Its integral points embed
as an open subset of the local points by
\cite[Theorem~11.0.9]{christensen20top}. In particular we may
use the open subsets $K_{T'}(\X)$ of Section~\ref{sec:reduction}.
Morphisms spread out on enlarging $T$ and induce continuous
maps on restricted products.

Let $\mathcal Z$ be $\X$ or a finite \'etale cover of $\X$.
For a model $\mathfrak Z$ put
$\mathfrak Z_{T'}=\mathfrak Z\times_{\cO_{k,T}}\cO_{k,T'}$.
Every $c\in H^2_{\et}(\mathcal Z,\Gm)$ extends after enlarging
$T$, possibly depending on $c$. Indeed the natural map
\eqn{
 \varinjlim_{T'\supseteq T} H^2_{\et}(\mathfrak Z_{T'},\Gm)
               \longrightarrow H^2_{\et}(\mathcal Z,\Gm)
}
is surjective. To see this, take the
nerve of a smooth scheme atlas of finite presentation over the
model. On its terms, which are quasi-compact quasi-separated
algebraic spaces, take in turn \'etale scheme atlases.
On schemes the assertion in all degrees follows from
\cite[09YQ]{sp}, since invertible functions on affine
\'etale charts commute with localization. The assertion
follows on the algebraic spaces and then on the stack by the
descent spectral sequences \cite[0GR0,06XJ]{sp} and exactness
of filtered direct limits. Thus $c$ evaluates to zero on
integral objects outside $T$.

Fix a place $v$ and $z\in\mathcal Z(k_v)$. Let
$p:\mathcal G\to\mathcal Z_{k_v}$ be the $\Gm$-gerbe
of class $c-c(z)$. Then
\eqn{
 \{z'\in\mathcal Z(k_v):c(z')=c(z)\}=p(\mathcal G(k_v)).
}
The image is open by \cite[Theorem~11.0.4]{christensen20top}. Hence
$\mathcal Z(\Ak)^{\Br}$ is closed, without any assumption
on the order of $c$.

For a representable finite \'etale morphism one checks
closedness of the map on local points on smooth scheme
charts as in Lemma~\ref{lem:finite-closed}, using
\cite[Theorem~7.0.7 and Proposition~11.0.3]{christensen20top}.
The pullback of the morphism to such a chart is finite and
the map on local isomorphism classes has finite fibres.
The inverse image of the integral points consists of the
integral points at all good places by the valuative criterion.
The product argument of that lemma applies. A finite torsor
and its action spread out by descent on the atlas. Only
finitely many twists have image meeting a fixed $K_{T'}(\X)$
by Hermite--Minkowski as in Section~\ref{sec:twists}.
Thus every $D_p(\X)$ is closed and contains $\X(k)$.

For finiteness of the fundamental group let $b$ be the number
of connected components of the geometric generic fibre of
$e=(F_0,F_1):T\to\bar\X^2$. This fibre is a nonempty
algebraic space of finite type. If $V\to\bar\X$ is a
connected finite \'etale Galois cover with group $G$, then
\eqn{
             T\times_{\bar\X^2}V^2\simeq P\times G,
             \qquad P=F_0^*V\simeq F_1^*V,
}
as in Proposition~\ref{pr:rc-cover}. Each summand dominates
$V^2$, since it dominates $\bar\X^2$ and $V^2$ is integral
and finite over $\bar\X^2$. Taking the fibre at a geometric
generic point of $V^2$ gives $|G|\le b$. This proves finiteness.
The proof of Proposition~\ref{pr:rc-cover} also gives geometric
rational connectedness of the covers. Finally the proof of
\eqref{eq:univ-bm} uses only the torsor of orderings of a
finite \'etale cover and Lemma~\ref{lem:finite-components}.
For the descent to a finite extension of $k$ one uses a smooth
atlas and its relation in place of an \'etale atlas.
}

\subsubsection{Classifying stacks of abelian varieties}

For an abelian variety $A/k$ put
\eqn{
 \Sha(A/k)=\ker\biggl(H^1(k,A)\longrightarrow
                              \prod_v H^1(k_v,A)\biggr),
 \qquad T_\ell\Sha(A/k)=\varprojlim_n\Sha(A/k)[\ell^n],
}
with transition maps given by multiplication by $\ell$.
Write $A^\vee$ for the dual abelian variety and $M^D$ for the
Pontryagin dual of a locally compact abelian group $M$.

\prop{\label{pr:ba-defect}
For every abelian variety $A/k$,
\eqn{
 BA(\Ak)^{\EB}=BA(\Ak)^{\Br},\qquad
 \frac{BA(\Ak)^{\Br}}{\rescl{BA(k)}}\simeq
              \left(\prod_\ell T_\ell\Sha(A^\vee/k)\right)^D .
}
}
\pf{
Every finite \'etale torsor on $BA$ comes from $k$ by
connectedness of $A$. As in Example~\ref{eg:artin-ct},
$BA(\Ak)=\bigoplus_v H^1(k_v,A)$ is discrete. By
\cite[Proposition~6.6 and Lemmas~6.8 and~6.9]{dhillon26},
\eqn{
          \Br(BA)=\Br k\oplus A^\vee(k).
}
A point $P\in A^\vee(k)$ gives the gerbe of liftings to
the extension of $A$ by $\Gm$ corresponding to $P$. Its
evaluation on an $A$-torsor over $k_v$ gives the local Tate
pairing with $P$.

Put $T_\ell\mathrm{Sel}(A^\vee)=
\varprojlim_n\mathrm{Sel}_{\ell^n}(A^\vee/k)$. Dualizing
the main theorem of Gonz\'alez-Avil\'es and Tan
\cite{gat07} prime by prime and applying local duality, we have
an exact sequence
\eqn{
 H^1(k,A)\longrightarrow\bigoplus_v H^1(k_v,A)
 \longrightarrow\left(\prod_\ell T_\ell\mathrm{Sel}(A^\vee)\right)^D
 \longrightarrow0.
}
At the infinite places we use the component groups of
$A^\vee(k_v)$. The restriction of the second map to evaluation
on $A^\vee(k)$ is the sum of the local pairings above. By
Kummer we have
\eqn{
 0\to A^\vee(k)^\wedge_\ell\to T_\ell\mathrm{Sel}(A^\vee)
            \to T_\ell\Sha(A^\vee/k)\to0,
}
where the first term is the $\ell$-adic completion. Indeed
the transition maps on $A^\vee(k)/\ell^n$ are surjective.
Since $A^\vee(k)$ is dense in $\prod_\ell A^\vee(k)^\wedge_\ell$,
the assertion follows by duality.
}

\subsubsection{Rigidification by the connected stabilizers}

\lemm{\label{lem:artin-rigid}
Let $\mathcal W$ be smooth and proper over $k$. The identity
components of its geometric stabilizers form a smooth proper
normal subgroup $I^\circ\subset I_{\mathcal W}$. Rigidification
by $I^\circ$ gives a gerbe
\eqn{
                  r:\mathcal W\longrightarrow\mathcal Y
}
over a smooth proper Deligne--Mumford stack. Its band is an
abelian scheme over $\mathcal Y$. Pullback by $r$ induces an
equivalence on finite \'etale covers. If $I_{\mathcal W}$ is
flat over $\mathcal W$, then $I_{\mathcal Y}$ is flat over
$\mathcal Y$.
}
\pf{
We first work over $\kb$. Pull the inertia back to a smooth
integral scheme chart $U$ of $\mathcal W$ and denote it by
$I\to U$. Let $\eta$ be the generic point of $U$ and
$d=\dim I_\eta^\circ$. Fix a prime $\ell$ prime to the order
of $\pi_0(I_{\bar\eta})$. For $u\in U(\kb)$ the lifting
argument in Lemma~\ref{lem:generic-dm} applies to every
$g\in I_u^\circ[\ell](\kb)$. It uses only that $I_u^\circ$
acts trivially on the tangent space. Over the fraction field
of $\widehat{\cO}_{U,u}$ these lifts are distinct by
separatedness and belong to the identity component by the
choice of $\ell$. Thus
\eqn{
              \ell^{2\dim I_u^\circ}\le\ell^{2d}.
}
By properness and upper semicontinuity of fibre dimension
all fibres of $I$ have dimension $d$.

Let $J\subset I$ be the reduced closure of $I_\eta^\circ$.
It contains the identity section and has geometrically
connected fibres. Indeed in the Stein factorization of
$J\to U$ the finite morphism is birational, hence an
isomorphism by normality of $U$ \cite[0A1B]{sp}.
Every geometric fibre of $J$ has dimension at least $d$
and is contained in the identity component of the corresponding
fibre of $I$. The latter is integral of dimension $d$, so
the two coincide as schemes. At a closed point $z\in J$,
\eqn{
 \dim U+d=\dim_z J\le\dim T_zJ\le\dim T_zI\le\dim U+d.
}
The last inequality follows by taking the kernel of the
differential to $U$. Thus $J$ is smooth and the differential
of $J\to U$ is surjective. Hence $J\to U$ is smooth.
The fibre description and reducedness after smooth base
change give compatibility on overlaps. The group operations
on $J$ and commutativity may also be checked on geometric
fibres since $J\times_U J$ is reduced. Conjugation by arrows
of the smooth groupoid preserves $J$. We obtain by descent
the required closed normal subgroup over $k$.

Apply \cite[Theorem~A.1]{aov08}. The morphism $r$ is a
smooth gerbe. Conjugation by $I^\circ$ on itself is trivial,
so $I^\circ$ descends to the band on $\mathcal Y$. On
scheme charts it is an abelian scheme by
\cite[Ch.~I, Theorem~1.9]{fc90}. The stack $\mathcal Y$
is smooth and universally closed over $k$.

To check separatedness we may work locally on the base of
the two objects and take lifts $w,w'$ to $\mathcal W$.
By rigidification,
\eqn{
 \underline{\operatorname{Isom}}_{\mathcal Y}(r(w),r(w'))
 \simeq
 \underline{\operatorname{Isom}}_{\mathcal W}(w,w')/I^\circ_w .
}
The quotient is universally closed and of finite type since
the space of isomorphisms on $\mathcal W$ is proper. Its
diagonal is closed, since its inverse image on the product
of the covering spaces is given by the closed condition
$\varphi^{-1}\psi\in I^\circ_w$.
Thus $\mathcal Y$ is proper. Its geometric stabilizers are
finite, hence it is Deligne--Mumford.
The map $I_{\mathcal W}\to r^*I_{\mathcal Y}$ is an
$I^\circ$-torsor, giving the assertion on flatness.
Finally, locally on $\mathcal Y$ a finite \'etale cover of
the gerbe is a finite \'etale space endowed with an action
of the band. This action is trivial by connectedness of
the fibres. The equivalence follows by descent.
}

\lemm{\label{lem:artin-constant}
Suppose in Lemma~\ref{lem:artin-rigid} that $\mathcal W$ is
geometrically rationally connected and
$\pi_1^{\et}(\ol{\mathcal W})=1$. Then $\mathcal Y$ has
the same properties and the band of $r$ is $A_{\mathcal Y}$
for an abelian variety $A/k$.
}
\pf{
Compose the two-point family with $r$ and apply
Lemma~\ref{lem:artin-rigid} over $\kb$. Write $\mathcal A$
for the band. Each $\mathcal A[n]$ is constant over
$\ol{\mathcal Y}$.

We first consider an abelian scheme $p:D\to\PP^1$ over an
algebraically closed field of characteristic zero. For every
geometric closed point $t$ and $n\ge1$, restriction gives
\eqn{
               H^1(D,\mu_n)\xra{\sim}H^1(D_t,\mu_n).
}
Indeed $R^1p_*\mu_n$ is constant by smooth proper base change
and simple connectedness. In the low degree terms of Leray
we have $H^1(\PP^1,\mu_n)=0$ and $p^*$ on $H^2$ is injective
by the zero section. Thus $\Pic^0 D\to\Pic^0 D_t$ induces
an isomorphism on all Tate modules by Kummer and finite
generation of the N\'eron--Severi groups. It is therefore an
isomorphism. By duality any two fibres are isomorphic.

Take a geometric generic object $\omega$ of $\ol{\mathcal Y}$.
There is a $y\in\ol{\mathcal Y}(\kb)$ such that a member of
the two-point family joins $y$ to $\omega$ after extension of
the field of $\omega$. Indeed the image of the evaluation
contains a dense open in $\ol{\mathcal Y}^2$. Choose $y$ so
that the corresponding slice of this open is nonempty.
It follows that $\mathcal A_\omega$ is isomorphic to the
base change of $A_0=\mathcal A_y$. An isomorphism over an
extension descends to the algebraically closed field of
$\omega$ by spreading out the isomorphism and its inverse
and specializing.

Fix such a group isomorphism. Its restrictions to the $n$-torsion
extend uniquely to isomorphisms of the constant finite
\'etale groups on $\ol{\mathcal Y}$. On each integral
\'etale scheme chart of $\ol{\mathcal Y}$ the resulting
geometric generic isomorphism descends to the generic point.
Indeed all its conjugates agree on torsion, which is Zariski
dense. The isomorphism and its inverse extend over the chart
by the extension
theorem for abelian schemes \cite[\S8.4, Corollary~6]{blr90},
applied to the two smooth source schemes over the regular
chart. The extensions agree on overlaps since they agree on
all torsion and the charts are reduced. We obtain
\eqn{
       \mathcal A_{\ol{\mathcal Y}}\simeq (A_0)_{\ol{\mathcal Y}}.
}
Any homomorphism between two constant abelian schemes on
$\ol{\mathcal Y}$ is constant, as is seen by restriction
to $y$ and comparison on all torsion. The variety $A_0$,
the isomorphism and its inverse are defined over a finite
Galois extension $L/k$ by finite presentation. Thus the
descent isomorphisms on $\mathcal Y_L$ come from $L$, and
Galois descent for the projective variety $A_0$ gives the
required $A/k$.
}

\subsubsection{Reduction of the band to a finite subgroup}

Let $\mathcal Y$ be a smooth proper geometrically rationally
connected Deligne--Mumford stack over $k$ with
$\pi_1^{\et}(\ol{\mathcal Y})=1$. Let $r:\mathcal W\to\mathcal Y$
be a gerbe banded by an abelian variety $A/k$.

\lemm{\label{lem:artin-finite}
If $\mathcal W(\Ak)\ne\varnothing$, there are a finite subgroup
$H\subset A$, an $H$-gerbe $q:\mathcal F\to\mathcal Y$ and a
morphism $p:\mathcal F\to\mathcal W$ inducing $H\hra A$ on
bands. The morphism $p$ is a torsor under $C=A/H$. The stack
$\mathcal F$ is smooth, proper, geometrically rationally
connected and geometrically simply connected. Its inertia
is flat if that of $\mathcal Y$ is flat.
}
\pf{
We first show that $H^i(\mathcal Y,A)$ is torsion for $i=1,2$.
Let $j:\mathcal G_\eta\to\mathcal Y$ be the generic residual
gerbe. We have $j_*A_{\mathcal G_\eta}=A_{\mathcal Y}$ by
\cite[\S8.4, Corollary~6]{blr90} on regular \'etale scheme
charts. On each such integral chart the pullback of
$\mathcal G_\eta$ is its generic point. Thus
$R^1j_*A_{\mathcal G_\eta}$ is a torsion sheaf, since
$H^1(L,A)$ is torsion for a field $L$. Its global sections
are torsion by quasi-compactness. The generic gerbe has a
finite \'etale cover by the spectrum of a field, so
$H^i(\mathcal G_\eta,A)$ is torsion for $i>0$ by restriction
and corestriction. By the low degree exact sequence for $j$,
\eqn{
 H^1(\mathcal Y,A)\hra H^1(\mathcal G_\eta,A)\longrightarrow
 H^0(\mathcal Y,R^1j_*A_{\mathcal G_\eta})\longrightarrow
 H^2(\mathcal Y,A)\longrightarrow H^2(\mathcal G_\eta,A),
}
both groups in question are torsion.
The same proof over $\kb$ and the vanishing of
$H^1(\ol{\mathcal Y},A[n])$ for all $n$ give
$H^1(\ol{\mathcal Y},A)=0$.

Take $n$ killing $\alpha=[\mathcal W]\in H^2(\mathcal Y,A)$
and lift it to $b\in H^2(\mathcal Y,A[n])$. Over $\kb$ the
lift is unique. Let $H\subset A[n]$ be the annihilator of
the kernel of
\eqn{
 \Hom_{\kb}(A[n],\mu_n)\longrightarrow H^2(\ol{\mathcal Y},\mu_n),
                    \qquad \chi\mpt\chi_*\bar b .
}
This subgroup is defined over $k$. The image of $\bar b$
in $H^2(\ol{\mathcal Y},A[n]/H)$ is zero. Indeed embed
$A[n]/H$ over $\kb$ into a power of $\mu_n$. The map on
$H^2$ is injective since the cokernel has vanishing $H^1$.
By Hochschild--Serre and $H^1(\ol{\mathcal Y},A[n]/H)=0$,
the image of $b$ comes from $H^2(k,A[n]/H)$. Applying
$A[n]/H\hra C$, we see that for the quotient map $u:A\to C$,
\eqn{
 u_*\alpha\in
 \im\bigl(H^2(k,C)\longrightarrow H^2(\mathcal Y,C)\bigr).
}
Evaluating at the images of local objects of $\mathcal W$
shows that the class in $H^2(k,C)$ is everywhere locally
trivial, hence zero by \cite[I, Corollary~6.24]{milneadt}.
Choose a lift $\beta\in H^2(\mathcal Y,H)$ of $\alpha$.
Identify the pushout of its gerbe $\mathcal F$ by $H\hra A$
with $\mathcal W$. Since $H\to C$ is zero, the further
pushout to $C$ is canonically neutral. Thus we obtain a
map $\mathcal W\to BC$ and a Cartesian square
\eqn{
 \xymatrix{
 \mathcal F\ar[r]^-p\ar[d]&\mathcal W\ar[d]\\
 \Spec k\ar[r]&BC .
 }
}
Indeed this is the square for $BH\to BA$ locally over
$\mathcal Y$. In particular $p$ is a $C$-torsor.

The image of $\bar\beta$ in $H^2(\ol{\mathcal Y},A[n])$ is
$\bar b$ by uniqueness. Every character of $H$ over $\kb$
extends to $A[n]$. Thus the last map in
\eqn{
 0\to H^1(\ol{\mathcal F},\mu_n)\to
 \Hom_{\kb}(H,\mu_n)\xra{\chi\mapsto\chi_*\bar\beta}
 H^2(\ol{\mathcal Y},\mu_n)
}
is injective. The geometric fundamental group of $\mathcal F$
is a quotient of $H(\kb)$. Indeed the image of $H(\kb)$
is normal since the band is constant over $\kb$, and
finite \'etale covers with trivial $H$-action descend to
$\ol{\mathcal Y}$. Hence $\ol{\mathcal F}$ is simply connected.

The gerbe is smooth and proper over $\mathcal Y$. To lift
the two-point family on $\ol{\mathcal Y}$, precompose on
$\PP^1$ with $z\mapsto z^n$. Over a geometric generic point
of the parameter scheme this kills the class in
$H^2(\PP^1,H)$ by the degree formula. A lift is defined
over a finite extension of the function field and spreads
out over a smooth integral parameter scheme dominant over
the original one. The two evaluations are still dominant as
a pair since the power map fixes $0,1$ and a gerbe induces
a homeomorphism on underlying spaces after every base change.
Finally $I_{\mathcal F}\to q^*I_{\mathcal Y}$ is an
$H$-torsor, which proves the assertion on flatness.
}

\subsubsection{The Brauer group of the finite gerbe}

Keep $H\hra A$, $C=A/H$ and
$\mathcal F\xra{p}\mathcal W\xra{r}\mathcal Y$ as in
Lemma~\ref{lem:artin-finite}. Put $\widehat H=\Hom(H,\Gm)$
for the Cartier dual. We use the dual isogeny sequence
\eq{\label{eq:artin-dual}
 0\longrightarrow\widehat H\xra{i}C^\vee
                       \longrightarrow A^\vee\longrightarrow0.
}
Here $i$ sends a character to the line bundle obtained by
pullback along $C\to[C/A]=BH$, where $A$ acts by translations
through $A\to C$. This fixes the convention for characters.

\lemm{\label{lem:artin-edge}
There is an exact sequence
\eqn{
 \Br\mathcal Y\xra{q^*}\Br\mathcal F
       \xra{\theta}H^1(k,\widehat H).
}
For $t=i_*\theta:\Br\mathcal F\to H^1(k,C^\vee)$ we have
$\ker t\subseteq p^*\Br\mathcal W$.
}
\pf{
We first show that every $c\in\Br\mathcal F$ vanishes
\'etale locally over $\mathcal Y$, including the case of
noncyclic $H$.
Represent $c$ by a $\Gm$-gerbe $\mathcal L\to\mathcal F$.
Over $\kb$, for $h\in H(\kb)$ consider on $\ol{\mathcal F}$
the $\Gm$-torsor $L_h$ of liftings of $h$ to an automorphism
of an object of $\ol{\mathcal L}$. The torsor is independent
of the object by descent, since any two identifications
differ by a central scalar. Multiplication gives
\eqn{
               L_h\otimes L_{h'}\simeq L_{h+h'} .
}
Thus $L_h$ is trivial since $\Pic\ol{\mathcal F}$ has no
torsion by Kummer and geometric simple connectedness.
The action of $h'$ on $L_h$ is conjugation by a lift of
$h'$, so all such liftings commute.

Consequently the relative inertia of $\mathcal L$ over
$\mathcal Y$ is commutative. It descends along the composite
gerbe $\mathcal L\to\mathcal Y$ to an extension
\eq{\label{eq:artin-E}
 1\longrightarrow\Gm\longrightarrow E\longrightarrow H
                      \longrightarrow1
}
on $\mathcal Y$. This extension splits \'etale locally.
Indeed after making $H$ constant one lifts generators of
its cyclic factors and corrects their powers by taking roots
in $\Gm$. Trivializing the $E$-gerbe and choosing such a
splitting makes $\mathcal L\to\mathcal F$ neutral.

Locally on $BH$ we see that $q_*\Gm=\Gm$ and
$R^1q_*\Gm=\widehat H$. We have just proved that $c$ lies in
the kernel of
\eqn{
             \Br\mathcal F\longrightarrow H^0(\mathcal Y,R^2q_*\Gm).
}
The exact sequence follows from Leray since
$H^1(\mathcal Y,\widehat H)=H^1(k,\widehat H)$. The edge $\theta(c)$ is the class of
the torsor of splittings of~\eqref{eq:artin-E}. In fact the
sheaf of local isomorphism classes of neutralizations gives
the edge \cite[\S3.4.5]{ar23gerbes}. A neutralization induces
a splitting on relative inertia, and tensoring by a line
bundle changes the splitting by its character. This identifies
the two torsors. In particular $E$ comes from $k$, since the
split extension has automorphism group $\widehat H$ with
the two ends fixed.

Suppose $t(c)=0$. By~\eqref{eq:artin-dual}, $\theta(c)$ is
the boundary of some $P\in A^\vee(k)$. Let $A_P$ be the
corresponding extension of $A$ by $\Gm$. A splitting of
$A_P$ over $H$ gives an extension of $C$ by taking the
quotient by the image of the splitting, and conversely a
lift of $P$ to $C^\vee$ gives such a splitting. Thus, up to
replacing $P$ by $-P$ according to the character convention,
$E\simeq A_P\times_A H$ as extensions. Pushing the $E$-gerbe
$\mathcal L$ out by $E\to A_P$ gives a square
\eqn{
 \xymatrix{
 \mathcal L\ar[r]\ar[d]&\mathcal L'\ar[d]\\
 \mathcal F\ar[r]^-p&\mathcal W .
 }
}
The right arrow is a $\Gm$-gerbe since the pushout by
$A_P\to A$ is the pushout of $\mathcal F$ by $H\to A$.
The square is Cartesian, as one checks after trivializing
the gerbes, using $BE=BH\times_{BA}BA_P$. This proves the
assertion about $\ker t$.
}

\subsubsection{Twisting and the Cassels--Tate pairing}

For $\sigma\in H^1(k,C)$ take a $C$-torsor $P_\sigma$
of class $\sigma$ and put $\mathcal D_\sigma=[P_\sigma/A]$.
This is the $H$-gerbe of liftings of $P_\sigma$ to $A$.
An object $d$ consists of an $A$-torsor $Q_d$ with an
identification of the induced $C$-torsor with $P_\sigma$.
Write
\eqn{
 \mathcal F_\sigma=\mathcal F+\mathcal D_\sigma,\qquad
 p_\sigma:\mathcal F_\sigma\longrightarrow\mathcal W,\qquad
                  f+d\longmapsto p(f)\otimes Q_d .
}
The sum denotes pushout of the product over $\mathcal Y$
by addition on $H$, with $\mathcal D_\sigma$ pulled back
from $k$. The displayed map descends since the two maps on
bands are the same inclusion $H\hra A$. We use the action
of $C$ on the trivializations of a $C$-torsor by translation
on the target. With this convention, for an object $x$ of
$\mathcal W$,
\eq{\label{eq:artin-twist}
                   (\mathcal F_\sigma)_x
                    \simeq\mathcal F_x+P_\sigma .
}
Indeed if $C_x$ is the torsor classified by $x$ under
$\mathcal W\to BC$, the two fibres parametrize isomorphisms
from $C_x$ to $C$ and to $P_\sigma$, respectively. A
trivialization $u:C_x\to C$ and $z\in P_\sigma$ give the
isomorphism $a\mapsto z+u(a)$. Also addition of the lifting
torsors induces
$\mathcal D_\sigma+\mathcal D_\tau\simeq\mathcal D_{\sigma+\tau}$
compatibly with the maps to $BA$. Thus successive twists
add their classes in~\eqref{eq:artin-twist}.
All the geometric assertions of
Lemma~\ref{lem:artin-finite} hold for $\mathcal F_\sigma$.

\prop{\label{pr:artin-lift}
Suppose that Conjecture~\ref{conj:artin-ct} holds for $BC$,
where $C=A/H$. Then
\eqn{
 \mathcal W(\Ak)^{\Br}
     =\bigcup_{\sigma\in H^1(k,C)}
                    p_\sigma\bigl(\mathcal F_\sigma(\Ak)^{\Br}\bigr).
}
}
\pf{
Let $x\in\mathcal W(\Ak)^{\Br}$ and let $a:\mathcal W\to BC$
be the morphism in the Cartesian square in the proof of
Lemma~\ref{lem:artin-finite}. With the action used in
\eqref{eq:artin-twist}, we have
\eqn{
 \mathcal F_{x_v}=\operatorname{Isom}_C(C_{x_v},C),
 \qquad [\mathcal F_{x_v}]=-[C_{x_v}].
}
Thus $p$ is classified by $B[-1]\circ a$, which takes $x$
to $BC(\Ak)^{\Br}$.
By hypothesis and Proposition~\ref{pr:ba-defect} this set is
the image of $BC(k)$, since $BC(\Ak)$ is discrete. Moreover
$T_\ell\Sha(C^\vee/k)=0$ for every $\ell$ by the same proposition.
Thus the fibres $\mathcal F_{x_v}$ are the localizations of a
$C$-torsor over $k$. Twisting by the opposite class in~\eqref{eq:artin-twist}
we may suppose that $x$ lifts to $y\in\mathcal F(\Ak)$.
Indeed local lifts are integral at the good places where $x$
is integral, by properness of the torsor, which spreads out
as a torsor under an abelian scheme. We keep the notation
$p,\mathcal F$ for this first twist.

Write $\langle y,c\rangle$ for the sum of local invariants
of $c\in\Br\mathcal F$ at $y$. By Lemma~\ref{lem:artin-edge}
we have a homomorphism
\eqn{
 \lambda:M=t(\Br\mathcal F)\longrightarrow\Q/\Z,\qquad
                 t(c)\longmapsto\langle y,c\rangle,
}
since $x$ is orthogonal to $\Br\mathcal W$. We first choose the twist so that $\lambda$ vanishes on
$K=M\cap\Sha(C^\vee/k)$ and then change the lift of $x$.

Let $\sigma\in\Sha(C/k)$ and take $z=(z_v)\in P_\sigma(\Ak)$.
Write $d(z)$ for its image in $\mathcal D_\sigma(\Ak)$.
The underlying $A$-torsors are canonically trivial, so
$y'=y+d(z)$ is an adelic lift of $x$ to $\mathcal F_\sigma$.
Write $\theta_\sigma,t_\sigma$ for the maps of
Lemma~\ref{lem:artin-edge} on this gerbe. We claim that
\eq{\label{eq:artin-change}
 \im\theta_\sigma=\im\theta,\qquad
 \langle y',c'\rangle-\langle y,c\rangle
                    =\langle z,a\rangle
}
for $\theta_\sigma(c')=\theta(c)=\chi$, where
$a\in\Br_1 P_\sigma$ has Hochschild--Serre image the image
of $i_*\chi$ under
\eqn{
 H^1(k,C^\vee)=H^1(k,\Pic^0\bar P_\sigma)
                       \longrightarrow H^1(k,\Pic\bar P_\sigma).
}

Indeed let $E$ be the extension~\eqref{eq:artin-E}
corresponding to $\chi$. The class of $\mathcal D_\sigma$
lifts to $H^2(k,E)$ since $H^3(k,\Gm)=0$. Thus we have a
$\Gm$-gerbe on $\mathcal D_\sigma$ of class $c_\sigma$
with edge $\chi$. Adding the two $E$-gerbes over $\mathcal Y$
lifting $\mathcal F$ and $\mathcal D_\sigma$ gives a lift
of $\mathcal F_\sigma$ with the same extension $E$.
This proves one inclusion on edge images, and twisting back
gives the other. For any $c'$ as above, on
$\mathcal F\times_k\mathcal D_\sigma$ the class
\eqn{
       {+}^*c'-\operatorname{pr}_1^*c-
                        \operatorname{pr}_2^*c_\sigma
}
comes from $\Br\mathcal Y$. Indeed all three classes are
zero locally over $\mathcal Y$ and the difference has edge
$(\chi,\chi)-(\chi,0)-(0,\chi)=0$ for the $H\times H$-gerbe.
Its evaluation sums to zero since $r(x)\in\mathcal Y(\Ak)^{\Br}$.
Take $a$ to be the pullback of $c_\sigma$ to $P_\sigma$.
Over $\kb$ the map $P_\sigma\to\mathcal D_\sigma$ identifies
with $C\to[C/A]$ on choosing an origin. Thus $a$ is
geometrically trivial and its stated image follows by
functoriality of the edge, since pullback on characters is
$i$ and translation is trivial on $\Pic^0$. This proves
\eqref{eq:artin-change}.

For $\eta=i_*\chi\in K$, Manin's formula
\cite[Th\'eor\`eme~6]{manin71} gives
\eqn{
                 \langle z,a\rangle
                      =\langle\sigma,\eta\rangle_{\rm CT},
}
where we take this sign for the Cassels--Tate pairing.
The group $K$ is finite, being killed by the exponent of
$H$ and contained in the Tate--Shafarevich group, whose
$n$-torsion is finite for every $n$ by finiteness of the
$n$-Selmer group. The right kernel of the Cassels--Tate
pairing is the maximal divisible subgroup by
\cite[I, Theorem~6.26(a)]{milneadt}. If this subgroup were
nonzero, it would contain an element of order $\ell$ for
some prime $\ell$. Successive $\ell$-division in the subgroup
would give a nonzero element of $T_\ell\Sha(C^\vee/k)$.
Hence $\Sha(C/k)\to K^D$ is surjective by
duality for finite groups. Choose $\sigma$ inducing
$-\lambda|_K$. By~\eqref{eq:artin-change} the new
homomorphism on $M$ vanishes on $K$.

We may now assume that $\lambda$ vanishes on $K$.
In~\eqref{eq:artin-change} take $\sigma=0$, $P_0=C$ and
normalize $a$ at the origin. Translation of $y$ by
$b=(b_v)\in C(\Ak)$ changes its value on $c$ by
\eqn{
 \langle y+b,c\rangle-\langle y,c\rangle
        =\sum_v\langle b_v,t(c)_v\rangle_v
}
by compatibility with the local Tate pairing
\cite[\S4, (4.1)]{creutz20}, applied to $[b_v]-[0]$.
The homomorphism $-\lambda$ on $M/K$ extends to
$\bigoplus_v H^1(k_v,C^\vee)$ by divisibility of $\Q/\Z$.
Here localization takes values in the direct sum by good
reduction and Lang's theorem. By local duality
\cite[I, Theorem~3.2]{milneadt} the extension is given by
some $b_v\in C(k_v)$ at each place, taking representatives
of the components at the real places. Since $C$ is proper,
$b\in C(\Ak)$. Thus $y+b$ is orthogonal to $\Br\mathcal F$
and still maps to $x$. The reverse inclusion follows from
functoriality.
}

\subsubsection{Proof of the comparison theorem}

\prop{[Reduction to classifying stacks of abelian varieties]
\label{pr:artin-reduction}
Suppose that Conjecture~\ref{conj:stackct} holds over $k$.
Then Conjecture~\ref{conj:artin-ct} holds over $k$ if and
only if it holds for $BA$ for all abelian varieties $A/k$.
The same assertion holds on restricting both conjectures to
stacks whose geometric universal cover has flat inertia.
}
\pf{
Necessity follows since $BA$ is geometrically simply connected
with flat inertia and satisfies the two-point condition.
Conversely suppose that the assertion holds for every $BA$.
Let $\X$ be as in Conjecture~\ref{conj:artin-ct}, with the
flatness assumption in the restricted case. Take
$x\in\X(\Ak)^{\EB}$. By
Lemma~\ref{lem:artin-cover} we may lift $x$ to
$w\in\mathcal W(\Ak)^{\Br}$ on a form of the geometric
universal cover. By Lemmas~\ref{lem:artin-rigid}
and~\ref{lem:artin-constant} we have an $A$-gerbe
$r:\mathcal W\to\mathcal Y$ as above. Take $H\subset A$
as in Lemma~\ref{lem:artin-finite}. Applying our hypothesis
to $B(A/H)$, we obtain by Proposition~\ref{pr:artin-lift}
a diagram
\eqn{
 \xymatrix{
 \mathcal F_\sigma\ar[r]^-{p_\sigma}\ar[dr]_{q_\sigma}
    &\mathcal W\ar[d]^r\ar[r]^-f&\X\\
    &\mathcal Y
 }
}
and $y\in\mathcal F_\sigma(\Ak)^{\Br}$ above $w$.
Since $\ol{\mathcal F_\sigma}$ is simply connected,
$y\in\mathcal F_\sigma(\Ak)^{\EB}$. If $\ol{\mathcal W}$
has flat inertia, so does $\ol{\mathcal F_\sigma}$.
Thus in either case Conjecture~\ref{conj:stackct} applied
to $\mathcal F_\sigma$ gives $y\in\rescl{\mathcal F_\sigma(k)}$.
Applying $fp_\sigma$ gives $x\in\rescl{\X(k)}$. The other inclusion is
Lemma~\ref{lem:artin-cover}.
}

\pf{[Proof of Theorem~\ref{th:artin-reduction}]
The equivalence of (i) and (ii) follows from
Theorem~\ref{th:norm-ct}(i),(ii). By restriction to
Deligne--Mumford stacks, (iii) implies (ii) and (v)
implies (iv).

Let $A/k$ be an abelian variety. By \cite{oai26sha} the group
$\Sha(A^\vee/k)$ is finite. If $\ell^a$ kills its
$\ell$-primary subgroup and $(c_n)_n\in T_\ell\Sha(A^\vee/k)$,
then $c_n=\ell^a c_{n+a}=0$ for all $n$. Hence
Proposition~\ref{pr:ba-defect} gives
\eqn{
           \rescl{BA(k)}=BA(\Ak)^{\Br}=BA(\Ak)^{\EB}.
}
Apply Proposition~\ref{pr:artin-reduction} with the flatness
assumption to deduce (iii) from (ii), and without it to
deduce (v) from (iv).
}

In particular, using \cite{oai26sha}, the first inclusion
in Example~\ref{eg:artin-ct} is an equality by
Proposition~\ref{pr:ba-defect}. Thus for that elliptic curve
\eqn{
 \rescl{BE(\Q)}=BE(\A_\Q)^{\EB}
              =BE(\A_\Q)^{\Br}\subsetneq BE(\A_\Q)^{\Br_\tor}.
}

\rk{\label{rk:artin-input}
In \cite{oai26sha}, the statement
\texttt{SAV.AbVar.finite\_tateShafarevich} in
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/ComparatorChallenges/ShaAV.lean}{\texttt{ShaAV.lean}}
uses the discrete module $A(\kb)$ for local restriction
in degree one. Fix $\kb\hra\ol{k_v}$.
We have
\eqn{
 \ker\bigl(H^1(k,A)\to H^1(k_v,A(\kb))\bigr)
     =\ker\bigl(H^1(k,A)\to H^1(k_v,A)\bigr).
}
Indeed, if an $A$-torsor
$P/k$ has a $k_v$-point, it has a point over $k_v\cap\kb$.
To see this, take an \'etale map to affine space over $k$
on a neighbourhood of the given point and use the local
inverse function theorem and density of $k$ in $k_v$.
A local point above a $k$-point of affine space is algebraic
over $k$ since the map is quasi-finite. This gives the
required fixed point in $P(\kb)$. The converse is immediate.
For the finite places see also \cite[I, Remark~3.10(a)]{milneadt}.
}

\subsubsection{Gerbes over a fixed base}

\cor{\label{cor:artin-gerbes}
Let $\mathcal B$ be a smooth proper geometrically rationally
connected Deligne--Mumford stack over $k$. Suppose that
Conjecture~\ref{conj:stackct} holds for every finite gerbe over
every $k$-form of its geometric universal cover over $\mathcal B$.
Using \cite{oai26sha}, Conjecture~\ref{conj:artin-ct} holds
for every gerbe $\X\to\mathcal B$ which is \'etale locally
of the form $BG$ for a smooth proper group $G$.
In particular this holds over any smooth proper geometrically
integral retract rational variety.
}
\pf{
The stack $\X$ is smooth and proper, as is seen locally over
$\mathcal B$. Since the stabilizers of $\mathcal B$ are finite,
the connected stabilizers of $\X$ are relative stabilizers.
Thus rigidification as in Lemma~\ref{lem:artin-rigid} gives
\eqn{
                \X\longrightarrow\mathcal B_0
                          \longrightarrow\mathcal B
}
with the second arrow a finite gerbe, locally $B\pi_0(G)$.
Here $\pi_0(G)$ is finite \'etale by smoothness and properness.
By Lemma~\ref{lem:rc-steps}, $\mathcal B_0$ is geometrically
rationally connected. Over a geometric generic member of its
two-point family, the band of the first gerbe is an abelian
scheme on $\PP^1$. It is constant by the argument of
Lemma~\ref{lem:artin-constant}, since $\PP^1$ is simply
connected. Its gerbe class is torsion by the first paragraph
of the proof of Lemma~\ref{lem:artin-finite} applied to
$\PP^1$. A Kummer lift is killed by a power map on the line.
Spreading out as in that lemma proves geometric rational
connectedness of $\X$.

In the proof of Proposition~\ref{pr:artin-reduction}, the cover
$\mathcal W\to\X$ is pulled back from a finite \'etale cover
$\mathcal Y\to\mathcal B_0$ by Lemma~\ref{lem:artin-rigid}.
We have a commutative diagram
\eqn{
 \xymatrix{
 \mathcal Y\ar[r]\ar[d]&\mathcal B_0\ar[d]\\
 \mathcal B'\ar[r]&\mathcal B
 }
}
where $\mathcal Y\to\mathcal B'$ is a finite gerbe and
$\mathcal B'\to\mathcal B$ a finite \'etale cover.
Indeed locally a finite cover of $BD$ for a finite group $D$
is $[S/D]$ for a finite $D$-set $S$. The orbit sets descend
to $\mathcal B'$ and over an orbit the quotient is the
classifying stack of a stabilizer. Since $\ol{\mathcal Y}$
is connected and simply connected, so is $\ol{\mathcal B'}$.
Thus $\mathcal B'$ is a form of the geometric universal
cover. The composite $\mathcal F_\sigma\to\mathcal Y\to\mathcal B'$
is a finite gerbe, since its relative stabilizers are
extensions of finite \'etale groups. The hypothesis therefore
suffices for the last step of the proof.

For a smooth proper retract rational variety $X$, $\bar X$
is simply connected. Indeed the retraction from an open
of projective space extends off a closed subset of codimension
at least two by properness. Any finite \'etale cover pulls
back there to a trivial cover by purity, hence is trivial on
a dense open of $\bar X$ by the section, and on $\bar X$ by
normality. Now apply Theorem~\ref{th:retract-gerbes}.
}

\section{Descent to gerbes and towers of bundles}\label{sec:gerbes-quotients}

\subsection{Descent along a morphism to a gerbe}\label{sec:gerbe}

Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over a number field $k$.
Let $\mathcal G$ be an algebraic gerbe over $k$ such that
$\ol{\mathcal G}\simeq BH$ for a linear algebraic
$\kb$-group $H$, possibly disconnected. We call such a
gerbe an affine gerbe of finite type. The gerbe need not have
a $k$-object. Let
\eqn{
 a:\X\longrightarrow\mathcal G,\qquad
 \mathcal X_\eta=\X\times_{a,\mathcal G,\eta}\Spec k,\qquad
 p_\eta:\mathcal X_\eta\longrightarrow\X
}
where $\eta$ is an object of $\mathcal G(k)$ when one exists.
The last map is a torsor under the automorphism group of $\eta$.
In particular $\mathcal X_\eta$ is again a smooth separated
Deligne--Mumford stack of finite type. It need not be connected.

\thm{\label{th:gerbe-descent}
With the above notation we have
\eq{\label{eq:gerbe-D}
            \X(\Ak)^{\EB}=\bigcup_{\eta\in\mathcal G(k)}
                         p_\eta \bigl(\mathcal X_\eta(\Ak)^{\EB}\bigr).
}
In particular $\X(\Ak)^{\EB}\ne\varnothing$ implies
$\mathcal G(k)\ne\varnothing$. The same conclusion on
$\mathcal G(k)$ holds if $H$ is connected and
$\X(\Ak)^{\Br}\ne\varnothing$.
}

In the neutral case $\mathcal G=BG$, the maps $p_\eta$ are
the twists of the $G$-torsor classified by $a$. For this case
and a quotient stack with smooth quasi-projective geometrically
integral presentation, the formula is due to Lv, Wu and Zhang
\cite[Lemma~5.2]{lwz26comparing}. For a general $\X$ we apply their
lemma after a modification. For $\mathcal G$ we first
pass to the finite gerbe with geometric group $\pi_0(H)$
to deduce neutrality from the adelic hypothesis.

\subsubsection{The neutral and connected cases}

\lemm{\label{lem:all-torsors}
Let $q:\mathcal Y\to\X$ be a torsor under a linear algebraic
$k$-group $G$. Then
\eqn{
                 \X(\Ak)^{\EB}=\bigcup_{\xi\in H^1(k,G)}
                                    q_\xi \bigl(\mathcal Y_\xi(\Ak)^{\EB}\bigr).
}
}
\pf{
We apply \cite[Lemma~5.2]{lwz26comparing} after a modification
of the base. By \cite[Proposition~6.5]{bls16} and
Lemma~\ref{lem:blowup} there is a smooth stack $\mathcal M$
with quasi-projective coarse space and a morphism
$b:\mathcal M\to\X$ with $b(\mathcal M(\Ak)^{\EB})=\X(\Ak)^{\EB}$. Moreover
$\mathcal M$ is geometrically integral. The frame scheme of
a faithful vector bundle on $\mathcal M$ is smooth,
quasi-projective and geometrically integral. Indeed such a
bundle exists by \cite[Theorem~1.9]{oo25faithful}, and the
frame bundle is an open substack of a projective bundle with
quasi-projective coarse space by \cite[Lemma~2.8]{bls16}.
It has trivial stabilizers and is a torsor under a general
linear group.

For $\xi\in H^1(k,G)$ we have a Cartesian square
\eqn{
 \xymatrix{
 (\mathcal M\times_\X\mathcal Y)_\xi\ar[r]\ar[d]_{(b^*q)_\xi}&
 \mathcal Y_\xi\ar[d]^{q_\xi}\\
 \mathcal M\ar[r]^-b&\X .
 }
}
Indeed twisting by a $k$-torsor commutes with base change.
Let $x\in\X(\Ak)^{\EB}$ and take $m\in\mathcal M(\Ak)^{\EB}$
above $x$. To apply \cite[Lemma~5.2]{lwz26comparing} we
identify the points over $\Spec\Ak$ with the restricted
product on $\mathcal M$ and on
$\mathcal Z_\xi=(\mathcal M\times_\X\mathcal Y)_\xi$.
These identifications respect the \'etale Brauer--Manin sets
by~\eqref{eq:adelic-comparison} below, since each
$\mathcal Z_\xi$ is smooth over $k$ and affine over $\mathcal M$.
We use only the comparison of the two definitions of adelic
points with their obstructions. Its proof uses blowups and
projective bundles and does not use descent along $q$.
Thus the cited lemma for $b^*q$ gives a lift of $m$ to
$\mathcal Z_\xi(\Ak)^{\EB}$ for some $\xi$. Its image in
$\mathcal Y_\xi(\Ak)^{\EB}$ lies over $x$.
The other inclusion follows by functoriality.
}

\lemm{\label{lem:conn-gerbe}
Suppose $H$ is connected. If $\X(\Ak)^{\Br}\ne\varnothing$, then
$\mathcal G(k)\ne\varnothing$. Moreover every $x\in \X(\Ak)^{\Br}$
lies in $p_\eta(\mathcal X_\eta(\Ak))$ for some
$\eta\in\mathcal G(k)$.
}
\pf{
Let $L/k$ be a finite extension with $\eta\in\mathcal G(L)$.
A faithful representation of $\Aut(\eta)$ gives a vector
bundle on $\mathcal G_L$. Its direct image $E$ on $\mathcal G$
is faithful, since geometrically it is a direct sum of
conjugates. The bundle $E\oplus(\det E)^{-1}$ defines a
representable morphism $\mathcal G\to B\SL_n$. We have
Cartesian squares
\eqn{
 \xymatrix{
 \cZ\ar[r]\ar[d]^s&T\ar[r]\ar[d]&\Spec k\ar[d]\\
 \X\ar[r]^-a&\mathcal G\ar[r]&B\SL_n .
 }
}
Here $T$ is a homogeneous space of $\SL_n$ with geometric
stabilizer $H$. Indeed $\bar T\simeq H\backslash\SL_{n,\kb}$.
In particular it is a scheme, by Galois descent of
quasi-projective schemes over a field.

We claim that
\eqn{
                 s(\cZ(\Ak)^{\Br})=\X(\Ak)^{\Br}.
}
For $\cZ$ a smooth geometrically integral variety this follows
from \cite[Lemma~4.4 and Proposition~4.5 in v2]{lwz26comparing}.
The hypothesis of geometric integrality is dropped in
\cite[Lemma~4.5 and Proposition~4.6 in the updated manuscript]{lwz26comparing}.
Here $\cZ$ may itself be a stack. The map $s$ is the torsor
of frames of determinant one.
It is surjective on ad\`eles, since
frames of prescribed determinant exist over the local fields
and over the valuation rings. To prove that $\Br\X\to\Br\cZ$ is an isomorphism,
let $\cZ_i$ denote the stack of $i$ linearly independent
vectors, $0\le i<n$. In the factorization
\eqn{
 \cZ\longrightarrow\cZ_{n-1}\longrightarrow\cdots
                   \longrightarrow\cZ_0=\X
}
each $\cZ_i\to\cZ_{i-1}$ is the complement in a vector
bundle of a subbundle of codimension at least two.
The morphism $\cZ\to\cZ_{n-1}$ is an affine space bundle,
given by the equation on the determinant. For an affine space bundle the Picard
group and $H^2_{\et}(-,\mu_m)$ are unchanged. Indeed the
assertions follow by descent on the nerve of a trivializing
\'etale atlas, using invariance of units and Picard groups on
regular schemes and homotopy invariance with finite coefficients.
Now apply Kummer and Lemma~\ref{lem:stack-res}. This proves
the equality by functoriality of evaluation.

Thus $T(\Ak)^{\Br}\ne\varnothing$. By Borovoi
\cite[Theorem~2.2]{borovoi}, $T(k)\ne\varnothing$, since
$\SL_n$ is simply connected and the geometric stabilizer is
connected. Its image gives an object of $\mathcal G(k)$.
Write $\mathcal G=BH_0$ using this object. Given
$x\in\X(\Ak)^{\Br}$, choose $z\in\cZ(\Ak)^{\Br}$ above $x$
and let $t$ be its image in $T(\Ak)^{\Br}$. Apply
\cite[Theorem~5.4]{lh23stackbm} to the $H_0$-torsor on $T$
classified by $T\to BH_0$. Thus $t$ lifts to $T_\eta(\Ak)$
for some $\eta\in\mathcal G(k)$. Together with $z$ this gives
an ad\`ele of $\cZ\times_T T_\eta$ whose image in
$\mathcal X_\eta(\Ak)$ lies above $x$.
}

\subsubsection{The finite group of components}

There is a factorization
\eqn{
       \X\xrightarrow{a}\mathcal G\xrightarrow{\rho}\mathcal F
}
with $\bar\rho:BH\to B\pi_0(H)$ induced by $H\to H/H^\circ$.
Indeed, quotient the sheaves of isomorphisms in the gerbe
by the identity component of the automorphism group at the
source and stackify. The identity components correspond under
conjugation and the description after a splitting extension
shows that $\mathcal F$ is a finite \'etale gerbe. For
$\epsilon\in\mathcal F(k)$ put
\eqn{
 \mathcal X^\circ_\epsilon=\X\times_{\mathcal F,\epsilon}\Spec k,
 \qquad
 \mathcal G_\epsilon=\mathcal G\times_{\mathcal F,\epsilon}\Spec k.
}
The latter is a gerbe with connected geometric automorphism
group $H^\circ$.

Let $\Pi=\pi_1^{\et}(\bar\X)$, and put
\eqn{
 N=\ker\bigl(\Pi\longrightarrow\pi_1^{\et}(\bar{\mathcal F})
                      \simeq\pi_0(H)\bigr).
}
This is open in $\Pi$ and normal in $\pi_1^{\et}(\X)$ by
functoriality, independently of the choices of geometric
objects. For $\eta\in\mathcal G(k)$ write
$j_\eta:\mathcal X_\eta\to\mathcal X^\circ_{\rho(\eta)}$
for the natural morphism.

\prop{\label{pr:component-gerbe}
With the notation of~\eqref{eq:CE} we have
\eq{\label{eq:gerbe-E}
 E_N(\X)=
   \bigcup_{\eta\in\mathcal G(k)}
      p_\eta\left(j_\eta^{-1} \mathcal X^\circ_{\rho(\eta)}(\Ak)^{\Br}\right).
}
In particular $E_N(\X)\ne\varnothing$ suffices for
$\mathcal G(k)\ne\varnothing$.
}
\pf{
Take $x\in E_N(\X)$ and choose $f:\mathcal W\to\X$ for $N$
with $w\in \mathcal W(\Ak)^{\Br}$ above $x$. We claim that the
composite $\mathcal W\to\mathcal F$ is isomorphic to a
constant morphism given by an $\epsilon\in\mathcal F(k)$.
Over $\kb$ this follows from the definition of $N$, since
the associated $\pi_0(H)$-torsor on $\ol{\mathcal W}$
has trivial monodromy. Having chosen a trivialization, the
descent isomorphisms are isomorphisms of constant objects.
Their sheaves on $\ol{\mathcal W}$ are pulled back
from finite \'etale schemes over $\kb$. Thus the isomorphisms
are constant by geometric connectedness, and give effective
descent data on an object of $\mathcal F$.

Let $g:\mathcal W\to\mathcal X^\circ_\epsilon$ be the
resulting factorization of $f$. By Lemma~\ref{lem:conn-gerbe}
applied to $\mathcal W\to\mathcal G_\epsilon$ and $w$, there are
$\tilde\eta=(\eta,\rho(\eta)\simeq\epsilon)\in\mathcal G_\epsilon(k)$
and an adelic lift of $w$ to the upper left corner of the
Cartesian square
\eqn{
 \xymatrix{
 \mathcal W\times_{\mathcal G_\epsilon,\tilde\eta}\Spec k\ar[r]\ar[d]&
                   \mathcal X_\eta\ar[d]^{j_\eta}\\
 \mathcal W\ar[r]^-g&\mathcal X^\circ_\epsilon .
 }
}
The image of this lift in $\mathcal X_\eta(\Ak)$ therefore
maps to $g(w)\in\mathcal X^\circ_\epsilon(\Ak)^{\Br}$. Conversely, for each such $\eta$
the map $\mathcal X^\circ_{\rho(\eta)}\to\X$ is a finite
\'etale torsor with geometric kernel $N$. Its Brauer--Manin
set maps into $E_N(\X)$ by Lemma~\ref{lem:geometric-test}.
}

\pf{[Proof of Theorem~\ref{th:gerbe-descent}]
We have $\X(\Ak)^{\EB}\subseteq E_N(\X)$. Indeed take the connected
geometric cover for $N$, define it over a finite extension,
compose with the projection to $\X$ and take the torsor of
orderings as in Theorem~\ref{th:universal}. All the conjugate
covers have kernel $N$ by normality, hence so does the torsor
of orderings. Apply Lemma~\ref{lem:geometric-test}.
Therefore if $\X(\Ak)^{\EB}$ is nonempty the gerbe has an object by
Proposition~\ref{pr:component-gerbe}. In this case
Lemma~\ref{lem:all-torsors} gives~\eqref{eq:gerbe-D}.
If $\X(\Ak)^{\EB}$ is empty the right hand side is empty by
functoriality. The last assertion is Lemma~\ref{lem:conn-gerbe}.
}

\cor{\label{cor:gerbe-tower}
Suppose $\Pi/N$ is solvable of derived length at most $r$.
Every $x\in D_r(\X)$ lifts to an ad\`ele of some
$\mathcal X_\eta$ with Brauer-orthogonal image in
$\mathcal X^\circ_{\rho(\eta)}$.
}
\pf{
By Proposition~\ref{pr:connected-tests}, $D_r(\X)\subseteq
E_N(\X)$. Apply~\eqref{eq:gerbe-E}.
}

\subsubsection{A geometric torsor}

We describe the descent datum of Nguyen
\cite[Definition~2.1]{linh25types} in terms of a gerbe, using
isomorphisms of torsors on the base stack. Let $L/k$ be a
finite Galois extension, $G$ a linear $L$-group and
$P\to\X_L$ a right $G$-torsor. For each $\sigma\in\Gal(L/k)$
suppose given isomorphisms
\eqn{
 a_\sigma:{}^\sigma G\longrightarrow G,\qquad
 F_\sigma:{}^\sigma P\longrightarrow P
}
with $F_\sigma$ over $\X_L$ and equivariant for $a_\sigma$.
Here and below a torsor is viewed as a sheaf on the base.
In terms of the total spaces the isomorphism over the base
includes the $2$-isomorphism and its compatibility with the
actions. Assume that $F_1=1$ and that, writing $R_h$ for
right translation by $h$, we have
\eq{\label{eq:constant-defect}
 F_\sigma\,{}^\sigma F_\tau=R_{c_{\sigma,\tau}}F_{\sigma\tau},
                     \qquad c_{\sigma,\tau}\in G(L).
}

\prop{\label{pr:geometric-torsor}
Under~\eqref{eq:constant-defect} there is an affine gerbe
$\mathcal G$ over $k$ and a morphism $a:\X\to\mathcal G$
whose base change to $L$ identifies with the classifying
morphism $\X_L\to BG$ of $P$. In particular if
$\X(\Ak)^{\EB}\ne\varnothing$, then $P_{\kb}$ has a form
$q:Y\to\X$ under a $k$-form $G_0$ of $G_{\kb}$ satisfying
\eqn{
 \X(\Ak)^{\EB}=\bigcup_{\xi\in H^1(k,G_0)}
                      q_\xi\bigl(Y_\xi(\Ak)^{\EB}\bigr).
}
For existence of a form it suffices that $E_N(\X)$ be nonempty,
with $N$ the kernel of the geometric monodromy on the components
of the torsor.
}
\pf{
Equivariance and associativity give
\eqn{
\algn{
 a_\sigma\,{}^\sigma a_\tau
   &=\operatorname{Int}(c_{\sigma,\tau}^{-1})a_{\sigma\tau},\\
 c_{\sigma\tau,\nu}c_{\sigma,\tau}
   &=c_{\sigma,\tau\nu}a_\sigma({}^\sigma c_{\tau,\nu}).
}
}
Translations are distinguished on a torsor, even when the
action on the set of points of its total space is not free.
Let $A_\sigma$ be the equivalence on classifying stacks given
by relabelling the structure group by $a_\sigma$. For the two
relabellings $A_\sigma{}^\sigma A_\tau$ and $A_{\sigma\tau}$
the natural isomorphism from the former to the latter is
right translation by $c_{\sigma,\tau}$ in the latter action.
The first identity gives equivariance and the second is the
coherence condition. Descend $BG$ with these isomorphisms.
Explicitly, over a $k$-scheme we take torsors after base
change to $L$ equipped with isomorphisms for the $A_\sigma$
satisfying this compatibility. This stack is a gerbe, as is
seen after base change to $L$, and~\eqref{eq:constant-defect}
gives the object over $\X$ defining $a$.

Now apply Theorem~\ref{th:gerbe-descent} and
Proposition~\ref{pr:component-gerbe}. For an object $\eta$
over $k$, the fibre over $\eta$ is geometrically the given
torsor, by choosing a trivialization of $\eta$ over $\kb$.
}

\subsubsection{Second descent by finite gerbes}\label{sec:gerbe-second}

Let now $p:\mathcal G\to\X$ be a finite gerbe over $\X$.
We use the definition of second descent of Lv
\cite[Definitions~4.2, 4.26 and~5.6, Theorem~4.6]{lv21second}.
For commutative linear $k$-groups, Lv and Wu proved that the
second descent set equals $\X(\Ak)^{\Br}$
\cite[Theorem~5.2]{lh23stackbm}. For the composite of two
Brauer--Manin obstructions see
\cite[Theorem~5.5]{lllz26descent}. Here we require the lifts
to satisfy the \'etale Brauer--Manin condition, and we also
allow a finite gerbe whose band does not come from $k$.

For a finite gerbe $\mathcal F$ over $k$, let
\eqn{
 e_{\mathcal F}:\mathcal E_{\mathcal F}
 =\underline{\operatorname{Eq}}_\X(\mathcal F\times_k\X,\mathcal G)
 \longrightarrow\X
}
be the stack of equivalences, with natural isomorphisms as arrows.
We take only $\mathcal F$ with the same geometric group as
$\mathcal G$. Then $\mathcal E_{\mathcal F}$ is a finite gerbe
over a finite \'etale cover of $\X$. Indeed, locally for the
\'etale topology the two gerbes are $BA$, and the stack of
equivalences is $[\Aut(A)/A]$, with $A$ acting
by inner automorphisms. The cover parametrizes isomorphisms
of bands. For a fixed identification of the bands we use
only the equivalences respecting it, denoted by
$\mathcal E_{\mathcal F}^{\,b}$.

\thm{\label{th:second-gerbe}\label{th:second-closure}
For any finite gerbe $p:\mathcal G\to\X$ we have
\al{
 \X(\Ak)^{\EB}&=\bigcup_{\mathcal F/k}
         e_{\mathcal F}\bigl(\mathcal E_{\mathcal F}(\Ak)^{\EB}\bigr),
                                  \label{eq:second-equiv}\\
 \rescl{\X(k)}&=\bigcup_{\mathcal F/k}
         e_{\mathcal F}\bigl(\rescl{\mathcal E_{\mathcal F}(k)}\bigr).
                                  \label{eq:second-closure}
}
Suppose the band of $\mathcal G$ is identified with the pullback
of a band $\mathfrak b$ over $k$. In both~\eqref{eq:second-equiv}
and~\eqref{eq:second-closure} we may take the union over
$\mathfrak b$-gerbes $\mathcal F$ over $k$ and use the
band-preserving equivalences $\mathcal E_{\mathcal F}^{\,b}$.
If $\mathfrak b$ is the band of a finite $k$-group $A$, we have
\al{
 \X(\Ak)^{\EB}&=\bigcup_{\sigma\in H^2(k,Z(A))}
              p_\sigma\bigl(\mathcal G^\sigma(\Ak)^{\EB}\bigr),
                                  \label{eq:second-D}\\
 \rescl{\X(k)}&=\bigcup_{\sigma\in H^2(k,Z(A))}
              p_\sigma\bigl(\rescl{\mathcal G^\sigma(k)}\bigr).
                                  \label{eq:second-rat}
}
Here $p_\sigma:\mathcal G^\sigma\to\X$ is the central twist.
If $A$ is commutative, $Z(A)=A$ and
$[\mathcal G^\sigma]=[\mathcal G]-\sigma_\X$.

For each $K_T(\X)$ only finitely many $\mathcal F$ up to
equivalence satisfy
$e_{\mathcal F}(\mathcal E_{\mathcal F}(\Ak))\cap K_T(\X)
\ne\varnothing$. For points in $K_T(\X)$ the lifts
in~\eqref{eq:second-equiv} and~\eqref{eq:second-closure}
may be taken integral outside a common finite set $T'\supseteq T$.
The same assertions hold with a prescribed band over $k$
and band-preserving equivalences.
}

The gerbe $\mathcal F$ in~\eqref{eq:second-equiv} need not
be neutral. In~\eqref{eq:second-D} we use an actual lift to
a twisted gerbe. We may apply~\eqref{eq:second-D} successively, since
each twisted gerbe is again smooth, separated and geometrically
integral. In~\eqref{eq:second-equiv} the stack of equivalences
need not be geometrically connected. For example, over $\kb$
the components of the stack of self-equivalences of $BA$ are
indexed by $\operatorname{Out}(A)$.

\pf{[Proof of~\eqref{eq:second-equiv} and~\eqref{eq:second-D}]
We may suppose that $\X$ has quasi-projective coarse space.
Indeed take the modification in Lemma~\ref{lem:all-torsors}
and lift the given point of $\X(\Ak)^{\EB}$ to it. The formation of
the stacks of equivalences and of the twists commutes with
base change. We can thus project the lifts back to the
original stacks by functoriality.

We first construct a bundle $E$ on $\mathcal G$ on which every
geometric relative stabilizer acts by a fixed multiple of its
regular representation. Take a faithful vector bundle by
\cite[Theorem~1.9]{oo25faithful}, since the coarse space has
not changed. Add a trivial line and write $d$ for the new
rank. Let $m$ be the order of a geometric relative stabilizer.
Apply the Schur functor of highest weight
$(m-1)(d-1,d-2,\ldots,1,0)$. By the Weyl character formula
\cite[Theorem~5.22.1]{eghrep} its character at a matrix of
eigenvalues $z_1,\ldots,z_d$ is
\eqn{
     \prod_{i<j}\frac{z_i^m-z_j^m}{z_i-z_j},
}
with the quotients taken as polynomials. Every nonidentity
element has eigenvalue one and at least one other eigenvalue,
and all are $m$th roots of unity. Thus this character is
zero off the identity. This gives the required $E$.

In the unbanded case take $A$ to be the constant group
with the given geometric group. In the banded case use
the given $k$-group. Let $V$ be the same multiple of the
regular representation of $A$ over $k$. In $\GL(V)$
put
\eqn{
 C=Z_{\GL(V)}(A),\qquad
 N=\cs{
   N_{\GL(V)}(A)&\text{without a specified band},\\
   A C&\text{with the specified band},
   }
 \qquad Q=N/A .
}
On $\mathcal G$ take the frames $V\simeq E$ carrying $A$
onto the image of relative inertia, respecting the identification
of bands in the second case. These frames form an $N$-torsor.
Indeed locally choose an object and identify its automorphism
group with $A$, compatibly with the band when prescribed.
Equivariant frames then exist \'etale locally by the regular
representation calculation. More explicitly, over a splitting
field the multiplicity spaces are vector bundles by the
idempotents of the group algebra. The changes of frames are
precisely $N$, since inducing an inner automorphism means
belonging to $AC$.

Let $P$ be the total space of this torsor. The action of
the relative inertia on a fibre of frames is free, with
orbits the $A$-orbits. Thus $P$ is representable over $\X$
and descends to a $Q$-torsor there. In fact on a trivialization
$BA$ over an \'etale chart of $\X$ the space of frames is
$A\backslash N=Q$. We have
\eqn{
                 \mathcal G=[P/N]\longrightarrow[P/Q]=\X .
}
In the banded case $N$ acts on $A$ by inner automorphisms,
and the identification is band preserving by construction.

For $x\in \X(\Ak)^{\EB}$, Lemma~\ref{lem:all-torsors} gives a
$Q$-torsor $T$ over $k$ and a lift of $x$ to
\eqn{
          P_T(\Ak)^{\EB},\qquad P_T=\underline{\operatorname{Isom}}_Q
                                      (T_\X,P).
}
Take $\mathcal F=[T/N]$, the gerbe of liftings of $T$.
The tautological comparison on $P_T$ gives an equivalence
between the two gerbes there, hence a morphism
$P_T\to\mathcal E_{\mathcal F}$ over $\X$, landing in the
specified substack when we use the band of $A$.

Let now $\mathfrak b$ be any prescribed band over $k$.
Take a lift $y\in\mathcal E_{\mathcal F}(\Ak)^{\EB}$ of $x$
by the unbanded case. Write $\mathfrak b_{\mathcal F}$ for
the band of $\mathcal F$. Taking the induced isomorphism
of bands gives a morphism
\eqn{
 h:\mathcal E_{\mathcal F}\longrightarrow
 C=\underline{\operatorname{Isom}}_k
                  (\mathfrak b_{\mathcal F},\mathfrak b).
}
Since $C$ is finite \'etale over $k$ and $h(y)\in C(\Ak)^{\Br}$,
Lemma~\ref{lem:finite-components} gives $b\in C(k)$ with
$h(y_v)=b$ at every noncomplex place. Use $b$ to identify
the band of $\mathcal F$ with $\mathfrak b$. We have a
Cartesian square
\eqn{
 \xymatrix{
 \mathcal E_{\mathcal F}^{\,b}\ar[r]\ar[d]&
        \mathcal E_{\mathcal F}\ar[d]^{h}\\
 \Spec k\ar[r]_-b&C .
 }
}
At each complex place replace $y_v$ by a lift of $x_v$ to
$\mathcal E_{\mathcal F}^{\,b}$, which exists since the two
gerbes are neutral there.

The resulting adelic object belongs to
$\mathcal E_{\mathcal F}^{\,b}(\Ak)^{\EB}$. Indeed extend
any finite \'etale torsor on this open and closed substack
by the trivial torsor on its complement. Take a twist giving
a Brauer--Manin lift of $y$. Keep the lifts at the noncomplex
places and lift the new complex points to the same twist.
Every Brauer class on its restriction to
$\mathcal E_{\mathcal F}^{\,b}$ extends by zero, and the
complex places contribute nothing. This proves
\eqref{eq:second-equiv} with the prescribed band.

For~\eqref{eq:second-D} let $\sigma$ be the class of the
$Z(A)$-gerbe of band-preserving equivalences $BA\to\mathcal F$.
Composition of equivalences identifies
$\mathcal E_{\mathcal F}^{\,b}$ with the twist by $-\sigma$
of the gerbe of band-preserving equivalences $BA_\X\to\mathcal G$.
Indeed composition induces addition on the two copies of
the centre, as one checks on the trivial gerbe.
For $A$ commutative this is exactly $\mathcal G^\sigma$.
In general evaluate at the trivial torsor to obtain
$\mathcal E_{\mathcal F}^{\,b}\to\mathcal G^\sigma$,
where the central twist is defined by the contracted product
using $Z(A)\to A$. This gives the required lifts. All reverse
inclusions follow from functoriality.
}

\cor{\label{cor:second-D}
Let $\mathcal G$ be a gerbe over $\X$ with the band of a
linear algebraic $k$-group $A$. Write $Z=Z(A)$, let $D$
be its largest subgroup of multiplicative type and put
\eqn{
 \alpha=[\underline{\operatorname{Eq}}_\X^{\,b}
                       (BA_\X,\mathcal G)]\in H^2(\X,Z).
}
Suppose $\alpha$ maps to zero in $H^2(\X,Z/D)$. This holds
if $Z$ is of multiplicative type or if $H^2(\X,\cO_\X)=0$.
In particular it holds for every $A$ if $\X$ is as in
Conjecture~\ref{conj:stackct}.
There is a finite subgroup $F\subseteq Z$ and an
$F$-gerbe $\mathcal P$ over $\X$ such that for all
$\tau\in H^2(k,F)$ there is a morphism
$\mathcal P^\tau\to\mathcal G^{i_*\tau}$ over $\X$, where
$i:F\to Z$ is the inclusion. Writing $p_\tau$ for the
projection from $\mathcal P^\tau$, we have
\aln{
 \X(\Ak)^{\EB}&=\bigcup_\tau p_\tau\bigl(\mathcal P^\tau(\Ak)^{\EB}\bigr),\\
 \rescl{\X(k)}&=\bigcup_\tau p_\tau\bigl(\rescl{\mathcal P^\tau(k)}\bigr).
}
}
\pf{
By \cite[Theorem~16.13 and Corollary~16.15]{milneag},
$Z/D$ is a vector group. Thus $H^2(\X,Z/D)$ is a direct
sum of copies of $H^2(\X,\cO_\X)$.

For $\X$ as in Conjecture~\ref{conj:stackct} we have
$H^j(\X,\cO_\X)=0$ for $j>0$. Indeed take the modification
and the projective bundle $\mathcal P$ in the proof of
Theorem~\ref{th:scheme-reduction}. Since $\mathcal P$ has
a dense open scheme, by \cite[Theorem~6.1 and proof of
Theorem~6.4]{bls16} a succession of smooth blowups and root
constructions gives a stack $\mathcal Y$ with smooth projective
coarse space $Y$. For the maps
$\X\xleftarrow{p}\mathcal Y\xrightarrow{q}Y$ we have
\eqn{
 Rp_*\cO_{\mathcal Y}=\cO_\X,\qquad Rq_*\cO_{\mathcal Y}=\cO_Y
}
by \cite[Example~4.6]{bls16}, since $q$ too is an iterated
root construction. The variety $Y$ is birational to the
coarse space of $\mathcal P$. By Proposition~\ref{pr:veryfree}
the very free curve in $\ol{\mathcal P}$ gives a family with
dominant two-point evaluation. Its generic member maps
rationally to $\bar Y$ and the map extends over the line by
properness. Spreading out, we see that $\bar Y$ is rationally
connected. Thus $H^j(Y,\cO_Y)=0$ for $j>0$ by Hodge symmetry,
since for every very free curve $g$ on $\bar Y$ we have
$H^0(\PP^1,g^*\Omega^j_{\bar Y})=0$ and such curves cover
a dense open. This gives the assertion.

By hypothesis $\alpha$
lifts to $\beta\in H^2(\X,D)$. We lift $\beta$ further to
a class with coefficients in $F=D[n]$ for some $n$, as in
\cite[proof of Theorem~5.2]{lh23stackbm}. Indeed write
$T=D^\circ$ and choose $e$ killing $D/T$.
Let $L/k$ be a finite extension splitting $T$. By
\cite[Theorem~B.12]{lllz26descent} the group
$H^2(\X_L,T)\simeq(\Br\X_L)^{\dim T}$ is torsion. Hence
$H^2(\X,T)$ is torsion by restriction and corestriction.
Choose $d$ killing the image of $\beta$ under
$[e]:D\to T$. Use the exact sequence
\eqn{
           1\to D[ed]\to D\xrightarrow{[ed]}T\to1 .
}
Let $\mathcal P$ represent the lift. Pushout and evaluation
at the trivial torsor give the asserted morphisms. Apply
\eqref{eq:second-D} and~\eqref{eq:second-rat} to $\mathcal P$.
}

\lemm{\label{lem:gerbe-pushout}
Let $\mathcal R,\mathcal W$ be gerbes over $\X$ banded by
finite commutative $k$-groups $C,A$, respectively. Suppose
there is a homomorphism $\phi:C\to A$ over $k$ such that
\eqn{
        [\mathcal W]-\phi_*[\mathcal R]\in
                  \im\big(H^2(k,A)\to H^2(\X,A)\big).
}
For every nonempty open $\X^\circ\subseteq\X$ we have
\eqn{
 \mathcal W^\circ(\Ak)^{\EB}=
       \bigcup_{\gamma,r}r\bigl((\mathcal R^\gamma)^\circ(\Ak)^{\EB}\bigr),
 \qquad r:\mathcal R^\gamma\longrightarrow\mathcal W,
}
where $\gamma\in H^2(k,C)$, the maps $r$ are over $\X$
and induce $\phi$ on bands, and the superscript $\circ$
denotes inverse image of $\X^\circ$.
}
\pf{
Apply Theorem~\ref{th:second-gerbe} to the pull-back of
$\mathcal R$ to $\mathcal W^\circ$. A given point on the
left lifts to
$((\mathcal W\times_\X\mathcal R^\gamma)^\circ)(\Ak)^{\EB}$ for some
$\gamma$. The pull-back of $\mathcal W$ to $\mathcal R^\gamma$
is constant, since the class of $\mathcal R^\gamma$ vanishes
there. More precisely, if the difference in the hypothesis
comes from $\delta$, this constant gerbe has class
$\delta+\phi_*\gamma$. By Theorem~\ref{th:gerbe-descent}
applied to the morphism to this gerbe, it has a $k$-object.
Thus $[\mathcal W]=\phi_*[\mathcal R^\gamma]$ over $\X$.
Let $r:\mathcal R^\gamma\to\mathcal W$ induce this pushout.
The graph of $r$ is an $A$-torsor over
$\mathcal W\times_\X\mathcal R^\gamma$. Its fibre at $(w,z)$
is $\underline{\operatorname{Isom}}(w,r(z))$, with $A$
acting by precomposition. For an $A$-torsor $T$ over $k$
we have
\eqn{
 \underline{\operatorname{Isom}}_A
 (T,\underline{\operatorname{Isom}}(w,r(z)))
 \simeq \underline{\operatorname{Isom}}(w,r(z)\otimes T^{-1}).
}
Thus each twist is again a graph, that of
$z\mapsto r(z)\otimes T^{-1}$, inducing $\phi$ on bands.
Applying Lemma~\ref{lem:all-torsors} to the graph over
$\X^\circ$ gives the required lift to
$(\mathcal R^\gamma)^\circ(\Ak)^{\EB}$. The reverse inclusion
follows by functoriality.
}

\subsubsection{Rational closure and integral lifts}

To pass from~\eqref{eq:second-equiv} to the closure of rational
points we must bound the ramification of the lifts of
integral objects.

\lemm{\label{lem:closed-central}
Let $h:\mathcal E\to\mathcal M$ be a gerbe banded by a finite
commutative $k$-group $Z$, where $\mathcal M$ is a smooth
separated Deligne--Mumford stack of finite type over $k$.
Let $C\subseteq\mathcal E(\Ak)$ be closed and stable under
translation by $H^1(k,Z)$. Then $h(C)$ is closed. More
precisely, for each $T$ as in Section~\ref{sec:reduction}
there is a finite $T'\supseteq T$, independent of $C$, such
that
\eq{\label{eq:gerbe-integral}
 h(C)\cap K_T(\mathcal M)
      =h\bigl(C\cap K_{T'}(\mathcal E)\bigr)\cap K_T(\mathcal M).
}
The same conclusions hold for $g h$ if $g:\mathcal M\to\mathcal M'$
is representable finite \'etale and $\mathcal M'$ is smooth
separated Deligne--Mumford of finite type over $k$.
}

\pf{
Enlarge $T$ so that the gerbe extends with finite \'etale
band $\mathfrak Z$ of invertible order. For a finite set
$S\supseteq T$ write
\eqn{
 U_S=\prod_{v\in S}H^1(k_v,Z)\times
                  \prod_{v\notin S}H^1(\cO_v,\mathfrak Z)
 \subset P^1(k,Z)=\prod_v' H^1(k_v,Z).
}
There is a finite $T'\supseteq T$ such that
\eqn{
              P^1(k,Z)=\im H^1(k,Z)+U_{T'} .
}
Indeed by Poitou--Tate \cite[I, Theorem~4.10(b)]{milneadt}
the quotient by the global image is compact. It identifies
with the kernel of the map from the compact dual of
$H^1(k,Z^D)$ to the discrete group $H^2(k,Z)$, where
$Z^D$ is the Cartier dual. The identification is topological
by the open mapping theorem for locally compact groups,
since the restricted product is a countable union of compact
sets. The images of the $U_S$ form a directed open cover.

Given $z\in C$ above $x\in K_T(\mathcal M)$, fix representatives
and isomorphisms $h(z_v)\simeq x_v$, integral almost everywhere.
For $v\notin T$ the gerbe over $\cO_v$ obtained by pullback
along $x_v$ has an object $z_v^0$ by Lemma~\ref{lem:res-lift}
and cohomological dimension one of the residue field. Take
$z_v^0=z_v$ whenever integral. In the fibre gerbe, put
\eqn{
 d_v=[\underline{\operatorname{Isom}}_{x_v}(z_v^0,z_v)]
                      \in H^1(k_v,Z)\quad(v\notin T),\qquad
 d_v=0\quad(v\in T).
}
This tuple has finite support. Choose $\xi\in H^1(k,Z)$
with $(d_v-\xi_v)_v\in U_{T'}$. Then $z\otimes\xi^{-1}$
belongs to $C$ and is integral outside $T'$, since there
it is obtained from $z_v^0$ by an unramified torsor.
This proves~\eqref{eq:gerbe-integral}.

We claim that the map $K_{T'}(\mathcal E)\to K_{T'}(\mathcal M)$
is closed. As in Lemma~\ref{lem:finite-closed} it suffices
to show that the local maps are closed and have
finite fibres, using integral points off $T'$.
Write $R=k_v$ or $\cO_v$ accordingly. Over $x\in\mathcal M(R)$,
using the model in the integral case, put
$\mathcal F=x^*\mathcal E$. The fibre on isomorphism classes
is a quotient of $\mathcal F(R)$, finite by local finiteness
of $H^1(R,Z)$ when $\mathcal F$ has an object.

The stack of band-preserving equivalences of the constant
gerbe $\mathcal F$ with the given one has the identity
above $x$. Take an affine \'etale scheme chart through this
object over $R$ as in Lemma~\ref{lem:finite-closed}. Its
composite $a:U\to\mathcal M_R$ is \'etale. On $U$ the gerbe
is $\mathcal F\times_R U$. For $w\in\mathcal F(R)$ write
$s_w:U\to\mathcal E_R$ for the corresponding map. Then for
every closed subset $B$ of the local source we have
\eqn{
          a^{-1}h(B)=\bigcup_{w\in\mathcal F(R)}s_w^{-1}(B).
}
Indeed an isomorphism over $\mathcal M_R$ gives an object
of the fibre product over $R$. The union is finite, and
$a$ is open on $R$-points by the same lemma. This proves
the claim. By~\eqref{eq:gerbe-integral} the image
is closed on each open $K_T(\mathcal M)$, hence closed.
For the composite use Lemma~\ref{lem:finite-closed} and
the integrality of all lifts along the finite morphism at
the good places.
}

\pf{[Proof of the remaining assertions of Theorem~\ref{th:second-gerbe}]
Let $A_0$ be the geometric group of $\mathcal G$. Enlarge
$T$ so that the gerbe extends over the model and $|A_0|$
is invertible. Suppose some point of $K_T(\X)$ lifts to
$\mathcal E_{\mathcal F}(\Ak)$. The band of $\mathcal F$
is unramified off $T$ since it is locally the band of the
fibre at an integral object. Thus only finitely many bands
occur by Hermite--Minkowski applied to the torsors under
$\operatorname{Out}(A_0)$.

Fix one such band with centre $Z$, and one $\mathcal F_0$
occurring with this band. For each other $\mathcal F$
identify the bands and take the class of the $Z$-gerbe
of band-preserving equivalences from $\mathcal F_0$
to $\mathcal F$. This class determines $\mathcal F$ up
to band-preserving equivalence by composition. It vanishes
at every $v\notin T$. Indeed both local gerbes extend over
$\cO_v$ by the given lifts and the band identification
extends by finiteness and normality. The gerbe of equivalences
over $\cO_v$ has an object as above. The kernel of
\eqn{
             H^2(k,Z)\longrightarrow
                         \bigoplus_{v\notin T}H^2(k_v,Z)
}
is finite by local finiteness and
\cite[I, Theorem~4.10(a)]{milneadt}. This proves the
finiteness assertion.

For each $\mathcal F$ let $Z$ be the centre of its band.
Over the cover of band identifications the band of
$\mathcal E_{\mathcal F}$ is the pullback of $Z$ from $k$.
Indeed the automorphisms of the identity of the source act by
precomposition. Translation by a $Z$-torsor is an automorphism
over $\X$. Hence $H^1(k,Z)$ preserves both
\eqn{
      \rescl{\mathcal E_{\mathcal F}(k)}
          \qquad\text{and}\qquad
      \mathcal E_{\mathcal F}(\Ak)^{\EB}.
}
Lemma~\ref{lem:closed-central} gives the assertion on
integrality, taking the union of the exceptional sets for
the finitely many $\mathcal F$ contributing on $K_T(\X)$.
It also proves that the right side of
\eqref{eq:second-closure} is closed, by finiteness on the
open sets $K_T(\X)$. Every $x\in\X(k)$ lifts rationally
by taking $\mathcal F=x^*\mathcal G$. The reverse inclusion
follows by continuity.

For a prescribed band $\mathfrak b$ there are only finitely
many identifications $b:\mathfrak b_{\mathcal F}\simeq\mathfrak b$
over $k$ for each $\mathcal F$. Apply Lemma~\ref{lem:closed-central}
to the gerbe $\mathcal E_{\mathcal F}^{\,b}\to\X$ banded by
the centre of $\mathfrak b$. This gives the same integrality
and closedness assertions. For $x\in\X(k)$ the identity on
$x^*\mathcal G$ respects the induced band identification.
This proves~\eqref{eq:second-closure} with the prescribed band.
If $\mathfrak b$ is the band of $A$, the morphisms to the
central twists in the proof of~\eqref{eq:second-D} give
\eqref{eq:second-rat}.
}

\subsection{Quotients with a positive cocharacter}
\label{sec:positive}

For varieties Wang \cite[Theorems~1.5 and~1.7]{wang26positive}
proves arithmetic purity and describes the equivalence
relation generated by rational curves, starting with a linear
torsor presentation over $k$ with a positive central
cocharacter. We consider geometric presentations of stacks.
In addition to groups of multiplicative type allowed in
\cite[Definition~1.4]{wang26positive}, we allow disconnected
groups with noncommutative identity component. We require linearity only for
the action of one cocharacter and we allow arbitrary finite
gerbes over the stacks thus obtained.

\subsubsection{The geometric presentation}
Let $\X$ be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$. We consider a
presentation
\eq{\label{eq:positive}
 \bar\X=[U/H],\qquad U\subseteq V=\A^n_{\kb},\qquad
                         \codim_V(V\setminus U)\ge2 ,
}
where $H$ is a linear algebraic $\kb$-group acting on the
right on $U$. We make the following assumptions.
\enmt{[(i)]
\item There is a cocharacter $\lambda:\Gm\to Z(H^\circ)$
acting linearly on $V$ with all weights strictly positive.
\item For every $\sigma\in\Gal(\kb/k)$ the isomorphism
${}^\sigma\bar\X\simeq\bar\X$ lifts to an isomorphism of
torsors ${}^\sigma U\simeq U$ equivariant for some group
isomorphism ${}^\sigma H\simeq H$.
}
We mean isomorphisms as in Proposition~\ref{pr:geometric-torsor}.
We do not require any compatibility between the lifts for
different $\sigma$. We include $V=\Spec\kb$, with the
condition on the weights vacuous.

\thm{\label{th:positive}
Suppose that~\eqref{eq:positive} satisfies (i) and (ii).
Then $\pi_1^{\et}(\bar\X)\simeq\pi_0(H)$ and $\X$ satisfies
arithmetic purity. If $\X$ is proper, it is geometrically
rationally connected and satisfies
Conjecture~\ref{conj:stackct}.

Suppose $\X(\Ak)^{\EB}\ne\varnothing$. There are a $k$-form $G$ of
$H$ and a $G$-torsor $q:Y\to\X$ inducing~\eqref{eq:positive}
geometrically. For every open $\mathcal V\subseteq\X$ with
complement of codimension at least two we have
\eq{\label{eq:positive-local}
 \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
   =\left\{(x_v)\in\mathcal V(\Ak):
             ([Y_{x_v}])_v\in\im\left(H^1(k,G)
                \longrightarrow\prod_v H^1(k_v,G)\right)\right\}.
}
For every field $F/k$, the map $x\mapsto[Y_x]$ induces a
bijection
\eq{\label{eq:positive-class}
    \mathcal V(F)/{\sim_{\PP^1}}\ \xrightarrow{\ \sim\ }\ H^1(F,G)
}
where $\sim_{\PP^1}$ is generated by morphisms
$\PP^1_F\to\mathcal V$ joining two objects. Any two objects
in the same class can be joined by a single such morphism,
very free if $\dim\X>0$.
}

For density with the local paths prescribed see
Theorem~\ref{th:positive-three}.
In particular~\eqref{eq:positive-local} expresses the
obstruction in terms of the classes of ordinary rational
curves over the completions. No choice of a finite set of
places is made in the localization map.

\lemm{\label{lem:positive-rigid}
Let $F:U\to U$ be an isomorphism over $\bar\X$ equivariant
for an automorphism $\alpha$ of $H$. Then $F$ is a constant
right translation.
}
\pf{
The action on $U$ extends to $V$ by taking global functions,
since $\kb[U]=\kb[V]$ and the same holds after product with
$H$. The origin is fixed by $H^\circ$. Indeed it is enough
here that $\lambda$ is central in $H^\circ$ and has the
origin as its unique fixed point. The origin is then the
unique fixed point of $H^\circ$, hence is fixed by $H$.

As an isomorphism over $\bar\X$, $F$ gives a section of
$U\times_{\bar\X}U=U\times H$ over $U$, say $F(u)=u b(u)$.
Since $H$ is affine, $b:U\to H$ extends to $V$.
Equivariance gives
\eqn{
                    h b(uh)=b(u)\alpha(h).
}
Evaluating at the origin we have
$\alpha(h)=b(0)^{-1}h b(0)$. Thus $c(u)=b(u)b(0)^{-1}$
takes values in $H^\circ$ by connectedness and satisfies
$c(uh)=h^{-1}c(u)h$. It is invariant under $\lambda$.
Letting the parameter tend to zero gives $c(u)=c(0)=1$,
as required.
}

\lemm{\label{lem:positive-affine}
Let $F$ be a field of characteristic zero. Suppose a right
torsor $Y\to\mathcal M$ under a linear $F$-group $G$ has
a geometric presentation as in~\eqref{eq:positive} satisfying
(i). Then $Y$ is an open subscheme of an affine space over
$F$ with complement of codimension at least two. There is
a central $F$-cocharacter of $G$ acting linearly on this
affine space with strictly positive weights. These assertions
hold for every twist of the torsor.
}
\pf{
The total space is a scheme by descent of quasi-projective
schemes over a field. Global functions commute with extension
of the field, so
\eqn{
                  Y\longrightarrow A=\Spec\Gamma(Y,\cO_Y)
}
becomes $U\hookrightarrow V$ geometrically. The algebra is
finitely generated by faithfully flat descent. The action
extends to $A$ as above, and the geometric origin descends
to an $F$-point $o$ by its characterization as the unique
fixed point of $G^\circ$.

In the group of cocharacters of the geometric centre of
$G^\circ$, take the sum of the orbit of $\lambda$ under
Galois and conjugation by $G$. This orbit is finite since
conjugation factors through $\pi_0(G)$ and each cocharacter
is defined over a finite extension. We obtain a central
$F$-cocharacter $\delta$ of $G$. Each conjugate acts with
positive weights on $T_oA$. The actions commute, so all
weights of $\delta$ on $T_oA$ are strictly positive.

Grade $F[A]$ by $f(z\delta(t))=t^a f(z)$ for $f$ of
degree $a$. Let $\mathfrak m$ be the ideal of $o$.
By smoothness we have a graded isomorphism
\eqn{
 \Sym_F(\mathfrak m/\mathfrak m^2)
           \xrightarrow{\ \sim\ }\operatorname{gr}_{\mathfrak m} F[A].
}
Since the $\mathfrak m$-adic filtration is separated, every
nonzero homogeneous element of $\mathfrak m$ has the same
positive degree as its initial form. Thus $F[A]_0=F$.
Homogeneous lifts of a basis of $\mathfrak m/\mathfrak m^2$
generate $F[A]$ by induction on the degree and are
algebraically independent by dimension. The same proof applies to any
twist, since its geometric presentation is unchanged.
}

\subsubsection{Rational curves and approximation}

We give the interpolation argument of
\cite[Lemma~5.1 and Theorem~1.7]{wang26positive} with the
gluing on the quotient stack and the assertion about the
tangent bundle.

\lemm{\label{lem:positive-curves}
In Lemma~\ref{lem:positive-affine} suppose $\mathcal M$ is
smooth Deligne--Mumford. Let $\mathcal V\subseteq\mathcal M$
be open with complement of codimension at least two.
Then~\eqref{eq:positive-class} holds, with the assertion about
a single curve.
}
\pf{
The restriction of every twist over $\mathcal V$ is still the
complement of a closed set of codimension at least two in
affine space by smoothness. It has an $F$-point since $F$ is
infinite. This proves surjectivity. Two objects giving the
same class have lifts $u,v$ to the same twist. Use the
coordinates of Lemma~\ref{lem:positive-affine} on that twist,
and let $a_i$ be the weights. With coordinates $[s:t]$ on
$\PP^1$ take binary forms
\eqn{
        u_i s^{2a_i}+v_i t^{2a_i}+st\,g_i(s,t),\qquad
                          \deg g_i=2a_i-2 .
}
At each point away from $st=0$ their values in a local
trivialization vary surjectively as the $g_i$ vary, with
affine fibres. Thus the incidence of meeting the closed
complement has codimension at least two in the product of
the line with the coefficient space. At the two remaining
points the incidence is empty. Its projection is closed by
properness of the line and has positive codimension. We may
therefore choose the coefficients over $F$ avoiding it.

These forms give an equivariant map from $\A^2\setminus0$
with scalar action to the twist with action by
$t\mapsto\delta(t^2)$. It induces a morphism
$f:\PP^1_F\to\mathcal V$ with the prescribed values, since
the latter action is through the structure group of the
torsor. The differential of the smooth atlas, pulled back
along this map before taking the quotient, gives a surjection
\eqn{
      \bigoplus_i\cO_{\PP^1}(2a_i)\longrightarrow
                                      f^*T_{\mathcal V}.
}
Indeed the tangent bundle of the open affine presentation
has the same weights as the coordinates on the vector space.
This proves the assertion on ampleness.

Conversely, the fibres of a torsor under any linear $F$-group
on $\PP^1_F$ at two $F$-points are isomorphic
(cf.\ Bouthier, \v Cesnavi\v cius and Scavia
\cite[Theorem~7.2.1]{bcs25}). Indeed twist by the fibre at
the first mark and write $J$ for the twisted group. On an
affine line containing both marks, the quotient by $J^\circ$
is a finite \'etale cover pulled back from $F$ by geometric
simple connectedness. Take the section through the given
point.

The resulting $J^\circ$-torsor
modulo the unipotent radical comes from $F$ by
\cite{rr84}, \cite[Theorem~5.8 and the sentence following
it]{gillecurves}, so is trivial by the first mark. Thus
the fibre at the second mark reduces to a torsor under a
unipotent group, which is trivial in characteristic zero.
Applying this to the pullback along any morphism
$\PP^1_F\to\mathcal V$ proves invariance along chains.
}

\pf{[Proof of Theorem~\ref{th:positive}]
The open $U$ is geometrically simply connected by purity
and simple connectedness of affine space in characteristic
zero. Every finite \'etale cover becomes constant over $U$.
On $U\times H$ the descent permutation is constant on each
component. Thus the descent datum on the constant cover is
equivalent to an action of $\pi_0(H)$. Hence
\eqn{
                   \pi_1^{\et}(\bar\X)\simeq\pi_0(H).
}
Over $\kb$ the preceding curve construction and Proposition~\ref{pr:veryfree}
give rational connectedness in the proper case of positive
dimension. In dimension zero use a constant object.

If $\X(\Ak)^{\EB}$ is empty, so is $\mathcal V(\Ak)^{\EB}$ by functoriality,
hence~\eqref{eq:ap} holds. Otherwise we first descend the
presentation. Choose a finite Galois extension defining it.
Choose lifts in (ii) for representatives of its Galois group,
using the identity for the identity. Enlarge the extension
to a finite Galois extension $L/k$ defining all the lifts
and use them after base change for $\Gal(L/k)$. The quotient
of two lifts of the same isomorphism is a constant translation
by Lemma~\ref{lem:positive-rigid}. The translation is defined
over $L$ by uniqueness. This proves~\eqref{eq:constant-defect}.
Proposition~\ref{pr:geometric-torsor} gives the required
$q:Y\to\X$, and Lemma~\ref{lem:positive-curves}
gives~\eqref{eq:positive-class}.

Apply Lemma~\ref{lem:all-torsors} to $q$ over $\mathcal V$.
It follows that $\mathcal V(\Ak)^{\EB}$ is contained in the right
hand side of~\eqref{eq:positive-local}. Conversely, let $x$
belong to that set and choose a corresponding
$\xi\in H^1(k,G)$. In the Cartesian square
\eqn{
 \xymatrix{
 W\ar[r]\ar[d]&Y_\xi\ar[d]^{q_\xi}\\
 \mathcal V\ar[r]&\X
 }
}
the point $x$ lifts to $W(\Ak)$. Indeed there are local lifts, and at almost
all finite places the fibre over the integral object is a
torsor under a smooth group over $\cO_v$, trivial on $k_v$.
To obtain integral lifts, first trivialize the induced finite
component torsor using properness. The fibre over such a
section is a torsor under a smooth group with connected
fibres and has a section by Lang's theorem and Hensel's lemma.

The open $W$ in the affine space of
Lemma~\ref{lem:positive-affine} has complement of codimension
at least two and is stable under the positive cocharacter
$\delta$. In the inverse image of any neighbourhood of $x$
take a nonempty box $W_f\times W_\infty$ in $W(\Ak)$ at the
finite and infinite places. By
\cite[Proposition~2.1]{wang26positive} there are $w\in W(k)$
and $r\in\Q_{>0}$ such that
\eqn{
                w_f\in W_f,\qquad w_\infty\in W_\infty\delta(r).
}
For dimension zero this is immediate. Since the action of
$\delta(r)$ preserves the image in the stack, $q_\xi(w)$
meets the given neighbourhood. This proves the reverse
inclusion in the rational closure. Now use~\eqref{eq:res-in-D}.
}

\subsubsection{Finite gerbes}\label{sec:finite-gerbes}

By a finite gerbe over $\X$ we mean a morphism which is
\'etale locally on $\X$ the classifying stack of a finite
group. We impose no commutativity or constancy condition on
the band.

\thm{\label{th:finite-gerbes}
Suppose $\X$ has a geometric presentation~\eqref{eq:positive}
satisfying (i) and (ii). Let $\mathcal B\to\X$ be a finite
gerbe. Then $\mathcal B$ has such a presentation with the
same $U$ and an extension
\eqn{
               1\longrightarrow A\longrightarrow
                 \widetilde H\longrightarrow H\longrightarrow1
}
over $\kb$, where $A$ is the geometric group of the gerbe.
In particular Theorem~\ref{th:positive} applies to
$\mathcal B$ and to any finite succession of such gerbes.
}
\pf{
We work first over $\kb$. By purity and homotopy invariance
we have
\eqn{
 \pi_1^{\et}(U)=1,\qquad H^2_{\et}(U,C)=0
}
for every constant finite abelian group $C$. The band of the pullback
of the gerbe to $U$ can be identified with the constant band
of $A$, since the torsor of such identifications is finite
\'etale with group $\operatorname{Out}(A)$. The stack of
equivalences from $BA_U$ to the pullback inducing the chosen
identification is a gerbe banded by $Z(A)$. Indeed locally
two such equivalences differ by an inner automorphism, and
the automorphisms of an equivalence are the central elements.
Thus this gerbe is neutral by
\cite[IV, 3.1.1 and 3.4.2]{giraud71}. In particular we have
a lift $U\to\ol{\mathcal B}$ of the atlas. Any two such
lifts are isomorphic over $U\to\bar\X$ since their sheaf of
isomorphisms is finite \'etale and surjective over $U$.

The lift is a smooth atlas, as is seen by the preceding
trivialization. The map of arrow schemes
\eqn{
 U\times_{\ol{\mathcal B}}U\longrightarrow
                  U\times_{\bar\X}U=U\times H
}
is finite \'etale and surjective. It is the pullback of a
finite \'etale map $\widetilde H\to H$. To see this, extend
the cover to $V\times H$ by purity. Every finite \'etale
cover of $\A^1\times S$ for $S$ smooth integral in
characteristic zero is pulled back from $S$. Indeed on the
generic fibre this follows by simple connectedness of the
geometric affine line by Riemann--Hurwitz. The isomorphism
with the pullback of the restriction to the zero section
extends by normality. Applying this successively proves the
assertion.

For $\tilde h,\tilde h'$ above $h,h'$ the composite
\eqn{
                 u\xrightarrow{\tilde h}uh
                          \xrightarrow{\tilde h'}uhh'
}
has second coordinate in the finite fibre above $hh'$, hence
independent of $u$ by connectedness of $U$.
Restriction to a fixed $u\in U(\kb)$ gives a multiplication
morphism on $\widetilde H$. The same holds for the identities
and inverses, and the groupoid identities give the group
identities. This argument works on geometric points since
all schemes involved are reduced. The kernel is the
automorphism group of the chosen lift over the base object.
Thus $\widetilde H$ is a linear algebraic group and
$\ol{\mathcal B}=[U/\widetilde H]$ with action through $H$.

The map $\widetilde H^\circ\to H^\circ$ is surjective with
central finite kernel by connectedness. Some positive multiple
of $\lambda$ lifts to $\widetilde H^\circ$. In fact the identity
component of the pullback to $\Gm$ maps to $\Gm$ by an
isogeny of tori. For the lifted cocharacter $\tilde\lambda$ the commutator
\eqn{
 \Gm\times\widetilde H^\circ\longrightarrow
      \ker(\widetilde H^\circ\to H^\circ),\qquad
          (t,h)\longmapsto[\tilde\lambda(t),h]
}
is constant by connectedness and finiteness of the kernel.
It is trivial at the identity. Thus $\tilde\lambda$ is
central, proving (i).

For (ii), choose a lift ${}^\sigma U\to U$ of the given
isomorphism of conjugate base stacks, equivariant for an
isomorphism ${}^\sigma H\to H$. The two resulting lifts of
${}^\sigma U$ to $\ol{\mathcal B}$ are isomorphic
over the given comparison on $\bar\X$, by the first paragraph.
Such an isomorphism gives an isomorphism of the two groupoids
above the chosen one on the base. On arrows, for fixed
$\tilde h$ the second coordinate is again independent of the
point of ${}^\sigma U$, since it lies above the prescribed
image of $h$. Compatibility with composition gives a group
isomorphism ${}^\sigma\widetilde H\to\widetilde H$ for which
the chosen lift is equivariant. This proves (ii).
}

\subsubsection{Geometric tori and flag varieties}

For smooth toric varieties $X$ with $H^0(X,\cO_X)=k$,
Wei, Xu and Zhu \cite[Theorem~1.2]{wxz26toric} prove
arithmetic purity with respect to $\Br_1 X$. Here the
torus presentation is required only on the geometric
universal cover.

\cor{\label{cor:toric-forms}
Suppose $\kb[\bar\X]=\kb$ and $\bar\X$ admits a finite
\'etale cover $[U/T]$, where $U\subseteq\A^n_{\kb}$ is
open with complement of codimension at least two and $T$
is a torus acting on $U$. Then Theorems~\ref{th:positive},
\ref{th:finite-gerbes} and~\ref{th:positive-three} apply.
In particular they apply to arbitrary $k$-forms of finite
quotients of products of weighted projective stacks.
}
\pf{
Put $\mathcal W=[U/T]$. Since $U$ is simply connected by
purity and $T$ is connected, $\mathcal W$ is the geometric
universal cover. For its finite group of deck transformations
$\Delta$ we have
\eqn{
 A=\kb[U]=\kb[\A^n],\qquad
 A^T=\kb[\mathcal W],\qquad (A^T)^\Delta=\kb .
}
Thus $A^T=\kb$ by integrality. Choose finitely many
nonconstant $T$-eigenvectors generating $A$. Their weights
lie in an open half-space. Indeed a nonzero nonnegative
integral relation would give an invariant product of
nonunits in $A$, necessarily nonzero. By rational convexity
some cocharacter is strictly positive on these weights.
For the resulting grading $A_0=\kb$. At the maximal ideal
$\mathfrak m=A_{>0}$ take homogeneous $T$-eigenvectors
lifting a basis of $\mathfrak m/\mathfrak m^2$. As in
Lemma~\ref{lem:positive-affine} they give polynomial
coordinates. Thus (i) holds in these coordinates.

The type of $U\to\mathcal W$ identifies the character lattice
of $T$ with $\Pic\mathcal W$. Indeed $\Pic U=0$ and
$\kb[U]^\times=\kb^\times$, so linearizations of the trivial
line bundle are precisely the characters of $T$. Torsors
under a split torus are classified by their type, by taking
a basis of the character lattice. Thus every isomorphism of
$\mathcal W$ or of a conjugate with $\mathcal W$ lifts to $U$
up to an isomorphism of the tori.

Over each element of $\Delta$ choose
such a lift, including its isomorphism over $\bar\X$. By
Lemma~\ref{lem:positive-rigid} for $U\to\mathcal W$, all
lifts of that element are obtained uniquely by translation
by $T$. Consequently the lifts form an algebraic group $H$
with identity component $T$ and component group $\Delta$,
using the opposite composition law for right actions.
Indeed each component is a copy of $T$, and composition is
regular there since a chosen lift conjugates translations by
a torus automorphism. Equivalently the chosen lifts identify
\eqn{
                 U\times_{\bar\X}U\simeq
                            \coprod_{\delta\in\Delta} U\times T
                                      =U\times H .
}
Here one first decomposes $\mathcal W\times_{\bar\X}\mathcal W$
by the deck transformations and pulls back by $U$ on both
sides. This also proves $\bar\X=[U/H]$.

An isomorphism ${}^\sigma\bar\X\to\bar\X$ lifts to the
universal covers. By the type argument it then lifts to
their torus torsors. Conjugating the preceding groups of
lifts gives an isomorphism ${}^\sigma H\to H$, regular
on the cosets of the tori. This proves (ii). Finally the
product of the weighted projective stacks is simply
connected by the same presentation, and is a finite \'etale
cover of its quotient stack.
}

In particular, for~\eqref{eq:positive} with $H^\circ$ a
torus it suffices to assume $\kb[\bar\X]=\kb$. Indeed
$[U/H^\circ]\to\bar\X$ is a finite \'etale cover as above.
Under (i) constancy of the functions is automatic.

The corollary includes the Cox presentations of complete
smooth toric Deligne--Mumford stacks. Indeed for a complete
fan the rays span the ambient rational vector space. In the
presentation of Fantechi, Mann and Nironi
\cite[Theorem~7.7]{fmn10}, the excluded coordinate subspaces
have codimension at least two, and replacing the diagonalizable
group by its identity component gives the universal cover.
Here we use the presentation over the algebraic closure.
The descent to $k$ in the corollary does not require an
action of a torus over $k$.

\cor{\label{cor:flag-gerbes}
Let $X$ be a product over $k$ of varieties of flags of
subspaces of vector spaces over $k$. Then arbitrary finite
gerbes over $X$ and their symmetric quotient stacks satisfy
Conjecture~\ref{conj:stackct} and arithmetic purity.
}
\pf{
For $0<r_1<\cdots<r_s<r_{s+1}=n$ take the open $U$ of
sequences of injections
\eqn{
          k^{r_1}\longrightarrow\cdots\longrightarrow
                              k^{r_s}\longrightarrow k^n .
}
The complement in the vector space of matrices has codimension
$\min_i(r_{i+1}-r_i+1)\ge2$. The group
$G=\prod_{i=1}^s\GL_{r_i}$ acts by $A_i\mapsto
g_{i+1}^{-1}A_i g_i$ with $g_{s+1}=1$, presenting the flag
variety as $[U/G]$. The cocharacter with components
$t^{s+1-i}I_{r_i}$ has all weights one. This presentation
is defined over $k$. Take products and apply
Theorem~\ref{th:finite-gerbes}. For the symmetric quotient
of a stack with presentation~\eqref{eq:positive}, use $U^m$
with group $H^m\rtimes\mathfrak S_m$ and the diagonal
cocharacter. The comparisons in (ii) are taken on all
factors at once.
}

\eg{\label{eg:perfect-gerbe}
Let $X=\operatorname{Gr}(r,n)$ with $2\le r\le n-2$.
Let $U$ be the space of full rank $n$ by $r$ matrices and put
\eqn{
 G_1=\{(g,z)\in\GL_r\times\Gm:\det g=z^2\},\qquad
 A=\SL_2(\mathbf F_5)
}
with $A$ viewed as a constant group. Identify the central
$\mu_2$ in $A$ with the kernel of $G_1\to\GL_r$. Set
\eqn{
 H=(G_1\times A)/\Delta\mu_2,\qquad
 \mathcal B=[U/H],\qquad\mathcal W=[U/G_1],
}
where the action on $U$ is through $\GL_r$. Thus
$\mathcal B\to X$ is a gerbe with geometric stabilizer $A$.
The group $G_1$ is connected since its projection to $\Gm$
has kernel $\SL_r$ and a section. It embeds as $H^\circ$,
so $\mathcal W\to\mathcal B$ is the geometric universal
cover after base change and
\eqn{
     \pi_1^{\et}(\ol{\mathcal B})\simeq
                          A/\mu_2\simeq\mathfrak A_5 .
}
There is no finite \'etale scheme cover of $\mathcal B$,
since the universal cover still has stabilizer $\mu_2$.
In fact $\mathcal B\to X$ has no section even over $\kb$.
Indeed $X_{\kb}$ is simply connected by its matrix
presentation. A section would lift to $\mathcal W$ and give
a square root of the determinant of the tautological bundle.
Its restriction to a line in the Grassmannian has degree
$-1$, a contradiction.

Since $U(k)\ne\varnothing$, we have $\mathcal B(\Ak)^{\EB}\ne
\varnothing$. Corollary~\ref{cor:flag-gerbes} and
Theorem~\ref{th:derived-top} give
\eqn{
 \rescl{\mathcal B(k)}=\mathcal B(\Ak)^{\EB}
       \quad\text{nowhere dense in}\quad
       \bigcap_{j\ge0}D_j(\mathcal B)=\mathcal B(\Ak)^{\Br}.
}
The last equality follows from~\eqref{eq:solv-finite}, since
$\mathfrak A_5$ is perfect. By Theorem~\ref{th:positive} the
classes of rational curves on every open as in~\eqref{eq:ap}
are classified by $H^1(F,H)$ for every field $F/k$.
}

\subsection{Towers of bundles and finite gerbes}\label{sec:towers}
\label{sec:tower-curves}

By a flag variety we mean a variety which over the algebraic
closure is a quotient $G/P$ of a connected semisimple group
by a parabolic subgroup. We allow all types. By a flag bundle
we mean a representable morphism which is \'etale locally
on the base the projection of a product with a fixed split
flag variety. In particular arbitrary forms of a flag variety
over $k$ are allowed. The structure group need not be connected.

\thm{\label{th:flag-tower}
Let
\eqn{
      \mathcal X_m\longrightarrow\mathcal X_{m-1}
                \longrightarrow\cdots\longrightarrow\mathcal X_0
}
be a tower over $k$. Suppose $\mathcal X_0$ is as in
Theorem~\ref{th:positive}, for example $\Spec k$. At each
step take one of the following morphisms.
\enmt{[(i)]
\item A flag bundle.
\item A finite gerbe.
\item A representable finite \'etale cover with geometrically
connected total space.
\item A morphism which is \'etale locally on the base a
product with a smooth proper Deligne--Mumford stack
$[W/D]$, where $W$ is an open of affine space with complement
of codimension at least two and $D$ is a split diagonalizable
group acting linearly and preserving $W$.
}
Then $\mathcal X_m$ satisfies arithmetic purity. If
$\mathcal X_0$ is proper, $\mathcal X_m$ is geometrically
rationally connected and satisfies
Conjecture~\ref{conj:stackct}.

If $\mathcal X_m(\Ak)^{\EB}\ne\varnothing$, there is a torsor
$Y\to\mathcal X_m$ under a linear $k$-group $H$ for which
\eqref{eq:positive-local} holds on all the indicated open
substacks, with $H$ in place of $G$.
}

For example, one may take flag varieties of twisted vector
bundles, gerbes of roots of line bundles, weighted projective
stacks and flag bundles of different types at successive
steps. By \cite[Theorem~7.7]{fmn10}, (iv) includes products
locally trivial in the \'etale topology with a fixed smooth
proper toric Deligne--Mumford stack given by a Cox presentation. Even the base change
to $\kb$ of a flag bundle need not be a product. The closed
sets removed in~\eqref{eq:ap} may dominate every preceding
member of the tower.

\subsubsection{Approximation modulo a parabolic subgroup at infinity}

Put $k_\infty=\prod_{v\mid\infty} k_v$ and write $\A_k^f$
for the finite ad\`eles. For a linear $k$-group $H$ write
$H_\infty=H(k_\infty)$ and $H_\infty^+$ for its identity
component in the usual topology. Let $G$ be a semisimple
simply connected $k$-group and $P$ a $k$-parabolic subgroup.
In applying strong approximation off infinity the bound on
the number of translates must be independent of the congruence
conditions at the finite places. Compare the filling property
of Jolissaint and
Robertson \cite[Proposition~2.5]{jr00}.

\lemm{\label{lem:flag-translates}
Let $\Gamma$ be any lattice in $L=G_\infty$. Put
$d=\dim_{\mathbf R}(L/P_\infty)$ and $e=[P_\infty:P_\infty^+]$.
For every nonempty open $\Omega\subset L/P_\infty^+$ there
are $\gamma_1,\ldots,\gamma_s\in\Gamma$ with
\eqn{
       L/P_\infty^+=\bigcup_{i=1}^s\gamma_i^{-1}\Omega,
                       \qquad s\le e(d+1).
}
}
\pf{
First consider $M=L/P_\infty$ and a nonempty open $O\subset M$.
Let $o$ be the identity coset. We regard $M$ as the real
points of the flag variety obtained by restriction of scalars
to $\mathbf R$. Indeed over each completion the parabolics
of the given type are conjugate over that field. There is an
open cell $C$ at $o$ and an $a\in P_\infty$ such that
$a^nx\to o$ uniformly on compact subsets of $C$. To see this,
write $P=P_G(\lambda)$ for a $k$-cocharacter by
\cite[Theorem~25.1]{milneag}. The opposite unipotent radical
maps isomorphically to the open cell. Conjugation by
$\lambda(t)$ contracts it as $t$ tends to infinity, as is
seen on its Lie algebra by the negative weights. Take
$a=\lambda(2)$ at each infinite place.

Choose $g_0,\ldots,g_d\in L$ with $g_i o\in O$ and
$\bigcup_i g_i C=M$. In fact for the algebraic group
$\mathbf L$ and flag variety $\mathbf M$ over $\mathbf R$
in question, the incidence
\eqn{
 \{(x,(g_i))\in\mathbf M\times\mathbf L^{d+1}:
                         g_i^{-1}x\notin\mathbf C\ \text{for all }i\}
}
has dimension at most $d+(d+1)(\dim\mathbf L-1)$ by
geometric transitivity. Its projection is closed by
properness, so the complement meets every nonempty real
open of $\mathbf L^{d+1}(\mathbf R)$. Here $\mathbf C$ is
the algebraic open cell.

We may choose the $g_i$ recurrent for right translation by
$a^{-1}$ on $\Gamma\backslash L$. Indeed the quotient has a
finite invariant measure with full support, so Poincar\'e
recurrence applied to a countable base gives a set of full
measure of recurrent points. Take compact $K_i\subset g_i C$
covering $M$. For each $i$ there are $n_j\to\infty$ and
$\delta_j\in\Gamma$ with $\delta_j g_i a^{-n_j}\to g_i$.
Then
\eqn{
    \delta_j x=(\delta_j g_i a^{-n_j})a^{n_j}g_i^{-1}x
                        \longrightarrow g_i o
                   \quad\text{uniformly for }x\in K_i .
}
Hence one element of $\Gamma$ takes $K_i$ into $O$. This
proves the bound $d+1$ for $M$. In particular every orbit
of $\Gamma$ is dense in $M$.

The space $M'=L/P_\infty^+$ is a compact connected covering
of $M$ with deck group $P_\infty/P_\infty^+$. Here $L$ is
connected by Cartan's theorem \cite[Theorem~1.1]{cartanconn}.
Every nonempty minimal closed $\Gamma$-invariant subset of
$M'$ maps onto $M$. Its deck translates are equal or disjoint
by minimality and cover $M'$. As they are finite in number,
connectedness implies that the subset is $M'$. Such a minimal
subset exists in every orbit closure by compactness.

For a fixed fibre of $M'\to M$, choose an element of $\Gamma$
for each of its $e$ points taking the point into $\Omega$.
There is a nonempty open $O$ in $M$ whose full inverse image
is covered by the corresponding inverse translates of
$\Omega$. Use the first part for $O$ and compose the two
sets of elements. This gives the stated bound.
}

\prop{\label{pr:parabolic-sa}
Assume that $P$ contains no almost simple factor of $G$.
Let $W\subset G$ be open with complement of codimension at
least two. For any nonempty opens
$W_f\subset W(\A_k^f)$ and $W_\infty\subset W(k_\infty)$
there exists $g\in W(k)$ satisfying
\eqn{
               g_f\in W_f,\qquad
               g_\infty\in W_\infty P_\infty^+ .
}
}
\pf{
The assertion is clear for $G=1$. Each almost simple
$k$-factor of $G$ is $k$-isotropic, since it has a proper
$k$-parabolic subgroup. Thus $G$ satisfies arithmetic purity
of strong approximation off infinity by Cao and Huang
\cite[Theorem~1.4]{ch20pure} and the product theorem of
Cao, Liang and Xu \cite[Proposition~4.7]{clx19arithmetic}.
In the first result we may pass from one infinite place to
all of them by projection, since every nonempty open of the
group has points at each infinite place.

Put $Z=G\setminus W$ and $b=e(d+1)$ as in
Lemma~\ref{lem:flag-translates}. Take smooth group models
$\mathfrak G$ and the closure $\mathfrak Z$ outside finitely
many places. Shrink $W_f$ to a nonempty product with local
conditions $W_v$ at $v$ in a finite set $S$ of finite places
and with integral conditions in $\mathfrak G\setminus
\mathfrak Z$ elsewhere. We may enlarge $S$ so that
\eq{\label{eq:large-flag}
    |\mathfrak G(\kappa_v)|>b\,|\mathfrak Z(\kappa_v)|
                                  \qquad(v\notin S,\ v\nmid\infty)
}
by Lang--Weil and the dimension bound on $\mathfrak Z$.
Here $\kappa_v$ is the residue field. At the added places
keep the original conditions. For $v\in S$ shrink $W_v$ to
a coset $K_v g_v$ with $K_v$ a compact open subgroup of
$G(k_v)$. Put $K_v=\mathfrak G(\cO_v)$ at the remaining
finite places. By Borel and Harish-Chandra
\cite[Theorem~9.4]{bhc62}, applied after restriction of
scalars, $\Gamma=G(k)\cap\prod_{v\nmid\infty}K_v$ is a
lattice in $L$.

Apply Lemma~\ref{lem:flag-translates} to the image of
$W_\infty$ in $L/P_\infty^+$. For the resulting $\gamma_i$
put
\eqn{
                W'=G\setminus\bigcup_{i=1}^s\gamma_i^{-1}Z .
}
Its complement still has codimension at least two. For $v\in S$,
every point of $K_v g_v$ is in $W'(k_v)$ since all its
translates by the $\gamma_i$ are in $W_v$. At every other
finite place there is a point of $\mathfrak G(\cO_v)$
avoiding all $\gamma_i^{-1}\mathfrak Z$ on reduction by
\eqref{eq:large-flag} and smoothness. These integral
conditions are those of a model of $W'$ outside $S$.
Strong approximation for $W'$ off infinity gives a $g_0\in
W'(k)$ meeting them and the conditions at $S$. All $\gamma_i
g_0$ meet the original finite conditions, and one of them
satisfies the required condition at infinity.
}

\subsubsection{Descent data on the successive torsors}

We use the geometric torsors of
Proposition~\ref{pr:geometric-torsor}. Write $K=\kb$.
For each member $\mathcal M$ of the tower we construct
a torsor $U\to\ol{\mathcal M}$ under a linear $K$-group
$H$ with comparisons $F_\sigma$ as in~\eqref{eq:constant-defect}. The data are defined over some
finite Galois extension, which may be enlarged at each step.
We require $U$ to be a smooth integral quasi-projective
scheme with
\eq{\label{eq:two-vanish}
        \pi_1^{\et}(U)=1,\qquad H^2_{\et}(U,C)=0
             \quad\text{for every finite abelian group }C.
}
We require also
\eq{\label{eq:upic}
              K[U]^\times=K^\times,\qquad\Pic U=0.
}

Let $U_0\to\mathcal M$ be a $k$-form of this torsor under
$H_0$. We consider the forms for which, after identifying
$\bar U_0$ with $U$ over $\ol{\mathcal M}$, the descent
isomorphisms are
\eqn{
 {}^\sigma U\xrightarrow{F_\sigma} U\xrightarrow{R_{h_\sigma}} U,
                   \qquad h_\sigma\in H(K).
}
This includes all fibres over $k$-objects of the gerbe of
Proposition~\ref{pr:geometric-torsor}, since changing a
trivialization of an object over $K$ acts by a constant
translation. Twisting $U_0$ over $k$ also changes the
comparisons only by such translations.

For such a form $U_0$ let $W\subseteq U_0$ be any
$H_0^\circ$-invariant open whose complement has codimension
at least two. We require that for all nonempty open subsets
$W_f\subset W(\A_k^f)$ and $W_\infty\subset W(k_\infty)$
there exists $w\in W(k)$ with
\eq{\label{eq:arch-lift}
             w_f\in W_f,\qquad
             w_\infty\in W_\infty H_{0,\infty}^+ .
}
For $\mathcal X_0$ these assertions follow from the proof
of Theorem~\ref{th:positive}. In fact~\eqref{eq:two-vanish} and~\eqref{eq:upic}
hold by purity and restriction from affine space, and~\eqref{eq:arch-lift} follows from
Lemma~\ref{lem:positive-affine} and
\cite[Proposition~2.1]{wang26positive}, since $\delta(r)$
belongs to the identity component for $r>0$.

\lemm{\label{lem:finite-steps}
The assertions above are preserved under a finite gerbe and
under a representable finite \'etale cover with geometrically
connected total space.
}
\pf{
Let $\mathcal N\to\mathcal M$ be a finite gerbe. In
Theorem~\ref{th:finite-gerbes} only~\eqref{eq:two-vanish}
is needed to trivialize the gerbe over $U$. By the K\"unneth
formula \cite[Expos\'e~XIII, Proposition~4.6]{sga1} applied
to each component, every finite \'etale cover of $U\times H$
comes from $H$. As in that theorem we obtain
\eqn{
 \xymatrix{
 U\ar[r]\ar[d]_{\id}&\ol{\mathcal N}\ar[d]\\
 U\ar[r]&\ol{\mathcal M}
 }
 \qquad
 \ol{\mathcal N}=[U/\widetilde H],\qquad
 \ol{\mathcal M}=[U/H]
}
with $\widetilde H\to H$ a finite extension. Lift the
chosen comparisons as in Theorem~\ref{th:finite-gerbes}.
Their composition differs from the required comparison
by a section $U\to\widetilde H$ above a constant element
of $H$. This section is constant since the fibre is finite.
Every form under consideration therefore gives such a form
at the preceding stage. The underlying scheme is unchanged
and the map of real or complex identity components is
surjective by smoothness. Thus~\eqref{eq:arch-lift} follows.

For a finite \'etale cover, its pullback to $U$ is constant.
The descent permutations give a transitive $\pi_0(H)$-set.
Choose an element and let $H_1\subseteq H$ be its stabilizer,
so the geometric cover is $[U/H_1]$. For each comparison,
adjust it by a translation in $H(K)$ to carry the chosen
section of the pullback to the chosen section, using
transitivity. The adjusted group isomorphisms identify
the stabilizers. The defect in~\eqref{eq:constant-defect}
belongs to $H_1(K)$ since it fixes the section. On descending,
the action of $H_1$ extends to the corresponding form of $H$
by the same adjusted comparisons. These groups have the
same identity component, so~\eqref{eq:arch-lift} is unchanged.
}

\subsubsection{Lifting the bundle of isomorphisms}

Let $\mathcal N\to\mathcal M$ be a flag bundle with fibre
$F$. We work geometrically. Put $A=\Aut(F)$
and choose $o\in F(K)$ with stabilizer $A_o$. By Demazure's
theorem \cite[Lemma~3.2]{jl15flags}, $A$ is linear, $A^\circ$
is semisimple and $A^\circ$ is transitive on $F$. The centre
of $A^\circ$ lies in every parabolic, hence is trivial by
faithfulness. Write
\eqn{
       G\longrightarrow A^\circ,\qquad Z=\ker(G\to A^\circ)
}
for the simply connected cover and let $P$ be the preimage
of $(A^\circ)_o$. Thus $F=G/P$ and no simple factor of $G$
is contained in $P$. Every component of $A$ meets $A_o$.
Conjugation by an element of $A_o$ induces an automorphism
of $A^\circ$ preserving $(A^\circ)_o$ and lifts uniquely
to an automorphism of $G$ preserving $P$ by the universal
property of the simply connected cover.

\lemm{\label{lem:flag-presentation}
Suppose the torsor $U\to\ol{\mathcal M}$ and comparisons
as above have been constructed. There are a linear group
$\widehat H$ and a commutative diagram
\eqn{
 \xymatrix{
 E\ar[r]\ar[d]&\ol{\mathcal N}\ar[d]\\
 U\ar[r]&\ol{\mathcal M}
 }
 \qquad
 1\longrightarrow P\longrightarrow\widehat H
                \longrightarrow H\longrightarrow1
}
where $E\to U$ is a $G$-torsor and $E\to\ol{\mathcal N}$
is an $\widehat H$-torsor. The square identifies $E/P$ with
the fibre product. The scheme $E$ satisfies~\eqref{eq:two-vanish}
and~\eqref{eq:upic}.
The comparisons lift to $E$ with~\eqref{eq:constant-defect}.
For every form under consideration in~\eqref{eq:arch-lift},
the diagram, the $G$-torsor and the exact sequence descend
with the groups replaced by $k$-forms.
}
\pf{
Let $\mathcal R$ be the $A$-torsor on $U$ of isomorphisms
from $F\times U$ to the pullback of $\ol{\mathcal N}$.
It is the pullback of the same torsor on
$\ol{\mathcal M}$, hence has a right $H$-action commuting
with $A$. Since $U$ is simply connected, $\mathcal R/A^\circ$
is constant. Choose one component $R$ of $\mathcal R$.
It is an $A^\circ$-torsor on $U$. The gerbe of lifts to $G$
has band $Z$ and is neutral by~\eqref{eq:two-vanish}. Take
such a lift $E\to U$ with $E/Z=R$. It is smooth, integral
and quasi-projective since it is a torsor under a connected
affine group over $U$.

Write $p:E\to U$ for the projection. Since $G$ is simply
connected, the K\"unneth formula on an \'etale trivialization
of $p$ and descent give $\pi_1^{\et}(E)\simeq\pi_1^{\et}(U)$.
Moreover $\Pic G=\Br G=0$ and $K[G]^\times=K^\times$
\cite[proof of Lemma~2.1]{cdx19comparing}. For every finite
abelian group $C$, Kummer gives $H^i_{\et}(G,C)=0$ for
$i=1,2$. Applying smooth base change \cite[0EYU]{sp} to
$G\to\Spec K$ on the same trivialization, we obtain
\eqn{
 p_*C=C,\qquad R^1p_*C=R^2p_*C=0,\qquad
 H^2_{\et}(U,C)\xrightarrow{\ \sim\ }H^2_{\et}(E,C),
}
where the last isomorphism follows from Leray.
For a smooth connected chart $S$ we have
\eqn{
 K[S\times G]^\times=K[S]^\times,\qquad
 \Pic(S\times G)=\Pic S .
}
For units we restrict to the fibres. For the Picard group
we first replace $G$ by its open cell, a product of a torus
and an affine space. The prime divisors in the complement
are pulled back from $G$, hence are principal. Thus
\eqref{eq:upic} follows by descent.

Write $r(e)\in R$ for the image of $e\in E$. Evaluation of
$r(e)$ at $o$ gives the atlas $E\to\ol{\mathcal N}$
and identifies $E/P$ with the indicated fibre product.
Let $J\subset H\times A_o$ be the stabilizer of the component
$R$ under the commuting actions on $\mathcal R$. The group $J$
is open and closed, and $J\to H$ is surjective since $A_o$
meets every component. We have a Cartesian square
\eqn{
 \xymatrix{
 E\times_{\ol{\mathcal N}}E\ar[r]^-{t}\ar[d]&
                      E\ar[d]^-r\\
 E\times J\ar[r]^-{(e,h,a)\mapsto r(e)ha}&R .
 }
}
Indeed an arrow with source $e$ and target $e'$ first gives
the arrow $h$ in the presentation of $\ol{\mathcal M}$.
The two frames $r(e)h$ and $r(e')$ agree on $o$ precisely when
they differ by a unique $a\in A_o$ as indicated. This also
describes the square on families. The bottom label uses
precomposition for the right action of $A_o$.

Since $r$ is finite \'etale, the left vertical map is the
pullback of a finite \'etale cover $\widehat H\to J$ by
simple connectedness of $E$ and K\"unneth. Composition maps
to multiplication in $J$. As in Theorem~\ref{th:finite-gerbes},
the finite fibres and connectedness of $E$ show that it gives
a group law on $\widehat H$. The kernel over $H$ is $P$.
Indeed the arrows over $h=1$ are exactly $(e,ep)$ for $p\in P$,
and the resulting element of $\widehat H$ is independent of
$e$, since it lies over $(1,\bar p)$ with $\bar p\in A_o$ the
image of $p$. This proves the assertions about the torsors
and the exact sequence.

For $\hat h$ over $(h,a)$ and $g\in G$ we have
\eq{\label{eq:normal-action}
                 (eg)\hat h=(e\hat h)\beta_a(g)
}
where $\beta_a$ lifts conjugation by $a^{-1}$. The two
sides agree modulo $Z$ by the construction with frames.
Their ratio in $Z$ is constant in $g$ by connectedness
and is trivial at the identity.

For a comparison $F_\sigma:{}^\sigma U\to U$ use the
$k$-structure of the flag bundle to transport the frames.
Choose a pointed isomorphism
${}^\sigma(F,o)\simeq(F,o)$ so that the transported component
is $R$. This is possible by adjusting any such isomorphism
by an element of $A_o$. The resulting map on $R$ lifts to a morphism
\eqn{
 \xymatrix{
 {}^\sigma E\ar[r]^-{F'_\sigma}\ar[d]&E\ar[d]\\
 {}^\sigma R\ar[r]&R
 }
}
since the pullback of $E\to R$ to ${}^\sigma E$
is finite \'etale and ${}^\sigma E$ is simply
connected. As in
\eqref{eq:normal-action}, the lift is equivariant for the
induced isomorphism of simply connected groups, so it is an
isomorphism of torsors over $F_\sigma$. It gives an isomorphism
of the arrow schemes above the comparison of $J$ induced by
the two group isomorphisms on $H$ and $A_o$. Hence it induces
a group isomorphism on $\widehat H$, again by constancy in the
finite fibres.

For $\sigma,\tau$, the two comparisons of $R$ differ by a
constant element of $J$. Its first component is the defect
on $U$, and its second is the difference of the two pointed
identifications of the flag variety, acting by precomposition.
The difference of the two comparisons of $E$ is therefore
constant in $\widehat H$ by connectedness, giving
\eqref{eq:constant-defect}. All choices can be made over a
finite Galois extension by first taking representatives for
the field of definition and then enlarging it.

Finally, each $F'_\sigma$ and each translation by $\widehat H$
respects the $G$-action up to a group isomorphism preserving
$P$, and induces the given comparison or a translation on
$U$. Thus for descent isomorphisms obtained from the
$F'_\sigma$ by translations the diagram descends. The induced
isomorphisms on $G$ satisfy the cocycle condition by faithfulness
of its action on $E$, and those on $P$ agree with the ones
induced from $\widehat H$ by~\eqref{eq:normal-action}.
This proves the last assertion.
}

\subsubsection{Bundles with a diagonalizable group in the presentation}

We now consider a morphism $\mathcal N\to\mathcal M$ as in
(iv). Over $K$ write its fibre as
\eqn{
       \mathcal F=[W/D],\qquad W\subseteq V=\A^n_K,\qquad
       \codim_V(V\setminus W)\ge2 ,
}
where $D$ is diagonalizable, acting linearly on $V$. Put $M=\Hom(D,\Gm)$. We first give the relative form of
the presentation that will be used both for descent and for
rational curves.

\lemm{\label{lem:cox-relative}
Let $S$ be a smooth integral $K$-scheme and let
$f:\mathcal R\to S$ be \'etale locally a product with
$\mathcal F$. Suppose
$\pi_1^{\et}(S)=1$, $K[S]^\times=K^\times$ and
$H^2_{\et}(S,\Gm)=0$. There is an exact sequence
\eq{\label{eq:relpic}
     0\longrightarrow\Pic S\xrightarrow{f^*}\Pic\mathcal R
                 \longrightarrow M\longrightarrow0
}
after identifying the Picard group of one geometric fibre
with $M$. Any splitting gives a $D$-torsor $E\to\mathcal R$,
unique up to isomorphism for that splitting, which \'etale
locally on $S$ is the given presentation of $\mathcal F$
up to automorphisms of $D$.
}
\pf{
For a connected smooth \'etale chart $S'$ trivializing the
family, we have
\eqn{
 \Pic(S'\times\mathcal F)=\Pic S'\oplus M,\qquad
          \Gamma(S'\times\mathcal F,\Gm)=\Gamma(S',\Gm).
}
Indeed $\Pic(S'\times W)=\Pic S'$ by homotopy invariance
and regularity. After removing the pullback from $S'$ a
linearization is given by a character, since a unit on
$S'\times W\times D$ comes from $S'\times D$ and the group
of characters is constant. Here we take the type convention
in which the coordinate functions on $W$ have the weights
of the right action.

The changes of trivialization preserve the monoid in $M$
of classes with nonzero sections on the geometric fibre.
It is generated by the coordinate weights since $K[W]=K[V]$.
The weights span $M_\Q=M\otimes\Q$ by finiteness of the
stabilizers. They admit no nonzero relation with nonnegative
integral coefficients even modulo torsion, since a power of
the resulting monomial would be a nonconstant invariant,
contrary to properness. Thus they generate a strictly convex
rational polyhedral cone spanning $M_\Q$.

The group of automorphisms of $M$ preserving the monoid is
finite. Indeed
modulo torsion it permutes the primitive generators of the
extremal rays, and the kernel on the free quotient is finite.
In particular there is a cocharacter of $D$ positive on all
weights and fixed by these automorphisms, obtained by summing
the translates of one positive cocharacter.

Consequently the locally constant relative Picard sheaf
$R^1 f_*\Gm$ has finite monodromy and is constant by simple
connectedness. Since $f_*\Gm=\Gm$, the Leray sequence gives
\eqref{eq:relpic}. Finally
\eqn{
 H^1_{\et}(\mathcal R,D)\ \xrightarrow{\ \sim\ }\
                           \Hom(M,\Pic\mathcal R)
}
by the type map. This follows by decomposing $D$ into tori
and groups of roots of unity and applying Kummer, as the units
are $K^\times$. A splitting therefore defines $E$. Locally
on $S$ its type agrees with that of $W$ up to a change of
characters and pullbacks of line bundles on the base. After
trivializing these bundles and taking roots of units on the
base, the torsors are isomorphic, proving the claim.
}

\lemm{\label{lem:cox-step}
Let $U\to\ol{\mathcal M}$ be as in
Lemma~\ref{lem:flag-presentation}. For a morphism in (iv)
we have a diagram and an exact sequence
\eqn{
 \xymatrix{
 E\ar[r]\ar[d]&\ol{\mathcal N}\ar[d]\\
 U\ar[r]&\ol{\mathcal M}
 }
 \qquad
 1\longrightarrow D\longrightarrow\widehat H
                         \longrightarrow H\longrightarrow1
}
with the assertions of Lemma~\ref{lem:flag-presentation}
concerning the horizontal torsors, the comparisons and
descent. The fibres of $E\to U$ are geometrically isomorphic
to $W$ with its $D$-action up to automorphisms of $D$.
}
\pf{
We have $H^2_{\et}(U,\Gm)=0$. Indeed the group is torsion
by \cite[Lemma~3.5.2]{cts21} and its torsion vanishes by
Kummer and~\eqref{eq:two-vanish}. Put
$\mathcal R=U\times_{\ol{\mathcal M}}\ol{\mathcal N}$
and take $E\to\mathcal R$ as in Lemma~\ref{lem:cox-relative},
using $\Pic U=0$. The map $E\to U$ is \'etale locally the
projection of a product with $W$, hence quasi-affine by
descent. Thus $E$ is a smooth integral quasi-projective
scheme. The proof of~\eqref{eq:two-vanish} for $E$ in
Lemma~\ref{lem:flag-presentation} applies here with $W$ in
place of $G$. Indeed $W$ is simply connected, has vanishing
second cohomology with finite coefficients, and on products
with smooth charts its units and Picard group come from the
chart.

We have a $D$-torsor
\eqn{
 E\times_{\ol{\mathcal N}}E\longrightarrow
        E\times_{\ol{\mathcal N}}\mathcal R=E\times H .
}
Fix $e\in E(K)$. The section $h\mapsto(e,h)$ and
\eqref{eq:upic} give
\eqn{
 K[H]^\times\xrightarrow{\ \sim\ }K[E\times H]^\times,\qquad
 \Pic H\xrightarrow{\ \sim\ }\Pic(E\times H).
}
Indeed a unit is constant on each fibre over $H$. For the
second assertion each component of $H$ contains an open
isomorphic to an open in affine space by the Levi decomposition
and the open cell. Its product with $E$ has trivial Picard
group by regularity and homotopy invariance. All prime divisors
in the complement come from $H$, and the section gives
injectivity. Decomposing $D$ into factors $\Gm$ and $\mu_n$
and applying Kummer, we obtain
\eqn{
       H^1_{\et}(H,D)\xrightarrow{\ \sim\ }H^1_{\et}(E\times H,D).
}

Write $\widehat H\to H$ for the resulting $D$-torsor. As in
Theorem~\ref{th:finite-gerbes}, the groupoid with arrows
$E\times\widehat H$ gives a group law on $\widehat H$ making
$E\to\ol{\mathcal N}$ a torsor. Here we use that every
map from $E$ into a fibre of $\widehat H\to H$ is constant,
since $D$ is diagonalizable and $K[E]^\times=K^\times$.
The kernel is $D$ by the description of the arrows inducing
the identity over $U$. In particular $\widehat H$ is affine.

Each comparison on $U$ induces one on $\mathcal R$. It lifts
to $E$ up to an isomorphism of the groups $D$ by
Lemma~\ref{lem:cox-relative}, since the type is an isomorphism
onto $\Pic\mathcal R$. The induced map on arrows is independent
of the source in its second coordinate, by the same constancy
in fibres. Hence the lift is equivariant up to an isomorphism
of the groups $\widehat H$. Its defect with another comparison
lies over a constant element of $H$ and is again constant.
Thus we have~\eqref{eq:constant-defect}. The comparisons and
translations preserve the diagram, the normal subgroup $D$
and its action. Therefore they descend them for all the
forms under consideration.
}

\subsubsection{Approximation in the fibres}

\lemm{\label{lem:flag-step}
In Lemmas~\ref{lem:flag-presentation} and~\ref{lem:cox-step},
\eqref{eq:arch-lift} for the forms of $U$ implies
\eqref{eq:arch-lift} for the indicated forms of $E$.
}
\pf{
Choose such a form over $k$ and denote the descended objects
by the same letters. We have a smooth surjection $p:E\to U$
with geometrically integral fibres. By smoothness the image of $\widehat H_\infty^+$ in
$H_\infty^+$ is an open subgroup, hence is all of $H_\infty^+$. Let $W\subseteq E$ be a $\widehat H^\circ$-invariant
open with complement of codimension at least two. Put
\eqn{
 U'=p(W),\qquad
 U''=\{u\in U':\codim_{E_u}(E_u\setminus W_u)\ge2\}.
}
The open $U'$ is $H^\circ$-invariant and its complement
has codimension at least two by smoothness and surjectivity
of $p$. By the fibre dimension theorem $U''$ contains a
dense open $U_1$ of $U'$.

Take nonempty $W_f,W_\infty$ as in~\eqref{eq:arch-lift} for
$W$. Shrink $W_f$ to a product imposing conditions $W_v$ at
a nonempty finite set $S$ and integral conditions elsewhere.
After enlarging $S$ we can lift every integral point of $U'$
to an integral point of $W$ outside $S$. Indeed spread out
$W\to U'$ as a smooth surjection with geometrically integral
fibres, since they are nonempty opens of the fibres of $p$. The assertion follows by uniform Lang--Weil
and Hensel's lemma. For uniformity one may use finitely many
affine charts, where the nonempty open fibres have bounded
degrees by the equations on each chart.

The images $p(W_v)$ and $p(W_\infty)$ are open by smoothness.
At one $v\in S$ intersect $p(W_v)$ with $U_1(k_v)$, retaining
a nonempty open. By~\eqref{eq:arch-lift} on $U'$ we obtain
$u\in U_1(k)$ meeting the finite conditions, integral in
$U'$ outside $S$, and satisfying
\eqn{
                      u_\infty\in p(W_\infty) H_\infty^+ .
}
Write $u_\infty=p(w_\infty)h$ with $w_\infty\in W_\infty$
and lift $h$ to $\hat h\in\widehat H_\infty^+$. Then
\eqn{
 W_u(\A_k^f)\cap W_f\ne\varnothing,\qquad
 w_\infty\hat h\in W_u(k_\infty)\cap W_\infty\hat h.
}
Indeed at the finite places outside $S$ the integral lifts
above are integral in the fibre over the section $u$ of
the model of $U'$.

In case (iv), $E_u$ presents the fibre over $u$ of the
pullback of $\mathcal N$ to $U$ as a quotient by a $k$-form
of the diagonalizable group. By Lemma~\ref{lem:positive-affine}
it is a large open in an affine space with a positive
$k$-cocharacter of this group. Here we use the cocharacter
constructed in Lemma~\ref{lem:cox-relative} over $K$ before
applying Lemma~\ref{lem:positive-affine}. The image of the
$k$-cocharacter lies in $\widehat H^\circ$. Thus $W_u$ is
stable under it and has complement of codimension at least
two in the affine space. Apply
\cite[Proposition~2.1]{wang26positive} in this fibre, with
the inverse images of $W_f$ and $W_\infty\hat h$, to obtain
\eqref{eq:arch-lift}.

In case (i), the $G$-torsor $E_u$ is everywhere locally
soluble, hence
has a $k$-point by the Hasse principle of Kneser, Harder and
Chernousov \cite[Theorem~6.6]{pr94}. Identify $E_u$ with $G$
by such a point. The action of $P$ becomes right multiplication
and $W_u$ has complement of codimension at least two. Applying
Proposition~\ref{pr:parabolic-sa} to the inverse images of
$W_f$ and $W_\infty\hat h$ in this fibre, we obtain
$w\in W_u(k)$ with
\eqn{
        w_f\in W_f,\qquad w_\infty\in W_\infty\hat h P_\infty^+
                                   \subseteq W_\infty\widehat H_\infty^+.
}
This proves the lemma.
}

\subsubsection{Rational curves in the tower}

\lemm{\label{lem:cox-line}
Let $f:\mathcal R\to\PP^1$ be a bundle as in (iv) over an
algebraically closed field of characteristic zero. There is
a self-map $\rho$ of $\PP^1$ fixing $0,1$ and a family of
lifts of $\rho$ to $\mathcal R$ with dominant evaluation at
$0,1$ in $\mathcal R_0\times\mathcal R_1$.
}
\pf{
We use Lemma~\ref{lem:cox-relative} with $S=\PP^1$.
The extension~\eqref{eq:relpic} of $M$ by $\Z$ has class
killed by the exponent $m$ of $M_{\rm tors}$, taking $m=1$
if it is trivial. Pullback by $\rho:z\mapsto z^m$ multiplies
the map on the subgroup $\Pic\PP^1$ by $m$ and leaves the
map on the relative Picard group the identity with the
induced identification. Thus the new extension splits.
Replace $\mathcal R$ by this pullback and let $E\to\mathcal R$
be the resulting $D$-torsor.

Taking the relative spectrum of the direct image of $\cO_E$
over the line gives a scheme $V'$ containing $E$. The pair
$E\subseteq V'$ is \'etale locally the product with
$W\subseteq V$, since regular functions on $W$ extend to $V$.
Use the invariant positive cocharacter $\lambda$ of
Lemma~\ref{lem:cox-relative}. The changes of coordinates of
$V'$ respect the positive weights. Indeed the local
identifications of the character groups preserve the
effective monoid and the chosen cocharacter, and the
isomorphisms of the opens extend by taking functions.
For a weight $a$ the coordinates transform by
\eqn{
                    x_a\longmapsto L_a x_a+P_a(x_{<a}),
}
where $L_a$ is invertible and $P_a$ has weighted degree $a$.
This follows by comparing degrees, including for the inverse.
In particular the linear parts $L_a$ define a vector bundle
$B_a$ on the line.

Twist $V'$ along $\lambda$ by a line bundle so that the
weight $a$ coordinates acquire the factor $\cO(na)$ for
$n$ sufficiently large. Denote the resulting pair by
$E_n\subset V'_n$. The map $E\to\mathcal R$ gives a map
$E_n\to\mathcal R$ by descent, since $\lambda$ acts through
$D$. In order of increasing weights, the projection adding
the coordinates of weight $a$ is a torsor under the pullback
of $B_a(na)$ to the preceding space. Choose $n$ so that
each $B_a(na)$ is generated by global sections and has
vanishing $H^1$. Start with a point as parameter space. Suppose the lower coordinates have been chosen in a family
over an affine space $T$. Over the ground field $K$ we have
\eqn{
                H^1(\PP^1,B_a(na))\otimes K[T]=0 .
}
Thus the torsor for the next coordinates on $\PP^1\times T$
is trivial. We choose a section and add all sections in
$H^0(\PP^1,B_a(na))$, enlarging $T$ by this vector space.
We may also require
\eqn{
          H^1(\PP^1,B_a(na)(-[0]-[1]))=0,
}
where $0,1$ denote the marks.
Thus the family prescribes arbitrary values at the two marks
at each step. Evaluation on the line times the parameter
space is smooth and surjective onto $V'_n$ by induction,
since on the new coordinates it is a translate of a
surjective map of vector bundles.

The complement of $E_n$ has codimension at least two.
Hence the parameters of sections meeting the complement
lie in a proper closed subset by smoothness of evaluation
and properness of the line. The remaining family still has
dominant two-point evaluation. Projecting to $\mathcal R$
and undoing the base change gives the required lifts.
}

\lemm{\label{lem:rc-steps}
Each operation of Theorem~\ref{th:flag-tower} preserves
geometric rational connectedness of smooth proper
Deligne--Mumford stacks.
}
\pf{
Work over $K$. For finite \'etale covers use
Proposition~\ref{pr:rc-cover}. For a finite gerbe lift a very
free curve on the base after a self-map of $\PP^1$ of
sufficiently divisible degree. Indeed the band on the line
is constant, and the obstruction to a band-preserving
trivialization belongs to $H^2(\PP^1,Z(A))$ as in
Theorem~\ref{th:finite-gerbes}. Pullback acts as multiplication
by the degree by Kummer. The relative tangent bundle of the
gerbe is zero, so the lift is very free. For dimension zero
use a constant object.

In (i) and (iv) let $\PP^1\times T\to\mathcal M$ be a
family as in Definition~\ref{def:stackrc} and form the
Cartesian square
\eqn{
 \xymatrix{
 \mathcal R\ar[r]\ar[d]&\mathcal N\ar[d]\\
 \PP^1\times T\ar[r]&\mathcal M .
 }
}
In (iv) apply
Lemma~\ref{lem:cox-line} over a geometric generic point of
$T$. The family of lifts spreads out after a generically
finite base change on $T$ and shrinking, and dominates the
product over this new base of the two fibres at the marks.
That product dominates $\mathcal N^2$ by base change from
the original evaluation.

In (i), over a geometric generic point of $T$ we obtain a
smooth projective variety $Y$ fibred in
flag varieties over the line. Projectivity follows by
descent of the relatively ample anticanonical bundle of the
fibres. The generic fibre has a point by the theorem of
Graber, Harris and Starr \cite[Theorem~1.1]{ghs}. A flag
variety with a point is rational over its field of definition
by the open cell of the corresponding parabolic. Thus $Y$
is rational.

After a generically finite base change $T'\to T$ and
restricting $T'$ to a dense open, a family of rational
curves on $Y$ with
dominant two-point evaluation spreads out to a family
whose two-point evaluation dominates
$\mathcal R_{T'}\times_{T'}\mathcal R_{T'}$. In the
Cartesian square
\eqn{
 \xymatrix{
 \mathcal R_{T'}\times_{T'}\mathcal R_{T'}\ar[r]\ar[d]&
                    \mathcal N^2\ar[d]\\
 \PP^1\times\PP^1\times T'\ar[r]&\mathcal M^2
 }
}
the bottom map is dominant already at the two fixed marks,
since this holds over $T$. Hence the top map is dominant.
Composing and taking a smooth integral parameter open
gives the assertion.
}

\pf{[Proof of Theorem~\ref{th:flag-tower}]
All members are smooth separated geometrically integral
Deligne--Mumford stacks of finite type. Properness is preserved
at each step. Lemmas~\ref{lem:finite-steps},
\ref{lem:flag-presentation}, \ref{lem:cox-step}
and~\ref{lem:flag-step} give a
geometric torsor with the indicated comparisons and
\eqref{eq:arch-lift} at the last stage. If $\mathcal X_m(\Ak)^{\EB}$
is empty there is nothing to prove concerning approximation.
Otherwise Proposition~\ref{pr:geometric-torsor} gives the
torsor $Y\to\mathcal X_m$ under $H$ over $k$.
Let $\mathcal V$ be as in~\eqref{eq:ap}. For each
$\xi\in H^1(k,H)$ write $q_\xi:Y_\xi\to\mathcal X_m$
for the twist and $W_\xi=q_\xi^{-1}\mathcal V$. By
Lemma~\ref{lem:all-torsors} we have
\eqn{
 \rescl{\mathcal V(k)}\subseteq\mathcal V(\Ak)^{\EB}
      \subseteq\bigcup_{\xi\in H^1(k,H)}q_\xi(W_\xi(\Ak)).
}
The union is the set on the right of~\eqref{eq:positive-local}.
Indeed local lifts to one twist can be chosen integral
almost everywhere as in the proof of Theorem~\ref{th:positive}.
The open $W_\xi$ is invariant under the twisted group and
its complement has codimension at least two by smoothness.
Applying~\eqref{eq:arch-lift} to the inverse image of a
neighbourhood of $q_\xi(w)$ for $w\in W_\xi(\Ak)$, we obtain
a rational point whose image belongs to this neighbourhood,
since translation at infinity does not change the image
under $q_\xi$. Thus the inclusions are equalities.
In the proper case we apply Lemma~\ref{lem:rc-steps}.
}

\subsection{Approximation in a class of rational curves}\label{sec:paths}

For an extension $F/k$ put
\eqn{
             R_F(\mathcal V)=\mathcal V(F)/{\sim_{\PP^1}}
}
as in~\eqref{eq:positive-class}. In particular the curves
used in this definition take values in $\mathcal V$ on the
whole ordinary projective line.

\thm{[Simultaneous interpolation, cf.~Theorem~\ref{th:main-tower}]\label{th:simultaneous}\label{th:interpolation-tower}
Let $\X=\mathcal X_m$ be as in Theorem~\ref{th:flag-tower}.
Let $\mathcal V\subseteq\X$ be
open with complement of codimension at least two. Then
\eq{\label{eq:simultaneous}
\spl{
 \mathcal V(\Ak)^{\EB}=\{(x_v)\in\mathcal V(\Ak):\
    &\text{there is an }x\in\mathcal V(k)\text{ such that}\\
    &x_v\sim_{\PP^1} x\text{ in }\mathcal V(k_v)
                                   \text{ for every }v\}.
}
}
For each $c\in R_k(\mathcal V)$ we have
\eq{\label{eq:fixed-class}
 \rescl{\{x\in\mathcal V(k):[x]=c\}}
       =\{(x_v)\in\mathcal V(\Ak):[x_v]=c_{k_v}
                                           \text{ for all }v\}.
}
In particular $x$ in~\eqref{eq:simultaneous} can be taken
in any given adelic neighbourhood of $(x_v)$. For a tower
starting with $\mathcal X_0=\Spec k$, $\X$ is geometrically
rationally connected and the union of the sets in~\eqref{eq:fixed-class}
over $c=[x]$, $x\in\mathcal V(k)$, is
$\mathcal V(\Ak)^{\EB}=\rescl{\mathcal V(k)}$.

Suppose $\X(\Ak)^{\EB}\ne\varnothing$. For the torsor $Y\to\X$
under $H$ constructed in Theorem~\ref{th:flag-tower} the
fibre maps give a Cartesian square of sets
\eq{\label{eq:R-square}
 \xymatrix{
 R_k(\mathcal V)\ar[r]\ar@{^{(}->}[d]&
                  \prod_v R_{k_v}(\mathcal V)\ar@{^{(}->}[d]\\
 H^1(k,H)\ar[r]&\prod_v H^1(k_v,H) .
 }
}

Without any adelic hypothesis, for $F=k$ or $k_v$ the map
$R_F(\mathcal V)\to R_F(\X)$ is bijective. Let
$A\subset\PP^1_F$ be a nonempty finite subscheme. A morphism
$u:A\to\mathcal V_F$ extends to $\PP^1_F$ if and only if
there is a $c\in R_F(\mathcal V)$ such that
\eqn{
             [u(a)]=c_{\kappa(a)}\quad\text{in }
             R_{\kappa(a)}(\mathcal V)\quad(a\in |A|).
}
For any such $c$ we may require all $F$-values of the
extension $f$ to have class $c$. If $\dim\X>0$ we may also
require every summand of $f^*T_{\mathcal V}$ to have degree
at least a given integer $b$.
}

The inclusion from right to left in~\eqref{eq:simultaneous}
holds for any smooth separated Deligne--Mumford stack of
finite type. Indeed each $D_p(\mathcal V)$ is unchanged
on replacing an ad\`ele by another in the same local classes.
Lift each chain on a fixed twist starting from the given
lift. The pullback of a finite \'etale cover to a projective
line is constant, and the evaluations at both ends of each
lifted curve agree since $\Br\PP^1_{k_v}=\Br k_v$.
The resulting lifts are adelic by finiteness over the integral
objects at almost all places. Now use~\eqref{eq:res-in-D}.

We construct the curves on the successive torsors over
$\Gm$. To extend their projections at $0$ and $\infty$, we
use the following results on the extension of torsors and
on interpolation on a flag variety.

\subsubsection{Extension of torsors on the line}

For $m\ge1$ write $\rho_m:\PP^1\to\PP^1$ for $t\mapsto t^m$.
For an object over the line, a subscript $*$ here
denotes restriction to $\Gm$.

\lemm{\label{lem:extend-torus}
Let $D$ be a group of multiplicative type of finite type
over a field $F$ of characteristic zero. There is an integer
$m\ge1$ depending only on $D$ with the following property.
Let $\mathcal R\to\PP^1_F$ be a smooth separated
Deligne--Mumford stack of finite type over the line with
geometrically integral fibres. Every $D$-torsor on
$\mathcal R_*$ extends after base change by $\rho_m$ to a
$D$-torsor on $\rho_m^*\mathcal R$.
}
\pf{
Choose an exact sequence
\eqn{
                 1\to D\to T_1\to T_2\to1
}
with $T_1$ a quasi-trivial torus and $T_2$ a torus. Indeed
choose a surjection onto the character group of $D$ from a
permutation lattice. Take $m$ killing the cokernel of
$X_*(T_1)^{\Gamma_F}\to X_*(T_2)^{\Gamma_F}$, where
$\Gamma_F$ denotes the absolute Galois group of $F$.
This cokernel is finite by exactness over $\Q$.

A $D$-torsor amounts to a $T_1$-torsor together with a section
of the associated $T_2$-torsor. Write
$T_1=\prod_i\Res_{L_i/F}\Gm$ with $L_i/F$ finite separable.
By Shapiro's lemma we have
\eqn{
 \xymatrix@C=3em{
 H^1(\mathcal R,T_1)\ar[r]^-{\sim}\ar[d]&
   \prod_i\Pic(\mathcal R_{L_i})\ar@{->>}[d]\\
 H^1(\mathcal R_*,T_1)\ar[r]^-{\sim}&
   \prod_i\Pic((\mathcal R_*)_{L_i}).
 }
}
The right vertical arrow is surjective by the first paragraph
of the proof of Lemma~\ref{lem:stack-res}, applied over each
$L_i$. Thus the $T_1$-torsor extends over $\mathcal R$.

The chosen section of the $T_2$-torsor now has an order
along each of the two geometric fibres, in
$X_*(T_2)^{\Gamma_F}$. Compute it after splitting by taking
orders in each associated line bundle. Each fibre is
geometrically integral and reduced, and its local equation
is the pullback of a parameter on the line. Pullback by
$\rho_m$ multiplies both orders by $m$. Twist the extended
$T_1$-torsor by the line bundles of the two fibres via
$F$-cocharacters lifting the negatives of these new orders.
This leaves the torsor on the punctured line unchanged
and makes the section extend, as can be checked on regular
charts after splitting. The corresponding reduction to $D$
is the required extension.
}

\cor{\label{cor:extend-flag}
Let $G$ be semisimple simply connected over $F$ with
centre $Z$ and let $P\subset G$ be a parabolic such that
$G/Z=\Aut^\circ(G/P)$. Let $E_*$ be a
$G$-torsor over $\Gm$ such that $E_*/P$ extends to a
flag bundle $\mathcal L$ on $\PP^1_F$. After base change
by $\rho_m$ for the integer in Lemma~\ref{lem:extend-torus}
for $Z$, the torsor extends to a $G$-torsor $E$ on the line
with $E/P=\rho_m^*\mathcal L$. It is trivial on both standard
affine charts if the pulled-back torsor on $\Gm$ has an
$F$-point.
}
\pf{
Over $\Gm$ the torsor $E_*/Z$ gives a reduction to $G/Z$
of the bundle of isomorphisms from $G/P$ to $\mathcal L$.
This reduction extends, since the quotient by $G/Z$ is
finite \'etale over the normal curve $\PP^1_F$. Write $R$
for the resulting $G/Z$-torsor. Apply
Lemma~\ref{lem:extend-torus} to the $Z$-torsor over $R_*$.
The extended finite \'etale cover $E\to\rho_m^*R$ carries
the $G$-action. Indeed the action on the open extends
uniquely over the given action on the quotient by normality
of $E\times G$ and finiteness. Moreover
\eqn{
 E\times G\xrightarrow{\ \sim\ }E\times_{\PP^1}E,\qquad
                      (e,g)\longmapsto(e,eg).
}
Indeed the map is an isomorphism over the open and both sides
are finite \'etale over $E\times (G/Z)$, using the difference
in $\rho_m^*R$.
The asserted identification follows from the reduction.
By Raghunathan and Ramanathan \cite{rr84}, in the form
recalled in \cite[Theorem~5.8 and the sentence following
it]{gillecurves}, a torsor under a reductive group over
$\A^1_F$ in characteristic zero comes from $F$. This proves
the last assertion.
}

\subsubsection{Interpolation with prescribed values at the boundary}

Let $F$ be a number field or one of its completions. Let $G$
be semisimple simply connected over $F$ and $P\subseteq G$
a parabolic containing no geometric simple factor. We use the
coordinate $t$ on $\Gm$. Let $A\subset\Gm$ be a nonempty
finite subscheme.

\lemm{\label{lem:flag-interpolate}
Let $E$ be a $G$-torsor on $\PP^1_F$, trivial on both
standard affine charts. Put $L=E/P$. Prescribe
\enmt{[(a)]
\item a section of $E$ on $A$,
\item a closed subset $Z_*\subset E|_{\Gm}$ of codimension
at least two containing no geometric fibre over $\Gm$,
disjoint from the prescribed section,
\item dense opens in $L_0$ and $L_\infty$.
}
There is a section of $E$ over $\Gm$ extending (a) and
avoiding $Z_*$. Its image in $L$ extends to a section $s$
over $\PP^1_F$ with values in (c), and we may require
$s^*T_{L/\PP^1}$ to be ample if the fibre dimension is positive.
}
\pf{
We may suppose $G\ne1$. Choose a minimal $F$-parabolic
$Q\subseteq P$ and an $F$-cocharacter $\lambda$ with
$Q=P_G(\lambda)$. Let $Q^-=P_G(-\lambda)$ and denote the
unipotent radicals of $Q,Q^-$ by $U^+,U^-$, respectively.
Let $o_+=P$ in $G/P$ and $o_-=wo_+$, where $w\in G(F)$
conjugates $Q$ to $Q^-$, by conjugacy of minimal parabolics.
There are open cells
\eqn{
                     C_+=U^-o_+,\qquad C_-=U^+o_-
}
contracted to $o_+,o_-$ by $\lambda(t)$ as $t$ tends to
$\infty,0$, respectively. Indeed these are the open cells
for the two stabilizers. For the first stabilizer take
the opposite parabolic containing $Q^-$ and for the
second take the opposite containing $Q$. Their radicals
map isomorphically to the respective cells. They are
normalized by $\lambda$ and contained in $U^-$ and $U^+$,
respectively. In exponential coordinates the weights of
$\lambda$ are strictly negative on the first radical and
strictly positive on the second.

Use the trivialization of $E$ at $0$ on $\Gm$. We first
find $g_0\in G(F[t,t^{-1}])$ such that $g_0o_+$ at
$\infty$ and $g_0o_-$ at $0$ have values in (c), taking
limits in $L$. For the first condition take a constant
frame in the other trivialization, translated by an element
of $G(F)$. This suffices by the open cell. We may still
multiply this frame on the right by $u\in U^+(F[t,t^{-1}])$.

Over $F((t))$ the translates of $o_-$ by $U^+$ give the
open cell. Its translate by the chosen frame meets the
nonempty open in the $t$-adic topology given by reduction
to the required open at $0$. Indeed the latter contains
an open ball in smooth coordinates, hence is Zariski dense.
The map of the unipotent radical onto its cell has a section
by the opposite radical description. Laurent polynomials
are dense in $F((t))$, so we may take $u$ as required.

Write $B=\cO(A)$. We claim that every element of $G(B)$
is a product of elements of $U^\pm(B)$. For $B=F$ use
\cite[Fait~4.3 and Th\'eor\`eme~8.1]{gille09} over number
fields, and Fait~4.3 there and Platonov's theorem
\cite[Theorem~4.1]{raplyon} over nonarchimedean local fields.
Indeed all almost simple factors are isotropic, and in
the local theorem we may pass to the absolutely almost
simple groups by restriction of scalars.

For the archimedean assertion and the lifting to $B$ we
use the fact that the conjugates of $\operatorname{Lie}(U^\pm)$
by products of elements of $U^\pm(F)$ span $\operatorname{Lie}(G)$.
In fact their span is stable under brackets with
$\operatorname{Lie}(U^\pm)$, by the exponential map, and
the subalgebra generated by these two Lie algebras is an
ideal. It is stable under the common Levi and meets every
simple factor. Thus there is a product map
\eqn{
                   \phi:\A^r_F\longrightarrow G
}
of such conjugate unipotent radicals, in exponential
coordinates, smooth at the origin with $\phi(0)=1$. At
infinity we use connectedness of $G(F)$ as in
Lemma~\ref{lem:flag-translates}. The same argument applies
over each residue field $\kappa(a)$ of $B$. Indeed $Q$
remains proper on every geometric simple factor, and
\cite[Fait~4.3(2)]{gille09} applies to the radicals of any
pair of opposite proper parabolics on each almost simple
factor, without minimality. Thus we may first lift
the factors in the product decomposition over $B_{\rm red}$
to $U^\pm(B)$ by smoothness. The remaining element lifts
by smoothness of $\phi$ at the origin.

Let the prescribed section in (a) correspond to $a\in G(B)$.
For $n\ge1$ choose $h_n\in G(F[t])$ satisfying
\eqn{
       h_n|_A=\lambda(t)^{-n}(g_0^{-1}a)\lambda(t)^n .
}
The degrees in fixed affine coordinates of $G$ may be
bounded independently of $n$. Indeed write $g_0^{-1}a$
as a fixed product as above. Conjugation preserves each
of $U^\pm$, so we have only to lift the resulting coordinates
in $B$ of the same number of factors. Use polynomials of
degree less than $\dim_F B$.

Let $q$ generate the ideal of $A$ in $F[t]$ with $q(0)\ne0$.
With two independent pairs of parameters $b_i,c_i\in\A^r$ put
\eqn{
 \spl{
 h(t)&=h_n(t)\prod_{i=1}^2\phi\bigl(q(t)(b_i+t c_i)\bigr),\\
 g(t)&=g_0(t)\lambda(t)^n h(t)\lambda(t)^{-n}.
 }
}
This is a section over $\Gm$ with the required jets.
At any fixed geometric point there outside $A$, evaluation
in the parameters is smooth except possibly where both
factors are evaluated in the nonsmooth locus of $\phi$,
a subset of codimension at least two by independence.
Consequently the incidence of meeting $Z_*$ has codimension
at least two in the product of the line with the parameter
space. Indeed this holds fibrewise outside finitely many
points by (b), and in each exceptional fibre its codimension
is at least one. A general choice avoids $Z_*$.

For general parameters the generic value of $h(t)o_+$
is in $C_+\cap C_-$, since evaluation at any fixed point
outside $A$ is dominant. The pole orders of its cell
coordinates at $0$ and $\infty$ are bounded independently
of $n$. To see this, express the coordinates as fixed
rational functions on $G$ and use the uniform degree bound
on $h$. The denominators can be taken nonzero at the
generic value, again by dominance.

By the signs of the weights, for any fixed $m>0$ and $n$
sufficiently large we have
\eqn{
 \lambda(t)^n h(t)o_+\equiv
 \begin{cases}
 o_+ \pmod {t^{-m}}&\text{at }\infty,\\
 o_- \pmod {t^m}&\text{at }0.
 \end{cases}
}
After multiplication by the fixed
frame $g_0$ we obtain the limits in (c). Indeed in a
projective embedding of the flag variety the two changes
of frame are fixed matrices over the corresponding Laurent
series fields, so agreement to sufficiently high order
before multiplication suffices.

Choose such an $n$. The family of sections of $L$ extends
over the line after restriction to a dense open of the
parameter space, by properness over the generic parameter
and spreading out. At two distinct $F$-points outside
$A,0,\infty$ the evaluation in the two fibres is dominant,
since $b_i+t c_i$ can take arbitrary independent values
there. By generic smoothness and the differential argument
of Proposition~\ref{pr:veryfree} with the base fixed,
$s^*T_{L/\PP^1}$ is ample for general parameters. We may
take such parameters over $F$ since it is infinite.
}

\subsubsection{Interpolation on a tower}

We use the forms of the successive torsors in the proof
of Theorem~\ref{th:flag-tower}, now over $F=k$ or $k_v$.
In particular we allow every twist. Write $p:U\to\mathcal M$
for such a torsor under $H$.

\prop{\label{pr:tower-jets}
Let $W\subset U$ be an $H^\circ$-invariant open with
complement of codimension at least two and let
$\mathcal M_0\subseteq\mathcal M$ be any dense open.
Suppose $A(F)\ne\varnothing$ and the ratios of distinct
geometric points of $A$ are not roots of unity.
Every map $A\to W$ extends
to a map $h:\Gm\to W$ such that $ph$ extends to a map
$f:\PP^1_F\to\mathcal M$ taking $0,\infty$ into $\mathcal M_0$.
If $\dim\mathcal M>0$ we may take $f$ very free.
}
\pf{
Since $\rho_m$ is \'etale on $\Gm$ and separates the points
of $A_{\rm red}$ by the hypothesis on their ratios,
$A\to\rho_m(A)$ is an isomorphism. The same hypothesis
holds for $\rho_m(A)$. At each step we choose $m$ before
applying induction to the data on $\rho_m(A)$.

For $\mathcal X_0$ use Lemma~\ref{lem:positive-affine} and
the construction of Lemma~\ref{lem:positive-curves}. In
each coordinate of weight $a$ take a section of $\cO(na)$
with the required restriction to $A$, using the standard
trivialization on $\Gm$. For $n$ sufficiently large these
sections vary surjectively at any further two distinct points.
They avoid the complement of $W$ on $\Gm$ for general
parameters by the incidence argument there. At $0,\infty$
require that they belong to the inverse image of
$\mathcal M_0$ in the affine space. These are dense open
conditions. The projected map is very free in positive
dimension by two-point evaluation.

Write $\pi:\mathcal N\to\mathcal M$ for the next step,
$E\to\mathcal N$ for the new torsor under $\widehat H$,
and now let $W\subseteq E$ and $\mathcal N_0\subseteq\mathcal N$
be the given opens. In (ii) and (iii) we have $E=U$ with
the same orbits of the geometric identity components by
Lemma~\ref{lem:finite-steps}. Take $m$ divisible by all
geometric stabilizer orders on $\mathcal N$, which are
bounded by finiteness of the inertia. Apply the preceding
step to $\rho_m(A)$ with $W$ and the complement of
$\pi(\mathcal N\setminus\mathcal N_0)$, a dense open by
properness and dimension. Form the Cartesian square
\eqn{
 \xymatrix{
 \mathcal R\ar[r]\ar[d]&\mathcal N\ar[d]^\pi\\
 \PP^1_F\ar[r]&\mathcal M
 }
}
where the bottom arrow is the resulting map. Then
$\mathcal R$ is proper over the line even if $\mathcal M$
is not proper.
The section over $\Gm$ extends at each missing point over a
root stack by Bresciani and Vistoli
\cite[Theorem~3.1]{bv24}. Let $d$ be the root order at
$z=0$ or $\infty$. By representability, $\mu_d$ embeds in
the geometric stabilizer at the image of $z$, so $d\mid m$.
Since $\rho_m^*[z]=m[z]$, the effective Cartier divisor
$(m/d)[z]$ gives the required $d$th root on the local ring
at $z$. Thus $\rho_m$ factors locally through the root
stack and the pullback section extends over $\PP^1_F$.
The resulting extension and the generic isomorphism spread
out and glue after shrinking. Its projection to $\mathcal M$
is the prescribed extension after pullback by separatedness.
This gives the required values at the boundary. The relative
tangent bundle is zero, so ampleness is preserved.

For (i) and (iv) let $p':E\to U$ be the map constructed in
Lemmas~\ref{lem:flag-presentation} and~\ref{lem:cox-step}.
Apply the preceding step to the projected data transported
to $\rho_m(A)$ with the open $p'(W)$ of $U$, which satisfies
the conditions by the proof of Lemma~\ref{lem:flag-step}.
In $\mathcal M$ use $\pi(\mathcal N_0)$, which is open by
smoothness. As in the proof of Lemma~\ref{lem:flag-step},
take a dense open $U_1\subseteq p'(W)$ such that
\eqn{
               \codim_{E_u}(E_u\setminus W_u)\ge2
                               \qquad(u\in U_1).
}
At an additional point of $\Gm(F)$ prescribe a value in
$U_1(F)$. Indeed $U(F)$ is Zariski dense.
For local fields use smoothness and the given point, and
for a number field apply~\eqref{eq:arch-lift} to $U$
with a condition at one finite place, starting with the
diagonal of that point. The additional point of $\Gm(F)$
may be chosen with the required ratios, since $F$ has
only finitely many roots of unity if $F$ is a number
field or nonarchimedean, and one may use distinct absolute
values at infinity.

After pullback by $\rho_m$ we obtain the commutative diagram
\eqn{
 \xymatrix@R=1.15em{
      h^*E\ar[r]\ar[d]&E\ar[d]^{p'}\\
      \Gm\ar[r]^-h\ar@{^{(}->}[d]&U\ar[d]\\
      \PP^1_F\ar[r]^-f&\mathcal M .
 }
}
Since $h$ takes values in $p'(W)$, the complement of
$h^*W$ in $h^*E$ contains no geometric fibre. The map before
pullback meets $U_1$ at the additional point. Since $\rho_m$
is dominant, $h$ maps the generic point into $U_1$. Thus the
complement has codimension at least two in the generic fibre.
A vertical component
has codimension at least one in its fibre, hence at least
two in $h^*E$. Put
$\mathcal R=f^*\mathcal N$. In both cases the prescribed
jets give a section of $h^*E$ on $A$.

In (i) we take $m$ from Corollary~\ref{cor:extend-flag}
for the descended $G$. Before pullback we have the flag
bundle on the line and the $G$-torsor on $\Gm$ inducing
it there, since $E/P=U\times_{\mathcal M}\mathcal N$.
By the corollary $h^*E$ extends to a $G$-torsor on the line
with flag bundle $\mathcal R$, trivial on both standard
charts by the prescribed section at the marks. Apply
Lemma~\ref{lem:flag-interpolate} with the complement of
$h^*W$ over $\Gm$ and the inverse images of $\mathcal N_0$
in the two boundary fibres.

In (iv) take $m$ in Lemma~\ref{lem:extend-torus} for the
descended $D$. Thus $h^*E$, viewed as a $D$-torsor on
$\mathcal R|_{\Gm}$, extends to a $D$-torsor on $\mathcal R$.
Its type on the geometric fibres is an isomorphism. Indeed
the relative Picard group over the geometric line is
constant by Lemma~\ref{lem:cox-relative} and this assertion
holds on the punctured line. Hence the extended torsor,
\'etale locally over the line, is the presentation by $W$
in (iv) of Theorem~\ref{th:flag-tower}, where here $W$
denotes the fibre in that statement.

We use the construction in Lemma~\ref{lem:cox-line} over
$F$. The positive cocharacter chosen in
Lemma~\ref{lem:cox-relative} is defined over $F$ since the
type identifies the Galois action with one preserving the
effective monoid. The relative affine spectrum of the
extended torsor therefore has a positive grading over $F$.
The construction by increasing weights is defined over
$F$ as well. Indeed the graded parts of the augmentation
ideal modulo its square are vector bundles on the line.
Zariski locally, lifts of homogeneous bases give polynomial
coordinates by induction on degree and comparison of
dimensions on the generic fibre, as in
Lemma~\ref{lem:positive-affine}. We thus have the same
triangular changes of coordinates for the vector bundles
$B_a$ of Lemma~\ref{lem:cox-line}. On an overlap the change of coordinates of weight $a$
has the form
\eqn{
                   x_a\longmapsto L_a x_a+P_a(x_{<a}).
}
Once the coordinates of smaller weights have been chosen,
the possible lifts therefore form a torsor under $B_a$.

Twist by $\cO(n)$ as there, using its standard
trivialization over $\Gm$. For $n$ sufficiently large,
\eqn{
                H^1(B_a(na)(-A-[u]-[v]))=0
}
for every weight $a$ and any two distinct geometric points
$u,v$ outside $A$.
In each step choose only sections inducing the given
jets. This is possible over the preceding affine parameter
space by subtracting lifts under the surjective linear
restriction map to $A$ and then adding its kernel.
Evaluation at any further point is smooth and surjective,
and evaluation at two further points is dominant.

Outside $A$ on $\Gm$ the forbidden locus in the affine space bundle
has codimension at least two, since this holds for the
complement of the torsor and for the complement of $h^*W$
in it. Hence general parameters avoid that locus by the
incidence argument. At $0,\infty$ we prescribe the nonempty
opens above $\mathcal N_0$. This gives the desired section
of $h^*E$ over $\Gm$ and a section of $\mathcal R$ over
the line. By the two-point evaluation the pullback of the
relative tangent bundle is ample in positive relative
dimension.

Finally in both cases let $g$ be the resulting curve in
$\mathcal N$. In the exact sequence
\eqn{
       0\to g^*T_{\mathcal N/\mathcal M}\to g^*T_{\mathcal N}
                               \to f^*T_{\mathcal M}\to0
}
the outer terms of positive rank are ample. The same
holds for the middle term by the splitting theorem on
$\PP^1$, or by applying $\Hom(-,\cO)$.
}

\pf{[Proof of Theorem~\ref{th:simultaneous}]
We first prove the assertions over $F=k$ or $k_v$. We may
suppose $\X(F)\ne\varnothing$. Choose an $F$-object of the
gerbe of Proposition~\ref{pr:geometric-torsor} for the last
stage of the tower, for instance the image of an object of
$\X(F)$. Its fibre gives a torsor $Y\to\X_F$ under an
$F$-group $H$ of the kind used in Proposition~\ref{pr:tower-jets}.
When $\X(\Ak)^{\EB}\ne\varnothing$ we use the same $k$-object
as in Theorem~\ref{th:flag-tower} at all places.

Over every extension $L/F$ the map $\mathcal V(L)\to H^1(L,H)$
is constant on the indicated classes by the last paragraph
of the proof of Lemma~\ref{lem:positive-curves}.
Suppose the values at all the closed points $a$ of $A$ give
the restrictions of a single $\xi\in H^1(F,H)$ represented
by a point of $\mathcal V(F)$. At a further $F$-point of
the line prescribe this representative. The augmented map
lifts to the twist $Y_\xi$ since the projection is smooth and
the required lifts exist at the reduced points.

Choose a coordinate on $\PP^1_F$ in which the geometric
marks lie in $\Gm$ and no ratio of distinct marks is a
root of unity. Indeed, after moving them into the affine
line apply a translation by $z\in F$. For $a\ne b$ and $\zeta$ a root of unity the equality
\eqn{
                     a+z=\zeta(b+z)
}
excludes at most one $z$. There are only finitely many such
$\zeta$ in a splitting field of the marks for $F$ a number
field or nonarchimedean local field, and $F$ is uncountable
at infinity. Apply Proposition~\ref{pr:tower-jets} to the
inverse image of $\mathcal V$ with $\mathcal M_0=\mathcal V$.
This yields the required curve. Taking two $F$-points proves
injectivity of $R_F(\mathcal V)\to H^1(F,H)$, also for
$\mathcal V=\X$. Taking a representative of $c$ proves the
sufficiency of the interpolation criterion. Necessity follows
by comparing each value with a fixed $F$-value on the same
line after extension to $\kappa(a)$.
In positive dimension we obtain a very free curve. For the
degree bound precompose with a self-map of arbitrarily large
degree restricting to the identity on $A$. In an affine coordinate containing $A$ take
\eqn{
                 t\longmapsto t+t^n q(t),
}
where $q$ generates the ideal of $A$.

Let $W_\xi$ be the inverse image of $\mathcal V$ in $Y_\xi$.
For $F=k_v$, $W_\xi(k_v)$ is dense in $Y_\xi(k_v)$ by
smoothness and geometric integrality. Thus the images in
$H^1(k_v,H)$ for $\mathcal V$ and $\X$ coincide, proving
the local bijection. For $F=k$ and $\xi\in H^1(k,H)$ we have
\eqn{
 W_\xi(k)\ne\varnothing
 \quad\Longleftrightarrow\quad W_\xi(\Ak)\ne\varnothing
 \quad\Longleftrightarrow\quad
 Y_\xi(k_v)\ne\varnothing\quad\text{for every }v .
}
For the first equivalence we use~\eqref{eq:arch-lift}.
For the second, after spreading out, Lang--Weil and smoothness
give integral points of $W_\xi$ at all sufficiently large
places. This gives the global bijection as well.

For the adelic assertions we may now suppose
$\X(\Ak)^{\EB}\ne\varnothing$ by functoriality
and~\eqref{eq:res-in-D}. The image over $k$
is the inverse image of the product of the local images,
which proves that~\eqref{eq:R-square} is Cartesian.

Let $c$ be a global class and $Y_\xi$ the corresponding
twist. At each place $v$ we have
\eqn{
 \im\bigl(W_\xi(k_v)\to\mathcal V(k_v)\bigr)
             =\{x_v\in\mathcal V(k_v):[x_v]=c_{k_v}\}.
}
The image is open by smoothness in the chart topology. It is
also closed since its complement is the union of the open
images of the other local twists. This proves one inclusion
in~\eqref{eq:fixed-class}. Conversely the
local lifts of any ad\`ele on the right are integral for
suitable choices at almost all places, as in the proof of
Theorem~\ref{th:positive}. Apply~\eqref{eq:arch-lift} above
the prescribed adelic neighbourhood. The projected rational
object has class $c$ and lies in that neighbourhood, proving
the reverse inclusion. Finally~\eqref{eq:simultaneous} follows
from~\eqref{eq:positive-local} for this tower and the Cartesian
square. This gives the assertion on the union by~\eqref{eq:fixed-class}
with $c=[x]$. For geometric rational connectedness and arithmetic
purity apply Theorem~\ref{th:flag-tower} with $\mathcal X_0=\Spec k$.
}

\subsubsection{Several marked points}

Fix $l\ge1$ and distinct $a_i\in\PP^1(k)$. Put
\eqn{
         \ev_{\mathbf a}(f)=(f(a_1),\ldots,f(a_l)).
}

\cor{\label{cor:multi-approx}
Under the hypotheses of Theorem~\ref{th:simultaneous}, let
$\mathscr E_{\mathbf a}$ be the set of evaluations of
$k$-morphisms $\PP^1_k\to\mathcal V$. Then
\eq{\label{eq:multi-approx}
\spl{
  \rescl{\mathscr E_{\mathbf a}}
    =\{(x_1,\ldots,x_l)\in\mathcal V(\Ak)^l:\
                     &x_1\in \mathcal V(\Ak)^{\EB},\\
                     &[x_{i,v}]=[x_{1,v}]\text{ in }R_{k_v}(\mathcal V)
                                      \text{ for all }i,v\}.
}
}
For $\dim\X>0$ the equality holds also if we use only curves
for which every summand of $f^*T_{\mathcal V}$ has degree
at least a given integer $b$.
}
\pf{
We may suppose $\mathcal V(\Ak)^{\EB}\ne\varnothing$. The right
side is closed by~\eqref{eq:res-in-D} and the local constancy
proved in Theorem~\ref{th:simultaneous}. It contains every
evaluation. Conversely choose a global class $c$ giving
the local classes of $x_1$. Approximate each $x_i$ in this
same class by~\eqref{eq:fixed-class}. By interpolation all
the resulting rational objects are the prescribed values
of one curve in $\mathcal V$, very free in positive dimension.
The degree bound follows from the last assertion of
Theorem~\ref{th:simultaneous}.
}

\subsubsection{A geometric hypothesis}

\cor{\label{cor:geometric-flag}
Let $\X$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. Suppose that $\bar\X$
has a connected finite \'etale cover which is a finite
gerbe over a flag variety. Then $\X$ is geometrically
rationally connected and satisfies Conjecture~\ref{conj:stackct},
arithmetic purity and the conclusions of
Theorem~\ref{th:simultaneous} and Corollary~\ref{cor:multi-approx}.
The cover and the flag variety need only be given over $\kb$.
}
\pf{
By Lemma~\ref{lem:rc-steps} and Proposition~\ref{pr:rc-cover}
the stack is geometrically rationally connected. Let
$\mathcal W\to\bar\X$ be the universal cover, which exists
by Theorem~\ref{th:rc-pi}. This too is a finite gerbe over
the given flag variety $F$. Indeed a connected finite
\'etale cover of a finite gerbe over $F$ factors through
a finite \'etale cover of $F$ by taking the sets of orbits
of the inertia on the fibres of the cover. Locally, for a finite $A$-set $S$, we have
\eqn{
                  [S/A]\simeq\coprod_{[s]\in S/A}B A_s,
}
where $A_s$ denotes the stabilizer of $s$. The orbit sets
descend and the corresponding finite \'etale cover of $F$
is connected. It is trivial since $F$ is simply connected,
as is seen from a presentation by a simply connected group
with connected stabilizer.

The geometric universal cover is a torsor under its finite
deck group. Each Galois conjugate is isomorphic to it over
$\bar\X$, with the group identified by conjugation. The
differences of the comparisons are deck transformations.
By Proposition~\ref{pr:geometric-torsor} we get a finite
gerbe $\mathcal B$ over $k$ and a map $\X\to\mathcal B$
with geometric fibre $\mathcal W$. This map factors as
\eqn{
                  \X\longrightarrow\mathcal L
                                \longrightarrow\mathcal B
}
with the first map a finite gerbe and the second a flag bundle.
Indeed $F$ is the coarse space of $\mathcal W$. On a finite
separable chart of $\mathcal B$ over which the description
is defined, take this coarse space. The isomorphisms on
the overlaps induce unique isomorphisms of the coarse spaces,
satisfying the cocycle condition. Descending these algebraic
spaces and the coarse maps gives the asserted factorization.
Both properties can be checked on the chart. Thus $\X$ is
a tower starting at $\Spec k$.
}

\cor{\label{cor:tower-sym}
If $\X$ is the last member of a tower as in
Theorem~\ref{th:flag-tower}, so is $[\X^n/\mathfrak S_n]$
for $n\ge1$.
}
\pf{
Apply the construction at each stage. At the first stage
use the presentation with group $H^n\rtimes\mathfrak S_n$
as in Corollary~\ref{cor:flag-gerbes}. At every subsequent
stage pull back along the permutation torsor of the preceding
member. The resulting map is the $n$-fold product of the
original map, so is of the indicated type. In (iii) geometric
connectedness also follows by taking the product.
}

\clearpage
\part{Quotients, fibrations and the classical conjecture}\label{part:classical}

\section{Finite quotients, complete intersections and symmetric powers}\label{sec:torsors-quotients}

\subsection{A single torsor for the obstruction}\label{sec:one}

Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over a number field $k$.
Put $K=\kb$. Suppose that $\X$ has quasi-projective coarse space
and satisfies~\eqref{eq:cover-fin}. Thus its geometric
fundamental group $\Pi$ is finite, and the geometric universal
cover $\mathcal W$ has finitely generated Picard group and
finite Brauer group. These finiteness conditions hold in
Conjecture~\ref{conj:stackct}. We shall construct a morphism
to a gerbe as in Section~\ref{sec:gerbe} such that on each
fibre over a rational object every adelic point belongs to
the \'etale Brauer--Manin set.

\thm{\label{th:single-torsor}
Under these assumptions there are an affine gerbe
$\mathcal H$ of finite type over $k$ and a smooth surjection
\eqn{
                       a:\X\longrightarrow\mathcal H
}
with the following properties.
\enmt{[(i)]
\item Write $\ol{\mathcal H}=BH$ and let $Y$ be
the geometric fibre of $a$. Then $Y$ is a smooth integral
quasi-affine variety with
\eq{\label{eq:trivial-Y}
 K[Y]^\times=K^\times,\qquad
 \pi_1^{\et}(Y)=1,\qquad\Pic Y=0,\qquad\Br Y=0 .
}
We have $\pi_0(H)\simeq\Pi$. The group $H^\circ$ is reductive
and admits a central isogeny to the product of a torus
and groups $\PGL_{n_i}$ with $n_i\ge3$.
\item For any open $\mathcal V\subseteq\X$ with complement
of codimension at least two,
\eq{\label{eq:gerbe-matching}
 \mathcal V(\Ak)^{\EB}=
 \{(x_v)\in\mathcal V(\Ak):\ \exists\eta\in\mathcal H(k),\
                      a(x_v)\simeq\eta_{k_v}\text{ for all }v\}.
}
If $\X(\Ak)^{\EB}\ne\varnothing$, identify $\mathcal H=BH_0$ using
one object over $k$. The right hand side is then the
condition
\eqn{
           ([Y_{0,x_v}])_v\in\im\left(H^1(k,H_0)
                                  \to\prod_v H^1(k_v,H_0)\right)
}
for a single $H_0$-torsor $Y_0\to\X$.
\item Pullback induces an equivalence on finite \'etale
covers of $\mathcal H$ and $\mathcal V$. For every finite
\'etale cover $\mathcal H'\to\mathcal H$ we have isomorphisms
\eqn{
\algn{
      \Pic\mathcal H'&\xrightarrow{\ \sim\ }
                  \Pic(\mathcal V\times_{\mathcal H}\mathcal H'),\\
      \Br\mathcal H'&\xrightarrow{\ \sim\ }
                  \Br(\mathcal V\times_{\mathcal H}\mathcal H').
}
}
Thus each finite descent test with the Brauer--Manin
obstruction on the twists can be made on $\mathcal H$.
}
}

For varieties Harari and Skorobogatov
\cite[Theorem~4.10]{hs02torsors} show that torsors under
projective linear groups detect the Brauer--Manin
obstruction for the Azumaya Brauer group. If this group
is finite modulo constants one can take a single product
of such torsors. For~\eqref{eq:gerbe-matching} we must
also take account of the finite covers. We use the
torsor of type the identity on the geometric universal
cover together with projective frame bundles. Passing
to a finite \'etale cover of their product gives the
vanishings in~\eqref{eq:trivial-Y}.

\subsubsection{A finite gerbe and its second cohomology}

Here all stacks are over $K$. Let $\mathcal U$
be smooth, separated, integral and Deligne--Mumford of finite
type, with
\eq{\label{eq:pre-U}
 K[\mathcal U]^\times=K^\times,\qquad
 \pi_1^{\et}(\mathcal U)=1,\qquad\Pic\mathcal U=0,\qquad
                         B=\Br\mathcal U\ \text{finite}.
}
Let $S$ be the finite diagonalizable group with character
group $B$. Kummer gives for every finite abelian group $A$
an isomorphism
\eq{\label{eq:s-H2}
 H^2_{\et}(\mathcal U,A)\ \xrightarrow{\ \sim\ }\
 \Hom(\widehat A,B)=\Hom(S,A),\qquad
              \alpha\longmapsto(\chi\mapsto\chi_*\alpha)
}
where $\widehat A=\Hom(A,\Gm)$. Indeed we may check this
for $A=\mu_n$. Let $\mathcal C\to\mathcal U$ be the gerbe
banded by $S$ corresponding to $1_S$.

\lemm{\label{lem:kill-Br}
The stack $\mathcal C$ satisfies~\eqref{eq:trivial-Y}.
}
\pf{
Units come from $\mathcal U$. For line bundles we have
the exact sequence
\eqn{
 0\longrightarrow\Pic\mathcal U\longrightarrow\Pic\mathcal C
   \xrightarrow{\mathrm{wt}}\widehat S
   \xrightarrow{\chi\mapsto\chi_*[\mathcal C]}\Br\mathcal U .
}
Indeed line bundles of weight zero descend to $\mathcal U$,
and a line bundle of weight $\chi$ is a trivialization of
the pushout by $\chi$. The last arrow is the identity of
$B$ by~\eqref{eq:s-H2}. Hence $\Pic\mathcal C=0$.

The geometric inertia $S$ of a fibre maps surjectively
onto $\pi_1^{\et}(\mathcal C)$.
Indeed its image is normal since the band is constant, and
covers on which it acts trivially descend to $\mathcal U$,
as is checked on a trivialization of the gerbe. Thus the
fundamental group is abelian and vanishes by Kummer.

Let $\mathcal E\to\mathcal C$ be a $\mu_n$-gerbe.
The composite $\mathcal E\to\mathcal U$ is a finite gerbe.
Indeed after choosing locally an object of $\mathcal C$
and an object above it, the sheaf of lifts of each
automorphism of the first is a $\mu_n$-torsor. This gives
over a geometric point an exact sequence
\eq{\label{eq:band-centre}
                 1\to\mu_n\to A\xrightarrow{p}S\to1
}
with central kernel, since the first gerbe is banded.
The band of the composite is constant, as $\mathcal U$ is
simply connected. Choose its identification with the band
of $A$ using the given one at the geometric point.
The induced map of bands to $S$ is then $p$ everywhere.

As in the proof of Theorem~\ref{th:finite-gerbes}, the
gerbe of band-preserving equivalences
$BA_{\mathcal U}\to\mathcal E$ has band $Z(A)$. Its class
maps under $p|_{Z(A)}$ to that of $\mathcal C$. Indeed
evaluate an equivalence on the trivial $A$-torsor and then
map to $\mathcal C$. On automorphisms this is the restriction
of $p$, and a morphism of abelian gerbes identifies the
target class with the pushout of the source class. Let
$s:S\to Z(A)$ correspond to the class of the gerbe of
equivalences under~\eqref{eq:s-H2}. Then
\eqn{
        p s=1_S,\qquad A=\mu_n\times s(S).
}
In particular $A$ is abelian. Under~\eqref{eq:s-H2} the class
of $\mathcal E$ over $\mathcal U$ now corresponds to
$s:S\to A$. Its $\mu_n$-component is therefore zero.
A trivialization gives a morphism $\mathcal E\to B\mu_n$
inducing the identity on the relative inertia over $\mathcal C$.
Together with $\mathcal E\to\mathcal C$ it induces an
equivalence
\eqn{
             \mathcal E\simeq B\mu_n\times\mathcal C
                    \quad\text{over }\mathcal C,
}
as we see locally on the base. Thus
$H^2_{\et}(\mathcal C,\mu_n)=0$ for all $n$.
}

\subsubsection{Projective frames}

Let $\mathcal W\to\bar\X$ be the universal cover. It has
quasi-projective coarse space by \cite[Lemma~2.8]{bls16}.
By Kummer $\Pic\mathcal W$ is torsion free, hence a lattice,
and every unit has roots of all orders. On a smooth integral
affine scheme chart dominating $\mathcal W$ the divisor of
such a unit on a normal proper compactification is divisible
by every positive integer, hence zero. Thus the units are
constant.
Let $\mathcal U\to\mathcal W$ be the torsor under the torus
$T$ with character group $\Pic\mathcal W$ of type the
identity. It is obtained by taking the product of the
complements of the zero sections of line bundles representing
a basis.

\lemm{\label{lem:pic-atlas}
The stack $\mathcal U$ satisfies~\eqref{eq:pre-U}, with
$\Br\mathcal U=\Br\mathcal W$ by pullback.
}
\pf{
At each step let $L$ be the line bundle on the base $D$
corresponding to the next basis element. Write $L^\times$
for the complement of its zero section. By homotopy
invariance and the divisor sequence, as in the proof of
Lemma~\ref{lem:stack-res}, we have
\eqn{
 K[D]^\times\longrightarrow K[L^\times]^\times
 \longrightarrow\Z\xrightarrow{1\mapsto [L]}\Pic D
 \longrightarrow\Pic L^\times\longrightarrow0 .
}
Since $[L]$ has infinite order, the units remain constant
and the Picard group is the quotient by $\Z[L]$.

Assume the base of one step is simply connected. A finite
\'etale cover of the punctured line bundle is pulled back
from the base if it is trivial on the geometric fibres.
This follows on trivializations by K\"unneth and descent.
The image of the fundamental group of the fibre is normal,
as the transition functions are translations of $\Gm$.
Equivalently, for a connected Galois cover, the orbits
along the fibres give a finite \'etale cover of the base
by K\"unneth. Hence the Galois group is a quotient of the
procyclic fundamental group of $\Gm$. On the other hand,
for every $n>0$ Kummer gives
\eqn{
 H^1(L^\times,\mu_n)\simeq(\Pic L^\times)[n]=0
}
since the units are constant and the Picard group is torsion
free. Thus $L^\times$ is simply connected. Finally the residue group
$H^1(-,\Q/\Z)$ of the zero section is zero, so the Brauer
group does not change by Lemma~\ref{lem:stack-res} and
homotopy invariance. This proves the lemma.
}

Choose finitely many torsors $\mathcal R_i$ under
$\PGL_{n_i}$ on $\mathcal W$ whose boundary
classes in $\Br\mathcal W$ generate it and whose product
has trivial inertia. For each generator take a lift to
$H^2(\mathcal W,\mu_m)$ by Kummer.
The associated $\mu_m$-gerbe has the same coarse space and
admits a faithful vector bundle by
\cite[Theorem~1.9]{oo25faithful}. Its nonzero weight
summands for the relative $\mu_m$ have weights generating
$\Z/m$. By taking tensor products and duals of summands
we obtain a vector bundle of weight one. Its projective
frame bundle descends to $\mathcal W$ with the required
boundary class, up to sign, by the description of the
boundary as the gerbe of lifts. Include also the projective
frame bundle of the sum of a faithful bundle on $\mathcal W$
and a trivial line. This gives the inertia assertion. By
taking direct sums of copies before taking projective frames,
we may take every $n_i\ge3$.

We include the conjugates and deck transforms of these
torsors, with repetitions. More precisely, define the
cover and torsors over a finite Galois extension $L/k$.
Let $I$ be the finite set of maps over $\bar\X$ from
$\mathcal W$ to the base change to $K$ of the cover over
$L$ viewed as a cover of $\X$. Each identifies $\mathcal W$
with one of the conjugate covers. Take the product
$\mathcal R$ over $\mathcal W$ of the pullbacks of all the
torsors along all elements of $I$. Relabel its factors and put
\eqn{
  Q=\prod_i\PGL_{n_i},\quad
  Q^{\rm sc}=\prod_i\SL_{n_i},\quad
  Z=\ker(Q^{\rm sc}\to Q),\qquad
  M=\mathcal U\times_{\mathcal W}\mathcal R .
}

\lemm{\label{lem:frames}
The space $M$ is a smooth integral quasi-affine variety.
It admits a connected finite \'etale cover $Y\to M$
satisfying~\eqref{eq:trivial-Y}.
}
\pf{
Let $C$ be the quasi-projective coarse space of $\mathcal W$ and
take the complement $C'$ of the zero section of the inverse
of a very ample line bundle on $C$. It is quasi-affine by
the locally closed immersion in projective space. The pullback
of the line bundle to $\mathcal W$ corresponds to a character
of $T$. The tautological trivialization on $\mathcal U$
gives a factorization
\eqn{
 M\longrightarrow\mathcal W\times_C C'\longrightarrow C' .
}
The first map is affine since both source and target are
affine over $\mathcal W$. The space $M$ has
trivial inertia, and $M\to C'$ is affine by exactness of
quasi-coherent direct image for tame coarse maps
\cite[Definition~3.1, Theorem~3.2 and Corollary~3.3]{aov08}
and Serre's criterion on affine opens of $C'$ \cite[07V6]{sp}.
Thus $M$ is quasi-affine. It is smooth and integral since
it is a torsor under $T\times Q$ over $\mathcal W$.

Regard $M$ as a $Q$-torsor over $\mathcal U$. Its boundary
for the simply connected covering corresponds by
\eqref{eq:s-H2} to a homomorphism
\eqn{
                             j:S\longrightarrow Z .
}
It is injective, since the characters of $Z$ from the
individual factors have images generating $\Br\mathcal U$
by Lemma~\ref{lem:pic-atlas}. Let $\mathcal C$ be the
gerbe in Lemma~\ref{lem:kill-Br}. Its pushout by $j$ is
the gerbe of lifts of $M$ to $Q^{\rm sc}$. Pulling the
tautological lift back to $\mathcal C$ gives a diagram
\eqn{
 \xymatrix{
  Y\ar[r]\ar[d]&M\ar[d]\\
  \mathcal C\ar[r]&\mathcal U ,
 }
}
where $Y\to\mathcal C$ is a $Q^{\rm sc}$-torsor.
\'Etale locally on $\mathcal U$ we may choose an object of
$\mathcal C$ and a frame of the corresponding lift. Since
the automorphism group $S$ acts on the frames through $j$,
the map $Y\to M$ is then $Q^{\rm sc}/j(S)\to Q$.
Thus it is finite \'etale and $Y$ is integral.

A torsor under a product of special linear groups preserves
\eqref{eq:trivial-Y}. For Picard and Brauer groups use the
successive partial frames in Lemma~\ref{lem:conn-gerbe},
which preserve units as well. For the fundamental group use
purity and homotopy invariance on the same successive opens
and affine space bundles. Lemma~\ref{lem:kill-Br} proves the
assertion.
}

\subsubsection{Descent of the cover of the frame bundle}

\pf{[Proof of Theorem~\ref{th:single-torsor}]
We first exhibit $M$ as a torsor over $\bar\X$. All
isomorphisms over the base include their $2$-isomorphisms
as in Proposition~\ref{pr:geometric-torsor}. A deck
transformation of $\mathcal W$ lifts to $\mathcal U$
equivariantly for the automorphism of $T$ given by type.
Any two such lifts differ by a unique translation since
every map $\mathcal W\to T$ is constant. On $\mathcal R$
there is a specified lift permuting the factors by the
action on $I$. These lifts on $\mathcal R$ are compatible
with composition by functoriality of pullback.

Consequently $M\to\bar\X$ is a torsor under an extension
\eqn{
       1\to T\times Q\longrightarrow J\longrightarrow\Pi\to1.
}
Indeed choose the indicated pair of lifts for each deck
transformation. Together with the translations by $T\times Q$
they form a group with regular multiplication and each component
a copy of $T\times Q$. We take the opposite composition since the
actions are on the right. Decomposing
$\mathcal W\times_{\bar\X}\mathcal W$ according to the deck
group gives the isomorphism
\eqn{
  M\times J\xrightarrow{\ \sim\ }M\times_{\bar\X}M,\qquad
                         (u,j)\longmapsto(u,uj).
}
The same construction for a comparison
${}^\sigma\mathcal W\to\mathcal W$ gives an isomorphism
${}^\sigma M\to M$ equivariant for a group isomorphism
${}^\sigma J\to J$. Here the indexing set $I$ was chosen
using a cover over $k$, so the lift on the projective frames
again just permutes factors. The defect of two comparisons
comes from a deck transformation and a constant translation
on $\mathcal U$. In particular it lies in $J(K)$.

By Lemma~\ref{lem:frames}, $Y\to M$ is the universal
cover. Thus every comparison lifts to $Y$. We have a
finite \'etale surjection
\eqn{
        Y\times_{\bar\X}Y\longrightarrow Y\times J
}
by using $Y\to M$ on the second factor. It is pulled back
from a finite \'etale cover $H\to J$ since $Y$ is simply
connected. As in Lemma~\ref{lem:flag-presentation} composition
gives a group law on $H$. Indeed the last coordinate of a
composite above two fixed elements of $H$ lies in a finite
fibre over $J$, hence is independent of the source. The
same argument gives equivariance of the comparisons and
constancy of their defects. The groups and comparisons are
defined over a finite Galois extension, enlarging the field
of definition as in the proof of Theorem~\ref{th:positive}.
Apply Proposition~\ref{pr:geometric-torsor}.

The restriction $H^\circ\to T\times Q$ is a central isogeny,
since it is a surjective homomorphism of connected groups
with finite kernel. In particular $H^\circ$ is reductive.
The finite covers of $\bar\X=[Y/H]$ correspond to finite
$\pi_0(H)$-sets by simple connectedness of $Y$, and the
cover for the component group is $\mathcal W$. Indeed
$H\to J\to\Pi$ is surjective and the two finite groups in
the induced surjection
\eqn{
                        \pi_0(H)\longrightarrow\Pi
}
have the same order. This proves (i).

Let $\mathcal V$ be as in (ii). Its geometric fibre over
$\mathcal H$ is a big open $Y'\subseteq Y$, that is, an
open with complement of codimension at least two, by
smoothness of $Y\to\bar\X$. The assertions~\eqref{eq:trivial-Y}
hold also for $Y'$ by purity. For $\eta\in\mathcal H(k)$
put $Y'_\eta=\mathcal V\times_{\mathcal H,\eta}\Spec k$.
It is a quasi-affine variety by descent. We have
$\Br Y'_\eta=\Br_0Y'_\eta$ by Hochschild--Serre, and every
finite \'etale torsor comes from $k$. Thus
\eqn{
                   Y'_\eta(\Ak)^{\EB}=Y'_\eta(\Ak).
}
A tuple as on the right of~\eqref{eq:gerbe-matching}
admits an adelic lift to $Y'_\eta$. As in the proof of
Theorem~\ref{th:positive}, take integral lifts at almost
all places by passing to the component torsor and applying
Lang's theorem. Now Theorem~\ref{th:gerbe-descent} proves (ii).

For (iii), over $K$ we have $\ol{\mathcal V}=[Y'/H]$.
Every finite \'etale cover of $Y'$ is constant. Its descent
permutations on $Y'\times H$ are constant on each connected
component and hence give an action of $\pi_0(H)$. Morphisms
are precisely equivariant maps of the corresponding finite
sets. Thus pullback from $BH$ is an equivalence over $K$,
and it descends to $k$ by Galois descent.

Consider the Cartesian diagram
\eqn{
 \xymatrix{
 \mathcal V\times_{\mathcal H}\mathcal H'\ar[r]\ar[d]_{a'}&
              \mathcal V\ar[d]^{a|_{\mathcal V}}\\
 \mathcal H'\ar[r]&\mathcal H .
 }
}
Both $\mathcal H'$ and $\mathcal V\times_{\mathcal H}\mathcal H'$
are smooth of finite type with affine diagonal. Thus their
Brauer groups are torsion by \cite[Theorem~B.12]{lllz26descent}.
Take a smooth chart of $\mathcal H$
by the spectrum of a finite extension trivializing the gerbe.
Its pullback to $\mathcal H'$ is a finite disjoint union
of spectra of fields $L$ finite over $k$. Over each of these
the fibre $Y'_L$ has $\Pic Y'_L=0$ by Hochschild--Serre
and Hilbert 90.

On each term of the nerve of the chart,
pullback by $a'$ gives an isomorphism on units. Indeed
over $L$ it is the projection of a product with $Y'_L$.
After extending to $K$, restrict to the fibres and use
a fixed $K$-point of $Y'$ and constancy of its units.
The terms of the nerve are smooth, so equality at geometric
points suffices. Descent proves the assertion on units
and then on line bundles, since the bundles on both charts
are trivial.

Let $S_\bullet$ be the nerve of this chart of $\mathcal H'$
and $p_i:V_i\to S_i$ the pullback of $a'$. By smooth base
change \cite[0EYU]{sp} for the projection,~\eqref{eq:trivial-Y}
and Kummer we have
\eqn{
        p_{i*}\mu_n=\mu_n,\qquad
        R^1p_{i*}\mu_n=R^2p_{i*}\mu_n=0 .
}
Thus the cone of $\mu_n\to Rp_{i*}\mu_n$ has cohomology
in degrees at least three. The same holds after taking
derived global sections and totalizing over the nerve.
By cohomological descent we obtain
\eqn{
 H^2_{\et}(\mathcal H',\mu_n)\xrightarrow{\ \sim\ }
 H^2_{\et}(\mathcal V\times_{\mathcal H}\mathcal H',\mu_n).
}
The assertion on Brauer groups follows by Kummer and the
isomorphism on Picard groups.

Finally let $\mathcal H'$ be a twist of a finite \'etale
torsor over $\mathcal H$ and put
$\mathcal V'=\mathcal V\times_{\mathcal H}\mathcal H'$.
For $\mathcal H$ and $\mathcal H'$ we take points over
$A=\Spec\bfA_k$, with the Brauer condition given by
$y^*\Br\mathcal H'\subseteq\im(\Br k\to\Br A)$.
For $\mathcal V$ and its finite \'etale cover $\mathcal V'$
these points and the corresponding Brauer--Manin sets agree
with those in the restricted product by~\eqref{eq:adelic-comparison}.

Let $x\in\mathcal V(A)$. A lift of $a(x)$ to
$y\in\mathcal H'(A)^{\Br}$ gives, upon choosing the
isomorphism over $\mathcal H$ on $A$, an object
$z\in\mathcal V'(A)$ above $x$ and $y$. Since
$\Br\mathcal H'\xrightarrow{\sim}\Br\mathcal V'$, we have
$z^*\Br\mathcal V'=y^*\Br\mathcal H'$. The converse follows
by projection. Pullback preserves the structure group and
commutes with twisting, so we may also bound the derived
length or the order of the group.
}

\cor{\label{cor:local-classes}
In Theorem~\ref{th:single-torsor} suppose $\X(\Ak)^{\EB}\ne\varnothing$.
Partition $\mathcal V(\Ak)^{\EB}$ by the tuples of local fibre classes
in $\prod_v H^1(k_v,H_0)$. The parts are relatively open
and closed. On every $K_S(\mathcal V)$ for a fixed model
only finitely many parts occur, and only finitely many
classes in $H^1(k,H_0)$ give them. For $\mathcal V$ as in
Theorem~\ref{th:simultaneous}, using the torsor of that
theorem in place of $Y_0$, these parts are precisely the
distinct closures in~\eqref{eq:fixed-class}.
}
\pf{
The argument applies to any linear group torsor giving the
matching condition of Theorem~\ref{th:single-torsor}(ii).
A given local fibre class defines an open and closed subset
of the local points by smoothness of the twists. Enlarge $S$
so that the torsor and the sequence
\eqn{
 1\to H_0^\circ\to H_0\to\pi_0(H_0)\to1
}
extend over the $S$-integers with smooth groups and finite
\'etale quotient.
The global classes in question map to the finite set
$I_S(\pi_0(H_0))$. At $v\notin S$ the component torsor of
an integral torsor determines its local class. Indeed a
generic component isomorphism extends by finiteness and
the scheme of its lifts has an integral point by Lang's
theorem and Hensel's lemma. At the remaining places use
Borel and Serre \cite[Th\'eor\`eme~6.1]{bs64coh}.
This gives finitely many tuples on $K_S(\mathcal V)$,
hence relative openness by closedness of each part and
openness of $K_S$. Each tuple comes from only finitely
many global classes by \cite[Th\'eor\`eme~7.1]{bs64coh}.
In Theorem~\ref{th:simultaneous} use the injections
in~\eqref{eq:R-square} and~\eqref{eq:fixed-class}.
}

\subsubsection{An equivalent approximation problem on quasi-affine varieties}

Let $L=T\times G$ with $T$ a torus and $G$ semisimple simply
connected over $k$. We allow trivial factors. Suppose that
for each almost simple $k$-factor $G_i$ of $G$ the group
$G_i(k_\infty)$ is noncompact. We consider smooth geometrically
integral quasi-affine varieties $Y$ with a right action of
$L$ such that
\enmt{[(a)]
\item $\bar Y$ satisfies~\eqref{eq:trivial-Y},
\item $[Y/L]$ is a proper geometrically rationally connected
Deligne--Mumford stack with projective coarse space.
}
Write $L_\infty^+$ for the identity component as in
Section~\ref{sec:towers}. Consider the equality
\eq{\label{eq:density-orbit}
                 \ol{Y(k)L_\infty^+}^{\,\rm res}=Y(\Ak)
}
where $L_\infty^+$ acts at the infinite places only.
There is no Brauer condition in this equality.

\thm{\label{th:one-equivalence}
For a fixed number field $k$ the following are equivalent.
\enmt{[(i)]
\item Conjecture~\ref{conj:stackct} holds over $k$.
\item It holds for geometrically simply connected stacks
with projective coarse space and trivial geometric Brauer group.
\item Equality~\eqref{eq:density-orbit} holds for the
varieties and actions above.
}
The same equivalence holds for arithmetic purity. In (i)
we restrict to stacks in Conjecture~\ref{conj:stackct} with
projective coarse space. In (ii) we retain the stated
hypotheses. In (iii) we require~\eqref{eq:density-orbit}
on each $L$-invariant open of $Y$ with complement of
codimension at least two, with the restricted product
topology of the open.
}

In (ii) the equality to prove is
$\rescl{\X(k)}=\X(\Ak)^{\Br_1}$, and similarly for the opens.
The condition on the coarse space in (i) for arithmetic
purity is used when applying Theorem~\ref{th:single-torsor}
to all the opens simultaneously.

\lemm{\label{lem:power-gerbes}
For $d\ge1$ let $L_d=T\times G$ act on $Y$ through
$(t,g)\mapsto(t^d,g)$ and put $\cZ_d=[Y/L_d]$.
Then $\cZ_d$ is as in (ii) of
Theorem~\ref{th:one-equivalence}.
}
\pf{
The map to $[Y/L]$ is a finite gerbe with band $T[d]$.
Thus $\cZ_d$ has the same coarse space and is
geometrically rationally connected by Lemma~\ref{lem:rc-steps}.
Work over $K$. The group is connected, so the stack is
simply connected by the presentation. Write $r=\dim T$.
The Picard group is the character group of $L_d$, hence is
free of rank $r$. Indeed every line bundle is trivialized on
$Y$ and the descent unit on $Y\times L_d$ comes from $L_d$,
by constancy of units on $Y$. The cocycle condition makes
it a character.

For the torsor $q:Y\to\cZ_d$ the
sheaf $R^1q_*\mu_n$ is locally constant of order $n^r$,
as follows on a smooth trivialization by smooth base change,
Kummer on the torus and simple connectedness of $G$. Since
$H^2(Y,\mu_n)=0$, the low degree sequence gives a surjection
\eqn{
 H^0(\cZ_d,R^1q_*\mu_n)\longrightarrow
                                    H^2(\cZ_d,\mu_n).
}
The group on the right contains $\Pic(\cZ_d)/n$,
already of order $n^r$. Thus $\Br(\cZ_d)[n]=0$.
}

\pf{[Proof of Theorem~\ref{th:one-equivalence}]
In both cases (i) implies (ii) by restriction.

Suppose (iii). For the conjecture we may assume the coarse
space of $\X$ projective by \cite[Proposition~6.5]{bls16}
and Lemma~\ref{lem:blowup}. For arithmetic purity this is
a hypothesis. Let $\mathcal V=\X$ in the first case and
take any open as in~\eqref{eq:ap} in the second. Given
$x\in \mathcal V(\Ak)^{\EB}$ use Theorem~\ref{th:single-torsor} to
lift $x$ to an ad\`ele of the open $W$ above $\mathcal V$
in a fibre $Y=Y_\eta$ over $\eta\in\mathcal H(k)$. Write
$H_\eta=\Aut(\eta)$. Let $T$ be the connected
centre of $H_\eta^\circ$, $G$ the simply connected cover
of its derived group, and take the central isogeny
\eqn{
                   L=T\times G\longrightarrow H_\eta^\circ .
}
The stack $[Y/H_\eta^\circ]$
is a form of the geometric universal cover, hence has
projective coarse space and is geometrically rationally
connected. The map $[Y/L]\to[Y/H_\eta^\circ]$ is a finite
gerbe.

Moreover each almost simple factor of $G$ has noncompact
group of points at infinity. Indeed over $K$
the adjoint factors are $\PGL_{n_i}$ and
the comparisons of the frame torsors permute the factors
without applying any diagram automorphism. Translations in
$H$ add only permutations and inner automorphisms by the
description of $J$. Thus over the fields of definition of the individual factors
we have inner forms.

At a complex place the factor is split and at a real place the possible
central simple algebras are matrix algebras over $\mathbf R$
or the Hamilton quaternions. Since $n_i\ge3$ the matrix
size is at least two in either case. Thus (iii) applies
to $W$. Project to $\mathcal V$.
The action at infinity does not change the isomorphism
classes in $\mathcal V$, proving (i).

It remains to deduce (iii) from (ii). Let $W$ be $Y$ or
an $L$-invariant open as in the statement. Take
$y\in W(\Ak)$ and an open neighbourhood $\Omega$ of $y$.
Choose a smaller open neighbourhood $\Omega'$ and a compact
open subgroup $K_T\times K_G$ at the finite places such that
\eqn{
                       \Omega'(K_T\times K_G)\subseteq\Omega .
}
This is possible by continuity of the action, using integral
models at almost all places. There is an integer $m\ge1$
such that
\eq{\label{eq:torus-power}
                 T(\Ak)^m\subseteq T(k)K_T T_\infty^+ .
}
Indeed over a finite splitting field $E/k$ this follows
from finiteness of ray class groups with signs at the real
places. Take a compact open subgroup there mapping by the
norm into $K_T$ and apply the norm, which on the diagonal
from $T(\Ak)$ is the $[E:k]$th power.

Put $e=[E:k]$ and $d=me$. Use the maps
\eqn{
 W\xrightarrow{q_d}[W/L_d]\longrightarrow[W/L_m]
}
where the second uses $(t,g)\mapsto(t^e,g)$.
The image $q_d(\Omega')$ is open in the restricted adelic
topology, by smoothness at a finite set of places and the
existence of integral lifts elsewhere. Indeed the group
extends with smooth connected fibres outside a finite set,
so every integral object lifts by Lang's theorem and
Hensel's lemma. We may use the quotient models there.
Moreover $q_d(y)$ lies in $[W/L_d](\Ak)^{\EB}$ by functoriality,
since $W(\Ak)^{\EB}=W(\Ak)$ as in Theorem~\ref{th:single-torsor}.
By Lemma~\ref{lem:power-gerbes} and (ii) there is a
rational object $z$ of $[W/L_d]$ with ad\`ele in
$q_d(\Omega')$.

Let $(\xi,\zeta)\in H^1(k,T)\times H^1(k,G)$ be the class
of the $L_d$-torsor of $z$. Since $z$ lifts locally everywhere,
$\zeta=1$ by the Hasse principle \cite[Theorem~6.6]{pr94}.
Moreover $H^1(E,T)=0$, so $e\xi=\Cor_{E/k}\operatorname{res}_{E/k}\xi=0$.
The image of $z$ in $[W/L_m]$ has torsor class $(e\xi,\zeta)$,
hence lifts to $w\in W(k)$. For some
$u\in\Omega'$ we have
\eqn{
                     w=u\cdot(t^m,g)
       \quad\text{in }W(\Ak),\qquad (t,g)\in L(\Ak).
}
Indeed $w$ and $u$ represent isomorphic objects locally
in $[W/L_m]$, and the isomorphisms extend integrally at
almost all places by finiteness of the diagonal. Use
\eqref{eq:torus-power} to choose $t_0\in T(k)$ such that
$t^m t_0\in K_T T_\infty^+$. By strong approximation for
$G$ off infinity \cite[Theorem~3.1 and its consequence for
semisimple groups]{raplyon}, take $g_0\in G(k)$ with
$(gg_0)_f\in K_G$. By connectedness
\cite[Theorem~1.1]{cartanconn}, $(gg_0)_\infty\in G_\infty^+$.
It follows that $w\cdot(t_0,g_0)$ belongs to
$W(k)\cap\Omega L_\infty^+$, as required.
}

\subsubsection{Approximation on a dense family}

\prop{\label{pr:dense-family}
Let $\mathcal B$ be smooth, proper and geometrically integral
over $k$, satisfying~\eqref{eq:cover-fin} and arithmetic
purity. Let $f:\mathcal M\to\mathcal B$ be a morphism of
smooth separated geometrically integral Deligne--Mumford
stacks of finite type. Suppose that a dense open
$\mathcal U\subseteq\mathcal M$ maps smoothly onto an open
$\mathcal B'\subseteq\mathcal B$ with geometrically integral
fibres, and $\mathcal B\setminus\mathcal B'$ has codimension
at least two. Assume that over a dense open of $\mathcal B'$
each rational object $b$ has the following property. On
every open $\mathcal F$ of $\mathcal U_b$ with complement
of codimension at least two, $\mathcal F(k)$ is dense in
$\mathcal F(\Ak)$. Then for every open $\mathcal V$ of
$\mathcal M$ with complement of codimension at least two,
\eqn{
              \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
                   =(f|_{\mathcal V})^{-1}\bigl(\mathcal B(\Ak)^{\EB}\bigr).
}
}
\pf{
By functoriality it suffices to prove
\eqn{
 (f|_{\mathcal V})^{-1}\bigl(\mathcal B(\Ak)^{\EB}\bigr)
                         \subseteq\rescl{\mathcal V(k)}.
}
Replace $\mathcal U$ by $\mathcal U\cap\mathcal V$ and
$\mathcal B'$ by its image. The complement of this image
still has codimension at least two by smoothness. On a
dense open of $\mathcal B'$ the deleted set has fibre
codimension at least two, so the required density holds
for the new fibres there.

At all sufficiently large finite places every integral
object of $\mathcal B'$ lifts to an integral object of
$\mathcal U$. To apply Lemma~\ref{lem:uniform-objects} over
a scheme, take a modification $\mathcal B_1\to\mathcal B$
as in Lemma~\ref{lem:all-torsors} and a general linear frame
bundle $D\to\mathcal B_1$ with $D$ a scheme. Consider
\eqn{
             D\longrightarrow\mathcal B_1\longrightarrow\mathcal B .
}
Over $\mathcal B'$ the composite is surjective on integral
objects. Indeed for each blowup the generic object lifts
by the description of the fibres as projective spaces in
Lemma~\ref{lem:blowup}, then the integral object by
properness, and vector bundles over valuation rings are
free. Spread out these maps and apply
Lemma~\ref{lem:uniform-objects} after this base change.
Lift the resulting residue object by smoothness as in
Lemma~\ref{lem:res-lift}.

Let $x\in\mathcal V(\Ak)$ with $f(x)\in \mathcal B(\Ak)^{\EB}$
and fix a neighbourhood given at a nonempty finite set $S$
containing the infinite places, with integrality elsewhere.
By Theorem~\ref{th:universal} choose a form of the geometric
universal cover and a lift
\eqn{
 p:\mathcal W\longrightarrow\mathcal B,\qquad
 w\in\mathcal W(\Ak)^{\Br},\qquad p(w)=f(x).
}
Take representatives for the
finite quotient $\Br\mathcal W/\Br_0\mathcal W$, using
Lemma~\ref{lem:commutator-br}. Enlarge $S$ to include
the exceptions above and to make the evaluations of all
representatives zero on integral objects outside $S$.

For $v\in S$ we may move $x_v$ into $\mathcal U(k_v)$
within the given neighbourhood so that its image still
lifts with the same evaluations. Indeed $p$ is open on
local points and the evaluations are locally constant.
Use a smooth chart through $x_v$ as in
Lemma~\ref{lem:finite-closed}. The new local images have
open neighbourhoods lifting to the prescribed neighbourhoods
in $\mathcal U(k_v)$ by smoothness. At one place we may
also require the base point to belong to the dense open
of the fibre hypothesis. Outside $S$ use integral objects
of $p^{-1}\mathcal B'$ at all places, enlarging $S$ first
to ensure their existence by Lemma~\ref{lem:uniform-objects}
over a point. Thus by Proposition~\ref{pr:open-purity} the new ad\`ele
$w'$ satisfies
\eqn{
     w'\in\mathcal W(\Ak)^{\Br},\qquad
     p(w')\in\mathcal B'(\Ak)^{\EB}.
}

Apply arithmetic purity on the base to obtain
$b\in\mathcal B'(k)$ in the indicated local opens and
integral elsewhere. It lies in the dense open of the
hypothesis. The local lifts, integral outside $S$, give
an ad\`ele on $\mathcal U_b$. Apply the fibre hypothesis
in the inverse image of the given neighbourhood under
$\mathcal U_b(\Ak)\to\mathcal V(\Ak)$.
}

\cor{\label{cor:stack-modif}
Suppose $\mathcal B$ is as in
Proposition~\ref{pr:dense-family}. Any smooth separated
geometrically integral Deligne--Mumford stack over $\mathcal B$
of finite type which is isomorphic to $\mathcal B$ over an
open with complement of codimension at least two satisfies
arithmetic purity. If both stacks are proper and $\mathcal B$
is geometrically rationally connected, so is the source.
}
\pf{
Apply the proposition to the common open. For the second
assertion a very free curve on the geometric base can be
deformed off the closed complement by the evaluation
argument in Theorem~\ref{th:scheme-reduction}. In dimension
zero there is nothing to prove.
}

For example, one may blow up smooth centres and take roots
of the exceptional divisors when the resulting stack is
smooth. The map over the exceptional locus in
Corollary~\ref{cor:stack-modif} need not be representable.

\subsection{The Brauer--Manin set of a finite quotient}\label{sec:tw}
Let $Z$ be a smooth projective geometrically integral variety
over $k$ with an action of a finite \'etale $k$-group $G$. Put
$\X=[Z/G]$ and $\bar G=G(\kb)$. The coarse space $Z/G$ is projective
by descent of a suitable power of a $G$-linearized ample bundle.
Thus the comparison with descent in Section~\ref{sec:reduction}
applies. Moreover $H^2_{\et}(\X,\Gm)$ is torsion by
\cite[Theorem~B.12]{lllz26descent}.

\subsubsection{The twists of the atlas}
Let $f:Z\to\X$ be the atlas. If $P$ is a right $G$-torsor over
$F/k$, we denote by $f_P:Z_P\to\X_F$ the corresponding twist.
By the definition of the quotient stack we have
\eqn{
 Z_P(F)=\Hom_G(P,Z),\qquad
 \X(F)=\coprod_{[P]\in H^1(F,G)}\im f_P(F).
}
Two maps from $P$ give the same point of $\X(F)$ if and only
if they differ by an automorphism of $P$. For $F=k_v$ we thus
have a homeomorphism
\eq{\label{eq:local}
 \X(F)=\coprod_{[P]\in H^1(F,G)}
 Z_P(F)/\Aut_G(P)(F).
}

Indeed, $f_P$ is \'etale, hence open on local points by the
chart argument of Lemma~\ref{lem:finite-closed}. Each $Z_P$ is
projective by descent, using the tensor product of translates of
an ample bundle. Thus $\X(k_v)$ is compact Hausdorff, since
$H^1(k_v,G)$ is finite and each summand is a quotient by a
finite group.

Choose a smooth projective model of $Z$ and a finite \'etale
model of $G$ with its action off a finite set $T$. For $v\notin T$
the integral points of the quotient are exactly the summands
of~\eqref{eq:local} with $P$ unramified. In fact an integral
object gives a finite \'etale torsor over $\cO_v$. Conversely,
a point on the twist by an unramified torsor extends by
properness of the twisted model.

\prop{\label{pr:tw}
In the restricted topology one has
\al{
 \rescl{\X(k)}
 &=\bigcup_{[P]\in H^1(k,G)}
       f_P\bigl(\ol{Z_P(k)}\bigr),\label{eq:closure}\\
 \rescl{\X(k)}\ \subseteq\ \X(\Ak)^{\EB}
 &\ \subseteq\ \bigcup_{[P]\in H^1(k,G)}
       f_P\bigl(Z_P(\Ak)^{\Br}\bigr)
 \ \subseteq\ \X(\Ak)^{\Br}.\label{eq:descent}
}
The middle union in \eqref{eq:descent} is closed. If
$\pi_1^{\et}(\bar Z)=1$, it equals $\X(\Ak)^{\EB}$.
If every twist satisfies $\mathrm{CT}(Z_P/k)$, the first two
inclusions in \eqref{eq:descent} are equalities.
}
\pf{
For each $P$ we have
$f_P(\ol{Z_P(k)})\subseteq\rescl{\X(k)}$ by continuity.
On $K_{T'}(\X)$, $T'\supseteq T$, only the finitely many $P$
in $I_{T'}(G)$ can occur. The images of the individual closures
are closed by Lemma~\ref{lem:finite-closed}. Thus the first union
is closed and contains $\X(k)$, proving~\eqref{eq:closure}.
The middle union in~\eqref{eq:descent} is $D_f(\X)$, so the
inclusions and closedness follow from Section~\ref{sec:reduction}.
If $\bar Z$ is simply connected, $f$ is a form of the geometric
universal cover. Thus $D_f(\X)=\X(\Ak)^{\EB}$ by Theorem~\ref{th:universal}.
The last assertion follows from~\eqref{eq:closure}.
}

When $Z$ is a torsor under an abelian variety, the assertion
on $D_f(\X)$ holds without the hypothesis on
$\pi_1^{\et}(\bar Z)$. We make explicit the contribution
of the connected components at infinity.

\cor{\label{cor:abelian-quotient}
Suppose that $Z$ is a torsor under an abelian variety $B/k$.
For each $P$ let $B_P$ be the Albanese variety of $Z_P$ and
write $B_P(k_\infty)^+$ for the identity component of
$\prod_{v\mid\infty}B_P(k_v)$. Using \cite{oai26sha}, we have
\eqn{
 \X(\Ak)^{\EB}=D_f(\X)=
 \bigcup_{[P]\in H^1(k,G)}
 f_P\bigl(\ol{Z_P(k)}+B_P(k_\infty)^+\bigr).
}
}
\pf{
Each $Z_P$ is a torsor under $B_P$. Indeed the Albanese map
to the Albanese torsor is an isomorphism over $\kb$.
Fix $P$ and write $V=Z_P$, $A=B_P$. We have
\eq{\label{eq:abelian-closure}
 V(\Ak)^{\Br}=\ol{V(k)}+A(k_\infty)^+.
}
If the left hand side is nonempty, $V(k)\ne\varnothing$ by
\cite[Th\'eor\`eme~6]{manin71} and finiteness of $\Sha(A/k)$.
Choosing an origin, we may suppose $V=A$. By duality we have
an exact sequence
\eqn{
 A(k)^\wedge\longrightarrow A(\Ak)/A(k_\infty)^+
       \longrightarrow H^1(k,A^\vee)^D,
}
where $\wedge$ denotes profinite completion. Indeed dualize
the sequence in the proof of Proposition~\ref{pr:ba-defect}
for $A^\vee$, using finiteness of $\Sha(A/k)$.
By local duality \cite[I, Theorem~3.2]{milneadt} the dual
of $\bigoplus_v H^1(k_v,A^\vee)$ is the middle term, with
the component groups at the infinite places. Since $A(k)$
is dense in the compact group $A(k)^\wedge$, the first
image is the closure of $A(k)$ in the quotient.

The second map is given by Brauer evaluation, since the image
of each class in $H^1(k,A^\vee)$ in $H^1(k,\Pic\bar A)$ lifts
to $\Br_1 A$ by Hochschild--Serre, and we may normalize the
lift at $0$ \cite[\S4, (4.1)]{creutz20}. This proves one
inclusion in~\eqref{eq:abelian-closure}. Conversely, varying
a rational point in its connected components at infinity
preserves even the \'etale Brauer--Manin condition by the
lifting argument of Example~\ref{eg:coarse-rc}. By closedness
we get~\eqref{eq:abelian-closure} with either obstruction.
Now apply~\eqref{eq:descent} and functoriality under $f_P$.
}

\cor{\label{cor:genus-one-quotient}
Let $h:C\to\PP^1_\Q$ be as in Example~\ref{eg:coarse-rc}
with $g(C)=1$, $E=\operatorname{Jac}(C)$ and
$\X=[C/\langle\iota\rangle]$. Write $C_d$ for the twist by
$d\in\Q^*/\Q^{*2}$ and $E_d$ for its Jacobian.
Using \cite{oai26sha}, we have
\eqn{
 \rescl{\X(\Q)}=\X(\A_\Q)^{\EB}
 \quad\Longleftrightarrow\quad
 \operatorname{rank} E_d(\Q)>0
       \quad\text{whenever }C_d(\Q)\ne\varnothing.
}
If the branch divisor has no rational point, it suffices to
test finitely many $d$. In particular the equality holds if
in addition $E[2](\Q)=0$.
}
\pf{
A soluble twist of rank zero gives the strict inclusion by
Example~\ref{eg:coarse-rc} applied to $C_d$, since twisting
the atlas does not change the quotient stack. If $E_d(\Q)$
has positive rank, its adelic closure contains $E_d(\R)^+$.
Indeed, given open subgroups at finitely many finite places,
some nonzero multiple of a point of infinite order belongs
to all of them and to $E_d(\R)^+$. Its multiples are dense
in this circle. Now apply Corollary~\ref{cor:abelian-quotient}.

Suppose that the branch divisor has no rational point. Consider
the morphism of degree four
\eqn{
 \delta:C\longrightarrow E,\qquad R\longmapsto[\iota R-R].
}
Over $\ol{\Q}$ it is a translate of multiplication by $-2$.
For distinct primes $p,q$ of good reduction of $E$ put
\eqn{
 N=\#E(\mathbb F_{p^2})\cdot\#E(\mathbb F_{q^2}).
}
Every torsion point of $E$ of degree at most two is killed
by $N$, by injectivity of reduction on prime-to-$p$ torsion
at $p$ and on $p$-primary torsion at $q$. If $C_d$ is soluble
of rank zero, a rational point gives $R\in C(\ol{\Q})$ of
degree at most two and $\delta(R)$ is torsion, since it
comes from the difference of two points of $C_d(\Q)$.
Thus it suffices to take the rational values in
$h(\delta^{-1}(E[N]))$. Above each such value the fibre is
a $\Z/2$-torsor, so exactly one twist has a rational point
there.

Finally, if $E[2](\Q)=0$, then $E_d[2](\Q)=0$ for
every $d$, since $[-1]$ acts trivially on $E[2]$. A soluble
twist of rank zero would have an odd number of rational
points. The involution would fix one, a contradiction.
}

For instance take the smooth projective model of
$y^2=x^4-x-1$. The polynomial is irreducible modulo $2$.
The three nonzero points of $E[2]$ correspond to the three
partitions of the roots into two pairs. Their cubic resolvent
$t^3+4t-1$ is irreducible over $\Q$. Thus the equality holds.
On the other hand let $C$ be the elliptic curve $y^2=x^3-x$
of Example~\ref{eg:coarse-rc} and take $\iota(R)=(0,0)-R$.
Its quotient is a genus zero curve with a rational point.
There is no rational branch point since $2C(\Q)=0$, but
the trivial twist already has rank zero.

\subsubsection{The abelianization of the torsor}
Let $A=G^{\ab}$ be the abelianization of $G$, let
$\widehat A=\Hom(A_{\kb},\Gm)$ be its character group and let
$b:\X\to BA$ be the morphism induced by $G\to A$. For a finite
\'etale group $H$ write
\eqn{
 \operatorname{loc}_H:H^1(k,H)\longrightarrow
                 \prod_v H^1(k_v,H).
}
We say that a family of local torsors is global if its class
belongs to $\im\operatorname{loc}_H$.

\lemm{\label{lem:finite}
Suppose $\Pic\bar Z$ is finitely generated and the image of
$\Br Z\to\Br\bar Z$ is finite. Put
$B=(\Pic\ol{\X})_{\rm tors}$ and $\widehat D=B$.
Over some finite Galois extension $L/k$ there is a map
$c:\X_L\to BD_L$ classifying a torsor of type
$B\hra\Pic\ol{\X}$. There is a finite set $F\subseteq\Br\X$
such that
\eqn{
 \Br\X\big|_{\X_L}\subseteq
              \langle F|_{\X_L}\rangle+c^*\Br_1 BD_L .
}
If $\Pic\bar Z$ is torsion free we may take $L=k$, $c=b$,
and then
\eqn{
 \X(\Ak)^{\Br}=\{x\in\X(\Ak)^F:\ b(x)\in\im\operatorname{loc}_A\}.
}
}
\pf{
Write $\Br_1$ for the kernel of restriction to $\kb$.
Consider the spectral sequence
\eqn{
 H^p(\bar G,H^q_{\et}(\bar Z,\Gm))
       \ \Longrightarrow\ H^{p+q}_{\et}(\ol{\X},\Gm).
}
Here $H^0(\bar Z,\Gm)=\kb^*$. The kernel of
$\Br\ol{\X}\to\Br\bar Z$ is finite.
For $H^2(\bar G,\kb^*)$ use annihilation by $|\bar G|$
and the Kummer sequence. For $H^1(\bar G,\Pic\bar Z)$ use finite
generation and annihilation by $|\bar G|$. Thus
$\Br\X/\Br_1\X$ is finite by the hypothesis on $\Br Z$.
In degree one the edge
sequence gives an exact sequence of Galois modules
\eqn{
 0\longrightarrow\widehat A\xrightarrow{b^*}
       \Pic\ol{\X}\longrightarrow P\longrightarrow0,
 \qquad P\subseteq(\Pic\bar Z)^{\bar G}.
}
Indeed the kernel of forgetting the linearization consists of
characters. Thus $B$ is finite, and $B=\widehat A$ if $\Pic\bar Z$
is torsion free. In general, over $\kb$ a torsor of the indicated
type is obtained by decomposing $B$ into cyclic groups and taking
the Kummer torsors of the generators. Descend it to a finite
Galois extension $L/k$.

Since the geometric units are constants and $H^3(L,\kb^*)=0$,
Hochschild--Serre gives a commutative diagram
\eqn{
 \xymatrix@C=3em{
 \Br_1 BD_L/\Br_0 BD_L\ar[r]^-{\sim}\ar[d]_{c^*}&
                H^1(L,B)\ar[d]\\
 \Br_1\X_L/\Br_0\X_L\ar[r]^-{\sim}&H^1(L,\Pic\ol{\X}) .
 }
}
The cokernel of the right vertical map injects into
$H^1(L,\Pic\ol{\X}/B)$, finite by inflation--restriction
through a splitting group of the lattice. Together with the
finiteness of $\Br\X/\Br_1\X$ this gives the required $F$.

In the torsion free case use $c=b$. For $x\in \X(\Ak)^{\Br}$ we have
$b(x)\in BA(\Ak)^{\Br}$ by functoriality.
The torsor $\Spec k\to BA$ is under a group of multiplicative type.
By \cite[Proposition~4.8]{lh23stackbm} its descent condition holds
on $BA(\Ak)^{\Br}$. Each twist of this map has source $\Spec k$, so $b(x)$
is global. Conversely such a global point pairs trivially with every
class on $BA$ by reciprocity. This proves the criterion.
}

\thm{[Finite quotients, cf.~Theorem~\ref{th:intro}]\label{th:nonabelian-quotient}
Let $G$ be a finite \'etale group over a number field $k$
acting on a smooth projective geometrically integral
$k$-variety $Z$. Put $\X=[Z/G]$. Suppose that $\Pic\bar Z$
is finitely generated and the image of $\Br Z\to\Br\bar Z$
is finite. If $G(\kb)$ is
nonabelian, then
\eqn{
            \X(\Ak)^{\EB}\quad\text{is nowhere dense in}\quad
            \X(\Ak)^{\Br}
}
for the restricted product topology. In particular
$\rescl{\X(k)}\ne \X(\Ak)^{\Br}$ if $\X(\Ak)^{\Br}\ne\varnothing$.

For $Z=\PP(V)$ with $V$ a nonzero linear representation of
$G$ over $k$ we have
\eqn{
               \rescl{\X(k)}=\X(\Ak)^{\Br}
          \quad\Longleftrightarrow\quad G\text{ is commutative}.
}
}
\pf{
Let $a:\X\to BG$ classify the torsor $f:Z\to\X$. Put
\eqn{
 C=\{x\in\X(\Ak):a(x)\in\im\operatorname{loc}_G\}.
}
For $T$ containing the places of bad reduction we have
\eqn{
 C\cap K_T(\X)=K_T(\X)\cap
 \bigcup_{[P]\in I_T(G)}\ \bigcap_v
     \pi_{\{v\}}^{-1}\bigl(f_P(Z_P(k_v))\bigr).
}
The union is finite and each local image is closed
by~\eqref{eq:local}. Thus $C$ is closed. Since it contains
$\X(\Ak)^{\EB}$, it suffices to show that $C\cap\X(\Ak)^{\Br}$
has empty interior in $\X(\Ak)^{\Br}$ when $\bar G$ is
nonabelian.

Let $x\in C\cap\X(\Ak)^{\Br}$ and let $\Omega$ be a basic
neighbourhood of $x$ in $\X(\Ak)$. Take $T$
large enough that $x\in K_T(\X)$, all classes of $F$ in
Lemma~\ref{lem:finite} extend off $T$ and the conditions of
$\Omega$ outside $T$ are integrality. Over $\kb$ choose a
connected component of the product of the $G$-torsor $Z$ and
the $D$-torsor classified by $c$ over $\X$. It is a torsor
under its stabilizer $H\subseteq\bar G\times D(\kb)$.
The projection $H\to\bar G$ is surjective since $\bar Z$
is connected. Consequently
\eqn{
                [\bar G,\bar G]\times 1\subseteq H .
}
Indeed the commutator subgroup of $H$ surjects onto
$[\bar G,\bar G]$ and projects trivially to $D(\kb)$.
Choose a finite Galois extension $M/k$ containing $L$ over
which this component is defined, splitting $G$ and $D$
and trivializing all the torsors in $I_T(G)$.
At every finite place $v\notin T$ split completely
in $M$ we have
\eqn{
 \im(I_T(G)\to H^1(k_v,G))=\{1\}.
}
By Chebotarev there are infinitely many such places.
Take $1\ne g\in[\bar G,\bar G]$. At every sufficiently large
such $v$, fix a place $w$ of $M$ over $v$. The $H$-torsor
at $x_v$ is unramified with Frobenius represented by
$(1,d_v)$ for some $d_v\in D(\kb)$. Apply
Lemma~\ref{lem:split-frobenius} over $M$ at $w$ to obtain an
integral object $x'_v$ with Frobenius represented by
$(g,d_v)\in H$. Here $M_w=k_v$, so $c(x'_v)=c(x_v)$.

Let $x'$ be obtained from $x$ by replacing $x_v$ by $x'_v$. Then
\eqn{
 x'\in\Omega,\qquad
 \langle x',\beta\rangle=\langle x,\beta\rangle\quad(\beta\in F),
}
since both evaluations at $v$ vanish. By Lemma~\ref{lem:finite}
all Brauer evaluations at $v$ agree. Thus $x'\in \X(\Ak)^{\Br}$,
whereas $a(x')$ is not global. Varying
the choice independently at infinitely many such places gives
a product of two-point spaces in $\Omega\cap \X(\Ak)^{\Br}$ meeting $C$
only at $x$.

Now suppose $Z=\PP(V)$ for a linear action. Each twist is a
projective space, and the trivial torsor already gives rational
objects. If $G$ is commutative, every point of $\X(\Ak)^{\Br}$ has global
torsor by \cite[Proposition~4.8]{lh23stackbm} applied to the atlas.
On the corresponding fixed twist choose local lifts everywhere.
Weak approximation in projective space and \eqref{eq:closure} give
restricted density. The noncommutative case follows from the first
claim.
}

\cor{
For a finite \'etale $k$-group $G$,\label{cor:bg} the image of $BG(k)$ in
$BG(\Ak)$ equals $BG(\Ak)^{\EB}$. It equals $BG(\Ak)^{\Br}$ if $G$ is commutative
and is nowhere dense in $BG(\Ak)^{\Br}$ otherwise.
}
\pf{
Take the one-dimensional trivial representation in
Theorem~\ref{th:nonabelian-quotient}. Formula \eqref{eq:closure} gives the
image itself because every twisted source is a point.
}

\eg{\label{eg:cubic}
Put $G=\mathfrak S_3$ and fix a prime $p$. Let
$y\in BG(\A_\Q)$ correspond to the unramified cubic extension
of $\Q_p$ at $p$ and to $\Q_v^3$ at every $v\ne p$. We have
\eqn{
 y\in BG(\A_\Q)^{\Br}\setminus BG(\A_\Q)^{\EB}.
}

Let $\alpha\in\Br(B\mathfrak S_3)$. Subtract its value at the
trivial torsor and restrict to $BC_3$, where $C_3\subset G$ is
the alternating subgroup. The subgroup of $\Br(BC_3)$ vanishing
at the trivial torsor injects by the Hochschild--Serre edge
map into $H^1(\Q,\mu_3)$, since
$H^2(C_3,\ol{\Q}^{\,*})=0$ and the geometric Picard group is
$\mu_3$. Write $\beta$ for the image of the restricted class.
Conjugation by a transposition acts by negation on $H^1(\Q,\mu_3)$.
Since inner conjugation on $B\mathfrak S_3$ is $2$-isomorphic
to the identity, we have
\eqn{
                 \beta=-\beta,\qquad 3\beta=0 .
}
Thus $\beta=0$ and the restriction vanishes. The torsor at $p$ reduces to $C_3$ since
Frobenius acts by a $3$-cycle. Thus $y$ pairs with $\alpha$
as does the trivial torsor. On the other hand, a global cubic
algebra inducing $y$ would be split by Chebotarev's theorem.
Now apply Corollary~\ref{cor:bg}.

Take $\X=[(\PP^1)^3/G]$. A rational point of $\PP^1$ gives
by the diagonal a section $BG\to\X$ of the projection $\X\to BG$.
By functoriality the image of $y$ belongs to
$\X(\A_\Q)^{\Br}\setminus\X(\A_\Q)^{\EB}$.

A restricted neighbourhood can require integrality at all finite
places and the specified algebra at $p$, using the natural model
over $\Z$. Minkowski's discriminant bound excludes every global
cubic algebra of these types. We may even take distinct geometric
images at every place. The local twist for an algebra $E/F$ is
$\Res_{E/F}\PP^1_E$, a smooth proper rational variety, so every
pulled-back Brauer class has constant evaluation there. This
modification keeps the integral condition on the full stack.
It need not give integral objects of the open configuration
scheme away from finitely many places.
}

\prop{[see~\eqref{pr:intro-coarse-quotient}]\label{pr:coarse-quotient}
Let $V$ be a nonzero representation of a finite \'etale
$k$-group $G$. Suppose the nonfree locus on $\PP(\bar V)$
has codimension at least two. Put $Z=\PP(V)/G$ and
$j:U=Z_{\rm sm}\hra Z$. Then
\eqn{
 \rescl{U(k)}=U(\Ak)^{\EB},\qquad
 U(\Ak)^{\Br}\cap j^{-1}(Z(\Ak)^{\EB})=U(\Ak)^{\Br}.
}
If $G(\kb)$ is nonabelian, the first set is nowhere dense
in the second one, which is nonempty. Here on $Z$ we take
the same intersection over finite \'etale torsors as on $U$.
}

\pf{
If $\dim V=1$ the hypothesis forces $G=1$ and $U=Z=\Spec k$.
Suppose $\dim V\ge2$. By purity of the branch locus $U$ is the quotient of the
free open, as in the proof of Theorem~\ref{th:scheme-reduction}.
The map $p:U\to BG$ is the corresponding open of a projective
bundle. The first equality follows from
Proposition~\ref{pr:big-bundle} and Corollary~\ref{cor:bg}.
Moreover $p$ is open and surjective on adelic points by
smoothness and Lemma~\ref{lem:integral-lines}. Since the two
obstruction sets on $U$ are inverse images of those on $BG$,
the assertion on nowhere density follows from
Corollary~\ref{cor:bg}.

We have $\pi_1^{\et}(\bar Z)=1$. Indeed the pullback of any
finite \'etale cover of $\bar Z$ to $\PP(\bar V)$ is constant.
Each $g\in G(\kb)$ fixes an eigenline and so acts trivially
on the sheets at this line, hence everywhere. By descent
the cover is trivial on $\bar U$ and thus on $\bar Z$ by
normality. It follows that $Z(\Ak)^{\EB}=Z(\Ak)^{\Br}$.
Now use functoriality.
}

\eg{\label{eg:coarse-terminal}
The singularities in Proposition~\ref{pr:coarse-quotient}
can be Gorenstein terminal of arbitrarily large codimension.
Take $G=\mathfrak S_3$ and $V$ the sum of $2r$ copies of
the regular representation, $r\ge1$. The fixed loci of
elements of orders two and three have codimensions $6r$
and $8r$, respectively. The determinant on $V$ is trivial
and $\dim V=12r$, so the determinant on every tangent
space is trivial on its stabilizer. As in the proof of
Theorem~\ref{th:scheme-reduction} this gives the Gorenstein
property. There the ramification index $e$ is at most three
since inertia is cyclic. Thus the log discrepancies above
the singular locus are at least $6r/3>1$. Any lift to $U$
of the ad\`ele of Example~\ref{eg:cubic} gives the strict
inclusion.
}

\eg{\label{eg:coarse-isolated}
For isolated terminal singularities take $k=\Q$ and
$G=\mu_{11}\rtimes C_5$ acting on $\PP^4$ by
\eqn{
 D(z)=\operatorname{diag}(z,z^3,z^9,z^5,z^4),\qquad
 s(x_0,\ldots,x_4)=(x_1,\ldots,x_4,x_0).
}
Here $sD(z)s^{-1}=D(z^3)$. Every geometric element outside
$\mu_{11}$ is conjugate to a power of $s$. Each nonidentity
element has distinct eigenvalues and no line is fixed by
the whole group. Thus the stabilizers at the nonfree points
are cyclic of orders $5,11$. The tangent weights for suitable
generators are $(1,2,3,4)$ and $(2,3,4,8)$, respectively.

For completeness, let $D'$ be a divisor over $\PP^4$
above such a point, with inertia of order $e>1$. Choose
the generator acting on a uniformizer modulo its square
by a fixed primitive $e$th root of unity. The orders of
the four eigenparameters are congruent modulo $e$ to
their weights for this generator, since inertia acts
trivially on the residue field. The wedge of their
differentials has order at least the sum of these orders
minus one. The least sum of positive residues of a unit
multiple of the weights is $10$ for $e=5$ and $14$ for
$e=11$. Thus the log discrepancy downstairs is at least
$10/5$ or $14/11$ by the ramification formula in the proof
of Theorem~\ref{th:scheme-reduction}. For $e=1$ it is at
least four.

Take the orbit of $(1:1:0:0:0)$ everywhere except at $23$,
where we take the orbit of $(t:t^3:0:0:0)$ with $t^{11}=2$.
Both points have trivial geometric stabilizer. The latter
orbit is rational and the corresponding torsor is induced
from an unramified nontrivial $\mu_{11}$-torsor since
$(\F_{23}^*)^{11}=\{1,-1\}$. As in Example~\ref{eg:cubic},
the restriction of a normalized class of $\Br BG$ to
$B\mu_{11}$ belongs to $H^1(\Q,\Z/11)$ and is invariant
under multiplication by $3$, hence is zero. Here we use
$H^2(C_{11},\ol\Q^{\,*})=0$. Thus the ad\`ele belongs
to $U(\A_\Q)^{\Br}$. If its family of torsors were global,
the $C_5$-quotient would be trivial by Chebotarev. A lift
to $H^1(\Q,\mu_{11})$ would have all valuations divisible
by $11$. Indeed it is split away from $23$ and unramified
at $23$, since the local lifts form a single orbit under
raising to powers of $3$. It would therefore be trivial,
contrary to the condition at $23$. Apply Corollary~\ref{cor:bg} and
Proposition~\ref{pr:coarse-quotient}.
}

\subsection{Finite group actions and torsors under tori}\label{sec:connected-action}

\subsubsection{Pull-back to an arbitrary twist}

We keep the notation of Section~\ref{sec:tw}. Let $Q$ be a linear
algebraic group acting on $Z$ and suppose that the action of $G$
is induced by $h:G\to Q$. We assume that $Q$ satisfies weak
approximation over $k$ and that
\eq{\label{eq:trivial-h}
          H^1(F,G)\longrightarrow H^1(F,Q)
             \quad\text{has trivial image for every field }F/k.
}
For instance $Q$ may be a product of restrictions of scalars
of general linear groups. The map $h$ need not be injective.
Let $a:\X\to BG$ be the morphism defined by the atlas.

\thm{\label{th:action}
For every right $G$-torsor $P$ over $k$ the pull-back
$\Br\X\to\Br Z_P$ is surjective. Moreover
\al{
       f_P^{-1}\rescl{\X(k)} &=\ol{Z_P(k)},\label{eq:pull-rat}\\
       f_P^{-1}\bigl(\X(\Ak)^{\EB}\bigr)&=Z_P(\Ak)^{\EB},\qquad
       f_P^{-1}\bigl(\X(\Ak)^{\Br}\bigr)=Z_P(\Ak)^{\Br}.\label{eq:pull-D}
}
In particular
\eqn{
       \rescl{\X(k)}=\X(\Ak)^{\EB}
           \quad\Longleftrightarrow\quad
       \ol{Z(k)}=Z(\Ak)^{\EB}.
}
Arithmetic purity for $Z$ implies arithmetic purity for $\X$.
If $\pi_1^{\et}(\bar Z)=1$, then
\eq{\label{eq:action-loc}
       \X(\Ak)^{\EB}=\X(\Ak)^{\Br}\cap a^{-1}(\im\operatorname{loc}_G)
}
and $\rescl{\X(k)}=\X(\Ak)^{\EB}$ is equivalent to
$\mathrm{CT}(Z/k)$. If moreover $G$ is commutative,
$\X(\Ak)^{\EB}=\X(\Ak)^{\Br}$.
}

\pf{
Take a faithful linear representation $V$ of $G$. On a dense
open of $V$ the action is free. By~\eqref{eq:trivial-h} applied
to the generic torsor over $k(V)^G$ we have a rational map
\eqn{
          b:V\dashrightarrow Q,\qquad b(gv)=h(g)b(v).
}
Indeed giving such a map at the generic point of the quotient
amounts to trivializing the induced $Q$-torsor there. Consider
the vector bundle $p:\mathcal E=[(Z\times V)/G]\to\X$ and the
rational map
\eqn{
            r:\mathcal E\dashrightarrow Z,\qquad
                       (z,v)\longmapsto b(v)^{-1}z.
}
The map on $Z\times V$ extends at every point of codimension
one by properness of $Z$ and regularity of the source. Its
domain of definition is $G$-invariant, and it descends there.
Thus for $\alpha\in\Br Z$ its pull-back defines an element
$\widetilde\alpha$ of $\Br\mathcal E$ by
Lemma~\ref{lem:stack-res}. Put $\alpha_0=0^*\widetilde\alpha$
for the zero section.

Write $j_P:Z_P\times V_P\to\mathcal E$ for the base
change of $f_P$ by $p$. Since $V_P$ is a vector space,
we may take a $k$-point $v_P$ of the twisted open of definition
of $b$. Its image under the twist of $b$ trivializes the
induced $Q$-torsor, giving an isomorphism $i_P:Z_P\to Z$.
If $s_v$ denotes the constant section with value $v$, then
$rj_Ps_{v_P}=i_P$. Thus by homotopy invariance,
\eqn{
 f_P^*\alpha_0=s_0^*j_P^*\widetilde\alpha
      =s_{v_P}^*j_P^*\widetilde\alpha=i_P^*\alpha .
}
This proves surjectivity and the assertion for the Brauer--Manin set.

For the other two assertions let $C$ denote either the closure
of the rational points or the \'etale Brauer--Manin set. By
\eqref{eq:closure} and Theorem~\ref{th:gerbe-descent} we have
\eqn{
                C(\X)=\bigcup_R f_R(C(Z_R)).
}
Identify each $Z_R$ with $Z$ by a trivialization of the induced
$Q$-torsor. If $z\in Z_P(\Ak)$ and $w\in Z_R(\Ak)$ have the
same image, their coordinates in $Z(k_v)$ differ by elements
of $Q(k_v)$. Indeed an isomorphism of the underlying local
$G$-torsors induces one of the two trivialized $Q$-torsors.
The closed subset $C(Z)$ is stable under $Q(k)$, hence under
$\prod_v Q(k_v)$ by weak approximation and properness of $Z$.
This proves~\eqref{eq:pull-rat} and~\eqref{eq:pull-D}.

Taking the trivial $P$ gives one direction of the equivalence.
The other follows by taking all $P$, since $Z_P\simeq Z$.
If $\bar Z$ is simply connected,
$Z_P(\Ak)^{\EB}=Z_P(\Ak)^{\Br}$. An ad\`ele with global underlying torsor
lifts to an ad\`ele of its twist by~\eqref{eq:local} and
properness. This gives~\eqref{eq:action-loc}, and
Corollary~\ref{cor:bg} applies for commutative $G$.
Finally over an open substack with complement of codimension
at least two, the same descent theorem uses opens in $Z_P$
with complement of codimension at least two. Apply arithmetic
purity to each such open and use continuity.
}

\subsubsection{A reduction to stacks with rational coarse space}

Let $S$ be a smooth projective geometrically rationally connected
$k$-variety and put $K=k(S)$. Let $T$ be a $k$-torus and let $W$
be a torsor under $T_K$ over $K$. By a model of $W$ over $k$
we mean a smooth projective variety $X$ with function field $K(W)$.

\thm{\label{th:torus-coarse}
There is a smooth proper geometrically rationally connected
Deligne--Mumford stack $\mathcal M$ over $k$ with commutative
stabilizers and projective coarse space birational to
$S\times\PP^r$ for some $r$, such that
\eqn{
            \mathcal M(\Ak)^{\EB}=\mathcal M(\Ak)^{\Br},\qquad
 \rescl{\mathcal M(k)}=\mathcal M(\Ak)^{\EB}
       \quad\Longleftrightarrow\quad \mathrm{CT}(X/k).
}
If $W(K)=\varnothing$, the gerbe over the generic point of
the coarse space is nonneutral. In particular, when $S$ is
$k$-rational it suffices to prove Conjecture~\ref{conj:stackct}
for stacks with rational coarse space and commutative stabilizers
to deduce $\mathrm{CT}(X/k)$ for every such $W$.
}

\pf{
We may take an equivariant model $X$ over $S$. Indeed over $K$
embed the affine torsor in a representation by taking a finite
dimensional stable space of generators of its coordinate algebra.
The representation embeds in the base change of one over $k$.
For this, over a finite Galois splitting field $l/k$ of $T$
take the weight spaces, embed in a sum of characters with
sufficient multiplicities and use restriction of scalars
and the diagonal inclusion. Spread out over a dense open of
$S$, take the closure in the product of $S$ and the projective
completion of the representation, and use equivariant embedded
resolution \cite[Theorem~1.0.2]{wlo05}. Smooth functoriality
for the action and the projection gives the lifted action.

The choice of model does not affect $\mathrm{CT}$. Indeed
the generic torsor splits over $\kb(S)$. Thus
\eqn{
          X_{\kb}\ \text{is birational to }\
                   \bar S\times\PP^{\dim T}.
}
Hence $X$ is geometrically rationally connected and
$\Br X/\Br_0X$ is finite by Lemma~\ref{lem:rc-fin}
and Hochschild--Serre.
Given two such models, identify their Brauer groups
by birational invariance. By local constancy of the finitely
many evaluations we may approximate on the common open.
On the model satisfying the conjecture impose membership
in this open at one place. The rational point so obtained
then belongs to both models.

Choose an embedding $T\hookrightarrow Q_0$ in a quasi-trivial
torus with torus quotient $T'$, for instance the diagonal
embedding into $\Res_{l/k}T_l$. There is an isogeny
\eqn{
                  \lambda:T\times T'\longrightarrow Q_0
}
extending this embedding. Indeed the quotient map admits a
section up to multiplication by an integer, by semisimplicity
of rational representations of the finite splitting group
and clearing denominators on character lattices.
Put $D_0=\ker\lambda$. Take a smooth projective equivariant
compactification $Y$ of $T'$ and put $Z=X\times Y$. The
compactification exists by the same construction as for $X$.
It satisfies $\mathrm{CT}(Y/k)$ by the Cox presentation and
Corollary~\ref{cor:toric-forms}. Thus
\eqn{
                    \mathrm{CT}(Z/k)
              \quad\Longleftrightarrow\quad \mathrm{CT}(X/k).
}
In one direction project onto each factor and approximate
separately. In the other use the section given by $1\in T'(k)$.

Let $\nu:Q\to T\times T'$ be a surjection from a quasi-trivial
torus with torus kernel. One may take the norm from a splitting
field. For $n$ divisible by the exponent of $D_0$, put
\eqn{
          G=Q[n]\times_{T\times T'}D_0,\qquad
                    \mathcal M=[Z/G].
}
The map $G\to D_0$ is surjective, since over $\kb$ the
surjection $\nu$ splits. The action factors through $Q$, so
Theorem~\ref{th:action} gives the assertions on approximation.
For rational connectedness use Proposition~\ref{pr:rc-cover}.

Over $K$ the quotient of $W\times T'_K$ by $D_0$ is a torsor
under $(Q_0)_K$, hence trivial. Thus the coarse space has the
asserted birational type. Its generic gerbe has band
$(\ker\nu)[n]$. A neutralization over $K(Q_0)$ would give a
$G$-torsor and a point on the corresponding twist of
$W\times T'_K$ over that field. The twist is isomorphic to the
original variety since the action extends to $Q$ and $Q$ is
quasi-trivial. This would give a point of $W$ over a purely
transcendental extension of $K$, hence over $K$ since $K$
is infinite.
}

\subsubsection{Quotients of conic bundles}

Let $L=k(\sqrt d)$ be a quadratic field extension and let $F$ be a
separable binary form of degree $2s>0$. Take the smooth conic bundle
\eqn{
 X_d:\quad U^2-dV^2=F W^2
        \quad\text{in }\PP_{\PP^1}(\cO(s)^{\oplus2}\oplus\cO)
}
with the convention of lines. Write $\pi:X_d\to\PP^1$ for its
projection. Put $T=R^1_{L/k}\Gm$ and $Q=\Res_{L/k}\Gm$.
On $W\ne0$ over the affine line write $w=(U+\sqrt d V)/W$
and $f=F(t,1)$. The action of $T$ by multiplication on $w$
extends over $X_d$. For even $n\ge2$ put
\eq{\label{eq:norm-stack}
       A_n=\Res_{L/k}\mu_n,\qquad
       \mathcal X_{d,n}=[X_d/A_n],
       \qquad a\cdot w=(a/\bar a)w,
}
where $\bar a$ denotes quadratic conjugation. The action
extends to $Q$. Write $a_n:\mathcal X_{d,n}\to BA_n$ for
the classifying morphism.

\prop{\label{pr:norm-stack}
The coarse space of $\mathcal X_{d,n}$ is $k$-rational.
The stabilizer is $\mu_n$ except on the two geometric sections
at infinity and at the nodes of the singular fibres, where the
geometric stabilizer is $\mu_n^2$. Over the function field of
the coarse space the generic $\mu_n$-gerbe has Brauer class
\eqn{
                              (d,f).
}
It is nonneutral if the residue field of some zero of $F$ does
not contain $L$.
}
\pf{
The kernel of $A_n\to T[n]$ is the diagonal $\mu_n$. In split
coordinates $w_1,w_2$ the effective action has weights $1,-1$,
giving the stabilizers in the statement. On the generic conic
the invariant $w^n/f^{n/2}$ identifies the quotient of the open
norm torsor by $T[n]$ with $T_{k(t)}$. The torus $T$ is rational
by parametrization of a conic with a point.

Over the generic point of this quotient we have the gerbe of
liftings of the $T[n]$-torsor to $A_n$. Use the diagram
\eqn{
 \xymatrix{
  1\ar[r]&\mu_n\ar[r]\ar[d]&A_n\ar[r]\ar[d]&T[n]\ar[r]\ar[d]&1\\
  1\ar[r]&\Gm\ar[r]&Q\ar[r]^-{a\mapsto a/\bar a}&T\ar[r]&1 .
 }
}
The induced $T$-torsor is the norm torsor $N(w)=f$, by
multiplication. Its boundary for the lower sequence is $(d,f)$.
Indeed in the split coordinates start with $(f,1)$ on the
torsor. The cocycle of quadratic conjugation has value
$(f^{-1},f)$, with lift $(f^{-1},1)$ to $Q$. Multiplication
by its conjugate gives the diagonal $f^{-1}$, which represents
the same cyclic algebra as $f$. Kummer theory over the function
field identifies the class of the gerbe with its Brauer class.
The residue of $(d,f)$ at a simple zero is the class of $d$
in the residue field modulo squares. A nonzero residue stays
nonzero on adjoining a free variable. For a zero at infinity
one uses that the degree of $F$ is even.
}

\cor{\label{cor:norm-stack}
For every $d$ and every even $n\ge2$ we have
\eqn{
 \mathcal X_{d,n}(\Ak)^{\EB}=\mathcal X_{d,n}(\Ak)^{\Br},\qquad
 \rescl{\mathcal X_{d,n}(k)}=\mathcal X_{d,n}(\Ak)^{\EB}
       \quad\Longleftrightarrow\quad\mathrm{CT}(X_d/k).
}
If every zero $m$ of $F$ with $d\notin k(m)^{*2}$ is
$k$-rational, $\mathcal X_{d,n}$ satisfies arithmetic purity.
In particular this holds for every quadratic extension when
$F$ splits over $k$, with no bound on $\deg F$.
For a fixed separable binary sextic $F$, outside $o(M)$
quadratic extensions of relative discriminant norm at most $M$,
$\mathcal X_{d,n}$ satisfies arithmetic purity simultaneously
for all even $n$. The same conclusion holds over $\Q$ for
\eqn{
               d=-1,\qquad f=\pm(t^3-2)(t^3-3).
}
For either sign in the displayed equation the only condition
on an adelic point is that its image under $a_n$ be global.
}
\pf{
The first assertion is Theorem~\ref{th:action}. The nonsplit
fibres of $X_d$ are precisely those above the indicated
zeros, with component fields $k(m)(\sqrt d)$. When these
points are rational apply Theorem~\ref{th:fibration-components}{\rm(iv)}
to $X_d$ and then Theorem~\ref{th:action}. Indeed a smooth
conic satisfies arithmetic purity by the Hasse principle and
weak approximation. For the sextics we use the results for
the underlying conic bundles
in \cite[Theorems~1.4, 1.5 and~1.7]{lv26sextic}. More precisely
Theorems~1.4 and~1.7 there give the assertions on the proper
surface, and Theorem~1.5 gives arithmetic purity after any
finite closed set has been removed. For the two displayed
equations each twist satisfies weak approximation, so that
\eqref{eq:closure} gives the last assertion.
}

There is a noncommutative example over the same rational
coarse space. Take $n=2$ and $G=\mu_3\rtimes A_2$, where
$A_2\to T[2]=\mu_2$ acts by inversion. Let $G$ act through
$A_2$. The geometric group is $\mathfrak S_3\times C_2$.
The generic gerbe of $[X_d/G]$ maps to that of
$\mathcal X_{d,2}$, so it is again nonneutral under the
residue condition of Proposition~\ref{pr:norm-stack}.
Arithmetic purity holds in the same cases by
Theorem~\ref{th:action}. For the two displayed examples
the closure of the rational points is nonempty and nowhere
dense in the Brauer--Manin set by Theorem~\ref{th:nonabelian-quotient}.
Thus even in this family with rational coarse space the
finite descent condition is necessary.

\subsection{Finite gerbes over complete intersections}\label{sec:ci}
\label{sec:complete-intersections}

Let $d_1,\ldots,d_c\ge2$. We shall use the arithmetic purity
theorem of Zhang for smooth complete intersections
\cite[Theorem~6.4]{zha26ci}, both for the given multidegree
and for $(2d_1,\ldots,2d_c)$. The second application concerns
the gerbe of square roots of the hyperplane bundle.

\thm{\label{th:ci}
There is an effective $N(d_1,\ldots,d_c)$ with the following
property over every number field $k$. Let $\mathcal M$ be a
smooth proper geometrically integral Deligne--Mumford stack
over $k$. Suppose $\ol{\mathcal M}$ admits a connected
representable finite \'etale cover which is a finite gerbe
over a smooth complete intersection
\eqn{
             X_0\subset\PP^n_{\kb}\quad
             \text{of multidegree }(d_1,\ldots,d_c).
}
If $n\ge N(d_1,\ldots,d_c)$, then $\mathcal M$ is geometrically
rationally connected and satisfies arithmetic purity.
More precisely, for every open substack $\mathcal V$ with
complement of codimension at least two we have
\eq{\label{eq:ci-loc}
  \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
       =\bigcup_{p:\mathcal W\to\mathcal M}
                     p\big((p^{-1}\mathcal V)(\Ak)\big),
}
where $p$ runs through the forms of the geometric universal
cover. There is no bound on the degrees of the covers or the
orders of the stabilizers.
}

In particular we may take any finite gerbe over a smooth
complete intersection of sufficiently large dimension and
then take a quotient by any action of a finite \'etale group.
The gerbe need not be neutral or have commutative band.

\subsubsection{The geometric universal cover}

For a line bundle $L$ on a stack $\mathcal Y$ write
$\sqrt[m]{L/\mathcal Y}$ for the gerbe of its $m$th roots.
We use the convention of Example~\ref{eg:rc-gerbe}.

\lemm{\label{lem:ci-cover}
In Theorem~\ref{th:ci} suppose only that $n-c\ge3$ and
$n\ge\sum_i d_i$. Then $\mathcal M$ is geometrically rationally
connected. For each $p$ in~\eqref{eq:ci-loc} with
$\mathcal W(\Ak)\ne\varnothing$ there are a smooth complete
intersection $X\subset\PP^n_k$ of the same multidegree and
an integer $m\ge1$ such that
\eqn{
                    \mathcal W\simeq\sqrt[m]{\cO_X(1)/X}.
}
The integer $m$ divides the exponent of the geometric group
of the given gerbe.
}

\pf{
By adjunction $X_0$ is Fano. It is rationally connected by
\cite[Theorem~0.1]{kmm92} and simply connected by
\cite[Corollary~4.18]{debarre01}. Apply
Lemma~\ref{lem:rc-steps} and Proposition~\ref{pr:rc-cover}
for rational connectedness of $\ol{\mathcal M}$.

Write $\mathcal G\to X_0$ for the given gerbe. The geometric
universal cover $\ol{\mathcal W}$ of $\ol{\mathcal M}$ factors
through a connected finite \'etale cover of $\mathcal G$.
On an \'etale cover $V\to X_0$ trivializing the gerbe
and the finite set over its chosen object the maps have the form
\eqn{
           [F/G]\times V\longrightarrow BG\times V\longrightarrow V,
}
where on each component $G$ is a finite group and $F$ a finite
$G$-set. The orbit sets $F/G$ descend to
a connected finite \'etale cover of $X_0$, hence to $X_0$ itself.
Thus $F$ is transitive and $[F/G]\simeq BG_f$ for $f\in F$.
In particular $\ol{\mathcal W}\to X_0$ is a gerbe and its
geometric stabilizer is a subgroup of $G$.

Let $X$ be the coarse space of $\mathcal W$. The preceding
description gives $\bar X\simeq X_0$ and
$\mathcal W\to X$ is a gerbe. Its inertia is finite \'etale
over $\mathcal W$, hence is pulled back from a finite
$k$-group $A$ by geometric simple connectedness of
$\mathcal W$. Since the action of a stabilizer on its own
inertia is conjugation, $A$ is commutative. The identification
of the inertia with the pull-back of $A$ bands the gerbe,
and we write $\alpha\in H^2(X,A)$ for its class.

We recall that for $l>0$
\eqn{
 H^1(X_0,\mu_l)=0,\qquad
 H^2(X_0,\mu_l)=(\Z/l)\,c_1(\cO_{X_0}(1)).
}
Indeed the complement of $X_0$ in projective space is covered
by $c$ affine opens with affine intersections. By affine
vanishing \cite[0F0V]{sp} its cohomology with finite constant coefficients
vanishes above $n+c-1$, by the spectral sequence of the cover.
Poincar\'e duality gives vanishing with compact supports below
$n-c+1$, so restriction from projective space is an isomorphism
in degrees one and two. In particular $\Pic X_0$ is torsion
free.

Since $\omega_{X_0}^{-1}=\cO_{X_0}(n+1-\sum_i d_i)$
and $n+1-\sum_i d_i>0$, the class of $\cO_{X_0}(1)$ is
Galois invariant. Its obstruction to descent belongs to
\eqn{
 \ker\bigl(\Br k\longrightarrow\Br X\bigr)=0
}
by Brauer--Hasse--Noether, since $\mathcal W(\Ak)\ne\varnothing$
implies $X(\Ak)\ne\varnothing$. Its descent $L$ embeds $X$
in $\PP^n_k$ by the complete linear system, since the same holds
geometrically by the Koszul resolution. The degrees of minimal
homogeneous generators of the ideal can be read after base
change by taking the quotient by the irrelevant ideal times
the ideal. Thus this is a complete intersection over $k$ of
the prescribed multidegree.

Take $l$ divisible by the exponent of $A$. The isomorphism
\eqn{
 \Hom_{\kb}(\mu_l,A)\longrightarrow H^2(\bar X,A),
              \qquad h\longmapsto h_*c_1(L\bmod l)
}
is Galois equivariant, as follows by decomposing $A_{\kb}$
into cyclic groups for the isomorphism and using functoriality
for equivariance. Let $h$ correspond to $\bar\alpha$.
It is defined over $k$ and is surjective. Otherwise the
push-out of the geometric gerbe by $A\to A/\im h$ would
be neutral, giving a torsor on $\ol{\mathcal W}$
under the nontrivial quotient whose map on stabilizers is
surjective. This contradicts simple connectedness.
Consequently $A\simeq\mu_m$ with $h$ given by the
$(l/m)$th power, and $\bar\alpha=c_1(L\bmod m)$. In
particular $m$ divides the exponent of $G$.

Since $H^1(\bar X,\mu_m)=0$, Hochschild--Serre gives
\eqn{
 0\longrightarrow H^2(k,\mu_m)\longrightarrow H^2(X,\mu_m)
      \longrightarrow H^2(\bar X,\mu_m).
}
Thus $\alpha-c_1(L\bmod m)$ comes from a class
$\beta\in H^2(k,\mu_m)=(\Br k)[m]$. For each $v$ choose
$w_v\in\mathcal W(k_v)$ with image $x_v\in X(k_v)$.
Then $x_v^*\alpha=0$ by the choice of $w_v$ and
$x_v^*c_1(L\bmod m)=0$ since $\Pic k_v=0$.
Hence $\beta=0$ by Brauer--Hasse--Noether, as required.
}

\subsubsection{Lifting by rational curves}

\prop{\label{pr:root-curve}
Let $\mathcal B$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$, let $L$ be a
line bundle on it and put $q:\mathcal R=\sqrt[m]{L/\mathcal B}
\to\mathcal B$. Suppose $\mathcal B(\Ak)^{\EB}$ is contained in the
restricted closure of a set of rational objects $b$ for which
there exists a morphism
\eqn{
        j:\PP^1_k\longrightarrow\mathcal B,\qquad
        j(0)\simeq b,\qquad (\deg j^*L,m)=1.
}
Then
\eqn{
         \rescl{\mathcal R(k)}=\mathcal R(\Ak)^{\EB}
                                  =q^{-1}\bigl(\mathcal B(\Ak)^{\EB}\bigr).
}
}

\pf{
By functoriality and~\eqref{eq:res-in-D} it suffices to show
that every neighbourhood of $r\in q^{-1}(\mathcal B(\Ak)^{\EB})$
meets $\mathcal R(k)$. We may take the neighbourhood to be
\eqn{
 \Omega=\prod_{v\in S}\Omega_v
          \times\prod_{v\notin S}\mathfrak R(\cO_v),
}
where $S$ contains the infinite places and $\mathfrak R$ is
the root gerbe of a model of $(\mathcal B,L)$ over $\cO_{k,S}$.
Each $q(\Omega_v)$ is open. Indeed on a chart through a given
local object of $\mathcal B$ as in Lemma~\ref{lem:finite-closed}
we may trivialize $L$, and $q$ becomes the projection from
the product with $B\mu_m$.

By hypothesis we may take $b,j$ as in the statement with
$b\in q(\Omega_v)$ for $v\in S$ and $b$ integral elsewhere.
We claim that $(j^*\mathcal R)(\Ak)$ meets the inverse image
of $\Omega$ already over $0$. Choose a root of $L_b$ over $k$.
It is integral over the given integral extensions of $b$ at
almost all places. At the remaining places outside $S$ we may
choose a root over $\cO_v$ since $\Pic\cO_v=0$, and at $S$
we have the prescribed lifts by the choice of $b$.
These roots, together with $j(0)\simeq b$, give the required
ad\`ele on $j^*\mathcal R$.

Write $j^*L\simeq\cO(e)$. The morphism
\eqn{
       \sqrt[m]{\cO(1)/\PP^1}
          \longrightarrow\sqrt[m]{\cO(e)/\PP^1}
}
given by the $e$th tensor power is an equivalence, since it
induces an isomorphism on the bands. The source is
$\mathcal P(m,m)$. By Lemma~\ref{lem:weighted-density}
a rational point of $j^*\mathcal R$ maps into $\Omega$.
}

\cor{\label{cor:root-action}
Let $\mathcal X_{d,n}$ be as in~\eqref{eq:norm-stack} and
suppose $X_d$ satisfies arithmetic purity. If $m$ is odd, then
the gerbe of $m$th roots of the relative anticanonical bundle
of $\mathcal X_{d,n}$ over $\PP^1$ satisfies arithmetic purity.
On every open as in~\eqref{eq:ap} the closure equals the
inverse image of $\mathcal X_{d,n}(\Ak)^{\Br}$.
}
\pf{
Every open of the gerbe is pulled back from the base. Write
$\mathcal V$ for the corresponding open of $\mathcal X_{d,n}$.
In applying arithmetic purity on the base we may require that
the rational object lie above a smooth fibre missing the deleted
set. Indeed only finitely many fibres are excluded. By
Theorem~\ref{th:gerbe-descent} an ad\`ele in $\mathcal V(\Ak)^{\EB}$
lifts to one on a twist of the open of $X_d$. On this twist
one can move at one place off the excluded fibres preserving
orthogonality, by local constancy, purity and finiteness of the
Brauer group modulo constants. Here each twist is isomorphic
to $X_d$ over $\PP^1$ and the open is geometrically simply
connected. Apply arithmetic purity on the twist.

The rational object obtained lifts to the indicated smooth
conic in its twist, which is a projective line. The relative
anticanonical bundle has degree two there. Apply
Proposition~\ref{pr:root-curve}, Proposition~\ref{pr:open-purity}
and Corollary~\ref{cor:norm-stack}.
}

\subsubsection{Endomorphisms of projective space}

Here density refers to the whole restricted product
over all places.

\prop{\label{pr:power-pullback}
Let $n\ge1$, let $X\subset\PP^n_k$ be smooth and geometrically
integral, $U\subset X$ a dense open and $e\ge2$. Suppose $U(k)$ is dense
in $U(\Ak)$. For every finite endomorphism $g$ of $\PP^n_k$
of degree $e$ on the hyperplane class put $Y=g^{-1}X$.
Suppose that whenever $Y$ is smooth and $g^{-1}U$ has a
$k$-point, $(g^{-1}U)(k)$ is dense in $(g^{-1}U)(\Ak)$.
Then for $\mathcal R_e=\sqrt[e]{\cO_X(1)/X}$ the rational points
of $\mathcal R_e|_U$ are dense in its adelic points.
}

\pf{
An object over a field is represented by a nonzero vector
in the affine cone, up to multiplication by $e$th powers.
Indeed choose a basis of the root line and use the coordinate
sections of its $e$th power. The same description holds over
a valuation ring with primitive vectors and $e$th powers of
units.

Take local conditions at a finite set $S$ and integrality
elsewhere, with a given adelic solution. Enlarge $S$ to
contain the infinite places and the places of bad reduction
of the data, using the natural root gerbe model elsewhere.
Enlarge it further so that $\cO_{k,S}$ is a principal ideal
domain. At the new places keep the original integrality
conditions. By the hypothesis on $U$ there is a point $x\in U(k)$
integral on $U$ outside $S$. Choose homogeneous coordinates
$c$ for $x$ primitive over $\cO_{k,S}$.

Write $p_0,p_1$ for the first two coordinate points of
$\PP^n$, with standard vectors $v_0,v_1$. We choose a tuple
$g=(g_0,\ldots,g_n)$ of degree $e$ forms subject to
\eq{\label{eq:fixed-value}
                             g(v_1)=c .
}
A general tuple defines a finite endomorphism and $Y$ is
smooth. Indeed away from $p_1$ the values at any point can
still be varied arbitrarily. The incidence of base points
has codimension $n+1$ over a fixed point, and for nonzero
values the universal evaluation map to $\PP^n$ is smooth.
Apply generic smoothness to its inverse image of $X$.
At $p_1$ the first derivatives in affine coordinates are
arbitrary. Finiteness follows from ampleness of $\cO(e)$.

At $v\in S$ prescribe a local tuple satisfying~\eqref{eq:fixed-value}
whose value at $v_0$ represents the given object and whose
projective differential at $p_0$ is invertible. These conditions
on the value and first derivatives are compatible with
\eqref{eq:fixed-value} since $e\ge2$. For every sufficiently
close tuple the local inverse function theorem gives a point
near $p_0$ mapping to the same projective point of $U$,
with its vector of values in the prescribed neighbourhood.
By weak approximation in the affine space of coefficients,
choose one $k$-tuple in the above dense open satisfying all
these conditions.

The forms give a morphism
\eqn{
                    g^{-1}U\longrightarrow\mathcal R_e|_U
}
by the root $\cO(1)$ on the source. At $S$ take the local
points just obtained. At every other place take $p_1$.
This gives an ad\`ele on $g^{-1}U$ since $p_1$ is a rational
point there. Its image is integral outside $S$ by
\eqref{eq:fixed-value}, including at places where the forms
fail to define an endomorphism on reduction. The required
approximation now follows from the hypothesis on $g^{-1}U$
and continuity.
}

\subsubsection{Proof for complete intersections}

\pf{[Proof of Theorem~\ref{th:ci}]
For the empty multidegree put $N(\varnothing)=3$. By
Lemmas~\ref{lem:open-univ} and~\ref{lem:ci-cover} it suffices
in this case to treat $\sqrt[m]{\cO_{\PP^n}(1)/\PP^n}$,
with density in the whole adelic set on each open as in
\eqref{eq:ap}. This follows from Theorem~\ref{th:positive}
for the scalar action of weight $m$, since $H^1(k,\Gm)=0$.

Suppose $c\ge1$.
Choose $N$ at least $\max(c+3,\sum_i d_i)$ and large enough
for \cite[Theorem~6.4]{zha26ci} for both multidegrees
$(d_i)$ and $(2d_i)$. In both bounds replace the local
solubility constant by the uniform bound of
\cite[Theorem~6.2]{zha26ci}. In particular the resulting
bound is effective and independent of $k$.

By Lemmas~\ref{lem:open-univ} and~\ref{lem:ci-cover} it
suffices to prove density in the whole adelic set for
\eqn{
                 \mathcal R_m|_U,\qquad
       \mathcal R_m=\sqrt[m]{\cO_X(1)/X},
}
for every $m$ and every $U\subset X$ with complement of
codimension at least two. Indeed every open of a gerbe
comes from the base, with the same codimension for the
complement. A twist with no adelic point makes no contribution.

For $m=1$ this is \cite[Theorem~6.4]{zha26ci}. For $m=2$
apply Proposition~\ref{pr:power-pullback}. A smooth inverse
image under a finite endomorphism defined by quadrics is
a smooth complete intersection of multidegree $(2d_i)$
in the same projective space, and the complement of the
inverse image of $U$ still has codimension at least two.
Thus Zhang's theorem applies to this inverse image as well.

We recall the argument of Zhang
\cite[proof of Theorem~6.4, (AP2)--(AP6)]{zha26ci}.
Let $T$ consist of the real places, or of one auxiliary place
if $k$ is totally imaginary. We claim that, subject to dense
open conditions at $T$, each $x\in U(k)$ lies on a smooth
$k$-conic contained in $U$.

Indeed, if $U=X$ we may first remove a closed subset of
codimension two. Let $V\subset U^2$ be the intersection
of the dense opens in (AP2) and (AP6). In (AP4) intersect
the local opens for $x$ with the local points of the first
projection of $V$. For such an $x$ we have a dense open
\eqn{
              V_x=\{x'\in U:(x,x')\in V\}\subset U .
}
Thus $V_x(k_v)$ meets
the nonempty open for the second point in (AP4) at each
$v\in T$. By weak approximation on $X$ take $x'\in V_x(k)$
in these opens. By (AP3)--(AP5) the space of conics through
$x,x'$ has Zariski dense $k$-points. By (AP6) its open of
$1$-free smooth conics contained in $U$ is nonempty.
This proves the claim.

Let $M$ be the tautological root line on $\mathcal R_2$.
Given an ad\`ele of $\mathcal R_2|_U$, we may approximate
by rational objects $b$ whose images satisfy these extra
conditions, since the map on local points is open. Let
$c:\PP^1_k\to U$ parametrize the resulting conic with
$c(0)$ the image of $b$. Since the hyperplane bundle has
degree two on the conic, we may choose an isomorphism
\eqn{
 \cO(1)^{\otimes2}\simeq\cO(2)\xrightarrow{\ \sim\ }c^*\cO_X(1).
}
Multiplying by a constant we may suppose that the
corresponding lift $\tilde c:\PP^1_k\to\mathcal R_2|_U$
satisfies $\tilde c(0)=b$. Then $\tilde c^*M$ has degree
one. By
Proposition~\ref{pr:root-curve} the rational points are dense
on
\eqn{
    \sqrt[m]{M/\mathcal R_2}\big|_U
                             \simeq\mathcal R_{2m}|_U .
}
Finally squaring a root gives a surjection from the adelic
points of $\mathcal R_{2m}|_U$ to those of $\mathcal R_m|_U$.
In the description of Proposition~\ref{pr:power-pullback}
this map sends a vector modulo $(k_v^\times)^{2m}$ to the
same vector modulo $(k_v^\times)^m$. At every good finite
place the same holds for primitive vectors over $\cO_v$.
Thus the surjection on local points respects integrality,
and density for $\mathcal R_{2m}|_U$ implies density for
$\mathcal R_m|_U$.
}

\subsubsection{Cubic hypersurfaces}

We first give a direct argument using curves of degree
three and curves of degree a power of two. For the result
without the conditions on the exponent and the lines see
Theorem~\ref{th:cubic-third} and Lemma~\ref{lem:cubic-pointed}.

\thm{\label{th:cubic-gerbes}
Let $X$ be a smooth cubic hypersurface of dimension $a$ over
a number field $k$ and let $\mathcal M\to X$ be a finite
gerbe whose geometric group has exponent $b$. Then
\eqref{eq:ci-loc} holds in each of the following cases.
\enmt{[(i)]
\item $k$ is totally imaginary, $a\ge10$, and either $3\nmid b$
or $X$ contains a line over a tower of quadratic extensions of $k$.
\item $k$ is totally imaginary and $a\ge20$.
\item $a\ge15$, $b$ is odd, and we have $3\nmid b$ or
$a\ge20$ or $X$ contains a line over a
tower of quadratic extensions of $k$.
}
We allow the tower of length zero. In the cases independent
of the existence of a line it is enough to have the
geometric finite \'etale cover in Theorem~\ref{th:ci} with the
indicated cubic as base and $b$ the exponent of the geometric
group of the gerbe on the cover.
}

\pf{
By Lemma~\ref{lem:ci-cover} it suffices to treat the gerbes
$\mathcal R_m$ of roots of the hyperplane bundle, $m\mid b$.
For a gerbe over $X$ the coarse space in that lemma is $X$
itself. In the last assertion we use the argument for every
resulting $k$-form of the embedded hypersurface.

We may assume $X(\Ak)\ne\varnothing$, since otherwise none
of the gerbes over $X$ has an adelic point. Then $X$ satisfies
weak approximation by
\cite[Theorem~1.3]{tianzhang18} in (i) and (ii) and by
\cite[Corollary~1]{skinner97} in (iii). We use
\cite[Theorem~5.10]{zha26dp} to pass to every open $U=X\setminus E$
with $\codim_X E\ge2$. The geometric Picard
group is generated by the hyperplane class and the geometric
Brauer group vanishes, by the cohomology calculation of
Lemma~\ref{lem:ci-cover} and Kummer theory. Hence by purity
and Hochschild--Serre, and the arithmetic purity just recalled,
\eqn{
       \Br U=\Br_0 U,\qquad \rescl{U(k)}=U(\Ak).
}
By perturbing at one place we may require the rational
point to belong to any given dense open.

We use the tangent section over $k$ as in
\cite[Lemmas~5.1 and~5.2]{tianzhang18}. We need to prescribe
the degree of the curve and to avoid $E$. For general $x\in U(k)$ the tangent
section has a unique singular point, an ordinary double point
at $x$. Indeed the Gauss map $\gamma$ is finite since
\eqn{
                       \gamma^*\cO(1)=\cO_X(2).
} Its differential has full
rank at a general point, giving a nondegenerate second fundamental
form. Above a general tangent hyperplane the tangent space to
the dual hypersurface recovers the point of tangency, by
differentiating the incidence relation. Also $\dim(E\cap T_xX)
\le a-3$. No point belongs to every tangent hyperplane, since
otherwise its polar quadric would vanish on $X$, making the
cubic a cone.

Write the equation of the tangent section in its hyperplane
as
\eqn{
            z Q(u)+C(u)=0,\qquad x=[1:0],
                  \qquad [u]\in\PP^{a-1},
}
where $Q$ is nondegenerate quadratic and $C$ is cubic. The
scheme $Q=C=0$ is a smooth complete intersection. In fact a
dependence between the gradients at a common zero would give
another singular point of the section.

Suppose for the moment that $k$ is totally imaginary.
The inverse projection
\eqn{
            [u]\longmapsto[-C(u):Q(u)u]
}
is defined off this complete intersection. On $Q\ne0$ it is
an open immersion and on $Q=0$, $C\ne0$, it takes the value $x$.
There is a rational point $u_0$ of this last open of the
quadric, by Hasse--Minkowski since $k$ is totally imaginary and
$a\ge5$. The union of the base locus and the closure of the
inverse image of $E$ has dimension at most $a-3$ and misses
$u_0$. A general line through $u_0$ avoids it. Taking
$u_0$ as the origin on this line gives
\eqn{
          c:\PP^1_k\longrightarrow U,\qquad c(0)=x,\qquad
                        c^*\cO_X(1)\simeq\cO(3).
}

To obtain curves of degree a power of two, we apply
Koll\'ar's quadratic descent by third intersection
\cite[\S9.1]{kol07curves}. For the degree calculation we need
a general pair to avoid the indeterminacy locus on the
whole line at each step.

In the cases where $3\mid m$, $X$ has a line
over a tower $l/k$ of quadratic extensions. If such a line
is not given, we have $a\ge20$. For a general
$k$-point take $Q,C$ as above and split $Q$ by adjoining
square roots. Over the resulting field there is a totally
isotropic vector subspace of dimension ten. On a general
such subspace $C=0$ is a smooth cubic.

Indeed vary the subspace by the special orthogonal group. After base change
to $\kb$ the evaluation on the projective quadric is smooth
by transitivity. Apply generic smoothness to the inverse
image of $Q=C=0$, using that the restriction of a cubic
in ten variables has a geometric zero. The group has
Zariski dense rational points by the Cayley parametrization.
By \cite[Theorem~1.1]{bv14cubic} the resulting smooth cubic
in ten variables has an $l$-point. This gives a line on
$X_l$ through our point.

A general plane through this line meets $X_l$ in the line
and a smooth residual conic. Indeed over the open of planes
not contained in $X_l$ the fibres of projection from the
line on its blow-up are the residual conics, by dividing
out the equation of the line. Apply generic smoothness.
Over $l(X)$ the conic through the generic point has a point,
hence a parametrization. Spreading out and varying the
parametrization gives a family
\eqn{
        \PP^1_l\times W\longrightarrow X_l,\qquad
                  W\subset X_l\times\PGL_2\ \text{open},
}
of curves of degree two. Evaluation at each geometric
point of the line is dominant.

Let $\Phi$ be the polarized cubic form. The rational map
of third intersection on $X^2$ is given by
\eqn{
 (p,q)\longmapsto
         \Phi(p,p,q)q-\Phi(p,q,q)p .
}
For fixed $p$ it gives a birational involution $\iota_p$,
since projection from a smooth point is generically of
degree two. Its base locus consists of $p$ and the lines
on $X$ through $p$. For general $p$ it has codimension two
by the tangent calculation. Thus the base locus in $X^2$
has codimension at least two, since every fibre is proper
in $X$.

At one quadratic step pass to the Weil restriction of the
parameter space and compose the two conjugate maps with
third intersection. For any fixed geometric parameter on
$\PP^1$ the inverse image of the base locus has codimension
at least two. In fact a divisor dominating both factors of
the parameter space meets the product of the smooth loci
of the two evaluations, which are dense by generic smoothness.
A divisor not dominating one factor is the product of a
divisor there with the other factor, and cannot lie in this
inverse image since every fibre of the base locus is proper.

Allowing the parameter on the line to vary adds one dimension.
Thus over a dense open the map is defined on the whole
line. It descends since the formula is symmetric up to
sign. If the two maps have degree $d$ and the resulting
map is $c'$, then by bidegree $(2,2)$
\eqn{
           (c')^*\cO_X(1)\simeq
           \cO_{\PP^1}(2d)\otimes\cO_{\PP^1}(2d)
           \simeq\cO_{\PP^1}(4d).
}
Evaluation at each parameter remains dominant.

Iterating gives a family over an open of $\Res_{l/k}W$.
Its rational points are Zariski dense, by weak approximation
on $X_l$ and $\PGL_2$ at the places over any
one place of $k$. Take a member $c$ over $k$ with $c(0)$
general, in particular outside $E$.

For general $z$ the curve $\iota_z\circ c$ is defined
everywhere and misses $E$. Indeed for general $t$ put
$p=c(t)$. The bad $z$ lie in a set of codimension at least
two. This is so for the base locus of $\iota_p$, and for
the inverse image of $E$ use that $\iota_p$ is an isomorphism
off the tangent section and contracts the latter, where
defined, to $p\notin E$. For each of the finitely many
exceptional $t$ the bad set is still proper by birationality.
This proves the assertion by dimension. Since
$\iota_{c(0)}$ is birational, for general $x\in U(k)$ we
may take $z=\iota_{c(0)}(x)$ in this open. Then
\eqn{
            \iota_z(c(0))=\iota_{c(0)}(z)=x,\qquad
            \deg(\iota_z\circ c)^*\cO_X(1)=2\deg c,
}
the second equality following from the absence of common
zeros in the quadratic formula for $\iota_z$.

For odd $m$ divisible by three apply
Proposition~\ref{pr:root-curve} with these curves.
When $3\nmid m$ and $k$ is totally imaginary use the
degree-three curves. When $3\nmid m$ in (iii) we can use
curves of degree six. Indeed, in the tangent construction
take a general line in $\PP^{a-1}$, without requiring a
point on $Q=0$. It misses $Q=C=0$ and gives a curve $c$
of degree three. We may take $c(0)$ general in $X$.
Indeed over the open of ordinary tangent sections consider
the incidence variety
\eqn{
     I=\{(x,p):p\in X\cap T_xX\},\qquad \dim I=2a-1 .
}
On $Q\ne0$ it is parametrized by the directions $[u]$
above. The second projection is dominant since for fixed
$p$ the condition $p\in T_xX$ cuts out a proper polar
section of dimension $a-1$ on $X$.
The parameters over $k$ are dense by weak approximation on
$X$ and the rationality of the space of lines with a marked
point. The same argument with $\iota_z\circ c$ now gives
curves of degree six in $U$ through general $x\in U(k)$.
Apply Proposition~\ref{pr:root-curve} since $(6,m)=1$.

In the remaining case write $m=3^s h$
with $(3,h)=1$. First take the root of order $3^s$, using
curves of degree a power of two. Let $c$ be the curve of
degree three through a general point and precompose with
a self-map $u$ of the line of degree $3^s$ fixing $0$.
Since $\deg (c u)^*\cO_X(1)=3^{s+1}$, we obtain a lift
\eqn{
 \xymatrix{
   &\mathcal R_{3^s}\ar[d]\\
   \PP^1\ar[r]_{c u}\ar[ur]&X .
 }
}
We may prescribe any rational lift of the given point by
choosing the isomorphism of the root at $0$ as in the proof
of Theorem~\ref{th:ci}. The tautological line has degree
three on the lifted curve. The remaining root has order $h$,
so the same proposition
applies again. This proves~\eqref{eq:ci-loc}.
}

\subsection{Arbitrary finite gerbes and products}\label{sec:gerbe-products}

\subsubsection{Reduction to roots of universal torsors}
\label{sec:universal-torsors}

Let $\mathcal Y$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. Suppose that
$\ol{\mathcal Y}$ is simply connected and that
$\Pic\ol{\mathcal Y}$ is a lattice. Let $T$ be the torus with character
group $\widehat T=\Pic\ol{\mathcal Y}$. The type of a $T$-torsor
$Z\to\mathcal Y$ is the map $\widehat T\to\Pic\ol{\mathcal Y}$
which sends a character $\chi$ to the class of the $\Gm$-torsor
obtained by pushing out $\bar Z$ by $\chi$. We call $Z$ universal
if this map is the identity.
For an integer $m>0$ put
\eqn{
                  \mathcal R_m(Z)=[Z/T],
           \qquad z\cdot t=zt^m .
}
It is a gerbe over $\mathcal Y$ banded by $T[m]$. We include
all universal torsors in this notation. They need not exist
over $k$.

\thm{\label{th:all-finite-gerbes}
Let $\mathcal Y$ be as above and assume $\Br\ol{\mathcal Y}=0$.
The following statements
are equivalent.
\enmt{[(i)]
\item Every finite gerbe over $\mathcal Y$ satisfies arithmetic purity.
\item For every universal torsor $Z$ and every $m>0$ the stack
$\mathcal R_m(Z)$ satisfies arithmetic purity.
}
The equivalence also holds for the equality in
Conjecture~\ref{conj:stackct} in place of arithmetic purity.
More precisely, to treat a finite
gerbe whose geometric group has exponent dividing $m$, it
suffices to assume $\Br\ol{\mathcal Y}[m]=0$ and (ii)
for this $m$.
}

\pf{
Only the sufficiency assertion needs proof. Let
$\mathcal H\to\mathcal Y$ be such a gerbe. Its geometric
fundamental group is finite. Indeed, for every connected
finite \'etale cover of $\ol{\mathcal H}$ the orbit sets on
the fibres descend to a connected finite \'etale cover of
$\ol{\mathcal Y}$ as in Lemma~\ref{lem:ci-cover}. Thus the
geometric group of the gerbe acts transitively and bounds
the degree of the cover by its order. Take a
form $\mathcal W\to\mathcal H$ of the geometric universal
cover. As in Lemma~\ref{lem:ci-cover},
$\mathcal W\to\mathcal Y$ is a gerbe banded by a finite
commutative $k$-group $A$ killed by $m$.

Over $\kb$ the weight sequence for the gerbe gives
\eq{\label{eq:central-weight}
 0\longrightarrow\Pic\ol{\mathcal Y}
  \longrightarrow\Pic\ol{\mathcal W}
  \longrightarrow\widehat A\longrightarrow0 .
}
Indeed the obstruction to a line bundle of a given weight
is the push-out of the gerbe by the corresponding character.
It lies in $\Br\ol{\mathcal Y}[m]$. A trivialization of
the push-out gives a line bundle of this weight, and bundles
of weight zero descend. Since $\Br\ol{\mathcal Y}[m]=0$,
every weight occurs. Thus $\Pic\ol{\mathcal W}$ is finitely
generated, and it is torsion free by Kummer and geometric
simple connectedness. Dualizing~\eqref{eq:central-weight} gives
\eqn{
                   1\to A\longrightarrow P
                     \xrightarrow{\rho}T\to1
}
with $\widehat P=\Pic\ol{\mathcal W}$.

Let $\mathcal W^\circ$ be the inverse image of an open of
$\mathcal H$ as in~\eqref{eq:ap}. By purity,
$\ol{\mathcal W^\circ}$ is simply connected. Hence
\eqn{
         \mathcal W^\circ(\Ak)^{\Br}=\mathcal W^\circ(\Ak)^{\EB}.
}
Given $w$ in this set, we construct a universal $P$-torsor
$Z\to\mathcal W$ such that $w$ lifts to $Z^\circ(\Ak)^{\EB}$,
where $Z^\circ$ is the inverse image of $\mathcal W^\circ$.
Over a finite Galois extension splitting $P$ and defining a
geometric Picard basis, take the product of the corresponding
frame bundles. Each Galois transport has the same type, so
over $\kb$ it admits an equivariant isomorphism with this
torsor since the torus is split.

Enlarge the extension to a finite Galois extension over
which these finitely many isomorphisms are defined. For an element of the enlarged
Galois group use the isomorphism attached to its restriction
to the first field. The defects in~\eqref{eq:constant-defect}
are constant, as every morphism from the proper geometrically
integral $\mathcal W$ to a torus is constant after any field
extension. Apply Proposition~\ref{pr:geometric-torsor} on
$\mathcal W$ and Theorem~\ref{th:gerbe-descent} to the
restriction of the resulting morphism to $\mathcal W^\circ$.
The twist supplied by that theorem is defined on the whole
of $\mathcal W$ and still has the given type.

The composite $Z\to\mathcal Y$ is a universal $T$-torsor.
Indeed the action of the relative inertia $A$ on $Z$ is
the inclusion $A\hookrightarrow P$ by the weight sequence.
Locally on $\mathcal Y$ the total space is therefore
$P/A$, after trivializing the gerbe and the torsor above
its chosen object. The type is the identity by
\eqref{eq:central-weight}. Multiplication by $m$ on $P$
descends to $j:T\to P$, with $\rho j=[m]_T$. We obtain
\eqn{
     Z^\circ\longrightarrow\mathcal R_m(Z)^\circ
           \longrightarrow [Z^\circ/P]=\mathcal W^\circ.
}
Indeed the identity on $Z^\circ$ induces the second morphism
since $z\cdot j(t)=z\cdot(\rho j)(t)=zt^m$, where the first
action is that of $P$ and the second that of $T$.
Here the opens are
pulled back from $\mathcal Y$, since a gerbe induces a
homeomorphism on underlying spaces. The image of our lift
in the middle stack belongs to its \'etale Brauer--Manin
set by functoriality. Apply (ii) and project to
$\mathcal W^\circ$, then to $\mathcal H$. This is enough
by Lemma~\ref{lem:open-univ}. The same proof for the
whole stacks gives the assertion about the conjecture.
}

\subsubsection{Weil restrictions of complete intersections}

In the following lemma the closed subset $E$ of $\Res_{l/k} X$
need not be the Weil restriction of a closed subset of $X$.

\lemm{\label{lem:weil-ci}
Let $l/k$ be a finite extension and $X\subset\PP^n_l$ a smooth
complete intersection as in Theorem~\ref{th:ci}, with the bound
chosen in its proof. For every $m\ge1$ put
\eqn{
             Y=\Res_{l/k} X,\qquad
             \mathcal B_m=\Res_{l/k}\sqrt[m]{\cO_X(1)/X}.
}
For every closed subset $E$ of $Y$ of codimension at least two
and $U=Y\setminus E$, the rational points of $\mathcal B_m|_U$
are dense in its adelic points.
}

\pf{
If $X=\PP^n_l$, apply Theorem~\ref{th:positive} to the
restriction of scalars of the punctured affine space with
the action of $\Res_{l/k}\Gm$ of weight $m$. Its complement
is geometrically a union of linear subspaces of codimension
$n+1$, and $H^1(k,\Res_{l/k}\Gm)=0$.

We first treat $Y$ itself. We adapt the proof of
\cite[Theorem~6.4]{zha26ci}, applying the connecting lemma
\cite[Lemma~6.1]{zha26ci} over $k$ and the results on the
space of conics over $l$. We also need a dimension estimate
on the product of the conjugate conics.

Let $H$ parametrize embeddings of $\PP^1_l$ in $X$ as
$1$-free smooth conics in the sense of
\cite[Definition~3.4]{zha26ci}. For an embedding $u$ this
condition gives $H^1(\PP^1,u^*T_X(-2))=0$ by the normal
sequence. Thus $H$ is smooth and evaluation at $0,\infty$
is smooth, by deformation theory of morphisms with two
fixed values. It is dominant by \cite[Theorem~4.4]{zha26ci}.
Set $J=\Res_{l/k}H$. We have two evaluation morphisms
\eq{\label{eq:two-evaluations}
 \PP^1_k\times J\longrightarrow Y,\qquad
 (\Res_{l/k}\PP^1_l)\times J\longrightarrow Y.
}
The first map uses the diagonal parameter and the second
uses independent parameters in the conjugate factors.
Both are smooth. Indeed over $\kb$, for fixed parameters,
both are products of smooth evaluations at one point.

Denote the two maps for $j\in J$ by $c_j$ and $C_j$,
respectively. Since the inverse images of $E$ under the maps
in~\eqref{eq:two-evaluations} have codimension at least two,
there is a dense open $J^0\subset J$ on which
\eqn{
 c_j^{-1}(E)=\varnothing,\qquad
 \codim_{\Res_{l/k}\PP^1_l} C_j^{-1}(E)\ge2 .
}
Indeed the first parameter space has dimension one. For the
second apply the fibre dimension theorem to each component,
using properness of both parameter spaces. By smoothness
the image of $J^0$ in $Y^2$ under the two-point evaluation
contains a dense open.

The argument in \cite[proof of Theorem~6.4, (AP2)--(AP6)]{zha26ci}
gives a dense open of pairs in $X^2$, dense open conditions
at the real places of $l$ on the first point and, given this
point, nonempty open conditions at those places on the second
one. For an $l$-rational pair in these opens let $M_{x,x'}$ be
the space of conics through $x,x'$. By (AP3) and (AP4) it
has points at all places of $l$, and by (AP6) its open of
$1$-free smooth conics is nonempty. If there are no real
places we take a vacuous condition at one auxiliary place.

We need weak approximation on $M_{x,x'}$. By (AP2) it is a
smooth complete intersection in $\PP^{n-2}_l$, the sum of
the degrees of its equations being $B=\sum_i d_i^2-4$.
For a quadric hypersurface $M_{x,x'}=\PP^{n-2}_l$. Otherwise
$B\ge1$ and the bound chosen in Theorem~\ref{th:ci} gives
\eqn{
                  n-2\ge B2^B-2\ge (B-1)2^B .
}
Hence the theorem of Frei and Madritsch
\cite[Theorem~6.3]{zha26ci} gives weak approximation, as
in the proof of (AP5).

Intersect the Weil restriction to $k$ of the dense open
of pairs with $U^2$ and the image of $J^0$. In the resulting
dense open of $Y^2$ we first take the projection to the first
factor and then the fibre over the chosen point. We may
impose these two Zariski open conditions at one place. The
other local conditions pass to $k$ by grouping the places
above each place of $k$.

For every such rational pair the $k$-points of the fibre
of $J$ are Zariski dense. Indeed $M_{x,x'}$ is geometrically
integral, being a smooth complete intersection of positive
dimension. Over its open of $1$-free smooth conics the
parametrizations taking $0,\infty$ to $x,x'$ form a
$\Gm$-torsor, since these are two disjoint sections of the
universal conic. Trivialize it over a dense open $V$.
For a place $v$ of $k$, weak approximation gives density of
$(V\times\Gm)(l)$ in
\eqn{
       \prod_{w\mid v}(V\times\Gm)(l_w)
        =\bigl(\Res_{l/k}(V\times\Gm)\bigr)(k_v).
}
This is a nonempty open in the local points of the smooth
geometrically integral fibre of $J$. Hence the asserted
Zariski density, and we may choose the parametrization in
$J^0(k)$.

For every finite set $S$ of places we have
\eqn{
 Y(k)=X(l), \qquad
 \prod_{v\in S}Y(k_v)=\prod_{v\in S}\prod_{w\mid v}X(l_w).
}
Thus $Y$ satisfies weak approximation by weak approximation
on $X$ over $l$. The same holds for $U$ since we may impose
membership in $U$ at one place. The first map
in~\eqref{eq:two-evaluations} restricted to $\PP^1_k\times J^0$
joins the pairs just chosen by rational curves in $U$.
By \cite[Lemma~6.1]{zha26ci} over $k$, $U(k)$ is dense in
the restricted product $U(\Ak)$.
We have proved as well that, subject to the stated dense
local opens, through each rational point of $U$ there is
a member of $J^0(k)$ with this value at $0$. Indeed choose
the second point by weak approximation.

For $m=2$ use the proof of Proposition~\ref{pr:power-pullback}
over $l$ on the coordinates, and over $k$ on the opens.
More precisely enlarge $S$ so that the ring of integers
of $l$ outside the places above $S$ is principal. Take
$x\in U(k)\subset X(l)$ integral on $U$ away from $S$.
Use its primitive coordinates over this ring for the fixed
value in~\eqref{eq:fixed-value} and approximate the prescribed
vectors at every place above $S$. For the resulting quadratic
endomorphism $g$ over $l$ take the finite morphism
\eqn{
 g':\Res_{l/k}(g^{-1}X)\longrightarrow Y,\qquad
           g'=\Res_{l/k}(g|_{g^{-1}X}).
}
By finiteness $(g')^{-1}E$ has codimension
at least two. Apply the case $m=1$ just proved to the Weil
restriction of $g^{-1}X$, of multidegree $(2d_i)$ over $l$.
Thus rational points are dense in the adelic points of
$(g')^{-1}U$. Here we use only the bound of
\cite[Theorem~6.4]{zha26ci} for $(2d_i)$. Over $S$ take
the local lifts constructed in Proposition~\ref{pr:power-pullback}.
Outside $S$ the constant
point $p_1$ of that proof maps to an integral object of
$\mathcal B_2|_U$ since its value is the primitive vector
representing $x$. For these identifications on local and
integral points see the proof of Corollary~\ref{cor:weighted-products}.
We conclude by continuity of $(g')^{-1}U\to\mathcal B_2|_U$.

It remains to prove density for $\mathcal B_{2m}|_U$.
Given an adelic neighbourhood there, first approximate
in $\mathcal B_2|_U$ by a rational object $b$ as in
Proposition~\ref{pr:root-curve}. The map to $\mathcal B_2$
is open on local points and the lifts outside the prescribed
places exist by triviality of lines over valuation rings.
We can require the image of $b$ to satisfy the dense local
conditions just obtained. Take the corresponding conic
over $l$ and lift it to the square root gerbe through $b$
at $0$. The tautological line has degree one on this conic.
Consequently the pull-back of $\mathcal B_{2m}$ along the
resulting morphism
$\Res_{l/k}\PP^1_l\to\mathcal B_2$ is
\eqn{
                       \Res_{l/k}\mathcal P(m,m).
}
Its restriction over $U$ has complement of codimension at
least two by the second map in~\eqref{eq:two-evaluations}.
Over $0$ we have an adelic lift in the given neighbourhood,
taking a fixed rational lift at almost all places.
By Lemma~\ref{lem:weighted-density} over $l$ and the adelic
identification in the proof of Corollary~\ref{cor:weighted-products},
the Weil restriction has dense rational points for the
restricted topology. It satisfies arithmetic
purity by Corollary~\ref{cor:toric-forms}, so by
Proposition~\ref{pr:open-purity} the same density holds
on the indicated open. Project down and then square the
roots, as in the proof of Theorem~\ref{th:ci}.
}

\subsubsection{Products and finite quotients}

\thm{[Products of complete intersections, cf.~Theorem~\ref{th:main-ci}]\label{th:ci-finite-quotients}\label{th:ci-products}
For each $\mathbf d=(d_1,\ldots,d_c)$ with $d_j\ge2$ take
$N(\mathbf d)$ as in Theorem~\ref{th:ci}. Let $\X$ be a
smooth proper geometrically integral Deligne--Mumford stack
over a number field $k$. Suppose that one of the following
conditions holds.
\enmt{[(i)]
\item Over $\kb$ there is a diagram
\eqn{
 \xymatrix{
 &\mathcal M\ar[dl]_{p}\ar[dr]^{q}&\\
 \bar\X&&\prod_{i=1}^r X_i
 }
}
where $p$ is a connected representable finite \'etale cover,
$q$ is a finite gerbe and $X_i\subset\PP^{n_i}_{\kb}$ is a
smooth complete intersection of multidegree $\mathbf d_i$
with $n_i\ge N(\mathbf d_i)$ for each $i$.
\item Over $\kb$ there is a connected representable finite
\'etale cover of $\bar\X$ which is a finite gerbe over a
smooth cubic hypersurface of dimension $a\ge15$, or of
dimension $a\ge10$ if $k$ is totally imaginary.
}
Then $\X$ is geometrically rationally connected and
\eqn{
                 \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
}
for every open $\mathcal V\subseteq\X$ with complement of
codimension at least two.
}
\pf{
In (i) for $c\ge1$ we take $N(\mathbf d)\ge\max\{c+3,\sum_j d_j\}$
large enough for \cite[Theorem~6.4]{zha26ci} for $\mathbf d$
and $2\mathbf d$, using the uniform bound of
\cite[Theorem~6.2]{zha26ci} as in the proof of
Theorem~\ref{th:ci}. This gives an effective bound independent
of $k$, $p$ and the band of $q$.

The argument of Lemma~\ref{lem:ci-cover} gives geometric
rational connectedness and shows that every form $\mathcal W$
of the geometric universal cover is a gerbe over a $k$-form
$Y$ of the product. Indeed the product is simply connected.
We may suppose that $\mathcal W(\Ak)\ne\varnothing$.
Writing $L_i$ for the hyperplane class of the $i$th factor,
we have
\eqn{
               \Pic\bar Y=\bigoplus_i\Z L_i,\qquad
               \Br\bar Y=0 .
}
For each factor this follows from the cohomology calculation in
Lemma~\ref{lem:ci-cover} and finite generation of its
Picard group. For the product use K\"unneth with finite
coefficients in degree two and the vanishing in degree one.
The nef cone is the positive orthant, as is seen by restriction
to curves in each factor. Thus Galois permutes the primitive
generators $L_i$.

Take one $i$ from each orbit and let $l_i$ be the fixed
field of its stabilizer. The class $L_i$ descends to
$Y_{l_i}$, since there are local points everywhere and
we can apply Brauer--Hasse--Noether over $l_i$. Its
complete linear system maps $Y_{l_i}$ onto a smooth
complete intersection $X'_i$ over $l_i$, since geometrically
this is the projection followed by the given embedding.
The maps so obtained induce an isomorphism
\eqn{
                  Y\simeq\prod_i\Res_{l_i/k}X'_i ,
}
as one checks after base change to $\kb$.

The torus $T$ of Theorem~\ref{th:all-finite-gerbes} for $Y$
is $\prod_i\Res_{l_i/k}\Gm$. A universal torsor is obtained
from the frames of the indicated hyperplane bundles by
Weil restriction and product. Two universal torsors are
geometrically isomorphic by their type. Since every geometric
map from $Y$ to $T$ is constant, the sheaf of equivariant
isomorphisms over $Y$ is a $T$-torsor over $k$. It has a
$k$-point since
\eqn{
 H^1(k,T)=\prod_iH^1(l_i,\Gm)=0 .
}
Therefore $\mathcal R_m(Z)$ is the product of the stacks
in Lemma~\ref{lem:weil-ci}.

These products have dense rational points on every open
with complement of codimension at least two. Indeed use
induction and Proposition~\ref{pr:dense-family} for the
projection off the last factor. Its hypotheses on the
base follow by induction and Lemma~\ref{lem:rc-fin}, since
the factors are finite gerbes over geometrically rationally
connected varieties. The last factor has the required
density by Lemma~\ref{lem:weil-ci}.

Theorem~\ref{th:all-finite-gerbes} now gives arithmetic
purity for $\mathcal W$. Apply Lemma~\ref{lem:open-univ}
and project from these forms to $\X$.

In (ii) Lemma~\ref{lem:ci-cover} gives geometric rational
connectedness. Each form of the geometric universal cover
with adelic points is a gerbe over a smooth cubic of the
same dimension over $k$. Apply Theorem~\ref{th:cubic-third}
to this cubic and project as in (i).
}

\cor{\label{cor:ci-symmetric}
Let $X$ be a smooth complete intersection as in
Theorem~\ref{th:ci}, and let $r\ge1$. For any open
$\mathcal V\subseteq[X^r/\mathfrak S_r]$ with complement of
codimension at least two we have
\eqn{
 \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
   =\{x\in\mathcal V(\Ak):\text{ the local algebras of }x
                      \text{ come from one \'etale }k
                      \text{-algebra}\}.
}
Moreover every finite gerbe over $[X^r/\mathfrak S_r]$
satisfies arithmetic purity.
}
\pf{
Apply Theorem~\ref{th:ci-products}(i) to the quotient and
to any finite gerbe over it, using as cover the atlas $X^r$
and its pullback, respectively. This gives arithmetic purity
in both cases. By
Proposition~\ref{pr:open-purity} it remains to describe the
\'etale Brauer--Manin set on the whole quotient. The twist
of the atlas by an \'etale algebra is the corresponding Weil
restriction. Its rational points are dense in its adelic points
by weak approximation over the field factors. Thus the assertion
follows from Proposition~\ref{pr:tw}.
}

\subsection{Symmetric powers and rational points}\label{sec:sym}
\label{sec:symmetric-descent}

Let $X$ be a smooth projective geometrically integral variety
over $k$ and put $\SymSt_n=[X^n/\mathfrak S_n]$. For the
equality of the two projections in
Theorem~\ref{th:symmetric-comparison} it suffices to assume
\eq{\label{eq:hyp}
 \dim X>0,\quad \pi_1^{\et}(\bar X)=1,\quad
 P=\Pic\bar X\ \text{is a lattice},\quad B_0=\Br\bar X\ \text{is finite}.
}
In particular a positive-dimensional geometrically rational $X$
satisfies \eqref{eq:hyp} by birational invariance for smooth proper
varieties in characteristic zero. Geometric simple connectedness
also holds for products of the geometric factors by the product
formula for the fundamental group of proper varieties.
For a fixed $n$ the last finiteness assumption in~\eqref{eq:hyp}
can be weakened in Theorem~\ref{th:symmetric-comparison} to
\eq{\label{eq:bounded-Br-images}
 B_n=\bigcup_{\substack{k\subseteq K\subset\kb\\ [K:k]\le n}}
        \im(\Br X_K\to\Br\bar X)\quad\text{finite}.
}

\subsubsection{Weil restriction and corestriction}
Let $E=\prod_i K_i$ be an \'etale algebra of degree $n$ over
$k$. Twisting $X^n\to\SymSt_n$ by the torsor of orderings of
$\Hom_k(E,\kb)$ gives
\eqn{
 f_E:W_E=\prod_i\Res_{K_i/k}X_{K_i}\longrightarrow\SymSt_n.
}
For each $i$ let $a_i:(W_E)_{K_i}\to X_{K_i}$ be the evaluation
map. Thus the image of a point of $W_E(k_v)=X(E\otimes_k k_v)$
is its class modulo $\Aut_{k_v}(E\otimes_k k_v)$.
For a variety or a stack $V$ over a field $F$, write
$M(V)=\Br V/\Br_0 V$.

\lemm{\label{lem:weil}
Under \eqref{eq:hyp}, evaluation followed by corestriction induces
\eqn{
 \bigoplus_i M(X_{K_i})\xrightarrow{\ \sim\ }M(W_E),\qquad
 W_E(\Ak)^{\Br}=\prod_i X(\A_{K_i})^{\Br}.
}
There is a finite Galois extension $L/k$ such that restriction
$M(X)\to M(X_K)$ is an isomorphism for every finite $K/k$
linearly disjoint from $L$.
With~\eqref{eq:bounded-Br-images} in place of the finiteness of
$B_0$, the assertions still hold with $[K:k]\le n$ in the last one.
}
\pf{
For restriction of scalars see \cite[Theorem~C]{llz26}.
The last assertion for $B_0$ finite is due to Liang
\cite[Proposition~3.1.1]{liang-seq}. Indeed the lattice
condition gives $\Pic^0\bar X=0$, and finiteness of $B_0$
gives $b_2=\rank P$ by Kummer. Hence
$H^1(X,\cO_X)=H^2(X,\cO_X)=0$ by Hodge theory.
For the bounded degree assertion on K3 surfaces see
Balestrieri and Newton
\cite[Lemma~7.1(2) of the arXiv version]{bn21kummer}.
We give the argument for the product and apply Liang's
proof under~\eqref{eq:bounded-Br-images}.
Let $V/F$ be smooth, projective and geometrically integral over
a number field. Hochschild--Serre gives
\eq{\label{eq:edge}
 0\longrightarrow H^1(F,\Pic\bar V)\longrightarrow M(V)
 \longrightarrow
 \ker\bigl((\Br\bar V)^{\Gamma_F}\xrightarrow{d_2}
                    H^2(F,\Pic\bar V)\bigr)\longrightarrow0 ,
}
where $\Gamma_F=\Gal(\bar F/F)$. Indeed $H^3(F,\bar F^*)=0$
for a number field, so the next differential out of bidegree
$(0,2)$ vanishes. See \cite[\S4.3, (4.9) and (4.12)]{cts21}.

We have
\eqn{
 \bigoplus_{i=1}^n\Pic\bar X\xrightarrow{\sim}\Pic(\bar X^n),
 \qquad
 \bigoplus_{i=1}^n\Br\bar X\xrightarrow{\sim}\Br(\bar X^n)
}
by pullback under the projections. For the first isomorphism use $\Pic^0\bar X=0$ and the product formula
\cite[\S4.6, (4.25)]{cts21}. For Brauer groups apply the Kummer sequence
for each $m$ and the corresponding decomposition in degree two
with $\mu_m$ coefficients. To see the latter for arbitrary $m$,
embed $\kb$ in $\C$ and use comparison with singular cohomology.
The first integral homology vanishes, since it is finitely generated
and has no nontrivial finite quotient by geometric simple connectedness.
Integral K\"unneth in degree two and the universal coefficient theorem
give the decomposition. The maps are the canonical pullbacks, hence
Galois equivariant.

Consequently $\Pic\bar W_E$ and $\Br\bar W_E$ are the sums over $i$
of the modules induced from $P$ and $B_0$ over $\Gamma_{K_i}$.
Consider the map
\eqn{
 \bigoplus_i\Br X_{K_i}\longrightarrow\Br W_E,\qquad
 (\alpha_i)_i\longmapsto\sum_i\Cor_{K_i/k}(a_i^*\alpha_i).
}
To compare the two sequences~\eqref{eq:edge}, consider the maps
\eqn{
 \xymatrix{
 \coprod_i (W_E)_{K_i}\ar[r]^-{\coprod_i a_i}\ar[d]_p
      &\coprod_i X_{K_i}\\
 W_E &
 }
}
over $k$. Pullback by the horizontal map followed by the
finite \'etale norm for $p$ induces the above map.
On geometric cohomology this is the sum of the pullbacks from
the corresponding factors. It is an isomorphism in degrees one
and two and is compatible with $d_2$ by functoriality of the
spectral sequence for pullback and the norm. In degree zero
the source is a sum of induced units, with vanishing third
Galois cohomology by Shapiro. Thus on the two outer terms
of~\eqref{eq:edge} we obtain the Shapiro isomorphisms and hence
an isomorphism on the middle terms. For
$w=(x_i)_i\in W_E(\Ak)=\prod_i X(\A_{K_i})$ we have
\eqn{
 \sum_v\inv_v\bigl(\Cor_{K_i/k}a_i^*\alpha_i\bigr)(w_v)
     =\sum_v\sum_{u\mid v}\inv_u\alpha_i(x_{i,u}).
}
Taking one $\alpha_i$ at a time gives the asserted equality
of adelic sets.

For the last assertion put $B=B_0$ in the first case and
$B=B_n$ in the second. Choose $L$ splitting the actions on $P$
and on the finite Galois set $B$ and large enough that each
$d_2(b)$, $b\in B^{\Gamma_k}$, is inflated from
$H^2(\Gal(L/k),P)$.
This is possible since there are finitely many $b$ and continuous
cocycles with discrete coefficients factor through finite quotients.
If $K$ is disjoint from $L$, we have
\eqn{
 \Gal(KL/K)\simeq\Gal(L/k),\qquad
 \Hom_{\rm cont}(\Gamma_{KL},P)=\Hom_{\rm cont}(\Gamma_L,P)=0 .
}
Thus inflation from this finite group is an isomorphism in
degree one and injective in degree two for $P$.
Every element of the right hand term of~\eqref{eq:edge} over
$K$ belongs to $B^{\Gamma_K}=B^{\Gamma_k}$. Its differential
over $k$ thus vanishes by injectivity of inflation over $K$.
Hence both outer terms are preserved by restriction.
}

\subsubsection{The Brauer group of the symmetric quotient}

Let $b_n:\SymSt_n\to B\mathfrak S_n$ forget the map to $X$.
The universal family with one marked point gives
\eqn{
 \xymatrix{
 [X^n/\mathfrak S_{n-1}]\ar[r]^-a\ar[d]_q & X\\
 \SymSt_n &
 }
 \qquad \Trn\alpha=q_*a^*\alpha .
}
Here $q$ is finite \'etale of degree $n$ and $q_*$ is the norm.
For an object $(E,x)$ over $F$,
\eq{\label{eq:trace}
        (\Trn\alpha)(E,x)=\Cor_{E/F}(\alpha(x)).
}

\prop{\label{pr:br}
Under \eqref{eq:hyp} there is a split exact sequence
\eqn{
 0\longrightarrow \Br(B\mathfrak S_n)/\Br k
 \xrightarrow{b_n^*} M(\SymSt_n)
 \xrightarrow{\rho} M(X)\longrightarrow0 .
}
Here $\rho$ is restriction to $X^n$ followed by taking one
component in Lemma~\ref{lem:weil}, and $\Trn$ splits $\rho$.
}
\pf{
Write $H=\mathfrak S_n$, $\Gamma=\Gamma_k$. The restriction to
$X^n$ has invariant image, which in $M(X)^n$ lies on the diagonal.
The restriction of $\Trn$ is the sum of the $n$ exterior pullbacks,
and constants transfer to constants.

It remains to prove exactness on the left and in the middle.
We use the spectral sequence
\eqn{
 H^p(\Gamma\times H,H^q_{\et}(\bar X^n,\Gm))
       \ \Longrightarrow\ H^{p+q}_{\et}(\SymSt_n,\Gm).
}
It is the Cartan--Leray sequence for the ordering atlas after
Galois descent, or equivalently the sequence for the double
nerve of the finite group action and the field extension, passing
to the limit over finite Galois extensions. The two actions commute.
The corresponding group in bidegree $(2,0)$ is
$H^2(\Gamma\times H,\kb^*)=\Br(BH)$ by the same description
for the point.

Take a representative of a class in $\ker\rho$. Subtracting
a constant, we may assume its restriction to $X^n$ is zero.
In particular its restriction to $\bar X^n$ is zero. Its image
under the edge homomorphism belongs to
$H^1(\Gamma\times H,P^n)$ and restricts to zero in
$H^1(\Gamma,P^n)$. This restriction is injective, since
\eqn{
 H^1(H,(P^\Gamma)^n)
    =H^1(\mathfrak S_{n-1},P^\Gamma)=0
}
by Shapiro and torsion-freeness. The filtration therefore puts
the class in the image of $\Br(BH)$.

Finally the kernel of $\Br(BH)\to\Br\SymSt_n$ comes from the
transgression of $(P^n)^{\Gamma\times H}$. A tuple in this group
is the external product of $n$ copies of a single invariant
geometric line bundle class. Choose isomorphisms implementing
Galois invariance of a representative on $\bar X$. Their external
products commute with the canonical permutation linearization.
Their scalar descent cocycle is the $n$th power of the original
one and is inflated from $\Gamma$. Thus the transgression lies
in $\Br k$. Subtracting a constant also handles a class that maps
to a constant on $\SymSt_n$, which proves injectivity modulo
constants.
}

\subsubsection{Projections to finitely many places}
Put $T_n=\prod_v\SymSt_n(k_v)$ with the product topology.
For $z=((E_v,x_v))_v\in T_n$ consider the condition
\eq{\label{eq:test}
 z\in T_n^0\quad\Longleftrightarrow\quad
 \sum_v\inv_v\Cor_{E_v/k_v}\alpha(x_v)=0
                  \quad\text{for every }\alpha\in\Br X .
}

The sum is defined even if $E_v$ is ramified at infinitely
many places. Indeed $\alpha$ extends to a proper model off a
finite set. At any remaining place $v$ every point over a finite
extension of $k_v$ extends to the corresponding ring of integers
and its evaluation has invariant zero. Constants contribute
zero by reciprocity. By~\eqref{eq:edge}, $M(X)$ is finite
even under~\eqref{eq:bounded-Br-images},
so one finite set of places suffices for representatives of all
its elements. Thus $T_n^0$ is open and closed in $T_n$.

\thm{[Symmetric powers, cf.~Theorem~\ref{th:second}]\label{th:symmetric-comparison}\label{th:proj}\label{cor:top}
Let $n\ge1$ and let $X$ be a smooth projective geometrically integral variety
over a number field $k$ satisfying~\eqref{eq:hyp}. We may replace
the finiteness of $B_0$ by~\eqref{eq:bounded-Br-images}.
Put $\SymSt_n=[X^n/\mathfrak S_n]$. Let $U_n$ be the open of
reduced configurations, common to $\SymSt_n$ and $\Sym^n X$,
and let $Y_n$ be a smooth projective model of $\Sym^n X$
containing $U_n$.

For every finite set $S$ of places of $k$, projection to
$\prod_{v\in S}\SymSt_n(k_v)$ gives
\eq{\label{eq:proj}
 \pi_S\bigl(\SymSt_n(\Ak)^{\EB}\bigr)=\pi_S\bigl(\SymSt_n(\Ak)^{\Br}\bigr)=\pi_S T_n^0 .
}
Given a finite Galois extension $L/k$, each tuple in this set
is the projection of a point of $\SymSt_n(\Ak)^{\EB}$ of the form
$f_K(w)$, where
\eqn{
 [K:k]=n,\qquad \Gal(K^{\rm gal}/k)\simeq\mathfrak S_n,
 \qquad K^{\rm gal}\cap L=k,\qquad
 w\in W_K(\Ak)^{\Br}.
}
Here $K$ is a field, $K^{\rm gal}$ its normal closure and
$f_K:W_K=\Res_{K/k}X_K\to\SymSt_n$ the twist of the atlas
corresponding to $K$.

In the full product $T_n$ the closures of $\SymSt_n(\Ak)^{\EB}$ and
$\SymSt_n(\Ak)^{\Br}$ both equal $T_n^0$. If $n\ge3$ and $T_n^0$ is
nonempty, $\SymSt_n(\Ak)^{\EB}$ is closed and nowhere dense in $\SymSt_n(\Ak)^{\Br}$
for the restricted topology.

Moreover, the following are equivalent.
\enmt{[(i)]
\item $\ol{Y_n(k)}=Y_n(\Ak)^{\Br}$.
\item For every finite $S$ we have
\eqn{
       \pi_S\bigl(\SymSt_n(\Ak)^{\Br}\bigr)\subseteq
       \ol{\im\Bigl(\SymSt_n(k)\longrightarrow
                          \prod_{v\in S}\SymSt_n(k_v)\Bigr)}.
}
}
In (ii) we may replace $\Br$ by $(\EB)$ and we may require the
approximating points to lie in $U_n(k)$. We may even require
single closed points of degree $n$ with residue field $K$ as
above, for any prescribed $L$.
}
\pf{[Proof of~\eqref{eq:proj} and the assertions on the closures]
We use Hilbert specialization as in
\cite[Theorem~5.7 and Remark~5.8]{llz26}, prescribing also
the \'etale algebras of the given local objects.
By~\eqref{eq:trace},
\eqn{
 \SymSt_n(\Ak)^{\EB}\subseteq\SymSt_n(\Ak)^{\Br}\subseteq T_n^0.
}
Given $z=((E_v,x_v))_v\in T_n^0$, it suffices to find a field
$K$ as in the statement and $w\in W_K(\Ak)^{\Br}$ with
$\pi_S f_K(w)=\pi_S z$. Enlarge $S$ to include the infinite places,
the finite set for the representatives just chosen and all places
where $X(k_v)$ is empty. The last set is finite by good reduction,
Lang--Weil and smooth lifting. Enlarge the given Galois extension
to contain the field $L$ of Lemma~\ref{lem:weil}.

Choose a separable monic polynomial of degree $n$ over each $k_v$
in $S$ giving $E_v$. Its algebra is preserved in a neighbourhood
of the coefficients by Krasner's lemma and continuity of simple
roots. For $n\ge3$ prescribe in addition squarefree reductions of
types
\eqn{
            (n),\qquad (n-1,1),\qquad (2,1,\ldots,1)
}
at three large finite places outside $S$ split completely
in the enlarged Galois extension.
Let $L'$ be the enlarged extension. Weak approximation on the
coefficients gives a polynomial over $k$ with the prescribed
local algebras and reductions. The three Frobenius elements
have the same cycle types over $L'$ by complete splitting.
Thus the polynomial is irreducible even over $L'$, and its
Galois group there is doubly transitive since an $(n-1)$-cycle
fixes one letter and permutes the others transitively.
Conjugating the transposition gives every transposition.
For $K$ generated by a root we obtain
\eqn{
 \mathfrak S_n=\Gal(K^{\rm gal}L'/L')
       \subseteq\Gal(K^{\rm gal}/k)\subseteq\mathfrak S_n,
}
so $K^{\rm gal}\cap L'=k$. For $n=2$ it suffices to prescribe
an irreducible reduction at one split place, and for $n=1$
we take $K=k$.

Take $\widetilde x\in X(\A_K)$ given at $S$ by $x_v$ under
$K\otimes_k k_v\simeq E_v$ and elsewhere by extension of
scalars of a point of $X(k_v)$. For each chosen representative
$\alpha$ we have
\eqn{
 \sum_w\inv_w\alpha_K(\widetilde x_w)=
       \sum_{v\in S}\inv_v\Cor_{E_v/k_v}\alpha(x_v)=0.
}
By Lemma~\ref{lem:weil}, $M(X)\to M(X_K)$ is surjective.
Thus $\widetilde x\in X(\A_K)^{\Br}$ by reciprocity, so it
corresponds to $w\in W_K(\Ak)^{\Br}$ by the same lemma.
By Proposition~\ref{pr:tw}, $f_K(w)\in\SymSt_n(\Ak)^{\EB}$,
and $f_K(w_v)\simeq(E_v,x_v)$ for $v\in S$.

The product topology assertion follows from \eqref{eq:proj}.
For the restricted topology use Proposition~\ref{pr:tw} and
Theorem~\ref{th:nonabelian-quotient} with $Z=X^n$. The finiteness hypotheses
follow from the geometric decompositions in Lemma~\ref{lem:weil}.
}

\subsubsection{Comparison with the coarse symmetric power}

Since $\Pic\bar X$ is torsion-free, for $\dim X\ge2$ the
transfer of Liang, Liu and Zhang induces an isomorphism
$M(X)\simeq M(Y_n)$ by \cite[Theorem~A]{llz26}.
On $U_n$ the pairing is given by~\eqref{eq:trace}, up to
constants for the choice of representatives
\cite[\S5.1 and the proof of Theorem~5.2(a)]{llz26}.
For $\dim X=1$ we have $\bar X\simeq\PP^1$ by simple
connectedness and $\Sym^n\bar X\simeq\PP^n$. Hence
$M(X)=M(Y_n)=0$ by~\eqref{eq:edge} and birational invariance,
and the transfer of a constant is constant. We use the
comparison only over $U_n$. Indeed a point of the stack
with repeated images may correspond to a nonsplit algebra
even when its image in the coarse space is supported on
rational points.

\lemm{\label{lem:open}
Over a completion $F$ the subset $U_n(F)$ is open and dense in
$\SymSt_n(F)$ and in $Y_n(F)$. Its two induced topologies agree.
Given a finite collection of classes on $X$, a local stack object
can be moved into $U_n(F)$ with its algebra fixed and all their
transferred evaluations fixed.
}
\pf{
For each algebra $E$ the inverse image of $U_n$ on $W_E$
is geometrically dense, since over an algebraic closure it
is the complement of the pairwise diagonals. Smoothness implies local density wherever there is an
$F$-point. On this open the map from the twist to $U_n$ is \'etale,
hence locally open on $F$-points. This proves compatibility with
\eqref{eq:local}. Local constancy gives the last assertion.
The same smoothness argument gives density in $Y_n(F)$.
}

\pf{[Proof of the equivalence in Theorem~\ref{th:symmetric-comparison}]
Take $z\in T_n^0$ and fix neighbourhoods at
a finite set $S$. By Lemma~\ref{lem:open} we may choose
$z'_v\in U_n(k_v)$ at every $v$, retaining the prescribed
conditions and the evaluations of the transfers of representatives
of $M(X)$. By properness and
\cite[Theorems~A and~B]{llz26} we have
\eqn{
                    (z'_v)_v\in Y_n(\Ak)^{\Br}.
}
By (i) we may approximate $z'_v$ at $S$ by a rational
point. Imposing membership in $U_n$ at one place, we obtain
a point of $U_n(k)$.

To prescribe the Galois group and disjointness, impose at
additional large places split in $L$ the unramified algebras
of the cycle types in the proof of~\eqref{eq:proj}.
We can do so before applying (i). Indeed $X$ has local points
there, and we may move their scalar extensions into $U_n$
by Lemma~\ref{lem:open}. The transfer of every chosen
representative has zero evaluation there by good reduction.
Thus the modified tuple is still orthogonal, and the local
algebras are preserved on sufficiently small neighbourhoods.
The same Frobenius argument over $L$ proves the assertion.

Conversely let $y\in Y_n(\Ak)^{\Br}$ and fix neighbourhoods
of $y_v$ for $v$ in a nonempty finite set $S$. By
Lemma~\ref{lem:open} and local constancy we may take
$z_v\in U_n(k_v)$ at every $v$, retaining these neighbourhoods
and the evaluations of representatives of $M(Y_n)$. By
\cite[Theorems~A and~B]{llz26} and reciprocity for the
constant classes, $(z_v)_v$ satisfies~\eqref{eq:test}.
The corresponding algebras may be ramified at infinitely
many places, so we apply~\eqref{eq:proj} only after projection
to $S$. In particular
\eqn{
 (z_v)_{v\in S}\in\pi_S\bigl(\SymSt_n(\Ak)^{\EB}\bigr).
}
The given neighbourhoods cut out open neighbourhoods of
$z_v$ in $\SymSt_n(k_v)$ on intersecting with $U_n(k_v)$.
By (ii), even with $(\EB)$ in place of $\Br$, they contain
the image of a rational object. It belongs to $U_n(k)$
since it does so at one completion. This proves (i).
}

We return to the assumptions~\eqref{eq:hyp}.

\cor{\label{cor:ct}
Assume \eqref{eq:hyp}.
\enmt{[(a)]
\item If $\mathrm{CT}(X_K/K)$ holds for every extension of degree
at most $n$, then $\rescl{\SymSt_n(k)}=\SymSt_n(\Ak)^{\EB}$.
\item For approximation at finitely many places to $T_n^0$ it suffices to
assume $\mathrm{CT}(X_K/K)$ for degree-$n$ fields with symmetric
Galois group whose normal closures are disjoint from some fixed
finite Galois extension. One may then approximate by single closed
points with the disjointness in Theorem~\ref{th:symmetric-comparison}.
\item Conversely $\rescl{\SymSt_n(k)}=\SymSt_n(\Ak)^{\EB}$ for any one
$n\ge1$ implies $\mathrm{CT}(X/k)$.
}
}
\pf{
For (a), let $E=\prod_iK_i$ have degree $n$. Since
$[K_i:k]\le n$ and $X$ is proper, Lemma~\ref{lem:weil} gives
\eqn{
 \ol{W_E(k)}=\prod_i\ol{X(K_i)}
       =\prod_i X(\A_{K_i})^{\Br}=W_E(\Ak)^{\Br}.
}
Apply Proposition~\ref{pr:tw} to the union over $E$.

For (b) apply
Theorem~\ref{th:proj} with the compositum of the fixed and requested
extensions, then approximate in $X(K)$ using the assumed equality.
First move the local lifts on the chosen twist into the configuration
open at one place, retaining all finite conditions. This is possible
by Lemma~\ref{lem:open} and local constancy for the finite quotient
$M(W_K)$. A rational point on the twist with distinct geometric
images gives a closed point of degree $n$. The relation with
approximation on symmetric powers over all extensions is treated in
\cite[Theorem~1.3]{chenzhang24}.

For (c) let $x\in X(\Ak)^{\Br}$. Under the composite
\eqn{
 X\xrightarrow{\Delta} X^n\xrightarrow{f_{k^n}}\SymSt_n
}
its image belongs to $\SymSt_n(\Ak)^{\EB}$ by Lemma~\ref{lem:weil}
and Proposition~\ref{pr:tw}. By \eqref{eq:closure} it lies in the image
of the rational closure of one twist. Its algebra is split at every
place, hence is $k^n$ by Chebotarev applied to the permutation action
on the embeddings. The diagonal tuple has a unique ordered lift at
every place. Projecting its lift in $\ol{X(k)^n}$ to one
coordinate gives $x\in\ol{X(k)}$.
}

\subsubsection{The split algebra}
Let $T_{\rm sp}\subseteq\SymSt_n(\Ak)$ be the subset given by
$E_v=k_v^n$ for every $v$. On $T_{\rm sp}$ both obstruction sets
can be described in terms of the pairing on $X$.

\cor{\label{cor:split}
Under \eqref{eq:hyp}, for an everywhere split tuple
$z=(\{x_{v,1},\ldots,x_{v,n}\})_v$ one has
\aln{
 z\in \SymSt_n(\Ak)^{\Br}
 &\ \Longleftrightarrow\
   \sum_{v,i}\inv_v\alpha(x_{v,i})=0\quad(\alpha\in\Br X),\\
 z\in \SymSt_n(\Ak)^{\EB}
 &\ \Longleftrightarrow\
  \text{one can order the rows so each column belongs to }
                                     X(\Ak)^{\Br}.
}
Let $A_X$ be the image of $X(\Ak)\to M(X)^\vee$ under the
pairing. The corresponding loci are nonempty if and only if
$0\in nA_X$ and $0\in A_X$, respectively, where $nA_X$ is the
sum of $n$ copies of $A_X$.
}
\pf{
The image of $z$ in $B\mathfrak S_n(\Ak)$ is the diagonal
image of the trivial torsor. By reciprocity the summand
from $B\mathfrak S_n$ in Proposition~\ref{pr:br} imposes
no condition. Formula~\eqref{eq:trace} gives the first
equivalence. For the second, the only twist whose image
can contain $z$ is the split twist, by Chebotarev. Its
lifts amount to choices of orderings at each place, and
$W_{k^n}(\Ak)^{\Br}=(X(\Ak)^{\Br})^n$ by Lemma~\ref{lem:weil}.
Apply Proposition~\ref{pr:tw}. The final assertions follow
by choosing the columns independently.
}

\eg{[A split obstruction on the symmetric square]\label{eg:two}
Take the smooth projective Ch\^atelet surface over $\Q$ with affine
equation
\eqn{
              y^2+z^2=(t^2-2)(t^2-3).
}
For this surface
\eqn{
       \rescl{\SymSt_2(\Q)}=\SymSt_2(\A_\Q)^{\EB}
                                  \ \subsetneq\ \SymSt_2(\A_\Q)^{\Br}.
}
Indeed the classical Ch\^atelet theorem of Colliot-Th\'el\`ene,
Sansuc and Swinnerton-Dyer applies over every number field
\cite[Theorem~3.5]{sko13notes}, with the split case rational.
Apply Corollary~\ref{cor:ct}(a).

Both quadratic polynomials remain irreducible over $\Q(i)$.
The usual calculation \cite[Proposition~3.1]{nr22} gives
$M(X)=\Z/2$ generated by $\alpha=(-1,t^2-2)$. In the coordinates $(t,y,z)$ put
\eqn{
 Q=(2,1,1),\quad P=(1,1,1),\qquad
 x=(x_v)_v,\quad x_v=Q\ (v<\infty),\quad x_\infty=P.
}
The value at $Q$ is
$(-1,2)=0$ since $2=1^2+1^2$. At $P$ the real invariant is
$1/2$. Thus
\eqn{
 \langle x,\alpha\rangle=\tfrac12,\qquad
 \langle (x,x),\operatorname{pr}_1^*\alpha+
                  \operatorname{pr}_2^*\alpha\rangle=0 .
}
The only ordering of the image of $(x,x)$ is $(x,x)$ itself.
Hence by Corollary~\ref{cor:split} this image belongs to
$\SymSt_2(\A_\Q)^{\Br}\setminus \SymSt_2(\A_\Q)^{\EB}$. We may also take two distinct
points sufficiently close to $x_v$ at every place. The evaluation
of $\alpha$ on each is unchanged, so that for every ordering the
pairing of each column with $\alpha$ is still $1/2$.
}

For instance, the one-place realization of
\cite[Theorem~7.1]{bpps24} gives a geometrically rational conic
bundle with $A_X=\{1\}\subset\F_2$. Its symmetric quotient has
everywhere split Brauer-orthogonal objects exactly in the positive
even degrees, while its everywhere split descent locus is empty
in every degree. By Theorem~\ref{th:proj}, every finite selection
from such an even-degree object extends to a descent ad\`ele over
a single field. The extension must change the algebra elsewhere.

\subsubsection{Application to conic bundles}
Let $X\to\PP^1_k$ be a smooth projective conic-bundle surface
whose geometric singular fibres consist of two transverse lines.
Write $r$ for the degree of the nonsplit divisor, and $u,d$ for
the number and total degree of its nonrational closed points.

\cor{\label{cor:bundle}
Let $n\ge1$, $z\in T_n^0$ and let $S$ be a finite set of
places of $k$. If $u=0$ or $r\le4$, then
\eqn{
          \rescl{\SymSt_n(k)}=\SymSt_n(\Ak)^{\EB}
}
and we may approximate $z$ at $S$ by closed points of degree
$n$ on $X$. For arbitrary $u,r$, assuming the respective
density assertions for symmetric powers in
\cite[Corollary~3.58 and Theorem~3.59]{lv26ct}, the latter
assertion also holds in the ranges
\eqn{
 n\ge\max(1,\lfloor r/2\rfloor-1)
 \qquad\text{or}\qquad
 k=\Q,\quad n\ge1+d-u .
}
In each case one may prescribe the local algebras of $z$ exactly at the specified
places, including when $z$ has repeated images. One can require equal residue fields
for the point and its image on the base, symmetric normal closure
and disjointness from a given finite Galois extension.
}
\pf{
After any finite extension of $k$ the nonsplit divisor is
contained in the pullback of the original one. In particular
its degree cannot increase, and if $u=0$ all its points
remain rational. Each nonsplit fibre has two conjugate lines.
Thus for $u=0$ or $r\le4$ Theorem~\ref{th:fibration-components}
applies over every such extension, since smooth conics satisfy
the Hasse principle and weak approximation. Now apply
Corollary~\ref{cor:ct}{\rm(a),(b)}.

In the other cases apply
Theorem~\ref{th:symmetric-comparison} with the indicated
density hypothesis on $Y_n$. The local
algebras are constant in the summands of~\eqref{eq:local}.
At one place require also that the $n$ geometric images on
the base be distinct. This is a dense open condition on every
local twist since the conic bundle map is dominant, so the
argument of Lemma~\ref{lem:open} applies. The resulting closed
point maps to a point of degree $n$ on the base.
}

\subsubsection{Products of conic bundles and their forms}

Let $F$ be a separable binary form of degree $2s$ over $\kb$.
Write $Y(F)$ for the smooth conic bundle
\eqn{
           UV=F W^2\quad\text{in}\quad
   \PP_{\PP^1}\bigl(\cO(s)^{\oplus2}\oplus\cO\bigr)
}
with the convention of lines. We apply
\cite[Theorem~5.6]{lv26sextic} to products of Weil restrictions
of conic bundles. The equality~\eqref{eq:conic-open} requires
no approximation hypothesis on the proper stack.

\thm{\label{th:conic-products}\label{cor:bundle-symmetric}
Let $\mathcal M$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. Suppose that one of the
following conditions holds.
\enmt{[(i)]
\item $\ol{\mathcal M}$ admits a connected representable finite
\'etale cover isomorphic to a product of surfaces $Y(F_i)$
with $\deg F_i=4$ or $6$.
\item $\mathcal M=\SymSt_n$ for $n\ge1$, where $X\to\PP^1_k$
is a smooth projective conic-bundle surface with at most seven
singular geometric fibres, each consisting of two transverse lines.
}
For every open immersion $j:\mathcal V\hookrightarrow\mathcal M$
with complement of codimension at least two we have
\eq{\label{eq:conic-open}
             \rescl{\mathcal V(k)}
                    =j^{-1}\bigl(\rescl{\mathcal M(k)}\bigr).
}
In particular Conjecture~\ref{conj:stackct} for $\mathcal M$
implies arithmetic purity for $\mathcal M$.
In {\rm(i)}, if all the forms $F_i$ have degree four, then
$\mathcal M$ satisfies arithmetic purity.
}

\pf{
In (i) the given cover is geometrically simply connected since the
surfaces are rational over $\kb$. By \eqref{eq:univ-rat}
it suffices for \eqref{eq:conic-open} to prove the same
assertion on every form $p:Y\to\mathcal M$ of this cover
with $Y(k)\ne\varnothing$. Indeed an adelic lift to $Y$ of
an ad\`ele of $\mathcal V$ belongs to $(p^{-1}\mathcal V)(\Ak)$
by finiteness of $p$. The scheme $Y$ is projective by descent
of an ample bundle, taking the tensor product of conjugates
over a finite Galois splitting field.

We show that descent permutes the factors. Compose an
isomorphism of two such geometric products with the projection
to one factor. By the Picard group formula the pullback of
a very ample bundle has the form
\eqn{
                  L=\bigotimes_i p_i^*L_i,\qquad L^3\equiv0,
}
where $p_i$ are the projections of the source and the $L_i$
are nef. The numerical vanishing follows since the target
is a surface. Thus at most two $L_i$ are nontrivial, and
if there are two, both have square zero. Indeed restriction
to the factors shows that the $L_i$ are generated by their
sections, and any nontrivial one has positive degree against
an ample divisor.

The map is given by the complete
linear system since the projection has direct image of
the structure sheaf equal to the structure sheaf. With
two factors the image would be a product of two curves
in its Segre embedding. This is impossible since a smooth
rational surface which is a product of curves has Picard
rank two, whereas $Y(F_i)$ has rank $2+\deg F_i$ by
contracting one component in each singular fibre. Thus each
projection factors through a single projection. Applying the
same argument to the inverse gives the assertion.

On $Y(F)$ let $D_1,D_2$ be the two sections at $W=0$ and
$L$ the fibre class. By adjunction
\eqn{
             -K=D_1+D_2+2L,\qquad D_1^2=D_2^2=-s.
}
Every other horizontal integral curve $C$ has
$-K\cdot C\ge2$, hence $C^2\ge0$. The vertical components
have square at least $-1$. Thus the sections are precisely
the curves of square at most $-2$. The class $L$ is determined
by the formula for $-K$ since the Picard group is torsion free.

Choose a factor in each Galois orbit and let $l_i$ be the
fixed field of its stabilizer. Descent of these factors and
of the projections gives
\eqn{
                  Y\simeq\prod_i\Res_{l_i/k}Y_i .
}
Indeed the induced map is the given decomposition over $\kb$.
Each pencil descends to a conic bundle on $Y_i$ over a form
of $\PP^1_{l_i}$. The base has a point since $Y_i(l_i)\ne
\varnothing$. Now \cite[Theorem~5.6]{lv26sextic} gives the
assertion for $p^{-1}\mathcal V$. The implication on
arithmetic purity follows by Proposition~\ref{pr:open-purity}.

Suppose that all degrees are four. Take an adelic point
of $Y$ orthogonal to $\Br Y$. By the Hasse principle for
conics the bases of the pencils are again projective lines.
By evaluation and corestriction as in Lemma~\ref{lem:weil},
the point on each $Y_i$ is orthogonal to $\Br Y_i$.

We recall why the Ch\^atelet theorem applies over $l_i$.
If both sections descend the surface is rational. Otherwise
they are exchanged over a quadratic extension $l_i(\sqrt d)$.
The generic conic splits over $l_i(\sqrt d)(t)$, so its class
is $(d,h)$ for some $h\in l_i(t)^*$. Take infinity outside
the singular fibres. Up to norms we may take $h$ a squarefree
polynomial. If $d$ becomes a square at an irreducible
factor, its monic associate is a norm, being the product of
two conjugate factors. Every remaining zero is ramified by
the residue formula, hence is a singular value. At infinity
the residue vanishes. We may therefore take
\eqn{
                         \deg h\in\{0,2,4\}.
}
For degree four use \cite[Theorem~3.5]{sko13notes}
and birational invariance on smooth proper models. In degrees
zero and two use the Hasse principle and weak approximation
for quadrics. Thus we can approximate on each $Y_i$ and
hence on $Y$. By \eqref{eq:univ-bm} and \eqref{eq:univ-rat}
we obtain the conjecture for $\mathcal M$.

In (ii) use~\eqref{eq:closure}. The twists $W_E$ are already
products of Weil restrictions of conic bundles over projective
lines. Apply \cite[Theorem~5.6]{lv26sextic} to the inverse image
of $\mathcal V$ in each $W_E$ as in (i).
}

\subsubsection{A product of two cubics}

Let $X$ be the standard conic bundle over $\Q$ given by
\eq{\label{eq:two-cubics}
             u^2+v^2=\pm(t^3-2)(t^3-3).
}
We have $M(X)=0$ by \cite[Theorem~6.5(c)]{bpps24}.
Indeed both cubics are irreducible over $\Q(i)$ and the
parity condition forces the two coefficients to be equal
modulo two, giving the full relation. Thus $T_2^0=T_2$ in
Corollary~\ref{cor:bundle}. For the restricted topology we
use weak approximation over the fields in
\cite[Theorem~6.2]{lv26sextic}.

\thm{\label{th:cubics-symmetric}
Let $X$ be as in \eqref{eq:two-cubics}, $n\ge1$, and let
$\mathcal V\subseteq\SymSt_n$ be open with complement of
codimension at least two. Write $\Omega\subseteq\mathcal V(\A_\Q)$
for the open and closed subset given by the following
conditions on the local algebras.
\enmt{[(i)]
\item At $2$ there is at most one factor $\Q_2$. Each other
field factor contains $i=\sqrt{-1}$ or is an unramified
extension of odd degree of $\Q_2(\sqrt{-5})$.
\item At $3$ every field factor has ramification index
prime to three.
}
Then
\eqn{
 \Omega\cap\rescl{\mathcal V(\Q)}
   =\Omega\cap \mathcal V(\A_\Q)^{\EB}
   =\{x\in\Omega:\text{ the local algebras of }x
                  \text{ come from one \'etale }\Q
                  \text{-algebra}\}.
}
This set is nonempty. It equals $\Omega\cap \mathcal V(\A_\Q)^{\Br}$
for $n\le2$ and is nowhere dense in $\Omega\cap \mathcal V(\A_\Q)^{\Br}$
for $n\ge3$.

At any finite set of places one can approximate arbitrary local
objects of $\mathcal V$ satisfying (i) and (ii) at the indicated
places whenever prescribed, by degree-$n$ closed points of $X$
with normal closure of group $\mathfrak S_n$ disjoint from
any given finite Galois extension of $\Q$.
}

\pf{
The conditions are open and closed by \eqref{eq:local}.
By Proposition~\ref{pr:open-purity} and \eqref{eq:descent}
the local algebras of a point of $\mathcal V(\A_\Q)^{\EB}$ are global.
Conversely let $E$ give the local algebras of $x\in\Omega$.
Each field factor of $E$ satisfies the hypotheses of
\cite[Theorem~6.2]{lv26sextic}, so $W_E$ satisfies weak
approximation. By \eqref{eq:local} we can lift $x$ to
$W_E(\A_\Q)$. Use \eqref{eq:closure} and
Theorem~\ref{th:conic-products}(ii). For nonemptiness take
\eqn{
               E=\Q(i)^{\lfloor n/2\rfloor}
                        \times\Q^{\,n-2\lfloor n/2\rfloor},
}
omitting the last factor for even $n$. The surface has a
rational point for either sign by \cite[\S6]{lv26sextic}.
Thus by weak approximation on this twist we may impose
membership in the given open.

For $n\le2$ apply Corollary~\ref{cor:bg} to the image in
$B\mathfrak S_n$. For $n\ge3$ use the proof of
Theorem~\ref{th:nonabelian-quotient}, including $2,3$ among the fixed
places. More precisely, for the change at a new place use
Lemma~\ref{lem:split-frobenius} on the restriction of
$X^n\to\SymSt_n$ to $\mathcal V$. This preserves integrality
on $\mathcal V$. The Brauer conditions are the pull-backs
from $\SymSt_n$ by Proposition~\ref{pr:open-purity}, so the
same change preserves them and makes the algebras nonglobal.

For the last assertion include $2,3$ in the prescribed set,
using the preceding product of fields at either missing
place. Choose a field $K$ with these completions and the
required Galois group and disjointness by the polynomial
construction in the proof of~\eqref{eq:proj}.
Apply weak approximation on $X_K$ at the places above
the given ones, requiring distinct geometric images at
one place by Lemma~\ref{lem:open}. This gives the desired
closed point.
}

\subsection{The orders of the groups in finite descent}\label{sec:size}

Let $m\ge1$ be an integer. Put
\eqn{
 D_{\le m}(\X)=\bigcap_{\# H(\kb)\le m}\ \bigcap_p D_p(\X),
}
where $H$ runs through finite \'etale $k$-groups and $p$ through
$H$-torsors over $\X$. In particular $D_{\le1}(\X)=\X(\Ak)^{\Br}$.
For $\X=\SymSt_n$ as in~\eqref{eq:hyp}, we have
$D_{\le n!}(\X)=\X(\Ak)^{\EB}$ by Proposition~\ref{pr:tw}. We shall
determine the least possible $m$ in some cases.

\thm{\label{th:size}
For $\X=[(\PP^1)^n/\mathfrak S_n]$ over any number field, put
$m_n=\min\{m\ge1:D_{\le m}(\X)=\X(\Ak)^{\EB}\}$. Then
\eqn{
        m_1=m_2=1,\qquad m_3=2,\qquad m_4=6,\qquad
        m_n=n!\quad(n\ge5).
}
More generally, if $n\ge5$ and $X$ satisfies~\eqref{eq:hyp},
then $\SymSt_n(\Ak)^{\EB}$ is nowhere dense in
\eqn{
 D_{\le n!-1}(\SymSt_n)\cap\bigcap_{H\ {\rm solvable}}\ \bigcap_p
 D_p(\SymSt_n).
}
In particular, if $\SymSt_n(\Ak)^{\EB}\ne\varnothing$, the least $m$
with $D_{\le m}(\SymSt_n)=\SymSt_n(\Ak)^{\EB}$ is $n!$.
}

\subsubsection{Quotients of the group}
Let $Z,G$ and $\X=[Z/G]$ be as in Section~\ref{sec:tw}.
For a normal $k$-subgroup $N\subseteq G$ put $\bar N=N(\kb)$
and let $p_N:[Z/N]\to\X$ be the $G/N$-torsor.

\prop{\label{pr:compress}
Suppose $\pi_1^{\et}(\bar Z)=1$. Let $H$ be a finite \'etale
$k$-group such that every homomorphism $\bar G\to H(\kb)$
is trivial on $\bar N$. Then $D_{p_N}(\X)\subseteq D_p(\X)$
for any $H$-torsor $p:\mathcal Y\to\X$.
}
\pf{
We have $\Pi=\bar G$. Let $M$ be the geometric monodromy
kernel of $p$. By hypothesis $\bar N\subseteq M$. Thus
Lemma~\ref{lem:geometric-test} gives
\eqn{
       D_{p_N}(\X)=E_{\bar N}(\X)\subseteq E_M(\X)=D_p(\X).
}
}

Assume~\eqref{eq:hyp}. For $n\ge2$ we obtain
\eqn{
 D_{\le m}(\SymSt_n)=D_{p_N}(\SymSt_n),
}
where $\mathfrak S_n/N$ is the quotient of largest order at most
$m$ in the corresponding row of the following table.

\eqn{
\ary{{c|l}
 n & \text{successive quotients}\\ \hline
 2 & 1,\ \mathfrak S_2\\
 3 & 1,\ C_2,\ \mathfrak S_3\\
 4 & 1,\ C_2,\ \mathfrak S_3,\ \mathfrak S_4\\
 \ge5 & 1,\ C_2,\ \mathfrak S_n
}
}
Indeed the normal subgroups of $\mathfrak S_n$ form a chain.
For $n=4$ the quotient of order six is the action on the three
partitions into pairs. For $n\ge5$ the assertion follows from
simplicity of $A_n$ and its trivial centralizer in $\mathfrak S_n$.
Thus any homomorphism to a group of order at most $m$ kills $N$
and the equality follows from Proposition~\ref{pr:compress}.
Similarly for $n\ge5$ we have
\eqn{
 \bigcap_{H\ {\rm solvable}}\ \bigcap_p D_p(\SymSt_n)
             =D_{p_{A_n}}(\SymSt_n).
}

\subsubsection{Two lemmas on normal subgroups}

\lemm{\label{lem:kernel}
Assume $\pi_1^{\et}(\bar Z)=1$, $\Pic\bar Z$ is a lattice and
$\Br\bar Z$ is finite. Let $N\triangleleft G$ be a normal
$k$-subgroup with $\bar N=N(\kb)$ nonabelian. Let $\mathcal H$
be any collection of finite \'etale $k$-groups such that
every homomorphism $\bar G\to H(\kb)$ for $H\in\mathcal H$ kills
$\bar N$. Then $\X(\Ak)^{\EB}$ is nowhere dense in
\eqn{
             \X(\Ak)^{\Br}\cap\bigcap_{H\in\mathcal H}\ \bigcap_p D_p(\X).
}
}
\pf{
Here $\bar Z$ is the geometric universal cover, so that
\eqref{eq:cover-fin} holds. By Proposition~\ref{pr:compress}
the indicated intersection contains $D_{p_N}(\X)=E_{\bar N}(\X)$.
Since $[\bar N,\bar N]\ne1$, Theorem~\ref{th:compare-kernels}
gives the assertion for $\X(\Ak)^{\EB}=E_1(\X)$ in $E_{\bar N}(\X)$,
hence also in the intersection.
}

\lemm{\label{lem:upper}
Suppose $N\subseteq G$ is a commutative normal $k$-subgroup.
If every twist $Z_P$ having adelic points satisfies weak
approximation, then $D_{p_N}(\X)=\rescl{\X(k)}=\X(\Ak)^{\EB}$.
}
\pf{
Let $M$ and $L$ be the geometric monodromy kernels of
$Z\to\X$ and $p_N$, respectively. Since $\bar Z$ is connected,
$L/M=\bar N$. By Lemma~\ref{lem:geometric-test} and
Proposition~\ref{pr:abelian-step},
\eqn{
       D_{p_N}(\X)=E_L(\X)\subseteq C_M(\X)
                 =\bigcup_P f_P(Z_P(\Ak)).
}
By weak approximation and~\eqref{eq:closure} the last union is
$\rescl{\X(k)}$. Apply~\eqref{eq:res-in-D}.
}

\pf{[Proof of Theorem~\ref{th:size}]
For $X=\PP^1$ every $W_E$ is rational, since it contains the restriction
of scalars of the affine line as a dense affine space. Hence
Lemma~\ref{lem:upper} applies. For $n\le2$ take $N=G$.
For $n=3$ take $N=A_3$ with quotient of order two. For $n=4$
take the normal Klein four group with quotient $\mathfrak S_3$. Thus $m_1=m_2=1$, $m_3\le2$ and $m_4\le6$.
By Theorem~\ref{th:nonabelian-quotient} we have $m_3>1$. Every homomorphism from $\mathfrak S_4$ to a group of
order less than six kills $A_4$, by the list of normal subgroups
of $\mathfrak S_4$. Apply Lemma~\ref{lem:kernel} with $N=A_4$.
A split rational configuration gives a point of
$\SymSt_4(\Ak)^{\EB}$, so $m_4\ge6$.

For $n\ge5$ take $N=A_n$. Every homomorphism from
$\mathfrak S_n$ to a solvable group or to a group of order
less than $n!$ kills $N$. Now apply Lemma~\ref{lem:kernel}
and Proposition~\ref{pr:tw}.
}

On the other hand, for $X=\PP^1$ and every finite set of
places $S$, Theorem~\ref{th:proj} gives
\eqn{
 \pi_S\bigl(\SymSt_n(\Ak)^{\EB}\bigr)=\prod_{v\in S}\SymSt_n(k_v).
}

\subsubsection{Conjugacy in finite quotients}

Let $G$ be a finite constant group and $\X=BG$. Write
$\operatorname{Cl}(G)$ for the set of conjugacy classes.
For $m\ge1$ put
\eqn{
 \mathcal N(m)=\{N\triangleleft G:[G:N]\le m\},\qquad
 q_m:\operatorname{Cl}(G)\longrightarrow
             \prod_{N\in\mathcal N(m)}\operatorname{Cl}(G/N').
}
Let $\cA_m$ be the union of the conjugacy classes which are
alone in their fibre under $q_m$.

\cor{\label{cor:class-detection}
Let $x\in BG(\Ak)^{\EB}$ be the adelic image of a homomorphism
$\rho:\Gamma_k\to G$ and put $P=\im\rho$. Relative to
$D_{\le m}(BG)$ the density in~\eqref{eq:density-kernels} is
\eqn{
                    \delta(x)=1-\frac{|P\cap \cA_m|}{|P|}.
}
Consequently $BG(\Ak)^{\EB}$ is open and closed if and only if $q_m$
is injective, and is nowhere dense if and only if
$\bigcap_{N\in\mathcal N(m)}N'\ne1$. In all other cases it
has nonempty interior and nonempty boundary.
}
\pf{
By Lemma~\ref{lem:geometric-test} we have
\eqn{
           D_{\le m}(BG)=\bigcap_{N\in\mathcal N(m)}E_N(BG).
}
Indeed the geometric kernel of any torsor under a group of
order at most $m$ belongs to $\mathcal N(m)$, and every such
$N$ occurs by the quotient $G\to G/N$. For $M=1$ use the
form $\Spec k\to BG$ given by $\rho$. The action on its
geometric deck group is conjugation through $\rho$. For
$g\in P$ and $\sigma=\operatorname{Int}(g)$, the set
$L_\sigma g$ is the conjugacy class of $g$. Moreover
$N'L_\sigma g$ is the inverse image in $G$ of the conjugacy
class of $gN'$ in $G/N'$. Thus $\sigma\in\Delta_x$ if and
only if $g\notin \cA_m$. The map $P\to\Delta$ has fibres of
equal size, proving the formula.

Every cyclic subgroup occurs as $P$. Indeed, for any $d$ choose
a rational prime $p\equiv1\bmod d$ unramified in $k$.
Then $k$ is linearly disjoint from $\Q(\zeta_p)$ over $\Q$
by total ramification at $p$, so $k$ has a cyclic extension
of degree $d$. Thus all points are interior exactly when
$\cA_m=G$. Every $P$ contains $1$, and $P=1$ occurs. Hence
the interior is empty precisely when $1\notin \cA_m$, giving
the second criterion.
}

\eg{\label{eg:two-projections}
Over $\Q$ let
\eqn{
 G=\mathfrak S_5\times_{C_2}\mathfrak S_5
   =\{(g,h):\operatorname{sgn}(g)=\operatorname{sgn}(h)\},
 \qquad \X=BG .
}
For every $120\le m<7200$, the closed subset $\X(\A_\Q)^{\EB}$ of
$D_{\le m}(\X)$ has both nonempty interior and nonempty boundary.
}
\pf{
Put $N_1=A_5\times1$ and $N_2=1\times A_5$. Every nontrivial
normal subgroup of $G$ contains one of the $N_i$. Indeed if its
intersections with both are trivial, it centralizes both, hence
is trivial. Otherwise use simplicity of $A_5$. Since $|G|=7200$
and $G/N_i\simeq\mathfrak S_5$, Lemma~\ref{lem:geometric-test}
gives
\eqn{
                  D_{\le m}(\X)=E_{N_1}(\X)\cap E_{N_2}(\X).
}
Since $N_i'=N_i$, any $N$ containing $N_i$ satisfies $N'\supseteq
N_i$. Thus it suffices to test the two projections in $q_m$.
As $N_1\cap N_2=1$, the trivial tuple
is an interior point by Corollary~\ref{cor:class-detection}.

Let $a=(12345)$, $\tau=(12)$ and put
\eqn{
             g=(a,a),\qquad h=(a,\tau a\tau^{-1}).
}
The images of $g,h$ in each $\mathfrak S_5$ are conjugate.
They are not conjugate in $G$, since the centralizer of $a$ is
$\langle a\rangle\subset A_5$ and the two conjugating permutations
would have opposite signs.

Take the global torsor given by
\eqn{
 \Gal(\ol{\Q}/\Q)\longrightarrow
 \Gal(\Q(\zeta_{11})^+/\Q)\xrightarrow{\sim}\langle g\rangle
                                  \hookrightarrow G ,
}
where $\Q(\zeta_{11})^+$ is the maximal real subfield.
For $1\le j\le4$, the same argument with $a^j$ in place of $a$
shows that $g^j$ and $h^j$ are not conjugate in $G$.
Hence the adelic image $x$ is a boundary point with
$\delta(x)=4/5$.
}

\subsubsection{Everywhere split algebras}
We retain the notation $T_{\rm sp}$ of Corollary~\ref{cor:split}.

\thm{\label{th:last}
Let $X$ satisfy \eqref{eq:hyp} and $n\ge2$. On the locus $T_{\rm sp}$
of everywhere split algebras one has
\eqn{
   D_{\le n!-1}(\SymSt_n)\cap T_{\rm sp}
     =\SymSt_n(\Ak)^{\Br}\cap T_{\rm sp}.
}
For the Ch\^atelet surface of Example~\ref{eg:two} the least bound
on the group orders recovering $\SymSt_n(\Ak)^{\EB}$ is $n!$ for every
$n\ge2$. In this example $\SymSt_n(\Ak)^{\EB}=\rescl{\SymSt_n(k)}$.
}
\pf{
For each $n$ the smallest nontrivial normal subgroup $N$ of
$\mathfrak S_n$ is transitive on the letters. It is $\mathfrak S_2$
for $n=2$, $A_3$ for $n=3$, the Klein four group for $n=4$,
and $A_n$ thereafter. By Proposition~\ref{pr:compress} we have
$D_{\le n!-1}(\SymSt_n)=D_{p_N}(\SymSt_n)$.

Choose an arbitrary ordering at every place of a split object
in $\SymSt_n(\Ak)^{\Br}$. This gives an adelic point of $X^n$ and hence
a lift to $[X^n/N]$ on the untwisted cover. Every Brauer class
on this cover pulls back to an $N$-invariant class on $X^n$.
By transitivity and Lemma~\ref{lem:weil}, modulo constants
such a class belongs to
\eqn{
            (M(X)^n)^N=\{(\alpha,\ldots,\alpha):\alpha\in M(X)\}.
}
Its pairing with the lift therefore vanishes by the sum
condition of Corollary~\ref{cor:split}.
This proves the inclusion in $D_{\le n!-1}(\SymSt_n)$.
The other inclusion is clear.

For the stated surface, take $n$ copies of $Q$ at every finite
place, and at the real place take two copies of $P$ and $n-2$
copies of $Q$. The sum condition holds. In every ordering two
columns have total invariant $1/2$ for $\alpha$, so the object
fails descent. All local images can again be made distinct within
their evaluation neighbourhoods. Proposition~\ref{pr:tw} supplies
the upper bound $n!$, and Corollary~\ref{cor:ct}(a) gives the
last assertion.
}

Thus already for $2\le n\le4$ the least $m$ depends on $X$.
In the above example the global algebra $k^n$ is given. The
sum of the $n$ pairings vanishes, whereas they do not vanish
separately.

\begin{question}
For a geometrically rational surface $X$, suppose that
$\mathrm{CT}(Y_n/k)$ holds. Determine the finite sets of
places outside which one can require a rational object
realizing the prescribed local configurations to be
unramified. For each such prescribed set,~\eqref{eq:closure}
reduces the problem to finitely many fields and the closures
of rational points on the corresponding twists.
\end{question}

\section{The formal lemma, specialization and fibrations}\label{sec:formal-fibrations}

\subsection{Residues and the formal lemma}\label{sec:residues}

Let $\mathcal M$ be a smooth integral separated Deligne--Mumford
stack of finite type over a field of characteristic zero.
For an open immersion $j:\mathcal U\hookrightarrow\mathcal M$
we first consider the restriction map
\eqn{
             j^*:\Br\mathcal M\longrightarrow\Br\mathcal U .
}
If $D$ is an irreducible component of codimension one of the
complement, we take the residue on an open substack of $D$.
In particular it can be nonzero on a stabilizer.

\subsubsection{Purity}

\lemm{\label{lem:stack-res}
Let $\mathcal U$ be dense in $\mathcal M$. Write $D$ for the prime divisors of the
complement. Choose smooth dense opens $D^\circ$ disjoint from
the other components of the complement. We have an exact sequence
\eqn{
 0\longrightarrow\Br\mathcal M\longrightarrow\Br\mathcal U
 \xrightarrow{(\partial_D)}
 \bigoplus_D H^1(D^\circ,\Q/\Z).
}
}
\pf{
We first show that $\Pic\mathcal M\to\Pic\mathcal U$ is surjective.
Take a quasi-compact separated \'etale scheme atlas $V$ with
relation $R=V\times_{\mathcal M}V$. Extend the bundle to $V$
by closing divisors on its regular components. The descent
isomorphism is now rational on $R$. At each prime divisor of
$R$ above the boundary write $c(e)$ for its order, with $e:i\to j$
the corresponding arrow between prime divisors of $V$.
Orders add under composition since both projections are \'etale.
More explicitly, two arrows with matching middle prime can be
realized on the scheme of composable arrows by taking a prime of
the tensor product of their residue fields over the middle field.
The projections are \'etale, so no ramification index occurs.

For each boundary prime $i$ put $m_i=\max_{s(e)=i}c(e)$.
There are only finitely many such $e$, including the identity.
For $e:i\to j$ and $e':j\to h$ we have
\eqn{
                 m_i\ge c(e'e)=c(e')+c(e).
}
Taking the maximum over $e'$ gives $m_i\ge m_j+c(e)$.
Applying this to $e^{-1}$ gives equality. On twisting the
extension by the divisor with coefficients $m_i$, the order
of the descent isomorphism at $e$ becomes $c(e)+m_j-m_i=0$.
By normality the isomorphism extends everywhere, and the cocycle
condition holds by density. This proves the assertion by descent.

Let $n>0$ and let $i:Z\hookrightarrow\mathcal M$ be a smooth
closed substack of pure codimension $c>0$. Applying purity
for smooth pairs \cite[Expos\'e~XVI, Th\'eor\`eme~3.7]{sga4iii}
on an \'etale atlas, we have
\eqn{
        R^q i^!\mu_n=0\quad(q\ne 2c),\qquad
        \Z/n\simeq R^2 i^!\mu_n\quad(c=1).
}
The isomorphism for $c=1$ sends $1$ to the boundary of the
Kummer class of a local equation. Indeed in the strictly henselian
regular local ring of a chart the complement of the divisor has
trivial Picard group by factoriality. Its units modulo $n$th
powers are generated by the local equation, of order $n$ in
this quotient. Changing the equation by a unit of the local
ring does not change the boundary. This identification therefore
agrees on the relation of the atlas.
Stratifying by smooth locally closed substacks, we obtain vanishing
of cohomology with support in codimension at least two through
degree three. We may therefore remove the part of the complement
outside the $D^\circ$ without changing $H^2(\mathcal M,\mu_n)$.
Write $\mathcal M'$ for the resulting open. Localization gives
\eqn{
 \bigoplus_D H^0(D^\circ,\Z/n)\longrightarrow
 H^2(\mathcal M',\mu_n)\longrightarrow H^2(\mathcal U,\mu_n)
 \longrightarrow\bigoplus_D H^1(D^\circ,\Z/n).
}

The image of $1\in H^0(D^\circ,\Z/n)$ under the first map is
$c_1(\cO(D^\circ))$ modulo $n$. Indeed, the line bundle
$\cO(D^\circ)$ on $\mathcal M'$ with its canonical trivialization
off $D^\circ$ defines a class in
$H^1_{D^\circ}(\mathcal M',\Gm)$. Its Kummer boundary in
$H^2_{D^\circ}(\mathcal M',\mu_n)=H^0(D^\circ,\Z/n)$ is $1$,
as one checks using a local equation on the atlas with the
divisor normalization of purity. Forgetting supports gives the assertion. Thus the kernel of
restriction in degree two consists of Kummer classes of line
bundles. Since every line bundle on $\mathcal U$ extends to
$\mathcal M$, the last arrow factors through $\Br\mathcal U[n]$.
The Kummer sequence gives injectivity on $\Br\mathcal M[n]$
and exactness at $\Br\mathcal U[n]$. Passing to the limit proves
the lemma.
}

\prop{\label{pr:open-purity}
Let $\X$ be a smooth integral separated Deligne--Mumford stack of
finite type over a number field $k$ and $i:\mathcal V\hookrightarrow
\X$ an open immersion whose complement has codimension at least two.
Then
\eqn{
 \mathcal V(\Ak)^{\Br}=i^{-1}\bigl(\X(\Ak)^{\Br}\bigr),\qquad
 \mathcal V(\Ak)^{\EB}=i^{-1}\bigl(\X(\Ak)^{\EB}\bigr).
}
}
\pf{
The first equality follows from Lemma~\ref{lem:stack-res}.
By purity \cite[Expos\'e~X, Th\'eor\`eme~3.1]{sga1} on an
\'etale atlas and descent, restriction induces an equivalence
between the categories of finite \'etale covers of $\X$ and
$\mathcal V$. By full faithfulness, the action of any finite
\'etale $k$-group $H$ and the torsor isomorphism extend uniquely.

Let $p:\mathcal Y\to\X$ be an $H$-torsor. For any twist $p_P$
we have
\eqn{
 \mathcal Y_P(\Ak)\times_{\X(\Ak)}\mathcal V(\Ak)
       = (p_P^{-1}\mathcal V)(\Ak).
}
Indeed spread out $p_P$ as a finite \'etale morphism. At a
good place, choosing an identification of the image of a local
lift with the given object of $\mathcal V$ makes the lift a
point of the finite scheme over $\cO_v$ obtained by pullback
along the integral object. It therefore extends over $\cO_v$.
Moreover $p_P^{-1}(\X\setminus\mathcal V)$ has codimension at
least two in every component of $\mathcal Y_P$. Applying
Lemma~\ref{lem:stack-res} on each component and taking the
finite product gives
\eqn{
 \Br\mathcal Y_P\xra{\sim}\Br(p_P^{-1}\mathcal V).
}
We apply the pairing on the whole twist, since the local
lifts need not all lie in one component. By compatibility
of twisting with restriction we obtain
\eqn{
          D_{i^*p}(\mathcal V)=i^{-1}D_p(\X).
}
Intersecting over $p$ gives the second equality.
}

\subsubsection{Local evaluation}

\lemm{\label{lem:res-lift}
Let $R$ be a henselian DVR with finite residue field $\kappa$.
Let $\mathfrak X$ be a separated Deligne--Mumford stack of finite
type over $R$ and $g:\mathfrak X\to S$ a smooth morphism to an
$R$-scheme. Given $s\in S(R)$ and $\bar x\in\mathfrak X(\kappa)$
over its reduction, there is an $x\in\mathfrak X(R)$ over $s$
with an isomorphism $x_\kappa\simeq\bar x$.
}
\pf{
As in Lemma~\ref{lem:finite-closed} we construct an \'etale
scheme chart through $\bar x$. Choose an affine \'etale
atlas $V\to\mathfrak X$. A point of $V_{\bar x}$ exists over a
finite extension $\kappa'/\kappa$. Let $R'/R$ be the corresponding
finite unramified extension and put
\eqn{
 W=\Res_{\mathfrak X_{R'}/\mathfrak X}(V_{R'}).
}
Over $R'$ the restriction of scalars is the fibre product of
the conjugate charts over $\mathfrak X_{R'}$. It is finite over
their product over $R'$ by the finite diagonal, hence affine.
By affine descent $W$ is a scheme, \'etale over $\mathfrak X$.
By adjunction the chosen point, including the identification
over $\bar x$, gives a $\kappa$-point of $W$ above $\bar x$.
Now $W\times_{S,s}\Spec R$ is smooth over $R$. Lift this point
by Hensel's lemma and compose with $W\to\mathfrak X$.
}

In particular, suppose $\mathfrak X$ is smooth over $R$ and
$\bar x$ lies on a relative smooth Cartier divisor $\mathfrak D$.
On the chart $W$ just constructed choose a local equation $z$
of its pullback. After shrinking around the chosen point,
$z:W\to\A^1_R$ is smooth. For a uniformizer $\pi$ and any
$m\ge1$ we may therefore lift the same residue object with
$z=\pi^m$. When a smooth map to a curve and a base point $s$ are
prescribed, we apply the lemma to that map. If the generic point
of $s$ avoids the marked fibre, the intersection order there
is the valuation of the local parameter evaluated at $s$.

Let $k$ be a number field and $\alpha\in\Br\mathcal U$ as in
Lemma~\ref{lem:stack-res}. We use arithmetic Frobenius and the
convention $\partial(\chi,\pi)=\chi$ for an unramified character
$\chi$ and a uniformizer $\pi$. Outside a finite set of places,
for $x$ integral on $\mathcal M$ with generic point in $\mathcal U$
and reduction $\bar x$ in $D^\circ$, we have
\eq{\label{eq:stack-res}
 \inv_v\alpha(x)=
 \ord_v(x^*D)\,(\bar x^*\partial_D\alpha)(\operatorname{Frob}_v).
}
Indeed spread out the smooth pairs, Kummer lifts and residues,
inverting the orders of the classes. The boundary commutes with
restriction to the generic fibre, by localization and purity for
the smooth pair. Choose an \'etale scheme chart through $\bar x$
as in the proof of Lemma~\ref{lem:res-lift}. The pullback
of the chart along $x$ is \'etale over $\cO_v$ with a specified
residue point, so $x$ lifts to the chart by Hensel's lemma.
Let $A$ be the henselization of the local ring of the chart
at this point and $z$ a local equation of the divisor.
Since $A$ and $A/(z)$ are henselian with the same residue
field, the residue character extends uniquely to
$\chi\in H^1(A,\Q/\Z)$. By purity we may write
\eqn{
        \alpha|_{A[1/z]}=\alpha_0+(\chi,z),\qquad
                         \alpha_0\in\Br A .
}
The pullback of $\alpha_0$ has zero invariant since
$\Br\cO_v=0$. For the second term, $x^*\chi$ is unramified
with reduction $\bar x^*\partial_D\alpha$, and
$\ord_v(x^*z)=\ord_v(x^*D)$. This gives~\eqref{eq:stack-res}.

\eg{
Suppose $k$ contains $\mu_m$ and fix an identification
$\mu_m\simeq\Z/m$. On $B\mu_m\times\Gm$ take the cup product
$(\tau,t)$ of the universal character with the Kummer class of
the coordinate. Its residue along $B\mu_m\times\{0\}$ in
$B\mu_m\times\A^1$ is $\tau$. If the unramified torsor of the
local object has Frobenius $a\in\Z/m$ and $\ord_v(t)=h>0$,
the invariant is $ha/m$ in $\Q/\Z$. It is zero on the trivial torsor section.
}

\subsubsection{The formal lemma}\label{sec:formal}
We shall apply the following lemma to the images of the residue
maps on a finite subgroup of $\Br\mathcal U$.

\lemm{\label{lem:frame-frob}
Let $\mathcal D$ be a smooth integral separated Deligne--Mumford
stack over a number field $l$, of finite type, and
$\rho:\pi_1(\mathcal D)\twoheadrightarrow A$ a finite abelian
quotient. In any dense open, each $a\in A$ occurs as the image of
Frobenius at a residue field object for infinitely many finite
places of $l$. If $\mathcal D$ is geometrically integral, put
$A^g=\rho(\pi_1(\bar{\mathcal D}))$. At every sufficiently large
good place $w$, every lift in $A$ of the image of
$\operatorname{Frob}_w$ in $A/A^g$ occurs.
}
\pf{
Shrinking does not change the image, since connected finite
\'etale covers remain connected. As in the proof of
Lemma~\ref{lem:split-frobenius}, take a dense affine scheme
open $P$ in the frame bundle of a finite \'etale scheme atlas
over a dense open of $\mathcal D$. Pullback to $P$ preserves
connectedness of connected finite \'etale covers since the
frame bundle has geometrically integral fibres and we are
restricting to a dense open. The same argument applies on
each geometric component.

Let $Y\to P$ be the resulting connected $A$-torsor. By
Noether normalization and Hilbert irreducibility applied to
the composite from $Y$ over the finite \'etale locus, we
obtain a closed point $x$ of $P$ with connected fibre. Thus
\eqn{
          Y_x=\Spec L,\qquad \Gal(L/\kappa(x))\simeq A .
}
By Chebotarev infinitely many primes of $\kappa(x)$ have the prescribed
Frobenius and residue degree one over $l$, since the primes of
higher relative degree have density zero. Reduction gives
the first assertion.

For the second assertion the geometric components of $Y$ form
a torsor under $A/A^g$. Spread out these components over a finite
splitting extension, preserving geometric integrality and the
permutation action outside a finite set. If $a$ has the prescribed
image, twisting Frobenius by $-a$ fixes every component. Lang--Weil
gives a rational point on such a twisted component for sufficiently
large residue fields. The bound is uniform since one may embed
$Y$ equivariantly in affine space by taking all translates of
a set of generators. The twists are then obtained by linear
descent, with bounded dimension and degree. The image in $P$
has Frobenius $a$.
}

\lemm{\label{lem:uniform-objects}
Let $g:\mathcal Y\to S$ be a smooth morphism from a separated
Deligne--Mumford stack of finite type over $k$ to a $k$-variety.
Assume that every geometric fibre is nonempty and integral.
For models outside a finite set of places, the map
\eqn{
             \mathcal Y(\F_v)\longrightarrow S(\F_v)
}
is surjective for all but finitely many $v$, where $\F_v$ denotes
the residue field at $v$.
}
\pf{
Over the generic point of each irreducible component of $S$ take
a dense affine open in the frame bundle constructed in the proof
of Lemma~\ref{lem:frame-frob}. This scheme is smooth and
geometrically integral since the structure group is geometrically
connected. Spreading out and using Noetherian induction we obtain
a finite stratification $S=\coprod S_i$ and morphisms
$V_i\to\mathcal Y\times_S S_i$ from schemes smooth over $S_i$
with nonempty geometrically integral fibres. These properties
hold on models after enlarging the finite set of places by
constructibility. The assertion follows from the uniform
Lang--Weil estimate for the finitely many families $V_i\to S_i$.
}

\thm{\label{th:formal}
Let $\X$ be a smooth geometrically integral separated
Deligne--Mumford stack of finite type over $k$. For a dense open
substack $\mathcal U\subset\X$ and a finite subgroup
$B\subset\Br\mathcal U$ we have
\eqn{
 \rescl{\im(\mathcal U(\Ak)^B\to\X(\Ak))}
       =\X(\Ak)^{B\cap\Br\X}.
}
}
\pf{
We follow Harari \cite[Corollaire~2.6.1]{harari94}. We use
Lemma~\ref{lem:frame-frob} for the divisors on $\X$ and keep
the additional local points integral on $\X$, which need not
be proper. The inclusion from left to right follows by continuity.

For each $D$ as in Lemma~\ref{lem:stack-res} put
\eqn{
 \rho_D:\pi_1(D^\circ)\longrightarrow B^\vee=\Hom(B,\Q/\Z),
 \qquad \sigma\longmapsto(\alpha\mapsto\partial_D\alpha(\sigma)).
}
By Lemma~\ref{lem:stack-res}, an element of $B$ belongs to
$\Br\X$ if and only if it annihilates $\im\rho_D$ for every $D$.
Thus by finite duality
\eqn{
 (B\cap\Br\X)^\perp=\sum_D\im\rho_D .
}
Let $x\in\X(\Ak)^{B\cap\Br\X}$ and fix a basic neighbourhood of
$x$. Let $S$ contain the places occurring in the neighbourhood,
the infinite places, the places where $x_v$ is not integral and
the bad places for the models, the classes in $B$
and~\eqref{eq:stack-res}. On enlarging $S$ we keep the integrality
conditions at the added places.
For $v\in S$ take $y_v\in\mathcal U(k_v)$ sufficiently close
to $x_v$, using a smooth chart through $x_v$ and the implicit
function theorem. Since evaluation is locally constant and the
classes in $B\cap\Br\X$ vanish on integral points outside $S$,
we have
\eqn{
 \left(\alpha\longmapsto-\sum_{v\in S}\inv_v\alpha(y_v)\right)
             =\sum_D a_D,\qquad a_D\in\im\rho_D .
}

For each $D$ take a distinct place $v_D\notin S$ and an object
of $D^\circ$ over the residue field with image of Frobenius $a_D$
by Lemma~\ref{lem:frame-frob}. By Lemma~\ref{lem:res-lift} and
the observation following its proof we can lift this object to
an integral point $y_{v_D}$ on $\X$ with intersection multiplicity
one along $D$. By~\eqref{eq:stack-res},
$\inv_{v_D}\alpha(y_{v_D})=a_D(\alpha)$ for $\alpha\in B$.
At all remaining places take integral points of $\mathcal U$.
They exist outside a fixed finite set, which we include in $S$
at the outset, by Lemmas~\ref{lem:uniform-objects}
and~\ref{lem:res-lift}. Thus
$(y_v)_v\in\mathcal U(\Ak)^B$ has image in the given neighbourhood.
}

\eg{
For a finite subset of $\Br\mathcal U$ one must take the
subgroup it generates before intersecting with $\Br\X$. Take
$\X=B\mu_2\times\PP^1_{\Q}$ and $\mathcal U=B\mu_2\times\Gm$.
Let $b=(-1,\tau)$ for the universal torsor $\tau$ and $a=(-1,t)$.
Neither $a$ nor $a+b$ extends, as is seen on the trivial torsor
section at $t=0$. Orthogonality to both implies orthogonality to
$b$. Thus the tuple with torsor $-1$ at the real place and
trivial torsor elsewhere lies in $\X(\A_\Q)$ but cannot be
approximated by points of $\mathcal U(\A_\Q)^{\{a,a+b\}}$.
}

\subsection{Fibrations over the projective line}\label{sec:fibration}

Let $k$ be a number field. By a Hilbert subset we mean the set of
rational points of a nonempty open over which each of a given
finite collection of connected finite \'etale covers has connected
fibre. We use Hilbert irreducibility also for intersections of
such sets.

For a morphism from a smooth Deligne--Mumford stack to a smooth
curve, the multiplicity of a component of a fibre is its coefficient
in the pullback Cartier divisor. Equivalently, it is the order
of a local parameter of the curve at a generic point above that
component in an \'etale chart.

\thm{\label{th:fibration}
Let $f:\X\to\PP^1_k$ be dominant, where $\X$ is a smooth proper
geometrically integral Deligne--Mumford stack over a number field.
Suppose that
\enmt{[(i)]
\item the geometric generic fibre is rationally connected and
simply connected,
\item every closed fibre, with the possible exception of one
$k$-rational fibre, contains a geometrically integral component
of multiplicity one over the residue field of the base point,
\item on a Hilbert subset of $\PP^1(k)$ we have
$\rescl{\X_t(k)}=\X_t(\Ak)^{\EB}$.
}
Then $\pi_1^{\et}(\bar\X)=1$ and
\eqn{
                 \rescl{\X(k)}=\X(\Ak)^{\EB}=\X(\Ak)^{\Br}.
}
}

For varieties the case of at most one nonsplit fibre over a
rational point is due to Harari
\cite[Th\'eor\`eme~4.2.1]{harari94},
\cite[Th\'eor\`eme~3.2.1]{harari97}. See also Harpaz and
Wittenberg \cite[Theorem~9.31]{hw16} for the formulation with
a Hilbert subset. For stacks we shall need to control the
intersection multiplicities at the places where the parameter
specializes to the exceptional point.

\subsubsection{Finite \'etale covers}
We first work over an algebraically closed field of characteristic
zero.

\prop{\label{pr:one-branch}
Let $K$ be such a field and let
$f:\X\to\PP^1_K$ be dominant with $\X$ a smooth proper integral
Deligne--Mumford stack.
Suppose the geometric generic fibre is integral and simply connected.
If in all but at most one fibre the multiplicities of the
components have gcd one, then $\pi_1^{\et}(\X)=1$.
}
\pf{
Put $F=K(t)$. A connected finite \'etale cover of $\X$ is integral
by smoothness. Its generic fibre is obtained from a finite separable
field extension $L/F$ by the descent argument of
Theorem~\ref{th:universal}. At a component of multiplicity $a$ take
the DVR at a generic point over it in an \'etale chart. A local
parameter $\pi$ on the base has order $a$ in this DVR.

Each completion of $L$ above this place is
$K((\pi^{1/e}))$ by tame ramification. After tensoring with
the fraction field of the completed DVR of the chart, each
field factor is unramified by \'etaleness. Thus for its
normalized valuation $v$ we have
\eqn{
               a=v(\pi)=e\,v(\pi^{1/e}),\qquad
                         v(\pi^{1/e})\in\Z .
}
In particular $e\mid a$.
Hence $e=1$ wherever the gcd is one.
Thus the normalization of $\PP^1_K$ in
$L$ is ramified over at most one point. Riemann--Hurwitz gives
$L=F$, as required.
}

\eg{
Let $\mu_m$ act by $z\mapsto\zeta z$ on $\PP^1_K$,
with $m>1$. For $[\PP^1_K/\mu_m]\to\PP^1_K$ given by $t=z^m$,
the geometric generic fibre is a point but the stack has
fundamental group $\mu_m$ since the atlas $\PP^1_K$ is a
simply connected $\mu_m$-torsor. The two fibres at
$0,\infty$ both have multiplicity $m$ on the stack, although
the induced map on coarse curves is an isomorphism.
}

\lemm{\label{lem:sc-special}
Let $f:\mathcal V\to U$ be a smooth proper morphism from a
Deligne--Mumford stack to a smooth integral curve in characteristic
zero with geometrically integral fibres. If the geometric generic
fibre is simply connected, so is every geometric fibre.
}
\pf{
Let $R$ be the completion of the strict henselization of the
base at a geometric closed point, with residue field $\kappa$.
Write $\mathfrak X$ for the family over $R$. For the category
$\operatorname{FinEt}$ of representable finite \'etale covers
we first prove that restriction induces an equivalence
\eqn{
 \operatorname{FinEt}(\mathfrak X)\xrightarrow{\sim}
 \operatorname{FinEt}(\mathfrak X_\kappa).
}

By Gabber's covering theorem \cite[Theorem~1.1]{olssonproper},
take a proper surjection $P\to\mathfrak X$ from a scheme.
For the version with an algebraic space see \cite[0CQ8]{sp}. For
$j=0,1,2$ let $P_j$ be the $(j+1)$-fold fibre product of $P$
over $\mathfrak X$. Each $P_j$ is a proper $R$-scheme, since it
is finite over the corresponding product over $R$ by the finite
diagonal. By the specialization theorem for proper schemes over
a henselian local ring \cite[0A48]{sp},
\eqn{
 \operatorname{FinEt}(P_j)\xrightarrow{\ \sim\ }
 \operatorname{FinEt}((P_j)_\kappa).
}
Thus a cover on the special fibre pulls back to a cover which
lifts on $P_0$. Its descent isomorphism lifts uniquely on $P_1$,
and the cocycle condition follows by faithfulness on $P_2$.

To see that this datum is effective, we use proper surjective
descent for finite \'etale covers of schemes
\cite[Expos\'e~IX, Th\'eor\`eme~4.12]{sga1}. Take an
\'etale scheme atlas $V$ of $\mathfrak X$ and form the
Cartesian square
\eqn{
 \xymatrix{
 P\times_{\mathfrak X}V\ar[r]\ar[d]&P\ar[d]\\
 V\ar[r]&\mathfrak X .
 }
}
By the finite diagonal the left vertical map is a proper
surjection of schemes. Thus we obtain a finite \'etale
cover of $V$. Its two
pullbacks to $V\times_{\mathfrak X}V$ become canonically
isomorphic after pullback along the same proper surjection
over the relation. This isomorphism descends by full
faithfulness, and the cocycle condition follows by faithfulness
over the triple product. \'Etale descent gives the cover of
$\mathfrak X$. The same argument over $\kappa$ and for morphisms
proves the equivalence.

Lift a connected cover of $\mathfrak X_\kappa$ by this equivalence.
The lift is connected, since every nonempty open and closed
component meets the special fibre by properness. It is smooth over
$R$, hence regular and integral. A $\kappa$-point of an \'etale
chart of the lift extends to an $R$-point by smoothness and
Hensel's lemma. Its connected generic fibre is geometrically
connected since Galois permutes the geometric components transitively
and the rational point fixes one component. Thus its degree is
one by the generic hypothesis. For invariance under extension
of algebraically closed fields, apply the same descent argument
to the geometric generic fibre, using \cite[0A49]{sp} on the
three proper schemes of its presentation by a proper surjection.
}

\subsubsection{Specialization of the Brauer group}\label{sec:spec}
We return to the number field $k$. We first give a uniform
bound for the exponent of the Brauer group modulo constants.
Here the base may have arbitrary dimension.

\lemm{\label{lem:exp}
Let $f:\mathcal V\to U$ be smooth and proper with geometrically
integral fibres, where $U$ is a smooth geometrically integral
$k$-variety and $\mathcal V$ is Deligne--Mumford. Suppose the
geometric generic fibre is rationally connected. After shrinking
$U$ there exists $N>0$ such that for all $t\in U(k)$,
\eqn{
 N(\Br\mathcal V_t/\Br_0\mathcal V_t)=0.
}
}
\pf{
As in the proof of Theorem~\ref{th:rc-pi}, take a family of
rational curves on the geometric generic fibre and a generically
finite dominant restriction of the two-point evaluation. They
are defined over a finite extension of $k(U)$. Compose the
restriction with the projection to the product over $k(U)$.
Over a dense open the composite is finite \'etale of degree
$d$, including the extension degree. Indeed we may intersect
the conjugates of the open of finiteness over a normal closure.

Spread out the family
and shrink $U$ so that this open meets every fibre of
$\mathcal V\times_U\mathcal V$ in a dense open. A point of the
generic fibre over a finite extension similarly gives, after
shrinking, a map to $\mathcal V$ from a finite \'etale $U$-scheme
of degree $e>0$.

Fix $t\in U(k)$ and write $V=\mathcal V_t$. Let
$p_i:V\times_k V\to V$ be the two projections. For $\alpha\in\Br V$
the pullbacks of $p_1^*\alpha$ and $p_2^*\alpha$ to the parameter
scheme coincide by the projective bundle formula for the family
of projective lines.
For the representable finite \'etale map $h$ over the open
we have
\eqn{
                        \operatorname{Cor}_h h^*=[d]
                   \quad\text{on the Brauer group}.
}
Indeed the finite direct image is exact and the norm on
$\Gm$ is the product on the $d$ sheets \'etale locally.
Corestriction and Lemma~\ref{lem:stack-res} therefore give
\eqn{
 d(p_1^*\alpha-p_2^*\alpha)=0\qquad\text{in }\Br(V\times_k V).
}
Restrict the second factor to the degree-$e$ scheme above $t$
and take corestriction to $V$. This gives $de\alpha\in\Br_0 V$.
}

\thm{\label{th:spec}
In Lemma~\ref{lem:exp} suppose $U\subset\PP^1_k$ is open and
$H^1(\mathcal V_{\bar\eta},\Q/\Z)=0$ at the geometric generic
point. After shrinking $U$ there are a finite subgroup
$B\subset\Br\mathcal V$ and a Hilbert subset $H\subset U(k)$
such that
\eqn{
 B\longrightarrow\Br\mathcal V_t/\Br_0\mathcal V_t
 \quad\text{is surjective for every }t\in H.
}
}
\pf{
For varieties over the projective line, Harari
\cite[Th\'eor\`eme~2.3.1]{harari97} proves a specialization
isomorphism for unramified Brauer groups modulo constants.
For the surjectivity needed in the fibration method see also
Harpaz and Wittenberg \cite[Proposition~4.1]{hw16}.
For the stack we use Lemma~\ref{lem:exp} and Leray with
finite coefficients. After shrinking, let $U\subset\A^1_k$
and put $n=2N$ with $N$ as in that lemma. For $t\in U(k)$,
write $p_t:\mathcal V_t\to\Spec k$. Given $\alpha\in\Br\mathcal V_t$,
write $N\alpha=p_t^*c$ with $c\in\Br k$. We may choose
$b\in\Br k$ with $nb=2c$. Indeed $2c$ vanishes at infinity.
At the finite places choose a finitely supported family
$(b_v)_v$ in $\Q/\Z$ with $nb_v=\inv_v(2c)$. Its sum is
killed by $n$ by reciprocity. Subtract this sum at one
auxiliary finite place and apply Brauer--Hasse--Noether.
Thus we obtain a representative modulo constants killed by $n$,
since
\eqn{
               n(\alpha-p_t^*b)=2N\alpha-p_t^*(2c)=0 .
}

For $l>0$ we claim that after shrinking $U$ the sheaves
$R^q f_*\mu_l$, $q\le2$, are finite locally constant and
commute with passage to geometric fibres. Let
$V_\bullet$ be the nerve of an affine \'etale atlas of $\mathcal V$
and write $f_p:V_p\to U$. The $V_p$ are schemes, finite over
the corresponding products of the atlas over $U$, since $f$
has finite diagonal. For a geometric point $\bar t$ of $U$,
cohomological descent gives a comparison of first quadrant
spectral sequences
\eqn{
 \ary{{ccc}
 (R^q(f_p)_*\mu_l)_{\bar t}&\Longrightarrow&
             (R^{p+q}f_*\mu_l)_{\bar t}\\
 \downarrow&&\downarrow\\
 H^q((V_p)_{\bar t},\mu_l)&\Longrightarrow&
             H^{p+q}(\mathcal V_{\bar t},\mu_l).
 }
}
The maps $f_p$ need not be proper. Apply constructibility and
generic base change for finite coefficients on schemes
\cite[Th.~finitude, Th\'eor\`eme~1.9]{sga4half}
to all pairs $p+q\le5$. On a common nonempty open the sheaves
on the first page in this range are finite locally constant and
the maps on their stalks are isomorphisms for every $\bar t$.
For the passage to the next page we use
\eqn{
 E_r^{p-r,q+r-1}\xrightarrow{d_r}E_r^{p,q}
          \xrightarrow{d_r}E_r^{p+r,q-r+1}.
}
Thus we need at most one more total degree. On the fourth
page the same assertions hold through total degree two.
In these degrees there are no further differentials.
The finite filtrations on the abutments give
local constancy and base change for $R^q f_*\mu_l$, $q\le2$.
In particular $f_*\mu_l=\mu_l$ by geometric connectedness and
$R^1 f_*\mu_l=0$ by the hypothesis at $\bar\eta$, since over an
algebraically closed field $\mu_l$ is constant cyclic. Here $l$ may be divisible by the orders of the stabilizers.

First do this for $l=n$. Put $\mathcal F_n=R^2f_*\mu_n$ and
use the Leray sequence
\eqn{
 H^2(\mathcal V,\mu_n)\longrightarrow H^0(U,\mathcal F_n)
 \xrightarrow{d_3}H^3(U,\mu_n).
}
We have $H^3(U,\Q/\Z(1))=0$. Indeed localization places it between
\eqn{
 H^3(k,\Q/\Z(1))\quad\text{and}\quad
 \bigoplus_{P\in\A^1_k\setminus U}H^2(k(P),\Q/\Z).
}
For the first group, apply \cite[I, Theorem~4.10(c)]{milneadt}
with all places and coefficients $\mu_d$, then pass to the direct
limit in $d$. Only real places contribute, and at each such place
complex conjugation acts by $-1$, so the degree three group is
$(\Q/\Z(1))/2=0$. For the second group, every residue field
$L=k(P)$ is a number field. With trivial action the sequence
$0\to\Z\to\Q\to\Q/\Z\to0$ gives Tate's vanishing
\eqn{
 H^2(L,\Q/\Z)\simeq H^3(L,\Z)=0
}
by \cite[I, Corollary~4.17]{milneadt}, since $\Q$ has no positive
degree Galois cohomology.

Since $H^0(U,\mathcal F_n)$ is finite, passage to the direct limit
gives a single multiple $m$ of $n$ killing the image of $d_3$
under $H^3(U,\mu_n)\to H^3(U,\mu_m)$. Shrink once more for $l=m$.
This does not change $H^0(U,\mathcal F_n)$ since the map
on fundamental groups induced by a dense open immersion
in $U$ is surjective. For $\mathcal F_m=R^2 f_*\mu_m$ we have
the commutative diagram with exact rows
\eqn{
 \xymatrix{
 H^2(\mathcal V,\mu_n)\ar[r]\ar[d]&H^0(U,\mathcal F_n)
      \ar[r]^-{d_3}\ar[d]&H^3(U,\mu_n)\ar[d]\\
 H^2(\mathcal V,\mu_m)\ar[r]&H^0(U,\mathcal F_m)
      \ar[r]^-{d_3}&H^3(U,\mu_m).
 }
}
Hence for each $s\in H^0(U,\mathcal F_n)$ the image of $s$
lifts to a class $\widetilde s\in H^2(\mathcal V,\mu_m)$.
Let $B$ be the subgroup of $\Br\mathcal V$ generated by the
images of these lifts. It is finite since there are finitely
many $s$ and each image is killed by $m$.

Choose the Hilbert subset on which the finite monodromy group of
$\mathcal F_n$ is preserved, using the connected Galois cover
cut out by its kernel. For $t$ in this Hilbert subset we have
\eqn{
 H^0(U,\mathcal F_n)\xrightarrow{\sim}H^0(k,t^*\mathcal F_n)
       =H^2(\mathcal V_{\bar t},\mu_n)^{\Gal(\kb/k)}.
}
A Kummer lift of an $n$-torsion representative on $\mathcal V_t$
therefore has the same geometric restriction, after enlarging
coefficients, as one of the chosen lifts. Their difference comes
from $H^2(k,\mu_m)$ by Hochschild--Serre since
$H^1(\mathcal V_{\bar t},\mu_m)=0$. The coefficient inclusion
$\mu_n\hookrightarrow\mu_m$ induces the identity on the represented
Brauer classes. This proves surjectivity.
}

\subsubsection{Proof of the fibration theorem}

\pf{[Proof of Theorem~\ref{th:fibration}]
We follow \cite[\S9, proof of Theorem~9.17]{hw16} for the
correction of the local pairings, using~\eqref{eq:stack-res}
at the residue objects. By Proposition~\ref{pr:one-branch} and
Theorem~\ref{th:universal} we have $\pi_1^{\et}(\bar\X)=1$
and $\X(\Ak)^{\EB}=\X(\Ak)^{\Br}$. In view of~\eqref{eq:res-in-D} it suffices
to show that for any $x\in \X(\Ak)^{\Br}$ and any basic neighbourhood
$\Omega$ of $x$ there exists $t$ in the Hilbert subset of (iii)
such that the image of $\X_t(\Ak)^{\EB}$ meets $\Omega$.

We may suppose that the exceptional point is $\infty$. Take
$U=\A^1_k\setminus\{P_1,\ldots,P_s\}$ with
$\mathcal V=f^{-1}(U)$ smooth over $U$ with geometrically
integral fibres. After shrinking $U$, let $B\subset\Br\mathcal V$
and $H\subset U(k)$ be as in Theorem~\ref{th:spec}. Replacing
$H$ by its intersection with the Hilbert subset of (iii) we
may assume that (iii) holds on $H$.

By Lemma~\ref{lem:uniform-objects}, outside a finite set of
places every point of $U(\F_v)$ lifts to $\mathcal V(\F_v)$.

Write $k_i=k(P_i)$ and let $a_i\in k_i$ be the coordinate of
$P_i$. Choose a component $D_i$ as in (ii) and a dense smooth
open $D_i^\circ$ disjoint from the other components where $f$
is smooth. This is possible by flatness over the regular curve
and generic reducedness along this component. Let
\eqn{
 A_i=\rho_{D_i}(\pi_1(D_i^\circ))\subset B^\vee,\qquad
 A_i^g=\rho_{D_i}(\pi_1(D_i^\circ\times_{k_i}\bar k_i)),\qquad
 C_i=A_i/A_i^g .
}
Here $\rho_{D_i}$ is the residue map of the proof of
Theorem~\ref{th:formal}. Denote the induced quotient by
$\theta_i:\Gal(\bar k_i/k_i)\to C_i$. Enlarge $B$ to the finite
subgroup $B'$ generated by $B$ and the pullbacks of
\eqn{
 \beta_{i,\chi}=\Cor_{k_i(t)/k(t)}
       (\chi\circ\theta_i,t-a_i)\in\Br U,\qquad
                \chi\in C_i^\vee .
}
The symbols are unramified on $U$ since $t-a_i$ is a unit there
after scalar extension.

By Theorem~\ref{th:formal} choose $y\in\mathcal V(\Ak)^{B'}$
mapping into $\Omega$. Fix a finite set $S$ containing the
archimedean places, the places specified in $\Omega$, the bad
places for all the above data and the places where $y$ is not
integral on $\mathcal V$. Include the exceptions in
Lemma~\ref{lem:frame-frob} for each $D_i^\circ$ and the places
where the $P_i$ fail to spread out as disjoint finite \'etale
subschemes of the affine line. Then
\eqn{
 \sum_{v\in S}\inv_v\alpha(y_v)=0\qquad(\alpha\in B').
}
By smoothness and local constancy, for $t$ close enough to
$f(y_v)$ at $S$ there are points $y'_v\in\X_t(k_v)$ retaining
these evaluations and all the neighbourhood conditions. Indeed
use the local submersion theorem in charts through $y_v$.

For each $i$ choose a distinct finite place $v_i\notin S$ split
completely in the normal closures over $k$ of the fields cut out
by the $\theta_j$ over $k_j$. Choose a place $w_i$ of
$k_i$ above $v_i$ and impose
\eqn{
                     \ord_{w_i}(t-a_i)=1 .
}
Then Lemma~\ref{lem:frame-frob} allows us to prescribe any
value in $A_i^g$ at $v_i$.

We may ensure $t\in H$ by requiring integral congruences at
finitely many further places away from $S$ and the $v_i$, all
with reduction in $U$. Indeed take a connected Galois cover
dominating the finite covers defining $H$ on a common open.
By Hilbert irreducibility choose a specialization with full group.
For each conjugacy class choose a distinct good prime of that specialization
with the given Frobenius by Chebotarev. Impose its reduction there,
avoiding also the finitely many bad reductions of the chosen point.
The specialization subgroup then meets every conjugacy class.
It is the full group since a transitive action on more than one
coset has a fixed-point-free element by counting fixed points.

It remains to impose conditions at the poles of $t$. Let $D$ be
a geometric component of multiplicity $r$ of the fibre at infinity.
Take a smooth point of $D_{\rm red}$ away from the other components.
In an \'etale scheme chart at this point we have
\eqn{
                      1/t=u z^r
}
with $u$ a unit and $z$ part of a system of \'etale coordinates.
The point, chart and equation are defined over a number field.
Choose a rational prime $p$ outside all places used so far,
split completely in a common normal closure over $\Q$ of this
field, $k$ and all the fields used for the $v_i$. Take $p$ good
for the chart and formula~\eqref{eq:stack-res} after this base
change, with $p\nmid rn$, where $n>0$ kills $B$.
For each $v\mid p$ use a chosen reduction of the point and put
\eqn{
 t=p^{-M}a,\qquad rn\mid M,\quad M>0,\qquad
            a^{-1}\equiv\bar u\pmod v.
}
The unit condition uses the value at the chosen point at $v$.
Keeping the other coordinates fixed at lifts of their residues,
put $z=p^{M/r}w$. The equation $a^{-1}=u w^r$ now has the simple
root $w=1$ modulo $v$, since the dependence of $u$ on $w$ is
constant modulo $v$. Hensel's lemma in the \'etale chart gives
an integral lift $y'_v$ on the fibre at $t$.
Its order of intersection with the reduced component is $M/r$.
Thus \eqref{eq:stack-res} gives zero on $B$. All the vertical
classes also vanish there by complete splitting.

We can satisfy all conditions with $t$ integral away from $S$
and the places over $p$. Indeed shrink the finite local conditions
to balls. For each $M$ the corresponding conditions on $a$,
including integrality elsewhere, give a translate of a fixed
fractional ideal by the Chinese remainder theorem, since $p$
is a unit at the other prescribed places. The lattice in the
archimedean product has bounded covering radius independent of
the translate. Hence we may arrange simultaneously
\eqn{
       a=p^M f(y_v)+O(1),\qquad t=f(y_v)+O(p^{-M})
                    \quad (v\mid\infty).
}
It suffices to take $M$ sufficiently large and divisible by $rn$.

Fix such a $t$. At places outside $S$ and $p$ where $t$ reduces
into $U$, choose
integral lifts over $t$ by the smooth residue point property
above and Lemma~\ref{lem:res-lift}.
At each remaining place $v$ the reduction lies on a unique $P_i$
and selects a unique degree-one place $w$ of $k_i$ above $v$
with $m_v=\ord_w(t-a_i)>0$. Write $T_i$ for this finite set of
places $v$, including $v_i$. All other factors of the norm of
$t-a_i$ are units at $v$.

By Lemma~\ref{lem:frame-frob} we may choose a residue
object in $D_i^\circ$ with any value $g_v\in A_i$
above $\theta_i(\operatorname{Frob}_w)$. Apply
Lemma~\ref{lem:res-lift} to the smooth locus of the model of $f$
over $\cO_v$ with $s=t$. The lift over this fixed parameter has
the chosen reduction up to isomorphism, so it gives the prescribed
$g_v$. Over the chosen completion a local equation of the
component is $t-a_i$ up to a unit. By~\eqref{eq:stack-res}
the evaluation vector on $B$ is therefore $m_vg_v$.

Apply reciprocity to $\beta_{i,\chi}(t)\in\Br k$. The sum on $S$
is zero, the terms over $p$ vanish, and elsewhere the local
invariant of the corestriction is the sum of the invariants above
the place. The unramified symbol formula gives
\eqn{
 0=\sum_{v\in T_i}m_v\chi(\theta_i(\operatorname{Frob}_w))
       \qquad(\chi\in C_i^\vee).
}
Thus $a_i'=\sum_{v\in T_i}m_vg_v$ maps to zero in $C_i$.
Since $a_i'\in A_i^g$ and $v_i$ splits completely in the
chosen fields, Lemmas~\ref{lem:frame-frob} and~\ref{lem:res-lift}
allow us to prescribe $g_{v_i}-a_i'$ at $v_i$ over the same $t$.
As $m_{v_i}=1$, the new lifts satisfy
\eqn{
 \sum_{v\in T_i}\inv_v\alpha(y'_v)=
       \sum_{v\in T_i}m_vg_v(\alpha)-a_i'(\alpha)=0
            \qquad(\alpha\in B).
}
The sets $T_i$ are disjoint, so we obtain a tuple orthogonal
to $B$.
Outside $S$ every lift is integral on the model of $\X$,
including at the auxiliary places and those above $p$. Away
from $S$ and $p$ the lifts are integral on the model of the
fibre obtained by pulling back along $t$. Thus the tuple belongs
to $\X_t(\Ak)$ and maps into $\Omega$.

Since $t\in H$, by Theorem~\ref{th:spec} and reciprocity this
tuple belongs to $\X_t(\Ak)^{\Br}$. By Lemma~\ref{lem:sc-special} and
Theorem~\ref{th:universal} we have $\X_t(\Ak)^{\Br}=\X_t(\Ak)^{\EB}$.
Now (iii) and continuity of $\X_t(\Ak)\to\X(\Ak)$ give a
point of $\X_t(k)$ with image in $\Omega$.
}

\cor{\label{cor:fib-weighted}
Let $f:\X\to\PP^1_k$ be as in Theorem~\ref{th:fibration},
assuming only (ii) among the three conditions. If the geometric generic
fibre is a product of positive-dimensional weighted projective
stacks, then $\rescl{\X(k)}=\X(\Ak)^{\EB}=\X(\Ak)^{\Br}$.
}
\pf{
The geometric product is rationally connected and simply connected
by Section~\ref{sec:weighted}. Its presentation descends to a
finite extension of $k(t)$ and spreads out over an open of the
normalization of the base in that extension. Thus every geometric
fibre over a smaller open is the same product. Apply
Corollary~\ref{cor:weighted-products} and Theorem~\ref{th:fibration}.
}

\subsubsection{Several nonsplit fibres}

We now use the fibration theorem of Harpaz, Wei and Wittenberg
\cite[Corollary~4.7]{hww22}. Its application to a nonproper
variety allows us to keep the integral conditions on the stack.

Let $f:\mathcal V\to\PP^1_k$ be dominant, with $\mathcal V$ a
smooth separated geometrically integral Deligne--Mumford stack
of finite type over $k$. Suppose that the geometric generic
fibre $F$ is integral and that for every closed point $m$
there is an irreducible component $D_m$ of $\mathcal V_m$
of multiplicity one. Let $L_m$ be the field of definition
over $k(m)$ of a geometric component of $D_m$, i.e.\ the
fixed field of its stabilizer. Put
\eqn{
 N=\{m:L_m\ne k(m)\},\qquad r=\sum_{m\in N}[k(m):k].
}
The set $N$ is finite by geometric integrality of the general
fibre. We use \emph{almost abelian} in the sense of
\cite[Definition~9.4]{hw16}.

\thm{[cf.~Theorem~\ref{th:intro-fibration-components}]\label{th:fibration-components}
Suppose that $H^1(F,\Q/\Z)=0$ and $\Br F$ is finite.
Assume one of the following conditions.
\enmt{[(i)]
\item $r\le2$.
\item $r=3$ and $[L_m:k(m)]=2$ for all $m\in N$ with at most
one exception, which must be a rational point.
\item Over $k=\Q$, either all points of $N$ are rational or
we have $r=3$ with two points in $N$.
\item Each $L_m/k(m)$ for $m\in N$ is cyclic or almost
abelian but nonabelian. Moreover $N\subseteq\PP^1(k)$, or
$k=\Q$ and $N$ consists either of a single cubic point or of
one imaginary quadratic point and any number of rational points.
\item $r=4$ and $[L_m:k(m)]=2$ for every $m\in N$.
}
For every Hilbert subset $H\subseteq\PP^1(k)$, writing
$i_t:\mathcal V_t\to\mathcal V$ for the inclusion, we have
\eq{\label{eq:components-hilbert}
 \rescl{\bigcup_{t\in H}i_t\bigl(\mathcal V_t(\Ak)^{\Br}\bigr)}
                   =\mathcal V(\Ak)^{\Br}.
}
In particular, in Theorem~\ref{th:fibration} one may replace
{\rm(ii)} by the above hypothesis on the components of
$\X_m$ and any of {\rm(i)--(v)}. With this replacement, if
the fibres on a Hilbert subset satisfy arithmetic purity,
so does $\X$.
}

\pf{
By \cite[Proposition~6.5]{bls16} there is a succession of
blowups $b:\mathcal W\to\mathcal V$ in smooth centres such
that $\mathcal W$ has quasi-projective coarse space. As in the
proof of Theorem~\ref{th:scheme-reduction}, take the open
$p:U\to\mathcal W$ of a projective bundle on which the
stabilizers are trivial, with complement of codimension at
least two in every geometric fibre. Indeed we may use two
copies of a faithful bundle plus a trivial summand in each
copy, by \cite[Theorem~1.9]{oo25faithful}. The coarse space
of the projective bundle is quasi-projective by
\cite[Lemma~2.8]{bls16}, so $U$ is a smooth quasi-projective
variety. Put $q=bp$. By Lemmas~\ref{lem:blowup}
and~\ref{lem:integral-lines} and Proposition~\ref{pr:big-bundle},
\eqn{
                  q\bigl(U(\Ak)^{\Br}\bigr)=\mathcal V(\Ak)^{\Br}.
}
Over the geometric generic point $\bar\eta$ we again have
blowups in smooth centres, omitting the empty ones. Thus
$U_{\bar\eta}$ is integral. By purity and the projective
bundle formula pullback induces isomorphisms
\eqn{
 H^1(F,\Q/\Z)\xrightarrow{\ \sim\ } H^1(U_{\bar\eta},\Q/\Z),
 \qquad \Br F\xrightarrow{\ \sim\ }\Br U_{\bar\eta}.
}

Omitting blowups in divisors, $b$ is an isomorphism at the
generic points of the $D_m$. The inverse image under $p$ of
the strict transform of $D_m$ is irreducible, and its geometric
components correspond equivariantly to those of $D_m$.
Indeed $p$ is smooth and surjective with geometrically
integral fibres. Over each integral component, every
component upstairs dominates it by openness, and there
is only one by irreducibility over the generic point.
Smooth pullback preserves the multiplicity in the Cartier
divisor of a local parameter at $m$. We may therefore use
the same $L_m$ for $fq$, since for an integral variety the
algebraic closure of the ground field in its function field
is the field of definition of a geometric component.

Choose $\infty$ as in \cite[Remark~4.8(i)]{hww22} for $fq$.
For any finite set $M$ of closed points of $\A^1_k$, the
set $M'$ of \cite[Corollary~6.2]{hww22} is $M\cap N$.
For all the auxiliary extensions and scalars of
\cite[Corollary~4.7]{hww22}, Conjecture~$\mathrm F_+$ there
holds in {\rm(i)--(iii)} by \cite[Corollary~6.2 and
Theorem~6.9]{hww22}.

In {\rm(iv)} suppose first that $M'$ consists of rational
points. We verify {\rm(HH1)} of \cite[\S9.2.1]{hw16} for
the forms $\lambda-a_m\mu$, $m\in M'$, by
\cite[Proposition~13.2]{kai26}. Take $0\ne d\in\cO_k$
such that $d a_m\in\cO_k$ for all $m\in M'$. Apply this
proposition to
\eqn{
  \lambda-d a_m\nu,\qquad (\lambda_v,\mu_v/d)
            \quad\text{as local data},\qquad \mu=d\nu .
}
At a real place with $\mu_v\ne0$ prescribe the sign of $\nu$ to be that of
$\mu_v/d$ and approximate $d\lambda_v/\mu_v$ by $\lambda/\nu$.
If $\mu_v=0$, take $\lambda/\nu$ large positive and $\nu$
of the sign of $\lambda_v$. Thus $\lambda\lambda_v+\mu\mu_v>0$.
At a complex place we need only approximate the ratio in
$\PP^1$. The finite approximations and integrality outside
the prescribed set of places follow at once, and each form
is a unit there except at one place where it is a uniformizer.
Now apply \cite[Corollary~6.7]{hww22}.

Over $\Q$ use \cite[Corollary~6.8]{hww22} for the cubic
point. For the
imaginary quadratic point, the homogeneous polynomials for
$M'$ are pairwise nonproportional linear forms and a quadratic
form of negative discriminant if this point belongs to $M'$.
Thus hypothesis {\rm(HH1)} holds by Achenjang and Woo
\cite[Lemma~9.5 and Remark~9.6]{aw26}, and we apply
\cite[Corollary~6.7]{hww22}.

In {\rm(v)} we use the argument of Wei, Xu and Zhu
\cite[Theorems~1.4 and~1.6(iii)]{wxz25}. If the degree of
$M'$ is less than four, apply \cite[Corollary~6.2]{hww22}.
Otherwise by \cite[Definition~3.1 and Remark~3.2]{hww22}
the auxiliary variety $W$ is given over $\kb$, after rescaling,
by
\eqn{
 x_i y_i=\lambda-a_i\mu,\quad (x_i,y_i)\ne(0,0)
       \quad(1\le i\le4),\qquad (\lambda,\mu)\ne(0,0),
}
where the $a_i$ are distinct. Without the open conditions,
eliminating $\lambda,\mu$ over $k$ gives the affine cone
over an intersection of two quadrics in $\PP^7$. Indeed the
right hand sides before rescaling give an injective linear
map $k^2\to\prod_{m\in N}k(m)$, and we project the tuple
of norms to its cokernel.

All geometric fibres over $(\lambda,\mu)$ have dimension four,
and the generic one is geometrically integral. Hence the
intersection is geometrically integral, since it is a complete
intersection of dimension six on the cone and has no vertical
component. The two open conditions remove sets of codimension
at least two. The pencil over $\kb$ consists of the quadrics
\eqn{
       \sum c_i x_i y_i=0,\qquad \sum c_i=\sum a_i c_i=0 .
}
Since a general member is smooth, the projective intersection
is not a cone. Every member has at least three nonzero
coefficients. A singular point of the intersection must
therefore have at least three pairs of coordinates zero.
The remaining product vanishes too, so there are only
finitely many such points and $W$ is smooth. By
\cite[Theorem~1.6(iii)]{wxz25}, $W$ satisfies strong
approximation off any finite place. Apply
\cite[Proposition~6.1]{hww22}.

Now \cite[Corollary~4.7]{hww22} gives~\eqref{eq:components-hilbert}
for $U$. The approximation is in the restricted product,
since in Step~4 of the proof of \cite[Theorem~4.1]{hww22}
the points outside the enlarged finite set are integral lifts
on the chosen model. Project by $q$, using functoriality of
the pairing on each fibre and closedness of the Brauer--Manin
set on $\mathcal V$.

Finally let $\X$ satisfy {\rm(i)} of Theorem~\ref{th:fibration}
and the hypotheses on components. Then
$\pi_1^{\et}(\bar\X)=1$ by Proposition~\ref{pr:one-branch}.
Take $\mathcal V=\X$ or remove a closed substack of codimension
at least two. All the $D_m$ retain their generic points.
By the proof of Lemma~\ref{lem:rc-fin} on the geometric
generic fibre of $\X$ and by purity, $F$ satisfies the two
cohomological hypotheses. After shrinking the base, the
fibres of $\X$ are geometrically simply connected by
Lemma~\ref{lem:sc-special}, and the removed set has codimension
at least two in each fibre. Thus the Brauer--Manin sets in
\eqref{eq:components-hilbert} agree with the \'etale
Brauer--Manin sets by Theorem~\ref{th:universal} and purity.
Apply the density hypothesis on the Hilbert subset to obtain
the two assertions.
}

\subsection{Fibrations over weighted projective stacks}\label{sec:weighted-fib}

Let $\mathcal P=\mathcal P(a_0,\ldots,a_n)$, $n\ge1$, and let
$U=\A^{n+1}_k\setminus\{0\}\to\mathcal P$ be the usual atlas.
For $u\in U(k)$ write $[u]$ for the corresponding object and
$\X_{[u]}=\X\times_{\mathcal P,[u]}\Spec k$ for the $2$-fibre.
We allow a common divisor of the weights.

We first prove the following special case of
Theorem~\ref{th:weighted-purity} with $E=\varnothing$. Under the
additional assumption (iii) below, specialization can be made
on the complement of a single coordinate hyperplane. We shall
use the construction of the covers and the approximation lemma
also in the general case.

\thm{\label{th:weighted-fib}
Let $f:\X\to\mathcal P$ be a proper surjection from a smooth
proper geometrically integral Deligne--Mumford stack over a number
field $k$. Suppose that
\enmt{[(i)]
\item there is a closed substack $\Sigma\subset\mathcal P$ such that
$\Sigma$ and $f^{-1}(\Sigma)$ have codimension at least two in
their respective ambient stacks,
\item over $\mathcal P\setminus\Sigma$ the morphism $f$ is smooth
with geometrically integral fibres, and the geometric generic
fibre is rationally connected,
\item over the generic point of each codimension two component
of $\Sigma_{\kb}$ there is a geometric point at which $f$ is smooth,
\item on a Hilbert subset of $U(k)$ we have
$\rescl{\X_{[u]}(k)}=\X_{[u]}(\Ak)^{\EB}$.
}
Then $\rescl{\X(k)}=\X(\Ak)^{\EB}$.
}

\subsubsection{The fundamental group of a fibre}

Assume (i) and (ii) of Theorem~\ref{th:weighted-fib} and put
\eqn{
 \mathcal P'=\mathcal P\setminus\Sigma,\quad
 U'=U\times_{\mathcal P}\mathcal P',\quad
 \X'=f^{-1}(\mathcal P'),\quad
 \cZ=\X\times_{\mathcal P}U'.
}
We have a Cartesian diagram
\eqn{
 \xymatrix{
 \cZ\ar[r]\ar[d]&\X'\ar[d]^f\\
 U'\ar[r]&\mathcal P'.
 }
}
The horizontal arrows are $\Gm$-torsors. To compare the
fundamental groups of $\cZ$, $\X'$ and the geometric fibres
of the vertical maps we use the following local triviality
over the complex numbers.

Let $h:\mathcal Y\to S$ be a smooth proper morphism from
a smooth separated Deligne--Mumford
stack to a smooth variety over $\C$. The associated differentiable
stack is locally a product over $S(\C)$. Indeed, choose a
Riemannian metric by \cite[Theorem~5.4]{hepworthflows}. In a
real coordinate box about $s$ lift each coordinate vector field
by the orthogonal complement of $\ker dh$ in \'etale charts.
The lifts agree on the relation. Multiply by a smooth function
pulled back from the box, equal to one on a smaller box and
compactly supported in the first, and extend by zero. The support
on the underlying space of $\mathcal Y$ is compact by properness,
as one sees by taking a proper surjection from a scheme as in
Lemma~\ref{lem:sc-special} and using analytic properness for
schemes. By \cite[Theorem~5.13 and Proposition~5.11]{hepworthflows}
the lifts have flows with the composition law up to isomorphism.
Starting on the fibre at $s$, use the flows in coordinate order
for the respective coordinate differences. They project to
coordinate translations on the smaller box by uniqueness of
ordinary integral curves. Using the opposite times in reverse
order gives an inverse up to $2$-isomorphism, also with the times
varying over the box.

Thus we may apply \cite[Lemma~4.1 and Theorems~3.19, 5.2, 7.4]{noohifib}
to the associated topological stacks, using the fibre of $h$ in the
homotopy sequence and in the cohomology spectral sequence.
For fundamental groups we take profinite completions by
\cite[Corollary~20.5]{noohitop}. For finite constant coefficients
we use \cite[Corollary~5.14]{carchedietale}. Equivalently one
can apply comparison on the nerve of a separated \'etale scheme
atlas and use cohomological descent. The latter argument also
gives invariance of finite coefficient cohomology under extension
of algebraically closed fields of characteristic zero. For proper stacks we use Lemma~\ref{lem:sc-special}
and its proof for invariance of the fundamental group. For the
auxiliary nonproper stacks we compute the fundamental groups
over $\C$ and apply the preceding comparison to cohomology with
finite coefficients. The restriction maps used below are all
induced by algebraic morphisms.

\prop{\label{pr:central}
Under (i) and (ii) of
Theorem~\ref{th:weighted-fib}, let $F$ be a geometric fibre of
$f$ over $\mathcal P'$. With compatible base points we have
an exact sequence
\eqn{
 1\longrightarrow C_m\longrightarrow\pi_1^{\et}(F)
 \longrightarrow\pi_1^{\et}(\bar\X)\longrightarrow1
}
of finite groups, where $C_m$ is central cyclic of order $m$.
}
\pf{
Work over $\C$. The complement of $U'$ in affine space has
complex codimension at least two. Thus $U'(\C)$ is connected
and $\pi_1$ and $\pi_2$ vanish. Indeed perturb paths and filling
discs of real dimensions at most three, relative to their boundary,
to be transverse to a finite smooth stratification of the complement.
The homotopy sequence of the left vertical map gives
\eqn{
         \pi_1^{\rm top}(F)\xrightarrow{\sim}
                       \pi_1^{\rm top}(\cZ).
}
This includes the geometric generic fibre by embedding an algebraic
closure of $k(U)$ into $\C$ over $k$ and using the resulting complex
point. Thus the completed group is finite by Theorem~\ref{th:rc-pi}.

The upper horizontal map $\cZ\to\X'$ is the complement of the zero section of
$f^*\cO_{\mathcal P}(-1)$. Its homotopy sequence gives
\eqn{
 \Z\longrightarrow\pi_1^{\rm top}(\cZ)
 \longrightarrow\pi_1^{\rm top}(\X')\longrightarrow1.
}
Indeed the pullback of the bundle to any space is locally trivial.
The first image is central since the action of $\C^\times$ on
$\cZ$ maps the two commuting factors on fundamental groups
to this image and the whole group. After completion the quotient
by the closure of the first image is the completion of the quotient,
by the universal property of finite quotients. Finally finite
\'etale covers extend uniquely across the omitted locus of $\bar\X$
by purity on an \'etale atlas and descent
\cite[Expos\'e~X, Th\'eor\`eme~3.1]{sga1}.
}

\subsubsection{A family of simply connected covers}
For a line bundle $L$ write $L^\times$ for the complement of
its zero section. Let $m$ be as in Proposition~\ref{pr:central}.

\lemm{\label{lem:root-fibre}
Let $p:\mathcal W\to\X$ be a $k$-form of the geometric universal
cover with $\mathcal W(\Ak)\ne\varnothing$. Put
$M=(fp)^*\cO_{\mathcal P}(-1)$. There is an isomorphism
$L^{\otimes m}\simeq M$ over $k$ such that, for
\eqn{
 \mathcal T=L^\times\longrightarrow M^\times
 =\mathcal W\times_{\mathcal P}U\longrightarrow U,
}
the composite $g$ has geometrically integral and geometrically simply connected
fibres over $U'$. Each $\mathcal T_u\to\X_{[u]}$
there is representable finite \'etale. Scaling $L^\times$ by
$\lambda$ scales $u_i$ by $\lambda^{ma_i}$.
}
\pf{
Over $U'$ the pullback of $p$ to $\cZ$ is geometrically
connected with geometric fundamental group $C_m$ by
Proposition~\ref{pr:central} over $\C$. Removing the restriction to $U'$
preserves this assertion for $M^\times$ by (i) and purity.
Localization at the zero section, with the normalization of
Lemma~\ref{lem:stack-res}, and homotopy invariance give
\eqn{
 0\to H^1(\ol{M^\times},\mu_m)\to\Z/m
 \xrightarrow{1\mapsto c_1(M)} H^2(\bar{\mathcal W},\mu_m),
}
since $H^1(\bar{\mathcal W},\mu_m)=0$. The first group has
order $m$ by the computation over $\C$ and invariance of finite
coefficient cohomology. Thus $M$ has a geometric $m$th root, unique up to
isomorphism since $\Pic(\bar{\mathcal W})[m]=0$. Since $\mathcal W(\Ak)\ne\varnothing$, the Hochschild--Serre
sequence as in the proof of Lemma~\ref{lem:weighted-split} gives
\eqn{
 \Pic\mathcal W\xrightarrow{\sim}
            (\Pic\bar{\mathcal W})^{\Gal(\kb/k)} .
}
Hence the root descends to a line bundle $L$ over $k$ and
$L^{\otimes m}\simeq M$ over $k$.

The power map on punctured bundles is finite \'etale of degree
$m$ with geometrically connected source. Thus over $\C$ both $\mathcal T$ and
its restriction $\mathcal T'$ over $U'$ have trivial \'etale
fundamental group, again by purity. The latter is smooth proper over $U'$
by composition with the finite \'etale maps to $\cZ$.
The homotopy sequence over $U'(\C)$ gives connected fibres since
the base is simply connected, and identifies their topological
fundamental groups with that of the total stack since $\pi_2=0$.
Taking completions and using invariance for the proper fibres
gives the assertion. The scaling follows from
the power map and the weights of the atlas.
}

\subsubsection{Specialization away from a hyperplane}

Put $\mathcal T'=g^{-1}(U')$, $U^0=U'\cap\{u_0\ne0\}$ and
$\mathcal T^0=g^{-1}(U^0)$. We shall shrink the open of
specialization in the base, but take the classes on the
whole of $\mathcal T^0$.

\lemm{\label{lem:fixed-spec}
Assume (i)--(iii) and keep the notation of Lemma~\ref{lem:root-fibre}.
There is a finite subgroup $B\subset\Br\mathcal T^0$ mapping onto
$\Br\mathcal T_u/\Br_0\mathcal T_u$ for every rational $u$ of a
dense open of $U^0$. Given $e\in U'(k)$ with $e_0=0$, we may require
\eqn{
 (\partial_D\alpha)|_{\mathcal T_e}=0\quad(\alpha\in B),
 \qquad D=g^{-1}(U'\cap\{u_0=0\}).
}
}
\pf{
Fix $d>0$. We first prove that for $u\in U^0(k)$
\eq{\label{eq:fixed-comp}
 H^2(\ol{\mathcal T^0},\mu_d)
 \xrightarrow{\sim} H^2(\ol{\mathcal T_u},\mu_d),
 \qquad
 H^1(\ol{\mathcal T^0},\mu_d)=(\Z/d)[u_0].
}
The generator in degree one is the Kummer class of $u_0$.
Work over $\C$ with coefficients $R=\Z/d$ after choosing a
primitive root. Put $V=\C^\times\times\C^n$ and
$Z=V\setminus U^0(\C)$. Purity gives $H^i_Z(V,R)=0$ for $i<4$
and
\eqn{
 H^3(V\setminus Z,R)\simeq H^4_Z(V,R)
 \simeq\bigoplus_{\codim_V Z_j=2}R
}
for the irreducible components $Z_j$ of $Z$. Indeed $V$ retracts
onto a circle. Remove the singular loci, intersections and
higher codimension components, whose union has real codimension
at least six and hence vanishing support cohomology through
degree five by smooth stratification. Apply the Thom isomorphism
to the remaining disjoint smooth components. The coordinates
are restrictions to the bounding three-spheres of small transverse
complex two-balls. In particular $H^2(V\setminus Z,R)=0$ and
degree one comes from the first coordinate.

In the cohomology spectral sequence of $g$ over $V\setminus Z$
the fibre has $H^1=0$ and the local system in degree two is
constant since it extends over $U'(\C)$. Thus it suffices to show that the following differential
vanishes
\eqn{
 d_3^{0,2}:H^2(\mathcal T_u(\C),R)
 \longrightarrow H^3(V\setminus Z,R),
}
where cohomology is that of the topological stack.
For each $Z_j$ choose a general smooth point away from the other
components. By (iii) the map $g$ is smooth at some point above it,
since $g$ factors through the surjective finite \'etale cover of
$\X\times_{\mathcal P}U$ in Lemma~\ref{lem:root-fibre}.
An \'etale chart and the analytic submersion theorem give a local
section. On the transverse sphere the pullback in degree three
is therefore injective. The image of the differential restricts
to zero there by naturality, since any class hit by this
differential pulls back to zero. This proves its vanishing on
all components. The edge maps give \eqref{eq:fixed-comp}, which
is Galois equivariant by its algebraic description.

By Proposition~\ref{pr:rc-cover} and Lemma~\ref{lem:exp} take
$d=2N$ as in the proof of Theorem~\ref{th:spec}, so every class
modulo constants on the indicated rational fibres has a
$d$-torsion representative. We claim that for some multiple $l$ of $d$, in the diagram
\eqn{
 \xymatrix{
 H^2(\mathcal T^0,\mu_l)\ar[d]\\
 H^2(\ol{\mathcal T^0},\mu_l)^{\Gal(\kb/k)}&
 H^2(\ol{\mathcal T^0},\mu_d)^{\Gal(\kb/k)}\ar[l]
 }
}
the image of the horizontal arrow is contained in the image
of the vertical arrow. In Hochschild--Serre the two possible differentials
out of bidegree $(0,2)$ have targets $H^2(k,\Z/d)$ and a quotient
of $H^3(k,\mu_d)$. For $d\mid l$ the coefficient inclusion sends
$[u_0]_d$ to $(l/d)[u_0]_l$. Thus the direct limits of the
ambient targets vanish by
\eqn{
 H^2(k,\Q/\Z)=H^3(k,\Q/\Z(1))=0
}
as in Theorem~\ref{th:spec}. First kill the images of $d_2$ at
one common multiple, then those of $d_3$ at a further multiple.
There are no incoming differentials. Take the Brauer images of
lifts of the resulting invariant classes. They generate a finite
group. By \eqref{eq:fixed-comp} a Kummer lift on a rational fibre
agrees geometrically with one of these lifts after increasing
coefficients. Their difference comes from the field by
Hochschild--Serre on the fibre, whose geometric $H^1$ vanishes.

Finally $D$ is a smooth geometrically integral divisor of
$\mathcal T'$ by Lemma~\ref{lem:root-fibre}. The residue is
defined on all of $D$ by Lemma~\ref{lem:stack-res}.
Since $\mathcal T_e$ is geometrically simply connected,
$H^1(k,\Q/\Z)\to H^1(\mathcal T_e,\Q/\Z)$ is an isomorphism.
If $\chi_\alpha$ corresponds to the restricted residue, replace
each generator by
\eqn{
                \alpha-(\chi_\alpha,u_0).
}
This kills the restricted residue and changes the specialization
on a rational fibre only by a constant. Take $B$ generated by
the modified classes.
}

\subsubsection{Approximation in the complement of a closed subset}
Let $Y=\A^{n+1}\setminus U'$. It contains the origin and is
invariant under the action of $\Gm$ with weights $h_i=ma_i$.
Choose $e\in U'(k)$ with $e_0=0$. This is possible since
$\codim(Y)\ge2$. The proof of the next lemma
applies to any such $Y$ and positive weights $h_i$.

\lemm{\label{lem:weighted-sieve}
Outside a fixed finite set of places use models of $U',Y,e$.
Let $S$ contain this set and the infinite places. Prescribe
open boxes about $z_v\in U^0(k_v)$ for $v\in S$, and a Hilbert
subset of $U^0(k)$. There is a parameter $u$ in the Hilbert
subset lying in the finite boxes and, at infinity, in positive
real translates of the boxes under the weights $h_i$. For every
$v\notin S$ we have
\eqn{
 u\in U'(\cO_v),\qquad
 \ord_v(u_0)>0\ \Longrightarrow\ u\bmod v=e\bmod v .
}
}
\pf{
Spread out the weighted action and exclude finitely many places
so every slice of $Y$ at a nonzero first coordinate over a residue
field has a point of its complement in the ambient affine
$n$-space over that field. Indeed over an algebraic closure all
these slices are translates of the slice at $1$, of codimension
at least two or empty. The dimensions persist after spreading
out, and the number of points is uniformly bounded by the
degree bound for affine varieties times the field size to the
power of the dimension.

As in the proof of Theorem~\ref{th:fibration} we may impose
the Hilbert conditions by congruences at additional good places,
with reduction in $U^0$. At these places we take boxes giving
these congruences. Shrink all finite boxes to
products of balls. As in Lemma~\ref{lem:weighted-density}, choose
$b\in k^\times$ in the first balls, integral away from the
prescribed places, with $R^{-h_0}b$ in the first boxes at infinity
for some large positive $R$. Take an integer $q>1$ sufficiently
close to $1$ at the prescribed finite places. Put
\eqn{
 u_0=bq^{h_0 N},\qquad R_N=Rq^N .
}
At the primes outside $S$ dividing $bq$ impose $u_i\equiv e_i$
for $i\ge1$. At all remaining unprescribed places $u_0$ is a unit.

Write $Y_b\subset\A^n$ for the slice at $b$. Choose a nonzero
polynomial $F$ vanishing on $Y_b$ and a nonzero vector
$c\in\cO_k^n$ on which the highest homogeneous part of $F$ is
nonzero. The projection of $Y_b$ along $c$ is not dense in the
quotient affine space. Thus there is a nonzero polynomial $G$
vanishing on $Y_b$ and constant along lines parallel to $c$.
For the empty slice take $F=G=1$. Clear denominators.

Exclude from the sieve all rational primes below the places
already used, those with $p\le [k:\Q]\deg F+1$, and those
below the finitely many places where the leading coefficient
in direction $c$ is not a unit or the two vanishing assertions
do not spread out. At every still unprescribed place above
these primes choose reductions avoiding $Y$ for the given $u_0$,
using the slice property. These choices may depend on $N$ but
the moduli are fixed.

For $1\le i\le n$ choose $x_i$ satisfying the finite conditions,
integral elsewhere, with
\eqn{
 x_i=R_N^{h_i}z_{i,v}+O(1)\quad(v\mid\infty).
}
Indeed the possible values form translates of fixed fractional
ideals. Set $w_i=q^{-h_iN}x_i$. We can require $G(w)\ne0$ by
bounded independent shifts of the $x_i$ in the respective ideals,
since a nonzero polynomial cannot vanish on a product of sets
each of size greater than its degree.

Put $h=\min_{1\le i\le n}h_i$. Let $J$ be the product of
sufficiently high powers of the excluded rational primes.
For an integer $1\le t\le T_N=\lfloor q^{hN/2}\rfloor$ put
\eqn{
 u_i=x_i+Jtq^{(h_i-h)N}c_i\quad(1\le i\le n).
}
All finite prescriptions persist, and $R_N^{-h_i}u_i$ tends to
$z_{i,v}$ at infinity for $i\ge1$. Outside the excluded primes,
scaling by $q^{-N}$ reduces the avoidance condition to
\eqn{
                 w+Jtq^{-hN}c\notin Y_b\pmod v .
}
Failure implies $G(w)\equiv0\bmod v$. At each such place the
polynomial $F(w+Jtq^{-hN}c)$ in $t$ has unit leading coefficient.
Thus at most $D_0=[k:\Q]\deg F$ classes of integers are forbidden
per rational prime.

The absolute norm of the numerator ideal of $G(w)$ is at most
$\exp(O(N))$. Indeed the denominators divide a fixed integer
times $q^{O(N)}$ and all archimedean absolute values are bounded.
Hence the number $r$ of rational primes to consider is
$O(N/\log N)$ by the lower bound $r!$ for their product.
If $\nu_p\le D_0$ classes are forbidden, inclusion-exclusion
and the Chinese remainder theorem count the allowed integers as
\eqn{
 T_N\prod_p(1-\nu_p/p)+O((1+D_0)^r).
}
Since every prime under consideration is greater than $D_0+1$,
each factor is at least $1/(D_0+1)$. The quotient of the main
term by $(1+D_0)^r$ is therefore at least
\eqn{
 T_N(1+D_0)^{-2r}=
 \exp\bigl(\tfrac12 hN\log q+o(N)\bigr),
}
which tends to infinity. For large $N$ we obtain the required $t$.
}

\subsubsection{Application to the fibration}

\pf{[Proof of Theorem~\ref{th:weighted-fib}]
By \eqref{eq:res-in-D} it suffices to approximate
$x\in \X(\Ak)^{\EB}$ in a basic restricted neighbourhood $\Omega$.
By Proposition~\ref{pr:central} and Theorem~\ref{th:universal},
take $p:\mathcal W\to\X$ and $w\in \mathcal W(\Ak)^{\Br}$ above $x$.
Apply Lemmas~\ref{lem:root-fibre} and~\ref{lem:fixed-spec},
choosing $e$ as in Lemma~\ref{lem:weighted-sieve}.
Intersect the Hilbert subset in (iv) with the open of
specialization in Lemma~\ref{lem:fixed-spec}.

Consider the open immersions
\eqn{
 \mathcal T^0\hookrightarrow L^\times\hookrightarrow
                 Q=\mathbf P_{\mathcal W}(\cO\oplus L).
}
The zero section sends
$w$ to $Q(\Ak)^{\Br}$ by functoriality. Apply Theorem~\ref{th:formal}
to $\mathcal T^0\subset Q$ and $B$ to obtain
$y\in\mathcal T^0(\Ak)^B$ mapping into $\Omega$ via
$Q\to\mathcal W\to\X$.

Choose a finite set $S$ including the infinite places, those
specified in $\Omega$, the bad places of the models and classes,
the exceptions of Lemma~\ref{lem:weighted-sieve} and
\eqref{eq:stack-res}, and the places where $y$ is not integral
on $\mathcal T^0$. Trivializing the corresponding finite
torsors, spread out the vanishing of the restricted residues
on $\mathcal T_e$. By Lemma~\ref{lem:uniform-objects} we may
also assume that
\eqn{
          \mathcal T'(\F_v)\longrightarrow U'(\F_v)
                     \quad\text{is surjective for }v\notin S .
}

At $S$ choose boxes about $g(y_v)$ so that each parameter in
them admits a local lift retaining the evaluations of $B$ and
the prescribed neighbourhoods on $\X$. This follows by smoothness
in scheme charts as in Theorem~\ref{th:fibration}. At infinity
we may use any positive weighted translate of these boxes.
Indeed scaling on $L^\times$ leaves the image on $\mathcal W$
unchanged, and each evaluation is constant along the path of
positive scalars in $\mathcal T^0$.

Choose $u$ by Lemma~\ref{lem:weighted-sieve} and take these local
lifts at $S$. Outside $S$ use the residue objects just obtained
and Lemma~\ref{lem:res-lift} over the prescribed integral parameter
$u$. Where $u_0$ is a unit the lifts are integral on $\mathcal T^0$.
Elsewhere outside $S$ their reductions belong to the fibre at
the reduction of $e$. Thus for $\alpha\in B$ and such a lift $y'_v$,
\eqn{
 \inv_v\alpha(y'_v)=
 \ord_v(u_0)\,(\bar y_v^{\prime *}\partial_D\alpha)
                  (\operatorname{Frob}_v)=0
}
by \eqref{eq:stack-res} and Lemma~\ref{lem:fixed-spec}.
All these lifts are integral on the model of $\mathcal T_u$
over the ring of $S$-integers and map to integral objects of $\X$.
Since the sum of the original evaluations on $S$ vanishes,
we obtain $y'\in\mathcal T_u(\Ak)^B$ mapping into $\Omega$.
By Lemmas~\ref{lem:fixed-spec} and~\ref{lem:root-fibre},
reciprocity and Theorem~\ref{th:universal} we have
\eqn{
             y'\in \mathcal T_u(\Ak)^{\Br}=\mathcal T_u(\Ak)^{\EB}.
}
Its image in $\X_{[u]}(\Ak)$ belongs to $\X_{[u]}(\Ak)^{\EB}$ by pullback
of finite torsors and Brauer classes. The map to $\X(\Ak)$ is
continuous in the restricted topology since it extends to models
away from finitely many places. Now (iv) gives a rational object
mapping into $\Omega$.
}

\cor{\label{cor:weighted-curve-fib}
Under (i)--(iii) of Theorem~\ref{th:weighted-fib}, suppose the
geometric generic fibre has dimension at most one. Then
$\rescl{\X(k)}=\X(\Ak)^{\EB}$.
}
\pf{
In dimension one the family of lines in Definition~\ref{def:stackrc}
descends to a finite extension of $k(U)$ and spreads out over
an open of the normalization of $U'$ in that extension.
After shrinking, the parameter schemes have smooth geometrically
integral fibres and the evaluation remains dominant on each
geometric fibre. Indeed its constructible image contains an open
meeting every fibre after shrinking. Removing the image of the
discarded closed subset under the finite normalization map gives
a dense open of $U'$. Apply Corollary~\ref{cor:all-curves}.
In dimension zero each geometric fibre on $U'$ is the classifying
stack of a finite group, with universal cover a point. Every
$k$-form of this point is a point, so Theorem~\ref{th:universal}
gives (iv) also in this case.
}

\subsection{Fibrations over a general base}\label{sec:general-fibration}

Let $\mathcal B$ be smooth, separated, geometrically integral
and Deligne--Mumford of finite type over $k$. Consider a morphism
$a:\mathcal B\to\mathcal H$ to an affine gerbe of finite
type over $k$ with the following properties.
\enmt{[(a)]
\item The geometric fibre is a smooth integral quasi-projective
variety satisfying~\eqref{eq:trivial-Y}.
\item For each $\eta\in\mathcal H(k)$ put
$U=\mathcal B_\eta$, $H=\Aut(\eta)$.
For every $H^\circ$-invariant open $W\subseteq U$ with
complement of codimension at least two we have
\eq{\label{eq:fib-arch}
                \ol{W(k)H_\infty^+}^{\,\rm res}=W(\Ak).
}
}
For example we can use the torsors and comparisons of
Theorem~\ref{th:flag-tower}, by~\eqref{eq:two-vanish},
\eqref{eq:upic}, \eqref{eq:arch-lift} and
Proposition~\ref{pr:geometric-torsor}. For a geometric
presentation as in Theorem~\ref{th:positive} we always use
the morphism obtained from that presentation when we speak
of its associated gerbe.

We allow nonproper $\mathcal B$ in~\eqref{eq:property-P}.
The converse of the following lemma is
Corollary~\ref{cor:P-equivalence}.

\lemm{\label{lem:P-lift}
If $\mathcal B$ has quasi-projective coarse space and satisfies
\eqref{eq:cover-fin} and~\eqref{eq:property-P}, the
morphism constructed in the proof of Theorem~\ref{th:single-torsor}
satisfies (a) and (b).
}
\pf{
It remains to prove (b). Take the isogeny
$L=T\times G\to H^\circ$ of the proof of
Theorem~\ref{th:one-equivalence}. As shown there, each almost
simple factor of $G$ is noncompact at infinity. For each $d$ we have
\eqn{
 [W/L_d]\subseteq[U/L_d]\longrightarrow[U/H^\circ]
                           \longrightarrow\mathcal B .
}
The first arrow between the quotients of $U$ is a finite
gerbe and the second is a geometrically connected finite
\'etale cover. Since the complement of $[W/L_d]$ has
codimension at least two, \eqref{eq:property-P} gives
\eqref{eq:ap} for $[W/L_d]$. The last part of the proof of
Theorem~\ref{th:one-equivalence} now gives~\eqref{eq:fib-arch}
with $Y=U$. It uses only these equalities for the opens
of $[U/L_d]$.
}

\thm{\label{th:fib-stack}
Let $a:\mathcal B\to\mathcal H$ satisfy (a) and (b). Let
$f:\X\to\mathcal B$ be a proper surjection with $\X$ smooth
geometrically integral and Deligne--Mumford. Let
$\mathcal V\subseteq\X$ be open with complement of codimension
at least two. Suppose the following conditions hold.
\enmt{[(i)]
\item Over $\mathcal B^0=\mathcal B\setminus\Sigma$, where
$\Sigma$ is closed of codimension at least two, the morphism
$f$ is smooth with geometrically integral fibres. Its
geometric generic fibre $F$ is rationally connected.
\item Either $f^{-1}(\Sigma)$ has codimension at least two
or $F$ is simply connected.
\item For each $\eta\in\mathcal H(k)$, on a Hilbert subset
of $U(k)$ we have
\eqn{
           \rescl{\mathcal V_{[u]}(k)}=\mathcal V_{[u]}(\Ak)^{\EB},
       \quad [u]\text{ the image of }u\text{ in }\mathcal B(k).
}
}
Then $\rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}$.
}

In (iii) all fibres are $2$-fibres. On a dense open of
the base the complement of $\mathcal V$ has fibre codimension
at least two. Thus arithmetic purity on the fibres in (iii)
suffices for arithmetic purity on $\X$. If the deleted set
does not dominate the base, it suffices to assume the equality
on the proper fibres themselves.

We take the lift in~\eqref{eq:family-lift} and specialize
the full Brauer group of the simply connected covers.
When the presentation is as in Theorem~\ref{th:positive}
we give another proof by specialization along polynomial
maps in Section~\ref{sec:poly}.

\subsubsection{Simultaneous covers of the fibres}

\lemm{\label{lem:family-cover}
Let $U$ be a smooth integral variety over $\kb$ and let
$g:\cZ\to U$ be a smooth proper morphism from a
Deligne--Mumford stack with geometrically integral fibres.
Suppose that $\pi_1^{\et}(U)=1$ and $H^2_{\et}(U,C)=0$
for every finite abelian group $C$. If the geometric
generic fibre has finite fundamental group, restriction
induces for every geometric fibre $\cZ_{\bar u}$
an isomorphism
\eqn{
        \pi_1^{\et}(\cZ_{\bar u})\xrightarrow{\ \sim\ }
                                    \pi_1^{\et}(\cZ).
}
}
\pf{
Let $\cZ'\ra\cZ$ be a finite \'etale cover. We first show that
$\pi_0(\cZ'/U)$ is finite \'etale over $U$. Let $R$ be the
strict henselization of $U$ at $\bar u$. By the proof of
Lemma~\ref{lem:sc-special} we have an equivalence
\eqn{
 \operatorname{FinEt}(\cZ'_R)\xra{\sim}
                     \operatorname{FinEt}(\cZ'_{\bar u}).
}
Indeed, the argument by descent along a proper surjection from
a scheme and \cite[0A48]{sp} applies to $R$ in any dimension.
Taking morphisms to the constant cover with two elements, we
see that every open and closed substack of $\cZ'_{\bar u}$
lifts uniquely to $\cZ'_R$. The decomposition into components
therefore extends to an \'etale neighbourhood of $\bar u$.
After shrinking, each member has geometrically connected fibres
by the local triviality over $\C$ recalled before
Proposition~\ref{pr:central} and invariance under extensions of
algebraically closed fields. By uniqueness these decompositions
give the asserted finite \'etale sheaf. When the family and
the cover are defined over $k$, uniqueness gives descent
to $k$. The assertion can also be checked on a smooth atlas
of the base.

If $\cZ'$ is connected, so is $\pi_0(\cZ'/U)$. Thus
$\pi_1^{\et}(U)=1$ gives $\pi_0(\cZ'/U)=U$. Since
$\cZ'_{\bar u}$ is then connected, we have a surjection
\eqn{
              \pi_1^{\et}(\cZ_{\bar u})\longrightarrow
                       \pi_1^{\et}(\cZ).
}
The fibre fundamental groups are isomorphic
by the comparison used in Proposition~\ref{pr:central},
embedding also a geometric generic point into $\C$.
Write $A$ for their common finite group.

Consider the stack on $U_{\et}$ of finite \'etale covers
of $\cZ$ whose restrictions are universal covers of
the geometric fibres, with isomorphisms over $\cZ$.
It is a finite gerbe. Indeed over a strict henselization
one can extend a universal cover of the closed fibre by
the preceding equivalence. The cover spreads out to an
\'etale neighbourhood, where it has connected fibres of
degree $|A|$, hence is universal on them. Isomorphisms and
automorphisms extend in the same way, giving locally the
constant automorphism group $A$. For passage to the limit
it suffices to use finite presentation on the first three terms
of the nerve of a scheme atlas.

Since $\pi_1^{\et}(U)=1$, the $\operatorname{Out}(A)$-torsor
of identifications of the band with the band of $A_U$ is
trivial. As in the proof of Theorem~\ref{th:finite-gerbes},
the obstruction to an equivalence with $BA_U$ inducing a
fixed identification belongs to $H^2_{\et}(U,Z(A))=0$.
Hence there is a finite \'etale cover of $\cZ$ whose
restriction to $\cZ_{\bar u}$ is universal. The kernel of
$\pi_1^{\et}(\cZ_{\bar u})\ra\pi_1^{\et}(\cZ)$ acts trivially
on the fibre of this cover, hence is trivial.
}

For $\eta\in\mathcal H(k)$ in Theorem~\ref{th:fib-stack}
consider the $2$-Cartesian squares
\eqn{
 \xymatrix{
 \cZ_{\mathcal V}\ar@{^{(}->}[r]\ar[d]&
 \cZ\ar[r]\ar[d]& U\ar[r]\ar[d]&\Spec k\ar[d]^\eta\\
 \mathcal V\ar@{^{(}->}[r]&\X\ar[r]^f&
 \mathcal B\ar[r]^a&\mathcal H .
 }
}
We denote restriction to $\mathcal B^0$ by a superscript $0$.
Since $\cZ\to\X$ is smooth, every geometric component of
$\cZ$ meets $\cZ^0$, which is geometrically integral by (i).
Thus $\cZ$ is smooth and geometrically integral. By purity
$\bar U^0$ satisfies~\eqref{eq:trivial-Y}, so
$H^2(\bar U^0,\mu_n)=0$ for every $n$ by Kummer. By
Theorem~\ref{th:rc-pi} and Lemma~\ref{lem:family-cover}
we obtain the first isomorphism below. The second follows
by purity if $\codim_\X f^{-1}(\Sigma)\ge2$. Otherwise the
middle group is trivial by (ii) and surjects onto the last
one by normality. Thus
\eq{\label{eq:family-pi}
       \pi_1^{\et}(F)\simeq\pi_1^{\et}(\ol{\cZ^0})
                     \simeq\pi_1^{\et}(\bar{\cZ}).
}

Let $x\in\mathcal V(\Ak)^{\EB}$. By Theorem~\ref{th:gerbe-descent}
applied to $\mathcal V\to\mathcal H$, for some $\eta$ we have
a lift $z\in\cZ_{\mathcal V}(\Ak)^{\EB}$. Its image in
$\cZ(\Ak)^{\EB}$ gives, by Theorem~\ref{th:universal},
a form of the geometric universal cover of $\cZ$, a torsor
under a finite \'etale $k$-group $G$. Applying
Lemma~\ref{lem:all-torsors} over $\cZ_{\mathcal V}$ we obtain
a class in $H^1(k,G)$ such that $z$ lifts to the corresponding
twist with the \'etale Brauer--Manin obstruction. Denote the
twist over $\cZ$ by $p:\mathcal T\to\cZ$ and the lift by
\eq{\label{eq:family-lift}
    w\in \mathcal T_{\mathcal V}(\Ak)^{\EB}\subseteq
            \mathcal T_{\mathcal V}(\Ak)^{\Br},\qquad
           \mathcal T_{\mathcal V}=p^{-1}\cZ_{\mathcal V}.
}
This construction of $p$ works for any nonempty open
$\mathcal V\subseteq\X$. In particular it applies to the opens
in Proposition~\ref{pr:section-param}. The morphism
\eqn{
                 g:\mathcal T^0\longrightarrow U^0
}
is smooth proper with geometrically integral, geometrically
simply connected fibres by~\eqref{eq:family-pi}. Its
geometric generic fibre is rationally connected by
Proposition~\ref{pr:rc-cover}.

After specialization on the given base we can enlarge
$\Sigma$ to ensure that $\mathcal V$ meets
every geometric fibre over $\mathcal B^0$. The complement
of the image there of $\mathcal V^0$ is closed and its
inverse image is contained in the deleted set. Smoothness
therefore gives the required codimension on both base and
total space over $\mathcal B^0$, preserving (i) and (ii).

\subsubsection{Specialization and the transgression in degree two}

\lemm{\label{lem:spec-atlas}
With the notation of~\eqref{eq:family-lift}, put $K=\kb$
and let $\ol{\mathcal F}$ be the geometric generic
fibre of $g$. Then
\eqn{
 K[\ol{\mathcal T^0}]^\times=K^\times,\qquad
 \Pic\ol{\mathcal T^0}\simeq\Pic\ol{\mathcal F},\qquad
 \Br\ol{\mathcal T^0}\simeq\Br\ol{\mathcal F}
}
by restriction. The Picard group is a lattice and the
Brauer group is finite. Over a dense open of $U^0$ and
for every rational point $u$ of that open, specialization induces
an isomorphism of finite groups
\eqn{
 \Br\mathcal T^0/\Br_0\mathcal T^0
         \xrightarrow{\ \sim\ }\Br\mathcal T_u/\Br_0\mathcal T_u .
}
}
\pf{
Write $S=\bar U^0$, $L=K(S)$, $\mathcal F$ for the fibre
over $L$ and $P=\Pic\ol{\mathcal F}$. By
Lemma~\ref{lem:rc-fin} and Kummer, $P$ is a lattice.
We claim that the action of $\Gal(\overline L/L)$ on
$P$ is trivial.

Write $g_S:\ol{\mathcal T^0}\to S$ for the base change of $g$.
For $n\ge1$, apply Lemma~\ref{lem:two-stalk} and
Theorem~\ref{th:two-direct} to $g$ and $B^2\mu_n$. Taking
the sheaf of connected components and pulling back to $S$,
we obtain a finite locally constant
sheaf $R^2g_{S,*}\mu_n$ whose formation commutes with base change.
It is constant since $\pi_1^{\et}(S)=1$ by~\eqref{eq:trivial-Y}
and purity. In particular the action on its geometric generic
stalk is trivial. By the equivariant Kummer injection
\eqn{
             P/n\hookrightarrow H^2(\ol{\mathcal F},\mu_n)
}
the action on $P/n$ is trivial for every $n$. This proves
the claim since $\bigcap_{n\ge1}nP=0$.

We claim that $\Br L\to\Br\mathcal F$ is injective.
Let $\alpha$ lie in the kernel and let $s\in S$ have
codimension one. After shrinking $S$ about $s$ we may assume
that $D=\ol{\{s\}}$ is smooth and $\alpha$ is defined on
$S\setminus D$. Its pullback vanishes on a dense open by
spreading out, hence on the inverse image of $S\setminus D$
by Lemma~\ref{lem:stack-res}. Compatibility of residues with
smooth pullback gives
\eqn{
  g_s^*\partial_s(\alpha)=0\quad\text{in}\quad
  H^1(\mathcal T_s,\Q/\Z).
}
Since $\mathcal T_s$ is geometrically connected,
$g_s^*:H^1(k(s),\Q/\Z)\to H^1(\mathcal T_s,\Q/\Z)$
is injective. Thus $\alpha$ is unramified on the original
$S$ and $\alpha=0$ by purity and $\Br S=0$.

The Hochschild--Serre sequence
\eqn{
 0\longrightarrow\Pic\mathcal F\longrightarrow
 P^{\Gal(\overline L/L)}\longrightarrow\Br L
 \longrightarrow\Br\mathcal F
}
therefore gives $\Pic\mathcal F=P$.
Every such line bundle extends to the total space by
spreading out and the extension argument of
Lemma~\ref{lem:stack-res}. Every vertical prime divisor is
the pullback of a prime divisor on $S$ by smoothness and
geometric integrality of the fibres. Since $\Pic S=0$ this
proves
$\Pic\ol{\mathcal T^0}\simeq P$. For units use
proper geometrically integral fibres and $K[S]^\times=K^\times$.
By Theorem~\ref{th:rc-pi} and Lemma~\ref{lem:rc-fin}
applied to the geometric generic fibre of the cover,
$\Br\ol{\mathcal F}$ is finite.

By~\eqref{eq:trivial-Y} and Kummer, $S$ is geometrically
simply connected and $H^2(S,\mu_n)=0$ for all $n$.
Thus its geometric second type is trivial by Postnikov
lifting. Take $s\in S(K)$ and descend $s$ to a finite
extension of $k$. By the geometric assertion of
Theorem~\ref{th:proper-two}, the inclusion of the fibre
at $s$ induces an equivalence on the second types, hence
an isomorphism on $H^2(-,\mu_n)$. For every geometric
point $\bar t$ of $S$, restriction factors as
\eqn{
 H^2(\ol{\mathcal T^0},\mu_n)\longrightarrow
 H^0(S,R^2g_{S,*}\mu_n)\xra{\sim}
 H^2(\mathcal T_{\bar t},\mu_n).
}
The first map is the edge map. The second is an isomorphism
by constancy and base change. Taking $\bar t=s$ shows that
the first map is an isomorphism. Taking the geometric generic
point gives
\eq{\label{eq:third-edge}
 H^2(\ol{\mathcal T^0},\mu_n)\xra{\sim}
                        H^2(\ol{\mathcal F},\mu_n).
}
Kummer and the Picard isomorphism give the assertion on
the geometric Brauer groups.

For a rational point $u$ of $U^0$
write $\Gamma=\Gal(\kb/k)$ and omit the coefficients $\mu_n$.
Since geometric $H^1$ vanishes in both cases, the
Hochschild--Serre sequences give the commutative diagram
\eqn{
 \xymatrix@C=1em{
 0\ar[r]&H^2(k)\ar[r]\ar@{=}[d]&
 H^2(\mathcal T^0)\ar[r]\ar[d]&
 H^2(\ol{\mathcal T^0})^\Gamma\ar[r]^{d_3}\ar[d]^{\sim}&
 H^3(k)\ar@{=}[d]\\
 0\ar[r]&H^2(k)\ar[r]&
 H^2(\mathcal T_u)\ar[r]&
 H^2(\ol{\mathcal T_u})^\Gamma\ar[r]^{d_3}&H^3(k)
 }
}
with exact rows. Hence
\eqn{
     H^2(\mathcal T^0,\mu_n)
                \xrightarrow{\ \sim\ } H^2(\mathcal T_u,\mu_n).
}
In particular restriction on Brauer groups is surjective
by Kummer. On the dense open where the fibres are
geometrically rationally connected, the map of geometric
Picard groups is an isomorphism as well. Indeed by
spreading out a family of rational curves we have such
an open, and the geometric Picard groups there are lattices.
The map is injective modulo every $n$ by the cohomology
isomorphism. For $\ell$ a sufficiently large prime, finiteness
of the two geometric Brauer groups and Kummer give
\eqn{
 \operatorname{rk}\Pic Z=\dim_{\F_\ell}H^2(Z,\mu_\ell)
 \qquad (Z=\ol{\mathcal T^0},\ \ol{\mathcal T_u}).
}
Thus the ranks coincide, which proves the claim.

If a Brauer class becomes constant on the rational fibre
it is geometrically trivial on the total space by the
same cohomology comparison and the Picard isomorphism.
By naturality of the injections of the algebraic Brauer
quotients into $H^1(k,P)$, it was already constant there.
Finiteness follows from finiteness of $H^1(k,P)$ for a
lattice and of the geometric Brauer group.
}

\pf{[Proof of Theorem~\ref{th:fib-stack}]
Take $x,\eta,p,w$ as in~\eqref{eq:family-lift} and fix a
basic neighbourhood $\Omega$ of $x$. By Lemma~\ref{lem:spec-atlas}
choose a finite subgroup $C\subset\Br\mathcal T^0$ whose
image generates the Brauer group modulo constants on each
rational fibre over a dense open. Enlarge $\Sigma$ as above
so that $\mathcal V$ meets every remaining fibre and
restrict $C$ accordingly. Apply Theorem~\ref{th:formal} to
$\mathcal T^0_{\mathcal V}\subseteq\mathcal T_{\mathcal V}$
with the image of $C$ on the open. Indeed $w$ is orthogonal
to all the classes in this image extending to
$\mathcal T_{\mathcal V}$ by~\eqref{eq:family-lift}.
Writing $q:\mathcal T^0_{\mathcal V}\to\mathcal V$ for
the natural map, we thus obtain
\eqn{
          \xi\in\mathcal T^0_{\mathcal V}(\Ak)^C,\qquad
                            q(\xi)\in\Omega .
}

Take a finite set $S$ including the infinite places and
all the conditions of $\Omega$, so that $\xi$ is integral
outside $S$, the data have good models there, and $C$
evaluates trivially on integral objects there. We may also
suppose that at every $v\notin S$ every integral point of
$U^0$ lifts to an integral object of
$\mathcal T^0_{\mathcal V}$, by Lemmas~\ref{lem:uniform-objects}
and~\ref{lem:res-lift}. At $S$ take open neighbourhoods
of the images of $\xi_v$ in $U^0(k_v)$ on which local
lifts exist with the same evaluations and meeting the
conditions of $\Omega$, by smoothness and local constancy.

At infinity we may translate the neighbourhoods by
$H_\infty^+$. Indeed fix a lift over $k_v$ and denote by $z$
its image in $\cZ^0_{\mathcal V}$. Form the Cartesian square
\eqn{
 \xymatrix{
        D\ar[r]\ar[d]&(\mathcal T^0_{\mathcal V})_{k_v}\ar[d]^p\\
        H_{k_v}\ar[r]_-{h\mapsto zh}&(\cZ^0_{\mathcal V})_{k_v}.
 }
}
The finite \'etale cover on the left has a point above the
identity. Since the map on local points is proper and a local
homeomorphism, every path starting at the identity lifts
from this point. The evaluations are constant on the lift
and its image in $\mathcal V(k_v)$ is unchanged.

We may impose (iii) together with the dense open of
specialization and the condition that $\mathcal V_{[u]}$
have complement of codimension at least two. To impose a
Hilbert condition, take a connected Galois cover of an open
of $U$. For each conjugacy class of its group choose a
distinct good place outside $S$ and prescribe this class
as the Frobenius of the reduction of the parameter.

For the existence of these places we use the first argument
of Lemma~\ref{lem:frame-frob}, which applies to conjugacy
classes without commutativity. More explicitly use a
closed point with connected fibre, obtained by Noether
normalization and Hilbert irreducibility. Chebotarev on
its residue field gives places of absolute degree one
outside any prescribed finite set with each required class.
Reduce the closed point and lift the residue parameter by
smoothness. Indeed if the specialization subgroup $J$ of
the Galois group $G_1$ meets every conjugacy class, then
\eqn{
          \#(G_1/J)^g\ge1\quad(g\in G_1),\qquad
          \sum_{g\in G_1}\#(G_1/J)^g=\#G_1
}
by transitivity. Taking $g=1$ gives $J=G_1$. Apply this
argument to the Galois closures of all the covers.
At each new place take the residue neighbourhood inside
the integral points of $U^0$. Even if there are no covers,
we may require reduction into the prescribed dense open
at one further good place, using the same argument for
the identity cover.

By~\eqref{eq:fib-arch} applied to $U^0$ there is a
$u\in U^0(k)$ satisfying the finite local conditions, integral
outside $S$ and lying in the prescribed translates at infinity.
By construction $u$ satisfies all the Hilbert conditions.
The lifts above $u$ give a point of $\mathcal T_u(\Ak)^C$
integral on the open above $\mathcal V$ outside $S$.
It is orthogonal to $\Br\mathcal T_u$ by specialization and
reciprocity. Since $\mathcal T_u$ is geometrically simply
connected, this point belongs to $\mathcal T_u(\Ak)^{\EB}$.
Its image in $\X_{[u]}(\Ak)^{\EB}$ is adelic on
$\mathcal V_{[u]}$. By Proposition~\ref{pr:open-purity}
and (iii) it belongs to
\eqn{
 \mathcal V_{[u]}(\Ak)\cap\X_{[u]}(\Ak)^{\EB}
      =\mathcal V_{[u]}(\Ak)^{\EB}
      =\rescl{\mathcal V_{[u]}(k)} .
}
Hence a point of $\mathcal V_{[u]}(k)$ maps into $\Omega$.
The other inclusion is~\eqref{eq:res-in-D}.
}

\subsubsection{The classical conjecture for the total space}

\thm{[The classical conjecture for the total space, cf.~Theorem~\ref{th:intro-variety-fibration}{\rm(iii)}]\label{th:variety-fibration}
Let $f:X\to B$ be a dominant morphism of smooth projective
geometrically integral varieties over $k$. Suppose that
\enmt{[(i)]
\item $B$ is geometrically rationally connected and
satisfies~\eqref{eq:property-P},
\item the geometric generic fibre $F$ is rationally connected
and $f$ is smooth with geometrically integral fibres over
$B^0=B\setminus\Sigma$, where $\Sigma$ is closed and
$\codim_B\Sigma\ge2$,
\item $\mathrm{CT}(X_t/k)$ holds for $t$ in a Hilbert subset
of $B^0(k)$.
}
Then $\mathrm{CT}(X/k)$ holds. More precisely, for any closed
$E\subset X$ with $\codim_X E\ge2$ and $f(E)\ne B$, put
$V=X\setminus E$. Then
\eq{\label{eq:variety-fibration}
            \rescl{V(k)}=V(\Ak)\cap X(\Ak)^{\Br}.
}
}

\pf{
By Lemma~\ref{lem:rc-fin} we have~\eqref{eq:cover-fin} for $B$.
Take $a:B\to\mathcal H$ as in Theorem~\ref{th:single-torsor}.
By Lemma~\ref{lem:P-lift} it satisfies (a) and (b) of
Section~\ref{sec:general-fibration}. Both $\bar B$ and $F$
are simply connected by
\cite[Corollary~4.18]{debarre01}. In particular condition
(ii) of Theorem~\ref{th:fib-stack} holds irrespective of
the codimension of $f^{-1}(\Sigma)$.

For $\eta\in\mathcal H(k)$ the morphism
$p:U=B_\eta\to B$ is a torsor under $\Aut(\eta)$, which
is connected by Theorem~\ref{th:single-torsor}(i).
Shrink the open defining the Hilbert subset in (iii) so
that it misses $f(E)$ and all the fibres over it are
geometrically rationally connected. Its connected finite
\'etale covers remain connected on pullback by $p$, since
$p$ is smooth and surjective with geometrically integral
fibres. Thus (iii) pulls back to a Hilbert condition on $U$.
For $u\in U(k)$ satisfying this condition and $t=p(u)$ we have
$V_t=X_t$. Since every finite \'etale torsor on $X_t$ comes
from $k$, we obtain
\eqn{
 V_t(\Ak)^{\EB}=X_t(\Ak)^{\Br}=\ol{X_t(k)}.
}
Theorem~\ref{th:fib-stack} gives
$\rescl{V(k)}=V(\Ak)^{\EB}$. By \cite[Corollary~1.3]{ghs},
$X$ is geometrically rationally connected. Thus
$X(\Ak)^{\EB}=X(\Ak)^{\Br}$, and Proposition~\ref{pr:open-purity}
gives~\eqref{eq:variety-fibration}. Take $E=\varnothing$.
}

\cor{\label{cor:variety-bases}
In Theorem~\ref{th:variety-fibration} we may take for $B$
any of the following varieties.
\enmt{[(a)]
\item Over $\kb$, $B$ is a product of smooth integral weighted
complete intersections as in Theorem~\ref{th:weighted-ci-purity},
with $n_i\ge N(\mathbf d_i)$. The isomorphism is one of
stacks, so the factors have trivial stabilizers.
\item $B$ is a smooth cubic hypersurface of dimension at
least three satisfying $\mathrm{CT}(B/k)$, in particular
of dimension at least $15$, or at least $10$ if $k$ is
totally imaginary.
\item $B$ is obtained from a projective space by successive
blowups in smooth centres.
}
We may also take $B=B_m$ in a tower of dominant morphisms
of smooth projective geometrically integral varieties
\eqn{
             B_m\to B_{m-1}\to\cdots\to B_0
}
with $B_0$ as in {\rm(a)--(c)}. At each step assume that
the geometric generic fibre is rationally connected, that
the morphism is smooth with geometrically integral fibres
off a closed subset whose codimension and that of its inverse
image are at least two, and that over the rational points of
a dense open the fibres are as in {\rm(a)--(c)}.

In all these cases~\eqref{eq:variety-fibration} holds if,
in place of {\rm(iii)}, each $X_t$ on a Hilbert subset is
as in Theorem~\ref{th:intro-third-retract} or is a smooth
compactification of a homogeneous space of a connected linear
group whose geometric stabilizer has supersolvable group of
components for the outer Galois action.
}

\pf{
In (a) apply Theorem~\ref{th:weighted-ci-purity}. In (b)
the hypersurface is Fano, hence geometrically rationally
connected by \cite[Theorem~0.1]{kmm92}. In (c) $B$ is
geometrically rational. In both cases $\bar B$ is simply
connected, so it suffices to check arithmetic purity on
finite gerbes over $B$. This follows from
Theorems~\ref{th:cubic-third} and~\ref{th:retract-gerbes},
respectively. For the tower apply Lemma~\ref{lem:rc-fin},
Theorem~\ref{th:iterate-fibration} and
\cite[Corollary~1.3]{ghs} successively.

For the last assertion we may suppose that $X_t$ is
geometrically rationally connected. In the first case
the projections
\eqn{
       J_3(X_t)\longrightarrow J_2(X_t)
                  \longrightarrow X_t(\Ak)^{\Br}
}
are surjective and take the closure of the diagonal onto
the closure of the diagonal by Theorems~\ref{th:third-topology},
\ref{th:joint-obstruction} and~\ref{th:joint-density}(i).
Thus Theorem~\ref{th:intro-third-retract} gives (iii).
In the second case apply \cite[Corollary~4.7]{hw24sup}.
}

\subsection{Iteration, products and restriction of scalars}

We first compare~\eqref{eq:property-P} on the base and on
an open whose complement has codimension at least two.

\lemm{\label{lem:big-P}
Let $j:\mathcal B'\to\mathcal B$ be the inclusion of an open
with complement of codimension at least two. Then
\eqref{eq:cover-fin} holds on $\mathcal B'$ if and only
if it holds on $\mathcal B$. Under these conditions
$\mathcal B'(\Ak)^{\EB}$ is dense in $\mathcal B(\Ak)^{\EB}$, and each of
arithmetic purity and~\eqref{eq:property-P} holds on
$\mathcal B'$ if and only if it holds on $\mathcal B$.
}

\pf{
The first assertion follows from purity for finite
\'etale covers, Picard and Brauer groups, applied also to
the covers.

We recall why~\eqref{eq:cover-fin} passes to
a finite gerbe over a geometrically connected finite
\'etale cover. Over $\kb$ pull the gerbe back to the
geometric universal cover. This does not change its
universal cover. The fundamental group of the pullback
is a quotient of a relative stabilizer by descent of the
orbits of finite covers. Thus it is finite, and the
universal cover is itself a finite gerbe over the simply
connected base as in Lemma~\ref{lem:ci-cover}. Its Picard
group modulo pullback is finite by restriction to a fibre.
For the Brauer group use Leray for the gerbe $q$ so obtained.
The sheaves $R^iq_*\Gm$ for $i=1,2$ are finite locally
constant. Indeed on a trivialization with group $A$ the
geometric stalks are
\eqn{
                 \Hom(A,\kb^*),\qquad H^2(A,\kb^*),
}
respectively. Indeed group cohomology in
positive degrees is killed by $|A|$ and the Kummer sequence
reduces these computations locally to finite coefficients.
Thus the kernel on $H^2$ is finite, and the cokernel is
finite by finiteness with finite coefficients. This proves
the assertion on torsion.

Let $\mathcal V$ be any open of $\mathcal B$ with
complement of codimension at least two. Given
$x\in \mathcal V(\Ak)^{\EB}$, lift it by Theorem~\ref{th:universal}
to $y\in \mathcal Y(\Ak)^{\Br}$ on a form of the geometric
universal cover of $\mathcal V$. Take a finite subgroup
of $\Br\mathcal Y$ surjecting modulo constants, by
Lemma~\ref{lem:commutator-br} with $N=1$. Apply
Theorem~\ref{th:formal} with this group on the inverse
image $\mathcal Y'$ of $\mathcal V\cap\mathcal B'$.
By purity $\Br\mathcal Y\xrightarrow{\sim}\Br\mathcal Y'$
and $\ol{\mathcal Y'}$ is simply connected. Hence
$y$ lies in the closure in $\mathcal Y(\Ak)$ of
\eqn{
 \mathcal Y'(\Ak)^{\Br}=\mathcal Y'(\Ak)^{\EB}.
}
Projecting to $\mathcal V$ gives
\eqn{
 \rescl{\im\bigl((\mathcal V\cap\mathcal B')(\Ak)^{\EB}
                        \to\mathcal V(\Ak)\bigr)}
                =\mathcal V(\Ak)^{\EB}.
}
Take $\mathcal V=\mathcal B$ for the density assertion.
Since the map on restricted
adelic points is continuous, arithmetic purity on
$\mathcal B'$ implies it on $\mathcal B$. The converse
follows from the definition.

Finally any finite gerbe on $\mathcal B'$ extends to a
finite gerbe on $\mathcal B$. Indeed take the direct image
stack under $j$ on the \'etale site. Near each geometric
point of the boundary work on the strict henselization of
a scheme chart. For the inverse image $V$ of $\mathcal B'$
in this strict henselization we have
\eqn{
 \pi_1^{\et}(V)=1,\qquad H^2_{\et}(V,C)=0
}
for every finite constant abelian group $C$, by purity
and the support calculation of Lemma~\ref{lem:stack-res},
passing to the limit over \'etale neighbourhoods. Thus the band
is constant and the gerbe of band-preserving equivalences
from $BA$ for its geometric group $A$ is neutral. The
equivalence spreads out to the open part of an \'etale
neighbourhood by finite presentation. On that neighbourhood
$j_*BA=BA$ by purity for finite \'etale torsors. This proves
the assertion locally and hence globally. Apply the same
argument over the finite \'etale covers, which also extend
by purity. The equivalence for~\eqref{eq:property-P} follows
from the equivalence for arithmetic purity on these gerbes.
}

\thm{[cf.~Theorem~\ref{th:main-fibration}{\rm(i)}]\label{th:iterate-fibration}\label{th:fibration-property-P}
Let $k$ be a number field and $f:\X\to\mathcal B$ a proper surjection between
smooth separated geometrically integral Deligne--Mumford
stacks of finite type over $k$. Suppose that
\enmt{[(i)]
\item $\mathcal B$ satisfies~\eqref{eq:cover-fin}
and~\eqref{eq:property-P},
\item $\Sigma\subset\mathcal B$ and $f^{-1}(\Sigma)$ have
codimension at least two, and over
$\mathcal B^0=\mathcal B\setminus\Sigma$ the morphism is
smooth with geometrically integral fibres,
\item the geometric generic fibre $F$ is rationally connected,
\item there is a dense open $\mathcal U\subseteq\mathcal B^0$
such that for every $u\in\mathcal U(k)$ the $2$-fibre
$\X_u=\X\times_{\mathcal B,u}\Spec k$ satisfies~\eqref{eq:property-P}.
}
Then $\X$ satisfies~\eqref{eq:cover-fin} and~\eqref{eq:property-P}.
If $\mathcal B$ is proper and geometrically rationally connected,
it suffices in {\rm(i)} to assume~\eqref{eq:property-P}, i.e.\
arithmetic purity for every finite gerbe over every geometrically
connected finite \'etale cover of $\mathcal B$.
For~\eqref{eq:cover-fin} it suffices to assume
\eqref{eq:cover-fin} on the base, {\rm(ii)} and rational
connectedness of the geometric generic fibre.
}

\lemm{\label{lem:finite-gerbe-Br}
Let $\mathcal F$ be a smooth proper Deligne--Mumford stack
over an algebraically closed field
of characteristic zero, rationally connected with trivial
Brauer group on its universal cover. The same holds for a
finite gerbe over any connected finite \'etale cover of
$\mathcal F$.
}
\pf{
Rational connectedness follows from Lemma~\ref{lem:rc-steps}.
Take the pullback of the gerbe to the universal cover
$\mathcal W$ of $\mathcal F$. It is connected and has the
same universal cover as the given gerbe. The torsor
$\mathcal U\to\mathcal W$ of Lemma~\ref{lem:pic-atlas}
under the Picard torus $T$ satisfies~\eqref{eq:trivial-Y}.
The proof there did not require projectivity.

The band of the pulled-back gerbe is constant, say the
band of $A$. Evaluation on the trivial torsor gives a
representable finite \'etale surjection from the gerbe of
band-preserving equivalences to the pulled-back gerbe, as
may be checked on $BZ(A)\to BA$. We are therefore reduced
to a gerbe over $\mathcal W$ banded by
$\prod_i\mu_{m_i}$. Since $\Br\mathcal W=0$, it is the
product of the gerbes of roots of line bundles, corresponding
to characters $\chi_i$ of $T$. It has presentation
\eqn{
   [\mathcal U/T'],\qquad
    T'=\{(t,(z_i))\in T\times\prod_i\Gm:
                               z_i^{m_i}=\chi_i(t)\}.
}
This follows by using frames of the roots, with the action
on $\mathcal U$ through $T$. Its universal cover is
$[\mathcal U/(T')^\circ]$, since $\mathcal U$ is simply
connected. The calculation in Lemma~\ref{lem:power-gerbes}
applies to this torus torsor and proves the assertion.
Indeed for the presentation by a stack the descent unit
on the product with the torus still comes from the torus,
and smooth base change is checked on charts.
}

\pf{[Proof of Theorem~\ref{th:iterate-fibration}]
If $\mathcal B$ is proper and geometrically rationally connected,
it satisfies~\eqref{eq:cover-fin} by Lemma~\ref{lem:rc-fin}.
We may replace the base by an open with quasi-projective
coarse space whose complement has codimension at least two.
Indeed by \cite[Proposition~6.5]{bls16} take successive
blowups in smooth centres giving quasi-projective coarse
space. Omit the ineffective blowups in divisors. The images
of the remaining centres have codimension at least two.
Off these images the modification is an isomorphism, and
the coarse space there is open in the modified coarse
space.

We can also discard $\Sigma$ by (ii). The complement upstairs still has codimension at least two by smoothness
away from $\Sigma$. Thus Lemma~\ref{lem:big-P} applies
both to the hypotheses on the base and to the conclusions
on the total space.

Apply Theorem~\ref{th:single-torsor} over this base. To
prove~\eqref{eq:cover-fin}, work over $K=\kb$ and retain
the notation after base change. Let $U$ be a geometric
fibre of the morphism to the gerbe and $H$ its geometric
group. We need no rational object of the gerbe over $k$.
Put $\cZ=\X\times_{\mathcal B}U$. By~\eqref{eq:family-pi}
the group $\pi_1^{\et}(\cZ)$ is finite. Consider
\eqn{
             \cZ\longrightarrow[\cZ/H^\circ]
                        \longrightarrow\X .
}
The second map is finite \'etale. Pullback by the first,
a torsor under a connected group, preserves connectedness
of finite \'etale covers. Thus $\X$ also has finite
fundamental group.

Let $\mathcal T$ be the universal cover of $\cZ$.
Its units are constant, its Picard group is finitely
generated and its Brauer group is finite, by the geometric
part of Lemma~\ref{lem:spec-atlas} and purity across the
complement of $\mathcal T^0$. Let $\mathcal W$ be the
universal cover of $\X$. Choose a connected component
$\mathcal D$ of $\mathcal W\times_\X\cZ$. We have
\eqn{
 \xymatrix{
 \mathcal T\ar[r]&\mathcal D\ar[d]\ar[r]&\cZ\ar[d]\\
 &\mathcal W\ar[r]&\X .
 }
}
The component torsor is trivial over $\mathcal W$, so
$\mathcal D\to\mathcal W$ is an $H^\circ$-torsor.
The map $\mathcal T\to\mathcal D$ is finite \'etale and
surjective.
Hence $\mathcal D$ has constant units, finitely generated
Picard group and finite Brauer group by the norm and Kummer
argument of Lemma~\ref{lem:commutator-br}.

Put $J=H^\circ$. For the torsor over $\mathcal W$ consider
the descent spectral sequence
\eqn{
 H^q(\mathcal D\times J^p,\Gm)
                      \ \Longrightarrow\ H^{p+q}(\mathcal W,\Gm).
}
We have $\Pic(\mathcal D\times J)=\Pic\mathcal D\oplus\Pic J$.
For surjectivity restrict first to the open cell of $J$,
a product of a torus and an affine space, and then use
the boundary divisors pulled back from $J$. For injectivity
use sections in both directions. The group $\Pic J$ is
finite by the isogeny description in
Theorem~\ref{th:single-torsor}. Indeed for a central cover
by a torus times special linear groups the source has
trivial Picard group, and the norm and Kummer give the
claim. Units on $\mathcal D\times J^p$ come from $J^p$
and are constants times products of characters, by restriction
to the fibres and Rosenlicht's lemma.

Write $N^{p,q}$ for the normalized groups on the first page
and $\widehat J$ for the character group of $J$. We have
\eqn{
 N^{1,0}=\widehat J,\qquad N^{p,0}=0\ (p\ge2),\qquad
 N^{1,1}=\Pic J ,
}
the last equality by restriction at the identity. Thus the
kernel of restriction on Picard groups is finitely generated
and the kernel on Brauer groups is finite.
This gives~\eqref{eq:cover-fin} for $\X$.

Now let $\mathcal Y$ be a finite gerbe over a geometrically
connected finite \'etale cover of $\X$. Over $\mathcal B^0$
take the finite \'etale space of components of the fibres
of that cover as in Lemma~\ref{lem:family-cover}. Extend
it by purity to a finite \'etale cover
$\mathcal B_1\to\mathcal B$, geometrically connected by
geometric integrality of the given cover. The factorization
through $\mathcal B_1$ extends over the whole cover of $\X$
by normality and finiteness. Thus we get a proper morphism
\eqn{
                         \mathcal Y\to\mathcal B_1 .
}
The new base still satisfies (i), with the same geometric
universal cover. Over the inverse image of $\mathcal B^0$
the morphism is smooth with geometrically integral fibres,
and the codimension conditions are unchanged. Its geometric
generic fibre is rationally connected by Lemma~\ref{lem:rc-steps}.
At the rational objects
of the inverse image of the dense open in (iv), each
fibre is a finite gerbe over a geometrically connected
finite \'etale cover of the original fibre. Thus it satisfies
arithmetic purity.

Apply Lemma~\ref{lem:P-lift} on $\mathcal B_1$. For an
open of $\mathcal Y$ with complement of codimension at least
two the complement has the same codimension bound in the
fibres over a dense open. Thus the preceding assertion on
the rational fibres gives {\rm(iii)} of Theorem~\ref{th:fib-stack}
for $\mathcal Y\to\mathcal B_1$ and this open. Conditions
{\rm(i)} and {\rm(ii)} of that theorem were checked above.
This proves~\eqref{eq:property-P}.
}

\subsubsection{Towers with degenerations}

\prop{\label{pr:ghs-gerbe}
Let $f:\mathcal N\to\mathcal B$ be a proper surjection of
smooth proper Deligne--Mumford stacks over a field of
characteristic zero. Assume that $\mathcal N$ is geometrically
integral, $\mathcal B$ is geometrically rationally connected
and $f$ is smooth with geometrically integral
fibres outside a closed set of codimension at least two
on $\mathcal B$. Suppose the geometric generic fibre $F$
is rationally connected and its universal cover has finite
\'etale inertia. Then $\mathcal N$ is geometrically
rationally connected.
}
\pf{
We use \cite[Corollary~1.3]{ghs} on the coarse space of a
family of covers. Work over the algebraic closure. As in
Theorem~\ref{th:scheme-reduction}, take a family of very free
curves on $\mathcal B$ with dominant two-point evaluation,
avoiding the indicated closed set. In dimension zero take
a constant object. Pull back $f$ to the line over a geometric
generic point of the parameter space. The geometric generic
fibre on the line is obtained from $F$ by extension of
algebraically closed fields.

By the construction in Lemma~\ref{lem:family-cover} the
universal covers of the fibres form a finite gerbe on the
line. Its band is constant. As in Lemma~\ref{lem:rc-steps}
a power map of the line fixing $0,1$ neutralizes the gerbe.
Writing $c:\PP^1\to\mathcal B$ for the composite of the
given curve with this power map, we obtain
\eqn{
 \xymatrix{
 \mathcal R\ar[r]\ar[dr]&
 \mathcal N\times_{\mathcal B}\PP^1\ar[r]\ar[d]&
 \mathcal N\ar[d]^f\\
 &\PP^1\ar[r]^c&\mathcal B .
 }
}
Here $\mathcal R\to\PP^1$ is smooth and proper. The first
horizontal arrow is finite \'etale and induces the universal
cover on each geometric fibre.

The inertia of $\mathcal R$ is finite \'etale. Indeed the
order of the stabilizers is constant on the geometric generic
fibre. It is therefore constant with this value over a dense
open of the line, by constructibility. The differentiable
local trivializations recalled before Proposition~\ref{pr:central}
preserve stabilizers. Thus it has the same value everywhere.
Here one can descend the family and the dense open to a
finitely generated field and embed it in $\C$. The assertion
about orders is geometric and can be checked after this
extension. The inertia is finite unramified, and constant
fibre length implies flatness since the base of this finite
morphism is reduced, as one sees on a smooth chart.

Consequently $\mathcal R$ is a finite gerbe over its coarse
space $R$. Indeed in an \'etale presentation we may divide
the arrows by the inertia at the source. The resulting
\'etale equivalence relation presents an algebraic space
and the original stack is a gerbe over it. We have
\eqn{
               \mathcal R\longrightarrow R\longrightarrow\PP^1 ,
}
where the second map is smooth with geometrically integral
fibres. Its geometric generic fibre is rationally connected
by Proposition~\ref{pr:rc-cover}
and projection from the gerbe.

Take a smooth projective modification $R'\to R$ by
\cite[Proposition~6.5]{bls16}, applied to the smooth proper
algebraic space $R$. The geometric generic fibre of
$R'\to\PP^1$ is still rationally connected. Indeed the
generic member of a family of rational curves with dominant
two-point evaluation meets the isomorphism locus and lifts
by properness over the smooth line. Spreading out the lift
preserves dominance. Thus the general fibres are rationally
connected by spreading out. By \cite[Corollary~1.3]{ghs},
$R'$ is rationally connected. Projecting the curves gives
the assertion for $R$, hence for $\mathcal R$ by
Lemma~\ref{lem:rc-steps}.

After a generically finite base change on the parameter
space of the original curves and shrinking, let $T$ be the
new base and let $\mathcal R_T$ denote the resulting family
over $\PP^1_T$. A family of rational curves on $\mathcal R$
with dominant two-point evaluation spreads out with evaluation
dominant onto $\mathcal R_T\times_T\mathcal R_T$. The map
\eqn{
              \mathcal R_T\times_T\mathcal R_T
                    \longrightarrow\mathcal N^2
}
is dominant. Indeed the fibres over $0,1$ surject onto
the two fibres of $\mathcal N$ over the
marked values of the original curve, and these pairs of values
are dense in $\mathcal B^2$. Composing with $\mathcal R_T\to
\mathcal N$ and restricting to a smooth integral open of the
parameter space gives the required family.
}

\cor{\leavevmode\label{cor:curve-towers}
Start with a geometrically rationally connected stack
satisfying~\eqref{eq:property-P}, for instance a proper
stack as in Theorem~\ref{th:positive}, a stack as in
Theorem~\ref{th:ci-products}(i) or $\Spec k$.
Take a finite tower of smooth proper geometrically integral
Deligne--Mumford stacks over $k$. At each step we allow the four operations of
Theorem~\ref{th:flag-tower}. We also allow a proper
surjection $f:\mathcal N\to\mathcal B$ as in
Theorem~\ref{th:iterate-fibration}(ii) with one of the
following properties.
\enmt{[(i)]
\item The geometric generic fibre is a rationally connected
Deligne--Mumford curve.
\item Over $\mathcal B^0$ the morphism is a flag bundle or
a bundle as in Theorem~\ref{th:flag-tower}(iv).
\item The geometric generic fibre admits a connected finite
\'etale cover which is a finite gerbe over a product of
smooth complete intersections satisfying the dimension
bounds of Theorem~\ref{th:ci-products}(i).
}
The last stack is geometrically rationally connected and
satisfies Conjecture~\ref{conj:stackct} and~\eqref{eq:property-P}.
}
\pf{
For a stack as in Theorem~\ref{th:ci-products}(i) we have
\eqref{eq:property-P}. Indeed pull back a connected finite
\'etale cover to the indicated geometric gerbe and take a
connected component. It surjects onto the cover and is a
gerbe over the same product, since the product is simply
connected. The pullback of any further finite gerbe is
again a finite gerbe over the product. Thus
Theorem~\ref{th:ci-products}(i) applies.

We prove preservation of~\eqref{eq:property-P} and geometric
rational connectedness at each step. A geometrically
connected finite \'etale cover preserves~\eqref{eq:property-P}
by composition. A finite gerbe does also. Indeed a connected
finite \'etale cover of the gerbe is a finite gerbe over
a finite \'etale cover of the base by the orbit construction
in Corollary~\ref{cor:geometric-flag}. A composite of two
finite gerbes is a finite gerbe, as seen by the local
argument for~\eqref{eq:band-centre}. Rational connectedness
in these cases follows from Lemma~\ref{lem:rc-steps}.

For the remaining morphisms use
Theorem~\ref{th:iterate-fibration}. In (i), writing
$\widetilde F$ for the universal cover of the geometric
generic fibre, we have
\eqn{
          \widetilde F\simeq\mathcal P(a,b),\qquad
                       \Br\widetilde F=0 ,
}
by Proposition~\ref{pr:sc-curve} and the torus calculation
of Lemma~\ref{lem:power-gerbes}, respectively. On a dense
open the geometric fibres are rationally connected by
spreading out. Hence
the rational fibres there satisfy~\eqref{eq:property-P}
by Corollary~\ref{cor:toric-forms} and
Theorem~\ref{th:flag-tower}. In (ii) the same conclusions
follow from the flag presentation by a simply connected
group or the torus presentation of the universal cover
in Corollary~\ref{cor:toric-forms}. Indeed over an
algebraically closed field a flag variety is simply
connected and rational, hence has zero Brauer group.

In (iii), let $Y$ be the product of complete intersections.
By the proof of Theorem~\ref{th:ci-products}(i)
\eqn{
                 \pi_1^{\et}(Y)=1,\qquad\Br Y=0.
}
The geometric generic fibre is rationally connected and
its universal cover has trivial Brauer group by
Lemma~\ref{lem:finite-gerbe-Br}, since a connected finite
\'etale cover has the same universal cover. The description
in (iii) holds on every geometric fibre over a dense open.

Indeed on a smooth integral atlas dominating the base, the
cover, the equations and the gerbe descend to a finite
extension of the function field, and spread out after
shrinking its normalization. To spread the gerbe one may
use an \'etale atlas of the product with local objects and
their finite \'etale schemes of isomorphisms on the overlaps,
spreading the composition and the equivalence with the
cover. The resulting open has image containing a dense
open of the base. Thus the rational fibres there satisfy
\eqref{eq:property-P}. This verifies the hypotheses of
Theorem~\ref{th:iterate-fibration}. For rational connectedness
in (iii) apply Proposition~\ref{pr:ghs-gerbe}, since the
universal cover is a gerbe over the same product.

It remains to prove rational connectedness in (i) and (ii).
As in the proof of Theorem~\ref{th:scheme-reduction}, we take
a family of very free curves on the geometric base avoiding
$\Sigma$ with dominant two-point evaluation. In dimension
zero take a constant object. Over a geometric generic point
of the parameter scheme form the Cartesian square
\eqn{
 \xymatrix{
   \mathcal N\times_{\mathcal B}\PP^1\ar[r]\ar[d]&
                    \mathcal N\ar[d]^f\\
   \PP^1\ar[r]&\mathcal B.
 }
}
In (ii) we apply the proof of Lemma~\ref{lem:rc-steps}.

In (i) we obtain a smooth proper family of curves over $\PP^1$
with rationally connected geometric generic fibre. By the proof
of Lemma~\ref{lem:family-cover} the universal covers of the
fibres form a finite gerbe on $\PP^1$. Let $A$ be its geometric
group. Since $\pi_1^{\et}(\PP^1)=1$, the band is constant.
For $m=\exp Z(A)$ put $\rho_m(t)=t^m$. By Kummer,
\eqn{
 \rho_m^*:H^2_{\et}(\PP^1,Z(A))\ra H^2_{\et}(\PP^1,Z(A))
 \quad\text{is multiplication by }m .
}
Thus the gerbe becomes neutral after pullback by $\rho_m$,
as in Lemma~\ref{lem:rc-steps}. Since $\rho_m$ fixes $0$ and
$1$, this change of base preserves the two evaluations. We
obtain a smooth proper family $\mathcal R\ra\PP^1$ of
universal covers.

By Proposition~\ref{pr:sc-curve} the geometric generic fibre
of $\mathcal R$ is a weighted projective line. We shall show
that $\mathcal R$ is \'etale locally the product of this line
with the base.
The differentiable local trivializations before
Proposition~\ref{pr:central} preserve the coarse topological
surface, the generic stabilizer order and the orders at
the exceptional points. Thus each geometric fibre has coarse
curve of genus zero and at most two points where the
stabilizer order increases, with the same orders. In the
proof of Proposition~\ref{pr:sc-curve} these are precisely
the consequences of rational connectedness needed after
rigidification. Hence all the fibres are isomorphic to the
same $\mathcal P(a,b)$, with $a,b$ allowed to have a common
divisor.

Write $P=\mathcal P(a,b)$. We have $H^1(P,T_P)=0$ by
the Euler sequence
\eqn{
         0\to\cO_P\to\cO_P(a)\oplus\cO_P(b)\to T_P\to0 .
}
Indeed on the two coordinate opens the \v Cech calculation
of $H^1(\cO_P(j))$ has only Laurent monomials with both
exponents negative, of negative weighted degree.
The opens and their intersection have no higher coherent
cohomology, being quotients of affines by $\Gm$. Consider
the relative stack of maps from the constant $P$ to
$\mathcal R$. Theorem~1.1 of \cite{olsson06} applies since
$[s:t]\mapsto[s^a:t^b]$ gives a finite flat cover of $P$.
Indeed we use $\cO_{\PP^1}(1)$ and the two indicated
sections. On coarse curves the map is
\eqn{
      [s:t]\longmapsto[s^l:t^l],\qquad
                     l=\operatorname{lcm}(a,b),
}
using the coordinates of weights $a,b$ raised to the
powers $l/a,l/b$ respectively. The morphism to $P$ is
representable, proper and quasi-finite, and flat by
regularity of the target curve. The relative stack of maps
is smooth at every fibre isomorphism by the vanishing just
proved and the lifting argument of Proposition~\ref{pr:veryfree}.
Isomorphisms form an open there. Indeed after shrinking a
chart the universal map is representable and \'etale by
properness of the source, applied to the nonidentity kernel
of inertia and the locus where the differential is not
invertible. It is then finite \'etale. Its degree is one after
shrinking again by properness of the target over the
parameter scheme. Taking \'etale local sections proves
the claim.

Apply Lemma~\ref{lem:cox-line} to $\mathcal R$ and project
to the original family. The two evaluations are still
dominant since the covers on the fibres are surjective.
Spreading out as in Lemma~\ref{lem:rc-steps} proves the
assertion.
}

\subsubsection{Products and restriction of scalars}

We consider products and Weil restrictions over finite
extensions of $k$.

\thm{\label{th:gerbe-products}
Let $l_i/k$ be finite extensions and let $\mathcal X_i$ be
smooth proper geometrically integral Deligne--Mumford stacks
over $l_i$ with finite geometric fundamental group, $1\le i\le r$.
Put
\eqn{
                 \mathcal M=\prod_i\Res_{l_i/k}\mathcal X_i .
}
Suppose that on every form $\mathcal Y_i\to\mathcal X_i$ of
the geometric universal cover, every gerbe banded by a finite
commutative $l_i$-group satisfies
\eqn{
                    \rescl{\mathcal H_i(l_i)}=\mathcal H_i(\A_{l_i})^{\EB}.
}
Then for every finite gerbe $\mathcal G$ over any geometrically
connected finite \'etale cover of $\mathcal M$ we have
\eqn{
                        \rescl{\mathcal G(k)}=\mathcal G(\Ak)^{\EB}.
}
If all $l_i=k$, the $\mathcal X_i$ satisfy~\eqref{eq:cover-fin}
and the $\mathcal H_i$ in the hypothesis satisfy arithmetic
purity, then $\mathcal M$ satisfies~\eqref{eq:property-P}.
In particular~\eqref{eq:property-P} is preserved under finite
products of geometrically rationally connected stacks.
}

It suffices to consider bands obtained by extension of scalars
from $k$. We first consider approximation on products.
For varieties compare \cite[Propositions~4.7 and~4.9]{clx19arithmetic}.
Here we impose conditions at all places and pass to forms
of the geometric universal covers to preserve orthogonality.

\lemm{\label{lem:product-AP}
Let $\mathcal L_i$ be smooth proper geometrically integral
Deligne--Mumford stacks over $k$ satisfying~\eqref{eq:cover-fin}
and arithmetic purity. If $\mathcal V\subseteq\prod_i\mathcal L_i$
is open with complement of codimension at least two, then
\eqn{
 \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
     =\mathcal V(\Ak)\cap\prod_i \mathcal L_i(\Ak)^{\EB}.
}
}

\pf{
We prove the inclusion in the rational closure by induction.
For one factor use Proposition~\ref{pr:open-purity}. For
$r\ge2$ take $x=(x_i)_i$ on the right. Write
$p_i:\mathcal W_i\to\mathcal L_i$ for forms of the geometric
universal covers with lifts $w_i\in \mathcal W_i(\Ak)^{\Br}$ of $x_i$.
Fix local neighbourhoods of $x$ at a finite nonempty set $S$
containing the infinite places, with integrality on $\mathcal V$
elsewhere. By Lemma~\ref{lem:commutator-br} take finitely many
representatives for $\Br\mathcal W_i/\Br_0\mathcal W_i$.
Enlarge $S$ to make their evaluations zero on integral objects
off $S$, retaining all the original conditions.

Let $\mathcal L_1'$ be the image of $\mathcal V$ in $\mathcal L_1$.
Its complement has codimension at least two. The morphism
\eqn{
 \mathcal V\times_{\prod_{i>1}\mathcal L_i}
                   \prod_{i>1}\mathcal W_i\longrightarrow\mathcal L_1'
}
is smooth with nonempty geometrically integral fibres.
As in Proposition~\ref{pr:dense-family}, after enlarging $S$,
every integral object of $\mathcal L_1'$ off $S$ has an
integral lift. Over a dense open of $\mathcal L_1'$ the
complement of the fibre of $\mathcal V$ in the product of
the remaining factors has codimension at least two.

At $S$ take product neighbourhoods in the given opens.
At one place we may move $w_1$ slightly so that its image
lies in this dense open and restrict the first neighbourhood
accordingly, keeping the evaluations unchanged. The modified
first coordinate belongs to $\mathcal L_1'(\Ak)^{\EB}$ by
Theorem~\ref{th:universal} and Proposition~\ref{pr:open-purity}.
By arithmetic purity take $b\in\mathcal L_1'(k)$ in the first
neighbourhoods and integral elsewhere.

At $S$ keep the remaining $w_i$ and outside $S$ take the integral lifts above
$b$. The resulting tuples are still in $\mathcal W_i(\Ak)^{\Br}$.
Their images give an ad\`ele of $\mathcal V_b$ integral off
$S$ and satisfying the induction hypothesis. Apply it on
$\mathcal V_b$ in the inverse image of the prescribed
neighbourhood. The other inclusions follow by functoriality
and~\eqref{eq:res-in-D}.
}

\pf{[Proof of Theorem~\ref{th:gerbe-products}]
Let $l/k$ be a finite extension and $\mathcal L$ a smooth
geometrically integral Deligne--Mumford stack over $l$.
Under the natural homeomorphism
\eqn{
 (\Res_{l/k}\mathcal L)(\Ak)\xra{\sim}\mathcal L(\A_l)
}
we have
\eqn{
 (\Res_{l/k}\mathcal L)(\Ak)^{\EB}\subseteq\mathcal L(\A_l)^{\EB}.
}
Indeed, the homeomorphism follows by grouping the places above
each place of $k$, also for integral objects outside a finite
set of places. For a torsor on $\mathcal L$ under a finite
\'etale $l$-group $H$ we take its Weil restriction. By Shapiro's
lemma its twists correspond to the twists of the given torsor.
On each twist the assertion on the pairings follows by
corestriction as in Lemma~\ref{lem:weil}.

Let $\mathcal V\subseteq\mathcal G$ be open with complement
of codimension at least two. In the first assertion we take
$\mathcal V=\mathcal G$. For $x\in\mathcal V(\Ak)^{\EB}$ it
suffices to construct a smooth morphism
\eq{\label{eq:split-gerbes}
 h:\prod_i\Res_{l_i/k}\mathcal H_i\ra\mathcal G
}
with $\mathcal H_i$ as in the statement, such that
$x\in h\bigl((h^{-1}\mathcal V)(\Ak)^{\EB}\bigr)$.
Indeed, in the first case we apply the above inclusion after
projection to each factor and use the hypothesis on $\mathcal H_i$.
In the second case all $l_i=k$. By the proof of
Lemma~\ref{lem:big-P}, each $\mathcal H_i$ satisfies
\eqref{eq:cover-fin}. Since $h$ is smooth, the complement of
$h^{-1}\mathcal V$ has codimension at least two, and we apply
Lemma~\ref{lem:product-AP}.

The product of the geometric universal covers of the factors
and their conjugates is simply connected. Indeed a connected
finite \'etale cover of a product of two simply connected
proper factors has connected fibres under projection to the
first, by the argument on components in
Lemma~\ref{lem:family-cover}. Restriction to the second
factor gives degree one. Thus $\mathcal M$ has finite
geometric fundamental group, and so does $\mathcal G$ by
the orbit argument for gerbes. By Lemma~\ref{lem:open-univ}
there is a form $p:\mathcal W\ra\mathcal G$ of the geometric
universal cover such that $x$ lifts to
\eqn{
 w\in(p^{-1}\mathcal V)(\Ak)^{\Br}
    =(p^{-1}\mathcal V)(\Ak)^{\EB}.
}
Indeed $p^{-1}\mathcal V$ is geometrically simply connected
by purity.

The morphism from $\mathcal W_{l_i}$ to $\mathcal X_i$
factors through a form $\mathcal Y_i$ of the geometric
universal cover. Indeed on fundamental groups it gives a
section of $\pi_1(\mathcal X_i)\to\Gal(\kb/l_i)$, since the
source is geometrically simply connected. The image is an
open subgroup and defines the desired cover. We obtain
\eqn{
        \mathcal W\longrightarrow
        \mathcal Y=\prod_i\Res_{l_i/k}\mathcal Y_i .
}
This is a gerbe. Geometrically the finite \'etale cover
below $\mathcal G$ splits over $\ol{\mathcal Y}$.
Over the selected component, $\ol{\mathcal W}$ is
a connected finite \'etale cover of a gerbe on this simply
connected base, so the assertion follows from the orbit
argument. As in Lemma~\ref{lem:ci-cover}, the relative
inertia comes from a finite commutative $k$-group $A$.
Write $\alpha\in H^2(\mathcal Y,A)$ for the resulting class.

By the inclusion for Weil restriction, $w$ gives an element
of $\mathcal Y_i(\A_{l_i})^{\EB}$ for each $i$. Applying the
hypothesis with trivial band, we may take $y_i\in\mathcal Y_i(l_i)$.
Let $a_i:\mathcal Y_{l_i}\ra\mathcal Y_i$ be the projection
corresponding to the factor $l_i$ of $l_i\otimes_k l_i$ given
by multiplication. The points $y_j$ give a section $s_i$ of
$a_i$ by fixing all the other factors. Put
\eqn{
 \beta_i=s_i^*(\alpha_{l_i})\in H^2(\mathcal Y_i,A),\qquad
 N(\beta_i)=\sum_i\Cor_{l_i/k}(a_i^*\beta_i)\in H^2(\mathcal Y,A).
}
We have
\eqn{
 \alpha-N(\beta_i)\in\im\bigl(H^2(k,A)\ra H^2(\mathcal Y,A)\bigr).
}
Indeed over $\kb$ the second cohomology with coefficients in $A$ is the direct sum over the factors
by Leray for successive projections. For a projection
onto the first of two factors the higher direct images are
constant with values the cohomology of the second factor.
Indeed on an \'etale atlas of the first factor apply smooth
base change \cite[0EYU]{sp} to each term of the nerve of
an \'etale atlas of the second and use cohomological descent.
The first direct image vanishes by simple connectedness.
Pullback from the second factor splits the edge map in
degree two, and a section splits pullback from the first.
This gives the decomposition. The norm is the sum over
the conjugates. The assertion follows
by Hochschild--Serre since the geometric first cohomology
vanishes.

Take gerbes $\mathcal H_i$ of classes $\beta_i$ over
$\mathcal Y_i$. Their Weil restrictions give a gerbe over
$\mathcal Y$ with band $C$, where
\eqn{
       \mathcal R=\prod_i\Res_{l_i/k}\mathcal H_i,\qquad
             C=\prod_i\Res_{l_i/k}A_{l_i}.
}
The pushout by the sum of the traces $C\to A$ has class
$N(\beta_i)$ by the definition of corestriction using
finite \'etale direct image and trace.
Since $\mathcal W\to\mathcal Y$ is a gerbe, $p^{-1}\mathcal V$
is the inverse image of an open of $\mathcal Y$.
Apply Lemma~\ref{lem:gerbe-pushout} to $w$ on this open.
Every twist of $\mathcal R$ by a class in $H^2(k,C)$ is
the product of the Weil restrictions of twists of the
$\mathcal H_i$, by Shapiro's lemma. The resulting map to
$\mathcal W$ is smooth, as is seen on the \'etale atlases
of the classifying stacks after local trivialization.
Composing with $p$ gives~\eqref{eq:split-gerbes}.
}

\subsection{Specialization along polynomial maps}\label{sec:poly}
\label{sec:specialization-purity}

In Lemma~\ref{lem:fixed-spec} we used the existence of
smooth points over certain codimension two points to
obtain the vanishing of $d_3^{0,2}$. We now specialize
after pulling back along a family of polynomial maps.

Let $U'\subseteq\A^r$ be an invariant open for a linear
action of $\Gm$ with positive weights $a_i$, where $r\ge2$
and the complement has codimension at least two. Let
\eqn{
 g:\mathcal T'\longrightarrow U'
}
be a smooth proper morphism of Deligne--Mumford stacks
with geometrically integral and geometrically simply
connected fibres. Suppose that the geometric generic
fibre is rationally connected and that the action lifts
to $\mathcal T'$. Let $\mathcal T'_0\subseteq\mathcal T'$
be an invariant open meeting every geometric fibre. We write
$\mathcal T_u$ and $\mathcal T_{0,u}$ for the corresponding
fibres over $u\in U'(k)$. Let
\eqn{
             \mathcal T'_0\xrightarrow{\ \varphi\ }\mathcal V
                 \xleftarrow{\ h\ }\mathcal D
}
be morphisms of smooth separated geometrically integral
Deligne--Mumford stacks of finite type over $k$. Suppose
$\varphi$ is invariant, up to isomorphism, under $\Gm$.

\thm{\label{th:weighted-family}
If $h$ lifts to $\mathcal T'_0$ on a dense open of
$\mathcal D$, then for every Hilbert subset $\mathscr H$
of $U'(k)$ we have
\eq{\label{eq:family-density}
 h\bigl(\mathcal D(\Ak)^{\Br}\bigr)\subseteq
 \rescl{\bigcup_{u\in\mathscr H}
    \varphi\bigl(\mathcal T_{0,u}(\Ak)\cap \mathcal T_u(\Ak)^{\Br}\bigr)}
                  \ \subseteq\mathcal V(\Ak).
}
}

The intersection uses the ad\`eles of the open fibre itself.
The lift of $h$ need not be dominant. We prove the theorem
in Section~\ref{sec:purity-fib}.

\subsubsection{The parameter space}
Write $r=n+1$, $Y=\A^r\setminus U'$ with reduced structure.
Composing the action with squaring, we may use weights
$d_i=2a_i$ on the base. In particular $d_i\ge2$.

Fix $c\in U'(k)$. Let $A=\A^{2r}$ with coordinates
$b=(x,t)=(x_i,t_i)_{0\le i\le n}$. Consider
\eq{\label{eq:poly-map}
 \Phi:A\times\A^1_y\longrightarrow\A^r,\qquad
 \Phi_i(b,y)=x_i+t_i y+c_i y^{d_i}.
}
Give $x_i,t_i,y$ weights $d_i,d_i-1,1$ respectively and write
$\lambda\cdot b$ for the induced action on $A$. Let
$I=\Phi^{-1}(Y)$.

\lemm{\label{lem:poly-proj}
The projection $I\to A$ is finite. There is an invariant closed
subset $\Delta\subset A$ of codimension at least two containing
the origin such that over $A^\circ=A\setminus\Delta$ the image
is a disjoint union of smooth integral divisors $P_j^\circ$.
Over $P_j^\circ$ the incidence scheme $I$ is the graph of a
regular function $r_j$, integral over the coordinate ring of
$P_j=\ol{P_j^\circ}$.
}
\pf{
Since $Y$ is invariant, there is a weighted homogeneous
polynomial $J$ vanishing on $Y$ with
$J(c)\ne0$. If its degree for the weights
$d_i$ is $e$, then $J(\Phi(b,y))$ has leading term $J(c)y^e$
in $y$ since every $d_i\ge2$. This gives a monic equation after
division by $J(c)$.

The change of coordinates $(x,t,y)\mapsto(\Phi(b,y),t,y)$
identifies $I$ with $Y\times\A^{r+1}$. In particular $I$ is
reduced of dimension at most $2r-1$. For $y\ne y'$ the map
\eqn{
 b\longmapsto(\Phi(b,y),\Phi(b,y'))
}
is an affine isomorphism, since the determinant on each pair of
coordinates is $y'-y$. Thus the locus of triples $(b,y,y')$ with
$y\ne y'$ and both values in $Y$ has dimension at most
$2(r-2)+2=2r-2$.

Let $\Delta$ be the union of the closure of its projection,
the images of components
of $I$ of dimension less than $2r-1$, the singular loci and
pairwise intersections of the remaining image divisors, and
the origin. Thus $\Delta$ has codimension at least two and is
invariant by~\eqref{eq:poly-map}.
Over each remaining divisor the finite map has a single point
in the geometric generic fibre. It is birational since the
characteristic is zero and the source is reduced with every
component dominating the divisor. Normality of the divisor
gives the required isomorphism. The monic equation above gives
the assertion about $r_j$.
}

Put $O=A^\circ\setminus\bigcup_j P_j^\circ$,
$S=O\times\A^1_y$ and $R=(A^\circ\times\A^1_y)\setminus I$.
Consider the Cartesian squares
\eqn{
 \xymatrix{
 \mathcal M_O\ar[r]\ar[d]&\mathcal M\ar[r]\ar[d]^\rho&
                       \mathcal T'\ar[d]^g\\
 S\ar@{^{(}->}[r]& R\ar[r]^-{\Phi}&U'.
 }
}
By the change of coordinates in Lemma~\ref{lem:poly-proj},
$\mathcal M_O$ is a dense open of $\mathcal T'\times\A^{r+1}$.
For each $j$ put
\eqn{
 V_j=R\times_{A^\circ}P_j^\circ
       \simeq P_j^\circ\times\Gm,\qquad
 z_j=y-r_j(b),\qquad \mathcal D_j=\rho^{-1}(V_j).
}
Here $z_j$ is the coordinate of $\Gm$. The $\mathcal D_j$ are
disjoint smooth integral divisors and their union is the
complement of $\mathcal M_O$ in $\mathcal M$.

\subsubsection{Specialization by homotopy}

\lemm{\label{lem:poly-spec}
There are an integer $N>0$, a finite subgroup
$C_0\subset H^2(\mathcal M_O,\mu_N)$ and a dense open
$U_1\subset U'$ such that for $a=(b,y)\in S(k)$ with
$u=\Phi(a)\in U_1(k)$ the map
\eqn{
 C_0\longrightarrow\Br\mathcal T_u/\Br_0\mathcal T_u
}
is surjective.
}
\pf{
By Lemma~\ref{lem:exp} and the
division of constants in the proof of Theorem~\ref{th:spec}, take
$U_1$ and $N$ such that every class modulo constants on these
rational fibres has an $N$-torsion representative.

We join $\Phi|_S$ to the constant map with value $c$.
Let $s$ be the coordinate on $\A^1$ and put $v=(1-s)y+s$.
The polynomials
\eq{\label{eq:poly-homotopy}
 H_i(b,y,s)=(1-s)^{d_i}x_i+(1-s)^{d_i-1}t_i v+c_i v^{d_i}
}
define a map $H:S\times\A^1_s\to U'$. Indeed for $s\ne1$ we
have $H_i=(1-s)^{d_i}\Phi_i(b,v/(1-s))$, and for $b\in O$
we have $(b,y')\notin I$ for every $y'$. At $s=1$ the value is $c$.
Set
\eqn{
 \mathcal N=(S\times\A^1_s)\times_{H,U'}\mathcal T',
 \qquad j_i:\mathcal N_i\hookrightarrow\mathcal N\quad(i=0,1)
}
where $\mathcal N_i$ is the restriction to $s=i$. Thus
$\mathcal N_0=\mathcal M_O$ and
$\mathcal N_1=S\times\mathcal T_c$.

We claim that for $i=0,1$ and $q\ge0$ we have
\eqn{
 j_i^*:H^q(\mathcal N,\mu_N)\xrightarrow{\sim}
                             H^q(\mathcal N_i,\mu_N).
}
We first work over $\C$.
The smooth proper family over $S\times\A^1_s$ is locally
trivial as a differentiable stack by the argument preceding
Proposition~\ref{pr:central}. The inclusion of the base at
$s=i$ is a homotopy equivalence, hence induces isomorphisms
on cohomology with the local systems of fibre cohomology.
By naturality of the Leray--Serre spectral sequence
\cite[Theorem~7.4]{noohifib} the restriction is an isomorphism
on the abutments. Finite coefficient comparison
\cite[Corollary~5.14]{carchedietale} and invariance under extension
of algebraically closed fields give the assertion over $\kb$.
The maps are induced by $k$-morphisms, so Hochschild--Serre
gives the assertion over $k$.

For $a\in S(k)$ the same argument applies over
$\{a\}\times\A^1_s$. Write $H^2(-)=H^2(-,\mu_N)$ in the diagram
\eqn{
 \xymatrix@C=3em@R=1.8em{
 H^2(S\times\mathcal T_c)\ar[d]&
 H^2(\mathcal N)\ar[l]_-{j_1^*}^{\sim}\ar[r]^{j_0^*}_-{\sim}\ar[d]&
 H^2(\mathcal M_O)\ar[d]\\
 H^2(\mathcal T_c)&
 H^2(\mathcal N|_{\{a\}\times\A^1_s})\ar[l]_-{\sim}\ar[r]^-{\sim}&
 H^2(\mathcal T_u).
 }
}
Both squares commute and the bottom isomorphisms respect
classes from $k$. Since $H^1(\ol{\mathcal T_c},\mu_N)=0$,
Hochschild--Serre gives an injection
\eqn{
 \frac{H^2(\mathcal T_c,\mu_N)}{\im H^2(k,\mu_N)}
 \hookrightarrow H^2(\ol{\mathcal T_c},\mu_N)^{\Gal(\kb/k)}.
}
The right hand side is finite by cohomological descent
and finiteness for schemes applied to the nerve of an \'etale
atlas in total degree two.
Choose representatives of the quotient and let $C_0$ be
the subgroup generated by their images under
\eqn{
 H^2(\mathcal T_c)\xrightarrow{\operatorname{pr}_2^*}
 H^2(S\times\mathcal T_c)
 \xrightarrow{j_0^*(j_1^*)^{-1}} H^2(\mathcal M_O).
}
This subgroup is finite since it is finitely generated and
killed by $N$. The left vertical arrow in the diagram is
a retraction of $\operatorname{pr}_2^*$. Thus for each $a$
as in the statement, the bottom row identifies the image
of $C_0$ modulo constants with
$H^2(\mathcal T_c)/\im H^2(k)$. In particular
\eqn{
 H^2(\mathcal T_u)=C_0|_{\mathcal T_u}+\im H^2(k).
}
The assertion follows by Kummer and the choice of $N$.
}

\subsubsection{Simultaneous correction of the residues}
We shall modify the classes of Lemma~\ref{lem:poly-spec} by
classes from $O$ so that their residues vanish along the
sections $z_j=1$.

\lemm{\label{lem:poly-res}
There is a finite subgroup $C\subset\Br\mathcal M_O[N]$
with the specialization property of Lemma~\ref{lem:poly-spec}
such that for every $\alpha\in C$ and every $j$,
\eqn{
 (\partial_{\mathcal D_j}\alpha)
       |_{\mathcal D_j\times_{V_j}\{z_j=1\}}=0 .
}
}
\pf{
Let $a\in C_0$. To compute its boundary at $\mathcal D_j$,
we use the isomorphism
\eqn{
 H^1(V_j,\Z/N)\xrightarrow{\sim}H^1(\mathcal D_j,\Z/N).
}
Indeed, over $\C$ the projection is locally trivial, and
its fibres are connected with trivial $H^1(-,\Z/N)$ by
the hypothesis on $g$. Thus pullback is an isomorphism in
degrees zero and one on each geometric component by the low
degree terms of the Leray--Serre spectral sequence. By
comparison and Hochschild--Serre we obtain the assertion
over $k$.
Write $\chi_j$ for the corresponding class on $V_j$ and
$\psi_j\in H^1(P_j^\circ,\Z/N)$ for its restriction to $z_j=1$.

It suffices to lift $(\psi_j)_j$ under the first arrow in
the localization sequence
\eq{\label{eq:poly-gysin}
 H^2(O,\mu_N)\longrightarrow
 \bigoplus_j H^1(P_j^\circ,\Z/N)
 \xrightarrow{\delta} H^3(A^\circ,\mu_N).
}
Indeed, for such a lift $\beta$ we subtract its pullback along
$\mathcal M_O\to O$ from $a$. This map extends to a smooth map
$\mathcal M\to A^\circ$, with inverse image of $P_j^\circ$
equal to $\mathcal D_j$ with multiplicity one. The new boundary
is therefore the pullback of $\chi_j-\operatorname{pr}_1^*\psi_j$.
The correction specializes to a constant on each rational fibre.

It remains to prove that $\gamma=\delta((\psi_j)_j)$ is zero.
For the generic point $w$ of a codimension two component of
$\Delta$ put
\eqn{
 R_w=\cO^{\mathrm{sh}}_{A,\bar w},\qquad
 S_w=\Spec R_w\setminus\{\mathfrak m_w\}.
}
We first show that $\gamma|_{S_w}=0$, where $S_w\to A^\circ$
is the natural map. Choose $y_0\in k$ with
$J(\Phi(b,y_0))\in R_w^\times$, possible by the constant
nonzero leading coefficient in Lemma~\ref{lem:poly-proj}.
Then $b\mapsto\Phi(b,y_0)$ maps $\Spec R_w$ to $U'$.
The pullback of $g$ admits a section over $R_w$. Indeed choose
a point of an \'etale scheme chart above the geometric closed
point and use smooth lifting over the strictly henselian ring.
Together with $y=y_0$ this gives a map $S_w\to\mathcal M$ over
$A^\circ$.

Each component of $P_j^\circ\times_{A^\circ}S_w$ is the
spectrum of the fraction field $K$ of $R_w/\mathfrak p$ for
a height one prime $\mathfrak p$. On this component $r_j$ is
integral over $R_w/\mathfrak p$. The domain
$(R_w/\mathfrak p)[r_j]\subset K$ is finite over $R_w$ and
hence is henselian local \cite[04GH]{sp}, with algebraically
closed residue field. In this ring $y_0-r_j$ is a unit, since
$J(\Phi(b,r_j))=0$ and $J(\Phi(b,y_0))$ is a unit. By Hensel's
lemma $y_0-r_j\in K^{\times N}$. Thus
\eqn{
          \chi_j|_{y=y_0}=\psi_j|_{\Spec K}.
}
Indeed the $N$th power map on ${\Gm}_K$ pulls any class of
$H^1({\Gm}_K,\Z/N)$ back to a constant, since it kills the
geometric $H^1$. Evaluation at $1$ determines this constant.

Let $\sigma:S_w\to\mathcal M$ be the section over $S_w$
chosen above. On $S_w\times_{A^\circ}O$ we have the class
$\sigma^*a$, with residues
\eqn{
 \partial_{\mathfrak p}(\sigma^*a)
        =\chi_j|_{y=y_0}=\psi_j|_{\Spec K}.
}
For the first equality, a local equation of $P_j^\circ$
pulls back to a uniformizer at $\mathfrak p$. On a scheme
chart, after henselization, the residue character extends
from the residue field. Subtracting its cup product with
the equation leaves a class extending over the local ring,
as in the proof of~\eqref{eq:stack-res}. Thus the tuple
$(\psi_j)_j$ on $S_w$ is the boundary of $\sigma^*a$,
and exactness gives $\gamma|_{S_w}=0$.

We now consider the boundary of $\gamma$ in
$H^4_\Delta(A,\mu_N)$. By purity the restriction map
\eqn{
 H^4_\Delta(A,\mu_N)\longrightarrow
 \bigoplus_w H^4_{\{\mathfrak m_w\}}(\Spec R_w,\mu_N)
}
is injective. Indeed we may discard closed subsets of codimension
at least three since their support cohomology through degree
five vanishes by smooth stratification
\cite[Expos\'e~XVI, Th\'eor\`eme~3.7]{sga4iii}.
On the remaining disjoint smooth components purity identifies
the map with restriction of sections of $\Z/N(-1)$ to geometric
generic points. By functoriality of localization the boundary
of $\gamma$ in $H^4_\Delta(A,\mu_N)$ is therefore zero. Thus
$\gamma$ comes from $H^3(A,\mu_N)=H^3(k,\mu_N)$. Its restriction
to $O$ is zero by~\eqref{eq:poly-gysin}. Pulling back to any
point of $O(k)$ gives $\gamma=0$.

For generators of $C_0$ make the corrections above and take
$C$ generated by their Brauer images. The identification of
boundaries with residues is that of Lemma~\ref{lem:stack-res}.
}

\subsection{Arithmetic purity for fibrations}\label{sec:purity-fib}

\pf{[Proof of Theorem~\ref{th:weighted-family}]
Use the notation of Section~\ref{sec:poly}. Let $w\in \mathcal D(\Ak)^{\Br}$,
$x=h(w)$ and let $\Omega$ be a basic neighbourhood of $x$ in
$\mathcal V(\Ak)$. Take the subgroup $C\subset\Br\mathcal M_O[N]$
of Lemma~\ref{lem:poly-res}. Put
\eqn{
 Q=\mathcal D\times\PP^{r+1},\qquad
 \mathcal U=\mathcal M_O\times_{\mathcal T'}\mathcal T'_0.
}
Let $\ell$ be the lift of $h$ on a dense open $\mathcal D'$
and write $u=g\ell$. On $\mathcal D'\times\A^{r+1}$ with
coordinates $(t,y)$ on the second factor put
\eqn{
       x_i=u_i-t_i y-c_i y^{d_i},\qquad b=((x_i)_i,t).
}
Here $x_i$ denote the parameter coordinates of~\eqref{eq:poly-map}.
There is a dense open $Q'\subseteq Q$ on which $b\in O$.
Indeed, for a fixed geometric value of $u$, take $y=0$.
The curve $\tau\mapsto(u_i+t_i\tau+c_i\tau^{d_i})_i$ misses
$Y$ for general $t$. For $\tau\ne0$ the condition of meeting
$Y$ there has codimension at least two in the $t$-space.
Moreover we can take $b\ne0$, and $\Delta$ is contained in
the union of the origin and the image of $I$, by its
construction.

Since $\Phi(b,y)=u$, we obtain a diagram
\eqn{
 \xymatrix{
 Q'\ar[rr]\ar@{^{(}->}[d]&&
              \mathcal U\ar[r]&\mathcal T'_0\ar[d]^\varphi\\
 Q\ar[r]&\mathcal D\ar[rr]^h&&\mathcal V .
 }
}
It commutes up to isomorphism. The point $w$ lifts to
$Q(\Ak)^{\Br}$ using a fixed rational point of $\PP^{r+1}$. Apply
Theorem~\ref{th:formal} to $Q'\subset Q$ and the pullback
of $C$ to $Q'$. On projecting we obtain
$\xi\in\mathcal U(\Ak)^C$ mapping into $\Omega$.

By assumption the geometric fibres of
$\mathcal T'_0\to U'$ are nonempty open substacks of
the smooth integral fibres of $g$. Thus by
Lemma~\ref{lem:uniform-objects} the map
$\mathcal T'_0(\F_v)\to U'(\F_v)$ is surjective
outside a finite set of places.

Let $S_0$ contain the infinite places, the places specified in
$\Omega$, the bad places for the above data and the places where
$\xi$ is not integral on $\mathcal U$. Include the exceptions
in the preceding assertion, in~\eqref{eq:stack-res} for the
$\mathcal D_j$ and in Lemma~\ref{lem:weighted-sieve} for
$A^\circ$. Spread out the trivializations of the residue torsors
at $z_j=1$. We have
\eqn{
             \sum_{v\in S_0}\inv_v\alpha(\xi_v)=0
                  \qquad(\alpha\in C).
}
By smoothness of $\mathcal U\to S$ and openness of the integral
images (Lemma~\ref{lem:finite-closed}), take boxes about the
parameters $(b_v,y_v)$ of $\xi_v$ at $S_0$ on which we can lift
locally preserving the evaluations and the conditions of $\Omega$.
After a small perturbation we may assume that the first coordinate
of $b_v$ is nonzero. At infinity we may translate these
boxes by
\eqn{
        (b,y)\longmapsto(\lambda\cdot b,\lambda y),\qquad
                                      \lambda>0 .
}
Indeed the lifted action of $\lambda^2$ on $\mathcal T'$
multiplies the $i$th coordinate of $U'$ by $\lambda^{d_i}$
and fixes the image in $\mathcal V$. Evaluations are constant along
this path.

Replace $\mathscr H$ by its intersection with $U_1(k)$.
The inverse image of $\mathscr H$
under $\Phi|_S$ is a Hilbert subset. Indeed by the coordinate
change of Lemma~\ref{lem:poly-proj}, $\Phi$ is a projection on
the ambient affine space, so connected covers remain connected
after pullback and restriction to $S$. As in the proof of
Theorem~\ref{th:fibration}, impose this Hilbert condition by
congruences at a finite set $S_1$ of additional good places, with
reduction in $S$ and first coordinate of $b$ a unit.

We first choose $b^0$. Since $\Delta$ is invariant and has
codimension at least two,
Lemma~\ref{lem:weighted-sieve} applies to $A^\circ$ with weights
$d_i,d_i-1$. Take a point of $A^\circ(k)$ on the first
coordinate hyperplane. With the conditions at $S_0\cup S_1$
and the dense open $O$ we obtain $b^0=(x^0,t^0)\in O(k)$ integral
on $A^\circ$ outside $S_0$ and in the translate of its box by
$R_v>0$ at each infinite place. The set $T$ of $v\notin S_0$
where $b^0$ reduces to some $P_j^\circ$ is finite and disjoint
from $S_1$.

For this fixed $b^0$ consider the map
\eq{\label{eq:poly-scale}
 \A^1_\lambda\times{\Gm}_y\longrightarrow U',\qquad
 (\lambda,y)\longmapsto
 \bigl(\lambda^{d_i}x_i^0+\lambda^{d_i-1}t_i^0 y+
                       c_i y^{d_i}\bigr)_i.
}
For $\lambda\ne0$ this is $\Phi(\lambda\cdot b^0,y)$,
and at $\lambda=0$ it is a weighted translate of $c$.
Pull back $g$ by this map. The resulting stack is smooth with
a smooth geometrically integral divisor at $\lambda=0$.
Off the divisor it maps to $\mathcal M_O$. For the pullbacks
of $C$ fix the finite set of exceptions to the models and
formula~\eqref{eq:stack-res} on this family.

To choose $b$ and $y$, take an integer $q>1$ prime to $T$
and these exceptions,
sufficiently close to $1$ at the finite places of $S_0\cup S_1$
that $b=q^M\cdot b^0$ retains the prescribed conditions for every
$M>0$ divisible by $N$. Outside $S_0$ and the primes dividing $q$
the action is by units, so $\bar b$ avoids $\Delta$ and meets
the divisors precisely at $T$.
In addition to the conditions on $y$ at the finite places of
$S_0\cup S_1$, impose
\eqn{
 \algn{
 y&\equiv r_j(\bar b)+1\pmod v
      &&(v\in T,\ \bar b\in P_j^\circ(\F_v)),\\
 y&\equiv1\pmod v &&(v\mid q).
 }
}
With integrality elsewhere these conditions give a translate of
a fixed fractional ideal by the Chinese remainder theorem. Its
covering radius is independent of $M$, so we can choose
$y=R_v q^M y_v+O(1)$ simultaneously at infinity. For large $M$
this gives the required boxes after scaling by $R_v q^M$.
By the conditions at $S_1$ we have $u=\Phi(b,y)\in\mathscr H$.

We now construct a point of $\mathcal T_u(\Ak)^C$. At $S_0$
take the prescribed lifts. At every other place
$u$ is integral on $U'$. Indeed at $T$ the residue avoids the
unique bad root, at the places dividing $q$ it is $c$, and
elsewhere $\bar b\in O(\F_v)$. Lift to integral objects of
$\mathcal T'_0$ over $u$ by the residue field
assertion and Lemma~\ref{lem:res-lift}. Outside $S_0$, $T$ and
the places dividing $q$ these objects are integral on
$\mathcal M_O$, hence their evaluations on $C$ vanish.

For $v\in T$ we have $z_j=1$ on the reduction. Thus the
evaluations vanish by Lemma~\ref{lem:poly-res}
and~\eqref{eq:stack-res}. For $v\mid q$ use~\eqref{eq:poly-scale}
with $\lambda=q^M$. The intersection multiplicity with the
divisor at zero is $M\ord_v(q)$, a multiple of $N$. Since $NC=0$,
the evaluations again vanish by~\eqref{eq:stack-res}.

Write $t=(t_v)_v$ for the resulting point of
$\mathcal T_{0,u}(\Ak)$, whose image lies in $\Omega$.
For $\alpha\in C$ we have
\eqn{
 \sum_v\inv_v\alpha(t_v)
      =\sum_{v\in S_0}\inv_v\alpha(\xi_v)=0 .
}
Since $u\in U_1(k)$, Lemma~\ref{lem:poly-res} gives
$\Br\mathcal T_u=C|_{\mathcal T_u}+\Br_0\mathcal T_u$.
Hence $t\in\mathcal T_u(\Ak)^{\Br}$ by reciprocity.
This proves~\eqref{eq:family-density}.
}

\subsubsection{Application to a stack with a positive cocharacter}

\pf{[Another proof of Theorem~\ref{th:fib-stack} for the presentation
of Theorem~\ref{th:positive}]
Let $a$ be the morphism to the associated gerbe.
Fix $x,\eta,p,w$ as in~\eqref{eq:family-lift}, enlarging
$\Sigma$ so that $\mathcal V$ meets every remaining fibre.
By
Lemma~\ref{lem:positive-affine} we have $U\subseteq\A^r$
with complement of codimension at least two and a central
$k$-cocharacter of $H$ acting with positive weights.
In dimension zero the assertion follows from (iii) and
the lift in $\cZ_{\mathcal V}(\Ak)^{\EB}$, since $U=\Spec k$.
Otherwise the origin is outside $U$ by finiteness of
inertia, so $r\ge2$.

Let $a_1$ denote the action of the cocharacter
on $\cZ$ over $\X$. To lift the action to $\mathcal T$ after
composing with a power map of degree $m$, form the
Cartesian square
\eqn{
 \xymatrix{
        D\ar[r]\ar[d]&\mathcal T\ar[d]^p\\
        \Gm\times\mathcal T\ar[r]_-{a_1(1\times p)}&\cZ .
 }
}
The finite \'etale cover on the left has the diagonal section
at $1$. Take $m$ to be the factorial of the degree of $p$.
On a normal integral \'etale scheme chart of $\mathcal T$
the pullback by the $m$th power on $\Gm$ becomes constant
on the geometric generic fibre over the chart, since the
geometric fundamental group of $\Gm$ is procyclic and the
power map acts by $m$. Hence over the generic point the
cover comes from the field, and the section at $1$ extends
uniquely. It extends over the whole chart by normality and
finiteness. These extensions agree on overlaps by uniqueness. The action law
follows by the same uniqueness on $\Gm^2\times\mathcal T$,
since both lifts agree at $(1,1)$.

We apply Theorem~\ref{th:weighted-family} with
\eqn{
 U'=U^0,\quad \mathcal T'=\mathcal T^0,\quad
 \mathcal T'_0=\mathcal T^0_{\mathcal V},\quad
 \mathcal D=\mathcal T_{\mathcal V}.
}
By~\eqref{eq:family-pi} the geometric fibres of
$\mathcal T'\to U'$ are simply connected and, by the choice
of $\Sigma$ after~\eqref{eq:family-lift}, they all meet
$\mathcal T'_0$. The projection $h:\mathcal D\to\mathcal V$
lifts on $\mathcal T'_0$ by the identity. We take the Hilbert
subset in (iii), shrinking its open of definition so that
$\X_{[u]}\setminus\mathcal V_{[u]}$ has codimension at least two.

For each such $u$, geometric simple connectedness gives
$\mathcal T_u(\Ak)^{\Br}=\mathcal T_u(\Ak)^{\EB}$.
By functoriality on the proper fibres and
Proposition~\ref{pr:open-purity}, the image of
$\mathcal T_{0,u}(\Ak)\cap\mathcal T_u(\Ak)^{\Br}$ lies in
\eqn{
 \mathcal V_{[u]}(\Ak)\cap\X_{[u]}(\Ak)^{\EB}
    =\mathcal V_{[u]}(\Ak)^{\EB}
    =\rescl{\mathcal V_{[u]}(k)},
}
where the last equality is (iii). Its image in $\mathcal V(\Ak)$
therefore lies in $\rescl{\mathcal V(k)}$. By~\eqref{eq:family-density}
the same holds for $x=h(w)$, since $w\in\mathcal D(\Ak)^{\Br}$.
The reverse inclusion follows from~\eqref{eq:res-in-D}.
}

\thm{[Arithmetic purity over a weighted projective stack, cf.~Theorem~\ref{th:purity-fib}{\rm(ii)}]\label{th:weighted-purity}\label{cor:purity-curves}
Let $k$ be a number field, $n\ge1$, and $a_0,\ldots,a_n$
positive integers. Put
\eqn{
 U=\A^{n+1}_k\setminus\{0\},\qquad
 \mathcal P=\mathcal P(a_0,\ldots,a_n)=[U/\Gm],\qquad
 \lambda\cdot(u_i)_i=(\lambda^{a_i}u_i)_i .
}
Let $f:\X\to\mathcal P$ be a proper surjection from a smooth
proper geometrically integral Deligne--Mumford stack over $k$.
For $u\in U(k)$ write $[u]$ for its image in $\mathcal P(k)$
and $\X_{[u]}=\X\times_{\mathcal P,[u]}\Spec k$ for the
$2$-fibre. Assume that
\enmt{[(i)]
\item $\Sigma\subset\mathcal P$ is closed and both $\Sigma$
and $f^{-1}(\Sigma)$ have codimension at least two,
\item $f$ is smooth with geometrically integral fibres over
$\mathcal P\setminus\Sigma$ and its geometric generic fibre
is rationally connected,
\item there is a Hilbert subset $H\subseteq U(k)$ such that
$\rescl{\X_{[u]}(k)}=\X_{[u]}(\Ak)^{\EB}$ for every $u\in H$.
}
Let $E\subset\X$ be a closed substack of codimension at least
two with $f(E)\ne\mathcal P$. For $\mathcal V=\X\setminus E$
we have
\eqn{
          \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
                       =\mathcal V(\Ak)\cap \X(\Ak)^{\EB}.
}
In particular $\rescl{\X(k)}=\X(\Ak)^{\EB}$.

If the geometric generic fibre has dimension at most one,
{\rm(i)} and {\rm(ii)} suffice and the conclusion holds for
every closed $E\subset\X$ of codimension at least two.
}
\pf{
For the weighted presentation of $\mathcal P$, the map to
the associated gerbe is $\mathcal P\to B\Gm$. Since
$H^1(k,\Gm)=0$, its only fibre over a rational object up to
isomorphism is $U$. As $f$ is proper, the inverse image in
$U$ of $\mathcal P\setminus f(E)$ is dense open. On this
open we have $\mathcal V_{[u]}=\X_{[u]}$, so (iii) holds
for $\mathcal V$ after restricting $H$. The first equality
follows from Theorem~\ref{th:fib-stack} and the second
from Proposition~\ref{pr:open-purity}. For $\X$ we take
$E=\varnothing$.

If the geometric generic fibre has dimension at most one,
then $\dim E<n$, hence $f(E)\ne\mathcal P$. The proof of
Corollary~\ref{cor:weighted-curve-fib} gives (iii) on a dense
open of $U$ using only (i) and (ii).
}

We give an example in which there is no smooth point over the
generic point of a component of $\Sigma$ of codimension two.

\cor{\label{cor:purity-root}
Let $F,G$ be forms of the same positive degree over $k$ defining
a smooth complete intersection $C$ of codimension two in
$\PP^n_k$, $n\ge2$. Put
\eqn{
 Z=\PP^n_k\times\PP^1_k,\qquad
 D=\{F(z)X+G(z)Y=0\}\subset Z,\qquad
 \X=\sqrt[\ell]{(Z,D)},\quad \ell\ge2.
}
For every closed substack $E\subset\X$ of codimension at least two,
\eqn{
              \rescl{(\X\setminus E)(k)}=(\X\setminus E)(\Ak).
}
}
\pf{
Off $C$ the divisor $D$ is a section. Over $C$ its differential
in local coordinates is $X\,dF+Y\,dG$, which is nonzero since
$dF,dG$ are independent. Thus $D$ is smooth and the root stack
is smooth, proper and geometrically integral. The projection to
$\PP^n_k$ is smooth off $C$ with geometric fibres
$\mathcal P(1,\ell)$. The inverse image of $C$ has codimension
two. At every geometric point above $C$ we have, in the
root chart,
\eqn{
                 w^\ell=FX+GY,\qquad X\,dF+Y\,dG=0
}
where the second equality holds on the image of the tangent
map. Thus the projection has no smooth point on any of
these fibres.

Since $\mathcal P(1,\ell)$ is simply connected, so is $\bar\X$
by Proposition~\ref{pr:central}. We show that $\Br\X=\Br_0\X$.
The complement of the root divisor is $Z\setminus D$, an affine
line bundle over $\PP^n_k\setminus C$. Indeed the section is the
projectivization of the kernel of the surjection defined by
$(F,G)$ off $C$, which splits locally. Homotopy invariance for
finite coefficients and the Kummer sequence give surjectivity
on Brauer groups from the base of this bundle. Here the
cohomological assertion follows by trivializing the bundle
Zariski locally and using descent. By purity and the projective
bundle formula $\Br(\PP^n_k\setminus C)=\Br k$. Thus
Lemma~\ref{lem:stack-res} gives $\Br\X=\Br_0\X$ by restriction
to $Z\setminus D$. Now apply Theorem~\ref{th:universal} and
the last assertion of Theorem~\ref{th:weighted-purity}.
}

\subsection{Fibrations with rational parameters}\label{sec:rational-fib}

Let $f:\X\to\mathcal B$ be a proper surjection between
smooth proper geometrically integral Deligne--Mumford
stacks over $k$. Fix a dense open $\mathcal B^0$ over
which $f$ is smooth with geometrically integral fibres,
and suppose that the geometric generic fibre is rationally
connected. Take an open $\mathcal V\subseteq\X$ meeting
every geometric fibre over $\mathcal B^0$. Assume that
the complement of $\mathcal V$ in the geometric generic
fibre has codimension at least two.

We shall use a dominant morphism
\eq{\label{eq:rational-param}
                 \rho:A^0\longrightarrow\mathcal B^0,
 \qquad A^0\subseteq\A^d,\quad d\ge1,\quad
                     \codim(\A^d\setminus A^0)\ge2 .
}
We require that the image of the generic point of the
hyperplane at infinity by the rational map
$\PP^d\dashrightarrow B$ to the coarse space of $\mathcal B$
belong to the coarse space of $\mathcal B^0$. The map to
$B$ is defined there by properness. Put
\eqn{
            \cZ_A=\X\times_{\mathcal B,\rho}A^0 .
}
By a simultaneous universal cover we mean a representable
finite \'etale cover $\mathcal R\to\cZ_A$ restricting
to a connected universal cover on every geometric fibre
over $A^0$. In particular we may take the identity if
the fibres are geometrically simply connected.

\thm{\label{th:rational-param}
Let $\rho$ and $\mathcal R$ be as above. Suppose that
on a Hilbert subset of $A^0(k)$ we have
\eq{\label{eq:CT-param}
     \rescl{\mathcal V_{\rho(a)}(k)}=\mathcal V_{\rho(a)}(\Ak)^{\EB}.
}
Let $h:\mathcal D\to\mathcal V$ be a morphism from a
smooth separated geometrically integral Deligne--Mumford
stack of finite type over $k$. If the composite
$\mathcal D\to\X$ lifts to $\mathcal R$ on a dense open of
$\mathcal D$, then
\eqn{
                        h(\mathcal D(\Ak)^{\Br})\subseteq\rescl{\mathcal V(k)}.
}
}

The condition at infinity concerns only the coarse space.
There can be ramification both in extending $\rho$ and
in extending $\mathcal R$.

\pf{
Let $a=(a_1,\ldots,a_d)$, and add a variable $z$.
Over $z\ne0$ pull back by $(a,z)\mapsto a/z$, wherever
$a/z\in A^0$. We show that, after replacing $z$ by $z^e$
for a suitable $e>0$, we have
\eq{\label{eq:cone-lift}
 \rho':U'\to\mathcal B^0,\qquad
 p:\mathcal T'\to\X\times_{\mathcal B}U'
}
extending the map and the finite \'etale cover, with $p$
finite \'etale and $U'\subseteq\A^{d+1}$ an invariant open
with complement of codimension at least two for the action
\eqn{
                  \lambda(a,z)=(\lambda^e a,\lambda z).
}
Indeed the open already defined off $z=0$ has complement
of codimension at least two there. At the generic point of
$z=0$ apply the valuative criterion of Bresciani and Vistoli
\cite[Theorem~3.1]{bv24} to $\mathcal B$. Pulling the root
stack back by the chart adjoining a root of the uniformizer
gives the desired extension of the map after taking a power
of $z$. Its value lies in $\mathcal B^0$ by the condition at
infinity, since $[a:z]$ maps the generic point of $z=0$
to the generic point of the hyperplane.

Spread this extension out over an open neighbourhood. We
can take the domain
invariant. In fact the given isomorphisms on $z\ne0$ extend
uniquely on overlaps by normality and finiteness of the
diagonal of $\mathcal B$. On the saturation one can thus
descend along the smooth surjection from the product of
$\Gm$ with the domain.

Over this open the pullback of $\X$ is smooth with
smooth divisor above $z=0$. For the cover make a further
base change
\eqn{
                    z=w^r,\qquad r=d'! .
}
Here $d'$ is the degree of the cover. Indeed on \'etale scheme charts the factorial of the degree
of the cover is divisible by all the ramification indices
over the divisor. At each generic point of this divisor
$z$ is a uniformizer. By Abhyankar's lemma
\cite[0BRM]{sp} the normalization in the pulled-back
cover is \'etale there. It is finite by excellence, and
\'etale everywhere by purity. These extensions descend by
uniqueness, giving~\eqref{eq:cone-lift}, where $e$ is the
product of the two exponents. The action on the pullback
of $\X$ lifts to $\mathcal T'$ since it does so for
$z\ne0$ and isomorphisms of finite \'etale covers extend
uniquely over normal bases. Both the action law and the
invariance of the map to $\X$ follow by the same uniqueness.

The morphism $\mathcal T'\to U'$ is smooth proper.
Its geometric fibres remain connected and simply connected
by the local triviality and comparison used in
Lemma~\ref{lem:family-cover}. Its geometric generic fibre
is rationally connected by Proposition~\ref{pr:rc-cover}.
Take $\mathcal T'_0$ to be the inverse image of
$\mathcal V$. The lift of $\mathcal D$ gives one to
$\mathcal T'_0$ on the same open, using $z=1$.
The inverse image of the given Hilbert subset under
$(a,z)\mapsto a/z^e$ on $z\ne0$ is a Hilbert subset,
since this map is a projection after a change of coordinates.
Shrink its open of definition so the complements in the
fibres have codimension at least two. For each such
parameter $u$ there is an induced map
\eqn{
 \mathcal T'_{0,u}(\Ak)\cap\mathcal T'_u(\Ak)^{\Br}
             \longrightarrow\mathcal V_{\rho'(u)}(\Ak)^{\EB}
}
by simple connectedness and Proposition~\ref{pr:open-purity},
as in the second proof of Theorem~\ref{th:fib-stack}. Apply
\eqref{eq:CT-param} and Theorem~\ref{th:weighted-family}.
}

\subsubsection{Retract rational bases}

We recall a fact about Hilbert subsets. If $\rho:M\to N$
is a dominant morphism of smooth geometrically integral
varieties with a rational section, the inverse image of
a Hilbert subset contains a Hilbert subset. Indeed for a
connected finite \'etale cover of an open of $N$, each
connected component of the pullback is surjective over
the corresponding open of $M$. Pulling back further by
the section, defined after shrinking $N$, proves that
there is just one such component.

\cor{\label{cor:retract-fib}
Suppose $\mathcal B=B$ is a smooth proper retract rational
variety and $f$ is smooth with geometrically integral
fibres and geometrically simply connected, rationally
connected geometric generic fibre. Suppose that
\eqn{
                        \rescl{\X_b(k)}=\X_b(\Ak)^{\EB}
}
on a Hilbert subset of $B(k)$. Then
$\rescl{\X(k)}=\X(\Ak)^{\EB}=\X(\Ak)^{\Br}$.
}
\pf{
Take a dominant rational map $\A^d\dashrightarrow B$
with a rational section, $d\ge1$. It is defined on an open
as in~\eqref{eq:rational-param} by properness of $B$.
Take $\mathcal B^0=B$, $\mathcal V=\mathcal D=\X$ and
$h=1_{\X}$. All geometric fibres are simply connected by
the comparison in Lemma~\ref{lem:family-cover}. Take the
identity for $\mathcal R\to\cZ_A$. The section
pulled back to $\X$ gives the required lift over a dense
open, and the preceding observation gives~\eqref{eq:CT-param}.
Apply Theorem~\ref{th:rational-param} and~\eqref{eq:intro-incl}.
}

\subsubsection{A criterion on the fibres of a morphism to a gerbe}

Let $a:\mathcal B\to\mathcal H$ be as in
Section~\ref{sec:general-fibration}, satisfying (a). We
do not need (b) here. Retain the hypotheses on $f$ and
$\mathcal V$ at the beginning of Section~\ref{sec:rational-fib} and assume
further that
\eq{\label{eq:affine-codim}
 \codim_{\mathcal B}(\mathcal B\setminus\mathcal B^0)\ge2,\qquad
 \codim_\X f^{-1}(\mathcal B\setminus\mathcal B^0)\ge2 .
}
For $\eta\in\mathcal H(k)$ write $U=\mathcal B_\eta$,
$H=\Aut(\eta)$, $U^0=U\times_{\mathcal B}\mathcal B^0$.
For each $\eta$ with $U(\Ak)\ne\varnothing$ we suppose that
\enmt{[(i)]
\item $\rescl{\mathcal V_{[u]}(k)}=\mathcal V_{[u]}(\Ak)^{\EB}$
on a Hilbert subset of $U(k)$,
\item there is a dominant morphism $\sigma:A^0\to U^0$
with geometrically integral generic fibre, where $A^0$ is
as in~\eqref{eq:rational-param}. Its composite $\rho$ with
$U^0\to\mathcal B^0$ satisfies the condition at infinity
in~\eqref{eq:rational-param}.
}

\prop{\label{pr:section-param}
Suppose that for every such $\eta$, at the generic point
$u\in U(k(U))$ there are a point $t\in A^0(k(U))$ and
an element $p\in H^\circ(k(U))$ such that
\eq{\label{eq:modulo-section}
                      u=\sigma(t)p,
}
where $p$ belongs to the image of $J(k(U))\to H^\circ(k(U))$
for a homomorphism of $k$-groups $J\to H^\circ$ with $J$
linear, connected and geometrically simply connected. Then
$\rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}$.
In particular we may take $p=1$ when $\sigma$ has a
rational section.
}
\pf{
Take $x\in \mathcal V(\Ak)^{\EB}$. By~\eqref{eq:family-lift} we obtain
$\eta$, a form $\mathcal T\to\cZ=\X\times_{\mathcal B}U$
of the geometric universal cover and $w\in \mathcal T_{\mathcal V}(\Ak)^{\Br}$
above $x$. Here~\eqref{eq:affine-codim} is used for
$\cZ^0\subseteq\cZ$. We need no purity assertion
for $\cZ_{\mathcal V}\subseteq\cZ$. In particular
$U(\Ak)\ne\varnothing$. By~\eqref{eq:family-pi}, in the
Cartesian square
\eqn{
 \xymatrix{
 \mathcal R\ar[r]\ar[d]&\mathcal T\ar[d]\\
 \cZ_A\ar[r]&\cZ
 }
}
induced by $\sigma$, the left vertical map is a simultaneous
universal cover. The Hilbert subset in
(i) pulls back to a Hilbert subset by (ii), since connected
covers remain connected under an extension with geometrically
integral generic fibre.

The $J$-action on $\cZ$ over $\X$ lifts to $\mathcal T$.
We have to complete the $2$-commutative diagram
\eqn{
 \xymatrix{
 \mathcal T\times J\ar[d]\ar@{-->}[r]&\mathcal T\ar[d]\\
 \cZ\times J\ar[r]&\cZ .
 }
}
Pull back the finite \'etale cover to $\mathcal T\times J$
by the action. It is geometrically
constant by K\"unneth and has a section over $1\in J$.
The latter extends uniquely, first geometrically and then
over $k$. The action law follows by uniqueness. On the
open where~\eqref{eq:modulo-section} and the chosen lift
of $p$ to $J$ are defined, act by the inverse of this lift.
The new point of $\mathcal T$ lies over $\sigma(t)$ and
has unchanged image in $\X$. Together with $t$ this gives
the required lift to $\mathcal R$ on a dense open of
$\mathcal T_{\mathcal V}$. The open is dense since
$\mathcal T_{\mathcal V}\to U$ is dominant.
Apply Theorem~\ref{th:rational-param} with
$\mathcal D=\mathcal T_{\mathcal V}$ and project $w$.
}

\subsubsection{Flag varieties and their finite gerbes}

Let $G$ be a semisimple simply connected $k$-group
with a parabolic $P$ containing no geometric almost simple
factor of $G$. Let $P^-$ be an opposite parabolic. For a
field $L/k$ denote by $G(L)^+$ the subgroup generated by
the $L$-points of the two unipotent radicals, as in
\cite[Fait~4.3]{gille09}. Put $P'=[P,P]$. We consider the
condition
\eq{\label{eq:elementary-P}
                G(L)=G(L)^+P'(L)\quad\text{for every } L/k .
}
The group $P'$ is geometrically simply connected. Indeed
it is an extension of the simply connected derived group
of a Levi subgroup by the unipotent radical. Over the
algebraic closure the simple coroots of the Levi are a
subset of a basis of the cocharacter lattice of a maximal
torus of $G$, which proves the assertion on the derived group.

\lemm{\label{lem:elementary-P}
Condition~\eqref{eq:elementary-P} holds for products of
restrictions of scalars of the following absolutely almost
simple groups with a proper parabolic over the field of
definition.
\enmt{[(i)]
\item Simply connected groups which are retract rational
over that field. These include quasi-split simply connected
groups and the simply connected groups of types $B$ and $C$.
\item Simply connected groups of inner type $A$.
}
}
\pf{
We may work with each factor over its field of definition,
since a scalar extension of a restriction of scalars
gives the corresponding product on points. For (i) use
\cite[Corollaire~5.10 and Th\'eor\`eme~6.1]{gille09}.

For (ii) work over $L$. Write $G=\SL_m(D)$ with $D$
a central division algebra. The parabolic stabilizes a
flag of right $D$-spaces. Choose a basis adapted to the flag,
with $s\ge2$ diagonal blocks. The elementary matrices lie
in $G(L)^+$, since the entries between different blocks
are in the two radicals and entries within a block are
obtained by commutators through another block.

By row reduction over $D$ it remains to consider a diagonal matrix
of reduced norm one. In block $i$ let $b_i$ be the ordered
product of its diagonal entries. For $i<s$ insert $b_i$
at the first position of block $i$ and $b_i^{-1}$ at the
first position of block $s$, leaving the other entries
equal to $1$. This matrix is a product of elementary matrices,
since on these two coordinates
\eqn{
 w(b)=
 \pmt{1&b\\0&1}
 \pmt{1&0\\-b^{-1}&1}
 \pmt{1&b\\0&1},\qquad
        w(b)w(-1)=\operatorname{diag}(b,b^{-1}).
}
Use the same matrices $w(1)$ for row interchanges with
sign in the reduction. The product of the inserted
matrices has the prescribed reduced norm on every block,
including the last. The remaining matrix lies in the
product of the reduced norm one groups of the blocks,
which is the derived group of the Levi. This proves (ii).
}

\thm{\label{th:flag-base}
Suppose that $\bar{\mathcal B}$ has a connected finite
\'etale cover which is a finite gerbe over a flag variety
$F$. Use the tower in Corollary~\ref{cor:geometric-flag}
and its morphism $a:\mathcal B\to\mathcal H$ obtained from
Lemmas~\ref{lem:flag-presentation} and~\ref{lem:finite-steps}.
For each $\eta\in\mathcal H(k)$ with $U(\Ak)\ne\varnothing$
let $G,P$ be the forms of the simply connected group and
parabolic of the flag step given by that presentation.

Suppose that~\eqref{eq:affine-codim} holds and that for
each such $\eta$ we have~\eqref{eq:elementary-P} and
\eqn{
            \rescl{\mathcal V_{[u]}(k)}=\mathcal V_{[u]}(\Ak)^{\EB}
              \quad\text{on a Hilbert subset of }U(k).
}
Then $\rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}$. There is no
hypothesis on the Brauer group or the fundamental group
of the rationally connected geometric generic fibre.
}
\pf{
In this tower the geometric torsor at the step before the
flag bundle is a point, since the base there is a finite
gerbe over $k$. Thus the scheme $U$ is a $G$-torsor
by Lemma~\ref{lem:flag-presentation}. The last finite
gerbe leaves the scheme unchanged by
Lemma~\ref{lem:finite-steps}. If $U(\Ak)\ne\varnothing$,
the Hasse principle \cite[Theorem~6.6]{pr94} identifies
$U$ with $G$. The map $U\to\mathcal B$ composed with the
coarse map factors as
\eqn{
                        G\longrightarrow G/P\longrightarrow B .
}
Here the second map is finite. Indeed after base change
to $\kb$ it is the coarse map of the finite cover from
the universal cover, finite by properness and finiteness
of the geometric fibres. Moreover we have a finite
\'etale surjection $H^\circ\to P$ encoding the action on
$G$, by the two lemmas. It admits a unique lift of the
inclusion $P'\to P$ carrying the identity to the identity,
since $P'$ is geometrically simply connected. The lift is
a homomorphism by uniqueness. For $G=1$ apply
Proposition~\ref{pr:section-param} with the constant map
from $\A^1$.

For $G\ne1$ put $L=k(G)$ and let $\xi\in G(L)$ denote
the generic point. By~\eqref{eq:elementary-P}, write
$\xi=\xi_0 p$ with $p\in P'(L)$ and with $\xi_0$ a product
of elements in the two radicals. Thus there is a product
map $w:\A^b\to G$ with $\xi_0\in w(\A^b(L))$, using
exponential coordinates. We may append further factors
so that $w_{\kb}$ has a rational section. Indeed over
$\kb(G)$ the generic point is a product of elements of
the same radicals, by \cite[Fait~4.3 and Corollaire~5.10]{gille09}
for the split group. In particular $w$ is dominant.

Consider the map
\eqn{
       \sigma:\A^{2b}\longrightarrow G,\qquad
          (t_1,t_2)\longmapsto \gamma w(t_1)w(t_2)
}
for $\gamma\in G(k)$. This map has geometrically integral
generic fibre. Indeed over $\kb$ it has a rational section,
taking $t_2=0$. As in the observation before
Corollary~\ref{cor:retract-fib}, the pullback of every
connected finite \'etale cover of an open of $G_{\kb}$ is
connected. This gives the assertion on the generic fibre
by applying it to finite extensions of $\kb(G)$ and using
characteristic zero. By generic smoothness $w$ is smooth
on a dense open, and $\sigma$ is smooth whenever either
input belongs to that open. Thus $\sigma^{-1}(G\setminus U^0)$
has codimension at least two independently of $\gamma$.

For $\gamma=1$ take the value of the rational map to $G/P$
at the generic point of the hyperplane at infinity. The
flag variety is proper, so this value exists. We may choose
$\gamma\in G(k)$ moving the value into the inverse image
of the coarse space of $\mathcal B^0$. Indeed the condition
is open and nonempty over the residue field by transitivity,
and $G(k)$ is Zariski dense even over this extension by
dominance of $w$. Take $A^0=\sigma^{-1}(U^0)$. Finally
the factorization of $\xi$ applies to $\gamma^{-1}\xi$ by
translation of the function field. Taking $t_2=0$ gives
\eqref{eq:modulo-section}, using the lift of $P'$ above.
Proposition~\ref{pr:section-param} proves the theorem.
}

Theorem~\ref{th:flag-base} applies in particular if all
the simple factors of the geometric group of the flag
step have types $B$ and $C$ in any combination. One can
also use complete flags of arbitrary type. Indeed a form
of a Borel subgroup makes $G$ quasi-split. Use
Lemma~\ref{lem:elementary-P} in both cases.

\cor{\label{cor:flag-base-P}
Suppose that $\mathcal B$ is as in Theorem~\ref{th:flag-base}
with the indicated group condition. Assume
\eqref{eq:affine-codim}. If over a dense open of $\mathcal B^0$
each fibre at a $k$-object satisfies~\eqref{eq:property-P},
then $\X$ satisfies~\eqref{eq:property-P}.
}
\pf{
Use the factorization $\mathcal Y\to\mathcal B_1$ in the
proof of Theorem~\ref{th:iterate-fibration}.
For the finite \'etale cover $\mathcal B_1$ of $\mathcal B$
use the same presentation with the extra finite \'etale
step of Lemma~\ref{lem:finite-steps}. Every form at this
step is a form at the preceding step, with the same scheme
$U$, the same $G,P$ and the same identity component of the
acting group. The proof of Theorem~\ref{th:flag-base} thus
applies unchanged.

The geometric generic fibre of
$\mathcal Y\to\mathcal B_1$ is rationally connected by
Proposition~\ref{pr:rc-cover} and Lemma~\ref{lem:rc-steps}.
The rational fibres over a dense open satisfy arithmetic
purity. Given any open of $\mathcal Y$ with complement of
codimension at least two, enlarge the exceptional locus on
the base to ensure that the open meets every remaining
geometric fibre, as after~\eqref{eq:family-lift}. The
complement has codimension at least two on a dense open
of the base. This gives the required Hilbert condition and
proves the assertion.
}

\subsubsection{The centre of the fibre fundamental group}

For a flag variety as base the group hypothesis can also
be replaced by a condition on two finite groups.
Let $B=G/P$ with $G,P$ as above. Let $M$ be a Levi subgroup
of $P$ over $k$ and put $S=Z(M)^\circ$, $Q=P/P'$.
Let $c_P$ be the exponent of the kernel of the isogeny
$S\to Q$. Put $\Pi_F=\pi_1^{\et}(F)$, where $F$ now
denotes the geometric generic fibre of $f$.

\thm{\label{th:flag-coprime}
In the situation of Section~\ref{sec:rational-fib} take $\mathcal B=B=G/P$.
Suppose $B\setminus\mathcal B^0$ has codimension at least
two, and if $\Pi_F\ne1$ assume the same for its inverse
image in $\X$. Suppose that
\eqn{
       \rescl{\mathcal V_b(k)}=\mathcal V_b(\Ak)^{\EB}
                  \quad\text{on a Hilbert subset of } B(k).
}
Put $C_f=\ker(\Pi_F\to\pi_1^{\et}(\bar\X))$ for the map
induced by the geometric generic fibre. If either
\eqref{eq:elementary-P} holds or
\eq{\label{eq:centre-coprime}
                   \gcd(c_P,\exp C_f)=1,
}
then $\rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}$.
We have $C_f\subseteq Z(\Pi_F)$. In particular the assertion
holds if $\Pi_F$ is centreless or if the map to
$\pi_1^{\et}(\bar\X)$ is injective. If $\Pi_F=1$, then we also have
$\mathcal V(\Ak)^{\EB}=\mathcal V(\Ak)^{\Br}$ provided
$\codim_\X(\X\setminus\mathcal V)\ge2$.
}
\pf{
If $B$ is a point the result follows at once from the
fibre hypothesis and purity. Otherwise use the morphism
$B\to BP$ corresponding to $G\to B$. The group $G$
satisfies~\eqref{eq:trivial-Y} geometrically by
\cite[proof of Lemma~2.1]{cdx19comparing}, as in
Lemma~\ref{lem:flag-presentation}. Take $x\in \mathcal V(\Ak)^{\EB}$.
In applying~\eqref{eq:family-lift} the only possible
$P$-torsor is trivial. Indeed the induced $G$-torsor has an
ad\`ele and hence is trivial. Moreover
\eqn{
                   \ker\bigl(H^1(k,P)\to H^1(k,G)\bigr)=1
}
since $G(k)$ acts transitively on $(G/P)(k)$. To see this,
move a point into the opposite open cell by $G(k)$, which is
Zariski dense by the unipotent product construction in
Theorem~\ref{th:flag-base}. The cell is a single orbit of
the opposite radical.

Thus we have a form $\mathcal T\to\cZ=\X\times_B G$
of the geometric universal cover as in~\eqref{eq:family-lift}.
If $\Pi_F=1$, the argument for~\eqref{eq:family-pi} works
without the second codimension assumption and gives
$\pi_1^{\et}(\bar{\cZ})=1$. The same holds for
$\bar\X$ since a $P$-torsor has geometrically connected
fibres. This proves the last assertion by purity.
By~\eqref{eq:family-pi} the map from the fibre identifies
$\Pi_F$ with $\pi_1^{\et}(\bar{\cZ})$. By K\"unneth applied
to the action the image of an orbit map is central. We have
\eqn{
       \im\bigl(\pi_1^{\et}(\bar P)\to
                  \pi_1^{\et}(\bar{\cZ})\bigr)=C_f .
}
Indeed the image maps trivially to $\pi_1^{\et}(\bar\X)$.
Conversely
a finite \'etale cover of $\bar{\cZ}$ on which this image
acts trivially descends to $\bar\X$. Its two pullbacks by the
projection and the action on $\bar{\cZ}\times\bar P$ are
uniquely isomorphic extending the identity over $1$, by
K\"unneth. The cocycle condition follows by the same uniqueness.
This proves the assertion on the kernel.
For all $\Pi_F$ the Hilbert subset pulls back to $G$
since $P$ is geometrically integral. Under
\eqref{eq:elementary-P} apply the proof of
Theorem~\ref{th:flag-base} directly with this presentation.

Assume~\eqref{eq:centre-coprime} and put $m=\exp C_f$.
There is a morphism
\eq{\label{eq:lift-P-power}
        \mathcal T\times P\longrightarrow\mathcal T
}
above $(z,p)\mapsto zp^m$ on $\cZ\times P$,
restricting to the identity over $1$. Indeed the power map
acts by $m$ on $\pi_1^{\et}(\bar P)$ by K\"unneth, so the
composite with the orbit map induces zero on geometric
fundamental groups. The pullback of the finite \'etale cover to
$\mathcal T\times P$ is therefore geometrically constant.
As in Proposition~\ref{pr:section-param} extend the section
over $1$. We do not require a group action
in~\eqref{eq:lift-P-power}.

The torus $Q$ is quasi-trivial. Indeed over $\kb$ the
characters of $P$ have as basis the fundamental weights
corresponding to the omitted simple roots, since $G$ is
simply connected. This basis is permuted by Galois, as
one sees by bringing the conjugate maximal torus and
Borel subgroup back by an element of $P$.
Multiplication by $c_P$ on $Q$ factors through a
homomorphism $j:Q\to S$. For every field $L/k$ we have
\eqn{
                          j(Q(L))\subseteq G(L)^+ .
}
Indeed $Q$ is an open of affine space and its points are
$R$-equivalent to the identity, using rational maps
defined at the two points. Apply
\cite[Th\'eor\`eme~7.2]{gille09} to the isotropic absolutely
almost simple factors, passing to the fields of definition
in the restrictions of scalars. The given parabolic
ensures isotropy for each of them.

Write $L=k(G)$ and $\xi$ for the generic point. The open
cell gives $\xi=up$ with $u\in R_u(P^-)(L)$ and $p\in P(L)$.
Write $q$ for the image of $p$ in $Q(L)$, and choose
integers $a,b$ with $ac_P+bm=1$. We have
\eqn{
       \xi=u j(q)^a p' (p^b)^m,\qquad
                   p'=j(q)^{-a}p^{1-bm}\in P'(L).
}
Thus in the construction of $\sigma$ in
Theorem~\ref{th:flag-base} we can use $u j(q)^a$ in place
of $\xi_0$. To lift the projection of
$\mathcal T_{\mathcal V}$ on a dense open, first apply
\eqref{eq:lift-P-power} with $p^{-b}$ and then the lift of
the $P'$-action with $(p')^{-1}$, evaluating both rational
functions at the original parameter after the translation
by $\gamma^{-1}$. This changes the parameter to the value
of $\sigma$ and preserves the image in $\X$. The proof of
Proposition~\ref{pr:section-param} now applies.
}

\cor{\label{cor:ordinary-flag}
Let $B$ be any flag variety and $f:X\to B$ a surjective
morphism from a smooth projective geometrically integral
variety. Assume that $f$ is smooth with geometrically
integral fibres off a closed set of codimension at least
two on $B$ and that its geometric generic fibre is
rationally connected. If $\mathrm{CT}(X_b/k)$ holds on a
Hilbert subset of $B(k)$, then $\mathrm{CT}(X/k)$ holds.
If the fibres on a Hilbert subset satisfy arithmetic
purity, then $X$ satisfies arithmetic purity as well.
}
\pf{
The variety $X$ is geometrically rationally connected by
\cite[Corollary~1.3]{ghs}. By functoriality we may suppose
$B(\Ak)^{\Br}\ne\varnothing$. Then $B(k)$
is nonempty by Theorem~\ref{th:flag-tower} since $\bar B$
is simply connected. Present $B$ as $G/P$ using the
simply connected cover of the connected automorphism
group. We have $\Pi_F=1$ by
\cite[Corollary~4.18]{debarre01}. Apply Theorem~\ref{th:flag-coprime}
to $X$ or to the given open of $X$, enlarging the
exceptional locus as after~\eqref{eq:family-lift}.
}

\section{Universal gerbes, norm equations and root stacks}\label{sec:universal-gerbes}

\subsection{The class of a universal gerbe}

We recall the universal $n$-gerbe considered by Raskind in
joint work with Scharaschkin on simply connected surfaces
\cite[\S A.12]{ras02gerbes}, \cite{rs04surfaces}. We use the dual of the second
cohomology with finite coefficients. This gives the
construction in arbitrary dimension. We shall describe
the pullback on the geometric Brauer group and use
Theorem~\ref{th:second-gerbe} for the approximation problem.

Let $\mathcal Y$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. For $m\ge1$ put
\eqn{
 M_m(\mathcal Y)=H^2(\ol{\mathcal Y},\mu_m),
 \qquad C_m(\mathcal Y)=\underline{\Hom}(M_m(\mathcal Y),\mu_m)
}
with the natural Galois actions. These are finite by
cohomological descent on the nerve of an \'etale atlas
and finiteness with finite coefficients.

For the construction of the universal gerbe assume now that
$\pi_1^{\et}(\ol{\mathcal Y})=1$. For every finite commutative
$k$-group $A$ killed by $m$ we have a natural
Galois equivariant isomorphism
\eq{\label{eq:finite-universal}
 H^2(\ol{\mathcal Y},A)\xrightarrow{\ \sim\ }
 \Hom_{\kb}(C_m(\mathcal Y),A),\qquad
      \alpha\longmapsto(\chi\mapsto\chi_*\alpha)^\vee .
}
Indeed the assertion for $\mu_m$ is duality for finite
groups. Over $\kb$ write $A$ as the kernel of a homomorphism
between two powers of $\mu_m$. The functor on the left
preserves this kernel, since $H^1$ vanishes for every finite
constant abelian group, including the image and cokernel
of the homomorphism.

\defi{\label{def:universal-m}
A universal $m$-gerbe on $\mathcal Y$ is a gerbe banded by
$C_m(\mathcal Y)$ whose geometric class corresponds to the
identity in~\eqref{eq:finite-universal}. Equivalently one
may use any finite commutative band killed by $m$ for which
pushout by characters induces an isomorphism onto
$M_m(\mathcal Y)$.
}

\prop{\label{pr:universal-m}
A universal $m$-gerbe on $\mathcal Y$ exists if and only if
one exists over each real completion of $k$. In particular
this holds if $\mathcal Y$ has local objects at the real places.
With the band fixed as in Definition~\ref{def:universal-m},
the set of classes of such gerbes of type $1_{C_m(\mathcal Y)}$,
if nonempty, is a principal homogeneous
space under $H^2(k,C_m(\mathcal Y))$.

Let $q:\mathcal R\to\mathcal Y$ be any universal $m$-gerbe.
Then $\mathcal R$ is geometrically simply connected,
$q^*$ identifies $\Pic\ol{\mathcal Y}$ with
$m\Pic\ol{\mathcal R}$, and pullback induces an
isomorphism
\eq{\label{eq:gerbe-Br-quot}
  \Br\ol{\mathcal Y}/(\Br\ol{\mathcal Y})[m]
                 \xrightarrow{\ \sim\ }\Br\ol{\mathcal R}.
}
}

\pf{
Put $C=C_m(\mathcal Y)$ and $\Gamma=\Gal(\kb/k)$.
Since $H^1(\ol{\mathcal Y},C)=0$, Hochschild--Serre gives
the exact sequence
\eqn{
 0\to H^2(k,C)\to H^2(\mathcal Y,C)
 \to H^2(\ol{\mathcal Y},C)^\Gamma
 \xrightarrow{d_3} H^3(k,C)\to H^3(\mathcal Y,C).
}
Let $\alpha$ correspond to $1_C$ in~\eqref{eq:finite-universal}.
By \cite[I, Theorem~4.10(c)]{milneadt}, $d_3(\alpha)$ vanishes
if and only if it vanishes at all real places. Applying the
same exact sequence over $k_v$ gives the equivalence. In
particular an object of $\mathcal Y(k_v)$ splits the last
arrow over $k_v$. Exactness also gives the description of
the set of lifts.

We now work over $\kb$. Every finite \'etale cover of
$\ol{\mathcal R}$ on which $C$ acts trivially descends to
$\ol{\mathcal Y}$, as one sees on a trivialization of the
gerbe. Since the band is constant, the image of $C$ in
$\pi_1^{\et}(\ol{\mathcal R})$ is normal. Thus this fundamental
group is a quotient of $C$. A nontrivial quotient would give
a $\mu_m$-torsor on $\ol{\mathcal R}$ of nonzero weight
$\chi:C\to\mu_m$, whence $\chi_*\alpha=0$, contrary
to~\eqref{eq:finite-universal}.

By descent $q^*$ is injective on Picard groups and its
image consists of the line bundles of weight zero.
In particular it contains $m\Pic\ol{\mathcal R}$. Conversely
the gerbe of $m$th roots of a line bundle on $\ol{\mathcal Y}$
is a pushout of $\ol{\mathcal R}$, so the pullback of the
bundle has an $m$th root.

The weight sequence gives
\eqn{
 \Pic\ol{\mathcal R}\longrightarrow\widehat C
 \xrightarrow{\chi\mapsto\chi_*\alpha}
 \Br\ol{\mathcal Y}\xrightarrow{q^*}\Br\ol{\mathcal R}.
}
By~\eqref{eq:finite-universal} the middle arrow identifies,
via $\widehat C\simeq H^2(\ol{\mathcal Y},\mu_m)$, with the
Kummer map to $(\Br\ol{\mathcal Y})[m]$ followed by inclusion.
It remains to prove surjectivity of $q^*$. As in
Lemma~\ref{lem:kill-Br}, represent a class in $\Br\ol{\mathcal R}$
by a $\mu_n$-gerbe $\mathcal E$. Its composite with $q$ is a gerbe
with constant band given by a central extension
\eqn{
                   1\to\mu_n\to J\to C\to1 .
}
The gerbe of band-preserving equivalences from $BJ$
to $\mathcal E$ is banded by $Z(J)$ and maps to
$\ol{\mathcal R}$ by evaluation and projection.
Thus the class of $\ol{\mathcal R}$ comes from
$H^2(\ol{\mathcal Y},Z(J))$. If the image of $Z(J)$ in $C$
were proper, a nonzero character $\chi:C\to\mu_m$ trivial
on this image would satisfy $\chi_*\alpha=0$. Hence
$J=Z(J)\mu_n=Z(J)$. We may therefore extend the inclusion
$\mu_n\hookrightarrow\Gm$ to a character $\psi$ of $J$.
The pushout $\psi_*\mathcal E$ represents a torsion class on
$\ol{\mathcal Y}$ since $\psi$ has finite order. Over
$\ol{\mathcal R}$ the natural map from $\mathcal E$ to
$q^*(\psi_*\mathcal E)$ induces the given inclusion on
$\mu_n$. Thus its pullback represents the required Brauer class.
}

\cor{\label{cor:gerbe-mn}
A universal $n$-gerbe on a universal $m$-gerbe over
$\mathcal Y$ is a universal $mn$-gerbe over $\mathcal Y$.
Conversely every universal $mn$-gerbe factors in this way,
up to identification of the bands.
}
\pf{
Let $\cS\to\mathcal R\to\mathcal Y$ be such a
composite. Since the total stack is geometrically simply
connected, the relative inertia of the composite is pulled
back from a finite $k$-group, necessarily commutative by
the conjugation action. It is killed by $mn$. Characters
of this group inject by pushout into $M_{mn}(\mathcal Y)$,
since a character in the kernel would give a torsor on
$\ol{\cS}$ inducing this character on inertia.
The two groups have the same order. Indeed
\eqn{
      |M_{mn}(\mathcal Y)|=
          |M_m(\mathcal Y)|\,|M_n(\mathcal R)|
}
by Kummer and Proposition~\ref{pr:universal-m}. Here
$\Pic\ol{\mathcal Y}$ is torsion free by Kummer and
the Brauer group calculation uses
$(B/B[m])[n]=B[mn]/B[m]$ for $B=\Br\ol{\mathcal Y}$.

Conversely the inclusion $\mu_m\to\mu_{mn}$ induces an
injection $M_m(\mathcal Y)\to M_{mn}(\mathcal Y)$ since
$H^1(\ol{\mathcal Y},\mu_n)=0$. Push out along the
dual surjection of bands. This gives a universal $m$-gerbe
$\mathcal R$, and the map to it is a gerbe with band the
kernel of that surjection. The kernel is killed by $n$
since the cokernel on cohomology embeds in
$H^2(\ol{\mathcal Y},\mu_n)$. The same injectivity
by simple connectedness and the displayed order formula
show that the gerbe over $\mathcal R$ is a universal
$n$-gerbe in the sense of Definition~\ref{def:universal-m}.
}

Let $\mathcal G$ be a finite gerbe over a geometrically
connected finite \'etale cover of $\mathcal B$. For a
geometric point $\bar g$ let $A_0$ be the inertia at
$\bar g$ relative to $\mathcal B$. Put
\eq{\label{eq:relative-kernel}
 J_{\mathcal G/\mathcal B}
       =\ker\bigl(A_0\to\pi_1^{\et}(\ol{\mathcal G},\bar g)\bigr)
       \subseteq Z(A_0).
}
Indeed the action on the fibre of the finite locally
constant sheaf of relative inertia is conjugation. The
kernel is independent of the geometric point up to
transport. Equivalently its elements act trivially on
every geometric finite \'etale cover.

We may also take for $\mathcal G\to\mathcal B$ any smooth
proper surjection of relative dimension zero
between geometrically integral Deligne--Mumford stacks.
Indeed the relative diagonal is proper and \'etale.
Over an \'etale neighbourhood of a geometric point of the
base take sections through representatives of all the
isomorphism classes of the fibre. Their images are open
and closed, since the locus of isomorphism with a section
is the image of a base change of the relative diagonal.
After shrinking the neighbourhood these images are disjoint
and exhaust the source, by properness. They are gerbes with
finite \'etale inertia. Thus the sheaf of relative connected
components is a representable finite \'etale cover of the
base and the map to it is a finite gerbe.
In particular we can take any tower of these
morphisms. For two steps we have an exact sequence
\eqn{
 1\longrightarrow J_{\mathcal G/\mathcal M}
   \longrightarrow J_{\mathcal G/\mathcal B}
   \longrightarrow J_{\mathcal M/\mathcal B}
}
at the first two groups, by functoriality of the maps
from inertia to the fundamental groups. Thus we may use
the product of the exponents of the kernels at the
successive steps.

\thm{\label{th:intrinsic-gerbes}
Let $\mathcal B$ be smooth, separated, geometrically integral
and Deligne--Mumford of finite type over $k$. Assume only
that its geometric fundamental group is finite. Fix $m\ge1$.
Take $\mathcal G$ as above and suppose
$mJ_{\mathcal G/\mathcal B}=0$. In particular it suffices
that the exponent of $Z(A_0)$ divide $m$.
For every nonempty open $\mathcal V\subseteq\mathcal G$
we have
\eq{\label{eq:intrinsic-gerbes}
          \mathcal V(\Ak)^{\EB}
       =\bigcup_{\mathcal Y,\mathcal R,r}
                      r\bigl((r^{-1}\mathcal V)(\Ak)^{\EB}\bigr),
          \qquad r:\mathcal R\longrightarrow\mathcal G .
}
Here $\mathcal Y$ runs through the forms of the geometric
universal cover of $\mathcal B$, $\mathcal R$ through the
universal $m$-gerbes on $\mathcal Y$, and $r$ through the
smooth morphisms over $\mathcal B$. We also have
\eq{\label{eq:intrinsic-closure}
           \rescl{\mathcal V(k)}=
                  \bigcup_{\mathcal Y,\mathcal R,r}
                        r\bigl(\rescl{(r^{-1}\mathcal V)(k)}\bigr).
}

If the complement of $\mathcal V$ has codimension at least
two, we may replace $(\EB)$ by $\Br$ on the right of
\eqref{eq:intrinsic-gerbes}. Thus arithmetic
purity for all the $\mathcal G$ is equivalent to arithmetic
purity for all the $\mathcal R$. The same equivalence holds
for the equality of rational closure and \'etale Brauer--Manin
set on the whole stacks.
}

\pf{
Let $x\in \mathcal V(\Ak)^{\EB}$. Its image belongs to $\mathcal G(\Ak)^{\EB}$.
The geometric fundamental group of $\mathcal G$ is finite
as in Theorem~\ref{th:gerbe-products}. By
Theorem~\ref{th:universal} a form of its geometric universal
cover exists and is a torsor. Apply Lemma~\ref{lem:all-torsors}
to its restriction to $\mathcal V$. After twisting, we have
a form $p:\mathcal W\to\mathcal G$ and a lift
$w\in (p^{-1}\mathcal V)(\Ak)^{\EB}$, also when the deleted set
contains divisors.

As in the proof of Theorem~\ref{th:gerbe-products} with
one factor, the homomorphism
$\Gamma_k\simeq\pi_1^{\et}(\mathcal W)\to\pi_1^{\et}(\mathcal B)$
is a section of the projection to $\Gamma_k$.
Its image has finite index, so $\mathcal W\to\mathcal B$
factors through a form $\mathcal Y$ of the geometric universal
cover. Over $\kb$ the finite \'etale cover below $\mathcal G$
splits on $\ol{\mathcal Y}$. On the selected component,
$\ol{\mathcal W}$ is a connected finite \'etale cover of a
gerbe on $\ol{\mathcal Y}$. The orbits of relative inertia on
its sheets descend to a connected finite \'etale cover of
$\ol{\mathcal Y}$, hence there is just one orbit. Thus
$\mathcal W\to\mathcal Y$ is a gerbe. Its relative inertia is
pulled back from a finite $k$-group $A$ by geometric simple
connectedness of $\mathcal W$. Conjugation is trivial, so
$A$ is commutative and bands the gerbe. Its geometric group is precisely
$J_{\mathcal G/\mathcal B}$. Indeed the relative inertia on
$\ol{\mathcal W}$ is the stabilizer in $A_0$ of a
point of the universal cover above $\bar g$, since
$\mathcal Y\to\mathcal B$ is representable. The action of
the geometric fundamental group on this fibre is simply
transitive. In particular $mA=0$.
The image of $w$ supplies the local objects needed in
Proposition~\ref{pr:universal-m}. Choose a universal
$m$-gerbe $\mathcal R$ over $\mathcal Y$. By
\eqref{eq:finite-universal} there is a unique
$\phi:C_m(\mathcal Y)\to A$ inducing the geometric class
of $\mathcal W$. It is defined over $k$ by uniqueness.
Consequently
\eqn{
            [\mathcal W]-\phi_*[\mathcal R]
                     \in\im\big(H^2(k,A)\to H^2(\mathcal Y,A)\big)
}
by Hochschild--Serre. Apply Lemma~\ref{lem:gerbe-pushout}
to $w$, since $p^{-1}\mathcal V$ comes from an open of
$\mathcal Y$. The twist supplied there is still a universal
$m$-gerbe. Writing $\mathcal R'$ for this twist, we have
a $2$-commutative diagram
\eqn{
 \xymatrix{
 \mathcal R'\ar[r]^h\ar[dr]\ar@/^1pc/[rr]^r&
 \mathcal W\ar[r]^p\ar[d]&\mathcal G\ar[d]\\
 &\mathcal Y\ar[r]&\mathcal B .
 }
}
The map $h$ is smooth, as is seen after trivializing both
gerbes. Its map on bands is $\phi$. Since $w$ lifts to
$(r^{-1}\mathcal V)(\Ak)^{\EB}$, this proves one inclusion
in~\eqref{eq:intrinsic-gerbes}. The other follows by
functoriality.

For~\eqref{eq:intrinsic-closure} use rational closure in
the same argument. For every finite \'etale torsor the
rational closure is the union of the images of the rational
closures on its twists, by the finiteness on $K_T$ and
closedness in Section~\ref{sec:reduction}. This applies
both to the restriction of $p$ and to the graph torsor in
Lemma~\ref{lem:gerbe-pushout}. For the first lift in that
lemma use Theorem~\ref{th:second-closure}. The argument
with the constant gerbe still applies by~\eqref{eq:res-in-D}.

For the assertion in codimension at least two, use
Proposition~\ref{pr:open-purity}, geometric simple connectedness
of $\mathcal R$ and smoothness of $r$. The equivalences
follow by continuity and the fact that the $\mathcal R$
themselves belong to the class of gerbes in the statement.
}

\cor{\label{cor:centre-free}
Suppose the relative inertia acts faithfully on the geometric
universal cover of $\mathcal G$, in particular if $Z(A_0)=1$.
If all the forms $\mathcal Y$ in
Theorem~\ref{th:intrinsic-gerbes} satisfy arithmetic purity,
so does $\mathcal G$. The same holds for the equality on the
whole stacks.

In particular let $X$ be a smooth projective geometrically
rationally connected variety satisfying $\mathrm{CT}(X/k)$.
Then every finite gerbe over $X$ with centre-free geometric
group satisfies Conjecture~\ref{conj:stackct}.
}
\pf{
Take $m=1$. A universal $1$-gerbe is the identity.
For the last assertion $\bar X$ is simply connected, so
$X$ is the only form over $X$. Over $\kb$ the gerbe has
constant band by simple connectedness. The gerbe of
band-preserving equivalences with $BA_0$ has trivial band,
so the geometric gerbe is $BA_0\times\bar X$. This is
rationally connected by Proposition~\ref{pr:rc-cover}.
}

\cor{\label{cor:intrinsic-purity}
For a fixed $k$, arithmetic purity for the stacks in
Conjecture~\ref{conj:stackct} is equivalent to arithmetic
purity for those satisfying~\eqref{eq:intro-reduction}.
One may take arbitrary coarse spaces in both assertions.
The same holds with arithmetic purity replaced by
Conjecture~\ref{conj:stackct}.
}
\pf{
In Theorem~\ref{th:intrinsic-gerbes} take
$\mathcal G=\mathcal B=\X$ and $m=\exp\Br\widetilde\X$,
where $\widetilde\X$ is the geometric universal cover.
By Lemma~\ref{lem:rc-fin} this exponent is finite.
For every form $\mathcal Y$ of the cover and every universal
$m$-gerbe $q:\mathcal R\to\mathcal Y$, Proposition~\ref{pr:universal-m}
gives
\eqn{
 \pi_1^{\et}(\ol{\mathcal R})=1,\qquad
 \Br\ol{\mathcal R}\simeq
       \Br\widetilde\X/(\Br\widetilde\X)[m]=0 .
}
Thus~\eqref{eq:intro-reduction} holds.

It remains to show that $\ol{\mathcal R}$ is rationally
connected. This is clear in dimension zero, by taking a
constant object. Otherwise, since $\ol{\mathcal Y}$ is
rationally connected by Proposition~\ref{pr:rc-cover}, take
a very free curve $f:\PP^1_{\kb}\to\ol{\mathcal Y}$. Let
$h:\PP^1_{\kb}\to\PP^1_{\kb}$ have degree $m$. The band of
$\ol{\mathcal R}$ is a product of $\mu_e$ with $e\mid m$.
On $H^2(\PP^1_{\kb},\mu_e)=\Pic(\PP^1_{\kb})/e$ the map
$h^*$ is multiplication by $m$, hence zero. Thus $fh$ lifts
to $\tilde f:\PP^1_{\kb}\to\ol{\mathcal R}$, and
\eqn{
       \tilde f^*T_{\ol{\mathcal R}}=h^*f^*T_{\ol{\mathcal Y}}
}
is ample. We conclude by Proposition~\ref{pr:veryfree}
and~\eqref{eq:intrinsic-gerbes}, using continuity of the maps
on adelic points.
}

\thm{[Reduction to universal gerbes, cf.~Theorem~\ref{th:main-reduction}]\label{th:reduction-universal-gerbes}
Fix a number field $k$. Let $\X$ run through the smooth proper
geometrically rationally connected Deligne--Mumford stacks
over $k$. Consider the equality
\eqn{
                 \rescl{\mathcal V(k)}=\mathcal V(\Ak)^{\EB}
}
in the restricted adelic topology of $\mathcal V$.
\enmt{[(i)]
\item For $\mathcal V=\X$, the equality holds for all $\X$ if
and only if it holds for those with projective coarse space and
\eqn{
                 \pi_1^{\et}(\bar\X)=1,\qquad \Br\bar\X=0.
}
\item For all open $\mathcal V\subseteq\X$ with
$\codim_\X(\X\setminus\mathcal V)\ge2$, the equality holds
for all $\X$ if and only if it holds for all such opens of
the stacks with $\pi_1^{\et}(\bar\X)=1$ and $\Br\bar\X=0$.
Here the coarse space is arbitrary on both sides.
}
}
\pf{
Corollary~\ref{cor:intrinsic-purity} gives (ii). For (i)
it suffices by the same corollary to consider $\X$ with
$\pi_1^{\et}(\bar\X)=1$ and $\Br\bar\X=0$. As in the proof of
Theorem~\ref{th:one-equivalence}, by \cite[Proposition~6.5]{bls16}
there is a succession of blowups $\X'\to\X$ in smooth centres
such that $\X'$ has projective coarse space. By
Lemma~\ref{lem:blowup}, $\X'$ is geometrically rationally
connected and satisfies the same two vanishing conditions.
Thus the hypothesis gives the equality for $\X'$, hence for
$\X$ by the same lemma. The converse follows by restriction.
}

\subsection{A uniform bound for second descent}

Let $\mathcal B$ be as in Theorem~\ref{th:intrinsic-gerbes}.
For a form $p:\mathcal Y\to\mathcal B$ of its geometric
universal cover and $d\ge1$, take all the universal $d$-gerbes
$q:\mathcal R\to\mathcal Y$ over $k$. For any open
$\mathcal V\subseteq\mathcal B$ put
\eqn{
       L_d(\mathcal V,\mathcal B)=
        \bigcup_{p,q} (pq)\bigl(((pq)^{-1}\mathcal V)(\Ak)\bigr).
}
Note that we impose no Brauer--Manin condition on these lifts.
Under~\eqref{eq:cover-fin} and the codimension assumption of
Theorem~\ref{th:finite-second} below, one value of $d$ suffices,
also for finite gerbes over geometrically connected finite
\'etale covers of $\mathcal B$.

For fixed $d$, on each $K_T(\mathcal V)$ only finitely many
pairs $(p,q)$ up to isomorphism contribute. The same pairs
give the equality
\eq{\label{eq:universal-closure}
 \rescl{\mathcal V(k)}
    =\bigcup_{p,q}(pq)\bigl(\rescl{((pq)^{-1}\mathcal V)(k)}\bigr).
}
Indeed for the covers use Theorem~\ref{th:universal} on
$\mathcal B$ to obtain a form if $\mathcal V(k)$ is nonempty.
All other forms are its twists. For the equality, apply
finite torsor descent for rational closure over $\mathcal V$
and Theorem~\ref{th:second-closure} on its inverse image.
For finiteness, as soon as one pair contributes all first
covers are twists of that one, and the twisting classes
are unramified outside a fixed finite set by evaluation
on $K_T$. Use Hermite--Minkowski, then the finiteness
assertion of Theorem~\ref{th:second-closure} on each cover.
Theorem~\ref{th:second-closure} applies to all universal
$d$-gerbes on a given form by Proposition~\ref{pr:universal-m}.

If $\mathcal Y$ has local objects everywhere, choose just one
class $c$ of such a gerbe on $\mathcal Y$. For $y\in\mathcal Y(\Ak)$
the condition that $y$ lift to some universal $d$-gerbe is
\eq{\label{eq:second-loc}
     (c(y_v))_v\in\im\left(H^2(k,C_d(\mathcal Y))
                \longrightarrow\bigoplus_v H^2(k_v,C_d(\mathcal Y))\right).
}
In fact, by Proposition~\ref{pr:universal-m}, we may replace $c$
by $c-\beta$ for any $\beta\in H^2(k,C_d(\mathcal Y))$. For a
fixed $\beta$, the condition on $y_v$ is $c(y_v)=\beta_v$.
At almost all finite places $y_v$ is integral and the fibre
gerbe extends over $\cO_v$. Its special fibre is neutral since
the residue field has cohomological dimension one. Thus
Lemma~\ref{lem:res-lift} gives an integral lift. This also
proves the finite support in~\eqref{eq:second-loc}.

For the algebraic Brauer group we shall use the following
bound. For $t\ge0$ write
\eq{\label{eq:lattice-bound}
 d(t)=\prod_{\ell\ {\rm prime},\ \ell\le t+1}
              \ell^{\lfloor t/(\ell-1)\rfloor}.
}

\lemm{\label{lem:pic-exponent}
Let $M$ be a lattice with an action of a finite group $H$ and
put $t=\rank M-\rank M^H$. Then $d(t)H^1(H,M)=0$.
}
\pf{
Fix a prime $\ell$. Restriction to a Sylow $\ell$-subgroup $P$
is injective on the $\ell$-primary part by corestriction.
Replacing $H$ by $P$ can only decrease $t$. We may further
replace $P$ by its image on $M$ by inflation-restriction,
since a finite group has no nonzero homomorphisms to $M$.
If this image is nontrivial, take a central subgroup $C$
of order $\ell$ in it. We have
\eqn{
 0\to H^1(P/C,M^C)\to H^1(P,M)\to H^1(C,M).
}
The last group is killed by $\ell$. Since $C$ acts nontrivially,
$M\otimes\Q$ contains a copy of the cyclotomic representation
of $C$, so $\rank M^C\le\rank M-(\ell-1)$.
As $(M^C)^{P/C}=M^P$, induction on the rank shows that
$\ell^{\lfloor t/(\ell-1)\rfloor}$ kills the $\ell$-primary
part, as required.
}

\thm{[cf.~Theorem~\ref{th:main-gerbes}{\rm(i)}]\label{th:finite-second}\label{th:bound-second-descent}
Suppose $\mathcal B\setminus\mathcal V$ has codimension at
least two. Then
\eq{\label{eq:all-levels}
                    \mathcal V(\Ak)^{\EB}=\bigcap_{d\ge1}
                                  L_d(\mathcal V,\mathcal B).
}
Suppose further that~\eqref{eq:cover-fin} holds. Write
$\widetilde{\mathcal B}$ for the geometric universal cover and put
\eq{\label{eq:uniform-level}
  r=\rank\Pic\widetilde{\mathcal B},\qquad
  b=\exp\Br\widetilde{\mathcal B},\qquad
  N=b\,d(r-s),
}
where $0\le s\le\rank(\Pic\ol{\mathcal B})^{\Gamma_k}$
and $d(t)$ is given by~\eqref{eq:lattice-bound}.
We take the exponent of a trivial group to be one. Then
\eqn{
                       \mathcal V(\Ak)^{\EB}=L_N(\mathcal V,\mathcal B).
}
The same $N$ works with $\mathcal B$ replaced by any finite
gerbe over any geometrically connected finite \'etale cover
of $\mathcal B$, including any finite iteration of these
two operations.
}

\pf{
First take $\mathcal V=\mathcal B$. By
Theorem~\ref{th:universal} every $x\in \mathcal B(\Ak)^{\EB}$ lifts
to $y\in \mathcal Y(\Ak)^{\Br}=\mathcal Y(\Ak)^{\EB}$ for some $p$.
Proposition~\ref{pr:universal-m} and \eqref{eq:second-D}
then give a lift of $y$ to a universal $d$-gerbe for every $d$.

Conversely suppose $y$ lifts to such a gerbe. Then
\eq{\label{eq:level-pairing}
                    y\in\mathcal Y(\Ak)^{(\Br\mathcal Y)[d]} .
}
Indeed lift any class in $(\Br\mathcal Y)[d]$ to
$H^2(\mathcal Y,\mu_d)$ by Kummer. By~\eqref{eq:finite-universal}
its geometric restriction is the pushout of the universal
class by a unique character, necessarily defined over $k$.
The difference comes from $H^2(k,\mu_d)$ by Hochschild--Serre.
Consequently the pull-back of the Brauer class to the
gerbe is constant, proving~\eqref{eq:level-pairing}.

Fix $x$ on the right of~\eqref{eq:all-levels}. There are only
finitely many forms $p$ up to isomorphism over $\mathcal B$
on which $x$ lifts, by the finiteness just proved with
$d=1$. For each such $p$, let $L_{p,v}$ be the finite set of
local lifts of $x_v$. By finiteness of $p$ every lift is
integral at almost all places. Thus the space of all lifts is
\eqn{
                     \coprod_p\prod_v L_{p,v},
}
which is compact. On this space the conditions
\eqref{eq:level-pairing} are closed by continuity of evaluation.
Any finite number of them can be met by taking $d$ divisible
by the corresponding integers. There is therefore a lift
orthogonal to the whole Brauer group on one form. This proves
\eqref{eq:all-levels}.

We now assume~\eqref{eq:cover-fin}. For every form
$\mathcal Y$ the group $\Pic\ol{\mathcal Y}$ is free
of rank $r$, by Kummer and simple connectedness. Its geometric
units are constant by the compactification argument preceding
Lemma~\ref{lem:pic-atlas}. Let $\Delta$ be the finite image
of Galois on this lattice. Pullback from $\ol{\mathcal B}$
is injective on rational Picard groups by the norm for the
finite \'etale morphism $\ol{\mathcal Y}\to\ol{\mathcal B}$.
Hence $\rank(\Pic\ol{\mathcal Y})^\Delta\ge s$ for every form.
By Lemma~\ref{lem:pic-exponent},
\eqn{
 d(r-s)H^1(k,\Pic\ol{\mathcal Y})
     =d(r-s)H^1(\Delta,\Pic\ol{\mathcal Y})=0 .
}
Hochschild--Serre now gives
\eqn{
                      N\Br\mathcal Y\subseteq\Br_0\mathcal Y .
}

If $y\in\mathcal Y(\Ak)$, every class modulo constants has
a representative killed by $N$. Indeed write $N\alpha=c_\mathcal Y$
with $c\in\Br k$. At each real place $c_v=N\alpha(y_v)$ is
divisible by $N$. At the finite places choose local divisions
using $\Br k_v=\Q/\Z$, taking zero outside the support.
The sum of the resulting invariants is killed by $N$.
Correct it at one finite place by an $N$-torsion class.
Brauer--Hasse--Noether now gives $c=Nc'$ over $k$.
Subtract $c'_\mathcal Y$ from $\alpha$. Thus~\eqref{eq:level-pairing}
for $d=N$ suffices.

For a finite \'etale cover the geometric universal cover
does not change. For a finite gerbe $\mathcal G\to\mathcal B$, the morphism
$f:\widetilde{\mathcal G}\to\widetilde{\mathcal B}$ of
geometric universal covers is a finite gerbe by the orbit
argument. Its band $C$ is commutative by simple connectedness.
We have
\eqn{
 0\to\Pic\widetilde{\mathcal B}\xrightarrow{f^*}
 \Pic\widetilde{\mathcal G}\to\widehat C\to
 \Br\widetilde{\mathcal B}\xrightarrow{f^*}\Br\widetilde{\mathcal G}\to0.
}
Up to the last arrow this is the weight sequence. In particular
$\Pic\widetilde{\mathcal B}$ has finite index in the torsion
free group $\Pic\widetilde{\mathcal G}$.

For surjectivity on Brauer groups, the proof of
Proposition~\ref{pr:universal-m} only uses that
a nonzero character of the band cannot give a neutral pushout
with this finite cyclic band. This follows from simple
connectedness of the new cover, by the torsor argument of
Corollary~\ref{cor:gerbe-mn}. Hence the rank stays $r$ and
the exponent divides $b$.
Pullback on rational Picard groups is injective at each
step, by the norm for a cover and by descent of line bundles
for a gerbe. Thus the same $s$ is admissible throughout.

Finally the \'etale Brauer--Manin set pulls back to $\mathcal V$ by
Proposition~\ref{pr:open-purity}. The same holds for $L_d$.
Indeed given an adelic lift on $\mathcal R$ of a point of
$\mathcal V(\Ak)$, its integral images in $\mathcal B$
are isomorphic to the prescribed integral objects at almost
all places by finiteness of the diagonal. Thus the lift is
integral on the inverse image of $\mathcal V$ there.
}

\cor{\label{cor:uniform-gerbes}
Let $\mathcal B$ satisfy~\eqref{eq:cover-fin} and take $N$
as in~\eqref{eq:uniform-level}. Let $\mathcal G,\mathcal V$
be as in Theorem~\ref{th:intrinsic-gerbes} with
$\codim(\mathcal G\setminus\mathcal V)\ge2$.
Then
\eqn{
             \mathcal V(\Ak)^{\EB}=\bigcup_f
                         f\bigl((f^{-1}\mathcal V)(\Ak)\bigr),
}
where $f$ runs through the smooth morphisms to $\mathcal G$
over $\mathcal B$ from universal $mN$-gerbes on forms of
the geometric universal cover of $\mathcal B$.
}
\pf{
By~\eqref{eq:intrinsic-gerbes} first lift to the inverse
image of $\mathcal V$ on a universal $m$-gerbe $\mathcal R$.
Apply Theorem~\ref{th:finite-second} there, using the same
$N$. Since $\mathcal R$ is geometrically simply connected,
we obtain an adelic lift on a universal $N$-gerbe over
$\mathcal R$. The composite is a universal $mN$-gerbe by
Corollary~\ref{cor:gerbe-mn}.

Conversely let $\cS$ be such a universal $mN$-gerbe
over $\mathcal Y$ with a morphism $f$ as in the statement.
We have a factorization
\eqn{
 \cS\longrightarrow\mathcal R\longrightarrow\mathcal Y
}
as in
Corollary~\ref{cor:gerbe-mn}. The first map has relative
inertia $[m]C_{mN}(\mathcal Y)$. Indeed
$M_m(\mathcal Y)=M_{mN}(\mathcal Y)[m]$ by the coefficient
sequence, using the injection of $M_N(\mathcal Y)$ into
$M_{mN}(\mathcal Y)$. The image of $C_{mN}(\mathcal Y)$
on geometric inertia lies in $J_{\mathcal G/\mathcal B}$,
since $\cS$ is geometrically simply connected.
Hence $f$ kills $[m]C_{mN}(\mathcal Y)$ and factors
through $\mathcal R$, by descent on a trivialization of
the gerbe. The factor is smooth by smooth descent from
$\cS$. The image of the adelic lift in the indicated
open of $\mathcal R$ belongs to its \'etale Brauer--Manin set by
Theorem~\ref{th:finite-second}. Project to $\mathcal V$.
}

\subsection{Universal torsors on universal gerbes}

We first give a formula for an arbitrary torus torsor.
Let $\mathcal M$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ and let
$W\to\mathcal M$ be a torsor under a $k$-torus $T$. We
allow $W$ to be a stack. Write
\eqn{
  q_d:W\longrightarrow\mathcal Q_d=[W/T],\qquad
                       w\cdot t=wt^d,\quad d\ge1 .
}
Thus $\mathcal Q_d$ is the gerbe of $d$th roots of the torsor.
Write $T_\infty^+$ for the identity component at infinity,
acting trivially at the finite places.

\prop{\label{pr:root-intersection}
We have
\al{
   \rescl{W(k)T_\infty^+}
        &=\bigcap_{d\ge1}q_d^{-1}
                      \bigl(\rescl{\mathcal Q_d(k)}\bigr),
                                   \label{eq:root-closure}\\
                  W(\Ak)^{\EB}&=\bigcap_{d\ge1}q_d^{-1}
                                  \bigl(\mathcal Q_d(\Ak)^{\EB}\bigr). \label{eq:root-D}
}
In both intersections it suffices to use any set of integers
containing a multiple of each positive integer.
}
\pf{
The direct inclusions follow by continuity, divisibility of
$T_\infty^+$ and functoriality. We adapt the argument of
Theorem~\ref{th:one-equivalence}. Fix $w$ on either right
side and an open neighbourhood $\Omega$ of $w$. Choose a
smaller neighbourhood $\Omega'$ and a compact open subgroup
$K_T$ at the finite places with $\Omega'K_T\subseteq\Omega$.
Take $m$ as in~\eqref{eq:torus-power} and let $e$ be the
degree of a splitting field of $T$. Use a multiple $d$ of
$me$ in the intersection. The transition
$\mathcal Q_d\to\mathcal Q_m$ is induced by $[d/m]$ on $T$.

For~\eqref{eq:root-closure}, take $z\in\mathcal Q_d(k)$
with image in $q_d(\Omega')$. Indeed the latter is open by
smoothness on local points and Lang's theorem for the
integral fibres outside a finite set, as in the proof of
Theorem~\ref{th:one-equivalence}. Since $eH^1(k,T)=0$,
the image of $z$ in $\mathcal Q_m$ lifts to $u\in W(k)$.
For~\eqref{eq:root-D} apply Lemma~\ref{lem:all-torsors}
to $q_d(w)$. We obtain a lift to the \'etale Brauer--Manin set of a twist of the
$T$-torsor $q_d$. Pushout by $[d/m]$ kills the twist,
and the resulting torsor is the pullback of $q_m$.
We thus obtain $u\in W(\Ak)^{\EB}$ with $q_m(u)=q_m(w)$.

In both cases we have
\eqn{
 u=w't^m,\qquad w'\in\Omega',\quad t\in T(\Ak).
}
Indeed isomorphisms in the quotient extend
integrally almost everywhere by its finite diagonal.
By~\eqref{eq:torus-power} a translate of $u$ under
$T(k)T_\infty^+$ belongs to $\Omega$. This proves \eqref{eq:root-closure}.

For~\eqref{eq:root-D} it suffices
that the closed set $W(\Ak)^{\EB}$ be stable under these translations.
For $T(k)$ this is functoriality. At infinity, pull back
a finite torsor to an orbit map $T_{k_v}\to W_{k_v}$.
On any twist a local lift continues along a path from the
identity by the covering property of finite \'etale maps
on real or complex points above the component in the image.
Brauer evaluations remain constant along the path.
This proves the stability and~\eqref{eq:root-D}.
}

Now let $\mathcal B$ be smooth, separated, geometrically
integral and Deligne--Mumford of finite type over $k$,
satisfying~\eqref{eq:cover-fin}. Put
$b=\exp\Br\widetilde{\mathcal B}$. Consider the diagrams
\eq{\label{eq:torsor-fixed}
        Z\longrightarrow\mathcal R
           \longrightarrow\mathcal Y\longrightarrow\mathcal B,
}
where $\mathcal Y$ is a form of the geometric universal cover,
$\mathcal R$ a universal $b$-gerbe and $Z$ a universal
torsor on $\mathcal R$ under the torus $T$ with
$\widehat T=\Pic\ol{\mathcal R}$. We take all such
torsors. Their geometric total spaces
satisfy~\eqref{eq:trivial-Y}. Indeed apply
Proposition~\ref{pr:universal-m} and the proof of
Lemma~\ref{lem:pic-atlas}, which uses only simple connectedness,
constancy of units and the Picard and Brauer groups. Constancy
of units follows as in Theorem~\ref{th:finite-second}.

\thm{[cf.~Theorem~\ref{th:main-gerbes}{\rm(ii)}]\label{th:fixed-torsor}
The following assertions are equivalent.
\enmt{[(i)]
\item For every finite gerbe $\mathcal G$ over every
geometrically connected finite \'etale cover of $\mathcal B$
we have $\rescl{\mathcal G(k)}=\mathcal G(\Ak)^{\EB}$.
\item For all the diagrams~\eqref{eq:torsor-fixed} we have
\eq{\label{eq:fixed-density}
                      \rescl{Z(k)T_\infty^+}=Z(\Ak).
}
}
There is the same equivalence with arithmetic purity in
{\rm(i)} and~\eqref{eq:fixed-density} for all $T$-invariant
opens with complement of codimension at least two in {\rm(ii)}.
Here $Z$ may be a stack, and
$T_\infty^+=(\prod_{v\mid\infty}T(k_v))^\circ$ acts trivially
at the finite places. Thus we need only universal $b$-gerbes
on $\mathcal Y$, independently of $\mathcal G$.
}

\pf{
Assume (i). For $Z$ in~\eqref{eq:torsor-fixed} take $W=Z$
or an invariant open as in the statement. Then
$W(\Ak)^{\EB}=W(\Ak)$ by~\eqref{eq:trivial-Y}, Hochschild--Serre,
Theorem~\ref{th:universal} and Proposition~\ref{pr:open-purity}.
For every $d\ge1$ the composite
\eqn{
                   [Z/T]\longrightarrow\mathcal R
                              \longrightarrow\mathcal Y
       \qquad (z\cdot t=zt^d)
}
is a finite gerbe. Indeed objects exist \'etale locally and
any two are locally isomorphic by applying this first on
$\mathcal R$ and then on the gerbe of roots. The relative
inertia is an extension of finite \'etale groups. Apply (i)
on this stack or on its open $[W/T]$. By functoriality
$q_d(W(\Ak))$ lies in the rational closure on this open.
Proposition~\ref{pr:root-intersection} gives (ii).

Conversely let $x\in \mathcal V(\Ak)^{\EB}$, with
$\mathcal V=\mathcal G$ or an open as in~\eqref{eq:ap}.
Take $m$ killing $J_{\mathcal G/\mathcal B}$. By
Theorem~\ref{th:intrinsic-gerbes}, used with $bm$, we
can lift $x$ to $s\in \cS^\circ(\Ak)^{\EB}$ on a universal
$bm$-gerbe $\cS$ over some $\mathcal Y$. Here and
below the superscript $\circ$ denotes inverse image of
$\mathcal V$. Factor this gerbe as
\eqn{
                   \cS\longrightarrow\mathcal R
                                  \longrightarrow\mathcal Y
}
by Corollary~\ref{cor:gerbe-mn}, with $\mathcal R$ a
universal $b$-gerbe and the first arrow a universal
$m$-gerbe.

There is a universal torsor $Z\to\cS$ under
$P$, $\widehat P=\Pic\ol{\cS}$, with an
adelic lift of $s$ in $Z^\circ$. Indeed take the frame
bundles of a geometric Picard basis as in the proof of
Theorem~\ref{th:all-finite-gerbes}. Their comparisons have
constant defects since all geometric units are constant.
Proposition~\ref{pr:geometric-torsor} gives the morphism
to a gerbe on the whole of $\cS$. Apply
Theorem~\ref{th:gerbe-descent} on $\cS^\circ$.
The torsor obtained on $\cS$ still has type
the identity.

Since $\Br\ol{\mathcal R}=0$, the weight sequence for
$\cS\to\mathcal R$ gives
\eqn{
               1\longrightarrow C_m(\mathcal R)
                 \longrightarrow P\xrightarrow{\rho} T
                 \longrightarrow1
}
as in~\eqref{eq:central-weight}. In particular the relative
inertia acts freely on the torsor. After trivializing the
gerbe the composite $Z\to\mathcal R$ is locally $P/C_m(\mathcal R)$,
so it is a $T$-torsor. Its type is the identity by the
weight sequence. We have obtained~\eqref{eq:torsor-fixed}.
The open $Z^\circ$ is $T$-invariant since
$\cS\to\mathcal R$ is a gerbe, and its complement
has codimension at least two by smoothness. Moreover
$\rho(P_\infty^+)=T_\infty^+$ since $\rho$ is an isogeny.
Thus translation at infinity by $T_\infty^+$ does not change
the image in $\cS^\circ(\Ak)$. Approximate the lift
of $s$ by (ii) and project to $\mathcal V$. This proves (i).
}

\pf{[Proof of Theorem~\ref{th:main-gerbes}]
By Lemma~\ref{lem:rc-fin}, $\mathcal B$ satisfies~\eqref{eq:cover-fin}.
In Theorem~\ref{th:finite-second} take
\eqn{
 s=\rank(\Pic\ol{\mathcal B})^{\Gamma_k},\qquad N=b\,d(r-s).
}
If $\dim\mathcal B>0$ we have $s\ge1$. Indeed the zero divisor of
a nonconstant rational function on $\mathcal B$ is a nonzero
effective Cartier divisor by regularity and properness. Its
geometric class has infinite order, since a nonzero effective
principal divisor on a proper geometrically integral stack
is impossible.

The union in (i) is $L_N(\mathcal V,\mathcal B)$. Thus (i),
including the assertion on iteration, follows from
Theorem~\ref{th:finite-second}. The diagrams in (ii) are
precisely~\eqref{eq:torsor-fixed}, so (ii) is the arithmetic
purity assertion of Theorem~\ref{th:fixed-torsor}.
}

\subsubsection{Primitive points and root gerbes}

Let $X\subseteq\PP^r_\Q$ be a smooth projective geometrically
rationally connected variety. Write $W$ for the affine cone
minus the vertex and
\eqn{
           q_m:W\longrightarrow\mathcal Q_m=[W/\Gm],
             \qquad w\cdot t=t^m w .
}
This is the root gerbe of $\cO_X(-1)$. We use the homogeneous
coordinates of the given embedding. At a finite prime $p$
a vector is primitive if its coordinates are in $\Z_p$ and
at least one is a unit.

\prop{\label{pr:cone-test}
Conjecture~\ref{conj:stackct} holds for all the
$\mathcal Q_m$ if and only if the following condition holds.
For $w\in W(\A_\Q)^{\EB}$ primitive at every finite prime, $M\ge1$
and any open $\Omega\subseteq W(\R)$ containing $w_\infty$
and stable under $\R_{>0}$, there is a primitive integral
vector $z\in W(\Q)$ with
\eqn{
        z\in\Omega,\qquad z\equiv w_p\bmod M\Z_p^{r+1}
                                     \quad(p\mid M).
}
More precisely, for fixed $m$ the conjecture for
$\mathcal Q_m$ is equivalent to the same condition with
the congruences replaced by
\eqn{
           z\equiv a^m w_p\bmod M\Z_p^{r+1}\quad(p\mid M)
             \qquad\text{for some }a\in(\Z/M)^\times .
}
Thus at a given $M$ the exact congruences follow already
from the conjecture for $m=\exp((\Z/M)^\times)$.

If $\Pic\bar X=\Z[\cO(1)]$ and $\Br\bar X=0$, we have
$W(\A_\Q)^{\EB}=W(\A_\Q)$. In this case the condition is equivalent
to Conjecture~\ref{conj:stackct} for every finite gerbe
over $X$. For fixed $m$ the condition with $a^m$ is
equivalent to the conjecture for every finite gerbe
$\mathcal G$ over $X$ with $mJ_{\mathcal G/X}=0$.
}
\pf{
For every $m$ we have $\mathcal Q_m(\A_\Q)^{\EB}=q_m(W(\A_\Q)^{\EB})$ by
Lemma~\ref{lem:all-torsors} and Hilbert 90. Take the image
under $q_m$ of the open imposing the indicated conditions
and primitivity everywhere at the finite places. It is
open as in Proposition~\ref{pr:root-intersection}. A rational
object in this image is represented by some $u\in W(\Q)$.
At every prime $p$ write $u=t_p^m u_p'$ with $u_p'$ in the
prescribed open. Thus $a_p=\min_i v_p(u_i)$ is divisible
by $m$. Put
\eqn{
                         z=u\prod_p p^{-a_p}.
}
This is a primitive integral vector, and at $p\mid M$ it
differs from $u_p'$ by the $m$th power of a unit.
For even $m$ we have $z\in\Omega$. For odd $m$ we may
have to replace $z$ by $-z$, and $-1$ is itself an $m$th
power. Apply the Chinese remainder theorem to the units
at $p\mid M$ to obtain $a$.

Conversely, multiply an arbitrary $w\in W(\A_\Q)^{\EB}$ by a positive
rational number to make it primitive everywhere at the
finite places. This preserves $W(\A_\Q)^{\EB}$. The congruences for
varying $M$ give a basis of neighbourhoods on the product
of the primitive loci. Saturate the prescribed open at
infinity by $\R_{>0}$. Let $z$ satisfy the condition for $m$. For $p\mid M$ lift $a$
to $c_p\in\Z_p^\times$. Then
\eqn{
 c_p^{-m}z\equiv w_p\bmod M\Z_p^{r+1},\qquad
 q_m(c_p^{-m}z)=q_m(z).
}
At infinity multiply $z$ by a positive real number so that
it belongs to the original open. This also preserves $q_m(z)$. Undo the initial rational
scaling, which induces an automorphism of the root gerbe.
Thus the image of the original $w$ is approximated by
rational objects.

For the simultaneous assertion, the
exact congruences imply the condition for each $m$ by
taking $a=1$. In the other direction take $m$ equal
to the indicated exponent for each $M$.

In the last case $W$ is a universal torsor and is unique
up to isomorphism by Hilbert 90. Its geometric invariants
are given by~\eqref{eq:trivial-Y} by Lemma~\ref{lem:pic-atlas}.
Since $\bar X$ is simply connected and the geometric
Brauer group is zero, $\mathcal Q_m$ is a universal
$m$-gerbe by Kummer. Every other such gerbe with adelic
points has the same class, after identification of bands.
Indeed the difference belongs to $H^2(\Q,\mu_m)$ by
Proposition~\ref{pr:universal-m}. Its restriction at each
place is zero by evaluation at the image of a local object,
since $\mathcal Q_m$ has a lift above every field-valued
point of $X$. It thus vanishes by the injection
\eqn{
 H^2(\Q,\mu_m)\hra\bigoplus_v H^2(\Q_v,\mu_m)
}
of Brauer--Hasse--Noether. The result follows from Theorem~\ref{th:intrinsic-gerbes}, taking all
$m$ for the unrestricted assertion.
}

\eg{\label{eg:quadric-roots}
The condition $w\in W(\A_\Q)^{\EB}$ is essential. We use the quadric
of Bright and Kok \cite{bk19cone},
\eqn{
         x_0^2+47x_1^2=103x_2^2+17\cdot47\cdot103x_3^2 .
}
Let $P=(20,13,9,0)$ and take $w_v=P$ except for
$w_{17}=3P$. Then
\eqn{
         q_m(w)\in\rescl{\mathcal Q_m(\Q)}
                   \quad\Longleftrightarrow\quad m\text{ is odd}.
}
All these gerbes satisfy Conjecture~\ref{conj:stackct}
by Theorem~\ref{th:flag-tower}.

Indeed the discriminant is $17$ modulo squares. Thus the
nonidentity automorphism $\sigma$ of $\Q(\sqrt{17})$
exchanges the ruling classes $l_1,l_2$
\cite[proof of Lemma~3.1]{bk19cone}.
The hyperplane class is primitive, so
$\ol{\mathcal Q_m}$ is simply connected. Its fundamental
group is a quotient of $\mu_m$, and no nonzero character
pushes the gerbe to a neutral $\mu_m$-gerbe by Kummer.
Its Brauer group vanishes by Lemma~\ref{lem:finite-gerbe-Br}.
Writing $r$ for the dual of the tautological root, the
weight sequence gives
\eqn{
 \Pic\ol{\mathcal Q_m}=\Z r\oplus\Z l_1,\qquad
 mr=l_1+l_2,\qquad \sigma l_1=mr-l_1,\quad \sigma r=r .
}
Since the gerbe has a rational object, Hochschild--Serre
identifies its Brauer quotient with the first Galois
cohomology of this lattice. For $m$ odd the kernel of
$1+\sigma$ is generated by $2l_1-mr$, already a coboundary.
For $m$ even it is generated by $l_1-(m/2)r$, giving
a quotient of order two.

In the even case $q_m^*$ induces an isomorphism of Brauer
quotients. Indeed it kills $r$ and takes $l_1$ to the
generator of $\Pic\bar W=\Z l_1$ with the sign action,
and $\Br\bar W=0$ as in \cite[Lemma~3.1]{bk19cone}.
By \cite[Lemma~3.6]{bk19cone} the evaluation of their
nonconstant class at $3P$ differs from that at $P$ by
$1/2$ at $17$, since $3$ is a nonsquare there. Reciprocity
on $P$ gives the assertion. For odd $m$ all classes are
constant, which proves the other implication.
}

\subsubsection{Fibrations over complete intersections and their finite quotients}

In Theorem~\ref{th:variety-fibration} we used only the
comparison in degree two of Lemma~\ref{lem:spec-atlas}.
We record a cohomological property of the universal torsor
in the weighted case.

\prop{\label{th:third-iteration}
Let $\mathcal B$ admit over $\kb$ a cover as in
Theorem~\ref{th:weighted-ci-purity}. Suppose only that
$n_i-c_i\ge4$ and $\sum_jd_{ij}\le n_i$ for every $i$.
Let $U$ be the universal torsor of its geometric universal
cover. Then $H^i(U,\Z/n)=0$ for $1\le i\le3$ and $n\ge1$.
}
\pf{
By Corollary~\ref{cor:weighted-ci} with $I=\varnothing$
and its proof, each factor is simply connected with trivial
Brauer group and Picard group generated freely by the
hyperplane bundle. The same assertions hold for the product,
with the several hyperplane bundles, by K\"unneth and Kummer.
By the proof of Lemma~\ref{lem:finite-gerbe-Br} the geometric
universal cover has presentation $[V/(T')^\circ]$, where
$V$ is the product of the punctured affine cones. Here
$(T')^\circ$ is isogenous to the Picard torus of the product.
Since $V$ has constant units and trivial Picard group, the type of this torsor gives an isomorphism
\eqn{
 \widehat{(T')^\circ}\xra{\sim}\Pic[V/(T')^\circ].
}
Thus $U\simeq V$.

Let $X_i$ be one of the factors, $h_i$ its hyperplane
class. Take the finite cover $f:Y_F\to X_i$ in
Corollary~\ref{cor:weighted-ci} with $I=\varnothing$.
Then $Y_F$ is an ordinary smooth complete intersection
and $f^*h_i$ is its hyperplane class. By the affine
vanishing argument in Lemma~\ref{lem:ci-cover}, restriction
from projective space to $Y_F$ is an isomorphism in degree
three and injective in degree four with finite constant
coefficients. By Lemma~\ref{lem:fano-cohomology},
$H^3(X_i,\Z/n)$ injects into $H^3(Y_F,\Z/n)=0$.
Moreover $h_i^2$ has order $n$ modulo $n$ since its
pullback has order $n$.
In the Gysin sequence of the complement of the zero section
of $\cO_{X_i}(-1)$ the map
\eqn{
             H^2(X_i,\Z/n(-1))\longrightarrow H^4(X_i,\Z/n)
}
is multiplication by $-h_i$, hence injective. Therefore
the cone minus its vertex has zero third cohomology and
also zero first and second cohomology. The same holds for
the product by Leray for the successive projections.
}

\subsubsection{A presentation of the universal gerbes}

Let $\mathcal B$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ with
quasi-projective coarse space. Assume~\eqref{eq:cover-fin}.
Take the morphism $a:\mathcal B\to\mathcal H$ constructed
in the proof of Theorem~\ref{th:single-torsor}.
For $\eta\in\mathcal H(k)$
write $U=\mathcal B_\eta$ and $H=\Aut(\eta)$.
Let $T$ be the connected centre of $H^\circ$ and
$\lambda:G\to H^\circ$ the simply connected covering of
the derived group followed by inclusion. For $m\ge1$ put
\eq{\label{eq:m-cover}
\begin{gathered}
 \rho_m:T\times G\longrightarrow H^\circ,\qquad
                     (t,g)\longmapsto t^m\lambda(g),\\
 K_m=\ker\rho_m,\qquad H_m=(T\times G)/[m]K_m,\qquad
                     \mathcal R_{\eta,m}=[U/H_m].
\end{gathered}
}
Here $[m]K_m$ is the image of multiplication by $m$ on the
finite central subgroup $K_m$. Thus $\mathcal R_{\eta,m}$
is a gerbe banded by $K_m/[m]K_m$ over $[U/H^\circ]$.
The latter is a form of the geometric universal cover of
$\mathcal B$. Since $H_m$ is connected and $\bar U$ is
simply connected, $\mathcal R_{\eta,m}$ is geometrically
simply connected.

\thm{\label{th:bounded-gerbes}
Fix $m\ge1$. Let $\mathcal G$ be any finite gerbe over any
geometrically connected finite \'etale cover of $\mathcal B$.
Suppose $mJ_{\mathcal G/\mathcal B}=0$ with the notation
of~\eqref{eq:relative-kernel}. For every open $\mathcal V\subseteq\mathcal G$
with complement of codimension at least two we have
\eqn{
 \mathcal V(\Ak)^{\EB}
    =\bigcup_{\eta,r} r\bigl((r^{-1}\mathcal V)(\Ak)^{\Br}\bigr),
 \qquad
 r:\mathcal R_{\eta,m}\longrightarrow\mathcal G ,
}
where $\eta\in\mathcal H(k)$ and $r$ runs over smooth
morphisms over $\mathcal B$.
Consequently the following conditions are equivalent.
\enmt{[(i)]
\item All the $\mathcal G$ as above satisfy arithmetic purity.
\item All the $\mathcal R_{\eta,m}$ satisfy arithmetic purity.
}
The equivalence also holds for the equality of the rational
closure and the \'etale Brauer--Manin set on the whole stacks.

Moreover, put $C_m=K_m/[m]K_m$ and let
$\widetilde{\mathcal B}$ denote the geometric universal
cover. For every finite abelian group $A$ killed by $m$,
pushout of the geometric gerbe in~\eqref{eq:m-cover}
induces an isomorphism
\eqn{
       \Hom_{\kb}(C_m,A)\xrightarrow{\ \sim\ }
                            H^2(\widetilde{\mathcal B},A).
}
In particular
\eqn{
          |C_m|=m^{\rank\Pic\widetilde{\mathcal B}}
                         \,|\Br(\widetilde{\mathcal B})[m]|.
}
}

\pf{
Let $x\in \mathcal V(\Ak)^{\EB}$. By the first two paragraphs
of the proof of Theorem~\ref{th:intrinsic-gerbes}, we have
a form $p:\mathcal W\to\mathcal G$ of the geometric universal
cover and a lift $w\in\mathcal W^\circ(\Ak)^{\EB}$, where
$\mathcal W^\circ=p^{-1}\mathcal V$. Moreover $\mathcal W$
is a gerbe over a form $\mathcal Y$ of the geometric universal
cover of $\mathcal B$, banded by a finite commutative $k$-group
$A$ with $A(\kb)=J_{\mathcal G/\mathcal B}$. Thus $mA=0$.

By Theorem~\ref{th:single-torsor}(iii), the cover
$\mathcal Y\to\mathcal B$ comes from a finite \'etale
cover $\mathcal H'\to\mathcal H$. Over $\kb$ this is the
cover corresponding to the identity component, so
$\mathcal H'$ is an affine gerbe. Apply
Theorem~\ref{th:gerbe-descent} to
$\mathcal W^\circ\to\mathcal H'$. For the resulting object
of $\mathcal H'(k)$ with image $\eta$ we have
\eqn{
 \mathcal Y=[U/H^\circ],\qquad
 w\in\im\bigl((\mathcal W^\circ\times_{\mathcal Y}U)(\Ak)^{\EB}
                        \to \mathcal W^\circ(\Ak)\bigr).
}
By~\eqref{eq:trivial-Y} and Kummer we have
$H^i(\bar U,A)=0$ for $i=1,2$. Thus by Hochschild--Serre,
\eqn{
                      H^2(k,A)\xra{\sim}H^2(U,A).
} The constant gerbe represented
by the class over $U$ receives a morphism from
$\mathcal W^\circ\times_{\mathcal Y}U$ and has a $k$-object
by Theorem~\ref{th:gerbe-descent}. Choose a section
of the gerbe over $U$. By Lemma~\ref{lem:all-torsors},
after twisting the section by an $A$-torsor over $k$,
we obtain a morphism $s:U\to\mathcal W$ over $\mathcal Y$
such that $w$ lifts to $(s^{-1}\mathcal W^\circ)(\Ak)^{\EB}$.

It remains to descend $s$ to $\mathcal R_{\eta,m}$.
Let $a$ and $p_1$ be the action and the first projection,
respectively. Writing $u:U\to\mathcal Y$ for the composite of $s$ with
$\mathcal W\to\mathcal Y$, we have a $2$-Cartesian diagram
\eqn{
 \xymatrix{
 U\times H^\circ\ar[r]^a\ar[d]_{p_1}&U\ar[d]^u\\
 U\ar[r]_u&\mathcal Y .
 }
}
The sheaf $P$ of isomorphisms $p_1^*s\simeq a^*s$ above
the tautological isomorphism in $\mathcal Y$ is an $A$-torsor
with a distinguished section over $U\times\{1\}$. We claim that
$(1\times\rho_m)^*P$ has a unique section extending it.
Indeed over $\kb$ first pull back by $1\times\rho_1$.
Every $A$-torsor on $\bar U\times\bar T\times\bar G$
comes from $\bar T$ by simple connectedness of $\bar U$
and $\bar G$ and K\"unneth for fundamental groups
\cite[Expos\'e~XIII, Proposition~4.6]{sga1}.
Multiplication by $m$ kills $H^1(\bar T,A)$ by Kummer.
The resulting trivialization is unique after normalization
along the identity by connectedness, and hence descends to $k$.

On $U\times(T\times G)^2$ the defect of the cocycle condition
is a morphism to $A$ equal to one along the identity. It
is therefore trivial. We have obtained descent data for
$[U/(T\times G)]$ with action through $\rho_m$. On $K_m$ the isomorphisms are automorphisms over the
identity of $\mathcal Y$. By geometric connectedness of $U$
they give a homomorphism $K_m\to A$ independent of the point
of $U$. Since $mA=0$, it factors as
\eqn{
                  K_m\longrightarrow K_m/[m]K_m\longrightarrow A .
} The comparisons therefore descend
along $U\times(T\times G)\to U\times H_m$, with their
cocycle condition. This gives a morphism
$\mathcal R_{\eta,m}\to\mathcal W$ over $\mathcal Y$
inducing $s$. It is smooth. Indeed \'etale locally on
$\mathcal Y$ we have a morphism between classifying stacks
of finite \'etale groups, and smoothness can be checked
on their \'etale atlases.

Compose with $p$ to obtain $r$. Our point lifts to
$(r^{-1}\mathcal V)(\Ak)^{\EB}$ by functoriality. This set equals
$(r^{-1}\mathcal V)(\Ak)^{\Br}$ by purity and geometric simple
connectedness, since $r$ is smooth. This proves both
inclusions in the formula. Condition (ii) now implies (i)
by continuity, and the converse follows from the description
of the band in~\eqref{eq:m-cover}. Taking $\mathcal V=\mathcal G$
gives the equivalence for the whole stacks.

Finally work over $\kb$. Any $A$-gerbe on
$\widetilde{\mathcal B}$ becomes neutral on $\bar U$ by
\eqref{eq:trivial-Y} and Kummer. Starting with a section
there, the same normalized comparison gives a morphism
from $\ol{\mathcal R}_{\eta,m}$ to this gerbe.
Its map on the bands gives the required pushout, proving
surjectivity. If the pushout by $\chi:C_m\to A$ is neutral,
a trivialization gives an $A$-torsor on
$\ol{\mathcal R}_{\eta,m}$ with relative inertia
acting through $\chi$. By simple connectedness this torsor
is trivial, hence $\chi=0$. Taking $A=\mu_m$ gives the
order formula by the Kummer sequence, since the geometric
Picard group of the universal cover is a lattice.
}

\cor{\label{cor:P-equivalence}
For the morphism $a$ fixed above,
\eqref{eq:property-P} is equivalent to~\eqref{eq:fib-arch}
for all $\eta$ and all the indicated $H^\circ$-invariant
opens.
}
\pf{
One implication is Lemma~\ref{lem:P-lift}. Conversely, assume
\eqref{eq:fib-arch}. Given $\mathcal G$ as in
\eqref{eq:property-P}, take $m$ killing $J_{\mathcal G/\mathcal B}$.
Use the notation of the proof of Theorem~\ref{th:bounded-gerbes}.
Since $\mathcal W\to\mathcal Y$ is a gerbe, $\mathcal W^\circ$
comes from an open of $\mathcal Y=[U/H^\circ]$ with complement
of codimension at least two. Thus~\eqref{eq:fib-arch} applies
to the $H^\circ$-invariant open $s^{-1}\mathcal W^\circ$
of $U$, and we can approximate the lift of $w$ by
$k$-points up to $H_\infty^+$. At an infinite place the map
$H_m(k_v)\to H^\circ(k_v)$ contains the identity component
in its image by smoothness. Hence these translations do
not change the local isomorphism classes in
$\mathcal R_{\eta,m}$. Projecting to $\mathcal V$ proves
the assertion.
}

\subsection{The classical conjecture and norm equations}
\label{sec:norm-ct}

We return to Theorem~\ref{th:classical-comparison}.
For a connected linear $k$-group $H$ write $H_\infty^+$
for the identity component of $\prod_{v\mid\infty}H(k_v)$.

\thm{[Torsors and norm equations, cf.~Theorem~\ref{th:classical-projections}{\rm(i),(iii),(iv),(vi)}]\label{th:norm-ct}
Fix a number field $k$. The following are equivalent.
\enmt{[(i)]
\item $\mathrm{CT}(X/k)$ holds for every smooth projective
geometrically integral, geometrically rationally connected
$k$-variety $X$.
\item Conjecture~\ref{conj:stackct} holds for every $\X$ in
that conjecture for which the inertia of the geometric
universal cover is flat.
\item For every torsor $W$ under a $k$-torus $T$ over a
variety as in {\rm(i)} we have
\eqn{
                  \rescl{W(k)T_\infty^+}=W(\Ak)^{\EB}.
}
\item Let $X$ be as in {\rm(i)} and let $Y\to X$ be a torsor
under a connected reductive $k$-group $H$. Assume that $Y$
is quasi-affine and $\bar Y$ satisfies~\eqref{eq:trivial-Y}.
Let $G$ be the simply connected cover of the derived group
of $H$. If $G_i(k_\infty)$ is noncompact for each almost
simple $k$-factor $G_i$ of $G$, then
\eqn{
                    \rescl{Y(k)H_\infty^+}=Y(\Ak).
}
}
In particular (i) implies Conjecture~\ref{conj:stackct}
for every finite gerbe over $X$, with arbitrary band.
In (iv) it suffices to take, for each $X$, all the
$Y_\eta=X\times_{\mathcal H,\eta}\Spec k$ of
Theorem~\ref{th:single-torsor}, $\eta\in\mathcal H(k)$.
}

The case of the punctured cone in Proposition~\ref{pr:cone-test}
illustrates the use of norms. Over $\Q$ let $M$ be the modulus
of the required congruences. If all the nonzero homogeneous
coordinates of a vector are norms from $\Q(\mu_M)$, then at
$p\nmid M$ their valuations, and hence their minimum, are
multiples of the order of $p$ in $(\Z/M)^\times$. Removing
their common factor at these primes does not affect the
congruences. We shall vary the sections giving the coordinates
and impose the norm conditions on an auxiliary variety.

\subsubsection{Simultaneous norm conditions}

\lemm{\label{lem:section-norms}
Assume {\rm(i)} of Theorem~\ref{th:norm-ct}. Let $U$ be a
dense open of a smooth projective geometrically integral,
geometrically rationally connected $k$-variety $Y$ of dimension
at least two.
Let $W\to U$ be a torsor under a $k$-torus $T$ such that
\eqn{
 \kb[\bar W]^*=\kb^*,\qquad \Pic\bar W=0,\qquad \Br\bar W=0.
}
Fix $w\in W(\Ak)$ and a finite set $S_0$ containing the infinite
places, with models of the torsor and of $U\subseteq Y$
outside $S_0$. Consider finitely many data
\eqn{
 F_i/k,\quad L_i/F_i,\quad \chi_i\in\widehat T^{\Gal(\kb/F_i)},
              \quad \mathcal L_i\text{ on }Y_{F_i},
}
where the fields are finite extensions, $L_i/F_i$ is Galois
and $\mathcal L_i$ is very ample. We are given an identification
on $U_{F_i}$ of $\mathcal L_i$ with the line bundle associated
to $W$ by $\chi_i$.

There is a finite $S\supseteq S_0$, which may be enlarged
arbitrarily, with the following property. We may approximate
$w$ at $S$ by $z\in W(k)$ such that, writing $y$ for its
image in $U(k)$, we have
\eq{\label{eq:frame-norm}
 \ord_u(e_i(z))\in f_{i,u}\Z\qquad (u\mid v,\ v\notin S).
}
Here $u$ is a place of $F_i$, $f_{i,u}$ is the residue degree
in $L_i/F_i$, and $e_i(z)$ is the frame of $\mathcal L_i$
at $y$ induced by $z$. Its order is taken in the lattice
given by the extension of $y$ to the proper model of $Y$ at $u$.
}
\pf{
Use models outside $S$ on which all the data extend, the
$L_i/F_i$ are unramified and the spaces of sections of the
$\mathcal L_i$ have bases giving closed immersions on all
fibres. For a basis $(s_{ij})_j$ write
\eqn{
         s_{ij}(y)=h_{ij}(z)e_i(z),\qquad h_{ij}\in F_i[W].
}
We shall impose over $F_i$ the equations
\eq{\label{eq:section-norms}
                   N_{L_i/F_i}(\xi_{ij})=h_{ij}(z).
}

Choose an auxiliary finite place $v_0\notin S$ split completely
in a common Galois closure of the $L_i/k$. We choose the bases
so that
\enmt{[(a)]
\item $h_{ij}(w_v)$ is a nonzero local norm at each $u\mid v$
for $v\in S$,
\item the bases are integral bases outside $S\cup\{v_0\}$,
\item the zero divisors on $\bar U$ of all the sections, for
all embeddings of $F_i$ in $\kb$, are smooth, integral,
nonempty and pairwise distinct.
}
Indeed, the row of values at $w_v$ is nonzero. Thus over
the completion at $u$ there is a matrix $g$ of determinant
one such that
\eqn{
                 \bigl(h_{ij}(w_v)\bigr)_j\,g=(1,\ldots,1).
} The local norm groups are open. Condition (c)
holds on a dense open of the product of the restrictions of
scalars of the special linear groups, by Bertini's theorem
applied on $\bar Y$. Over $\kb$ the bases for the different
embeddings vary independently. We may therefore impose (c)
at an infinite place together with (a). Strong approximation
for the special linear groups off the places above $v_0$
gives the bases.

Let $V$ be the $k$-variety over $W$ given by~\eqref{eq:section-norms},
using restriction of scalars for each equation. Remove from
$U$ the pairwise intersections in (c), and take the inverse
image in $V$. We use $V$ for this open. Over $\kb$, for each embedding $\tau:F_i\hra\kb$
the corresponding equation is
\eqn{
        \prod_{\lambda:L_i\hra\kb,\ \lambda|_{F_i}=\tau}
                 \xi_{ij,\lambda}={}^{\tau}h_{ij}(z).
}
The sets of variables for different equations are disjoint.
Thus $V$ is smooth, and over the complement of the zero divisors
$\bar V$ is a product with a split torus. In each equation one
variable can be eliminated there. The projection to $\bar W$
off the pairwise intersections is flat, being a base change of a
product of the flat maps
\eqn{
        \A^r\longrightarrow\A^1,\qquad
               (x_1,\ldots,x_r)\longmapsto x_1\cdots x_r.
} Thus every component dominates $\bar W$.
It follows that $\bar V$ is integral and is birational to
$\bar W$ times an affine space.

We claim that
\eqn{
                    \kb[\bar V]^*=\kb^*,\qquad \Pic\bar V=0 .
}
In fact, remove all the zero divisors from $\bar W$. On the
resulting open the Picard group is zero and the units modulo
constants are freely generated by the functions $h_{ij}$
and their conjugates, by the divisor sequence. The inverse
image in $\bar V$ has trivial Picard group and its units
modulo constants have as a basis all the individual norm
coordinates. Their divisors are precisely the distinct
irreducible components of the complement. Indeed over each
zero divisor setting one coordinate equal to zero leaves
the other coordinates of that equation free and the other
equations define split tori. The divisor sequence gives the claim.

Let $V^c$ be a smooth projective compactification of $V$.
It is geometrically rationally connected, since $\bar W$
is birational to $\bar Y$ times a split torus. For a smooth
projective compactification $W^c$ of $W$, birational invariance
on smooth proper models gives, for some $a$,
\eqn{
 \Br\ol{V^c}\simeq\Br(\ol{W^c}\times\PP^a_{\kb})
       \simeq\Br\ol{W^c}\hra\Br\bar W=0 .
}
Thus $\Br V^c$ maps into $\Br_1 V=\Br_0 V$,
the equality following from the claim and Hochschild--Serre.
Hence $\Br V^c=\Br_0 V^c$.

At $S$ we have lifts of $w_v$ to $V$. At $v_0$ we take a point
of $W(k_{v_0})$ avoiding all the divisors and integral if
$w_{v_0}$ is integral. All the norms there are split.
At the other places outside $S$ take a residue point of $U$
off all the zero divisors and lift it to an integral point of
$W$ by smoothness, Lang's theorem and Hensel's lemma.
Such residue points exist uniformly in the choice of bases.
Indeed the fibres of $U$ are geometrically integral after
enlarging $S$. For the sections over $F_i$ exclude all their
geometric conjugates on the residue fibre. By (b) and base
change for the spaces of sections these are proper hyperplane
sections of bounded degree in the fixed embeddings. Let $D_v$ be their union and $q_v=\#\F_v$. Uniformly
in the bases, by Lang--Weil we have
\eqn{
 \#D_v(\F_v)=O(q_v^{\dim Y-1}),\qquad
 \#U(\F_v)=q_v^{\dim Y}+O(q_v^{\dim Y-1/2}).
}
We may thus fix the bound on $q_v$ before choosing $v_0$
and the bases. All the $h_{ij}$ are
units and hence local norms. We have obtained points of
$V^c$ everywhere.

By (i) we may approximate at $S\cup\{v_0\}$ by a point of $V(k)$
with all $h_{ij}$ nonzero. For its image $z$ in $W(k)$, at
$u\mid v$ outside $S\cup\{v_0\}$ we have
\eqn{
      0=\min_j\ord_u s_{ij}(y)
       =\ord_u(e_i(z))+\min_j\ord_u h_{ij}(z)
}
by (b) and generation of $\mathcal L_i$ on the integral model.
The last minimum belongs to $f_{i,u}\Z$ by~\eqref{eq:section-norms}.
At $v_0$ the residue degrees are one.
}

\subsubsection{Integral frames}

\lemm{\label{lem:norm-frames}
Under the assumptions of Lemma~\ref{lem:section-norms}, if
$U=Y$ and $W$ is a universal torsor, then
\eqn{
                 \rescl{W(k)T_\infty^+}=W(\Ak).
}
}
\pf{
Fix $w\in W(\Ak)$ and a neighbourhood given by local opens
at $S_0$ and integrality elsewhere. Let $E/k$ be a finite
Galois extension splitting $T$. Enlarge $S_0$ so that outside
$S_0$ we have a torsor over a smooth proper model of $Y$ under
a torus split by the unramified extension of the base given
by $E/k$. At the finite places of $S_0$ choose
smaller neighbourhoods and open subgroups $K_v\subset T(k_v)$
such that the translates of the smaller neighbourhoods by
$K_v$ are contained in the given ones.

Take a modulus $\mathfrak m$ of $E$ supported at the places over
$S_0$, including all real places, with the following property.
For any $a\in E^*$ congruent to one modulo $\mathfrak m$
and any $\lambda\in T_*=\Hom_{\kb}(\Gm,T)$ we have
\eqn{
 N_{E/k}(\lambda(a))\in K_v\quad(v\in S_0\text{ finite}),\qquad
 N_{E/k}(\lambda(a))_\infty\in T_\infty^+ .
}
Indeed it suffices to consider a basis of $T_*$. Let $L/k$
be finite Galois containing the ray class field of $E$ modulo
$\mathfrak m$.

For each cyclic subgroup $C\subseteq\Gal(L/k)$ put $F=L^C$.
Take generators $\chi$ of $(\widehat T)^C$. Write each as a
difference of two invariant characters whose associated line
bundles on $Y_F$ are very ample. Indeed, since $W$ is universal,
an ample line bundle on $Y$ gives an invariant character,
and the associated bundle is the given one by injectivity
of $\Pic Y\to\Pic\bar Y$. Add a sufficiently large multiple
of this character to $\chi$ and to zero.

Apply Lemma~\ref{lem:section-norms} with all these bundles and
$L/F$. Take $S$ containing all the ramified places and large
enough for the chosen identifications to extend. We obtain
$z\in W(k)$ in the smaller neighbourhoods at $S_0$, integral
at $S\setminus S_0$. For $v\notin S$ the fibre of the integral
torsor at the extension of the image of $z$ has an integral
point $z_v^0$ by Lang's theorem. Write $z=z_v^0t_v$ and put
$\nu_v=\ord_v(t_v)$, the cocharacter given over an unramified
splitting field by the valuations of all characters. It
vanishes for almost all $v$.

Choose a place of $L$ over $v$, with Frobenius $g$ of order
$d$. For $C=\langle g\rangle$ the induced place of $F$ has
degree one over $v$ and residue degree $d$ in $L$. Taking
differences in~\eqref{eq:frame-norm} gives
\eqn{
 \nu_v\in T_*^C,\qquad
             \langle\chi,\nu_v\rangle\in d\Z
                    \quad(\chi\in(\widehat T)^C).
}
Consequently there is $\lambda_v\in T_*$ with
\eqn{
                  \nu_v=\sum_{j=0}^{d-1}g^j\lambda_v .
}
Indeed $(\widehat T)^C$ is primitive in $\widehat T$, so the
functional $\chi\mapsto\langle\chi,\nu_v\rangle/d$ extends
integrally to $\widehat T$. Its norm agrees with $\nu_v$ on
the invariant characters, which separate invariant cocharacters.

Let $\mathfrak p$ be the induced prime of $E$ and let $d_0$
be its degree over $v$. The image of $g^{d_0}$ in the ray
class group is the class of $\mathfrak p$ by Artin reciprocity.
Hence there is $a_v\in E^*$ with
\eqn{
       (a_v)=\mathfrak p^{d/d_0},\qquad
       a_v\equiv1\bmod\mathfrak m .
}
The element $N_{E/k}(\lambda_v(a_v))$ has valuation
$(d/d_0)\sum_{j=0}^{d_0-1}g^j\lambda_v=\nu_v$ at $v$.
Indeed in the norm product only the elements of the
decomposition group of $\mathfrak p$ contribute at
$\mathfrak p$, and $g^{d_0}$ acts trivially on $T_*$.
At every other finite place outside $S_0$ the norm belongs
to the integral torus. Divide $z$ by the product
of these elements for $\nu_v\ne0$. The result is integral
outside $S_0$ and satisfies the prescribed conditions at
the finite places of $S_0$. At infinity the change can be
undone by $T_\infty^+$. This proves the assertion for a
universal torsor.
}

\pf{[Proof of Theorem~\ref{th:norm-ct}]
Assume (i). We first prove the conjecture for all finite
gerbes over a smooth projective geometrically integral,
geometrically rationally connected variety $X$. We can
replace $X$ by $X\times\PP^2$ and the gerbe by its pullback
by Proposition~\ref{pr:big-bundle}. Thus $\dim X\ge2$.

Suppose $\Br\bar X=0$. Since $\bar X$ is simply connected,
by Theorem~\ref{th:fixed-torsor} with $b=1$ it suffices to
prove~\eqref{eq:fixed-density} for every universal torsor
$W\to X$ defined over $k$. By Lemma~\ref{lem:pic-atlas} each
such $W$ satisfies the geometric hypotheses of
Lemma~\ref{lem:section-norms}. Now apply Lemma~\ref{lem:norm-frames}.

In general, by Theorem~\ref{th:intrinsic-gerbes} it suffices
to treat a universal $m$-gerbe $q:\mathcal R\to X$ with
$m$ divisible by the exponent of $\Br\bar X$ and by that
of the geometric group of the given gerbe. Write $C$ for
its band. By Proposition~\ref{pr:universal-m} we have
\eqn{
            \pi_1^{\et}(\ol{\mathcal R})=1,\qquad
                         \Br\ol{\mathcal R}=0 .
}
Choose a finite Galois extension $l/k$ splitting $C$ and
$\widehat C$. For generators $\chi$ of $\widehat C$ take vector bundles
$E_\chi$ of pure weight $\chi$ on $\mathcal R_l$. Indeed a
faithful vector bundle exists by \cite[Theorem~1.9]{oo25faithful}.
Its weight summands of positive rank have weights generating
$\widehat C$, so we may use these generators. The projective
bundle of each $E_\chi$ descends to a form $Y_\chi$ of
projective space over $X_l$ since the inertia acts by scalars.
Take the Cartesian square
\eqn{
 \xymatrix{
   \mathcal R'\ar[r]^p\ar[d]&\mathcal R\ar[d]^q\\
   Y=\prod_X\Res_{X_l/X}Y_\chi\ar[r]&X .
 }
}
Here $Y$ is smooth and projective over $k$, since the relative
anticanonical bundle of the product of projective spaces is
relatively ample and descends. By Lemma~\ref{lem:rc-steps}
$\mathcal R'$ is geometrically rationally connected, hence
so is $Y$ by dominance.

Over $\kb$ the map $p$ is a product of projective bundles.
Thus $\ol{\mathcal R'}$ is simply connected and has trivial
Brauer group. We show that $p^*:\Br\mathcal R\to\Br\mathcal R'$ is
surjective. For every $n$, by proper base change we have
$R^1p_*\mu_n=0$ and $R^2p_*\mu_n$ is the permutation
sheaf on the hyperplane classes of the positive dimensional
factors. By Leray we have an exact sequence
\eqn{
 0\to H^2(\mathcal R,\mu_n)\xrightarrow{p^*}
 H^2(\mathcal R',\mu_n)\to H^0(\mathcal R,R^2p_*\mu_n).
}
For each $\chi$ with $\rank E_\chi>1$ the factors indexed by
the embeddings of $l$ form one orbit. On $\mathcal R'_l$ take
the tautological dual line bundle of the factor for the
identity embedding. The Chern class of its norm to $\mathcal R'$
restricts to the orbit sum. These sums generate
$H^0(\mathcal R,R^2p_*\mu_n)$. Subtracting their linear
combination from a Kummer lift on $\mathcal R'$ gives a class
in the image of $H^2(\mathcal R,\mu_n)$ by Leray, without
changing the Brauer class.

For $z_v\in\mathcal R(k_v)$, the pullback of $q$ to the
image of $z_v$ in $X(k_v)$ is neutralized by $z_v$. Thus
the fibre of $p$ over $z_v$ is a product of restrictions of
scalars of projective spaces from the factors of $l\otimes_k k_v$.
In particular $z_v$ lifts to $\mathcal R'(k_v)$. At almost
all finite places $p$ extends to a representable proper morphism
of models. If $z_v$ is integral at such a place, every lift
is integral by the valuative criterion applied after base change
by the chosen integral object. Hence every adelic object of
$\mathcal R$ lifts to $\mathcal R'$.
Since $p^*$ is surjective on Brauer groups and both
geometric fundamental groups are trivial, we obtain
\eqn{
 p\bigl(\mathcal R'(\Ak)^{\EB}\bigr)
   =p\bigl(\mathcal R'(\Ak)^{\Br}\bigr)
   =\mathcal R(\Ak)^{\Br}=\mathcal R(\Ak)^{\EB}.
}

The tautological bundles over $\kb$ give all the weights
of $C$. In the exact sequence
\eqn{
 \Pic\ol{\mathcal R'}\longrightarrow\widehat C
        \longrightarrow\Br\bar Y\longrightarrow\Br\ol{\mathcal R'}
}
the first arrow is surjective. Thus $\Br\bar Y=0$.
The case already proved applies to the finite gerbe
$\mathcal R'\to Y$. Projecting by $p$ proves the conjecture
for $\mathcal R$.

To obtain (ii) take a form $\mathcal W$ of the geometric
universal cover of $\X$. Its inertia is finite \'etale,
so $\mathcal W$ is a finite gerbe over its coarse space $X$.
Indeed in the local quotient chart used in the proof of
Theorem~\ref{th:scheme-reduction} the stabilizer of the
chosen point fixes the entire chart after shrinking, by
constancy of the order. Thus $X$ is a smooth proper algebraic
space and is geometrically rationally connected by
Proposition~\ref{pr:rc-cover} and dominance. Take a succession
of blowups in smooth centres making $X$ projective
\cite[Proposition~6.5]{bls16}. These pull back to blowups in
smooth centres on $\mathcal W$. The projective case and
Lemma~\ref{lem:blowup} give the conjecture for $\mathcal W$.
Apply Theorem~\ref{th:universal}.

For (iii), every gerbe of roots of $W\to X$ satisfies the
conjecture by what we have proved. The assertion follows
from Proposition~\ref{pr:root-intersection}. Conversely take
a variety in (ii) or the trivial torus in (iii).

Assume (i) and let $Y\to X$ be as in (iv). Write $T$ for
the connected centre of $H$ and $\rho:G\to H$ for the
natural map. For $d\ge1$ let $L_d=T\times G$ act on $Y$
through the central isogeny
\eqn{
             L_d\longrightarrow H,\qquad (t,g)\longmapsto t^d\rho(g).
}
Since $Y\to X$ is an $H$-torsor, $[Y/L_d]\to X$ is a finite
gerbe. Thus Conjecture~\ref{conj:stackct} holds for each
$[Y/L_d]$. By~\eqref{eq:trivial-Y} every finite \'etale
torsor on $Y$ comes from $k$ and $\Br Y=\Br_0Y$ by
Hochschild--Serre. Hence the image of $Y(\Ak)$ in
$[Y/L_d](\Ak)$ lies in the \'etale Brauer--Manin set.
To deduce (iii) from (ii) in Theorem~\ref{th:one-equivalence}
with $W=Y$ we used the conjecture only for these quotients.
The same argument gives
$\rescl{Y(k)(L_1)_\infty^+}=Y(\Ak)$ by~\eqref{eq:torus-power}
and strong approximation for $G$ off infinity. This gives (iv)
since $(L_1)_\infty^+$ maps into $H_\infty^+$.

Conversely let $X$ be as in (i). Write
$p_\eta:Y_\eta\to X$ for the torsors in the statement.
Since $\bar X$ is simply connected, Theorem~\ref{th:single-torsor}
gives
\eqn{
 X(\Ak)^{\Br}=X(\Ak)^{\EB}
    =\bigcup_{[\eta]\in\mathcal H(k)}p_\eta\bigl(Y_\eta(\Ak)\bigr).
}
The group $H_\eta=\Aut(\eta)$ is connected since
$\pi_0(\ol{H_\eta})\simeq\pi_1^{\et}(\bar X)=1$.
The torsor $Y_\eta\to X$ satisfies the geometric conditions
in (iv) by Theorem~\ref{th:single-torsor}{\rm(i)}.
The noncompactness at infinity was checked in the proof of
Theorem~\ref{th:one-equivalence} using $n_i\ge3$.
Since $(H_\eta)_\infty^+$ acts in the fibres of $p_\eta$,
(iv) gives $p_\eta(Y_\eta(\Ak))\subseteq\ol{p_\eta(Y_\eta(k))}$
for every $\eta$. Thus $X(\Ak)^{\Br}\subseteq\ol{X(k)}$.
}

\subsection{Reduction to root stacks}\label{sec:root-reduction}

Let $Y$ be a smooth projective geometrically integral variety over
$k$ and $D=\bigcup_{i=1}^s D_i$ a reduced divisor with simple
normal crossings. We require each prime divisor $D_i$ to be
smooth over $k$. In particular its geometric components are
disjoint. Put $U=Y\setminus D$. For $m\ge1$ put
\eq{\label{eq:roots-common}
 \mathcal R_m=\sqrt[m]{(Y;D_1,\ldots,D_s)}
    =\sqrt[m]{(Y,D_1)}\times_Y\cdots\times_Y\sqrt[m]{(Y,D_s)} .
}
We allow $D=\varnothing$, in which case $\mathcal R_m=Y$.
An object over $y:T\to Y$ consists of line bundles with sections
$(L_i,t_i)$ and isomorphisms
\eqn{
      (L_i,t_i)^{\otimes m}\simeq
              y^*(\cO_Y(D_i),1_{D_i}).
}
The inverse image of $U$ is $U$. In local coordinates in
which the branches through a point are $z_1,\ldots,z_a$, the
stack is the quotient of the chart obtained by adjoining
$w_i^m=z_i$ by $\mu_m^a$, acting on the $w_i$ separately.
Thus $\mathcal R_m$ is smooth, proper and Deligne--Mumford
with coarse space $Y$. If $\bar U$ contains a very free
rational curve, the same curve is very free in
$\ol{\mathcal R}_m$, so Proposition~\ref{pr:veryfree} applies.

\thm{[cf.~Theorem~\ref{th:intro-root-reduction}]\label{th:root-model}
Let $\X$ be as in Conjecture~\ref{conj:stackct} with projective
coarse space. Fix $c\ge2$. Take
$\mathcal P=\PP_\X(E)$, $Z$ and $U=Z_{\rm sm}$ as in the proof
of Theorem~\ref{th:scheme-reduction}, with complement of $U$
of codimension at least $c$ in every geometric fibre of
$\mathcal P\to\X$. Let $Y\to Z$ be
a projective resolution inducing an isomorphism over $U$ with
reduced boundary $D$ as above. At a geometric generic point
of $D_i$ take the strict henselian trait of $Y$. Let $e_i$
be the least ramification index of a finite extension of this
trait over which the generic object of $\mathcal P$ extends.
Then $e_i$ divides the exponent of the geometric stabilizer
there. Take $m$ divisible by all the $e_i$.
\enmt{[(i)]
\item There is a morphism $g_m:\mathcal R_m\to\mathcal P$
over $Z$ inducing the identity on $U$. Write $f_m$ for its
composite with $\mathcal P\to\X$. The pullbacks
\eqn{
 \Br\X\longrightarrow\Br\mathcal R_m\longrightarrow\Br U
}
are isomorphisms, and the corresponding pullbacks on categories
of finite \'etale covers are equivalences. These assertions
hold also over $\kb$.
\item Writing $\mathcal R=\mathcal R_m$, we have
\eq{\label{eq:root-images}
 \begin{aligned}
 f_m\bigl(\mathcal R(\Ak)^{\EB}\bigr)&=\X(\Ak)^{\EB},\\
 \mathcal R(\Ak)^{\EB}
    &=f_m^{-1}\bigl(\X(\Ak)^{\EB}\bigr)
      =\rescl{U(\Ak)^{\EB}}\quad\text{in }\mathcal R(\Ak).
 \end{aligned}
}
In particular Conjecture~\ref{conj:stackct} holds for $\X$
if and only if it holds for $\mathcal R$.
}
More generally take the roots of the $D_i$ separately with
orders $m_i\ge1$. The morphism in {\rm(i)} exists if and only
if $e_i\mid m_i$ for each $i$. In this case all the assertions
hold with these orders.
}
\pf{
Such a resolution exists by \cite[Theorems~1.0.1 and~1.0.2]{wlo05},
resolving $Z$ and principalizing the ideal of the complement
of $U$. For extension of a rational map to a proper tame
stack by taking roots see \cite[Theorem~1.3 and
Remark~1.4]{jeon25tame}. We specify the necessary and
sufficient orders for the chosen resolution.

Work \'etale locally on $Z$ with a presentation $[V/H]$ of
$\mathcal P$ as in the proof of Theorem~\ref{th:scheme-reduction}.
Here $V$ is finite over the chart and $H$ is a geometric
stabilizer. At the generic point of $D_i$ we may take $H$
to be the stabilizer over its image. Over the fraction field
of the strict henselian trait the $H$-torsor obtained from
the generic object has cyclic inertia image, since the residue
characteristic is zero. Denote the image by $I_i\subseteq H$. We have
\eqn{
                   e_i=|I_i|\mid\exp H.
}
Indeed an extension of the object over a finite extension of
the trait gives a finite \'etale torsor there, necessarily
split. Conversely a section of the generic torsor extends
as a map to $V$ by finiteness, and hence gives the required
object. Thus $e_i$ is intrinsic and divides $\exp H$.
The geometric components of $D_i$ are conjugate, so they
give the same order.
The root chart has ramification index $m_i$ along $D_i$.
By tame ramification the inertia image on this chart is
$I_i^{m_i}$ and
\eqn{
             |I_i^{m_i}|=\frac{e_i}{\gcd(e_i,m_i)}.
}
Thus $e_i\mid m_i$ is necessary.

Conversely normalize the regular root chart in the pullback
of the $H$-torsor over $U$. Under the indicated divisibilities
it is \'etale at all codimension one points by the calculation
above, hence finite \'etale by purity
\cite[0BRM,0BMB]{sp}. The action and the torsor isomorphism
extend by normality. So does the equivariant morphism to $V$,
by finiteness over the chart of $Z$. Since the diagonal of
$\mathcal P$ over $Z$ is finite, the isomorphisms over $U$
on double overlaps extend uniquely and satisfy the cocycle
condition. Indeed the overlaps of the \'etale charts of the
root stack are normal, and a section of a finite morphism
on a dense open of a normal scheme extends uniquely.
This gives the diagram
\eq{\label{eq:root-diagram}
 \xymatrix{
 U\ar@{^{(}->}[r]\ar@{=}[d]&\mathcal R_m\ar[r]^{g_m}\ar[d]&
   \mathcal P\ar[r]\ar[d]&\X\\
 U\ar@{^{(}->}[r]& Y\ar[r]& Z .
 }
}
The morphism $g_m$ need not be representable.

Let $j:U\hra\mathcal R_m$ be the open immersion. For
$p=f_mj$ we have
\eqn{
 \xymatrix{
 \Br\X\ar[r]^-{f_m^*}\ar[dr]_{p^*}^{\sim}
    &\Br\mathcal R_m\ar[d]^{j^*}\\
    &\Br U .
 }
}
By Proposition~\ref{pr:big-bundle}, $p^*$ is an isomorphism
and $p$ induces an equivalence on finite \'etale covers. Restriction from $\mathcal R_m$
to $U$ is injective on Brauer groups by
Lemma~\ref{lem:stack-res} and fully faithful on finite \'etale
covers by normality. This proves (i). The same argument applies
after finite \'etale base change on $\X$, component by component.
Hence every torsor under a finite \'etale $k$-group on
$\mathcal R_m$ descends to $\X$, and the Brauer group on
every twist is pulled back isomorphically from the corresponding
twist over $\X$. This gives the inverse image equality in
\eqref{eq:root-images} by taking the fibre product with the
adelic object. Surjectivity follows already from $U$ by
Lemma~\ref{lem:integral-lines} and Proposition~\ref{pr:big-bundle}.

It remains to prove the density assertion. Take
$z\in\mathcal R_m(\Ak)^{\EB}$ and a basic neighbourhood with
conditions at $S$ and integrality elsewhere. Enlarge $S$ so
that the diagram extends over $\cO_{k,S}$ and
Lemma~\ref{lem:integral-lines} applies outside $S$. Keep the
given integral conditions at the added places. Since
$\mathcal R_m$ contains the very free curve of
Theorem~\ref{th:scheme-reduction}, Lemmas~\ref{lem:rc-fin}
and~\ref{lem:open-univ} allow us to move $z_v$ into $U(k_v)$
at each $v\in S$, keeping the resulting ad\`ele $z'$ in the
neighbourhood and in the \'etale Brauer--Manin set. For
$v\notin S$ lift $f_m(z_v)$ integrally to $U$. Together with $z'_v$ at $S$ these lifts give $u\in U(\Ak)$
in the given neighbourhood of $z$ such that
\eqn{
              u_v=z'_v\quad(v\in S),\qquad p(u)=f_m(z').
}
By~\eqref{eq:compare-p} we have $u\in U(\Ak)^{\EB}$.
The reverse inclusion follows from functoriality and
closedness.

If the conjecture holds for $\X$, Theorem~\ref{th:scheme-reduction}
gives $\rescl{U(k)}=U(\Ak)^{\EB}$ in $U(\Ak)$. By continuity
and~\eqref{eq:root-images}, $U(k)$ is dense in
$\mathcal R_m(\Ak)^{\EB}$. Conversely use $f_m$ and the first
equality of~\eqref{eq:root-images}.
}

We recall the integral condition on~\eqref{eq:roots-common}.
For its relation to Darmon points and to strong approximation
see \cite[Propositions~8.2 and~8.5]{moerman24darmon}. We give
also the description with supports, keeping the trivializations
on the complement.

Take a smooth proper model $\mathfrak Y$ of $Y$ over
$\cO_{k,S}$ with relative simple normal crossings divisor
$\mathfrak D=\bigcup_i\mathfrak D_i$ extending $D$.
Write $\mathfrak U=\mathfrak Y\setminus\mathfrak D$ and
$\mathfrak R_m$ for the corresponding root stack. We assume
that $S$ is finite and contains the infinite places and those
dividing $m$. For $v\notin S$ and $y\in U(k_v)$, write
$\ord_v y^*D_i$ for the multiplicity of $\mathfrak D_i$ on
the unique extension of $y$ to $\mathfrak Y(\cO_v)$.

\lemm{\label{lem:root-contact}
Let $T$ be a normal integral scheme and $y:T\to\mathfrak Y$
a morphism with $T^0=y^{-1}\mathfrak U$ nonempty. Let
\eqn{
 c_{i,m}\in H^2_{\mathfrak D}(\mathfrak Y,\mu_m)
}
be the Kummer class of $\cO(\mathfrak D_i)$ with its canonical
trivialization over $\mathfrak U$, represented by the
gerbe of roots with its given object on $\mathfrak U$.
The groupoid of lifts of $y$ to $\mathfrak R_m$ is the space
of nullhomotopies of $(y^*c_{i,m})_i$ in the space of
sections of $B^2(\mu_m^s)$
on $T$ trivialized on $T^0$.
In particular, for $v\notin S$ we have
\eq{\label{eq:root-contact}
 U(k_v)\cap\mathfrak R_m(\cO_v)
  =\{y\in U(k_v):m\mid\ord_v y^*D_i\text{ for every }i\}.
}
}
\pf{
For a sheaf of spaces $F$ with a base point put
\eqn{
 F(T,T^0)=F(T)\times^h_{F(T^0)}* .
}
Apply this functor to the fibre sequence
\eqn{
 B\Gm\xrightarrow{m}B\Gm\longrightarrow B^2\mu_m .
}
The required nullhomotopies give exactly the $m$th roots
of the pulled back line bundles with their trivializations
on $T^0$. The corresponding sections extend uniquely to
$T$. Indeed in local frames they are rational functions
whose $m$th powers are regular. Conversely a lift supplies
these trivializations by its sections. This proves the first
assertion. On a discrete valuation ring the group of line
bundles trivialized on the generic point is $\Z$ by the
divisor map. The classes in question are therefore the
orders of contact modulo $m$, which gives~\eqref{eq:root-contact}.
}

\thm{[Orders of contact, cf.~Theorem~\ref{th:intro-root-reduction}]\label{th:root-reduction}
Fix a number field $k$. Let $(Y,D)$ vary as
in~\eqref{eq:roots-common}, with $\bar U$ containing a very
free rational curve and
\eq{\label{eq:root-open}
                  \pi_1^{\et}(\bar U)=1,\qquad \Br\bar U=0 .
}
The following assertions are equivalent.
\enmt{[(i)]
\item Conjecture~\ref{conj:stackct} holds over $k$.
\item For every such pair and every $m\ge2$ we have
\eqn{
       \rescl{\mathcal R_m(k)}=\mathcal R_m(\Ak)^{\Br}.
}
\item For every such pair, $m\ge2$ and model as above, let
$u\in U(\Ak)^{\Br}$ be integral on $\mathfrak U$ outside $S$.
Given neighbourhoods $\Omega_v\subseteq U(k_v)$ of $u_v$
for $v\in S$, there exists $y\in U(k)$ with
\eq{\label{eq:root-approx}
 y_v\in\Omega_v\quad(v\in S),\qquad
 m\mid\ord_v y^*D_i\quad(v\notin S,\ 1\le i\le s).
}
\item For every such pair and every $m\ge2$ for which
\eq{\label{eq:root-permutation}
        \Pic\bar Y,\qquad \Pic\bar U,\qquad
                        \Pic\ol{\mathcal R}_m
       \quad\text{are permutation $\Gamma_k$-lattices},
}
we have $\rescl{\mathcal R_m(k)}=\mathcal R_m(\Ak)$.
\item For the pairs and orders in {\rm(iv)}, the approximation
in {\rm(iii)} holds for every tuple $(u_v)\in\prod_v U(k_v)$
with $m\mid\ord_v u_v^*D_i$ for $v\notin S$ and every $i$.
}
The five assertions are still equivalent for any one fixed
$m\ge1$, using this $m$ in {\rm(ii)--(v)} and restricting
{\rm(i)} to stacks whose geometric universal cover has all
geometric stabilizers of exponent dividing $m$.
In {\rm(iv)} and {\rm(v)} it even suffices to take pairs for
which $U$ contains a dense quasi-affine open $W$ satisfying
\eqref{eq:trivial-Y} over $\kb$.

For the unrestricted conjecture, in {\rm(ii)} or {\rm(iii)}
it also suffices to consider the pairs
obtained by resolving the varieties $Z$ of
Theorem~\ref{th:scheme-reduction}, for any fixed $c\ge2$,
and for each such resolution a single order $m\ge2$
divisible by all the $e_i$ of Theorem~\ref{th:root-model}.
Equivalently we may take one tuple of orders $m_i\ge1$
with $e_i\mid m_i$ and use $m_i$ at $D_i$ in~\eqref{eq:root-approx}.
}
\pf{
Assume {\rm(i)}. The very free curve gives geometric
rational connectedness. We have
\eqn{
 \pi_1^{\et}(\ol{\mathcal R}_m)=1,\qquad
 \Br\ol{\mathcal R}_m=0 .
}
Indeed restriction to $\bar U$ preserves connectedness of
connected finite \'etale covers by normality, and is injective
on Brauer groups by Lemma~\ref{lem:stack-res}. Thus
$(\EB)$ agrees with $\Br$ on $\mathcal R_m$. Its geometric
stabilizers are products of $\mu_m$, so this applies also
for fixed $m$.

Assume {\rm(ii)}. The image of $u$ in $\mathcal R_m(\Ak)$
is orthogonal to $\Br\mathcal R_m$ by functoriality.
Impose the $\Omega_v$ at $S$ and integrality on
$\mathfrak R_m$ elsewhere. Since the $\Omega_v$ are open
in $\mathcal R_m(k_v)$ and $S$ is nonempty, the resulting
rational object lies in $U(k)$. Now use~\eqref{eq:root-contact}.

Under~\eqref{eq:root-permutation} we have
\eqn{
       \Br U=\Br_0 U,\qquad
       \Br\mathcal R_m=\Br_0\mathcal R_m .
}
Indeed the geometric units on $U$ are constant. By Kummer
and simple connectedness they admit roots of all orders,
so their divisors on $\bar Y$ vanish. Now use
Hochschild--Serre and $H^1(k,M)=0$ for a permutation
lattice $M$. Thus {\rm(ii)} gives {\rm(iv)}. The tuple
in {\rm(v)} belongs to $\mathcal R_m(\Ak)$ by
\eqref{eq:root-contact}, so {\rm(iv)} gives {\rm(v)}
by the same neighbourhood argument.

We prove that either {\rm(iii)} or {\rm(v)} implies
{\rm(i)} for fixed $m$. We use only the pairs
in {\rm(iv)} and inputs integral on $\mathfrak U$ outside
$S$, for which the two approximation assertions agree.
By Theorem~\ref{th:universal} and Proposition~\ref{pr:rc-cover}
we may assume $\pi_1^{\et}(\bar\X)=1$. By
\cite[Proposition~6.5]{bls16} and Lemma~\ref{lem:blowup}
we may also assume that $\X$ has projective coarse space.
The blowups are representable, so the exponents of the
stabilizers still divide $m$. Hence we can
form~\eqref{eq:root-diagram} with this $m$ by
Theorem~\ref{th:root-model}. Take $x\in\X(\Ak)^{\EB}$ and
lift it to $u\in U(\Ak)^{\EB}$ by~\eqref{eq:compare-p}.

The scheme $U$ satisfies~\eqref{eq:cover-fin} and $\bar U$
is simply connected, by Lemma~\ref{lem:rc-fin},
Proposition~\ref{pr:big-bundle}, the projective bundle formula
for the Picard group and purity. Apply
Theorem~\ref{th:single-torsor} to $U$. We obtain a torsor
$W\to U$ under a connected reductive group $H$ and a lift
$w\in W(\Ak)$ of $u$. Indeed take the fibre over the object
$\eta$ in~\eqref{eq:gerbe-matching}, using Lang's theorem
for integral lifts at almost all places. Thus $W$ is
quasi-affine and $\bar W$ satisfies~\eqref{eq:trivial-Y}.

Take a smooth projective compactification $Y'$ of $W$
with a morphism $q:Y'\to Y$ extending $W\to U\subseteq Y$
such that $D'=(q^{-1}D)_{\rm red}$ has simple normal crossings
with smooth prime components. Indeed take the closure of
the graph in a projective compactification times $Y$, then
resolve and principalize as in Theorem~\ref{th:root-model},
keeping $W$ unchanged. Put
\eqn{
      U'=Y'\setminus D'=q^{-1}U,\qquad
      \mathcal R'_m=\sqrt[m]{(Y';D'_1,\ldots,D'_{s'})}.
}
In particular $U'\to U$ is proper. Restriction to $\bar W$
gives~\eqref{eq:root-open} for $U'$ as above, and the
geometric units on $U'$ are constant since they are so on
$W$. For each of $Y',U',\mathcal R'_m$ the geometric
Picard group is free on the geometric prime divisors in
the complement of $W$. Indeed a line bundle has a
trivialization on $\bar W$ unique up to a constant.
Its divisor gives the assertion, using the reduced divisors
on the smooth root stack. Thus~\eqref{eq:root-permutation}
holds for the new pair.

We show that $\bar U'$ contains a very free curve.
By Theorem~\ref{th:scheme-reduction} and the deformation
argument of Proposition~\ref{pr:veryfree} take a family
$F:\PP^1\times T\to\bar U$ with dominant two-point evaluation.
Put $L=\overline{\kb(T)}$. Over the generic point of
$\PP^1_L$ the pullback of $\bar W$ is trivial. Indeed, by
Theorem~\ref{th:single-torsor}(i) the quotient of $H_L$
by its centre is a product of projective linear groups.
The induced torsors on $\PP^1_L$ come from vector bundles
since $\Br\PP^1_L=0$. Hence over $L(t)$ the class comes
from the centre, which is contained in a split maximal
torus, and we apply Hilbert~90.

The big cell of $H_L$ therefore gives a birational
parametrization of the pulled back torsor over $\PP^1_L$
by $\PP^1_L\times\A^r_L$, where $r=\dim H$.
It descends after a generically finite base change and
shrinking $T$. In these coordinates take the graphs
$t\mapsto a+tb$ with $a,b\in\A^r$. For distinct finite parameters $t_0,t_1$ the map
\eqn{
 \A^r\times\A^r\longrightarrow\A^r\times\A^r,\qquad
             (a,b)\longmapsto(a+t_0b,a+t_1b)
}
is an isomorphism. Thus the two-point evaluation is dominant
on $\bar W^2$, since $(F_{t_0},F_{t_1})$ is dominant with
the two marks variable. On the generic member the rational
lift to $\bar U'$ extends over the whole line by properness
over $\bar U$. Moving the marks to $0,1$ and spreading out
gives a family in $\bar U'$ with dominant two-point evaluation.
Generic smoothness as in Proposition~\ref{pr:veryfree}
gives the assertion.

Write $q^*D_i=\sum_j a_{ij}D'_j$. The corresponding
tensor products of the universal roots give the right
vertical arrow in the commutative diagram
\eqn{
 \xymatrix{
 U'\ar@{^{(}->}[r]\ar[d]&\mathcal R'_m\ar[d]\\
 U\ar@{^{(}->}[r]&\mathcal R_m .
 }
}
For a basic neighbourhood of $x$ enlarge $S$ so that all
the maps and models extend and $w$ is integral on $U'$
outside $S$. Impose neighbourhoods of $w_v$ in $U'(k_v)$
mapping into the given conditions, including integrality
at the added places. Since $\Br U'=\Br_0 U'$ and $w$ is
integral on $U'$ outside $S$, either {\rm(iii)} or {\rm(v)}
applies to its image. By Lemma~\ref{lem:root-contact} we
obtain a point of $U'(k)$ meeting these conditions and
integral on $\mathfrak R'_m$ outside $S$. Its image under
$\mathcal R'_m\to\mathcal R_m\xrightarrow{f_m}\X$ gives
the required approximation. This also proves the unrestricted
equivalence, since the inertia of each geometric universal
cover is finite.

It remains to prove the assertion about resolutions of $Z$.
By Theorem~\ref{th:reduction-universal-gerbes}(i)
we may take $\X$ with projective coarse space satisfying
\eqref{eq:intro-reduction}. Form~\eqref{eq:root-diagram}.
By Theorem~\ref{th:scheme-reduction} and
Proposition~\ref{pr:big-bundle}, $\bar U$ contains a very free
curve and satisfies~\eqref{eq:root-open}. Use the chosen order
$m$, or the orders
$m_i$ separately. The calculation of Lemma~\ref{lem:root-contact}
applies to each divisor with its own order.

Take $x\in\X(\Ak)^{\EB}$ in a basic neighbourhood.
Lift $x$ to $u\in U(\Ak)^{\Br}$ by~\eqref{eq:compare-p}
and Lemma~\ref{lem:integral-lines}. Enlarge $S$ so that the
diagram and the models extend and $u$ is integral on
$\mathfrak U$ outside $S$. At $S$ take neighbourhoods of
$u_v$ mapping into the original conditions, including
integrality at the added places. By {\rm(iii)} and
Lemma~\ref{lem:root-contact} we obtain a point of $U(k)$
in these neighbourhoods integral on $\mathfrak R_m$
outside $S$. Its image by $f_m$ proves {\rm(i)}.
}

\rk{
In {\rm(iii)} the group used on the given ad\`ele is the
whole of $\Br U$. For a general pair we only use
$\Br\mathcal R_m\subseteq\Br U$ in passing from {\rm(ii)}
to {\rm(iii)}. For the pairs and orders in
Theorem~\ref{th:root-model} the two groups agree.
The point in~\eqref{eq:root-approx} may meet $\mathfrak D$
outside $S$ with positive multiplicity.
}

\subsubsection{The ramification index of a local object}

Let $K=k_v$ at a finite place, $R=\cO_v$ and
$j:\Spec K\hra\Spec R$, $i:\Spec\kappa(v)\hra\Spec R$.
Write $I_v\subseteq\Gamma_K$ for inertia. For a finite locally
constant sheaf $L$ of $\F_2$-vector spaces on $\Spec K$ put
\eqn{
             N(L)=(H^0i^*Rj_*L)_{\bar v}=L_{\bar\eta}^{I_v},
}
where $\bar\eta$ is the geometric generic point. We use the
following form of the integral condition. For the valuative
criterion by root stacks in the tame case see Bresciani and
Vistoli \cite[Theorem~3.1]{bv24}. In that case the index
below is their loop index \cite[Definition~3.4 and Lemma~3.5]{bv24}.

\prop{\label{pr:tensor-ramification}
Let $\mathfrak Z$ be a proper Deligne--Mumford stack over
$R$ with finitely many isomorphism classes in each geometric
fibre, and $x\in\mathfrak Z(K)$. There exists a finite
\'etale surjection $V\to\mathfrak Z$ with $V$ a scheme finite
over $R$. For any such $V$ put
\eqn{
 P=V\times_{\mathfrak Z,x}\Spec K,\qquad L=\F_2[P].
}
Then the least ramification index of a finite extension
$K'/K$ over which $x$ extends to an integral object is
\eq{\label{eq:tensor-index}
 e(x)=\frac{\dim L_{\bar\eta}}{\dim N(L)}
     =\#\im\bigl(I_v\to\Aut(P(\bar K))\bigr).
}
More precisely $x_{K'}$ extends if and only if $I_{K'}$
acts trivially on $P(\bar K)$. In particular $x$ extends
over $R$ if and only if
\eq{\label{eq:tensor-integral}
 \id_{L_{\bar\eta}}\in\im\bigl(
 N(L)\otimes N(L^\vee)\longrightarrow N(L\otimes L^\vee)\bigr).
}
}
\pf{
Take an affine \'etale atlas $W\to\mathfrak Z$ of finite
type. Then $W\to\Spec R$ is quasi-finite since its geometric
fibres are finite sets. As $R$ is henselian, $W$ has an open
and closed subscheme $V$ finite over $R$ containing the whole
closed fibre \cite[04GJ]{sp}. The map $V\to\mathfrak Z$ is
finite, being the composite of its graph, finite by the
finite diagonal, and the finite projection
$V\times_R\mathfrak Z\to\mathfrak Z$. Its image is open
and closed and contains the closed fibre. Thus it is
surjective by properness of $\mathfrak Z$.

Write $R'$ for the ring of integers of $K'$. If $x_{K'}$
extends, pulling back $V$ gives a finite \'etale scheme
over $R'$. Hence $I_{K'}$ acts trivially on $P(\bar K)$.
Conversely it suffices that $I_{K'}$ fix one point. Then
$x_{K'}$ lifts to $V$ over a finite unramified Galois
extension of $K'$. The lift extends over its ring of integers
by finiteness of $V$ over $R$. On the resulting object of
$\mathfrak Z$ the descent isomorphisms on the generic fibre
extend uniquely by finiteness of the diagonal and normality.
They satisfy the cocycle condition by uniqueness. Unramified
descent gives the extension over $R'$.

For $b\in P(\bar K)$ take $K'=K(b)$. Then
$I_{K'}=I_v\cap\Stab_{\Gamma_K}(b)$ acts trivially on the
whole fibre by what we have just proved. Thus the image of
$I_v$ acts freely and all orbits have the same size
$e(K(b)/K)=[I_v:I_{K'}]$. This size divides the ramification
index of every extension over which $x$ extends. Counting
orbits gives~\eqref{eq:tensor-index}, since the orbit sums
form a basis of $N(L)$ even in characteristic two. Finally
each endomorphism in the image of~\eqref{eq:tensor-integral}
has image in $L_{\bar\eta}^{I_v}$. If this is the whole
space, the map in~\eqref{eq:tensor-integral} is an isomorphism.
This proves the assertion.
}

For a separated Deligne--Mumford model with separated coarse
space, proper coarse map and an integral extension of the coarse point,
take $\mathfrak Z$ to be its pullback along that extension.
In particular, for $y\in U(k_v)$ as in Lemma~\ref{lem:root-contact}
take $\mathfrak Z=\mathfrak R_m\times_{\mathfrak Y,y}\Spec R$
using the extension of $y$. We obtain
\eqn{
 \frac{\dim L_{\bar\eta}}{\dim N(L)}
 =\ord\bigl((y^*c_{i,m})_i\bigr)
 =\mathop{\rm lcm}_{1\le i\le s}
       \frac{m}{\gcd(m,\ord_v y^*D_i)} .
}
We take the least common multiple of the empty family to be $1$.
Indeed contact orders are multiplied by the ramification
index, and a totally ramified extension of any given degree
is obtained by extracting a root of a uniformizer. The
middle equality with the displayed least common multiple
follows from the Kummer sequence with supports. Thus the
condition outside $S$ in~\eqref{eq:root-approx} is exactly
\eqref{eq:tensor-integral} at each such place, independently
of the chosen atlas.

\subsubsection{Integrality away from a set of density zero}

For a rational prime $\ell$ let $k_{\ell,j}$ be the layer of
degree $\ell^j$ of the cyclotomic $\Z_\ell$-extension of $k$.
For a finite set $P$ of rational primes put
\eqn{
 \Sigma_j(P)=\bigcup_{\ell\in P}
 \{v\text{ finite}\mid v\text{ splits completely in }k_{\ell,j}\}.
}
For a finite Galois extension $F/k$ write $D_\ell(F)$ for
the subset of $\Gal(F/k)$ consisting of the elements of order
prime to $\ell$ and, if $\ell=2$, also the images of complex
conjugations at real places of $k$. Put
\eqn{
 \Sigma_j(P,F)=
 \bigcup_{\ell\in P}
 \{v\text{ finite unramified in }Fk_{\ell,j}\mid
        \mathrm{Frob}_v(Fk_{\ell,j}/k)\subseteq D_\ell(Fk_{\ell,j})\}.
}
Here Frobenius denotes a conjugacy class. Since every real
place splits in the cyclotomic $\Z_2$-extension, we have
$\Sigma_j(P,F)\subseteq\Sigma_j(P,k)=\Sigma_j(P)$.
If $F$ contains a Galois $\ell$-extension $K_\ell/k$, with
all real places split for $\ell=2$, every place in the
$\ell$th set splits completely in $K_\ell$.
Write $\Sigma_{j,\ell}(F)$ for the $\ell$th set in the
union defining $\Sigma_j(P,F)$. For a set $B$ of primes
and $s\ge1$ write $s_B=\prod_{\ell\in B}\ell^{\ord_\ell s}$.

For a splitting condition on the prime divisors of values of
polynomials see Harpaz and Wittenberg
\cite[Conjecture~9.1(2)]{hw16}. Here we apply
Lemma~\ref{lem:section-norms} to control the prime divisors
of the loop index at each place.

\lemm{\label{lem:sparse-frames}
Assume {\rm(i)} of Theorem~\ref{th:norm-ct}. Let $\mathcal M$
be as in Conjecture~\ref{conj:stackct} with projective coarse
space, $\pi_1^{\et}(\ol{\mathcal M})=1$ and
$\Br\ol{\mathcal M}=0$. Suppose that the exponents of its
geometric stabilizers divide $h\ge1$ and let $P$ be the set
of prime divisors of $h$. Let $W_0\to\mathcal M$ be a universal
torsor under a torus $T_0$. Given $w_0\in W_0(\Ak)$ in a
basic neighbourhood
\eqn{
          \prod_{v\in S}\Omega_v\times
                       \prod_{v\notin S}\mathfrak W_0(\cO_v)
}
and given $j\ge1$ and a finite Galois extension $F_0/k$,
there exists $a\in W_0(k)T_{0,\infty}^+$ with
\eqn{
     a_v\in\Omega_v\quad(v\in S),\qquad
     a_v\in\mathfrak W_0(\cO_v)\quad(v\notin S\cup\Sigma_j(P,F_0)).
}
More precisely, fix any integer $b\ge1$. At each $v\notin S$
put $B_v=\{\ell\in P:v\in\Sigma_{j,\ell}(F_0)\}$. We can
choose $a$ so that over a totally ramified extension $K_v/k_v$
of degree $h_{B_v}b_{B_v}$ we have
\eqn{
 a_v\in\mathfrak W_0(\cO_{K_v})\,T_0(K_v)^b .
}
If $B_v=\varnothing$ we require $a_v$ itself to be integral.
}
\pf{
Take $\mathcal P\to\mathcal M$, $U\subseteq Z$ and
$Y\to Z$ as in Theorem~\ref{th:root-model}, with
$\dim U\ge2$. The stabilizers on $\mathcal P$ are subgroups
of those on $\mathcal M$, so we have $g_h:\mathcal R_h\to
\mathcal P$. The very free curve in $\bar U$ gives geometric
rational connectedness of $Y$. On $\mathcal P$ take the
product $\mathcal W$ of the pullback of $W_0$ and the frame
bundle of $\cO(1)$. By the projective bundle formula its type is the isomorphism
\eqn{
 \widehat{T_0\times\Gm}=\widehat T_0\oplus\Z
                   \xra{\sim}\Pic\ol{\mathcal P}.
}
Thus $\mathcal W$ is a universal torsor under $T=T_0\times\Gm$. Its
restriction $W\to U$ is still universal by purity. By
Proposition~\ref{pr:big-bundle}, $\bar U$ is simply connected
with trivial Brauer group, and its units are constant by
normality and properness of $\ol{\mathcal P}$. Thus $\bar W$
satisfies~\eqref{eq:trivial-Y} by Lemma~\ref{lem:pic-atlas}.
Lift $w_0$ to $w\in W(\Ak)$ by Lemma~\ref{lem:integral-lines},
taking integral frames at almost all places.

We use the ray class argument of Lemma~\ref{lem:norm-frames}.
Here the integral point of the base will lie on $\mathcal P$,
possibly outside $U$ on the special fibre. Choose a finite
Galois extension $E/k$ splitting $T$. Take $S_0\supseteq S$
so that outside $S_0$ the maps and torsors extend to models,
the torus is split by the unramified extension given by $E/k$
and $w$ is integral on $W$. At $S_0$
choose neighbourhoods of $w_v$ mapping into the prescribed
conditions, including integrality on $W_0$ at the added
places. Denote these neighbourhoods by $N_v$. For each finite
$v\in S_0$ choose a neighbourhood $N'_v$ of $w_v$
and an open subgroup $J_v\subset T(k_v)$ such that
\eqn{
                         N'_v J_v\subseteq N_v.
} Take the modulus $\mathfrak m$ of $E$ and a
finite Galois extension $L/k$ containing the corresponding
ray class field as in Lemma~\ref{lem:norm-frames}.

We claim that there is a finite Galois extension $L'/k$
containing $L$ and the fields $F_\ell=F_0k_{\ell,j}$ such that
for $g'\in\Gal(L'/k)$ we have
\eqn{
 g'|_{F_\ell}\notin D_\ell(F_\ell)\quad\Longrightarrow\quad
 \ord_\ell(\ord(g'))\ge\ord_\ell(h[L:k]).
}
Indeed let $\sigma\in\Gamma_k$ have image outside
$D_\ell(F_\ell)$. The pro-$\ell$ component of $\sigma$ in
the procyclic group it generates is nontrivial. If it has
finite order, it is a complex conjugation by the
Artin--Schreier theorem. Its centralizer in $\Gamma_k$ is
the group it generates. In fact an element centralizing it
preserves its real closed fixed field and hence its ordering.
It fixes this field pointwise by density of $\Q$ in the
corresponding real embedding. Thus $\sigma$ itself would be
this conjugation, a contradiction. The pro-$\ell$ component
therefore has infinite order. Some finite quotient of
$\Gamma_k$ gives the required divisibility for $\sigma$.
This condition is open and persists in every finer quotient.
By compactness of the inverse image of the complement of
$D_\ell(F_\ell)$ finitely many such quotients suffice. Taking
the compositum for all $\ell\in P$ proves the claim.

We apply Lemma~\ref{lem:section-norms} to two families of
pairs of very ample line bundles. First, on $Y$ take
$A,A(D_i)$ for the prime components $D_i$ of $Y\setminus U$.
Use the same character for the two restrictions to $U$,
identifying them by $1_{D_i}$, and take $L'/k$.
Second, for every cyclic subgroup $C\subseteq\Gal(L/k)$
put $F=L^C$ and take a basis $(\chi)$ of $(\widehat T)^C$.
The line bundle $\mathcal L_\chi$ on $\mathcal P_F$ associated
to $\mathcal W$ has
\eqn{
         \mathcal L_\chi^{\otimes h}\simeq p^*N_\chi,\qquad
           p:\mathcal P_F\to Z_F,\qquad N_\chi\in\Pic Z_F .
}
Indeed the stabilizers act trivially on this power, so a
local generator in the quotient chart of
Theorem~\ref{th:scheme-reduction} can be averaged to an
invariant generator near the fixed point. The invariant
generators give descent to the coarse space.
For $\pi:Y_F\to Z_F$ take $A,A\otimes\pi^*N_\chi$ and use
$L'/F$. Here $A$ in each pair is sufficiently ample. Its
restriction to $U_F$ is associated to a character over $F$
by universality and injectivity of $\Pic U_F\to\Pic\bar U$,
since the geometric units are constant. The same applies
over $k$ in the first family. For the second bundle of each
pair use the induced identification, so the difference of
the characters in the second family is $h\chi$.

Take $S_1\supseteq S_0$ as in Lemma~\ref{lem:section-norms},
large enough for all these identifications and the root
diagram to extend and for $L'/k$ to be unramified outside
$S_1$. Approximate $w$ at $S_1$ by $z\in W(k)$ satisfying
\eqref{eq:frame-norm}, using the smaller neighbourhoods
at $S_0$ and imposing integrality on $W$ at $S_1\setminus S_0$.
Let $y\in U(k)$ be its image.

Take $v\notin S_1$ and a Frobenius $g'$ in $\Gal(L'/k)$
above $v$. Let $g$ be its image in $\Gal(L/k)$ and $d$ the
order of $g$. Put $r=h_{B_v}$. Then
\eqn{
                       (h/r)d\mid\ord(g').
}
Indeed $d\mid\ord(g')$, and for $\ell\mid h/r$ the claim
gives $\ord_\ell(\ord(g'))\ge\ord_\ell(h)+\ord_\ell(d)$.
In the first family the difference of the frame orders is
$\ord_v y^*D_i$, hence divisible by $h/r$. Over a totally
ramified extension $K'_v/k_v$ of degree $r$ all these orders
of contact are divisible by $h$. Thus $y$ extends to an
integral object of $\mathcal P$ over $\cO_{K'_v}$ by
Lemma~\ref{lem:root-contact} and $g_h$. Lift it to an
integral object $z_v^0$ of $\mathcal W$ by Lang's theorem
and Hensel's lemma. Over $K'_v$ write $z=z_v^0t_v$ in the
fibre over $y$ and put
\eqn{
 \nu_v=\ord_{K'_v}(t_v)\in T_*^{\langle g\rangle}.
}
Here the valuation is normalized on $K'_v$. The torus is
unramified and the residue field has not changed. We may
take $\nu_v=0$ whenever $z$ is integral on $W$, in particular
for almost all $v$.

For $C=\langle g\rangle$ the induced place $u$ of $F$ has
degree one over $v$ and residue degree $\ord(g')$ in $L'$.
For $\chi\in(\widehat T)^C$ let $\delta_\chi$ be the
difference of the two frame orders at $u$ in the second
family, extended additively from a basis. After base change
to $\cO_{K'_v}$ the two integral objects of $Y$ and
$\mathcal P$ have the same image on $Z$ by the root diagram.
Thus the lattice of $\pi^*N_\chi$ is that of
$\mathcal L_\chi^{\otimes h}$ given by $z_v^0$.
The quotient of the frames differs from this last frame by
$\chi(t_v)^h$. Consequently
\eqn{
 h\langle\chi,\nu_v\rangle=r\delta_\chi
            \in r\ord(g')\Z\subseteq hd\Z.
}
As in Lemma~\ref{lem:norm-frames} we obtain
$\nu_v=\sum_{i=0}^{d-1}g^i\lambda_v$ for some $\lambda_v\in T_*$.
By the ray class calculation there, each nonzero $\nu_v$
is the valuation at $v$ of an element $s_v\in T(k)$
integral at all other finite places outside $S_0$, belonging
to $J_u$ at the finite $u\in S_0$ and to $T_\infty^+$ at
infinity.

Since $(r,b/b_{B_v})=1$, choose $n_v$ with
$rn_v\equiv1\bmod (b/b_{B_v})$, taking
$n_v=1$ if $B_v=\varnothing$. Divide $z$ by the product
of the $s_v^{n_v}$. The valuation relative to $z_v^0$
over $K'_v$ is now $(1-rn_v)\nu_v$. It is zero if
$B_v=\varnothing$. Over a further totally ramified extension
$K_v/K'_v$ of degree $b_{B_v}$ this valuation becomes
\eqn{
       b_{B_v}(1-rn_v)\nu_v\in bT_*^{\langle g\rangle}.
}
Divide this cocharacter by $b$ and evaluate at a uniformizer
of $K_v$. This gives an element of $T(K_v)$ whose $b$th
power has the required valuation. After division by that
power the point is integral. The global correction preserves
integrality at $S_1\setminus S_0$ and the prescribed finite
conditions at $S_0$. At the added places we may extend
scalars to the indicated degree without any correction.
Undo the change at infinity by $T_\infty^+$ and project to $W_0$.
}

\thm{[Integrality outside a set of density zero, cf.~Theorem~\ref{th:classical-projections}{\rm(v)}]\label{th:sparse-ct}
Assume {\rm(i)} of Theorem~\ref{th:norm-ct}. Let $\X$ be
as in Conjecture~\ref{conj:stackct}. Let $\mathcal B_0$ be
the rigidification of its geometric universal cover
$\widetilde\X$ by the closure of the generic inertia. Put
\eqn{
 h=\mathop{\rm lcm}_{b\in\mathcal B_0(\kb)}
                       \exp\Aut(b),\qquad
 P=\{\ell\text{ prime}:\ell\mid h\}.
}
Let $x\in\X(\Ak)^{\EB}$ and take a basic neighbourhood of $x$
\eqn{
       \prod_{v\in S}\Omega_v\times
                  \prod_{v\notin S}\mathfrak X(\cO_v).
}
For every $j\ge1$ and finite Galois extension $F_0/k$
there is $a\in\X(k)$ such that
\eq{\label{eq:sparse-ct}
 a_v\in\Omega_v\quad(v\in S),\qquad
 a_v\in\mathfrak X(\cO_v)\quad(v\notin S\cup\Sigma_j(P,F_0)).
}
More precisely, for $v\notin S$ we may require $a_v$ to
become integral over a totally ramified extension of $k_v$
whose degree has all its prime divisors in
\eqn{
                B_v=\{\ell\in P:v\in\Sigma_{j,\ell}(F_0)\}.
}
In particular, for a proper tame model and $e_v$ as in
Proposition~\ref{pr:tensor-ramification},
\eqn{
                \ell\mid e_v(a)\quad\Longrightarrow\quad
                \ell\in P,\quad v\in\Sigma_{j,\ell}(F_0).
}

Given $j_0\ge1$, we may replace the $\Sigma_{j,\ell}(F_0)$
by fixed sets $\Sigma_\ell\subseteq\Sigma_{j_0,\ell}(F_0)$
independent of $x$ and the neighbourhood. We may take
$\Sigma=\bigcup_{\ell\in P}\Sigma_\ell$ of natural density
zero and disjoint from any prescribed finite set, with
$\Sigma_\ell\setminus\Sigma_{j,\ell}(F)$ finite for every
$j\ge1$ and every finite Galois extension $F/k$.

The same assertions with the same $P$ and $\Sigma_\ell$ hold
after any finite succession of geometrically connected
finite \'etale covers and finite gerbes. On any such stack
the approximation~\eqref{eq:sparse-ct} holds also for a
torsor $V$ under a $k$-torus $T$, with $\Sigma_j(P,F_0)$
or $\Sigma$, using $x\in V(\Ak)^{\EB}$ and $a\in V(k)T_\infty^+$.
For fixed $k$ and $P$ we may take the $\Sigma_\ell$
simultaneously for all $\X$ with this set of primes.

Suppose now that
\eqn{
       \gcd\bigl(h,|\pi_1^{\et}(\bar\X)|\cdot
                          \exp\Br\widetilde\X\bigr)=1 .
}
If $2\in P$, assume also that for each $k$-form
$\mathcal Y\to\X$ of the geometric universal cover with
$\mathcal Y(k)\ne\varnothing$ the map
\eqn{
 H^1(k,\Pic\ol{\mathcal Y})\longrightarrow
            H^1(\langle c\rangle,\Pic\ol{\mathcal Y})
}
is zero for each complex conjugation $c$ at a real place.
On the set $\X(\Ak)$ take the usual local conditions at $S$
and impose outside $S$ the condition
\eqn{
     \ell\mid e_v(y_v)\quad\Longrightarrow\quad
                       \ell\in P,\quad v\in\Sigma_\ell
}
on the local components $y_v$, using a proper tame model.
For the closure in this topology we have
\eqn{
       \ol{\X(k)}^{\,(\Sigma_\ell)}=\X(\Ak)^{\EB}.
}
If $\pi_1^{\et}(\bar\X)=1$, this is also $\X(\Ak)^{\Br}$.
}

\pf{
In the geometric quotient charts $[V/H]$ used in the proof
of Theorem~\ref{th:scheme-reduction}, with $V$ integral,
the closure of the generic inertia is given by the kernel
of the action of $H$ on $V$. Thus it is a finite \'etale
normal subgroup of inertia. Rigidification by this subgroup
is a finite gerbe \cite[Theorem~A.1]{aov08}, locally given by
replacing $H$ by its image in $\Aut(V)$. The resulting stack
is smooth and proper as in the construction before
Proposition~\ref{pr:rc-curves}. In particular $h$ is finite.

Passing to a geometrically connected finite \'etale cover
does not change the geometric universal cover. For a finite
gerbe $\mathcal G\to\X$, the map
$\widetilde{\mathcal G}\to\widetilde\X$ is a finite gerbe
by the proof of Theorem~\ref{th:intrinsic-gerbes}.
Its composite with $\widetilde\X\to\mathcal B_0$ is again a finite
gerbe. The relative inertia of this composite is finite
\'etale and agrees generically with the full inertia, so
it equals the closure of the generic inertia. This proves
that $\mathcal B_0$ is unchanged. Geometric rational
connectedness is preserved by Lemma~\ref{lem:rc-steps}.
It therefore suffices first to prove~\eqref{eq:sparse-ct}
for $\X$ itself.

By Theorem~\ref{th:universal} lift $x$ to the \'etale
Brauer--Manin set of a form $\mathcal Y$ of $\widetilde\X$.
Rigidify $\mathcal Y$ as above to obtain a finite gerbe
$\mathcal Y\to\mathcal B$ with $\ol{\mathcal B}\simeq
\mathcal B_0$. Its base is geometrically rationally connected
by dominance and geometrically simply connected since a
connected finite \'etale cover remains connected on pullback.
By \cite[Proposition~6.5]{bls16} take blowups of $\mathcal B$
in smooth centres giving projective coarse space. They
pull back to blowups on $\mathcal Y$, so we retain the lift
and the geometric properties by Lemma~\ref{lem:blowup}.
Keep the same notation. The stabilizers on $\mathcal B$
still have exponents dividing $h$ by representability.

Choose $m$ divisible by $\exp\Br\ol{\mathcal B}$, finite by
Lemma~\ref{lem:rc-fin}, and by the exponent of the geometric
group of the gerbe. By
Theorem~\ref{th:intrinsic-gerbes} the given ad\`ele lifts
to the \'etale Brauer--Manin set of a universal $m$-gerbe
$\mathcal R\to\mathcal B$ mapping to $\mathcal Y$.
Its band is denoted by $C$. We have
\eqn{
     \pi_1^{\et}(\ol{\mathcal R})=1,\qquad
                        \Br\ol{\mathcal R}=0
}
by Proposition~\ref{pr:universal-m}.

We apply the projective bundle construction in the proof of
Theorem~\ref{th:norm-ct} with base $\mathcal B$. Since
$\mathcal R$ has the same coarse space as $\mathcal B$, it
admits a faithful vector bundle \cite[Theorem~1.9]{oo25faithful}.
Over a finite Galois extension splitting $C$ and $\widehat C$,
take its weight summands of positive rank for the relative
inertia. Their projective bundles
descend to $\mathcal B$ over this extension, since $C$ acts
by scalars. Let $\mathcal M$ be the product over $\mathcal B$
of their restrictions of scalars and put
\eqn{
              \mathcal R'=\mathcal R\times_{\mathcal B}\mathcal M .
}
The morphism $\mathcal M\to\mathcal B$ is representable,
smooth with geometrically integral fibres and projective
by the relative anticanonical bundle. Thus
$\mathcal M$ has projective coarse space by
\cite[Lemma~2.8]{bls16} and its stabilizers have exponents
dividing $h$. Geometrically $\mathcal R'\to\mathcal R$ is a
product of projective bundles. Hence $\ol{\mathcal R'}$ is
simply connected with trivial Brauer group, and geometrically
rationally connected by Lemma~\ref{lem:rc-steps}. As in
Theorem~\ref{th:norm-ct}, the norms of the tautological
classes give surjectivity of $\Br\mathcal R\to\Br\mathcal R'$.
The fibres over objects are products of restrictions of
scalars of projective spaces, so the ad\`ele lifts to
$\mathcal R'(\Ak)^{\EB}$.

As for $\mathcal B$, geometric simple connectedness and
rational connectedness descend to $\mathcal M$. The
tautological bundles on $\ol{\mathcal R'}$ have weights
generating $\widehat C$, whence the weight sequence gives
$\Br\ol{\mathcal M}=0$. By the proof of
Theorem~\ref{th:fixed-torsor}, the ad\`ele lifts further to
a universal $Q$-torsor $W_0\to\mathcal R'$. Indeed the
geometric Picard group is a lattice and the geometric units
are constant, so we may apply Proposition~\ref{pr:geometric-torsor}
and Theorem~\ref{th:gerbe-descent} to the frames of a
geometric Picard basis. The weight sequence gives
\eqn{
          1\longrightarrow C\longrightarrow Q
              \longrightarrow T_0\longrightarrow1,\qquad
                   \widehat T_0=\Pic\ol{\mathcal M}.
}
Thus $W_0\to\mathcal M$ is a universal $T_0$-torsor,
as one sees by trivializing the gerbe. Since
$Q_\infty^+\to T_{0,\infty}^+$ is surjective, translation
by $T_{0,\infty}^+$ does not change the image in $\mathcal R'$.
Enlarge $S$ so that the maps extend to the models and
the lift is integral outside the enlarged set. Apply
Lemma~\ref{lem:sparse-frames} with $b=\exp C(\kb)$ to
neighbourhoods of the lift mapping into the original
conditions at $S$ and into $\mathfrak X(\cO_v)$ at the added
places. Write $q:Q\to T_0$ for the quotient. Since $[b]$
on $Q$ kills $C$, it induces $s:T_0\to Q$ with
$qs=[b]$. For $t\in T_0(K_v)$ the translation by $t^b$
on $W_0$ is therefore translation by $s(t)$ for the
$Q$-torsor $W_0\to\mathcal R'$. It does not change the
image in $\mathcal R'(K_v)$. By the lemma this image is
integral over $\cO_{K_v}$, and $[K_v:k_v]=h_{B_v}b_{B_v}$.
Projecting to $\X$ gives the assertion, including
\eqref{eq:sparse-ct} since $K_v=k_v$ when $B_v=\varnothing$.

Let $V$ be a $T$-torsor. As in the proof of
Proposition~\ref{pr:root-intersection}, for $x\in V(\Ak)^{\EB}$
in a basic open $\Omega$ choose a basic open $\Omega'$ and a
compact open subgroup $K_T$ at the finite places such that
\eqn{
                 x\in\Omega',\qquad \Omega'K_T\subseteq\Omega .
} Take $m$ as in
\eqref{eq:torus-power}, $e$ the degree of a splitting field
of $T$ and $d=me$. Apply the assertion just proved to
$q_d(x)$ on the finite gerbe $\mathcal Q_d=[V/T]$ for the
action by $d$th powers. Enlarge $S$ so that the root torsors
extend and the conditions in $\Omega'$ are integral outside
$S$. Obtain $b\in\mathcal Q_d(k)$ in the open images
$q_d(\Omega'_v)$ at $S$, integral outside $S\cup\Sigma_j(P,F_0)$.
Its image on $\mathcal Q_m$ lifts to $u\in V(k)$ since
the transition acts by $e$ on $H^1(k,T)$ and $eH^1(k,T)=0$.
Choose $x'\in V(\Ak)$ as follows. For $v\in S$ lift
$b_v$ to $x'_v\in\Omega'_v$. For $v\notin S\cup\Sigma_j(P,F_0)$
take integral lifts by Lang's theorem. At the remaining
places put $x'_v=u_v$. Thus
\eqn{
            q_m(u)=q_m(x'),\qquad
            u=x't^m\quad\text{for some }t\in T(\Ak),
}
where we use finiteness of the diagonal of $\mathcal Q_m$
for the second equality. By~\eqref{eq:torus-power} a
translate of $u$ by $T(k)T_\infty^+$ lies in $x'K_T$.
Write this translate as $x'c$ with $c\in K_T$. Replacing
$x'_v$ by $x_v$ at $\Sigma_j(P,F_0)\setminus S$ gives a point
$x''\in\Omega'$. Thus $x''c\in\Omega$, and $x'c$ meets all
the required conditions since its components at the remaining
places agree with those of $x''c$.

Finally fix $k$ and $P$. There are only countably many
stacks and torsors under consideration up to isomorphism,
by finite presentation over the countable field $k$,
using \'etale presentations for the stacks. For each choose
a model outside a finite set $S_0$ containing the infinite
places and the places to be avoided. For each finite
$S\supseteq S_0$ take boxes with local conditions from
countable bases at $S$ and integrality elsewhere, retaining
those meeting the \'etale Brauer--Manin set. We keep $S$
as part of the data. Such boxes suffice by the comparison
of models in Section~\ref{sec:reduction}. The
local spaces are second countable, as follows from the open
charts of Lemma~\ref{lem:finite-closed} obtained by restriction
of scalars from a fixed atlas over finite Galois extensions
of $k_v$, of which there are countably many.
Number all these boxes starting at $j_0$. Take an increasing
sequence of finite Galois extensions $F_j/k$ containing $F_0$
with union $\kb$. For the $j$th box apply the assertion
with $B_v$ above, or~\eqref{eq:sparse-ct} for a torus
torsor, with $F_j$ in place of $F_0$. Include in $S$ the
places ramified in $F_j$ and all the preceding sets $A_i$,
imposing integrality at the added places. This is possible
since the box meets the prescribed obstruction set.
Let $A_j$ be the finite set of nonintegral places of the
resulting point outside the original $S$. Put
\eqn{
 \Sigma_\ell=\bigcup_{j\ge j_0}
                \bigl(A_j\cap\Sigma_{j,\ell}(F_j)\bigr).
}
At $v\in A_j$ every prime allowed in the ramification degree
at step $j$ is still allowed. The $A_j$ are pairwise disjoint.
Since restriction maps $D_\ell$ into the corresponding
subset for any Galois subextension, we have
\eqn{
 \Sigma_\ell\subseteq
 \Bigl(\bigcup_{j_0\le j<r}A_j\Bigr)\cup\Sigma_{r,\ell}(F_r)
                              \qquad(r\ge j_0).
}
For $r=j_0$ this gives the desired containment. Taking
$r\ge j$ with $F_r\supseteq F$ gives the finiteness assertion.
By Chebotarev
the upper natural density is at most $\sum_{\ell\in P}\ell^{-r}$
for every $r\ge j_0$, as required.
Conversely, assertion {\rm(v)} of Theorem~\ref{th:classical-projections}
applied to a smooth projective geometrically rationally connected
variety gives {\rm(i)}, since on a proper model all the local
points are integral.

It remains to compute the closure under the last hypotheses.
Outside finitely many places choose a proper tame model with
a common multiple $N$ of the orders of its geometric
stabilizers, which exists by finiteness of the inertia.
At each such $v$ put
\eqn{
             B_v=\{\ell\in P:v\in\Sigma_\ell\}.
}
By \cite[Theorem~3.1, Definition~3.4 and Lemma~3.5]{bv24},
$e_v(y_v)$ divides $N$ and $y_v$ becomes integral over an
extension of ramification index $e$ if and only if
$e_v(y_v)\mid e$. Thus the local condition is integrality
over $k_v(\varpi_v^{1/N_{B_v}})$ for a uniformizer $\varpi_v$.
It is open by continuity of extension of scalars on smooth
charts and openness of the integral locus. These conditions
therefore give a basis as in Section~\ref{sec:reduction}.
When all the geometric stabilizers are $\ell$-groups for one
prime $\ell$, we may take $N$ a power of $\ell$ after
discarding finitely many places, by constructibility. Then
there is no condition at the places of $\Sigma_\ell$.

The approximation just proved gives the inclusion from
right to left, since an ad\`ele is integral almost everywhere
and we may enlarge $S$. For the converse we may assume
$\X(k)\ne\varnothing$.

Suppose first $\pi_1^{\et}(\bar\X)=1$, so that the two
obstruction sets agree. Take $\alpha\in\Br\X$ and put
$m=\exp\Br\bar\X$. By Lemma~\ref{lem:rc-fin} and Kummer,
$m$ is finite and $\Pic\bar\X$ is a lattice. Take a finite
Galois extension $F/k$ splitting this lattice. Since a lattice has no nonzero finite subgroup, the
Hochschild--Serre image of $m\alpha$ belongs to
\eqn{
 \im\bigl(H^1(\Gal(F/k),\Pic\bar\X)
                 \xrightarrow{\rm inf} H^1(k,\Pic\bar\X)\bigr).
} Outside a finite set, for every $\ell\in B_v$
the decomposition group in $F$ is cyclic of order prime to
$\ell$ or, for $\ell=2$, generated by the image of a real
conjugation. Indeed $\Sigma_\ell\setminus\Sigma_{1,\ell}(F)$
is finite and $P$ is finite. In the first case the restriction
to this group has order prime to $\ell$. In the second it
vanishes by hypothesis and injectivity of inflation. Thus
the order of $m\alpha$ modulo constants over $k_v$ is prime
to $N_{B_v}$. The same holds for $\alpha$ since $(m,h)=1$.

Fix an ad\`ele $x$. Outside a finite set $x_v$ is integral
and $\alpha$ extends to the model. For any $y_v$ satisfying
the indicated condition, $\alpha(y_v)-\alpha(x_v)$ vanishes
over $k_v(\varpi_v^{1/N_{B_v}})$. By corestriction it is
killed by $N_{B_v}$, hence is zero. The sum of the local
invariants is therefore continuous at $x$ in this topology.
Reciprocity proves the other inclusion in this case.

In general take a $k$-form $f:\mathcal Y\to\X$ of the
geometric universal cover by Theorem~\ref{th:universal}.
It is a torsor under a finite \'etale group $H$ of order
$|\pi_1^{\et}(\bar\X)|$. Fix an ad\`ele in the closure
of $\X(k)$ and a basic neighbourhood of it as above, with
$S$ large enough that $f$ extends as a torsor under a
finite \'etale group outside $S$.

For any $a\in\X(k)$ in
this neighbourhood the class $a^*f$ is unramified outside
$S$. Indeed at $v\notin S$ its restriction to inertia is
a homomorphism to $H(\kb)$, trivial on the inertia of
$k_v(\varpi_v^{1/N_{B_v}})$ since $a_v$ becomes integral
there. This subgroup has index $N_{B_v}$ prime to $|H|$.
Thus only finitely many twists of $f$ are needed to lift
all these $a$, as in Section~\ref{sec:twists}. Keep only
the twists with a rational lift.

Each such twist induces a closed map for the indicated
topologies. Indeed outside a fixed finite set the inverse
image of the local condition on $\X$ is the same condition
on the twist, by properness of the finite representable map
over the valuation ring of the extension. On the full products
of the permitted local sets the map is closed with compact
fibres by the argument of Lemma~\ref{lem:finite-closed}.
Restrict to the adelic subspace of the target. Its entire
inverse image is adelic, by the same properness over $\cO_v$
wherever the object downstairs is integral. These subspaces
are open in the indicated topologies and carry the subspace
topology from the products. This proves closedness.

Our ad\`ele therefore lifts to the closure of the rational
objects on one of these twists. The set $P$ is unchanged
and the geometric Brauer group there is $\Br\widetilde\X$.
The simply connected case puts the lift in the Brauer--Manin
set of the twist. Apply~\eqref{eq:univ-bm}.
}

If $P=\varnothing$, then $\Sigma=\varnothing$. In general
the norm equations impose no restriction on the orders of
contact at places split completely in the field $L'$ of
Lemma~\ref{lem:sparse-frames}. For a fixed $\ell$ no finite
place splits completely in all the $k_{\ell,j}$. Indeed
at $v\mid\ell$ the ramification indices are unbounded. At
$v\nmid\ell$ the cyclotomic character of arithmetic Frobenius
is the norm of $v$, which has infinite order in $\Z_\ell^*$.
Its image in the torsion free quotient is therefore nonzero.
Since $P$ is finite, $\bigcap_j\Sigma_j(P)=\varnothing$.
The rational point in~\eqref{eq:sparse-ct} may depend on $j$.

\subsection{Finite covers by Fano varieties}\label{sec:fano-covers}

We first give a criterion for applying Theorem~\ref{th:norm-ct}
to stacks with nonconstant stabilizers. We use the description
of the band by one-cycles on the source of a morphism.

Let $Y$ be a smooth projective geometrically integral,
geometrically rationally connected variety over $k$. Write
$B_1(\bar Y)$ for the group of one-cycles modulo algebraic
equivalence. Recall $M_m,C_m$ of Definition~\ref{def:universal-m}.
By Tian and Xu \cite[Theorems~1.6 and~1.7]{tx26} we have
canonical isomorphisms of Galois modules
\eq{\label{eq:cycle-band}
 M_m(Y)\simeq\Hom(B_1(\bar Y)/m,\Z/m),\qquad
 C_m(Y)\simeq(B_1(\bar Y)/m)(1).
}
For $\dim Y=0$ all four groups vanish. Otherwise the first
map is evaluation, using trace in degree
two on the normalizations of curves. For $m=\ell^a$ it is
surjective by their Theorem~1.7. For $a=1$ it is injective
already on rational curves by their Theorem~1.6. A class
vanishing on rational curves therefore reduces to zero
modulo $\ell$ and comes from $H^2(\bar Y,\mu_{\ell^{a-1}})$.
The latter class also vanishes on rational curves since the
coefficient inclusion induces an injection in degree two
on $\PP^1$. Induction and primary decomposition prove the
first assertion. The group $B_1(\bar Y)/m$ is finite since
its dual is finite and characters separate points. Dualizing
gives the second assertion, and the classes of rational
curves generate $B_1(\bar Y)/m$.

Let $\X$ be as in Conjecture~\ref{conj:stackct}. Put
$\Pi=\pi_1^{\et}(\bar\X)$. We first consider the condition
on adelic points.

\lemm{\label{lem:moving-pi}
Suppose that $\X(\Ak)^{\Br}\ne\varnothing$ and that
\eqn{
              \X(\Ak)^{\Br}\subseteq
                   \rescl{\bigcup_f f(Y(\Ak))}
}
for a family of $k$-morphisms $f:Y\to\X$ from smooth
geometrically integral varieties with $\pi_1^{\et}(\bar Y)=1$.
Then $\Pi$ is abelian. If moreover $\Pic\bar\X$ is torsion
free, then $\Pi=1$.
}
\pf{
We use the notation of~\eqref{eq:CE}. By
Lemma~\ref{lem:rc-fin}, \eqref{eq:cover-fin} holds.
Each $f$ gives a section of~\eqref{eq:arith-pi}, since
$\pi_1^{\et}(Y)\simeq\Gamma_k$. Its image is closed of
finite index $|\Pi|$, hence open. The corresponding cover
of $\X$ is a form of the geometric universal cover, and
$f$ lifts to it. Thus $f(Y(\Ak))\subseteq C_{\{1\}}(\X)$.

Fix one such form $q:\mathcal W\to\X$, a torsor under a
finite \'etale group $G$ with $G(\kb)\simeq\Pi$. An adelic
point $z$ belongs to $C_{\{1\}}(\X)$ if and only if the
classes $[z_v^*\mathcal W]$ are the localizations of one
class in $H^1(k,G)$. This condition is closed. Indeed on
$K_T(\X)$ only the finitely many classes in $I_T(G)$ can
occur and the local classes are locally constant, as in
the proof of Proposition~\ref{pr:relative-open}. Hence
\eqn{
             E_\Pi(\X)=\X(\Ak)^{\Br}\subseteq C_{\{1\}}(\X).
}
Take $x\in E_\Pi(\X)$ and twist $q$ so that $x$ lifts to
$\mathcal W(\Ak)$. We keep the notation $q,G$ for the
twisted torsor and its group. Put $\Pi'=[\Pi,\Pi]$.

By Proposition~\ref{pr:relative-open} there is a basic open
neighbourhood $\Omega$ of $x$ such that
\eqn{
          \Omega\cap C_{\Pi'}(\X)\subseteq E_\Pi(\X).
}
Take $T$ large enough for the models of $q,G$ and such that
$\Omega\subseteq K_T(\X)$ imposes only integrality outside
$T$. Suppose $1\ne g\in\Pi'$. Fix a finite Galois extension
splitting $G$ and all torsors in $I_T(G)$. By Chebotarev
choose a sufficiently large $v\notin T$ split completely in
this extension. By
Lemma~\ref{lem:split-frobenius} we may replace $x_v$ by an
integral object at which the fibre of $q$ is unramified with
Frobenius $g$. The resulting point $x'$ still lifts to
$(\mathcal W/[G,G])(\Ak)$, since the new class becomes
trivial in the abelianization. Thus
\eqn{
     x'\in\Omega\cap C_{\Pi'}(\X)\subseteq
                   E_\Pi(\X)\subseteq C_{\{1\}}(\X).
}
This is impossible since all classes in $I_T(G)$ are trivial
at $v$. Hence $\Pi$ is abelian. Now use
$(\Pic\bar\X)_{\rm tors}=\Hom(\Pi,\mu_\infty)$ by Kummer.
}

We return to smooth projective geometrically integral,
geometrically rationally connected varieties $Y$.
For $f:Y\to\X$ put
\eqn{
 L_{f,m}=\{D\in\Pic\bar Y:c_1(D)\bmod m
                           \in f^*M_m(\X)\}.
}
Thus $f^*$ maps $\Pic\bar\X$ into $L_{f,m}$. The map
\eq{\label{eq:cycles-onto}
        (B_1(\bar Y)/m)(1)\longrightarrow C_m(\X)
}
dual to pullback is surjective if and only if classes
in $M_m(\X)$ are detected by the composites
$\PP^1_{\kb}\to\bar Y\to\bar\X$.

\prop{[cf.~Theorem~\ref{th:intro-moving}]\label{pr:moving-covers}
For a cofinal set of positive integers $m$ under divisibility
suppose given families of $k$-morphisms $f:Y\to\X$ as above.
The family may depend on $m$. Suppose that for each $f$
the map~\eqref{eq:cycles-onto} is surjective and that
\eq{\label{eq:cover-cohomology}
 \Br\bar\X[m]\twoheadrightarrow\Br\bar Y,\qquad
 H^1(k,\Pic\bar\X)\twoheadrightarrow H^1(k,L_{f,m})
}
by pullback. Assume that for each such $m$ we have
\eq{\label{eq:cover-boxes}
                 \ol{\bigcup_f f(Y(\Ak))}^{\,\mathrm{res}}
                              \supseteq\X(\Ak)^{\Br}.
}
Then {\rm(i)} of Theorem~\ref{th:norm-ct} implies
Conjecture~\ref{conj:stackct} for every finite gerbe over $\X$.

In particular, suppose a single family satisfies
\eqref{eq:cover-boxes}. The same conclusion holds if for
each $f$ in this family the map
$f^*:\Br\bar\X\to\Br\bar Y$ is an isomorphism and
\eqn{
 0\longrightarrow\Pic\bar\X\xrightarrow{f^*}\Pic\bar Y
             \longrightarrow P_f\longrightarrow0
}
is exact with $P_f$ a lattice satisfying $H^1(k,P_f)=0$.
This includes the case
\eq{\label{eq:cover-kummer}
 f^*:H^2(\bar\X,\mu_n)\xra{\sim}H^2(\bar Y,\mu_n)
                    \qquad(n\ge1).
}
}

\pf{
If $\X(\Ak)^{\Br}$ is empty, the assertion follows by
functoriality. Suppose it is nonempty. The geometric Picard
group of $\X$ is finitely generated and $\Br\bar\X$ is finite
by Lemma~\ref{lem:rc-fin} and the norm argument in the proof
of Lemma~\ref{lem:commutator-br}. The same holds for $Y$,
and $\Pic\bar Y$ is torsion free by Kummer since $\bar Y$
is simply connected.

In each case, for cofinally many $m$ there is an $f$ with
$f^*:M_m(\X)\to M_m(Y)$ injective. For the single family
this follows from the two Kummer sequences, since the
cokernel on Picard groups is torsion free and pullback on
Brauer groups is injective. Take such an $m$ divisible by
the exponent of $T=(\Pic\bar\X)_{\rm tors}$. The composite
\eqn{
 T\hra\Pic\bar\X/m\hra M_m(\X)
    \xrightarrow{f^*} M_m(Y)
}
is injective, the first map being injective since $mT=0$
and $\Pic\bar\X/T$ is torsion free. It is also zero, since
$f^*T\subseteq(\Pic\bar Y)_{\rm tors}=0$. Hence $T=0$.
By Lemma~\ref{lem:moving-pi} and~\eqref{eq:cover-boxes},
$\bar\X$ is simply connected.

To verify the last assertions take $m$ divisible by
$\exp\Br\bar\X$. Since $P_f$ is torsion free, Kummer gives
\eqn{
 L_{f,m}=f^*\Pic\bar\X+m\Pic\bar Y,\qquad
             L_{f,m}/f^*\Pic\bar\X\simeq mP_f.
}
This gives~\eqref{eq:cover-cohomology}. In the case
of~\eqref{eq:cover-kummer}, take inverse limits for $n=\ell^a$.
Since the geometric Brauer groups are finite, pullback on
the Picard lattices is an isomorphism after tensoring with
$\Z_\ell$ for every $\ell$, hence an isomorphism. Now use
Kummer again for the Brauer groups.

Given a finite gerbe $\mathcal G\to\X$, take one of our $m$
divisible by the exponents of $\Br\bar\X$ and $J_{\mathcal G/\X}$.
By Theorem~\ref{th:intrinsic-gerbes} it suffices to treat the
universal $m$-gerbes $q:\mathcal R\to\X$. For any $f$ in the
corresponding family consider the Cartesian square
\eqn{
 \xymatrix{
 \mathcal R_Y\ar[r]^{f'}\ar[d]_{q_Y}&\mathcal R\ar[d]^q\\
 Y\ar[r]^f&\X .
 }
}
The type of $q_Y$ on characters with values in $\mu_m$ is
the injection $M_m(\X)\hra M_m(Y)$. As in the proof of
Proposition~\ref{pr:universal-m}, this implies
\eqn{
             \pi_1^{\et}(\ol{\mathcal R_Y})=1,\qquad
             \Br\ol{\mathcal R_Y}=0.
}
Indeed the fundamental group is a quotient of the band,
and any nonzero character of this quotient would lie in
the kernel of the type. Hence the argument there with
central extensions of the band gives surjectivity of
$q_Y^*$ on geometric Brauer groups. By the weight sequence
its kernel contains $f^*(\Br\bar\X[m])$, which is the
whole group by~\eqref{eq:cover-cohomology}.

For $N\in\Pic\ol{\mathcal R_Y}$ the bundle $N^m$ has weight
zero. Write $N^m=q_Y^*D$. We claim that $N\mapsto D$ gives
an isomorphism
\eqn{
                 \Pic\ol{\mathcal R_Y}\xra{\sim}L_{f,m}.
}
It is injective by simple connectedness. The class of $D$
modulo $m$ vanishes on $\ol{\mathcal R_Y}$, so it belongs
to $f^*M_m(\X)$ by the low degree sequence for $\mu_m$
and the description of the type. Conversely any such class
vanishes there, so $q_Y^*D$ has an $m$th root by Kummer.
The same identification for $q$ gives $\Pic\ol{\mathcal R}
\simeq\Pic\bar\X$, compatibly with pullback. Now
\eqref{eq:cover-cohomology}, Hochschild--Serre and
$H^3(k,\Gm)=0$ give a surjection $\Br\mathcal R\to\Br\mathcal R_Y$.

Let $w\in\mathcal R(\Ak)^{\Br}$ and take a basic neighbourhood
of $w$. We may suppose that on its factors at $S$ the evaluations
of a finite set of representatives of $\Br\mathcal R/\Br_0\mathcal R$
are constant, and that the representatives extend to the model
outside $S$ (Lemma~\ref{lem:commutator-br}). There $q$ extends
to a gerbe with finite \'etale commutative band. Every integral
object of $\X$ lifts integrally since $H^2(\cO_v,C)=0$ for
such a band $C$. At $S$ the images of the chosen neighbourhoods
under $q$ are open by smoothness. As $q(w)\in\X(\Ak)^{\Br}$,
by~\eqref{eq:cover-boxes} there exist $f$ and $y\in Y(\Ak)$
such that $f(y)$ lifts to $w'$ in the given neighbourhood.
Consider the $2$-Cartesian diagram
\eqn{
 \xymatrix{
  \mathcal R_Y\ar[r]^-{f'}\ar[d]&\mathcal R\ar[d]^q\\
  Y\ar[r]^-f&\X .
 }
}
The pair $(w',y)$ together with the local isomorphisms
$q(w'_v)\simeq f(y_v)$ gives an ad\`ele of $\mathcal R_Y$.
Indeed the isomorphisms extend at almost all places since
the diagonal is finite.
By the choice of the neighbourhood $w'$ is orthogonal to
$\Br\mathcal R$. Since $(f')^*$ is surjective, the ad\`ele
on $\mathcal R_Y$ is orthogonal to $\Br\mathcal R_Y$.
By simple connectedness and~\eqref{eq:univ-bm} it belongs to
$\mathcal R_Y(\Ak)^{\EB}$. Apply Theorem~\ref{th:norm-ct}
to $\mathcal R_Y$ and project by $f'$.
}

\cor{[cf.~Theorem~\ref{th:intro-moving}]\label{cor:cycle-detection}
Let $\X$ be as in Conjecture~\ref{conj:stackct}. Suppose
that for cofinally many $m$ there is a morphism
$f:\bar Y\to\bar\X$ from a smooth projective rationally
connected variety over $\kb$ with~\eqref{eq:cycles-onto}
surjective. Then there are finitely
many morphisms $u_i:\PP^1_{\kb}\to\bar\X$, defined over a
common finite extension of $k$, such that
\eqn{
        H^2(\bar\X,\mu_d)\xrightarrow{(u_i^*)_i}
                               \bigoplus_i\Z/d
}
is injective for every $d\ge1$.
}
\pf{
Choose $\kb\hra\C$. Write $H_j$ for integral homology of
the analytic stack. It is finitely generated in every degree
by the spectral sequence of the nerve of a quasi-compact
separated \'etale scheme atlas, whose terms have finite CW
type. By the argument with $T$ in the proof of
Proposition~\ref{pr:moving-covers}, the injections on $M_m$
for cofinally many $m$ imply that $\Pic\bar\X$ is torsion
free. Thus $H^1(\bar\X,\Z/d)=0$ for all $d$ by Kummer, and
comparison gives $H_1=0$. Thus by the universal coefficient theorem,
\eqn{
             H^2(\bar\X,\mu_d)\simeq\Hom(H_2,\mu_d(\C)).
}
Let $B\subseteq H_2$ be generated by the fundamental classes
of the composites $\PP^1_{\kb}\to\bar Y\to\bar\X$ at all
the given levels. If $B\ne H_2$, the finitely generated group
$H_2/B$ admits a nonzero character of finite order. Take a level
$m$ divisible by this order and include the values in
$\mu_m$. This contradicts detection on those composites.
Take finitely many generators among the classes and descend
the corresponding morphisms to a finite extension.
}

For a stack $\mathcal B$ as in Conjecture~\ref{conj:stackct}
one may instead apply Proposition~\ref{pr:moving-covers} to
each $k$-form $\X\to\mathcal B$ of the geometric universal
cover for which $\X(\Ak)^{\Br}\ne\varnothing$. If its hypotheses
hold for these forms, the classical conjecture implies
Conjecture~\ref{conj:stackct} for every finite gerbe over
every geometrically connected finite \'etale cover of
$\mathcal B$. Indeed the proposition applies in particular
to all the universal $m$-gerbes on these forms. The other
forms contribute nothing by functoriality. Apply
Theorem~\ref{th:intrinsic-gerbes} with $\mathcal V=\mathcal G$.

For example, if $\Pic\bar\X=\Z[L]$ and $\Br\bar\X=0$, one
may use $Y=\PP^1$ in Proposition~\ref{pr:moving-covers}
provided~\eqref{eq:cover-boxes} holds for maps with
$(\deg f^*L,m)=1$ at each of the indicated levels. Indeed
the map on $M_m$ is multiplication by $\deg f^*L$ and
$L_{f,m}=\Z$. In this case the conclusion is unconditional
by Corollary~\ref{cor:all-curves} applied to $\mathcal R_Y$.

Let $L$ be a line bundle on a smooth proper geometrically
integral Deligne--Mumford stack $\X$. We call $L$ positive
if some positive power is pulled back from an ample line
bundle on the coarse space. Suppose every geometric stabilizer
acts faithfully on the fibre of $L$. Let $a_1,\ldots,a_N$
be positive integers, $N\ge1$, and take
\eq{\label{eq:sections-fano}
 s_i\in H^0(\X,L^{a_i}),\qquad B=V(s_1,\ldots,s_N).
}
We assume that $B$ is empty or is a smooth scheme of
codimension $N$ in $\X$.

\thm{[Finite covers by Fano varieties, cf.~Theorem~\ref{th:intro-fano-covers}]\label{th:fano-covers}
Let $\dim\X=d\ge3$. Suppose that $L$ is positive and that
\eq{\label{eq:index-fano}
        \omega_\X^{-1}\otimes L^{-\sum_{i=1}^N(a_i-1)}
                       \quad\text{is positive}.
}
With the assumptions of~\eqref{eq:sections-fano}, there are
finite flat surjections $f:Y\to\X$ from smooth projective
geometrically integral Fano varieties satisfying
\eqref{eq:cover-kummer} and
\eq{\label{eq:fano-adelic}
                  \ol{\bigcup_f f(Y(\Ak))}^{\,\mathrm{res}}
                              =\X(\Ak).
}
Moreover $\bar\X$ is simply connected and rationally connected.
Consequently the classical conjecture over $k$ implies
Conjecture~\ref{conj:stackct} for all finite gerbes over $\X$.
}

In the next two lemmas we retain the assumptions
of~\eqref{eq:sections-fano}, $d=\dim\X\ge3$ and the
positivity of $L$. We do not need~\eqref{eq:index-fano}.
For $N$ forms $F_i$ of degrees $a_i$ in $u_1,\ldots,u_N$
put
\eq{\label{eq:fano-sections}
  Y_F=\{(x,u)\in V=\operatorname{Tot}_\X(L^{\oplus N}):
                              F_i(u)=s_i(x),\ 1\le i\le N\}.
}
Here $u_j\in L_x$. We use the affine space $A$ of tuples $F$
with the action of $\Gm$ of weight $a_i$ on the coefficients
of $F_i$. Denote the projection by $f_F:Y_F\to\X$.
The finite covers in the theorem are obtained when the
$F_i$ have no common projective zero and $Y_F$ is smooth
of dimension $d$. We shall need the fibres at other parameters
over the residue fields as well.

\lemm{\label{lem:fano-parameter}
There are invariant dense opens $A^0\subset A'\subset A$ with
$\codim_A(A\setminus A')\ge2$ such that
\enmt{[(i)]
\item for $F\in A^0$, $Y_F$ is smooth and $f_F$ is finite
flat and surjective,
\item over $A'$ the open of~\eqref{eq:fano-sections} where
the relative Jacobian has rank $N$ is smooth with nonempty
geometrically integral fibres.
}
}

\pf{
Put $R=\bigoplus_{b\ge0}H^0(\X,L^b)$ and
$C=\Spec R$. We have
\eqn{
 C\setminus\{0\}=(L^\vee)^\times,\qquad
 \X=[(C\setminus\{0\})/\Gm].
}
Indeed, write $L^b=q^*H$ with $H$ very ample on the coarse
space and $q$ the coarse map. The ring $R$ is finite over
its $b$th Veronese subring, by coherence of $q_*L^j$,
$0\le j<b$. The frame bundle on the right in the first
equality is an algebraic space by faithfulness. Its map to
$(H^\vee)^\times$ given by the $b$th power is proper and
quasi-finite, hence finite. Indeed it factors through the
pullback to $\X$ of $(H^\vee)^\times$ by a finite \'etale
map, and the second map is a base change of $q$, which is
proper with one geometric isomorphism class in each fibre.
Over the principal open of a
section $t$ of $H$ its ring is $R_t$, by taking sections
of all powers of $L$ on the open and clearing powers of $t$.
These opens cover the punctured cone.

Let
\eqn{
 J=\operatorname{Proj}R[u_1,\ldots,u_N],\qquad \deg u_j=1.
}
The open off $\PP^{N-1}=\{R_{>0}=0\}$ in $J$ is the coarse
space of $V$, by the preceding description. Where $u\ne0$
the stabilizer is trivial, and where $u=0$ the equations
in~\eqref{eq:fano-sections} give $B$, which also has trivial
stabilizers. Let $Z_F$ be the $\operatorname{Proj}$ of
$R[u_1,\ldots,u_N]/(s_i-F_i)_{1\le i\le N}$. Off the omitted
$\PP^{N-1}$ the zero locus lies entirely in the free open.
There the quotient map is a $\Gm$-torsor and the homogeneous
equations descend in local frames of $L$. Thus $Y_F$ is an
open subscheme of $Z_F$ whose complement is the common zero
scheme of the $F_i$ in
$\PP^{N-1}$. At $u=0$ the equations have independent
differentials by the hypothesis on $B$.

We work over $\kb$. On $C\setminus\{0\}$ consider
$s=(s_i):C\setminus\{0\}\to\A^N$ and write $C_e$ for the
locus where $ds$ has rank $e$. For $e<N$ we have
\eqn{
                         \dim C_e\le e .
}
Indeed the closure in $C$ of the locus of rank less than
$N$ meets $s^{-1}(0)$ only possibly at the vertex. On this
closed cone $s$ is finite by graded Nakayama, since the
$s_i$ have positive degrees. On the smooth locus of each
irreducible component of $C_e$ the differential of the
restriction has generic rank equal to its dimension, in
characteristic zero.

Fix $[u]\in\PP^{N-1}$, say $u_1=1$. On this chart use
$w\in C\setminus\{0\}$ and $u_2,\ldots,u_N$ as variables.
For fixed $w\in C_e$, prescribing $F(u)=s(w)$ imposes $N$
independent conditions on $F$. The first derivatives in the
remaining $N-1$ directions at $u$ are still arbitrary.
For $e<N$ failure of the Jacobian to have rank $N$ imposes
$e$ further conditions, since modulo $\im ds_w$ the
$(N-e)\times(N-1)$ matrix must fail to be surjective.
For $e=N$ there is no failure. Thus the incidence of rank
less than $N$ has dimension at most
\eqn{
               (N-1)+e+\dim A-N-e=\dim A-1.
}
The incidence $F(u)=0$ on the omitted $\PP^{N-1}$ has the
same bound. Their union is closed in the projective family
$Z_F$ if we include the whole omitted locus. Take $A^0$
where the union is empty and $A'$ where it is at most
zero-dimensional. The dimension bounds give the required
codimensions. Both opens are invariant, by scaling the cone
coordinate $w$. On $A^0$ the polynomial map
$F:\A^N\to\A^N$ is finite surjective and flat, by homogeneity
and flatness of finite surjections between smooth varieties
of the same dimension. After trivializing $L$, $f_F$ is its
base change.

For $F\in A'$ every component of $Z_F$ has dimension at least
$d$, since after taking powers of the equations its support
is locally cut out by $N$ functions. Off the
finite set above it is smooth of dimension $d$. A general
hyperplane section of $Z_F$ in a sufficiently ample embedding
misses this set and meets every component. It is connected.
Indeed we may take powers of all the equations of the same
sufficiently divisible degree and use the corresponding
Veronese embedding of $J$. Since $\dim J=d+N>N+1$, every intersection of $J$ with
$N+1$ hyperplanes is connected. Indeed, let $\Lambda$ be the
affine space of tuples of $N+1$ linear forms. Consider
\eqn{
 \xymatrix{
 &\{(z,(\ell_i))\in J\times\Lambda:\ell_i(z)=0\ (1\le i\le N+1)\}
          \ar[dl]\ar[dr]&\\
 J&&\Lambda .
 }
}
The first projection is a vector bundle and the second is
proper. Its generic fibre is geometrically
integral by successive applications of Bertini's theorem.
The assertion follows by Stein factorization and normality
of the parameter space. The hyperplane section cannot meet
two distinct components of $Z_F$, since it lies in the smooth
locus. This proves (ii), and also gives geometric integrality
in (i).
}

\lemm{\label{lem:fano-cohomology}
For $F\in A^0$ and a finite locally constant sheaf $M$ of
abelian groups on $\bar\X$ the restriction
\eqn{
             H^i(\bar\X,M)\longrightarrow H^i(\bar Y_F,f_F^*M)
}
is an isomorphism for $i\le2$ and an injection for $i=3$.
}

\pf{
Work over $\kb$. Write $V^0$ for the open of $V$ with trivial
stabilizers. Its complement lies in the zero section and has
codimension at least two. Indeed for $N=1$ the section $s_1$
has a zero by positivity. Since $B$ is a scheme the generic
stabilizer of $\X$ is then trivial. Stratifying the complement
by smooth substacks, purity gives $H^i_{V\setminus V^0}(V,M)=0$
for $i<4$, where we use the pullback of $M$ to $V$. Thus
homotopy invariance gives the assertion with $V^0$ in place
of $Y_F$.

We have an open immersion $j$ and a closed immersion
\eqn{
                    V^0\xra{j}J,\qquad Y_F\hra J,
                   \qquad Y_F\subset V^0 .
}
Put $D=d+N$, write $M$ also for its pullback to $V^0$ and
put $K=Rj_*M$. It suffices to show that
\eq{\label{eq:fano-vanishing}
                 H_c^i(J\setminus Y_F,K)=0\quad(i\le d),
}
by localization on the proper scheme $J$. We may take $M$
to be a local system of $\F_\ell$-vector spaces, by a filtration.
By Verdier duality the dual of $K$ is
$j_!(M^\vee(D))[2D]$. Thus for each affine open $W$ of $J$
we have
\eqn{
 H_c^i(W,K)^\vee=H^{2D-i}(W,j_!(M^\vee(D)))=0\qquad(i<D)
}
by affine vanishing \cite[0F0V]{sp}. The $N$ standard opens
$D_+(s_i-F_i)$ cover $J\setminus Y_F$ and their intersections
are affine. Mayer--Vietoris for cohomology with compact
supports gives vanishing below $D-(N-1)=d+1$.
}

\pf{[Proof of Theorem~\ref{th:fano-covers}]
For $F\in A^0$ the map from $Y_F$ to the coarse space of $\X$
is proper and quasi-finite, hence finite. By adjunction
\eqn{
 \omega_{Y_F}^{-1}=f_F^*
        \left(\omega_\X^{-1}\otimes L^{-\sum_i(a_i-1)}\right).
}
Hence $Y_F$ is projective and Fano. By
\cite[Theorem~0.1]{kmm92} and \cite[Corollary~4.18]{debarre01}
it is geometrically rationally connected and geometrically
simply connected. Dominance gives rational connectedness
of $\bar\X$. For any connected finite \'etale cover of
$\bar\X$, apply Lemma~\ref{lem:fano-cohomology} in degree zero
to the direct image of $\Z/2$. Its pullback cover on $\bar Y_F$
is connected and hence of degree one. Thus $\bar\X$ is simply
connected. The same lemma gives~\eqref{eq:cover-kummer}.

Let $x\in\X(\Ak)$ and fix a basic neighbourhood with factors
$\Omega_v$ at $S$ and integrality elsewhere. Spread out
\eqref{eq:fano-sections} and the opens of
Lemma~\ref{lem:fano-parameter}. Enlarge $S$ at the outset,
keeping integrality at the added places. By
Lemma~\ref{lem:uniform-objects} applied to the smooth open
in (ii) and by Hensel's lemma we may suppose that
\eq{\label{eq:integral-F}
 v\notin S,\quad F\in A'(\cO_v)
 \quad\Longrightarrow\quad
 \text{there is a }y_v\in Y_F(k_v)
                    \text{ with }f_F(y_v)\in\mathfrak X(\cO_v).
}

For $v\in S$ trivialize $L$ at $x_v$ and take $u=(1,0,\ldots,0)$.
Choose $F_v$ with $F_v(u)=s(x_v)$ in this frame. We may choose
the first derivatives at $u$ so that~\eqref{eq:fano-sections}
is smooth of relative dimension $d$ over $A$ at this point.
Indeed if $s(x_v)=0$ use the independence of the differentials
on $B$. Otherwise Euler's formula gives the nonzero column
$(a_i s_i(x_v))_i$ and the other $N-1$ columns are arbitrary.
By smoothness there is an open box of parameters about $F_v$
giving a local point mapping to $\Omega_v$. We may shrink
and move the box into $A^0$ and off any fixed coordinate
hyperplane. Moreover replacing $F_i$ by $\lambda^{a_i}F_i$
and $u$ by $\lambda^{-1}u$ preserves the image in $\X$.

Apply Lemma~\ref{lem:weighted-sieve} to the coefficient space
with weights $a_i$ on the coefficients of $F_i$. We may add
one unused variable of weight one and delete the origin in
the enlarged space, so the lemma applies also for $N=1$.
Take the inverse image of $A'$ off the origin for the open
in that lemma, and impose $F\in A^0$ over $k$. We obtain a
single tuple $F$ in the given boxes up to the indicated scaling
at infinity and belonging to $A'(\cO_v)$ at every $v\notin S$.
By~\eqref{eq:integral-F} and properness of $Y_F$ we obtain
$y\in Y_F(\Ak)$ with image in the given neighbourhood. This
proves~\eqref{eq:fano-adelic}. Now apply
Proposition~\ref{pr:moving-covers}.
}

\cor{\label{cor:fano-forms}
Let $\mathcal M$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. Suppose $\ol{\mathcal M}$
admits a connected representable finite \'etale cover
$\mathcal Z$ satisfying the geometric hypotheses of
Theorem~\ref{th:fano-covers} with
\eqn{
                 \omega_{\mathcal Z}^{-1}=L^b,\qquad
                          b>\sum_i(a_i-1).
}
Then $\mathcal M$ is geometrically rationally connected.
The classical conjecture over $k$ implies
Conjecture~\ref{conj:stackct} for every finite gerbe over
every geometrically connected finite \'etale cover of
$\mathcal M$. Equivalently, it implies
$\ol{\delta_{\mathcal M}(\mathcal M(k))}=J_2(\mathcal M)$.
}
\pf{
The geometric part of Theorem~\ref{th:fano-covers} shows that
$\mathcal Z$ is the geometric universal cover and is rationally
connected. By Theorem~\ref{th:intrinsic-gerbes} it suffices to
apply Theorem~\ref{th:fano-covers} to each $k$-form $\X$ of
$\mathcal Z$ with an adelic point. Indeed the intermediate
covers have the same geometric universal cover.
Since $\Pic\mathcal Z$ is torsion free, $[L]$ is the unique
solution of
\eqn{
                 b[L]=[\omega_{\mathcal Z}^{-1}]
                         \quad\text{in }\Pic\mathcal Z .
} Thus $L$ descends to
$\X$ by the argument of Lemma~\ref{lem:weighted-split}.
Positivity descends since a sufficiently divisible power
descends to the coarse space and ampleness is geometric.
The required tuples of sections form a nonempty open in
$\prod_i H^0(\X,L^{a_i})$. Indeed failure of independence
of the differentials at a common zero or the presence there
of a nontrivial stabilizer is closed by properness. A closed
substack with trivial stabilizers is a scheme here since
its map to the projective coarse space is finite. We may
therefore take the sections over $k$. For the last assertion
apply Theorem~\ref{th:joint-density}(iii).
}

\cor{\label{cor:weighted-ci}
In Corollary~\ref{cor:fano-forms} one may take for $\mathcal Z$
a smooth integral complete intersection of multidegree
$(d_1,\ldots,d_c)$ in $\mathcal P(w_0,\ldots,w_n)$ over $\kb$,
where $n-c\ge3$. Let $I\subsetneq\{0,\ldots,n\}$ and
$N=n+1-|I|$. Suppose
\eq{\label{eq:weighted-ci}
             \sum_j d_j<N+\sum_{i\in I}w_i
}
and that the intersection with the coordinate substack
$\mathcal P(w_i:i\in I)$ is empty or a smooth scheme of
codimension $N$ in $\mathcal Z$. Then
\eqn{
 \rescl{\mathcal M(k)}=\mathcal M(\Ak)^{\EB}
   =\bigcup_p p(\mathcal W(\Ak))
}
under the classical conjecture over $k$, where $p:\mathcal W\to
\mathcal M$ runs through the forms of the geometric universal
cover. In particular we may take $I=\varnothing$ if
$\sum_jd_j\le n$.
}

\pf{
Take $L=\cO_{\mathcal Z}(1)$ and for the sections take the
coordinates with indices outside $I$. By adjunction
$b=\sum_i w_i-\sum_jd_j$, giving~\eqref{eq:weighted-ci}.
It remains to prove $\Br\mathcal W=\Br_0\mathcal W$.

Over $\kb$ substitute the forms $F$ of~\eqref{eq:fano-sections}
for these $N$ coordinates. For $F\in A^0$ the resulting $Y_F$
is a complete intersection in
$\mathcal P'=\mathcal P(1,\ldots,1,(w_i)_{i\in I})$
with $N$ weights one. Indeed a tuple above the zero vector
would have all the remaining coordinates zero and $F(u)=0$,
hence $u=0$. The nontrivial stabilizer locus of $\mathcal P'$
has codimension at least two. Otherwise a divisor in this
locus would meet $Y_F$, since the $c$ equations have positive
degrees and $n-c\ge3$. This is impossible as $Y_F$ is a scheme.
Applying the proof of Lemma~\ref{lem:fano-cohomology} to
the free open of $\mathcal P'$ in its coarse space and to
the $c$ equations gives
\eqn{
 H^2(\mathcal P',\mu_l)\xra{\sim}H^2(Y_F,\mu_l)
                \qquad(l\ge1).
}
Indeed the complement of $Y_F$ in that coarse space is
covered by the $c$ corresponding standard affine opens.
The group on the left is $\Z/l$ generated by $c_1(\cO(1))$,
by the Gysin sequence for the punctured affine space over
$\mathcal P'$. Its generator restricts to $c_1(f_F^*L)$.
By~\eqref{eq:cover-kummer} and Kummer we obtain
$\Pic\mathcal Z=\Z[L]$ and $\Br\mathcal Z=0$, since
$\Pic\mathcal Z$ is a lattice. The Galois action fixes $[L]$,
so Hochschild--Serre gives the assertion. Now use
Theorem~\ref{th:universal}.
}

\eg{\label{eg:root-fano}
Let $D=(G=0)\subset\PP^n_k$ be a smooth hypersurface of
degree $d$, $n\ge3$. Put $\mathcal M=\sqrt[m]{(\PP^n,D)}$
with $m\ge2$, and let $g=\gcd(m,d)$. If
\eq{\label{eq:root-fano}
                     (m-1)(d-1)<ng+1 ,
}
the conclusions of Corollaries~\ref{cor:fano-forms}
and~\ref{cor:weighted-ci} hold. For $g=1$ this gives
$\rescl{\mathcal M(k)}=\mathcal M(\Ak)$ under the classical
conjecture over $k$.

Indeed put $a=m/g$ and $e=d/g$. A connected finite \'etale
cover is given by
\eqn{
 \mathcal Z=\{z^m=G(x_0,\ldots,x_n)\}
             \subset\mathcal P(\underbrace{a,\ldots,a}_{n+1},e).
}
The root stack is the quotient of the same punctured cone
by $\{(\lambda,\nu)\in\Gm^2:\lambda^d=\nu^m\}$, acting on
$x,z$ respectively, by the description in terms of two
line bundles with sections and an identification of their
indicated powers. Its identity component is
$t\mapsto(t^a,t^e)$, with quotient $\mu_g$. The punctured
cone is smooth and geometrically integral by smoothness of
$D$ and the order one of $G$ along $D$. Choose coordinates
with $(1:0:\cdots:0)\notin D$. Retain $x_0,z$ in $I$.
The intersection is given by $z^m=G(1,0,\ldots,0)x_0^d$
with both coordinates nonzero. It is smooth of dimension
zero with trivial stabilizers since $\gcd(a,e)=1$. Now
\eqref{eq:weighted-ci} reads $me<n+a+e$, which is
\eqref{eq:root-fano}.
}

\subsubsection{Arithmetic purity for weighted complete intersections}

\thm{[Weighted complete intersections, cf.~Theorem~\ref{th:main-ci}]\label{th:weighted-ci-purity}
Let $\mathcal M$ be a smooth proper geometrically integral
Deligne--Mumford stack over $k$. Suppose that $\ol{\mathcal M}$
has a connected representable finite \'etale cover which is
a finite gerbe over a product $\prod_i\mathcal Z_i$, where
\eqn{
 \mathcal Z_i\subset\mathcal P(w_{i0},\ldots,w_{in_i})
}
is a smooth integral complete intersection over $\kb$ of
multidegree $\mathbf d_i=(d_{i1},\ldots,d_{ic_i})$,
$d_{ij}\ge2$. If $n_i\ge N(\mathbf d_i)$ as in
Theorem~\ref{th:ci} for every $i$, then $\mathcal M$ is
geometrically rationally connected and satisfies
\eqref{eq:property-P}. The bound is independent of the weights.
}

We first treat products of Weil restrictions, allowing the
weights of a factor to have a common divisor. If $L$ is a
line bundle, write $\sqrt[r]{L}$ for its gerbe of $r$th roots.

\lemm{\label{lem:weighted-ci-forms}
For finite extensions $l_i/k$ let $\mathcal X_i$ be forms
over $l_i$ of the factors in Theorem~\ref{th:weighted-ci-purity}.
Suppose the hyperplane bundles descend to $L_i$ on $\mathcal X_i$.
For positive integers $r_i$ put
\eqn{
       \mathcal X=\prod_i\Res_{l_i/k}\mathcal X_i,\qquad
       \mathcal R=\prod_i\Res_{l_i/k}\sqrt[r_i]{L_i}.
}
For every open $\mathcal V\subseteq\mathcal R$ with complement
of codimension at least two we have
$\rescl{\mathcal V(k)}=\mathcal V(\Ak)$.
}

\pf{
Over $\kb$ the section ring of $\cO_{\mathcal Z_i}(1)$ is
the graded coordinate ring. Indeed the affine cone is a
complete intersection, smooth off its vertex and normal
by Serre's criterion. Sections are homogeneous functions
off the vertex and extend over it. Choose sections $s_{ij}$
of $L_i^{w_{ij}}$ over $l_i$ generating the section ring.
To do this choose in each degree a spanning tuple in the
quotient of the positive degree ideal by its square, of
length the number of coordinates of that weight, and lift.
These lengths suffice by base change.

Over $\kb$ the resulting generators are obtained from the
original coordinates by an automorphism of the graded
polynomial ring. Indeed in each degree an invertible linear
change identifies the two spanning tuples modulo products.
The remaining differences are polynomials in coordinates
of smaller weights, so we may use a triangular change.
This also treats a coordinate occurring linearly in an
equation. Thus the $s_{ij}$ have no common zero, and in the
construction~\eqref{eq:fano-sections} with $N_i=n_i+1$,
for $F_i\in A_i^0$ the source $Y_{F_i}$ is geometrically
an ordinary smooth complete intersection in $\PP^{n_i}$
of multidegree $\mathbf d_i$, with $f_{F_i}^*L_i=\cO(1)$.
Here $A_i^0\subset A_i'\subset A_i$ are the opens and
coefficient space of Lemma~\ref{lem:fano-parameter}.

Write $\mathcal V$ as the inverse image of
$\mathcal X\setminus E$ for a closed substack $E$ and put
\eqn{
 A=\prod_i\Res_{l_i/k}A_i,\qquad
 A'=\prod_i\Res_{l_i/k}A_i',\qquad
 A^0=\prod_i\Res_{l_i/k}A_i^0 .
}
Over $A'$ take the product, with restriction of scalars, of
the smooth opens of Lemma~\ref{lem:fano-parameter}(ii).
The fibres are geometrically integral of dimension
$h=\dim\mathcal X$. The inverse image of $E$ has dimension
at most $\dim A+h-2$. In fact over $\kb$ in each factor we
have $u\ne0$. For fixed $x,u$ the equations $F_{ij}(u)=s_{ij}(x)$
impose $N_i$ independent linear conditions on the coefficients,
and $u$ varies in dimension $N_i$. This gives the bound
on summing over the geometric factors. Thus the closure
of the locus in $A'$ where the whole smooth fibre maps into
$E$ has codimension at least two, by constructibility and
the fibre dimension bound. It is invariant for the simultaneous
scaling of the coefficients with the indicated weights.
Delete this closure from $A'$ and restrict the smooth opens
to the complement of $E$. All their fibres are still
geometrically integral and nonempty.

Take a basic neighbourhood in $\mathcal V(\Ak)$. At $S$
apply the local construction of Theorem~\ref{th:fano-covers}
to the projected objects over all places of $l_i$ above $S$.
We take the image in $\mathcal X(k_v)$ of the given local
open in $\mathcal V(k_v)$, which is open by smoothness.
Outside $S$ an integral object of $\mathcal X\setminus E$
lifts integrally to $\mathcal V$, since frames exist over
valuation rings. As in~\eqref{eq:integral-F}, enlarge $S$
before choosing the parameters, using the smooth family
just constructed. In $A$ choose coordinates by taking a
$k$-basis of each $l_i$ for each coefficient. Their weights
are unchanged. The smaller $A'$ omits the origin since
the $s_{ij}$ have no common zero. Its complement still has
codimension at least two. Shrink the local parameter opens
off the first coordinate hyperplane and into $A^0$.
By Lemma~\ref{lem:weighted-sieve} over $k$ we obtain $F\in A^0(k)$
integral in the smaller $A'$ outside $S$ and local points of
\eqn{
        Y=\prod_i\Res_{l_i/k}Y_{F_i}\xrightarrow{f}\mathcal X
}
whose images lift to the prescribed neighbourhood. At every
$v\notin S$ these points can be chosen on the smooth open
over the model and reducing off $E$, even if some $F_i$
acquire common projective zeros on reduction.

We thus have an ad\`ele of $\mathcal V\times_\mathcal X Y$.
The latter is an open with complement of codimension at
least two in $\mathcal R\times_\mathcal X Y$, since $f$
is finite flat. This gerbe over $Y$ is geometrically a
product of root gerbes of the hyperplane bundles of the
ordinary complete intersections. It is geometrically simply
connected with trivial geometric Brauer group by
Lemma~\ref{lem:ci-cover}, its cohomology calculation,
Proposition~\ref{pr:universal-m} and K\"unneth.
Its geometric Picard group is permutation on the tautological
roots. Thus its Brauer group is constant by Hochschild--Serre.
By Proposition~\ref{pr:open-purity} our ad\`ele belongs to
the \'etale Brauer--Manin set. Apply Theorem~\ref{th:ci-products}(i)
to this gerbe, approximating in the inverse image of the
given neighbourhood, and project to $\mathcal V$.
}

\pf{[Proof of Theorem~\ref{th:weighted-ci-purity}]
By Corollary~\ref{cor:weighted-ci} with $I=\varnothing$ and
its proof, each $\mathcal Z_i$ is simply connected and
rationally connected, with Picard group generated freely by
$\cO(1)$ and trivial Brauer group. We use here only the
geometric assertions. Thus $\mathcal M$ is geometrically
rationally connected by Lemma~\ref{lem:rc-steps} and
Proposition~\ref{pr:rc-cover}. By Lemma~\ref{lem:open-univ}
it suffices to prove arithmetic purity for each form
$\mathcal W$ of its geometric universal cover with adelic
points. As in Lemma~\ref{lem:ci-cover}, $\ol{\mathcal W}$
is a finite gerbe over $\prod_i\mathcal Z_i$.

Let $g_i$ be the gcd of the positive degrees in the section
ring of $\cO_{\mathcal Z_i}(1)$. Divide the grading on this
ring by $g_i$ and take the quotient of the punctured cone
by $\Gm$ for this grading. Denote the resulting stack by
$\mathcal B_i$, with hyperplane bundle $H_i$. Then
\eqn{
              \mathcal Z_i=\sqrt[g_i]{H_i},\qquad
              \cO_{\mathcal Z_i}(1)^{g_i}=H_i|_{\mathcal Z_i}.
}
Indeed the original action is obtained by the $g_i$th power
map, and the new action has trivial generic stabilizer.
The use of the section ring allows coordinates that vanish
identically on $\mathcal Z_i$. The stack $\mathcal B_i$ is
simply connected since connected covers remain connected
over the gerbe. By the weight sequence
$\Pic\mathcal B_i=\Z[H_i]$ and $\Br\mathcal B_i=0$, since
the tautological root has weight one.

The relative inertia of $\ol{\mathcal W}$ over
$\prod_i\mathcal B_i$ is finite \'etale and coincides with
the schematic closure of the generic inertia. Indeed it is
closed, agrees generically and is flat. Hence it descends
to $\mathcal W$. Rigidifying as in the proof of
Proposition~\ref{pr:sc-curve} gives a finite gerbe
$\mathcal W\to\mathcal B$ with
$\ol{\mathcal B}\simeq\prod_i\mathcal B_i$. In that
construction centrality holds geometrically by simple
connectedness. In particular $\mathcal B$ has adelic points.

By K\"unneth in degrees one and two, Kummer and
Lemma~\ref{lem:rc-fin}, $\Br\ol{\mathcal B}=0$ and
$\Pic\ol{\mathcal B}$ is free on the $H_i$ pulled back from
the factors. The nef cone is the positive orthant, by
restriction to curves in the factors. Thus Galois permutes
these primitive generators. Take one $i$ in each orbit and
write $l_i$ for the fixed field of its stabilizer. The class
$H_i$ descends to $\mathcal B_{l_i}$ by Brauer--Hasse--Noether.
Its graded section ring over $l_i$ gives a form $\mathcal B'_i$
of $\mathcal B_i$ by taking the quotient of the punctured
cone. The sections give morphisms
$\mathcal B_{l_i}\to\mathcal B'_i$. Indeed over $\kb$ the ring
is the section ring of the factor, as the other factors have
only constant functions, and the frame of the dual of $H_i$
maps into the punctured cone. The morphism is geometrically
the projection, by the description of the cone in the proof
of Lemma~\ref{lem:fano-parameter}. Therefore
\eqn{
                 \mathcal B\simeq\prod_i\Res_{l_i/k}\mathcal B'_i .
}
From now on $i$ runs over these representatives. Still denote
by $H_i$ the hyperplane bundle on $\mathcal B'_i$.

The torus of Theorem~\ref{th:all-finite-gerbes} is
$T=\prod_i\Res_{l_i/k}\Gm$. The product of the restrictions
of scalars of the frames of $H_i$ is a universal torsor
$Z$, unique up to isomorphism as in Theorem~\ref{th:ci-products}(i)
since $H^1(k,T)=0$. Take $m$ divisible by every $g_i$ and
by the exponent of the geometric group of
$\mathcal W\to\mathcal B$. Write $\mathcal X_i=\sqrt[g_i]{H_i}$
over $l_i$ and $L_i$ for the tautological root. Then
$\mathcal X_i$ is a form of $\mathcal Z_i$ with the required
hyperplane bundle, and
\eqn{
 \mathcal R_m(Z)\simeq
       \prod_i\Res_{l_i/k}\sqrt[m]{H_i}
       \simeq\prod_i\Res_{l_i/k}\sqrt[m/g_i]{L_i}.
}
Apply Lemma~\ref{lem:weighted-ci-forms} and
Theorem~\ref{th:all-finite-gerbes}. This proves arithmetic
purity for $\mathcal W$, hence for $\mathcal M$.

Finally a geometrically connected finite \'etale cover
of $\mathcal M$ has the same geometric universal cover.
For a finite gerbe over it, pull back to this universal
cover over $\kb$. The pullback is a connected representable
finite \'etale cover of the gerbe and is itself a finite
gerbe over $\prod_i\mathcal Z_i$ by composition. Thus the
same proof applies, giving~\eqref{eq:property-P}.
}

\subsubsection{Stabilizers and the generic fibre}

\prop{\label{pr:inertia-euler}
Let $\X$ be a smooth integral separated Deligne--Mumford stack
of finite type over an algebraically closed field $K$ of
characteristic zero. Let $f:Y\to\X$ be proper and dominant
with $Y$ a scheme of finite type over $K$. For $x\in\X(K)$
put $G=\Aut(x)$ and let $\bar\eta$ be a geometric generic
point of $\X$. For every coherent sheaf $E$ on $Y$ we have
\eqn{
 [Lx^*Rf_*E]=
     \frac{\chi(Y_{\bar\eta},E_{\bar\eta})}{|G|}\,[K[G]]
                   \quad\text{in the representation ring of }G .
}
In particular $|G|$ divides $\chi(Y_{\bar\eta},E_{\bar\eta})$.
If $Y_{\bar\eta}$ is smooth projective and rationally connected,
then $\X$ is an algebraic space.
}

\pf{
Use an \'etale chart $[V/G]\to\X$ with a fixed point $v$
over $x$ inducing the given stabilizer, as in the proof of
Theorem~\ref{th:scheme-reduction}. Put $T=Y\times_\X V$.
It is a scheme since the diagonal of $\X$ is finite. The
action of $G$ on the fibre $T_v$ is free, since an element
fixing a lift would come from an automorphism in $Y$.
The quotient $Q=T_v/G$ is the inverse image in $Y$ of
the residual gerbe of $x$. Thus $p:T_v\to Q$ is a finite
\'etale $G$-torsor and $Q$ is proper.

The complex $Rf_*E$ is perfect by smoothness of $\X$ and
properness of $f$. Its rank is $\chi(Y_{\bar\eta},E_{\bar\eta})$.
It suffices to show that the character of its derived fibre
is a multiple of the regular character. By flat base change
to $V$ and the projection formula for the perfect skyscraper
sheaf at $v$, its class is the alternating sum of the
equivariant Euler characteristics of
\eqn{
             \operatorname{Tor}^{\cO_V}_j(E|_T,K(v))
                           \qquad(j\ge0)
}
on $T_v$. Each of these sheaves is $p^*M$ for a coherent
sheaf $M$ on $Q$ by descent.

For an irreducible representation $W$ put
$D_W=\Hom_G(W,p_*\cO_{T_v})$. The multiplicity of $W$ in
the equivariant Euler characteristic of $p^*M$ is
$\chi(Q,M\otimes D_W)$. The bundle $D_W$ becomes trivial
of rank $\dim W$ over $T_v$. Thus for $P=p_*\cO_{T_v}$ the projection formula gives
isomorphisms of vector bundles on $Q$
\eqn{
          D_W\otimes P\simeq p_*p^*D_W\simeq P^{\oplus\dim W}.
}
Tensoring by $P$ is invertible on $G_0(Q)\otimes\Q$, where
$G_0$ denotes the Grothendieck group of coherent sheaves.
Indeed its difference from multiplication by $|G|$ lowers
the dimension of support filtration, by trivializing on a
dense open of each integral support and using localization.
It follows that
\eqn{
 \chi(Q,M\otimes D_W)=(\dim W)\chi(Q,M),
} as required.

For the last assertion take $E=\cO_Y$ and use the vanishing
of $H^i(Y_{\bar\eta},\cO)$ for $i>0$. Indeed a differential
form of positive degree vanishes on a covering family of
very free curves after restriction as a section of the
exterior power of the cotangent bundle. Apply Hodge symmetry
after passage to $\C$ over a field of definition of finite
type over $\Q$.
}

In particular, if $\X$ has a nontrivial geometric stabilizer,
a proper variety mapping dominantly to $\X$ cannot have
smooth projective rationally connected geometric generic
fibre. In Theorem~\ref{th:fano-covers} rational connectedness
is used for the total spaces $Y_F$.

\subsubsection{Four lines in the plane}

Let $a,b,c,d$ be pairwise coprime positive integers. We consider
the generalized Fermat equation
\eq{\label{eq:four-lines}
                 ax^2+by^3+cz^7=dw^{41}.
}
Put
\eqn{
 (m_i)=(2,3,7,41),\qquad h=\prod_i m_i=1722,\qquad
 (r_i)=(h/m_i)=(861,574,246,42).
}
Let $W$ be the complement of the origin in the affine
hypersurface~\eqref{eq:four-lines} over $\Q$. We let $\Gm$
act with weights $r_i$ and put $\X=[W/\Gm]$. A solution over
$\Z$ or $\Z_p$ is called primitive if its coordinates generate
the unit ideal.

\prop{[see~\eqref{pr:intro-four-lines}]\label{pr:four-lines}
The stack $\X$ is smooth, proper and geometrically rationally
connected. We have
\eqn{
 \pi_1^{\et}(\bar\X)=1,\qquad
 \Pic\bar\X=\Z[\omega_{\bar\X}^{-1}],\qquad
 \Br\bar\X=0,\qquad
 \X(\A_\Q)^{\EB}=\X(\A_\Q).
}
\enmt{[(i)]
\item Conjecture~\ref{conj:stackct} for $\X$ implies that the
primitive positive integral solutions of~\eqref{eq:four-lines}
have dense image in the quotient of the positive real solutions
by $\R_{>0}$ acting with weights $r_i$.
\item Conjecture~\ref{conj:stackct} for every finite gerbe
over $\X$ is equivalent to $\rescl{W(\Q)\R_{>0}}=W(\A_\Q)$,
or equivalently to the following assertion. Given
$M\ge1$, a nonzero solution $u_p$ over $\Z_p$ for each
$p\mid M$ and a nonempty open $\Omega\subset W(\R)$ stable
under $\R_{>0}$, there is an integral solution $u\in\Omega$
primitive away from $M$ with
\eqn{
                  u\equiv u_p\bmod M\Z_p^4\qquad(p\mid M).
}
In particular $u$ is primitive if the $u_p$ are primitive.
}
}

\pf{
In the plane $P=(aX_1+bX_2+cX_3=dX_4)\subset\PP^3$
let $D_i$ be the four coordinate lines. Then
\eqn{
 \X\simeq\sqrt[m_1]{(P,D_1)}\times_P\cdots
                         \times_P\sqrt[m_4]{(P,D_4)} .
}
Indeed the group acting on $W$ in the description by roots
is $\{(\lambda_i)\in\Gm^4:\lambda_i^{m_i}=\lambda_j^{m_j}
\text{ for all }i,j\}$. The map $t\mapsto(t^{r_i})_i$ is
an isomorphism. If $\sum_i n_i r_i=1$, its inverse is
$(\lambda_i)\mapsto\prod_i\lambda_i^{n_i}$, as is seen by
raising to each power $r_j$ and using $m_i\mid r_j$ for $i\ne j$.

The four lines are in general position. Thus $\X$ is smooth,
proper and geometrically integral. Write $H$ for the hyperplane
class of $P$, $L=\cO_\X(1)$ and $\Delta=\sum_i(1-1/m_i)D_i$.
We have
\eqn{
 -(K_P+\Delta)\sim_\Q\left(\sum_i1/m_i-1\right)H
       =\frac1h H,\qquad \omega_\X^{-1}=L^{\sum_i r_i-h}=L.
}
This is the example of Campana \cite[Example~8]{campana10cotangent}.
The pair $(P,\Delta)$ is klt. By \cite[Theorem~6.1]{chentseng26}
over $\C$ there is a very free morphism from $\PP^1$ to the
open of $\X$ above the complement of the six intersections.
The very free locus is open in the space of maps, locally
of finite type over $\ol\Q$. It therefore has an $\ol\Q$-point.
Apply Proposition~\ref{pr:veryfree}.

Every finite \'etale cover of $\bar W$ extends across the
vertex by \cite[Theorem~3.3.1(b)]{cs24purity}, since the
local ring there is a complete intersection of dimension
three. Indeed the extension over the local ring and its
identification off the vertex spread out to a neighbourhood.
Over $\C$ the cone is contractible by weighted dilation.
By comparison and invariance under algebraically closed
extensions in characteristic zero, $\bar W$ is simply connected.
The same holds for $\bar\X$ since the fibres of the torsor
are geometrically connected.

Let $R_i$ be the reduced inverse image of $D_i$. On $\bar\X$
we have $m_iR_i=H$ and $\cO(R_i)=L^{r_i}$, writing also $H$
for its pullback. These divisors generate the Picard group,
since the complement is an open of the affine plane obtained
by inverting linear forms. The only relations among the $R_i$
come from ratios of the four linear forms, which generate
the units of this open modulo constants. Thus
\eqn{
 \Pic\bar\X=\langle H,R_1,\ldots,R_4\mid m_iR_i=H\rangle
                =\Z[L].
}

Take an $\ell$-primary class in $\Br\bar\X$ and restrict it
to the complement of the four lines. Its residue along $D_i$
is killed by $m_i$. Indeed at the generic point take the
chart obtained by adjoining an $m_i$th root of a local
equation. The residue field is unchanged and the ramification
index is $m_i$. At most one $m_i$ is divisible by $\ell$.
Hence the class extends over the complement of at most one
line by purity. This open has trivial Brauer group over
$\ol\Q$. Lemma~\ref{lem:stack-res} gives $\Br\bar\X=0$.
Now $\Br\X=\Br_0\X$ by Hochschild--Serre, and the assertion
on the adelic sets follows from Theorem~\ref{th:universal}.

At any prime $p$ choose two coefficients which are units,
including the sign on the right hand side. Set the other
two coordinates equal to zero. Since $(m_i,m_j)=1$, the map
$(u,v)\mapsto u^{m_i}/v^{m_j}$ on $\Z_p^*\times\Z_p^*$ is
surjective. Thus there is a primitive solution at every $p$.

For {\rm(i)} prescribe the image of a nonempty open of positive
solutions at infinity and that of the primitive solutions at
every finite prime. These conditions are open since $W\to\X$
is a smooth torsor, and away from finitely many primes the
latter are the integral points of the quotient model since
$\Pic\Z_p=0$. A rational object supplied by the conjecture
has a representative $z\in W(\Q)$ by Hilbert 90. Write
$z=t_p\cdot z_p$ for primitive $z_p$ and $t_p\in\Q_p^*$.
Then $v_p(t_p)=0$ for almost all $p$ and
\eqn{
                  u=\left(\prod_p p^{-v_p(t_p)}\right)\cdot z
}
is primitive integral. Acting by $-1$ if necessary gives
the desired positive representative.

For {\rm(ii)} the torsor $W\to\X$ is universal since its
type takes a generator to $[L]$ up to sign. It is unique
up to isomorphism by Hilbert 90. As $\Br\bar\X=0$,
Theorem~\ref{th:fixed-torsor} gives the equivalent condition
\eqn{
                \rescl{W(\Q)\R_{>0}}=W(\A_\Q).
}
This gives the stated congruences by taking primitive points
at the remaining primes. Conversely take a basic neighbourhood
in $W(\A_\Q)$ with primitivity prescribed outside a finite
set of primes $S$. Acting by a positive integer supported on
$S$, we may suppose that the given points at $S$ have integral
coordinates. Take $M$ supported on $S$ and divisible by a
sufficiently high power of each $p\in S$. At infinity take
the $\R_{>0}$-saturation of the given neighbourhood. The
assertion supplies the required approximation after undoing
the scaling. Here it is necessary to allow nonprimitive
$u_p$, since the weights need not be one.
}

\prop{\label{pr:four-lines-covers}
For $\X$ in Proposition~\ref{pr:four-lines}, the images of
all morphisms $f:Y\to\X$ from smooth projective geometrically
integral, geometrically rationally connected varieties
satisfying~\eqref{eq:cover-kummer} are contained in a fixed
proper closed substack of $\X$. In particular they do not
satisfy~\eqref{eq:cover-boxes}.
}

\pf{
Work over $\ol\Q$. By the Kummer argument in the proof of
Proposition~\ref{pr:moving-covers},
$\Pic Y=\Z[A]$ with $A=f^*L$ a generator. Since $A^h$ is
globally generated and $Y$ is projective, $A$ is ample.
Indeed an ample class is a nonzero multiple of $A$ and
$A$ is nef. The composite $Y\to P$ is therefore finite,
so $1\le\dim Y\le2$.

If $\dim Y=2$, write $\omega_Y^{-1}=A^j$. We have $j>0$
by restriction to a very free curve. The determinant of
the differential is a nonzero section of
$\omega_Y\otimes f^*\omega_\X^{-1}=A^{1-j}$. Thus $j=1$
and the section is nowhere zero. This makes $f$ a proper
representable \'etale surjection, hence a finite \'etale
cover. This is impossible since $\X$ is simply connected
and has nontrivial stabilizers.

If $\dim Y=1$, we have $Y=\PP^1$ and $A=\cO(1)$.
These maps are parametrized by the quadruples of binary
forms of degrees $r_i$ satisfying~\eqref{eq:four-lines}
and having no common zero. This parameter scheme is of
finite type. If their images were dense, evaluation on
one reduced irreducible component times $\PP^1$ would
be dominant. By generic smoothness, for a general $f$ the
bundle $f^*T_\X$ would be generated at a general point by
global sections. Indeed the parameter directions give
sections and $T_{\PP^1}$ is globally generated. Thus both
summands of $f^*T_\X$ have nonnegative degree. Their degrees
sum to one, contradicting $df:\cO(2)\to f^*T_\X$ nonzero.

The closure of the image of this evaluation is defined
over $\Q$. Its complement meets the open of $P$ off the
four lines, hence contains a rational point. Now use
Proposition~\ref{pr:four-lines}.
}

\subsection{Blowups and moving rational points}
\label{sec:blowup-gerbe}

\thm{\label{th:retract-gerbes}
Let $X$ be a smooth proper geometrically integral retract
rational variety over $k$. Every finite gerbe over $X$
satisfies Conjecture~\ref{conj:stackct}. If $X$ is obtained
from projective space by successive blowups in smooth centres,
every such gerbe satisfies arithmetic purity.
}
\pf{
We first prove the last assertion. Let
$\pi:X\to\PP^n$ be the composite, omitting blowups of divisors.
For $n=0$ use Theorem~\ref{th:flag-tower}. Suppose $n\ge1$.
Let $E_i$ run through the geometric exceptional prime divisors
on the final variety, with their reduced structure. Write
$I$ for the finite \'etale $k$-scheme indexing them. The
geometric Picard group has a permutation basis consisting of
the pullback of $\cO(-1)$ and the classes of the $-E_i$.
Indeed the blowup formula gives the basis with total transforms,
and the change to strict transforms is triangular with diagonal
entries one. Since $\Br\bar X=0$ and $\bar X$ is simply connected,
we may apply Theorem~\ref{th:fixed-torsor} with $b=1$.

The universal torsor $W$ is unique by Hilbert 90, since
$T=\Gm\times\Res_{I/k}\Gm$. Take for $W$ the product over
$X$ of the nonzero frames of the indicated bundles, using
restriction of scalars for the divisors. The frame of
$\pi^*\cO(-1)$ gives a nonzero vector $a$ of length $n+1$.
Pairing each of the other frames with the canonical section
of $\cO(E_i)$ gives a scalar $t_i$. Thus
\eqn{
 W\longrightarrow(\A^{n+1}\setminus\{0\})\times\Res_{I/k}\A^1,
             \qquad w\longmapsto (a,(t_i)_i).
}
Here and below restriction from $I$ means restriction of
the corresponding object over $I$. Away from the exceptional
locus these are coordinates, with $[a]=\pi(x)$ for the
image $x$ of $w$ and all $t_i\ne0$.

Let $U\subseteq X$ have complement of codimension at least
two. Every $T$-invariant open of $W$ with complement of
codimension at least two is of the form $W|_U$ for such
a $U$, by smooth surjectivity and descent.
Take a closed subset $D\subset\PP^n$ of codimension at
least two containing the images of the centres and of
$X\setminus U$. Then $\pi$ is an isomorphism over
$\PP^n\setminus D$. Take an adelic neighbourhood in $W|_U$,
given at a finite set $S$ containing the infinite places,
with integrality elsewhere. Spread out all the data, enlarging
$S$. At $S$ we may take local points over $\PP^n\setminus D$
by smoothness. We approximate their coordinates in the above
open, allowing translation by $T_\infty^+$ at infinity.

In $\Res_{I/k}\A^1$ omit all pairwise intersections of the
geometric coordinate hyperplanes. By
\cite[Proposition~2.1]{wang26positive} for the scalar action
there exists $t\in(\Res_{I/k}\Gm)(k)$ approximating the
specified scalars at $S$ up to a common positive factor at
infinity and integral in this open outside $S$. Here one
takes integral unit coordinates at the remaining places in
the adelic point to be approximated. If $I$ is empty omit
this step. Let $S'$ consist of the places outside $S$ where
some coordinate of $t$ is not a unit. At $v\in S'$ precisely
one geometric coordinate vanishes modulo $v$. Its index $i$
is fixed by Frobenius.

For the chosen model we claim that there exist
$w_v\in(W|_U)(\cO_v)$ and $a_v\in k_v^{n+1}$ such that
\eqn{
                w_v\longmapsto (a_v,t),\qquad [a_v]\notin D .
}
Indeed choose a smooth residue point of $E_i$ in $U$ off
all the other exceptional divisors. This is possible by
Lang--Weil, uniformly for the finitely many geometric
divisors and all large residue fields for which the index
is fixed. We have included the remaining places in $S$
before choosing $t$. A local equation of $E_i$ is a smooth
parameter there. By Hensel's lemma choose a lift to $U$
at which this parameter has order $\ord_v(t_i)$. The
condition on the order is open, so we may also avoid
$\pi^{-1}(D)$ on the generic fibre. The prescribed $t$
now gives integral frames of all $\cO(-E_i)$, by the equality
of orders, and we take any integral frame of $\pi^*\cO(-1)$.
These conditions still hold for $a$ sufficiently near $a_v$
with $t$ fixed.

Finally apply \cite[Proposition~2.1]{wang26positive} for the
scalar action on $\A^{n+1}$ off the vertex and the cone over
$D$. The complement has codimension at least two. We impose
the conditions on $a$ at $S\cup S'$ up to a positive factor
at infinity and integrality in this open elsewhere. The
required residue points outside $S\cup S'$ exist after
the initial enlargement of $S$. The resulting pair $(a,t)$
gives the required rational object of $W|_U$ up to
$T_\infty^+$. This proves the assertion by
Theorem~\ref{th:fixed-torsor}.

Suppose now $X$ is retract rational. We may make $X$
projective by blowups, by Lemma~\ref{lem:blowup} on the
pullback gerbe. In doing so the rational retraction persists
since the modification is an isomorphism on a dense open.
Resolve a rational map $\PP^n\dashrightarrow X$ admitting a
rational section by blowups in smooth centres, preserving
its domain of definition. This is principalization of the
base ideal after removing fixed divisors \cite{wlo05}.
The resulting morphism $f:Y\to X$
still has a rational section. Resolving the latter gives
\eqn{
 \xymatrix{
  X'\ar[r]^g\ar[dr]_b&Y\ar[d]^f\\
  &X ,
 }
}
where $b$ is a succession of blowups in smooth centres.
For a finite gerbe $\mathcal G$ over $X$, pull back the
diagram to $\mathcal G$. An element of $\mathcal G(\Ak)^{\EB}$
lifts to the \'etale Brauer--Manin set over $X'$ by
Lemma~\ref{lem:blowup}. Its image over $Y$ is approximated
by rational objects by the first part. Project to $\mathcal G$.
Finally $X$ is geometrically rationally connected by dominance
from projective space, so the same holds for $\mathcal G$
by Lemma~\ref{lem:rc-steps}.
}

We give a criterion for passing from the equality on the
proper stack to arithmetic purity. We use the following
observation. Let $\mathcal V$ be open in $\X$ and let
$x,y\in\mathcal V(k)$. Fix local conditions at $S$ satisfied
by $x$ and a model of $\mathcal V$ away from $S$. Suppose
at each $v\notin S$ at least one of $x,y$ is integral.
If $x$ and $y$ are joined by a morphism
$f:\PP^1_k\to\mathcal V$, there is a rational object satisfying
the conditions at $S$ and integral everywhere else. Indeed
$f$ extends over the model away from finitely many places.
At these additional places use the parameter of an integral
endpoint and at $S$ that of $x$. Apply weak approximation on
$\PP^1$.

\cor{\label{cor:disjoint-reductions}
Assume {\rm(i)} of Theorem~\ref{th:norm-ct} and let $\X$
be as in Conjecture~\ref{conj:stackct}. If the conjecture
fails for $\X$, there exist a finite set $S$, a model away
from $S$ and a sequence $x_i\in\X(k)$ such that
\enmt{[(i)]
\item every proper closed substack contains only finitely
many $x_i$,
\item no two $x_i$ are joined by a single $k$-morphism
$\PP^1\to\X$,
\item the sets of nonintegral places of $x_i$ outside $S$
are nonempty, pairwise disjoint and contained respectively
in $\Sigma_i(P)$ of Theorem~\ref{th:sparse-ct}.
}
If the conjecture holds for $\X$ but arithmetic purity fails
on an open $\mathcal V$ as in~\eqref{eq:ap}, the same holds
on $\mathcal V$ with {\rm(iii)} replaced by nonempty,
pairwise disjoint sets of nonintegral places on $\mathcal V$.
The $x_i$ may then be taken integral on $\X$ outside $S$.
}
\pf{
Take a basic neighbourhood of a point of the \'etale
Brauer--Manin set containing no rational object. Keep the
conditions at $S$. Enumerate the proper closed substacks
over $k$. At step $i$ impose in addition integrality at
all the preceding nonintegral places and avoidance of the
first $i$ closed substacks at one place of $S$. For the
latter we may use Lemma~\ref{lem:open-univ}. In the first
case apply Theorem~\ref{th:sparse-ct} with $j=i$. In the
second case apply the conjecture on $\X$ to the image of
the given point, imposing integrality on $\mathcal V$ at
the preceding nonintegral places. This is an open condition
on local points of $\X$. In both cases the preceding
observation gives {\rm(ii)}.
}

For the use of a family of rational curves through a given
point to deduce purity, see Zhang \cite[Lemmas~3.1 and~3.4]{zha26dp}.
We shall keep the integral conditions on the stack at all
places outside $S$.

\prop{\label{pr:purity-move}
Suppose $\X$ satisfies Conjecture~\ref{conj:stackct}. Assume $\X$
is covered by open substacks $\mathcal B$ with the following
property. There is a smooth projective representable morphism
$p:\mathcal Y\to\mathcal B$ with geometrically integral,
geometrically rationally connected fibres and a section
over a dense open $\mathcal B_0\subseteq\mathcal B$.
Suppose $\mathrm{CT}(\mathcal Y_b/k)$ holds for each
$b\in\mathcal B_0(k)$. For a dense open $\mathcal M\subseteq\mathcal Y$
there is a morphism
\eqn{
 F:\PP^1\times\mathcal M\to\X,\qquad F_0=p|_{\mathcal M},
}
where we identify $\mathcal B$ with its image in $\X$. Suppose
that $(p,F_t):\mathcal M\to\mathcal B\times\X$ is smooth for
every geometric $t\ne0$ and that $F_1$ extends to an open
$\mathcal L\supseteq\mathcal M$ of $\mathcal Y$ with
$\mathcal L_b\to\X$ dominant for every geometric $b$.
Then $\X$ satisfies arithmetic purity.
}
\pf{
Let $\mathcal Z\subseteq\X$ be closed of codimension at least
two and put $\mathcal V=\X\setminus\mathcal Z$. We use
Noetherian induction on $\mathcal Z$, the case of the empty
set being the hypothesis on $\X$. Choose $\mathcal B$
meeting $\mathcal Z$. By induction the equality holds on
$\X\setminus(\mathcal Z\setminus\mathcal B)$.

On a dense open $\mathcal B_0\subseteq\mathcal B$ where
the section $s$ exists and $\mathcal M_b$ is nonempty, we
may take an integer $n>0$ killing
$\Br\mathcal Y_b/\Br_0\mathcal Y_b$ for every $b\in\mathcal B_0(k)$.
Indeed, after shrinking, an \'etale scheme chart gives a
finite \'etale surjection of some degree $d$ onto
$\mathcal B_0$ as in Lemma~\ref{lem:split-frobenius}.
Apply Lemma~\ref{lem:exp} on each component of the chart over
its field of constants. Its proof gives the same bound after
all finite extensions of that field. Shrink $\mathcal B_0$ to avoid the image
of the discarded closed subset of the chart, then use
restriction and corestriction on the fibre of degree $d$.
This multiplies the bound by $d$.

Take a basic neighbourhood of $z\in\mathcal V(\Ak)^{\EB}$.
Spread out the data outside its finite set $S$, enlarging
$S$ and keeping integrality on $\mathcal V$ at the added
places. We may suppose $n$ invertible and
$R^1p_*\mu_n=0$ by geometric simple connectedness and smooth
proper base change. For $v\notin S$ and an integral object
of $\mathcal B$ with generic fibre $b$ the resulting smooth
proper scheme $\mathfrak Y_b$ over $\cO_v$ satisfies
\eqn{
 \Br(\mathcal Y_b)[n]\subseteq
        \im(\Br\mathfrak Y_b\to\Br\mathcal Y_b)+\Br_0\mathcal Y_b ,
}
where here $\mathcal Y_b$ denotes the fibre over $k_v$.
Indeed $R^2p_*\mu_n$ pulls back to a locally constant sheaf
over $\cO_v$ with the same sections on the generic point.
Since $H^3(\cO_v,\mu_n)=0$, Leray lifts each such section
to $H^2(\mathfrak Y_b,\mu_n)$. Subtract this lift from a
Kummer lift over $k_v$ and use $R^1p_*\mu_n=0$. Thus every
class of order dividing $n$ is constant on $\mathcal Y_b(k_v)$
by properness and $\Br\cO_v=0$.

By induction, applied to the image of $z$, choose
$x\in\mathcal B_0(k)\cap\mathcal V(k)$ satisfying the prescribed
conditions at $S$ and integral on
$\X\setminus(\mathcal Z\setminus\mathcal B)$ elsewhere.
We may impose the dense open at one place by
Lemma~\ref{lem:open-univ}. Writing $\bar x_v$ for the reduction of $x$ at $v\notin S$,
we have
\eqn{
 D=\{v\notin S:\bar x_v\in\mathcal Z(\F_v)\}
   =\{v\notin S:\bar x_v\in(\mathcal Z\cap\mathcal B)(\F_v)\}.
}
This set is finite.
In the fibre of $\mathcal L$ at the reduction the open
where $F_1$ avoids $\mathcal Z$ is geometrically integral
and nonempty. These statements spread out by constructibility.

We may apply Lemma~\ref{lem:uniform-objects} uniformly over
the objects of $\mathcal B$ over the residue fields. Indeed
stratify $\mathcal B$ so that on each stratum there is a
finite \'etale scheme atlas as in Lemma~\ref{lem:split-frobenius}.
Its frame bundle is an algebraic space and every residue field
object lifts to it by Hilbert 90. Stratify the frame bundles
by schemes and spread out these finitely many stratifications.
Apply Lemma~\ref{lem:uniform-objects} to the open of
$\mathcal L$ where $F_1$ avoids $\mathcal Z$ after pullback
to these schemes and then use Hensel's lemma.
Thus, enlarging $S$ before choosing $x$, we obtain
\eqn{
 m_v\in\mathcal L_x(k_v),\qquad F_1(m_v)\in\mathcal V(\cO_v)
                         \quad(v\in D).
} We may perturb $m_v$ into $\mathcal M_x$.

Use $s(x)$ at the remaining places. The resulting ad\`ele
of $\mathcal Y_x$ is orthogonal to $\Br\mathcal Y_x$.
Indeed after subtracting the evaluation at $s(x)$ every
class is killed by $n$, so the changes at $D$ preserve
all evaluations. On the other hand, the general member of
$\mathcal M_x$ gives a curve contained in $\mathcal V$.
At zero its value is $x$, and on
$(\PP^1\setminus\{0\})\times\mathcal M_x$ the inverse image
of $\mathcal Z$ has codimension at least two by smoothness
at each fixed parameter. Its projection has dimension less
than $\dim\mathcal M_x$.

Apply $\mathrm{CT}(\mathcal Y_x/k)$ and require the last
dense open at one place. We obtain $m\in\mathcal M_x(k)$
with $F(\PP^1,m)\subseteq\mathcal V$ and $F_1(m)$ integral
in $\mathcal V$ at $D$. The observation preceding the
proposition applied to $x,F_1(m)$ finishes the proof.
}

\subsection{Roots along a smooth quadric}

Let $q$ be a nondegenerate quadratic form on $k^{n+1}$,
$n\ge2$, and let $Q=(q=0)\subset\PP^n$. For $m\ge2$ put
\eqn{
         \X=\sqrt[m]{(\PP^n,Q)},\qquad
         g=(m,2),\quad a=m/g,\quad b=2/g .
}
For Darmon points on this pair see Mitankin, Nakahara and
Streeter \cite[\S6]{mns24quadric}, and for the comparison with
points of a root stack see Moerman
\cite[Propositions~8.2 and~8.5]{moerman24darmon}.
For $c\in k^*$ write
\eqn{
 W_c=\{(z,w)\in\A^{n+1}\times\A^1:q(z)=cw^m\}\setminus\{0\},
 \qquad t(z,w)=(t^a z,t^b w).
}
Colliot-Th\'el\`ene and Xu
\cite[Proposition~3.4 and Theorem~6.5(i)]{ctx13fibrations}
prove strong approximation off a place of isotropy for
these equations in the cases of the following lemma. We
keep the condition at this place up to the action at
infinity and allow the removal of an invariant closed set.

\lemm{\label{lem:quadric-rotation}
Suppose $n\ge3$ or $m$ is odd. For any invariant closed
subset $C\subset W_c$ of codimension at least two put
$W^0=W_c\setminus C$. Then
\eqn{
              \rescl{W^0(k)(\Gm)_\infty^+}=W^0(\Ak).
}
}
\pf{
By Proposition~\ref{pr:root-intersection} it suffices, for
each $d\ge1$, to approximate the image of a given ad\`ele on
\eqn{
 \mathcal V=[W^0/\Gm],\qquad
           t(z,w)=(t^A z,t^B w),\qquad (A,B)=(da,db).
}
Write $(\, ,\,)$ for the polar form of $q$, so that
$(e,f)=q(e+f)-q(e)-q(f)$. Enlarge the prescribed finite
set $S$ to include the infinite and dyadic places and all
places of bad reduction for $q,c$ and the models. At the
added places impose integrality on $\mathcal V$. At $S$ we
can perturb our lifts to have $w\ne0$. Along $w=0$ the set
$C$ cuts out a proper closed subset $C_\infty$ of $Q$.
After enlarging $S$ each remaining residue field has a
point of $Q$ outside $C_\infty$ and any one prescribed
hyperplane section, by the uniform Lang--Weil estimates.

Choose $w_0\in k^*$ close to the given coordinates at $S$.
When $n=2$ choose first two different finite places
$v_0,v_1\notin S$ and impose also
\eqn{
 \ord_{v_0}(w_0)=1,\qquad
 \ord_{v_1}(w_0)=0,\qquad
                 -\det(q)cw_0^m\in k_{v_1}^{*2}.
}
This is possible by weak approximation since $m$ is odd
in this case. Put $\lambda=cw_0^m$ and let $D$ be the set
of places outside $S$ where $w_0$ is not a unit.

The affine quadric $Y=(q(z)=\lambda)$ has the required
local points at $S$ by smoothness. At $v\in D$ take $t_v$
with $\ord_v(t_v^B w_0)>0$. Lift a point of
$Q\setminus C_\infty$ over the residue field to a primitive
vector $z'_v$ with $q(z'_v)=c(t_v^Bw_0)^m$, by Hensel's
lemma. Then $z_v=t_v^{-A}z'_v$ gives a point on $Y$ whose
image in $\mathcal V$ is integral. At the other finite
places outside $S$ the unimodular form contains a hyperbolic
plane and represents $\lambda$ integrally. Hasse--Minkowski
on the projective closure and density of the affine open
give $Y(k)\ne\varnothing$.

For $n\ge3$ choose $z\in Y(k)$ approximating the local
points at $S\cup D$ by rationality. For $n=2$ we require
also that $z$ be integral away from $S\cup D\cup\{v_1\}$.
At $v_0$ take $t_{v_0}=1$ and write $q=xy+\epsilon u^2$
integrally with the first isotropic line reducing outside
$C_\infty$. We may choose
\eqn{
                 (x,y,u)=(x,\lambda/x,0),\qquad
                              x\in\cO_{v_0}^* .
}
Put $\Delta=-\lambda\det(q)$. Since $\ord_{v_0}(\Delta)=m$
is odd, $\Delta$ is a nonsquare both in $k$ and in $k_{v_0}$.
By \cite[Proposition~4.1]{ctx13fibrations} restriction gives
\eqn{
 \Br Y/\Br_0Y\xra{\sim}
      \Br Y_{k_{v_0}}/\Br_0Y_{k_{v_0}}\simeq\Z/2 .
}
The local generator is $(x,\Delta)$ as in the proof of
\cite[Lemma~4.3]{ctx13fibrations}. Both invariants
occur with this same projective reduction, by taking square
and nonsquare units. We can therefore arrange orthogonality
to $\Br Y$ without changing the conditions on $\mathcal V$.
Apply \cite[Proposition~4.5]{ctx13fibrations} off $v_1$.
In either case we take $(z,w_0)\in W^0(k)$, as we may
impose this open condition at one place.

Let $E$ be the remaining finite set of places outside
$S\cup D$ where the image of $(z,w_0)$ is not integral on
$\mathcal V$. We move $z$ by rotations of a single
nondegenerate plane $H\subset k^{n+1}$, acting trivially
on $H^\perp$. First we choose the plane locally at each
$v\in E$.

If $n\ge3$ or $v=v_1$ in the ternary case, $z^\perp$
contains an isotropic vector. Indeed $q(z)$ is a unit, and
by Witt's theorem we may check this on an integral vector
of the same norm. Its orthogonal complement is unimodular
of rank at least three, or is a split binary form by the
choice of $v_1$. Take a primitive integral isotropic vector
in $z^\perp$. On the punctured isotropic cone the function
$e\mapsto(z,e)$ is smooth there since $q(z)\ne0$.
We may therefore perturb the vector on this cone to a
primitive $e$ such that
\eqn{
               (z,e)\ne0,\qquad \ord_v((z,e))\in A\Z.
} At any other
place of $E$ in the ternary case, $z$ is integral of unit
norm. Take a primitive isotropic $e$ with $(z,e)$ a unit,
by reduction and lifting.

Now take an integral isotropic $f$ with $(e,f)=1$ and
reduction outside $C_\infty$, using the choice of $S$
and rescaling. In the plane spanned by $e,f$ take the
rotation sending $e,f$ to $\varpi_v^N e,\varpi_v^{-N}f$,
respectively. Its $A$th power sends
\eqn{
 z=(z,f)e+(z,e)f+z^\perp_H
 \quad\text{to}\quad
 \varpi_v^{NA}(z,f)e+\varpi_v^{-NA}(z,e)f+z^\perp_H .
}
For $N$ large the least valuation of the coordinates is
$\ord_v((z,e))-NA<0$, divisible by $A$. Scaling by
$\varpi_v^{N-\ord_v((z,e))/A}$ in the action defining
$\mathcal V$ gives a primitive vector reducing to the
line of $f$, with last coordinate reducing to zero.
Thus the rotated point is integral on $\mathcal V$.

We choose $H$ over $k$ close to these local planes. The
conditions just obtained persist, since the rotation
groups form a smooth family on the open of nondegenerate
planes. The Grassmannian is rational, so we may in addition
take $H$ general. Over $\kb$ the locus
$C_0=\{y:(y,w_0)\in C\}$ has dimension at most $n-2$, by
invariance and transitivity of scaling on the nonzero last
coordinates. Since $z\notin C_0$, planes containing $y-z$
for some $y\in C_0$ form a set of dimension at most
\eqn{
                 n-2+n-1<2(n-1).
}
We may thus assume $(z+H)\cap C_0=\varnothing$. We may
also assume that the two isotropic lines of $H$ avoid
$C_\infty$ and are not orthogonal to $z$. Indeed a general
plane is spanned by two general points of $Q$.

The torus $\mathrm{SO}(H)$ has a smooth compactification
$P\simeq\PP^1_k$ with boundary a pair of geometric points
$D_H$. The map
\eqn{
   \mathrm{SO}(H)\longrightarrow\mathcal V,\qquad
                         r\longmapsto[r^A z,w_0]
}
extends to $P$. In split coordinates $r$ acts on the two
isotropic lines by $t,t^{-1}$. The vector $r^A z$ has poles
of order exactly $A$ at both ends. With the line bundle
$\cO_P(D_H)$ it gives sections of its $A$th power, and
$w_0$ gives a section of its $B$th power. At the two ends
the vector gives the respective isotropic lines. Our choice
of $H$ therefore gives a morphism to the indicated open.
It extends over the integers outside a finite set containing
$S\cup D\cup E$. By weak approximation on $P$ take a
rational parameter close to the chosen rotations at $E$
and to the identity at the other places of this finite set.
Properness of the model of $P$ supplies integrality at all
remaining places. This proves the lemma.
}

\thm{\label{th:quadric-root}
The stack $\X=\sqrt[m]{(\PP^n,Q)}$ is geometrically rationally
connected and satisfies~\eqref{eq:property-P} for all $n\ge2$
and $m\ge2$. If $m$ is odd, for every open
$\mathcal U\subseteq\X$ with complement of codimension at
least two we have
\eqn{
                   \rescl{\mathcal U(k)}=\mathcal U(\Ak).
}
}
For $m=2$ the geometric cover is a quadric and one can
also apply Theorem~\ref{th:flag-tower} to its forms.
For fixed $m$ and $n$ sufficiently large the assertion
on~\eqref{eq:property-P} follows from
Theorem~\ref{th:weighted-ci-purity} applied to the cover
of Example~\ref{eg:root-fano}. We give an argument uniform
in $m$ for every $n\ge2$.

\pf{
Put $\mathcal Y_c=[W_c/\Gm]$. As in
Example~\ref{eg:root-fano}, $\mathcal Y_1\to\X$ is a
$\mu_g$-torsor. On $\mathcal Y_c$ the sections $z$ of
$\cO(a)$ give the map to $\PP^n$, and its lift to $\X$
is given by $(\cO(b),w)$ with the isomorphism
$\cO(b)^{\otimes m}\simeq\cO(a)^{\otimes 2}$ multiplied
by $c$, so that $w^m$ maps to $q(z)$. For even $m$
the component character is
$(\lambda,\nu)\mapsto\lambda/\nu^{m/2}$, and the involution
is $(z,w)\mapsto(-z,w)$. The twists are the $\mathcal Y_c$
for $c\in k^*/k^{*2}$, by sending $z$ to $z/\sqrt c$.
For odd $m$ we use only $c=1$.

Over $\kb$ write $q=xy+q'(u)$. Normalize $x=1$ at two
general points and interpolate $u,w$ linearly in $t$ at
$0,1$. Add $t^{N-1}(t-1)u_*$ to $u$, where $q'(u_*)\ne0$,
$N\ge2$ and $2N>m$. Put $y=cw^m-q'(u)$. After $t=s^a$
these polynomials give sections on $\PP^1$ of the powers
$a,b$ of $\cO(2N)$ for $z,w$, respectively. The section
$y$ is nonzero at infinity. This family gives the required
dominant evaluation on $\mathcal Y_c$, hence on $\X$.

Suppose first $n\ge3$ or $m$ odd. On $\bar W_c$ the divisor
$x=0$ is integral and reduced. Indeed $cw^m-q'(u)$ is
irreducible by Eisenstein at a simple factor of $q'$ for
$n\ge3$, and by coprimality of $2,m$ in the remaining
case. The complement is $\Gm\times\A^n$. Its units modulo
constants are generated by $x$, of order one along the
divisor. The divisor sequence gives constant units and
trivial Picard group on $\bar W_c$. Its Brauer group
vanishes by restriction to the complement. Its fundamental
group is trivial since every connected finite \'etale cover
of the complement is a Kummer cover in $x$, ramified at
$x=0$ unless trivial.

It follows from the $\Gm$-torsor that
$\pi_1^{\et}(\ol{\mathcal Y}_c)=1$ and
$\Pic\ol{\mathcal Y}_c=\Z[\cO(1)]$. Also
$H^2(\bar W_c,\mu_r)=0$ for every $r$. By the Gysin
sequence of the frame bundle, $H^2(\ol{\mathcal Y}_c,\mu_r)$
is generated by the class of $\cO(1)$, so
$\Br\ol{\mathcal Y}_c=0$. Thus the covers in
\eqref{eq:torsor-fixed} are the above twists. The exponent
of the geometric Brauer group of the cover is one, so the
universal gerbe in that diagram is the identity. The
universal torsors are $W_c$ by Hilbert 90. Apply
Lemma~\ref{lem:quadric-rotation} and Theorem~\ref{th:fixed-torsor}.
For odd $m$ every adelic object on $\mathcal U$ lifts to
the corresponding open of $W_1$, by Hilbert 90 and
triviality of line bundles over the local integer rings.
This gives the last equality.

Suppose $n=2$ and $m=2h$. We have
\eqn{
 \mathcal Y_c=\sqrt[h]{(P,D)},\qquad
       P=(q(z)=cr^2)\subset\PP^3,\qquad D=(r=0),
}
by putting $r=w^h$.
Over $\kb$ the two rulings have classes $A_1,A_2$ and
the complement of $D$ is an affine line bundle over
$\PP^1$. Hence $\ol{\mathcal Y}_c$ is simply connected
with trivial Brauer group by restriction to this open, and
for the reduced inverse image $R$ of $D$ we have
\eqn{
 \Pic\ol{\mathcal Y}_c=
       \langle A_1,A_2,R\mid hR=A_1+A_2\rangle .
}
Indeed a line bundle with trivial weight along $R$ descends
to $P$. Thus again the universal gerbe in~\eqref{eq:torsor-fixed}
is the identity. If $h=1$, each $\mathcal Y_c=P$ is a flag
variety and satisfies~\eqref{eq:property-P} by
Theorem~\ref{th:flag-tower}. Use Theorem~\ref{th:fixed-torsor}
first on each $P$ to obtain the required density on its
universal torsors and then on $\X$.

Suppose $h\ge2$. We may assume $P(\Ak)\ne\varnothing$, since otherwise
there is nothing to approximate over this twist. Thus
$P(k)\ne\varnothing$ by Hasse--Minkowski. For the quadratic
\'etale algebra $l$ of the rulings we have
$P\simeq\Res_{l/k}\PP^1_l$, since the varieties of lines
of the two rulings have points over $l$ through our point.
The divisor $D$ is given by a nondegenerate hermitian form
$H$ on $l^2$. In fact sections of the norm of $\cO(1)$
are the bilinear forms of bidegree $(1,1)$ fixed under
conjugation and interchange of the two factors.

Take the torus and the family of torsors
\aln{
 T&=\{(\alpha,\lambda)\in\Res_{l/k}\Gm\times\Gm:
                          N_{l/k}(\alpha)=\lambda^h\},\\
 Z_e&=\{(v,t):H(v,v)=e t^h\},\qquad
              (\alpha,\lambda)(v,t)=(\alpha v,\lambda t).
}
Here $e\in k^*$ and we omit the loci where either geometric
vector in $v$ is zero. These are all the universal torsors.
Indeed the frames of the two rulings and the root give
$Z_1$, with character group the displayed Picard lattice.
All twists are obtained by varying $e$ by Hilbert 90
applied to the sequence defining $T$. This is the frame
calculation of Proposition~\ref{pr:hermitian-root} with $h$
in place of $2$.

The quadratic form $H(v,v)$ has rank four over $k$. The
omitted loci have codimension two in the punctured cone,
and $T$ contains the scalar torus of weights
$h/(h,2),2/(h,2)$. Thus Lemma~\ref{lem:quadric-rotation}
with $n=3$ applies to every $T$-invariant open as in
Theorem~\ref{th:fixed-torsor}. This proves the assertion
also for $n=2$ and even $m$.
}

\subsection{Root stacks and lines with prescribed contact}

\subsubsection{Square roots along a smooth cubic}

Let $D=(F=0)\subset\PP^n_k$ be a smooth cubic hypersurface,
$n\ge4$. Denote by $H_p$ the tangent hyperplane to $D$ at $p$.
Put
\eqn{
 \X=\sqrt[2]{(\PP^n,D)},\qquad
 L=\cO_\X(R)\otimes\cO_{\PP^n}(-1),\qquad
 \mathcal Q_m=\sqrt[m]{L/\X}\quad(m\ge1),
}
where $R$ is the reduced inverse image of $D$ and we omit
pullback in the notation for line bundles.

\thm{[see Theorem~\ref{th:intro-cubic-root}]\label{th:cubic-root}
Suppose that $D$ satisfies weak approximation and that
\eq{\label{eq:cubic-polar}
 (\PP^n\setminus D)(k_v)\subseteq
                 \bigcup_{p\in D(k_v)}H_p(k_v)
                      \qquad\text{for every place }v.
}
Then $\X$ satisfies~\eqref{eq:property-P}. More precisely,
for every $m\ge1$ and every open $\mathcal V\subseteq\mathcal Q_m$
with complement of codimension at least two we have
\eqn{
                    \rescl{\mathcal V(k)}=\mathcal V(\Ak).
}
If $k$ is totally imaginary, the conclusions hold for $n\ge22$.
For $k$ totally imaginary and $n\ge13$ it suffices to
assume~\eqref{eq:cubic-polar} at the finite places with
$\abs{\F_v}\le293$.
}

\pf{
For the numerical assertions and $x\notin D$, it suffices
to find a common nontrivial zero in $p$ of
\eqn{
                     F(p)=0,\qquad dF_p(x)=0.
}
The second form is quadratic. At a finite place its anisotropic
part has dimension at most four. Thus for $n+1\ge23$ it
vanishes on a vector subspace of dimension at least $10$,
on which the cubic has a nontrivial zero by Lewis's theorem
(see \cite[p.~612]{zahid11}). For $n+1\ge14$ and
$\abs{\F_v}>293$ apply \cite[Theorem~1 of the arXiv version]{zahid11}
to the two forms. At a complex place the assertion is clear.
In particular~\eqref{eq:cubic-polar} holds under either of
the numerical hypotheses with the stated local conditions.
It implies $D(\Ak)\ne\varnothing$, and weak approximation
in these two cases follows from \cite[Theorem~1.3]{tianzhang18}.

By Example~\ref{eg:root-fano} and the proof of
Corollary~\ref{cor:weighted-ci}, $\X$ is geometrically
rationally connected and
\eqn{
      \pi_1^{\et}(\bar\X)=1,\qquad
      \Br\bar\X=0,\qquad \Pic\bar\X=\Z[L].
}
Indeed the two weights are $2,3$ and $L$ has weight one.
Thus $\mathcal Q_m$ is a universal $m$-gerbe with band
$\mu_m$. By Proposition~\ref{pr:universal-m} any other such
gerbe differs from it by a class in $H^2(k,\mu_m)$. If it
has adelic objects, the class is locally zero since the
pullback of $\mathcal Q_m$ by any field-valued object is
neutral. Apply Brauer--Hasse--Noether. Thus the assertion
on the $\mathcal Q_m$ implies~\eqref{eq:property-P} by
Theorem~\ref{th:intrinsic-gerbes}.

Write $\mathcal V$ as the inverse image of $\PP^n\setminus Z$,
where $\codim_{\PP^n}Z\ge2$. We shall use lines $\ell$
through $p\in D(k)$ in $H_p$ not contained in $D$. For such
a line we have $D|_\ell=2p+q$ with $q\in\ell(k)$, possibly
$q=p$. On $\mathcal C=\sqrt[2]{(\ell,q)}$ denote by $B$
the reduced divisor over $q$. The divisor $p+B$ gives a map
$f:\mathcal C\to\X$ above the inclusion of $\ell$. Since
$\cO_\ell(p)=\cO_\ell(1)$, we have
\eqn{
   f^*L\simeq\cO_{\mathcal C}(B),\qquad
   \mathcal C\simeq\mathcal P(1,2),\qquad
   \mathcal C\times_\X\mathcal Q_m\simeq\mathcal P(m,2m).
}
Indeed on $\mathcal P(1,2)$ the two sections of weight two
given by the square of the first coordinate and the second
coordinate give the coarse map, with $B$ cut out by the
first coordinate. Taking the $m$th root of $\cO(1)$ multiplies
both weights by $m$.

\smallskip
Take a basic neighbourhood in $\mathcal V(\Ak)$ with
conditions at $S$ and integrality elsewhere. Enlarge $S$,
keeping integrality at the added places, so that $2m$ is
invertible outside $S$, $D$ has smooth reduction and $Z$
has codimension at least two on each remaining fibre.
We use the models given by the same root constructions.
Enlarging $S$, we may assume that
\eqn{
               (L\setminus(D\cup Z))(\F_v)\ne\varnothing
                                      \quad (v\notin S)
}
for every hyperplane $L$ over $\F_v$ and every line $L$
over $\F_v$ not contained in $D\cup Z$. Indeed
no hyperplane is contained in this union. On each of these
linear spaces one of a fixed set of homogeneous equations
for the union restricts to a nonzero form, of degree bounded
independently of the space and of $v$.

At $S$ we may perturb the given objects to lie off $D$.
Indeed the punctured cone $z^2=F(x)$ is a smooth atlas for
$\mathcal Q_m$ with weights $2m,3m$, to which every local
object lifts by Hilbert 90. Their neighbourhoods then
project onto neighbourhoods $\Omega_v$ of points $x_v$ of
$\PP^n\setminus(D\cup Z)$, since over this open the projection
is a gerbe of roots of a line bundle. Choose $p_v\in D(k_v)$
with $x_v\in H_{p_v}$ by~\eqref{eq:cubic-polar}.
By weak approximation take a general $p\in D(k)$ close to
the $p_v$. Then $H_p(k_v)$ still meets $\Omega_v$, since
the family of tangent hyperplanes is a projective bundle
over $D$. We may further require
\eqn{
               p\notin Z,\qquad \codim_{H_p}(H_p\cap Z)\ge2 .
} Indeed the tangent hyperplanes
have no common geometric point $z$, since otherwise the
quadric $dF_p(z)$ would vanish identically in $p$, contrary
to smoothness of $D$.

Let $P\simeq\PP^{n-2}$ parametrize the lines through $p$
in $H_p$ and let $E\subset P$ parametrize those contained
in $D$. We claim that $\codim_P E\ge2$. In coordinates
with $p=[1:0]$ on $H_p$ write
\eqn{
                       F|_{H_p}=sA(u)+B'(u)
}
with $A$ quadratic and $B'$ cubic. The Gauss map is finite
since it pulls back $\cO(1)$ to $\cO_D(2)$. Its differential
has full rank at a general point in characteristic zero,
so $A\ne0$. The singular locus of $D\cap H_p$ is finite,
being contained in a fibre of the Gauss map. A reducible or
nonreduced hypersurface in $H_p$ would have singular locus
of dimension at least $n-3$. Thus $A,B'$ have no common
factor over $\kb$. This proves the claim since $E$ is cut
out by $A=B'=0$. Moreover a general line parametrized by $P$
misses $Z$, by projection of $H_p\cap Z$ from $p$.

Over the local integer rings outside $S$ use the extensions
of $p,H_p$, the corresponding projective bundle of directions
and the open of lines not contained in the cubic on each
fibre. The latter is a model of $P\setminus E$. At every
$v\notin S$ it has an integral point, by taking a line
from the reduction of $p$ to a point outside $D\cup Z$ and
lifting its direction. At the finitely many such places
where $p$ reduces into $Z$, prescribe this reduction of
the direction. At $S$ require that the line meet $\Omega_v$.
This is a nonempty open condition by projection from $p$.
At one of these places require also that the line miss $Z$.

By Theorem~\ref{th:positive} applied to projective space
with its scalar presentation, $P\setminus E$ satisfies
strong approximation at all places, since $H^1(k_v,\Gm)=1$.
We obtain a line $\ell$ satisfying the above conditions.
At every $v\notin S$ its reduction is contained in neither
$D$ nor $Z$. For $Z$ this follows from the condition at the
places where $p$ reduces into $Z$, and from $p\in\ell$ at
the other places.

Thus the morphism constructed above factors as
\eqn{
 \mathcal P(m,2m)\longrightarrow\mathcal V\hra\mathcal Q_m.
} At $S$ its image
meets the prescribed neighbourhoods since over $\ell\setminus D$
it is the base change of the inclusion of the line.
At every $v\notin S$ a residue point of the line outside
$D\cup Z$ lifts to an integral point of the line off that
union. It lifts further to an integral object of $\mathcal V$
since line bundles over $\cO_v$ are trivial. Its generic
fibre comes from $\mathcal P(m,2m)(k_v)$. Impose this last
open condition of integral image at the finitely many places
outside $S$ where the map has not been spread out over the
chosen models. Elsewhere integral objects of the weighted
line suffice. Lemma~\ref{lem:weighted-density} now gives
the required rational object.
}

\subsubsection{Higher orders of contact}

Let $m\ge5$, $n\ge m(m-1)/2+1$ and put $r=n-m$.
For a hypersurface $D=(F=0)$ of degree $m+1$ in $\PP^n$
consider
\eqn{
 T=\{(p,\ell):p\in\ell,\ \ord_p(F|_\ell)\ge m\},
 \qquad
 I_x=\{p\in\PP^n:F(p+tx)\equiv0\bmod t^m\}.
}
We include in $T$ the lines contained in $D$. Write $T_p$
for the fibre over $p\in D$. Away from $p=x$ the second
scheme parametrizes the flags in $T$ with $\ell$ passing
through $x$, by taking $\ell=px$.

\lemm{\label{lem:contact-flags}
For $F$ in a nonempty Zariski open of the space of forms
over $\Q$ the following assertions hold geometrically.
\enmt{[(i)]
\item $D$ and $T$ are smooth and integral. On a dense open
of $T$ we have $D|_\ell=mp+q$ with $p\ne q$.
\item For every $p\in D$ and $x\in\PP^n$ the schemes
$T_p\subset\PP^{n-2}$ and $I_x\subset\PP^n$ are integral
normal complete intersections of dimension $r$ and of
multidegrees $(2,\ldots,m-1)$ and $(2,\ldots,m+1)$,
respectively. They are smooth for general $p$ and $x$,
respectively.
}
For the assertion on all the $I_x$, apart from generic
smoothness, the exceptional forms are contained in a closed
cone over $\Z$ of codimension at least two in every fibre.
}

\pf{
We first work over an algebraically closed field of arbitrary
characteristic. Fix $x=[1:0:\cdots:0]$. For $I_x$ the $m$
equations are the coefficients of $t^j$, $0\le j<m$,
of degrees $m+1-j$ in $p$. We bound the locus of forms
for which their differentials have rank less than $m$ on
a closed subset of $I_x$ of dimension at least $r-1$.

Mark four points $p_i=[b_i:u_i]$ on such a component, with
the $u_i$ linearly independent. This is possible since
projection from $x$ lowers the dimension by at most one and
$r\ge6$. The choices have dimension at least $4(r-1)$.
At each point fix a projective linear dependence of the
differentials. Take coordinates $(X_0,U_1,\ldots,U_n)$
with $u_i$ the $i$th coordinate vector. The monomials
\eqn{
 X_0^h U_i^{m+1-h},\qquad 0\le h<m ,
}
give $4m$ independent conditions on the values, since
translation by $b_i$ on polynomials of degree less than $m$
is invertible. In each direction $U_j$, $j\ne i$, use
\eqn{
 X_0^h U_i^{m-h}U_j,\qquad 0\le h<m .
}
These do not affect the values. By the same translation
the given dependence imposes one condition in each such
direction. The lists overlap only for $h=m-1$, once for
each pair of marked points. Thus we have at least
$4(n-1)-6$ further independent conditions. Here we have
not used the derivative in the $X_0$ direction.

Allowing the points and the dependences to vary and
subtracting the dimension of the choices on each bad fibre
gives codimension at least
\eqn{
 4m+4(n-1)-6-4n-4(m-1)+4(r-1)=4r-10 .
}
Allowing $x$ to vary leaves $3n-4m-10\ge3$. The exceptional locus
is closed over $\Z$ by upper semicontinuity of fibre
dimension for the projective rank locus and properness
of the space of $x$. In particular the estimate holds
also in the residue characteristics dividing $m(m+1)$.

For $T_p$, fix $p$ and a nonzero differential at $p$, with
$F(p)=0$. On the projective space of tangent directions
the coefficients of orders $2,\ldots,m-1$ are arbitrary
independent forms of those degrees. Use four independent
directions as above. The values impose $4(m-2)$ conditions
and the dependences at least $4(n-2)-6$, the only possible
overlap coming from the quadric. The corresponding bound is
\eqn{
 4(m-2)+4(n-2)-6-4(n-2)-4(m-3)+4(r-1)=4r-6 .
}
Varying $p$ subject to $F(p)=0$ costs at most $n-1$.
We henceforth take $F$ general in characteristic zero.

In either case every component has dimension at least $r$,
and a component of larger dimension would be contained in
the rank locus. Thus we have complete intersections, regular
in codimension one, hence normal. They are connected by
connectedness of projective complete intersections of
positive dimension, hence integral. In particular no $I_x$
is contained in a hyperplane. This deduction for $I_x$
works in every characteristic outside the indicated cone.

Over the flag variety the $m$ conditions on $F$ are
independent linear equations. Hence $T$ is smooth for
general $F$ by generic smoothness. It is integral since
$D$ and all fibres are integral of the indicated dimensions
and $T$ has pure dimension $n-1+r$. Contact of order at
least $m+1$ imposes one more independent condition, so is
not dense. Apply generic smoothness to $T\to D$ and to
the universal line over $T$ mapping to $\PP^n$. Over
$\PP^n\setminus D$ the fibres of the latter map are the
$I_x$. This proves the lemma.
}

\thm{[Lines with prescribed contact, cf.~Theorem~\ref{th:intro-contact-root}]\label{th:contact-root}
Let $F$ be as in Lemma~\ref{lem:contact-flags} over a
number field $k$. Suppose that for every $v$ we have
\eq{\label{eq:contact-local}
 \ol{\bigcup_{\substack{(p,\ell)\in T(k_v)\\
                  D|_\ell=mp+q,\ q\ne p}}\ell(k_v)}
                                    =\PP^n(k_v).
}
Put $\X=\sqrt[m]{(\PP^n,D)}$ and
$\mathcal Q_e=\sqrt[e]{L/\X}$, where
$L=\cO_\X(R)\otimes\cO_{\PP^n}(-1)$ and $R$ is the
reduced divisor over $D$. Assume Conjecture~\ref{conj:classicalct}
over $k$.
\enmt{[(i)]
\item For every $e\ge1$ we have
$\rescl{\mathcal Q_e(k)}=\mathcal Q_e(\Ak)$.
Conjecture~\ref{conj:stackct} holds for every finite gerbe
over $\X$.
\item If $n\ge m(m+3)/2$, then for every open
$\mathcal V\subseteq\mathcal Q_e$ with complement of
codimension at least two we have
$\rescl{\mathcal V(k)}=\mathcal V(\Ak)$.
In particular $\X$ satisfies~\eqref{eq:property-P}.
}
}

\pf{
The pair $(\PP^n,(1-1/m)D)$ is klt and log Fano. Thus
$\X$ is geometrically rationally connected by
\cite[Theorem~6.1]{chentseng26} as in the proof of
Proposition~\ref{pr:four-lines}. The same holds for the
finite gerbes by Lemma~\ref{lem:rc-steps}. By the quotient
description in Example~\ref{eg:root-fano}, which is independent
of~\eqref{eq:root-fano}, $\mathcal Q_e$ is the quotient
of the punctured cone $z^m=F(x)$ by $\Gm$ with weights
$em,e(m+1)$ on $x,z$. The argument at the vertex in
Proposition~\ref{pr:four-lines} gives $\pi_1^{\et}(\bar\X)=1$.
Writing $H$ for the hyperplane class, $H,R$ generate
$\Pic\bar\X$ by restriction off $D$. By the definition of the root stack we have
\eqn{
                    mR=(m+1)H.
}
Since $(m,m+1)=1$ and $H$ has infinite order by descent to
the coarse space, we have $\Pic\bar\X=\Z[L]$. Also $\Br\bar\X=0$ by
Lemma~\ref{lem:stack-res}, since
$\Br(\PP^n_{\kb}\setminus\bar D)=0$ by purity and
$H^1(\bar D,\Q/\Z)=0$. Thus the reduction to the
$\mathcal Q_e$ by Proposition~\ref{pr:universal-m} and
Theorem~\ref{th:intrinsic-gerbes} is the same as in the
proof of Theorem~\ref{th:cubic-root}.

The varieties $D$ and the smooth $T_p$ are Fano since
$m+1<n+1$ and $\sum_{j=2}^{m-1}j<n-1$. In (ii) the smooth
$I_x$ are also Fano since $\sum_{j=2}^{m+1}j<n+1$.
These smooth complete intersections have dimension at least
three. They are geometrically rationally connected by
\cite[Theorem~0.1]{kmm92}, and their
Brauer groups are constant by Lefschetz, Kummer and
Hochschild--Serre. We may therefore use the Hasse principle
and weak approximation on them.

For $D|_\ell=mp+q$ as in~\eqref{eq:contact-local} let $B$
be the reduced divisor over $q$ on $\mathcal C=\sqrt[m]{(\ell,q)}$.
The divisor $p+B$ gives a map $f:\mathcal C\to\X$ with
$f^*L=\cO_{\mathcal C}(B)$. As in the cubic case,
\eq{\label{eq:contact-line}
 \mathcal P(e,em)\simeq\mathcal C\times_\X\mathcal Q_e
                                      \longrightarrow\mathcal Q_e
}
is the pullback of the inclusion of the line off $D$.

For (i) take a basic neighbourhood with conditions at $S$
and integrality elsewhere. Enlarge $S$ as necessary before
making the global choices, imposing integrality at the added
places. Use the indicated models outside $S$, with $D$
smooth and $em$ invertible. By Hilbert 90 applied to the punctured cone
we may perturb the local objects at $S$ to lie off $D$.
The neighbourhoods then project onto neighbourhoods
$\Omega_v$ in $(\PP^n\setminus D)(k_v)$.

Outside $S$ we may suppose that every geometric fibre $T_p$
is integral of dimension $r$, by spreading out. For
$p\in D(\F_v)$ the smooth locus of $T_p$ has an $\F_v$-point
by uniform Lang--Weil \cite[Theorem~1]{lw54}, after increasing
$S$. By smooth lifting for the complete intersection equations,
\eqn{
              T_p(k_v)\ne\varnothing\qquad
                       (p\in D(k),\ v\notin S).
} At $S$ choose flags as
in~\eqref{eq:contact-local} with $\ell(k_v)$ meeting $\Omega_v$.
We may take the points of contact in the open over which
$T\to D$ is smooth, since $T$ is smooth and integral and
meeting $\Omega_v$ is open on $T(k_v)$. By weak approximation
on $D$ take a general $p\in D(k)$ close to these points.
The flags deform with $p$ by smoothness. Now $T_p$ is smooth
with points everywhere. By weak approximation on $T_p$ take
a line over $k$ with the prescribed local conditions and
exact order $m$ at $p$.

It remains to impose integrality at the finitely many
$v\notin S$ where~\eqref{eq:contact-line} need not extend
to the models. Take a basis $a,b$ of the saturated lattice
of $\ell$ at $v$ with $[a]=q$. Since $q$ is simple,
for $\ord_v t$ sufficiently large we have
\eqn{
               \ord_v F(a+tb)=\ord_v(dF_a(b))+\ord_v t .
}
Choose the right hand side divisible by $m$. Then $[a+tb]$
lifts to an integral object of $\X$, and further of
$\mathcal Q_e$ since $\Pic\cO_v=0$. Its generic fibre
comes from~\eqref{eq:contact-line}. At $S$ this map meets
the prescribed neighbourhoods by construction. Elsewhere
integral objects of the weighted line suffice. Apply
Lemma~\ref{lem:weighted-density}.

For (ii) write $\mathcal V$ as the inverse image of
$\PP^n\setminus Z$, where $Z$ is reduced. Put
\eqn{
        Z'=Z\setminus Z_{\rm sm},\qquad
        \dim Z'<\dim Z\le n-2\quad (Z\ne\varnothing).
}
We argue by induction on $\dim Z$, the case $Z=\varnothing$
being (i).
Enlarge $S$ as above so that outside $S$ the geometric
$I_x$ are integral complete intersections of dimension $r$,
$D$ is smooth and $Z\setminus Z'$ is smooth on the models.
We may also require the following over $\F_v$ for every
$v\notin S$.
\enmt{[(a)]
\item For each $x\in\PP^n(\F_v)$ the smooth locus of $I_x$
has a rational point different from $x$ outside any two
given hyperplanes.
\item Every line defined over $\F_v$ and not contained in
$D\cup Z$ has a rational point outside $D\cup Z$.
}

Assertion (a) follows from nondegeneracy and uniform
Lang--Weil, and (b) from the bounded degrees of the equations.

For general $x\notin D\cup Z$ a general flag in $I_x$
gives a line disjoint from $Z$. Indeed, for fixed $z\in Z$
the flags with $z\in\ell$ have dimension at most $r$, using
$I_z$ for $p\ne z$ and $T_z$ for $p=z$. Adding a mark $x$
on the line gives dimension at most $n-2+r+1$, so over
general $x$ such flags have dimension at most $r-1$.
The general flag also has exact order $m$ by
Lemma~\ref{lem:contact-flags}.

At $S$ choose local objects and flags as in (i), now off
$D\cup Z$ at the marked point. We may take the evaluation
from the universal line to $\PP^n$ smooth there, by
perturbation on the smooth integral universal line.
Thus we can shrink the prescribed neighbourhoods so that
the flags persist for every point in their projections.
Apply induction with $Z'$ to obtain a rational object of
$\mathcal Q_e$ with general image $x$, satisfying these
conditions and avoiding $Z'$ on reduction outside $S$.
We can impose a dense Zariski open condition at one place.
In particular $I_x$ is smooth and has points at $S$.

At the finitely many $v\notin S$ where $x$ reduces to
$\bar x\in Z$, choose a smooth residue point of $I_{\bar x}$
different from $\bar x$ outside the projective tangent space
of $Z$ at $\bar x$ and, if $\bar x\in D$, outside the
tangent hyperplane of $D$. This choice lifts to $I_x(k_v)$
and ensures that the reduced line is contained in neither
$Z$ nor $D$. At the other places outside $S$ we have local
points of $I_x$ by the same lifting argument. By weak approximation take a general $p\in I_x(k)$
satisfying the conditions at $S$ and the finitely many
residue conditions. For the resulting line $\ell$ we have
\eqn{
      \ell\cap Z=\varnothing,\qquad
      \bar\ell_v\not\subseteq D\cup Z
              \quad(v\notin S,\ \bar x_v\in Z),
}
where the bars denote reduction at $v$. Where $x$ reduces into $Z$,
use a residue point of the line outside $D\cup Z$ to obtain
an integral lift. At every other place outside $S$ use
the rational object over $x$, integral there by construction.
As in (i), imposing the finitely many necessary conditions
on~\eqref{eq:contact-line} and applying
Lemma~\ref{lem:weighted-density} proves the assertion.
}

\prop{\label{pr:contact-local}
For $F$ as in Lemma~\ref{lem:contact-flags}, condition
\eqref{eq:contact-local} at $v$ is equivalent to
$I_x(k_v)\ne\varnothing$ for every $x\in(\PP^n\setminus D)(k_v)$.
It holds at almost all places.
Over every totally imaginary number field the forms satisfying
the lemma and~\eqref{eq:contact-local} at all places are
Zariski dense in the space of forms.
}

\pf{
The image on local points of the universal line over $T$
is closed by properness. Thus~\eqref{eq:contact-local}
implies the assertion on the $I_x$. Conversely, given
a point of $I_x(k_v)$ for $x\notin D$, perturb the corresponding
flag with marked point $x$ on the smooth integral universal
line to obtain exact contact and a point arbitrarily close
to $x$. At a complex place existence is clear. Write $A$
for the affine space of forms and $B\subset A$ for the
closed cone in Lemma~\ref{lem:contact-flags}. For $F$ integral
at $v$ with reduction outside $B$ and $\abs{\F_v}$ sufficiently
large in terms of $m,n$, uniform Lang--Weil gives a smooth
point of $I_{\bar x}$ different from $\bar x$ over $\F_v$.
Lifting it gives~\eqref{eq:contact-local}.

We give a local construction valid also for the small
residue fields. Let $\pi$ be a uniformizer. Write the
variables in two groups $a,b$ each of size at least $m+1$,
possible since $n+1\ge2(m+1)$. We first construct $m+1$
forms $G_0,\ldots,G_m$ of degree $m$ on either group over
$\F_v$ such that, for every nonzero vector $u$ in the group
over $\F_v$, there is a vector $w$ independent of $u$ with
\eq{\label{eq:contact-span}
    \langle G_j(w+tu):0\le j\le m\rangle_{\F_v}
                                   =\F_v[t]/(t^m).
}
Partition the coordinates into pairs and at most one triple.
For $G_j$ add the following forms on the blocks. On a pair
$(s,y)$ take $s^{m-j}y^j$. On a triple $(s,y,z)$ take
$s^{m-j}Q_j(y,z)$, where
\eqn{
 Q_0=1,\qquad Q_1=y,\qquad Q_m=y^m+y^{m-1}z ,
}
and for $2\le j<m$ take a homogeneous irreducible binary
form $Q_j$ of degree $j$, monic in $y$.

Support $w$ on a block where $u$ is nonzero. All other
blocks contribute zero modulo $t^m$. On a pair take any
independent vector, since the binary monomials give all
polynomials of degree at most $m$ on the line. On a triple,
if $u_s\ne0$, take $w=e_y$. The terms with $1\le j\le m$
have orders $m-j$. If $u_s=0$ and $u_y\ne0$, take $w=e_s$.
The terms with $0\le j<m$ have orders $j$. Finally if only
$u_z\ne0$, take $w=e_s+e_y$. The terms with $j=0,m$
give $1,1+tu_z$, and those with $2\le j<m$ have degrees
exactly $j$. This proves~\eqref{eq:contact-span}.

Lift the forms to $\cO_v$. Using the first $m+1$ coordinates
of the other group put
\eqn{
 P(a;b)=\sum_{j=0}^m b_jG_j(a),\qquad
 F_v(a,b)=P(a;b)+\pi^2P(b;a).
}
We claim that $F\equiv F_v\bmod\pi^4$ suffices. Write $x$
in primitive integral coordinates. If the reduction $u$
of $x_a$ is nonzero, take the reduction of $p_a$ to be $w$
as above. Modulo $\pi$ the $m$ equations of $I_x$ in $p_b$
are affine linear with coefficient matrix of rank $m$
by~\eqref{eq:contact-span}. Hence they have a solution
which lifts. Otherwise substitute $a=\pi a'$ and divide
$F$ by $\pi^3$. The resulting integral form reduces to
$P(b;a')$ since $m>3$, and $x_b$ has nonzero reduction.
Apply the same argument in the new coordinates.

Finally choose a nonzero integral form $H$ outside $B$.
Take a finite set $S$ containing the small finite places,
the places where $H$ reduces into $B$ and the places
where the residue field has order at most the maximum
degree of a fixed set of homogeneous equations for $B$.
Choose an integral form $F_0$ satisfying the preceding local
congruences at $S$. Since
\eqn{
                   \dim(B_{\kb}+\kb H)<\dim A_{\kb}
}
and the congruences allow a Zariski dense set of choices,
we may take $F_0$ in any prescribed dense open contained in
that of the lemma with $(F_0+\kb H)\cap B_{\kb}=\varnothing$. By clearing denominators
the line misses $B$ modulo all but finitely many primes.
At each remaining prime outside $S$ one of the equations
of $B$ is nonzero on $H$, so its restriction to the line
is a nonzero polynomial of degree less than $\abs{\F_v}$.
Let $S'$ be the set of these remaining primes. By the
Chinese remainder theorem we may choose an integral $t$
such that
\eqn{
 t\equiv0\bmod\pi_v^4\quad(v\in S),\qquad
 (F_0+tH)\bmod v\notin B(\F_v)\quad(v\in S').
} We may
also retain the prescribed dense open. This proves the
density assertion.
}

\clearpage
\part{Cohomological descent and the homotopy obstruction}\label{part:descent}

\begingroup
\cohdesnotation
\section{Cohomological descent and rational approximation}
\label{sec:cohdes}

\subsection{The obstruction of Lv and Wu}\label{sec:cohdes-notation}

We use the notation of \cite[\S\S3--6]{lwcohdes}. Let
$S=\Spec k$, $A=\Spec\bfA_k$ and let $q:A\ra S$ be the
natural map. For an algebraic stack $X$ over $k$ write
$\XA=X(A)$ and regard $\Xk$ as its image in $\XA$.
For a smooth separated Deligne--Mumford stack of finite type,
Lemma~\ref{lem:cohdes-atlases} identifies $X(A)$ with the
restricted product of Section~\ref{sec:reduction}. This
identification requires no condition on the stabilizers.

As in \cite[Construction~6.9]{lwcohdes}, fix the discrete
ringed diagram
\eqn{
 \lam=(I,\La),\qquad I=\{n\in\ZZ\mid n\ge2\},\qquad
                         \La_n=\ZZ/n\ZZ .
}
For $p:X\ra S$ put
\eqn{
 \sD(X)=\sD(X,\lam)\simeq\sD_\cart(X_\liset,\lam),\qquad
 \sH(X)=\Fun(\sD(A),\sD(X)).
}
Here $\sD_\cart(X_\liset,\lam)$ is the full subcategory of the
derived $\infty$-category of $\lam$-modules on the lisse-\'etale
site of $X$ consisting of complexes with geometrically Cartesian
cohomology sheaves at each $n\in I$ \cite[(3.4)]{lwcohdes}.
We write $\Fun$ for the functor $\infty$-category.
By \cite[Definition~3.11]{lwcohdes} we have a Cartesian square
\eqn{
 \xymatrix{
 \sH_0(X)\ar[r]^-U\ar[d]^-{P_*}&\sH(X)\ar[d]^-{p_*}\\
 \sH(S)_{q_*/}\ar[r]^-u&\sH(S).
 }
}
Here $\sH(S)_{q_*/}$ is the undercategory of $q_*$ and
$u$ forgets the edge from $q_*$. For $x\in\XA$ write
\eqn{
 \ol x_*=(x_*,\ep_x)\in\sH_0(X),\qquad
 x_*:\sD(A)\ra\sD(X),\qquad \ep_x:q_*\xra{\sim}p_*x_*.
}

Let $\sM$ be the class of smooth morphisms of algebraic stacks.
We take $\sE=\sF$ in \cite[Theorem~5.7]{lwcohdes} and consider
the following two choices of $\sE$.
\enmt{[(i)]
\item Let $\sE=\sQ$ be the family of quasi-torsorial morphisms
\cite[Definition~6.7]{lwcohdes}. These are the smooth representable
morphisms $Y\ra X$ through which the maps from all the leaves of
some torsor tree with root $X$ factor. The tree has finite height.
At each vertex which is not a leaf one takes a torsor under a
smooth linear $k$-group $G$ and all its twists by $H^1(k,G)$
as successors.
\item Let $\sE=\sP$ be the family of finite composites of
\eq{\label{eq:cohdes-P}
 V\hra\PP_X(E)\ra X,\qquad
 \codim_{\PP(E_{\ol x})}
       (\PP(E_{\ol x})\setminus V_{\ol x})\ge2
}
for every geometric object $\ol x$ of $X$, where $E$ is a
vector bundle of positive rank and $V$ is open.
}
Both families contain the identities, are stable under composition
and pullback and consist of smooth surjective representable
morphisms. For (i) see \cite[Lemma~6.8]{lwcohdes}.

Take the categories
$\Sch^{\tu{var}}_{/k}, {\Esp^{\tu{var}}}^\sE_{/k},
{\Chp^{\tu{var}}}^\sE_{/k}$ of
\cite[Remark~4.43 and Lemma~6.14]{lwcohdes}. Thus we take
separated $k$-schemes of finite type, and algebraic spaces
and stacks of finite type over $k$ with affine diagonal
admitting an $\sE$-atlas by such a scheme. For each of these
categories $\sT$, write ${}_{\sM}\sT$ for the full subcategory
of objects smooth over $k$. We consider the assignments
\eqn{
 \obs:{}_{\sM}\Sch^{\tu{var}}_{/k}\ra\Set,\qquad
 U\mpt U(\bfA_k)^\obs\subseteq U(\bfA_k)
}
for $\obs=\clobs,\clobs_\infty,\Br,(\etBr)$, where
$U(\bfA_k)^\clobs=\rescl{U(k)}$ and for $\clobs_\infty$
we use the connected components at infinity as in
Theorem~\ref{th:intro-cohdes-infinity}.
Here $U(\bfA_k)^r=U(k)$ in the notation of
\cite[Definition~3.22]{lwcohdes}, and $U$ need not be connected.
Since $U$ and the twists of its finite \'etale torsors are
regular, their cohomological Brauer groups are torsion. Thus
for $\obs=\Br,(\etBr)$ these are the sets of \cite[\S2]{lwcohdes}.

Let $\sA_0^\obs(U)\subseteq\sH_0(U)$ be the full subcategory
spanned by $\ol x_*$ for $x\in U(\bfA_k)^\obs$. An object $c$
of $\sH_0(U)$ belongs to $\sB_0^\obs(U)$ if and only if it
admits an edge $c\ra\ol x_*$ for some such $x$
\cite[Definition~3.22 and Remark~3.23(2)]{lwcohdes}.
Taking $\olobs=m$, so that $\sB_0^m=\sH_0$, we obtain by
\cite[Remark~4.28(2), Construction~4.30 and Theorem~4.40]{lwcohdes}
a subfunctor
\eqn{
 \sC_{\sE,\sF,\sM}^\obsm\subseteq\sH_0:
 \N({}_{\sM}{\Chp^{\tu{var}}}^\sE_{/k})_\sF^\op\ra\Cat_\infty .
}
Here $\N(-)_\sF$ denotes the nerve with morphisms restricted to
$\sF$ and $\Cat_\infty$ the $\infty$-category of $\infty$-categories.
For fixed $(\sE,\sF,\sM)$ we write
$\sC^\obsm=\sC_{\sE,\sF,\sM}^\obsm$ and
$\tobs=\tobs_{\sE,\sF,\sM}$. On algebraic spaces $\sC^\obsm$
is the smallest strictly full subfunctor containing
$\sA_0^\obs$ on schemes, preserved by $f^*$ and $f_*$ for
$f\in\sF$ and satisfying semisimplicial {\Cech} descent along
$\sE$. Let $X\in{}_{\sM}{\Chp^{\tu{var}}}^\sE_{/k}$ and let
$u:U\ra X$ be an $\sE$-atlas by a scheme. For its
semisimplicial {\Cech} nerve $U_\bu$ we have
\eqn{
 \sC^\obsm(X)\xra{\sim}\varprojlim_{n\in\bDel_s}\sC^\obsm(U_n),
 \qquad U_n=U^{\tm_X(n+1)},
}
where the maps in $\bDel_s$ are the increasing injections
between nonempty finite ordinals. We identify $\sC^\obsm(X)$
with its essential image in $\sH_0(X)$. By
\cite[Definition~5.1 and (5.6)]{lwcohdes} we have
\eq{\label{eq:cohdes-def}
 \XA^{\tobs_{\sE,\sF,\sM}}=\Xk\cup
 \{x\in\XA\mid\ol x_*\in\sC_{\sE,\sF,\sM}^\obsm(X)\}.
}

\lemm{\label{lem:cohdes-atlas}
Let $u:U\ra X$ be as above. Assume that every
$f:V\ra W$ in $\sF$ between smooth $k$-varieties induces
a surjection $V(\bfA_k)^\obs\ra W(\bfA_k)^\obs$. Then
\eqn{
                  u\bigl(U(\bfA_k)^\obs\bigr)\subseteq\XA^\tobs .
}
Moreover, for any $x\in\XA^\tobs$ there exist
$z\in U(\bfA_k)^\obs$ and an edge
\eq{\label{eq:cohdes-edge}
             \ol x_*\ra\ol{u(z)}_*\quad\text{in }\sH_0(X).
}
}
\pf{
The inclusion follows from \cite[Theorem~5.7(1),(2)]{lwcohdes}.
If $x\in\Xk$, we may take $z\in U(k)$ above it. Indeed for
$\sE=\sP$ this follows from the infinitude of $k$. For
$\sE=\sQ$, at each vertex of the tree choose the twist given
by the fibre of the torsor at the rational point. This gives
a rational point on a leaf above the given point.

Let $x\notin\Xk$. By~\eqref{eq:cohdes-def} and
\cite[Theorem~4.40(3),(5)]{lwcohdes}, we have
\eqn{
 \ol x_*\in\sC^\obsm(X),\qquad
 u^*\ol x_*\in\sC^\obsm(U)\subseteq\sB_0^\obs(U).
}
By the definition of $\sB_0^\obs(U)$, there exist
$z\in U(\bfA_k)^\obs$ and an edge $u^*\ol x_*\ra\ol z_*$.
By the adjunction in \cite[Lemma~3.14]{lwcohdes}, we obtain
\eqn{
 \ol x_*\ra u_*u^*\ol x_*\ra u_*\ol z_*
                   \simeq\ol{u(z)}_* .
}
}

\subsection{The Brauer--Manin obstruction on algebraic stacks}
\label{sec:cohdes-Br}

For an algebraic stack $X$ we use $\Br X=H^2_{\et}(X,\Gm)$
on the big \'etale site, or equivalently on the lisse-\'etale
site by \cite[0GR0]{sp}. Put
\eqn{
 \XA^{\Br}=\{x\in X(A)\mid x^*\Br X\subseteq
                  \im(\Br k\ra\Br A)\}.
}
For $F_\infty=\varinjlim_n H^2_{\et}(-,\mu_n)$, with $n$
ordered by divisibility, we have
\eqn{
             X(A)^{F_\infty}=X(A)^{\Br_\tor}
}
by \cite[Remark~3.5, Construction~6.9 and Lemma~6.11]{lwcohdes}.
If $X$ is smooth of finite type over $k$ with affine diagonal,
this is $X(A)^{\Br}$ by \cite[Theorem~B.12]{lllz26descent}.
The same applies to its representable finite \'etale covers
and to the opens of projective bundles used below.

\prop{[see~\eqref{pr:intro-cohdes-Br}]\label{pr:cohdes-Br}
Let $X$ be a smooth algebraic stack of finite type over $k$
with affine diagonal. Suppose that $X$ admits an atlas
$u:U\ra X$ in $\sP$ by a separated scheme of finite type
over $k$. Then
\eqn{
 \XA^{\wt{\Br}_{\sP,\sP,\sM}}=\XA^{\Br}=u\bigl(U(A)^{\Br}\bigr).
}
}
\pf{
We first consider $f:V\ra X$ as in~\eqref{eq:cohdes-P}, where
$X$ is any smooth algebraic stack of finite type over $k$ with
affine diagonal. We shall show that
\eq{\label{eq:artin-P}
 f^*:\Br X\xra{\sim}\Br V,\qquad V(A)\twoheadrightarrow X(A).
}
For the first assertion we may assume $X$ connected and
$d=\rank E\ge2$, since $f$ is an isomorphism if $d=1$. Let $p:P=\PP_X(E)\ra X$ be the
projection. For $L\in\Pic P$, the degree of $L$ on the
geometric fibres of $p$ is constant, as can be checked on a
smooth chart. If this degree is zero, $p^*p_*L\ra L$ is an
isomorphism by cohomology and base change on the chart. Thus
\eqn{
             \Pic P=p^*\Pic X\oplus\ZZ[\cO_P(1)].
}
By proper base change on smooth charts,
\eqn{
 p_*\mu_n=\mu_n,\qquad R^1p_*\mu_n=0,\qquad
 R^2p_*\mu_n=\ZZ/n,
}
where the last isomorphism is given by $c_1(\cO_P(1))$.
For $n\ge2$ we have a commutative diagram with the first two
rows given by Kummer
\eqn{
 \xymatrix@C=1.8em{
 0\ar[r]&\Pic X/n\ar[r]\ar[d]_{p^*}&
 H^2_{\et}(X,\mu_n)\ar[r]\ar[d]_{p^*}&
 \Br X[n]\ar[r]\ar[d]^{p^*}&0\\
 0\ar[r]&\Pic P/n\ar[r]\ar[d]_{\deg}&
 H^2_{\et}(P,\mu_n)\ar[r]\ar[d]&
 \Br P[n]\ar[r]&0\\
 &\ZZ/n\ar[r]^-{\sim}&H^0_{\et}(X,\ZZ/n).
 }
}
The edge map $H^2_{\et}(P,\mu_n)\ra H^0_{\et}(X,\ZZ/n)$
of the Leray spectral sequence sends $c_1(\cO_P(1))$ to $1$.
Since $R^1p_*\mu_n=0$, the first two columns are short
exact. Hence $p^*:\Br X[n]\xra{\sim}\Br P[n]$.

On every term of the nerve of a smooth scheme atlas of $P$
the inverse image of $P\setminus V$ has codimension at least
two. By regularity restriction induces an equivalence of
the groupoids of line bundles on each term. By descent we
have $\Pic P\xra{\sim}\Pic V$. On the same terms purity gives
vanishing through degree three for cohomology with support
in the complement, as in Lemma~\ref{lem:stack-res}. Thus
by the descent spectral sequence
\eqn{
        H^i_{P\setminus V}(P,\mu_n)=0\quad(i\le3),\qquad
        H^2_{\et}(P,\mu_n)\xra{\sim} H^2_{\et}(V,\mu_n).
}
The assertion on Brauer groups follows by Kummer.

Let $x\in X(A)$. We may work separately on the finitely
many open and closed parts of $A$ on which $x^*E$ has
constant rank. Indeed an idempotent of $\bfA_k$ is the
characteristic function of a set of places, and the
corresponding factor is the restricted product over that
set. Retain the notation $\bfA_k$ for one such factor and
let $d$ be the rank. Write $x^*E$ as the image of an
idempotent matrix $e$. At almost all places $e$ is integral
and the two summands over $\cO_v$ are free. Choosing bases
of both summands there and over $k_v$ at the remaining
places gives a change of basis over $\bfA_k$ under which
\eqn{
               e=\operatorname{diag}(I_d,0),\qquad
               x^*E\simeq\bfA_k^d .
}
Since $V_x$ is a quasi-compact open, write
\eqn{
           V_x=\bigcup_{i=1}^m D_+(F_i)\subseteq\PP^{d-1}_A
}
with $F_i$ homogeneous of positive degree. Their coefficients
together generate the unit ideal in $\bfA_k$, since otherwise
the fibre at a maximal ideal containing them would be empty.
Outside a finite set of places the coefficients and those
of a linear combination giving $1$ are integral. Thus some
$F_i$ has nonzero reduction at each such place. As in
Lemma~\ref{lem:integral-lines}, when the residue field has
more than $\max_i\deg F_i$ elements we can choose
$a_v\in\cO_v^d$ with some $F_i(a_v)$ a unit. At the remaining
places take $a_v\in k_v^d$ with some $F_i(a_v)\ne0$.
For $a=(a_v)_v$ we have
\eqn{
                    \sum_i\bfA_k F_i(a)=\bfA_k.
}
Indeed at each place take the inverse of the chosen value
as coefficient and zero for the other coefficients. These
coefficients are integral almost everywhere. In particular
the coordinates of $a$ generate the unit ideal and $[a]$
belongs to $V_x(A)$. This proves~\eqref{eq:artin-P}.

Since $\Delta_{V/k}$ is the composite of the closed immersion
$\Delta_{V/X}$ and a base change of $\Delta_{X/k}$, it is affine.
Thus~\eqref{eq:artin-P} holds for every composite in $\sP$.
In particular,
\eqn{
 U(A)^{\Br}=u^{-1}(\XA^{\Br}),\qquad u(U(A)^{\Br})=\XA^{\Br}.
}
The same argument for smooth schemes gives the surjectivity
in Lemma~\ref{lem:cohdes-atlas}. Hence
\eqn{
 \XA^{\Br}=u(U(A)^{\Br})\subseteq\XA^{\wt{\Br}_{\sP,\sP,\sM}}.
}

For the reverse inclusion we give the argument of
\cite[Theorem~5.7(4)(ii)]{lwcohdes} for $F_\infty$.
Let $x\in\XA^{\wt{\Br}_{\sP,\sP,\sM}}$. By
Lemma~\ref{lem:cohdes-atlas}, there exist $y\in u(U(A)^{\Br})$
and an edge $\ol x_*\ra\ol y_*$. As in the proof of
Lemma~\ref{lem:cohdes-rigidity} below, the transpose
$\xi^*:y^*\ra x^*$ is the identity on complexes from $k$.
Let $\alpha\in\Br X[n]$ and take a Kummer lift
$\wt\alpha:\ZZ/n\ra\mu_n[2]$. By naturality we have
\eqn{
 \xymatrix@C=4em{
 y^*(\ZZ/n)\ar[r]^-{y^*\wt\alpha}\ar[d]_{\xi^*}&
 y^*\mu_n[2]\ar[d]^{\xi^*}\\
 x^*(\ZZ/n)\ar[r]^-{x^*\wt\alpha}&x^*\mu_n[2].
 }
}
Since both $\ZZ/n$ and $\mu_n[2]$ come from $k$, we obtain
$x^*\alpha=y^*\alpha\in\im(\Br k\ra\Br A)$.
}

If $X$ is separated, its affine diagonal is proper, hence
finite, so $X$ is Deligne--Mumford in characteristic zero.
The proposition does not require separatedness.

\eg{\label{eg:cohdes-Gm}
Let $X=B\Gm$ and take the representation
$k^2\oplus k^2$ of weights $0$ and $1$, respectively.
In its projectivization remove the two coordinate lines.
On the remaining open the map $[a:b]\mpt([a],[b])$ is a
$\Gm$-torsor over $\PP^1\tm\PP^1$. Thus the corresponding
open of the projective bundle on $B\Gm$ is the scheme
$\PP^1\tm\PP^1$. Its projection to $B\Gm$ belongs to $\sP$.
}

\subsubsection{Finite \'etale covers pulled back from a scheme}

\thm{[cf.~\eqref{th:intro-cohdes-scheme-covers}]
\label{th:cohdes-scheme-covers}
Let $X$ be a smooth algebraic stack of finite type over $k$ with
affine diagonal. Let $\pi:X\ra M$ be a morphism to a separated
$k$-scheme of finite type. Suppose that every representable finite
\'etale cover of $X$ is the pullback of a finite \'etale cover of $M$.
If $X$ admits a scheme atlas $u:U\ra X$ in $\sP$, then
\eq{\label{eq:cohdes-scheme-covers}
       \XA^{\tetBr_{\sP,\sP,\sM}}=\XA^\etBr=u(U(A)^\etBr).
}
If $X$ admits also a scheme atlas $w:W\ra X$ in $\sQ$, then
$\XA^{\tetBr_{\sQ,\sQ,\sM}}=\XA^\etBr$.
Here $U$ and $W$ are separated of finite type over $k$.
One may take $w=u$ for $X=[V/\GL_d]$ as in
\eqref{th:intro-cohdes-scheme-covers}. The hypothesis on covers
holds if $\pi$ is a good moduli space and the geometric stabilizers
at closed points are connected.
}

\pf{
We adapt the proof of \cite[Theorem~59]{cohdesindexing} for
an $\SL_m$-quotient and $\sQ$. We first treat $\sP$ and pass
to $\sQ$ on the fibre product of the two atlases.

We first work without any hypothesis on the morphism to $M$.
Pullback by $u$ induces an equivalence on finite \'etale covers.
Indeed on each smooth scheme chart this follows from the projective
bundle theorem for the fundamental group and purity of the branch
locus, applied to~\eqref{eq:cohdes-P}. Descend the covers and their
morphisms on the nerve of the chart. In particular torsors under a
finite $k$-group descend with their actions. By~\eqref{eq:artin-P},
also after base change by each twist of such a torsor, we obtain
\eqn{
 U(A)^\etBr=u^{-1}(\XA^\etBr),\qquad u(U(A)^\etBr)=\XA^\etBr .
}
Indeed for any lift in $U(A)$ take its fibre product with the
Brauer-orthogonal lift to the twist. Conversely project from
the pullback of the twist. This also gives the surjectivity
required for $\sP$ in Lemma~\ref{lem:cohdes-atlas}. For $\sQ$
use \cite[Lemma~6.8(3)]{lwcohdes}. Thus for any such $w$ we have
\eq{\label{eq:cohdes-two-atlases}
 w(W(A)^\etBr)=u(U(A)^\etBr)=\XA^\etBr .
}
Indeed consider the Cartesian square
\eqn{
 \xymatrix{
  U\tm_X W\ar[r]\ar[d]&W\ar[d]^w\\
  U\ar[r]^u&X.
 }
}
Since $X$ has affine diagonal, $U\tm_X W$ is affine over
$U\tm_k W$, hence a scheme. It is smooth over $U$. Its projections to $U$
and $W$ belong to $\sQ$ and $\sP$, respectively. Apply the
two surjectivities to these projections.

It remains by Lemma~\ref{lem:cohdes-atlas} to show that an edge
$\ol x_*\ra\ol y_*$ with $y\in\XA^\etBr$ implies $x\in\XA^\etBr$.
At a place $v$ put $K=k_v$. Passing to left adjoints as in
Lemma~\ref{lem:cohdes-rigidity} below gives
$\eta:y_v^*\ra x_v^*$, the identity on complexes from $k$.
We first show that $\pi(x_v)=\pi(y_v)$ if $v$ is noncomplex.
Write $a=\pi(x_v)$ and $b=\pi(y_v)$. For an affine open immersion
$j:D\hra M$ with $b\in D(K)$, apply $\eta$ after $\pi^*$ to
$j_!\FF_2\ra\FF_2$. Naturality gives $a\in D(K)$. On a smaller
open containing both points use the same counit for $\FF_2$
and $\mu_2[1]$. Extension by zero of the Kummer class of any
unit $h$ on that open gives
\eqn{
                 h(a)=h(b)\quad\text{in }K^*/K^{*2}.
}
If $g\in k[D]$ separates $a$ and $b$, take $h=g-t$ where $t\in k$
lies strictly between their values at a real place. At a finite
place take $\ord_v(g(a)-t)=1+\ord_v(g(a)-g(b))$ by density.
In either case the equality fails on the open where $h$ is a unit.

Let $g:Z\ra X$ be a twist of a finite torsor with a lift
$y'\in Z(A)^{\Br}$ of $y$. Write $Z=X\tm_M V$ with $V\ra M$
finite \'etale. At every noncomplex place use the $V$-coordinate
of $y'_v$ to lift $x_v$, and choose any lift at a complex place.
These give $x'\in Z(A)$. Indeed the scheme $Z\tm_{X,x}A$ is finite
over $A$, so the ring homomorphism given by the local points takes
values in $\bfA_k$ by integrality of each element outside a finite
set of places.

Fix a noncomplex place and write
\eqn{
 V_a=\coprod_z\Spec L_z,\qquad i_z:\Spec L_z\ra\Spec K .
}
Let $c$ denote the common coordinate of $x'_v,y'_v$, so $L_c=K$.
In the component $\La_n=\ZZ/n$ precompose $\eta$ with $g_*$.
By finite \'etale base change this gives
\eqn{
           \bigoplus_z i_{z*}y_z^*\longrightarrow
           \bigoplus_z i_{z*}x_z^*
}
on complexes on $Z$, with $x_z,y_z$ the induced $L_z$-points.
By $i_{z*}=i_{z!}\dashv i_z^*$ the entry from $z$ to $c$
gives $\eta_z:y_z^*\ra i_z^*x_c^*$. Let $b_z\in\La_n$ be
its scalar on $\mu_n$ and hence by exactness on its shifts.
Since the counit is the trace, this entry induces the map
\eqn{
 H^2(L_z,\mu_n)\longrightarrow H^2(K,\mu_n),\qquad
                \alpha\longmapsto\Cor_{L_z/K}(b_z\alpha).
}

Suppose $z\ne c$. On the inverse image of $D$ in $V$ the values
of regular functions are dense in $\prod_z L_z$. Indeed after
extension to $K$ restriction to the fibre is surjective, and
$k$ is dense in $K$. At a finite place choose $h$ with
$h(c)\in K^{*n}$ and $h(z)$ a uniformizer of $L_z$.
Pull back to $Z$ the open on which $h$ is invertible. Apply
$\eta_z$ to the Kummer map $\La_n\ra\mu_n[1]$ there, extended by
zero. Naturality for the counit shows that the scalar on the target
is still $b_z$. Thus
\eqn{
                 b_z[h(z)]=0\quad\text{in }L_z^*/L_z^{*n},
}
so $b_z=0$. At a real place only $L_z=\RR$ and $n$ even need
be considered since otherwise $H^2(L_z,\mu_n)=0$. Taking
$h(c)>0$ and $h(z)<0$ gives $2\mid b_z$, so that again this
entry vanishes on $H^2$.

By naturality for $\mu_n[2]\ra g_*g^*\mu_n[2]$, the row indexed
by $c$ induces the identity on diagonal restrictions from
$H^2(K,\mu_n)$. Thus on $H^2$ it is projection to $c$.
For $\alpha\in H^2(Z,\mu_n)$ apply naturality to
\eqn{
       \La_{n,X}\ra g_*\La_{n,Z}\xra{g_*\alpha}g_*\mu_n[2].
}
We obtain $(x'_v)^*\alpha=(y'_v)^*\alpha$. This holds also at
complex places. By Kummer and the injection
$\Br A\hra\prod_v\Br k_v$ \cite[Theorem~2.18]{cesnavicius15poitou}
we have $x'\in Z(A)^{\Br}$. This proves the assertion for each torsor.

For $X=[V/\GL_d]$ let $E$ be the rank $d$ bundle given by
the standard representation. In the projective bundle
\eqn{
                   \PP_X(E^{\oplus(d+1)}\oplus\cO^2)
}
take the open where the first $d+1$ vectors span and the
last two scalars do not both vanish. Each excluded locus
has codimension two in every fibre. The open
is a separated scheme. Indeed after normalizing either nonzero
scalar, on each chart with a specified invertible minor we can
normalize that minor to the identity by $\GL_d$. This exhibits
the open as a Zariski locally trivial bundle with fibre $V$ over
the product of the Grassmannian of rank $d$ quotients of $k^{d+1}$
and $\PP^1$. The frame torsor factors through this open by appending
a zero vector and the pair $(1,0)$. Thus its projection belongs
also to $\sQ$ by Hilbert 90.

Finally for a good moduli space as in the statement the stabilizers
at closed points act trivially on the geometric fibres of each finite
\'etale cover. Its finite locally free algebra descends by
\cite[Theorem~10.3]{alper13good}, with unit and multiplication by
full faithfulness. The descended algebra is \'etale by surjectivity
of $\pi$ and the geometric fibre criterion.
}

\subsubsection{Morphisms between point functors}

Let $X$ be a separated Deligne--Mumford stack of finite type
over $k$ with coarse algebraic space $M$. For each complex
place $v$ fix an embedding $\kb\hra k_v$ over $k$.
We say that $x_v\in X(k_v)$ is algebraic if it comes from
$X(\kb)$.

\lemm{\label{lem:cohdes-rigidity}
Let $x,y\in\XA$ and let $\ol\xi_*:\ol x_*\ra\ol y_*$
be an edge of $\sH_0(X)$.
\enmt{[(i)]
\item If $v$ is finite, then for every prime $\ell$ there is
a finite extension $L/k_v$ of degree prime to $\ell$ such that
$x_L\simeq y_L$. In particular $x_v\simeq y_v$ if
$\Aut(y_v)$ is commutative.
\item If $v$ is real, or if $v$ is complex and $x_v$ is
algebraic, then $x_v\simeq y_v$.
}
}
\pf{
Let $p:X\ra S$ be the structure morphism. As in
\cite[proof of Lemma~3.20]{lwcohdes}, we first pass to the
left adjoints. By \cite[Remark~3.13(2)]{lwcohdes}, the image
$\xi_*:x_*\ra y_*$ of $\ol\xi_*$ in $\sH(X)$ fits into the
first of the following commutative diagrams
\eqn{
 \xymatrix@C=2.8em@R=1.6em{
 &q_*\ar[dl]_{\ep_x}^{\sim}\ar[dr]^{\ep_y}_{\sim}&\\
 p_*x_*\ar[rr]_-{p_*\xi_*}&&p_*y_*
 }
 \qquad
 \xymatrix@C=2.8em@R=1.6em{
 y^*p^*\ar[rr]^-{\xi^*p^*}\ar[dr]_{\sim}&&x^*p^*\ar[dl]^{\sim}\\
 &q^*.&
 }
}
Here the second diagram is obtained by adjunction. More
precisely, $\xi^*:y^*\ra x^*$ is given by
\eqn{
 y^*\ra y^*x_*x^*\xra{y^*\xi_*x^*}y^*y_*x^*\ra x^*,
}
where the first and last arrows are given by the unit and
counit, respectively. In particular, $\xi^*p^*=\id_{q^*}$
in the homotopy category under the above identifications.

Put $K=k_v$. For a prime $\ell$, we restrict to sheaves in
degree zero supported at the index $\ell$ of $\lam$ and
pull back by $\Spec K\ra A$. We obtain a natural transformation
$\xi_v^*:y_v^*\ra x_v^*$ on \'etale sheaves of
$\La_\ell=\FF_\ell$-modules which is the identity on sheaves
from $k$.

For a representable \'etale morphism $V\ra X$ of finite type
denote by $\La_\ell[V]$ the free sheaf of $\La_\ell$-modules on
$V$ over $X$. For $t\in X(K)$ we have
\eqn{
         t^*\La_\ell[V]=\La_\ell[V_t(\ol K)]
}
as $\Gamma_K$-modules, where $V_t=V\tm_{X,t}\Spec K$ and
$\Gamma_K=\Gal(\ol K/K)$. Indeed on every smooth
chart we take the free sheaf on the base change of $V$. These
sheaves are Cartesian and the assertion follows by pullback
\cite[Remark~3.5]{lwcohdes}. A map $V'\ra V$ over $X$ sends
each basis vector to the basis vector of its image.

Suppose first that $v$ is finite or real. In the real case
take $\ell=2$. We need the chart through $y_v$ in the proof
of Lemma~\ref{lem:finite-closed} to be defined over $k$.
Take an affine \'etale atlas $W\ra X$ of finite type and a
finite extension $K'/K$ over which $y_v$ lifts to $W$. Write
$K'=k'\otimes_k K$ for a finite separable extension $k'/k$,
by approximation of a defining polynomial and Krasner's lemma
at a finite place, and by taking a quadratic extension if
$K=\RR$ and $K'=\CC$. Take
\eqn{
             V=\Res_{X_{k'}/X}(W_{k'}).
}
After a finite Galois extension splitting $k'$, this is a
fibre product over $X$ of copies of $W$, hence \'etale over
$X$ and finite over the ordinary product of these copies since
$\Delta_{X/k}$ is finite. Thus $V$ is affine by descent, and
the lift over $K'$ gives $\beta\in V_{y_v}(K)$.

By naturality for the augmentation $\La_\ell[V]\ra\La_\ell$,
\eqn{
 \xi_v^*[\beta]=
 \sum_{\alpha\in V_{x_v}(\ol K)}c_\alpha[\alpha],
 \qquad \sum_\alpha c_\alpha=1.
}
Since $\beta$ is $K$-rational, $c_\alpha$ is constant on
each $\Gamma_K$-orbit. Thus
\eqn{
       1=\sum_{[\alpha]\in\Gamma_K\backslash V_{x_v}(\ol K)}
                 [K(\alpha):K]c_\alpha\qquad\text{in }\FF_\ell .
}
Take $\alpha$ with $c_\alpha\ne0$ and $\ell\nmid[L:K]$, where
$L=K(\alpha)$. Here $\alpha$ is an $L$-point of the fibre
$V_{x_v}$, including the isomorphism over $x_L$.

It suffices to show that $\alpha$ and $\beta$ have the same
image in $V(\ol K)$. Otherwise their images in $V_K$ have distinct
closed supports since $\beta$ is rational over $K$. For $v$
finite choose $g\in k[V]$ such that
\eqn{
       g(\beta)\in K^{\times\ell},\qquad
       v_L(g(\alpha))=e(L/K),
}
where $v_L$ is normalized. Indeed by the Chinese remainder
theorem we can prescribe the values $1$ and a uniformizer of
$K$ at the two closed points over $K$. Approximate the
coefficients of the resulting element of $K[V_K]$ by elements
of $k$. Both conditions are open. For $v$ real we have $L=K$
and we prescribe instead $g(\beta)>0$ and $g(\alpha)<0$.

Let $h:V'\ra V$ be given by $t^\ell=g$ over $g\ne0$.
There is a lift $\beta'\in V'_{y_v}(K)$ of $\beta$. The
$\ell$ lifts of $\alpha$ form one $\Gamma_L$-orbit. Indeed
in the finite case the valuation of an $\ell$-th root has
denominator $\ell$ since $\ell\nmid e(L/K)$. Now
\eqn{
 \xymatrix@C=3.5em{
 \La_\ell[V'_{y_v}(\ol K)]\ar[r]^-{\xi_v^*}\ar[d]_{h_*}&
 \La_\ell[V'_{x_v}(\ol K)]\ar[d]^{h_*}\\
 \La_\ell[V_{y_v}(\ol K)]\ar[r]^-{\xi_v^*}&
 \La_\ell[V_{x_v}(\ol K)].
 }
}
Since $\xi_v^*[\beta']$ is $\Gamma_L$-invariant, the coefficient
of $[\alpha]$ in $h_*\xi_v^*[\beta']$ is $\ell$ times the
common coefficient of the lifts, hence zero in $\FF_\ell$.
This contradicts $c_\alpha\ne0$. Hence $x_L\simeq y_L$.
For $K=\RR$ we have $L=K$. For $v$ finite and $\Aut(y_v)$
commutative, put
$\delta=[\underline{\operatorname{Isom}}(y_v,x_v)]\in
H^1(K,\Aut(y_v))$. We have
\eqn{
       [L:K]\delta=\Cor_{L/K}\operatorname{res}_{L/K}\delta=0 .
}
Since we may take $[L:K]$ prime to any given $\ell$, we obtain
$\delta=0$.

Finally let $K=\CC$ and suppose $x_v$ algebraic. Write
$a,b\in M(K)$ for the images of $x_v,y_v$. Write $a$ as
$\Spec K\xra{\sigma}\Spec L\xra{i}M$,
where $L/k$ is finite and $i$ is a closed point. Since $M$ is separated,
the graph of $i$ over $k$ is closed. Consider
\eqn{
       W=(M\tm_k\Spec L)\setminus\Gamma_i
           \lhook\joinrel\longrightarrow M\tm_k\Spec L
}
over $M$, where $\Gamma_i$ is the graph of $i$. Pull back to
$X$ and apply $\xi_v^*$ to the induced map of free sheaves.
Since the target comes from $k$, we obtain
\eqn{
 \xymatrix@C=3em{
 \La_\ell[W_b(K)]\ar[r]^-{\xi_v^*}\ar@{^(->}[d]&
 \La_\ell[W_a(K)]\ar@{^(->}[d]\\
 \La_\ell[\Hom_k(L,K)]\ar@{=}[r]&\La_\ell[\Hom_k(L,K)].
 }
}
The vector $[\sigma]$ does not belong to the right hand image,
so it does not belong to the left hand image either. Thus
$b=i\sigma=a$. Since $K$ is algebraically closed, this gives
$x_v\simeq y_v$.
}

\cor{\label{cor:cohdes-nilpotent}
In Lemma~\ref{lem:cohdes-rigidity}{\rm(i)} we have
$x_v\simeq y_v$ also if $\Aut(y_v)$ is a product of a
commutative group and groups $J$ satisfying the following
conditions. For some prime $p$, which may depend on $J$,
there is a normal $p$-subgroup $P\subseteq J$ over $k_v$
such that $J/P$ is constant abelian and the image of
$\Gamma_{k_v}$ in $\Aut(J(\ol{k_v}))$ has a normal
Sylow $p$-subgroup.
}
\pf{
Put $K=k_v$. Project the torsor
$\underline{\operatorname{Isom}}(y_v,x_v)$ to each factor.
For the commutative factor and for $J/P$ use restriction and
corestriction as above. Write $J,P$ also for their geometric
points and $\rho:\Gamma_K\ra\Aut(J)$ for the action. Since
$J/P$ is constant, the cocycle $\delta$ of the $J$-torsor
takes values in $P$. Put
\eqn{
 B=\im\bigl((\delta,\rho):\Gamma_K\ra P\rtimes\im\rho\bigr).
}
The inverse image $N$ in $B$ of the normal Sylow $p$-subgroup
of $\im\rho$ is a normal Sylow $p$-subgroup of $B$.
By the lemma the torsor splits over an extension $L/K$
of degree prime to $p$. The image of $\Gamma_L$ contains
$N$. Changing $\delta$ by a coboundary in $J$, we may thus
assume that the induced cocycle on $B$ is trivial on $N$.
It still takes values in $P$ since $J/P$ is constant.
It descends to a cocycle of $B/N$ in $P^N$. But
$H^1(B/N,P^N)=1$ by induction on $|P^N|$, passing to the
quotient by the centre and using restriction and corestriction
on the centre.
}

In particular this applies to $X=[V/H]$ for a finite constant
group $H$ acting on an algebraic space $V$ if $H$ is nilpotent
or has a normal Sylow $p$-subgroup $R$ with abelian quotient,
as for $\mathfrak S_3$ and $\mathfrak A_4$. Indeed after
trivializing the torsor of $y_v$ over $\ol{k_v}$ we obtain
a subgroup $J\subseteq H$ with Galois action by conjugation
via the cocycle of the torsor. If $H$ is nilpotent, decompose
$J$ into its Sylow subgroups. The action on its Sylow
$p$-subgroup has $p$-power order since the other Sylow
subgroups of $H$ centralize it.
In the second case take $P=J\cap R$. Then $J/P\subseteq H/R$
has trivial Galois action, and the image of the action on $J$,
being a quotient of a subgroup of $H$, has a normal Sylow
$p$-subgroup.

\subsection{Comparison of the obstruction sets}

Let $X$ be a smooth separated Deligne--Mumford stack of
finite type over $k$.
We first compare the two definitions of adelic points used in
Section~\ref{sec:reduction} and in~\eqref{eq:cohdes-def}.

\lemm{\label{lem:cohdes-atlases}
Put $K(X)=\bigcup_{T'\supseteq T}K_{T'}(X)$ as in
Section~\ref{sec:reduction} and write $K(X)^\obs$ for the
corresponding obstruction set. Restriction to the completions
induces bijections
\eq{\label{eq:adelic-comparison}
 \rho_X:X(A)\xra{\sim}K(X),\qquad
 X(A)^\obs\xra{\sim}K(X)^\obs\quad(\obs=\Br,(\etBr)).
}
For every scheme atlas $u:U\ra X$ in $\sP$ we have
\eqn{
 u\bigl(U(\bfA_k)^\obs\bigr)=\XA^\obs
              \qquad(\obs=\Br,(\etBr),\clobs).
}
For every $f:Y\ra X$ in $\sQ$ with $Y$ separated of finite
type over $k$ we have
$f(Y(A)^\etBr)=\XA^\etBr$.

If the coarse space of $X$ is quasi-projective, there is a
quasi-projective scheme atlas in $\sP\cap\sQ$ with the
codimensions in~\eqref{eq:cohdes-P} arbitrarily large.
In general we can take a succession $b:X'\ra X$ of blowups
in smooth centres of positive codimension and such an atlas
$u:U\ra X'$ so that, for $g=bu$,
\eq{\label{eq:cohdes-modification}
   g\bigl(U(\bfA_k)^\obs\bigr)
   =b\bigl(X'(A)^\obs\bigr)=\XA^\obs
     \qquad(\obs=\Br,(\etBr),\clobs,\clobs_\infty).
}
Here $\clobs$ denotes the restricted closure of the rational
points, and $\clobs_\infty$ is defined in
Section~\ref{sec:joint-families} before Theorem~\ref{th:cohdes-infinity}.
If $X$ is geometrically integral, so is $U$.
}
\pf{[Proof of~\eqref{eq:adelic-comparison} and construction of the atlas]
For the first bijection see Christensen
\cite[Proposition~13.0.2]{christensen20top}. We give the
proof with the atlas used for the obstruction sets.
By finite presentation an object over $\bfA_k$ is defined,
for some finite $S\supseteq T$, on a model of $X$ over the
ring
\eqn{
                  \prod_{v\in S}k_v\times\prod_{v\notin S}\cO_v .
}
Thus $\rho_X$ takes values in $K(X)$.

Suppose first that the coarse space is quasi-projective.
Take a vector bundle $F$ on $X$ faithful on the geometric
stabilizers \cite[Theorem~1.9]{oo25faithful}. Adding trivial
summands on the components, we may assume it has constant
rank $r\ge1$. Take $m\ge\max(2,r)$ and put
$E=(F\oplus\cO)^{\oplus m}$.
Let $U$ be the locus of $\PP_X(E)$ with trivial stabilizer.
It is an open subscheme of the quasi-projective coarse space
by \cite[Lemma~2.8]{bls16}. Every nonidentity element of a
geometric stabilizer has at least two eigenvalues on
$F\oplus\cO$. Its eigenspaces in $E$ therefore have codimension
at least $m$. The complement of $U$ in a geometric fibre is
the union of the projectivizations of these eigenspaces.
Hence the projection $u$ belongs to $\sP$.

Let $W\ra X$ be the $\GL_r$-torsor of frames of $F$.
To see that $u\in\sQ$, consider the factorization
\eqn{
 \xymatrix@C=3em{
 W\ar[rr]\ar[dr]&&U\ar[dl]^u\\
 &X
 }
 \qquad
 (e_1,\ldots,e_r)\mpt
 \bigl[(e_i,\delta_{i1})_{1\le i\le r}\bigr].
}
Here we append $m-r$ zero pairs. An automorphism
preserving this line acts on it by the scalar $1$ and
fixes the frame. It is trivial by
faithfulness. Since $H^1(k,\GL_r)=1$, the only twist of $W$
up to isomorphism is $W$ itself. Thus $u\in\sQ$ by
\cite[Definition~6.7]{lwcohdes}.

Take now $b:X'\ra X$ as in \cite[Proposition~6.5]{bls16}
with quasi-projective coarse space and take $u:U\ra X'$ as
above. We may take $b=\id$ in the quasi-projective case.
The fibres of $u$ are geometrically integral, whence the
assertion on geometric integrality. In the diagram
\eqn{
 \xymatrix@C=3em{
 U(A)\ar[r]^-u\ar[d]_{\rho_U}^{\sim}&
 X'(A)\ar[r]^-b\ar[d]^{\rho_{X'}}&X(A)\ar[d]^{\rho_X}\\
 K(U)\ar@{->>}[r]^-u&K(X')\ar@{->>}[r]^-b&K(X)
 }
}
the left vertical map is the comparison for schemes
\cite[\S2]{lwcohdes}. The lower arrows are surjective by
Lemmas~\ref{lem:integral-lines} and~\ref{lem:blowup}.
Thus $\rho_X$ is surjective.

For injectivity take $z,z'\in X(A)$ with
$\rho_X(z)=\rho_X(z')$. Since $\Delta_{X/k}$ is finite, we may write
$\underline{\operatorname{Isom}}_X(z,z')=\Spec B$ with $B$
a finite $\bfA_k$-algebra. A choice of local isomorphisms
gives a homomorphism of $\bfA_k$-algebras
\eqn{
                  B\ra\prod_v k_v .
}
Every $b\in B$ satisfies a monic equation over $\bfA_k$.
Outside a finite set of places the coefficients of this
equation are integral, hence so is the image of $b$. Thus
the homomorphism factors through $\bfA_k$, giving $z\simeq z'$.

The pullbacks on Brauer groups by $b$ and $u$ are isomorphisms
by Lemma~\ref{lem:blowup} and Proposition~\ref{pr:big-bundle}.
The proofs apply componentwise without geometric integrality.
Thus in both rows the Brauer--Manin set on $U$ is the inverse
image of that on $X$. The comparison on $U$ gives the one on
$X$. Applying it to all twists of finite \'etale torsors on
$X$ gives the comparison for $(\etBr)$.
}

\pf{[Proof of the image assertions of Lemma~\ref{lem:cohdes-atlases}]
For an arbitrary atlas in $\sP$ apply
Lemma~\ref{lem:integral-lines} and Proposition~\ref{pr:big-bundle}
to the successive projections. For $\clobs$ we take the finite
union over the connected components having a rational point,
which are geometrically integral.

Let $f:Y\ra X$ belong to $\sQ$. We apply
Lemma~\ref{lem:all-torsors} successively in the torsor tree
of $f$. At each vertex we may work on one geometrically
connected component defined over $k$, by
Lemma~\ref{lem:finite-components} applied to the scheme of
geometric components. Indeed we may first move the complex
points to this component. The resulting ad\`ele is
orthogonal on the component, since every torsor there extends
by the trivial torsor on the complement, and Brauer classes
extend by zero. At the last step we may lift the original
complex points arbitrarily through $f$ without changing
orthogonality. Thus
\eqn{
                    f\bigl(Y(A)^\etBr\bigr)=\XA^\etBr .
}

For $b$ the assertions on $\Br$ and $(\etBr)$ follow from
Lemma~\ref{lem:blowup}. Also $b$ is closed on ad\`eles with
compact fibres. Indeed in the proof of Lemma~\ref{lem:finite-closed}
the pullback to a local chart is now projective, so the local
map is closed with compact fibres. Properness gives the same
equalities on integral points and the product argument applies.
Since $b$ is surjective on rational points, we have
\eqn{
     b\bigl(\rescl{X'(k)}\bigr)=\rescl{b(X'(k))}
                             =\rescl{X(k)} .
}
This proves~\eqref{eq:cohdes-modification} for $\clobs$.

Let $v$ be an infinite place. For one blowup the local map
is closed and surjective. Its fibres are continuous images
of a point or of a projective space over $k_v$, hence
connected. The inverse image of a connected component is
therefore connected. Applying this successively we have
\eqn{
                 \pi_0(X'(k_v))\xra{\sim}\pi_0(X(k_v)).
}
On a smooth stack the equivalence classes for chains of paths
on smooth charts are open by the chart description in
Lemma~\ref{lem:finite-closed}, hence are the connected
components. Thus we may lift the translates at infinity of a
rational point through $b$ and then take closures.

For a projection $V\ra X$ as in~\eqref{eq:cohdes-P} and $v\mid\infty$
we have
\eqn{
                     \pi_0(V(k_v))\xra{\sim}\pi_0(X(k_v)).
}
Indeed the local map is open and surjective, with connected fibres.
In the projective space of a given object any two points of
the open can be joined by two lines in the open, by choosing
a general third point. The assertion is immediate in rank one.
Thus the inverse image of each connected component is connected.

In the proof of Proposition~\ref{pr:big-bundle} we may
prescribe the connected component at each infinite place and
use the same approximation at the finite places. More precisely,
choose a rational object of the base meeting the finite
conditions and lying in the required components at infinity.
Approximate in its fibre at the finite places, with the same
integral conditions elsewhere. At each infinite place the
resulting rational lift can be joined to the prescribed local
object by a chain of paths as above. This proves the assertion
for $\clobs_\infty$ and hence~\eqref{eq:cohdes-modification}.
}

We use $\rho_X$ to give $X(A)$ the restricted product topology
and put $\XA^\clobs=\rescl{\Xk}$. Henceforth assume $X$
geometrically integral. In comparisons involving a family
$\sE$ in~\eqref{eq:cohdes-def} we assume a scheme atlas in
that family only. Suppose that at every finite place $v$ the
group $\Aut(y_v)$ satisfies the hypothesis of
Corollary~\ref{cor:cohdes-nilpotent} for each $y_v\in X(k_v)$.
Put
\eqn{
 \XA_{\tu{alg}}=
 \{x\in\XA\mid x_v\text{ is algebraic for every complex }v\}.
}

\prop{\label{pr:cohdes-compare}
With the above notation we have
\al{
 \XA^{\tetBr_{\sE,\sE,\sM}}
   &=\XA^\etBr\qquad(\sE=\sP,\sQ),\notag\\
 \XA^{\tclobs_{\sP,\sP,\sM}}\cap\XA_{\tu{alg}}
   &=\XA^\clobs\cap\XA_{\tu{alg}}.\label{eq:cohdes-R}
}
}
\pf{
For $\obs=(\etBr)$ and $\sE=\sF=\sQ$ the surjectivity in
Lemma~\ref{lem:cohdes-atlas} is \cite[Lemma~6.8(3)]{lwcohdes}.
For $\sE=\sF=\sP$ and $\obs=\clobs,(\etBr)$ it suffices to consider
one projection~\eqref{eq:cohdes-P} over a smooth $k$-variety.
In rank one it is an isomorphism. In higher rank apply
Lemma~\ref{lem:integral-lines} and
Proposition~\ref{pr:big-bundle}. For $(\etBr)$ we use the
equivalence on finite \'etale covers and the isomorphism on
Brauer groups after each finite \'etale base change. Both
hold component by component without geometric integrality.
For $\clobs$ we take the finite union of the closures on the
connected components with a rational point. Each such component
is geometrically integral by smoothness.

Taking a scheme atlas in the indicated family and using
Lemmas~\ref{lem:cohdes-atlas} and~\ref{lem:cohdes-atlases}, we get
\eqn{
 \XA^\etBr\subseteq\XA^{\tetBr_{\sE,\sE,\sM}}\quad(\sE=\sP,\sQ),
 \qquad\XA^\clobs\subseteq\XA^{\tclobs_{\sP,\sP,\sM}}.
}
Conversely let $x\in\XA^{\tetBr_{\sE,\sE,\sM}}$ for
$\sE=\sQ$ or $\sP$. By~\eqref{eq:cohdes-edge} there is a
$y\in\XA^\etBr$ with an edge $\ol x_*\ra\ol y_*$ in $\sH_0(X)$.
By Lemma~\ref{lem:cohdes-rigidity} and
Corollary~\ref{cor:cohdes-nilpotent} we have $x_v\simeq y_v$
at every noncomplex place. Changing the complex components
preserves $\XA^\etBr$. Indeed for each finite \'etale torsor
we keep the same twist and choose lifts at the complex places,
where the Brauer group is zero. Thus $x\in\XA^\etBr$.

Similarly, for $x\in\XA^{\tclobs_{\sP,\sP,\sM}}\cap\XA_{\tu{alg}}$
we obtain $y\in\XA^\clobs$ with an edge $\ol x_*\ra\ol y_*$.
Now Lemma~\ref{lem:cohdes-rigidity} and
Corollary~\ref{cor:cohdes-nilpotent} give $x_v\simeq y_v$ at
every place.
}

\thm{[Comparison of the obstruction sets, cf.~Theorem~\ref{th:cohdes-intro}]\label{th:cohdes-comparison}
Let $X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over a number field $k$.
For each family assume a scheme atlas in that family.
Assume that the geometric
stabilizers are abelian or, more generally, that the local
automorphism groups satisfy the hypothesis of
Proposition~\ref{pr:cohdes-compare}.
In~\eqref{eq:cohdes-def} take $\sM$ to be the class of smooth
morphisms and $\sE=\sF$ to be either the family $\sQ$ of
quasi-torsorial morphisms or the family $\sP$ of finite
composites of the projections~\eqref{eq:cohdes-P}.
For $\obs=\Br$ or $(\etBr)$ we have
\eqn{
 \XA^\clobs\subseteq\XA^{\tclobs_{\sP,\sP,\sM}}
 \subseteq\XA^{\tobs_{\sP,\sP,\sM}}=\XA^\obs .
}
If $k$ is totally real, the first inclusion is an equality.
Over any number field $k$ we have
\eqn{
 \XA^\clobs=\XA^\obs\quad\Longleftrightarrow\quad
 \XA^{\tclobs_{\sP,\sP,\sM}}=\XA^{\tobs_{\sP,\sP,\sM}}.
}
For $\sQ$ we have $\XA^{\tetBr_{\sQ,\sQ,\sM}}=\XA^\etBr$.
}
\pf{
By~\eqref{eq:intro-incl} on schemes,
\cite[Theorem~5.7(3)]{lwcohdes} gives
\eqn{
 \XA^{\tclobs_{\sP,\sP,\sM}}
 \subseteq\XA^{\tetBr_{\sP,\sP,\sM}}
 \subseteq\XA^{\wt{\Br}_{\sP,\sP,\sM}}.
}
Together with Propositions~\ref{pr:cohdes-Br}
and~\ref{pr:cohdes-compare} and the identification of
Lemma~\ref{lem:cohdes-atlases}, this gives the asserted
inclusions and the equalities for $\Br$ and $(\etBr)$.
If $k$ is totally real, $\XA_{\tu{alg}}=\XA$, so
\eqref{eq:cohdes-R} gives $\XA^\clobs=\XA^{\tclobs_{\sP,\sP,\sM}}$.

For the equivalence, one implication follows from the inclusions.
Conversely, assume that
$\XA^{\tclobs_{\sP,\sP,\sM}}=\XA^{\tobs_{\sP,\sP,\sM}}$.
By~\eqref{eq:cohdes-R} we have
\eqn{
 \XA^\obs\cap\XA_{\tu{alg}}
       =\XA^\clobs\cap\XA_{\tu{alg}} .
}
It suffices to show that the left hand side is dense in $\XA^\obs$.

At a complex place $v$ the image of $X(\kb)$ is dense in
$X(k_v)$. Indeed we may lift to $U(k_v)$ and use \'etale
coordinates on the smooth scheme $U$ of
Lemma~\ref{lem:cohdes-atlases}. Here $\kb$ is dense in $k_v$
and the local inverse of an \'etale coordinate map takes
algebraic points to algebraic points since the fibres are zero
dimensional. Both $\XA^{\Br}$ and $\XA^\etBr$ are closed by
Section~\ref{sec:reduction}. Their complex components are
arbitrary since $\Br\CC=0$ and every finite \'etale torsor
over $\CC$ is trivial. Keeping the noncomplex components fixed, we therefore obtain
\eqn{
 \XA^\obs=\rescl{\XA^\obs\cap\XA_{\tu{alg}}}
          =\rescl{\XA^\clobs\cap\XA_{\tu{alg}}}
          \subseteq\XA^\clobs .
}
}

\cor{[see~\eqref{cor:intro-cohdes-flags}]\label{cor:cohdes-flags}
Fix a number field $k$. Then Conjecture~\ref{conj:stackct}
over $k$ is equivalent to
\eqn{
             \XA^{\tclobs_{\sP,\sP,\sM}}
                 =\XA^{\tetBr_{\sP,\sP,\sM}}
}
for every $X$ as in the conjecture with projective coarse
space and abelian geometric stabilizers. It is also equivalent to
\eqn{
 \XA^{\tclobs_{\sP,\sP,\sM}}=\XA^{\wt{\Br}_{\sP,\sP,\sM}}
}
for every such $X$ satisfying
$\pi_1^{\et}(\bar X)=1$ and $\Br\bar X=0$.
In both assertions we may restrict to the root stacks of
Theorem~\ref{th:root-reduction}(iv). On this class it
suffices to test $\XA^{\tclobs_{\sP,\sP,\sM}}=\XA$.
}
\pf{
By \cite[Proposition~6.5]{bls16} and Lemma~\ref{lem:blowup}
we may assume that the coarse space of $X$ is projective.
Take a faithful vector bundle on $X$ as in
Lemma~\ref{lem:cohdes-atlases} and let $p:Y\ra X$
be its complete flag bundle. A geometric stabilizer of
$Y$ is a finite subgroup of an upper triangular group.
Its intersection with the unipotent radical is trivial in
characteristic zero. Thus it embeds in the diagonal torus.

The stack $Y$ is smooth, proper and geometrically integral,
and is geometrically rationally connected by
Lemma~\ref{lem:rc-steps}. Since $p$ is a composite of
projective bundles, $Y$ has projective coarse space
by \cite[Lemma~2.8]{bls16}. By Lemma~\ref{lem:integral-lines}
and Proposition~\ref{pr:big-bundle},
\eqn{
 p(\YA)=\XA,\qquad
 \YA^\clobs=p^{-1}(\XA^\clobs),\qquad
 \YA^\etBr=p^{-1}(\XA^\etBr).
}
Thus $\XA^\clobs=\XA^\etBr$ if and only if
$\YA^\clobs=\YA^\etBr$. Apply Theorem~\ref{th:cohdes-comparison}
to $Y$.

For the second equivalence we start with the reduction in
Theorem~\ref{th:reduction-universal-gerbes}. The flag bundle preserves
the two conditions~\eqref{eq:intro-reduction} by the projective
bundle formula for finite \'etale covers and Brauer groups
over $\kb$, as in Proposition~\ref{pr:big-bundle}. For such $X$ every
finite \'etale torsor comes from $k$, so
$\XA^\etBr=\XA^{\Br}$. We conclude by the assertion for $\obs=\Br$
in Theorem~\ref{th:cohdes-comparison}. For the last assertion
apply the same theorem directly to $\mathcal R_m$ and use
Theorem~\ref{th:root-reduction}(iv), since
$\Br\mathcal R_m=\Br_0\mathcal R_m$ in this case.
}

\eg{\label{eg:frames-R}
Let $V$ be the scheme of frames of determinant one of
$E=\cO(-1)\oplus\cO(1)$ on $\PP^1$. The projection
$f:V\ra\PP^1$ is quasi-torsorial since $H^1(k,\SL_2)=1$.
We have
\eqn{
 f\bigl(V(\bfA_k)^\clobs\bigr)=\PP^1(k)
      \subsetneq\PP^1(\bfA_k)^\clobs=\PP^1(\bfA_k).
}
Indeed a frame over $a\in\PP^1$ gives a matrix of rank one
\eqn{
       k^2\xra{\sim}E_a\ra\cO(-1)_a\hra k^2
}
with image the line $a$. This defines a morphism from $V$
to the affine space of matrices. Since $k^4$ is closed in
$\bfA_k^4$, every point of $V(\bfA_k)^\clobs$ gives a single
matrix over $k$, hence a single line over $k$. Conversely every
rational line admits such a frame. The last equality follows
from weak approximation.
}

\subsection{Finite noncommutative stabilizers}

Let $H$ be a finite constant group. At a place $v$ write
$x_v,y_v\in BH(k_v)$ as continuous homomorphisms
$\varphi_v,\psi_v:\Gamma_{k_v}\ra H$, up to conjugacy.
We keep the discrete diagram $\La_n=\ZZ/n\ZZ$ for all
$n\ge2$ of Section~\ref{sec:cohdes-notation}.

\prop{\label{pr:cohdes-units}
For $x,y\in BH(\bfA_k)$ we have
$\ol x_*\simeq\ol y_*$ in $\sH_0(BH)$ if and only if
for every $v$ and $n\ge2$ there is a unit
$u_{v,n}\in\La_n[H]^\times$ of augmentation one such that
\eq{\label{eq:cohdes-intertwining}
 u_{v,n}\psi_v(\gamma)=\varphi_v(\gamma)u_{v,n}
                   \qquad(\gamma\in\Gamma_{k_v}).
}
}
\pf{
We adapt \cite[Example~6.21]{lwcohdes}, where the
coefficient ring is a field. We prove also the necessity
and pass from the local equivalences for all $n$ to one
equivalence over the ring of ad\`eles.

Suppose first that the direct images are equivalent.
Passing to left adjoints as in the proof of
Lemma~\ref{lem:cohdes-rigidity} gives $y^*\simeq x^*$
inducing the identity on pullbacks from $k$. Apply this
equivalence at $v$ to the left regular representation
$\La_n[H]$ on $BH$, with trivial action of $\Gamma_k$.
Let $u_{v,n}$ be the image of $1$. By naturality for
right translations the map on the regular representation is
\eqn{
           \La_n[H]\ra\La_n[H],\qquad [h]\mpt u_{v,n}[h]
                               \quad(h\in H).
}
Applying this to the inverse shows that $u_{v,n}$ is a unit.
Naturality for the augmentation gives $\ep(u_{v,n})=1$,
and Galois equivariance gives~\eqref{eq:cohdes-intertwining}.

Conversely, the two torsors are isomorphic at almost all
places. Indeed they are unramified there, and the images
of Frobenius in $H$ are conjugate. To see the latter take
$n=2$. For a conjugacy class $C$ in $H$, the sum $t_C$
of the coefficients on $C$ satisfies $t_C(ab)=t_C(ba)$.
Writing $\gamma$ for Frobenius we have
\eqn{
 t_C(\varphi_v(\gamma))
   =t_C(u_{v,2}\psi_v(\gamma)u_{v,2}^{-1})
   =t_C(\psi_v(\gamma)).
}
For a group element this value is $1$ or $0$ according as
it belongs to $C$ or not. Thus the conjugacy classes agree.
Outside a finite set $T$ these isomorphisms give an
isomorphism over the ring of ad\`eles away from $T$,
by finiteness of the isomorphism scheme as in
Lemma~\ref{lem:cohdes-atlases}.

For $v\in T$, the atlas $\Spec k_v\ra BH_{k_v}$ identifies
sheaves of $\La_n$-modules on the small \'etale site
with discrete $\La_n$-modules with continuous action of
$\Gamma_{k_v}\tm H$. The pullbacks by $y_v$ and $x_v$ are
restrictions along the respective homomorphisms
\eqn{
  \Gamma_{k_v}\rightrightarrows\Gamma_{k_v}\tm H,\qquad
       \gamma\mpt(\gamma,\psi_v(\gamma)),\quad
       \gamma\mpt(\gamma,\varphi_v(\gamma)).
}
On complexes multiplication by $u_{v,n}$ intertwines the
restrictions by~\eqref{eq:cohdes-intertwining}. We thus have
a natural isomorphism
before localization, equal to the identity on complexes
with trivial $H$-action. Thus it gives a natural equivalence
on the derived $\infty$-categories, using
\cite[Remark~3.5]{lwcohdes} for Cartesian complexes.
Precompose with restriction from $BH$ to $BH_{k_v}$.
Since the coefficient diagram is discrete, the product over
$n$ of these equivalences gives $y_v^*\simeq x_v^*$ on
$\sD(BH,\lam)$. No compatibility between distinct indices
is needed. Combining these equivalences with the isomorphism
away from $T$ under the decomposition
\eqn{
           \bfA_k=\prod_{v\in T} k_v\tm\bfA_k^{T}
}
gives $\theta:y^*\xra{\sim}x^*$ with
$\theta p^*=\id_{q^*}$ for $p:BH\ra\Spec k$.
Taking right adjoints gives the required equivalence in
$\sH_0(BH)$, including the identification over $q_*$.
}

For $\sP$ we can say more about the edge in
Lemma~\ref{lem:cohdes-atlas}.

\prop{\label{pr:cohdes-lisse}
Let $X$ be a smooth separated Deligne--Mumford stack of finite
type over $k$ with a scheme atlas $u:U\ra X$ in $\sP$.
Take $\sE=\sF=\sP$ and suppose that $\obs$ satisfies the
surjectivity hypothesis of Lemma~\ref{lem:cohdes-atlas}.
For $x\in\XA^\tobs$ we may choose
$y\in u(U(\bfA_k)^\obs)$ and an edge
$\ol\xi_*:\ol x_*\ra\ol y_*$ such that the adjoint
transformation induces an isomorphism
\eqn{
             \xi^*(M):y^*M\xra{\sim}x^*M
}
for every $n\ge2$ and every finite locally constant sheaf $M$
of $\La_n$-modules on $X$.
In particular, for every morphism $a:X\ra\mathcal G$ to a
finite \'etale gerbe over $k$, the same $y$ satisfies
$\ol{a(x)}_*\simeq\ol{a(y)}_*$ in $\sH_0(\mathcal G)$.
}
\pf{
For an algebraic space $T$ in the construction of
Section~\ref{sec:cohdes-notation} put
\eqn{
 P(T)=\bigcup_{a:V\ra T}a\bigl(V(\bfA_k)^\obs\bigr),
}
where $V$ runs through smooth separated schemes of finite type
over $k$. Let $b:W\ra T$ be a scheme atlas in $\sP$.
Since $V\tm_T W$ is affine over $V\tm_k W$, it is a scheme.
Applying the hypothesis to $V\tm_T W\ra V$, which belongs
to $\sP$, we obtain
\eqn{
                    P(T)=b\bigl(W(\bfA_k)^\obs\bigr).
}
Thus $P$ is functorial. For $f:T'\ra T$ in $\sP$ the map
$P(T')\ra P(T)$ is surjective, by composing an atlas of
$T'$ with $f$.

For such an $f$, inverse image on \'etale sheaves is fully
faithful. Indeed $f$ is smooth surjective with connected
geometric fibres. After any \'etale base change, for a section
$t$ of $f^*F$ we have
\eqn{
        \operatorname{pr}_1^*t=\operatorname{pr}_2^*t
                           \quad\text{on }T'\tm_T T',
}
where we retain the notation after base change. This can
be checked on geometric stalks, since $t$ is constant on
each geometric fibre. Thus $t$ descends uniquely by the
existence of \'etale local sections of $f$. Moreover
every finite locally constant sheaf of $\La_n$-modules on
$T'$ comes from $T$. Apply the equivalence on finite \'etale
covers in Proposition~\ref{pr:big-bundle} to the underlying
sheaf of sets and descend the module structure. The argument
there applies on smooth scheme charts and their relations.
Both assertions hold also for $u$ by \'etale descent.

For $c\in\sH_0(T)$ write $cN$ for the value of its underlying
functor at $N$. Consider the strictly full subcategory of
objects $c$ admitting an edge $c\ra\ol t_*$ for some
$t\in P(T)$ such that
\eq{\label{eq:cohdes-lisse}
 cN\in\sD^{\ge0}(T),\qquad
 \Hom_{\sD(T)}(M,cN)\xra{\sim}\Hom_{\sD(T)}(M,t_*N).
}
Here $\Hom$ is taken in the homotopy category, $M$ is as in
the statement on $T$ and $N$ is any sheaf of $\La_n$-modules
on $A$, both in degree zero at the index $n$. We require
\eqref{eq:cohdes-lisse} for the same edge for all $n,M,N$.
The given objects on schemes belong to this subcategory.
It is preserved by direct image, since inverse image is
$t$-exact and preserves finite local systems and
$f_*\ol{t'}_*\simeq\ol{f(t')}_*$.

For $K\in\sD^{\ge0}(T)$, taking $H^0K$ and using full
faithfulness on sheaves gives
\eqn{
 \Hom_{\sD(T)}(M,K)\xra{\sim}
                  \Hom_{\sD(T')}(f^*M,f^*K).
}
Choose $t'\in P(T')$ over $t$. By this formula and adjunction
the edge $f^*c\ra\ol{t'}_*$ adjoint to
$c\ra\ol t_*\simeq f_*\ol{t'}_*$ satisfies
\eqref{eq:cohdes-lisse} for $f^*M$, hence for all finite
local systems on $T'$. Conversely, given such an edge on
$T'$, take its adjoint and use the same formula. The condition
on negative cohomology descends since $f^*$ is conservative.
This proves {\Cech} descent for the subcategory. Indeed
$\sH_0$ satisfies descent, and by strict fullness and stability
under inverse image it suffices to test membership after
pullback to $T'$.

By the minimality of $\sC^\obsm$ on algebraic spaces recalled
before~\eqref{eq:cohdes-def}, its objects satisfy
\eqref{eq:cohdes-lisse}. If $x\notin\Xk$, apply this to
$u^*\ol x_*\in\sC^\obsm(U)$ and take the adjoint edge on $X$
as above, with $y=u(t)$. For $x\in\Xk$ take $y=x$ as in
Lemma~\ref{lem:cohdes-atlas}. By adjunction the bijection
in~\eqref{eq:cohdes-lisse} on $X$ is
\eqn{
 \Hom_{\sD(A)}(x^*M,N)\xra{\sim}\Hom_{\sD(A)}(y^*M,N)
}
induced by $\xi^*(M)$. Since both inverse images are sheaves
in degree zero, $\xi^*(M)$ is an isomorphism by Yoneda.

For the last assertion consider
\eqn{
 \theta=\xi^*a^*:a(y)^*\ra a(x)^*
             \qquad\text{on }\sD(\mathcal G).
}
Fix an index $n$. Since $a^*$ preserves finite local systems,
$\theta$ is an isomorphism on these sheaves. Every \'etale
sheaf of $\La_n$-modules on $\mathcal G$ is a filtered union
of finite locally constant subsheaves. Indeed take a finite
\'etale atlas $\Spec L\ra\mathcal G$ with $L/k$ finite.
Each germ on this atlas
is represented by a section over a finite extension $L'/L$.
The image of the resulting map from $\La_n[\Spec L']$ is
finite locally constant, as one sees on $\Spec L$, and so
are finite sums of such images. Since inverse images preserve
filtered unions of sheaves, $\theta$ is an isomorphism on
all sheaves at index $n$.

Both functors are exact and $t$-exact. The objects on which
$\theta$ is an equivalence are closed under shifts, since
suspension and loop are given by a cofibre and a fibre.
For any complex $K$ at this index the maps
\eqn{
            K\longleftarrow\tau_{\le i}K
                      \longrightarrow H^i(K)[-i]
}
induce isomorphisms on $H^i$ after either inverse image.
By naturality $H^i(\theta_K)$ is therefore an isomorphism
for every $i$. For a general object of $\sD(\mathcal G)$,
the inclusion of its component supported at $n$ induces an
equivalence at $n$ after either inverse image, since the
diagram $\lam$ is discrete. Thus $\theta$ is an equivalence
at every index. Passing to the right adjoints gives
$a_*\xi_*$, so the edge obtained from $\ol\xi_*$ by direct
image is an equivalence in $\sH_0(\mathcal G)$.
}

\thm{[see~\eqref{th:intro-cohdes-units}]\label{th:cohdes-units}
For every finite \'etale gerbe $\mathcal G$ over $k$ and
$\obs=\clobs,\clobs_\infty,(\etBr)$ we have
\eq{\label{eq:cohdes-units}
 \mathcal G(\bfA_k)^{\tobs_{\sP,\sP,\sM}}
    =\bigcup_{y\in\mathcal G(k)}
      \{x\in\mathcal G(\bfA_k):\ol x_*\simeq\ol y_*
                                \text{ in }\sH_0(\mathcal G)\}.
}
In particular these sets are empty for a nonneutral gerbe.
For $\mathcal G=BH$ with $H$ a finite constant group, an
adelic family of local homomorphisms belongs to this set
if and only if there is one continuous homomorphism
$\Gamma_k\ra H$ whose restrictions are conjugate to the
given ones in $\La_n[H]^\times$ at every place for every
$n\ge2$.
}
\pf{
Apply Theorem~\ref{th:gerbe-descent} to the identity of
$\mathcal G$. Each fibre over a $k$-object is $\Spec k$, so
$\mathcal G(\bfA_k)^\etBr=\mathcal G(k)$. Since the coarse
space is $\Spec k$, Lemma~\ref{lem:cohdes-atlases} gives a
scheme atlas $u:U\ra\mathcal G$ in $\sP$ with
$u(U(\bfA_k)^\etBr)=\mathcal G(k)$. Apply
Proposition~\ref{pr:cohdes-lisse} with $X=\mathcal G$,
$a=\id$ and $\obs=(\etBr)$. The surjectivity hypothesis
holds by the proof of Proposition~\ref{pr:cohdes-compare}.
This proves one inclusion for $(\etBr)$, hence also for
the two closures by \cite[Theorem~5.7(3)]{lwcohdes}.

Conversely, lift $y\in\mathcal G(k)$ to $z\in U(k)$ as in
Lemma~\ref{lem:cohdes-atlas}. For all three assignments,
$\ol y_*\simeq u_*\ol z_*\in\sC^\obsm(\mathcal G)$ by
\cite[Theorem~4.40(1),(3)]{lwcohdes}. Strict fullness gives
the reverse inclusion. For the last assertion apply
Proposition~\ref{pr:cohdes-units}, dividing each intertwining
unit by its augmentation.
}

For a smooth separated geometrically integral Deligne--Mumford
stack $X$ of finite type over $k$ put
\eqn{
 W(X)=\{x\in\XA:\ol x_*\ra\ol y_*
     \text{ in }\sH_0(X)\text{ for some }y\in\XA^\etBr\}.
}
For $\sE=\sP,\sQ$, assuming a scheme atlas in the indicated
family, we have
\eq{\label{eq:cohdes-W}
 \XA^\etBr\subseteq\XA^{\tetBr_{\sE,\sE,\sM}}
           \subseteq W(X)\subseteq\XA^{\Br}.
}
Indeed the first two inclusions follow from
Lemmas~\ref{lem:cohdes-atlas} and~\ref{lem:cohdes-atlases}
as in the proof of Proposition~\ref{pr:cohdes-compare}.
For the last inclusion the naturality square in the proof of
Proposition~\ref{pr:cohdes-Br} gives $x^*\beta=y^*\beta$ for
every $\beta\in\Br X$. Composition with direct image shows
that $W(X)$ is functorial in $X$.

\cor{\label{cor:cohdes-dihedral}
Suppose that for every finite group $D$, two homomorphisms
$D\ra H$ taking conjugate values at each element of $D$ are
conjugate in $H$. Then for $\mathcal G=BH$ all three sets on
the left of~\eqref{eq:cohdes-units} equal $BH(k)$. This applies to the
dihedral group $H=C_m\rtimes C_2$ with $m$ odd, where $C_2$
acts by inversion.
}
\pf{
Take $x,y$ as on the right of~\eqref{eq:cohdes-units}.
By the class sums in the proof of Proposition~\ref{pr:cohdes-units},
$\varphi_v(\gamma)$ and $\psi_v(\gamma)$ are conjugate for
every $\gamma\in\Gamma_{k_v}$. Applying the hypothesis to
the two projections of $\im(\varphi_v,\psi_v)$ gives
$x_v\simeq y_v$ for every $v$, hence $x=y$.

For the dihedral group the inverse images of $C_m$ coincide.
On this subgroup the two maps have the same kernel. Take an
element mapping to a generator of the first image. After
conjugation the maps agree on this element, hence on the
subgroup. If the subgroup has index two, we can also make
the images of a coset representative agree by conjugation
by a rotation. Indeed squaring on $C_m$ is bijective, so
all reflections are conjugate by rotations.
}

\eg{\label{eg:cohdes-dihedral}
For $H=C_{15}\rtimes C_2$ as above, over every number field $k$
we have
\eqn{
 BH(k)=BH(\bfA_k)^{\tetBr_{\sP,\sP,\sM}}\subsetneq W(BH).
}
Take a surjection $\psi:\Gamma_k\ra C_{15}$ and put
$y=[\psi]\in BH(k)$. For instance, choose a prime
$p\equiv1\bmod 15$ unramified in $k$ and take the compositum
of $k$ with the degree $15$ subfield of $\Q(\zeta_p)$. The
degree over $k$ is $15$ by total ramification at $p$.
Let $\tau$ act on $C_{15}=C_3\tm C_5$ by inversion on $C_3$
and the identity on $C_5$. Choose an unramified place $v$
with Frobenius mapping to a generator $d$ and replace
$\psi_v$ by $\varphi_v=\tau\circ\psi_v$ at this place alone.
The resulting $x$ is not global. Indeed a global homomorphism
giving $x$ would take values conjugate to those of $\psi$
on every element of $\Gamma_k$ by Chebotarev away from $v$,
whereas $\tau(d)$ is neither $d$ nor $d^{-1}$.

For $R=\ZZ/\ell^a\ZZ$ let $C_{15}$ act on $H$ by
$h\mpt\tau(b)hb^{-1}$ for $b\in C_{15}$. If $\ell\ne3$ take
the orbit $O$ of $1$, of size three. If $\ell=3$ take the
orbit of a reflection, of size five. Then
\eqn{
 u=\frac1{|O|}\sum_{h\in O}[h]\in R[H],\qquad
 \ep(u)=1,\qquad u[b]=[\tau(b)]u\quad(b\in C_{15}).
}
By the Chinese remainder theorem we obtain such an element
over every $\La_n$. As in Proposition~\ref{pr:cohdes-units},
multiplication by these elements at $v$ and the identity
elsewhere give a natural transformation $y^*\ra x^*$ equal
to the identity on pullbacks from $k$. Invertibility is
unnecessary for this construction. By adjunction we get an
edge $\ol x_*\ra\ol y_*$ in $\sH_0(BH)$, so $x\in W(BH)$.
Now apply Corollary~\ref{cor:cohdes-dihedral}.
}

\prop{\label{pr:cohdes-nowhere}
Suppose that $\pi_1^{\et}(\bar X)$ is nonabelian, the geometric
units are constant, $\Pic\bar X$ is finitely generated and
$\im(\Br X\ra\Br\bar X)$ is finite. Then $W(X)$ is nowhere
dense in $\XA^{\Br}$ for the restricted product topology.
In particular, the conclusion of
Theorem~\ref{th:nonabelian-quotient} on nowhere density holds
also for $\XA^{\tetBr_{\sE,\sE,\sM}}$ for either family.
}
\pf{
We may assume $\XA^\etBr\ne\varnothing$. Choose a finite
quotient of $\pi_1^{\et}(X)$ in which the image of
$\pi_1^{\et}(\bar X)$ is nonabelian, using~\eqref{eq:arith-pi}.
Apply Lemma~\ref{lem:geometric-test} to the corresponding
torsor. Since $\XA^\etBr$ is nonempty, \eqref{eq:CE}
gives a form $Z\ra X$ of the connected geometric cover for
the kernel on $\pi_1^{\et}(\bar X)$. This is a torsor under
a finite \'etale $k$-group $G$ with $\bar G=G(\kb)$ nonabelian.
Let $a:X\ra BG$ classify it.

Take models outside a sufficiently large finite set $T$.
For $x\in W(X)\cap K_T(X)$ take $y$ as in the definition of
$W(X)$. The tuple $a(y)$ is global since $y\in\XA^\etBr$.
We claim that it comes from $I_T(G)$. Indeed for $v\notin T$
the class $a(x_v)$ is unramified. Inertia $I_v$ acts trivially
on $\bar G$, so a cocycle for $a(y_v)$ restricts to a
homomorphism on $I_v$. For every prime $\ell$,
Lemma~\ref{lem:cohdes-rigidity} gives an extension $L/k_v$
of degree prime to $\ell$ over which the two torsors are
isomorphic. Thus this homomorphism vanishes on
$I_v\cap\Gamma_L$. Since $I_v$ is normal,
\eqn{
 [I_v:I_v\cap\Gamma_L]=[I_v\Gamma_L:\Gamma_L]\mid[L:k_v].
}
Its image therefore has order prime to every $\ell$.

As in Lemma~\ref{lem:finite}, put $B=(\Pic\bar X)_{\rm tors}$
and $\widehat D=B$. The Kummer construction and the
Hochschild--Serre diagram in its proof apply under the
hypotheses on $X$. Thus over a finite Galois extension $L/k$
there is a $D$-torsor classified by $c:X_L\ra BD_L$ and
there is a finite set $F\subseteq\Br X$ such that
\eqn{
       \Br X|_{X_L}\subseteq\langle F|_{X_L}\rangle+c^*\Br_1 BD_L.
}
As in Theorem~\ref{th:nonabelian-quotient}, choose a geometric
component of the product of the two torsors. Its stabilizer
$H\subseteq\bar G\tm D(\kb)$ contains $[\bar G,\bar G]\tm 1$
since $\bar Z$ is connected. Take a finite Galois extension
$M/k$ containing $L$, over which the component is defined,
splitting $G,D$ and trivializing all the torsors in $I_T(G)$.

If $v\notin T$ splits completely in $M$, then
\eqn{
                        a(y_v)=1,\qquad a(x_v)=1.
}
Indeed $G$ is constant at $v$ and the order of the image
of a homomorphism $\Gamma_{k_v}\ra\bar G$ divides every
splitting degree. Apply Lemma~\ref{lem:cohdes-rigidity}
for each prime. By local constancy, the conditions
$a(x_v)=1$ at all these places define a closed subset of
$K_T(X)$, as in the proof of Proposition~\ref{pr:relative-open}.

Take any $x$ satisfying these conditions in
$K_T(X)\cap\XA^{\Br}$ and $1\ne g\in[\bar G,\bar G]$.
At every sufficiently large such split $v$ choose a place $w$
of $M$ above $v$, so $M_w=k_v$. The $H$-torsor at $x_v$ is
unramified with Frobenius represented by $(1,d_v)$. Applying
Lemma~\ref{lem:split-frobenius} over $M$ at $w$, choose an
integral object $x'_v$ with Frobenius represented by $(g,d_v)$.
Thus
\eqn{
         c(x'_v)=c(x_v),\qquad a(x'_v)\ne 1=a(x_v).
}
The classes in $F$ extend at $v$ and have zero evaluation
at both objects. Hence all Brauer evaluations agree.
By Chebotarev we may make this change in any given
neighbourhood of $x$. This proves the assertion since
the $K_T(X)$ are open and cover $\XA$.

For $X=[Z/G]$ as in Theorem~\ref{th:nonabelian-quotient},
$\pi_1^{\et}(\bar X)$ surjects onto $\bar G$ and the
finiteness hypotheses follow from the proof of
Lemma~\ref{lem:finite}. The coarse space is projective,
so both atlases exist by Lemma~\ref{lem:cohdes-atlases}.
}

\prop{\label{pr:cohdes-commutator}
Let $H$ be a finite \'etale $k$-group with $H(\kb)$ nonabelian.
Suppose that there are morphisms
\eqn{
            BH\xra{i} X\xra{p} BH,\qquad pi\simeq\id_{BH}.
}
For $\sE=\sP,\sQ$, assuming a scheme atlas in the indicated
family, we have
\eq{\label{eq:cohdes-commutator}
 \XA^\etBr\subseteq\XA^{\tetBr_{\sE,\sE,\sM}}
                        \subsetneq\XA^{\Br} .
}
In particular for $X=BH$ the transformed \'etale Brauer--Manin
set equals the Brauer--Manin set if and only if $H$ is commutative.
}
\pf{
In \cite[Theorem~67]{cohdesindexing} the second strict inclusion
for $B\mathfrak S_{144}$ is obtained using a three-cycle conjugate
to its inverse. For general $H$ apply
Proposition~\ref{pr:cohdes-nowhere} to $BH$. Since $BH(k)$ is
nonempty, there exists $z\in BH(\bfA_k)^{\Br}\setminus W(BH)$.
Then $i(z)\in\XA^{\Br}$ and $i(z)\notin W(X)$ by functoriality
for $p$. Now use~\eqref{eq:cohdes-W}. For $H$ commutative
apply Corollary~\ref{cor:bg} and~\eqref{eq:cohdes-W}.
}

\subsubsection{A finite group criterion}

Recall that a finite group is $p$-hypoelementary if it has
a normal $p$-subgroup with cyclic quotient.

\prop{\label{pr:cohdes-conlon}
Let $\varphi,\psi:D\ra H$ be homomorphisms of finite groups.
The following conditions are equivalent.
\enmt{[(i)]
\item They are conjugate in $\La_n[H]^\times$ for every $n\ge2$.
\item They are conjugate in $\FF_p[H]^\times$ for every prime
$p$ dividing $|H|$.
\item For every prime $p$ and every $p$-hypoelementary
subgroup $L\subseteq D$, the restrictions to $L$ are
conjugate in $H$.
}
In particular in Theorem~\ref{th:cohdes-units} one may use
{\rm(iii)} at each $v$ for the image of the pair of local
homomorphisms in $H\tm H$.
}
\pf{
For $G=D\tm H$ let $U_\varphi$ be the transitive $G$-set
$H$ with action $(d,h)z=\varphi(d)zh^{-1}$, and similarly
for $\psi$. For any commutative ring $R$ an isomorphism
$R[U_\psi]\ra R[U_\varphi]$ of $R[G]$-modules is precisely
left multiplication by an intertwining unit of $R[H]$,
by compatibility with right translations.

By Conlon's theorem in the form of
\cite[Proposition~3.1]{sutherland21} the modules for $\FF_p$
are isomorphic if and only if the same holds for $\Z_p$,
or equivalently
\eqn{
          |U_\psi^B|=|U_\varphi^B|
 \quad\text{for every $p$-hypoelementary subgroup }B\subseteq G.
}
Taking $B$ to be the graph of $\psi|_L$ gives conjugacy on
$L$, since $1\in U_\psi^B$. Conversely, conjugacy on the
projection of $B$ to $D$ identifies the two $B$-sets.
Thus the test over $\FF_p$ is precisely the condition in
{\rm(iii)} for $p$. If $p\nmid |H|$ the image of $L$ in
$H\tm H$ is cyclic. A lift of a generator generates a
cyclic subgroup of $D$ on which conjugacy has already been
tested at any prime dividing $|H|$ if $H\ne1$. This proves
the assertions by reduction from $\Z_p$ and the Chinese
remainder theorem.
}

For a finite group $D$ acting on two sets of cardinality
$n$, the condition in {\rm(iii)} for $H=\mathfrak S_n$
amounts to equality of the numbers of fixed points of all
the indicated subgroups. Indeed every subgroup of a
$p$-hypoelementary group is again $p$-hypoelementary,
and the numbers of fixed points determine a finite group
set by counting orbits in decreasing order of the stabilizers
up to conjugacy.

For $X=B\mathfrak S_n$ and $y\in X(k)$ put
\eqn{
       E(y)=\{x\in\XA:\ol x_*\simeq\ol y_*
                             \text{ in }\sH_0(X)\}.
}
This is a finite set. Indeed where $y$ is unramified its
image is cyclic and the local kernel is unchanged under
conjugacy by units. At the remaining places there are only
finitely many \'etale algebras of degree $n$.

\thm{[Symmetric groups, cf.~Theorem~\ref{th:intro-cohdes-symmetric}{\rm(i)}]\label{th:cohdes-symmetric}
\label{th:cohdes-bound}
Let $n\ge2$, $H=\mathfrak S_n$ and $X=BH$.
The following conditions are equivalent.
\enmt{[(i)]
\item $\XA^{\tetBr_{\sP,\sP,\sM}}=X(k)$.
\item For every $v$ and every finite quotient $D$ of
$\Gamma_{k_v}$, two $D$-sets of cardinality $n$ are
isomorphic if their restrictions to every $p$-hypoelementary
subgroup are isomorphic for all $p$.
}
For every number field $k$ and every $n\ge24$ we have
\eq{\label{eq:cohdes-symmetric}
 X(k)=\XA^\etBr\subsetneq
 \XA^{\tobs_{\sE,\sE,\sM}}\subsetneq\XA^{\Br}
 \qquad(\sE=\sP,\sQ,\quad\obs=\clobs,\clobs_\infty,(\etBr)).
}
In the first difference one may take a point agreeing
away from any one prescribed $v\mid3$ with a degree $n$
field of Galois closure group $\mathfrak S_n$.

Let $m_n$ be the product of the primes $\le n$.
\enmt{[(a)]
\item If $\mu_{m_n}\subset k$ and $n<144$, then for every
$y\in X(k)$ and $x\in E(y)$ we have $x_v=y_v$ at every
$v\nmid n!$. In particular $|E(y)|$ is bounded in terms
of $k,n$.
\item If $n\ge144$, or if $n\ge24$ and $\mu_3\not\subset k$,
then for every $r\ge1$ and any finite set of places there
exist $r$ further places and one $y\in X(k)$ with
$2^r-1$ distinct points of $E(y)\setminus X(k)$ agreeing
with $y$ outside these $r$ places. We may take $y$ with
Galois group $\mathfrak S_n$.
}
Consequently $144$ is the least degree for which the
cardinalities $|E(y)|$ are unbounded over every number
field, varying $y$ over the fixed field.
}
\pf{[Proof of the equivalence and of~\eqref{eq:cohdes-symmetric}]
By Theorem~\ref{th:cohdes-units} and
Proposition~\ref{pr:cohdes-conlon}, {\rm(ii)} implies
{\rm(i)}. Suppose {\rm(ii)} fails at $v$. Take the finite
\'etale $k_v$-algebra of the first action and prescribe it
at $v$ for a monic polynomial of degree $n$ over $k$.
For repeated factors choose primitive elements with distinct
minimal polynomials. At three further finite places of large
residue cardinality prescribe squarefree factorization types
\eqn{
                  (n),\qquad(n-1,1),\qquad(2,1,\ldots,1).
}
This is possible by weak approximation and Krasner's lemma.
The resulting homomorphism $\rho:\Gamma_k\ra H$ is onto.
Indeed the image is transitive and a point stabilizer is
transitive on the remaining letters. Conjugating the
transposition therefore gives all transpositions.
Replace the action at $v$ by the second one and denote the
adelic point by $x$. By Propositions~\ref{pr:cohdes-conlon}
and~\ref{pr:cohdes-units} we have $\ol x_*\simeq\ol{[\rho]}_*$.
Thus $x$ belongs to all six transforms
in~\eqref{eq:cohdes-symmetric} by strict fullness, lifting
$[\rho]$ rationally to a scheme atlas in $\sP\cap\sQ$
as in Theorem~\ref{th:cohdes-units}.

If $x$ came from a homomorphism $\rho'$ over $k$, then by Chebotarev
away from $v$ the values of $\rho'$ and $\rho$ on every
element would be conjugate. Hence
\eqn{
    \ker\rho'=\ker\rho,\qquad \rho'=\sigma\circ\rho ,
}
where $\sigma$ is a class preserving automorphism of
$\mathfrak S_n$. Such an automorphism is inner. Indeed the
images of $(1\,i)$
are distinct pairwise noncommuting transpositions generating
$\mathfrak S_n$. Their supports have a common letter, since
otherwise they form a triangle and generate only
$\mathfrak S_3$. Relabelling now suffices. This contradicts
the choice at $v$.

For $B\mathfrak S_{144}$ over $\Q$ the construction in
\cite[Theorem~67]{cohdesindexing} uses two permutation
actions of $(\Z/2)^2\tm(\Z/3)^2$. We use instead
$D=\mathfrak S_3\tm C_2$, the dihedral group of order $12$.
Write $Z$ for its centre, $C$ for its subgroup of order $3$,
$R=CZ$, $A,B$ for its two subgroups isomorphic to
$\mathfrak S_3$, $U\subset A$ and $V\subset B$ for subgroups
of order $2$, and $P$ for a Sylow $2$-subgroup.
Take the two $D$-sets of Webster
\cite[\S5, (13)--(14)]{webster07}
\aln{
 \Omega_+&=2\{*\}\amalg D/C\amalg D/Z\amalg D/U\amalg D/V,\\
 \Omega_-&=D/R\amalg D/A\amalg D/B\amalg 2(D/P)\amalg D.
}
By counting the cosets $gL$ with $g^{-1}Jg\subseteq L$ we get
\eqn{
 \begin{array}{c|rrrrrrrrrr}
 J&1&C&Z&U&V&R&A&B&P&D\\ \hline
 |\Omega_+^J|&24&6&8&4&4&2&2&2&2&2\\
 |\Omega_-^J|&24&6&8&4&4&2&2&2&2&0 .
 \end{array}
}
These are all the subgroups up to conjugacy. Thus the two
sets become isomorphic on every proper subgroup. The group
$D$ itself is not $p$-hypoelementary for any $p$, since
$D/Z\simeq\mathfrak S_3$ and $D/C\simeq C_2^2$.
Adding $n-24$ fixed points on each side gives the assertion
for $n\ge24$ as soon as $D$ occurs locally.

Take $v\mid3$ and a uniformizer $\pi$ of $k_v$.
The Eisenstein polynomial $t^3+\pi t+\pi$ has discriminant
$-\pi^2(4\pi+27)$ of valuation three. Its splitting field
therefore has group $\mathfrak S_3$ with ramified quadratic
subfield. Adjoining the unramified quadratic extension gives
$D$. This proves the first strict inclusion. The second
follows from Proposition~\ref{pr:cohdes-commutator} and
monotonicity in $\obs$.
}

\rk{
For this $D$ the degree $24$ is least possible. Indeed
all proper subgroups in the table are hypoelementary for
some prime. The matrix $(|(D/L)^J|)_{J,L}$ is triangular
with nonzero diagonal on ordering by decreasing order.
Thus the differences of orbit multiplicities with all
proper fixed point counts zero span a line over $\Q$.
The above difference has a coefficient $1$, hence generates
the integral kernel. We do not assert minimality among all
local Galois groups.
}

\pf{[Proof of Theorem~\ref{th:cohdes-symmetric}{\rm(a), (b)}]
(a) At infinity use conjugacy on cyclic subgroups.
At a finite $v\nmid n!$ let $D\subseteq\mathfrak S_n\tm
\mathfrak S_n$ be the image of the two local actions.
The quotient is tame. Let $\tau$ generate inertia and
$\sigma$ be a lift of Frobenius. Writing $q_v$ for the
residue cardinality, we have
\eqn{
 D=\langle\tau,\sigma\rangle,\qquad
 \sigma\tau\sigma^{-1}=\tau^{q_v},\qquad
 q_v\equiv1\pmod p\quad(p\mid |D|).
}
Thus Frobenius acts on the $p$-part of inertia by an
automorphism of $p$-power order. Its prime-to-$p$ part
centralizes this subgroup. Consequently $D$ is nilpotent.
Indeed for each $p$ the $p$-parts of inertia and of the
chosen lift generate a $p$-group, and these groups commute
pairwise and generate $D$.

Suppose that the two $D$-sets are not isomorphic. Take
a subgroup $L\subseteq D$ minimal with different numbers
of fixed points. By Proposition~\ref{pr:cohdes-conlon},
$L$ has at least two noncyclic Sylow subgroups. Each Sylow
subgroup $L_p$ is generated by at most two elements since
its intersection with inertia and its quotient by that
intersection are cyclic. Put $R_p=L_p/\Phi(L_p)$, where
$\Phi(L_p)$ is the intersection of the maximal subgroups.
These have index $p$ and are normal. Thus $R_p$ is
elementary abelian of rank one or two, of rank one
precisely when $L_p$ is cyclic, since a proper subgroup
cannot map onto $R_p$. On $R_p$ take the formal differences
of finite sets with action, inflated to $L_p$,
\eqn{
 \Theta_p=
 \begin{cases}
 [R_p]-p[*],& |R_p|=p,\\
 [R_p]-\displaystyle\sum_{|U|=p}[R_p/U]+p[*],
                              & |R_p|=p^2 .
 \end{cases}
}
Their fixed point counts vanish on all proper subgroups,
as one checks on the lines if $|R_p|=p^2$. The external product $\Theta=\prod_{p\mid |L|}\Theta_p$
therefore has all proper fixed point counts zero and
nonzero count at $L$. Its coefficient at the orbit
$\prod_p R_p$ is one. By triangularity as above the
difference of the two restricted $L$-sets is a nonzero
integral multiple of $\Theta$.

For a formal sum of orbits put
$\|\sum a_U[L/U]\|=\sum |a_U|[L:U]$. This is multiplicative
for the external product over distinct primes, since the
stabilizers recover the factors. Thus
\eqn{
 2n\ge\|\Theta\|=\prod_{p\mid |L|}\|\Theta_p\|,\qquad
 \|\Theta_p\|=
 \begin{cases}
 2p,&|R_p|=p,\\
 2p(p+1),&|R_p|=p^2 .
 \end{cases}
}
In particular $2n\ge12\cdot24$, a contradiction.
The finite product of the cardinalities of $X(k_v)$ for
$v\mid n!$ gives the bound.

(b) For $n\ge144$ take $r$ further places prime to $6$
split in $k(\mu_6)$. At each place the unramified extension
of degree six and the sixth root of a uniformizer give the
quotient $D=C_6\tm C_6$. Take the positive and negative
parts of $\Theta_2\Theta_3$ for $L=D$. These are the two
sets of degree $144$ of \cite[Theorem~67]{cohdesindexing}.
They agree on every proper subgroup and $D$ is not
$p$-hypoelementary for any $p$.

If $\mu_3\not\subset k$, we may instead take $r$ places
prime to $6$ inert in $k(\mu_3)$. Over the unramified
quadratic extension adjoin the sixth root of a uniformizer
of $k_v$. Frobenius extends to an involution fixing the
root and acts by inversion on $\mu_6$. This gives the
dihedral group and the two sets of degree $24$ above.

In each case add fixed points to obtain degree $n$.
Prescribe the first action simultaneously at the $r$
places in the polynomial construction used to
prove~\eqref{eq:cohdes-symmetric}. Substitute the second
action on any nonempty subset of them. The same Chebotarev
argument excludes every resulting point from $X(k)$.

For $n<144$ take $k=\Q(\mu_{m_n})$. By (a) the cardinalities
$|E(y)|$ are bounded over this field, whereas for $n\ge144$
they are unbounded over every number field by (b).
}

\subsubsection{A solvable group of order $864$}

In \cite[Example~6.21]{lwcohdes} Lv and Wu change a global
torsor at one place by an outer automorphism which becomes
inner in the group algebra over $\FF_7$. We use two embeddings
of the same abelian group in $H$ and construct intertwining
units simultaneously for all $\La_n$.

Put $P=\FF_2^2$, $Q=\FF_3^2$ and $D=P\tm Q$ with their
additive group laws. Let $B\subset\GL(Q)$ be the group of
signed permutation matrices. Identify $\GL(P)$ with
$\mathfrak S_3$ by its action on the three nonzero vectors.
Put
\eqn{
 \Delta=\{(a,b)\in\GL(P)\tm B:
                    \operatorname{sgn}(a)=\det b\},\qquad
 H=D\rtimes\Delta ,
}
identifying $\FF_3^\times$ with $\{\pm1\}$. Then $|\Delta|=24$
and $H$ is solvable of order $864$. Take a transvection
$c$ of $P$ and put $\tau=(c,1)$. The two embeddings
\eqn{
            D\ra H,\qquad d\mpt d,\quad d\mpt\tau(d)
}
are not conjugate since the action of $H$ on $D$ has image
$\Delta$ and $\tau\notin\Delta$.

Let $L_D\subseteq BH(\bfA_k)$ be the inverse image of the
trivial torsor in $B(H/D)(\bfA_k)$. For a continuous
homomorphism $\rho:\Gamma_k\ra D$ put $y=[\rho]\in BH(k)$ and
\eqn{
 S(\rho)=\{v:\im\rho_v=D\},\qquad
 E_\rho=\{x\in BH(\bfA_k):\ol x_*\simeq\ol y_*
                       \text{ in }\sH_0(BH)\}.
}
Here $S(\rho)$ is finite since the unramified images are cyclic.

\prop{\label{pr:cohdes-fibres}
For $\obs=\clobs,\clobs_\infty,(\etBr)$ and $\sE=\sP,\sQ$,
\eqn{
 BH(\bfA_k)^{\tobs_{\sE,\sE,\sM}}\cap L_D
       =W(BH)\cap L_D=\bigcup_{\rho:\Gamma_k\ra D}E_\rho .
}
More precisely,
\eq{\label{eq:cohdes-fibres}
 E_\rho=\bigl\{([\tau^{e_v}\circ\rho_v])_v:
        e_v\in\{0,1\},\ e_v=0\text{ for }v\notin S(\rho)\bigr\}.
}
If $m=|S(\rho)|$, then $|E_\rho|=2^m$. Its intersection
with the image of $BH(k)$ consists of $[\rho]$ and
$[\tau\circ\rho]$, distinct in $BH(\bfA_k)$ if and only if $m>0$.
}
\pf{
Suppose first that there is an edge $\ol x_*\ra\ol y_*$
with $y=[\rho]$. At each finite place the projection of $x_v$
to $H/D$ becomes trivial over an extension of degree prime to
$\ell$ for every prime $\ell$, by Lemma~\ref{lem:cohdes-rigidity}.
The order of its image divides each such degree. Thus $x_v$
is given by a homomorphism $\varphi_v:\Gamma_{k_v}\ra D$.
Over an extension of odd degree $\varphi_v$ and $\rho_v$
are conjugate in $H$. Hence for some $a\in\GL(P)$ the
homomorphism $\operatorname{pr}_P\varphi_v-a\operatorname{pr}_P\rho_v$
to $P$ vanishes on a subgroup of odd index and so vanishes
everywhere. Using an extension of degree prime to $3$ for
the second projection, we obtain $b\in B$ with
\eqn{
 \operatorname{pr}_Q\varphi_v=b\operatorname{pr}_Q\rho_v,
 \qquad \varphi_v=(a,b)\circ\rho_v .
}
The two cosets of $\Delta$ give the two possibilities
in~\eqref{eq:cohdes-fibres}.

If $\im\rho_v\ne D$, at least one projection has rank at most
one since $|P|$ and $|Q|$ are coprime. On $P$ a transvection
fixes any prescribed line pointwise, and on $Q$ the same holds
for a reflection in $B$. Thus some element outside $\Delta$
fixes $\im\rho_v$ pointwise, so the two possibilities coincide.
If $\im\rho_v=D$, they are distinct by nonconjugacy.
At the infinite places $x_v\simeq y_v$ by
Lemma~\ref{lem:cohdes-rigidity}, since $BH(\CC)$ is a singleton.

Conversely, we construct the units in
Proposition~\ref{pr:cohdes-units} for the two embeddings of $D$.
Let $R=\ZZ/\ell^a\ZZ$ and take $W=P$ if $\ell\ne2$, $W=Q$
if $\ell=2$. For each line $L$ of $W$ put
\eqn{
 b_L=\frac1{|L|}\sum_{z\in L}[z],\qquad
 b_W=\frac1{|W|}\sum_{z\in W}[z],\qquad
 e_L=b_L-b_W,\quad e_W=b_W
}
in $R[D]$, where $[z]$ denotes a group element in the group
algebra. The $e_L$, including $e_W$, are orthogonal
idempotents with sum $1$. Indeed $b_L b_{L'}=b_W$ for
distinct lines and every nonzero vector belongs to one line.

For each line $L$ take $\delta_L$ acting trivially on
the other factor and on $W/L$, with
$\delta_L\notin\Delta$. On $P$ take the transvection with
$\im(\delta_L-1)=L$. On $Q$ take a reflection
with $(-1)$-eigenspace $L$. For the two coordinate lines
use the diagonal sign changes, and for the two remaining
lines use the interchange of coordinates and its negative.
For $L=W$ use any one of these choices for $W$.
Then $\delta_L^2=1$, $g_L=\tau\delta_L\in\Delta$ and
\eqn{
 [g_L]e_L[g_L]^{-1}=e_{\tau L},\qquad
             [\delta_L(d)]e_L=[d]e_L\qquad(d\in D).
}
In particular
\eqn{
 [g_L][d]e_L=[g_L][\delta_L(d)]e_L
            =[\tau(d)][g_L]e_L .
}
Thus, summing over the lines and $W$, we have
\eq{\label{eq:all-coefficient-unit}
 u=\sum_L[g_L]e_L,\qquad u^{-1}=\sum_L e_L[g_L]^{-1},
 \qquad u[d]=[\tau(d)]u .
}
Indeed $[g_L]e_L=e_{\tau L}[g_L]$, so in either order
the two sums multiply to $1$ by orthogonality. Only
$e_W$ contributes to the augmentation, giving $\ep(u)=1$.
The Chinese remainder theorem gives such a unit over every
$\La_n$. This proves~\eqref{eq:cohdes-fibres} and the count.

If $x\in E_\rho$ is given by $\rho':\Gamma_k\ra H$, then
$\rho'(\gamma)$ and $\rho(\gamma)$ are conjugate for every
$\gamma\in\Gamma_k$ by Chebotarev applied to $\im(\rho,\rho')$
away from $S(\rho)$ \cite[Theorem~VII.13.4]{neukirch_alnt}.
Thus $\ker\rho'=\ker\rho$. If $m>0$, restriction at one
place of $S(\rho)$ determines the induced embedding $D\hra H$
up to conjugacy. Hence $\rho'$ is conjugate to $\rho$ or
$\tau\circ\rho$ and both choices occur. We obtain
\eqn{
       E_\rho\cap BH(k)=\{[\rho],[\tau\circ\rho]\}
                              \quad(m>0).
}
For $m=0$ the set $E_\rho$ consists of $[\rho]$ alone.

It remains to compare the three sets in the first assertion.
On smooth schemes both closures are contained in the \'etale
Brauer--Manin set. Thus by \cite[Theorem~5.7(3)]{lwcohdes}
and~\eqref{eq:cohdes-W} the first set is contained in the
second. For $x\in W(BH)\cap L_D$ we have an edge to a global
point by Corollary~\ref{cor:bg}. The same splitting degree
argument in $H/D$ shows that this point projects to the trivial
torsor at each finite place, hence globally by Chebotarev.
It is therefore given by some $\rho:\Gamma_k\ra D$. The
calculation above gives $x\in E_\rho$. Finally $y=[\rho]$
lifts to a rational point $z$ of the common atlas $u:U\ra BH$
of Lemma~\ref{lem:cohdes-atlases}. For $x\in E_\rho$ we have
\eqn{
 \ol z_*\in\sC^\obsm(U),\qquad
 \ol x_*\simeq\ol y_*\simeq u_*\ol z_*\in\sC^\obsm(BH)
}
by \cite[Theorem~4.40(1),(3)]{lwcohdes}. Now
\eqref{eq:cohdes-def} gives the remaining inclusion.
}

\thm{[A solvable counterexample, cf.~Theorem~\ref{th:intro-cohdes-solvable}{\rm(ii)}]\label{th:cohdes-solvable}
Let $H$ be the solvable group of order $864$ above. Over
every number field $k$, for any faithful $k$-representation
$V$ of $H$ and for both
\eqn{
           X=BH,\qquad X=[\PP(k\oplus V)/H]
}
and for $\sE=\sP,\sQ$ we have
\eq{\label{eq:cohdes-solvable}
 \XA^\clobs=\XA^{\clobs_\infty}=\XA^\etBr
       \subsetneq\XA^{\tobs_{\sE,\sE,\sM}}\subsetneq\XA^{\Br}
}
for $\obs=\clobs,\clobs_\infty,(\etBr)$. The middle set
is nowhere dense in $\XA^{\Br}$.
Both stacks are smooth proper geometrically rationally
connected with projective coarse space. The second has
trivial generic stabilizer. We may take $\dim V=7$.
For every $a\ge1$ and any prescribed finite set of places,
there are $a+1$ further places and a $y\in X(k)$ such that
at least $2^{a+1}-2$ distinct points $x$ in the first
difference in~\eqref{eq:cohdes-solvable} agree with $y$
outside these $a+1$ places and satisfy
$\ol x_*\simeq\ol y_*$ in $\sH_0(X)$.
}
\pf{
Let $E=k(\mu_6)$. Choose $a+1$ distinct finite places
$v_0,\ldots,v_a$ of $k$ split in $E$ and prime to $6$,
outside the prescribed set. We construct a Galois extension
$K/k$ with group $D=C_6\tm C_6$ and decomposition group
$D$ at all these places. At one place of $E$ above each
$v_i$ prescribe two local sixth power classes, that of a
unit generating the multiplicative group of the residue
field and that of a uniformizer. Their sixth roots give
respectively the unramified and a totally ramified cyclic
extension of degree six.

If $E=k$ choose $b_1,b_2\in k^\times$ with these classes
by weak approximation. Otherwise let $\sigma$ generate
$\Gal(E/k)$ and take $b_j=t_j/\sigma(t_j)$ with $t_j$
in the prescribed classes at the chosen places and in the
trivial class at their conjugates. Put
\eqn{
         K'=E(\sqrt[6]{b_1},\sqrt[6]{b_2}).
}
The local degrees give $\Gal(K'/E)=D$. In the quadratic case
$\sigma$ extends to an involution inverting both chosen
radicals. This follows also from the presentation by the
two binomials, since $[K':E]=36$. The involution commutes
with $D$ since it inverts $\mu_6$. Take $K$ to be its fixed
field, and $K=K'$ if $E=k$. This proves the assertion on the
decomposition groups.

Write $\rho:\Gamma_k\twoheadrightarrow D\hra H$ for the
resulting homomorphism and $y=[\rho]\in BH(k)$. For each
nonempty proper subset $I\subsetneq\{0,\ldots,a\}$ put
\eqn{
    x_v=
      \begin{cases}
          [\tau\circ\rho_{v_i}]& v=v_i,\quad i\in I,\\
          y_v&\text{otherwise}.
      \end{cases}
}
Since $v_0,\ldots,v_a\in S(\rho)$, Proposition~\ref{pr:cohdes-fibres}
gives $2^{a+1}-2$ distinct points $x\in E_\rho\setminus BH(k)$.

For example, over $\Q$ with $a=1$ we may take $v_0=7$,
$v_1=61$ and the following extension.
Let $F$ be the subfield of degree six in $\Q(\zeta_{61})$
and put $K=\Q(\zeta_7)F$, where $\zeta_m$ is a primitive
$m$th root of unity. By the Chinese remainder theorem
$\Gal(K/\Q)\simeq C_6\tm C_6\simeq D$. The decomposition
groups at $7$ and $61$ are both $D$. Indeed at each prime
one factor is totally ramified and the Frobenius in the
other factor has order six, since
\eqn{
       61\equiv5\pmod7,\qquad
       7^{20}\equiv47,\quad 7^{30}\equiv-1\pmod{61}.
}
Here the subgroup fixing $F$ has order ten, so neither
$7^2$ nor $7^3$ belongs to it.

For $BH$ the torsor $\Spec k\ra BH$ gives, as in the
introduction,
\eqn{
                         BH(\bfA_k)^\etBr=BH(k).
}
The archimedean paths in Definition~\ref{def:vertical-closure}
are constant on isomorphism classes for $BH$ since a finite
\'etale torsor is locally constant on such paths. Thus the
three sets on the left of~\eqref{eq:cohdes-solvable} coincide
for $BH$. The other stack is a projective bundle over $BH$
with a section given by the trivial summand. Apply
Proposition~\ref{pr:big-bundle} to the closure and the
\'etale Brauer--Manin set. The projection carries
$\XA^{\clobs_\infty}$ into $BH(k)$, so the three sets
coincide also in this case.

In the projective bundle case replace $x,y$ by their images
under the section. Projection to $BH$ shows that $x$ still
lies outside $\XA^\etBr$, and composition with the direct
image of the section gives $\ol x_*\simeq\ol y_*$ in
$\sH_0(X)$. For both stacks take the common atlas
$u:U\ra X$ of Lemma~\ref{lem:cohdes-atlases}. The rational
point $y$ lifts to $z\in U(k)$ by the construction of $U$.
For each of the three assignments and both families we have
\eqn{
 \ol z_*\in\sC^\obsm(U),\qquad
 \ol x_*\simeq\ol y_*\simeq u_*\ol z_*\in\sC^\obsm(X)
}
by \cite[Theorem~4.40(1),(3)]{lwcohdes}. This gives the
point in the difference by~\eqref{eq:cohdes-def}. The inclusion
of the common set follows in the same way by lifting its
points to $U(\bfA_k)^\clobs$ by Lemma~\ref{lem:cohdes-atlases}.
All three transforms are contained in $W(X)$ as in the proof
of Proposition~\ref{pr:cohdes-fibres}. Thus
Proposition~\ref{pr:cohdes-nowhere} gives nowhere density
and the second strict inclusion since $X(k)\ne\varnothing$.

Finally both stacks are quotients of projective spaces by a
finite group, hence smooth and proper with projective coarse
space. The family in Definition~\ref{def:stackrc} is obtained
by composing with the atlas. For the second stack no
nonidentity element acts by a scalar, so its fixed locus
is proper. This proves generic freeness.

For $\dim V=7$ take the scalar extension to $k$ of
\eqn{
        \bigoplus_{\chi\ne1}\Q e_\chi\ \oplus\ \Q(\zeta_3)^2,
}
where $\chi$ runs through the nontrivial characters of $P$.
Let $P$ act on $\Q e_\chi$ by $\chi$ and $\GL(P)$ by
permutation of the basis vectors. On
$\Q(\zeta_3)^2$ let $Q$ act by the two coordinate characters
with values in $\mu_3$, and let $B$ act by interchanging the
factors and by conjugation in each factor for the respective
sign changes. These actions are faithful on the corresponding
semidirect products. Restrict their direct sum to $H$.
}

\subsection{Stable bundles with fixed determinant}

Let $C/k$ be a smooth projective geometrically integral curve of
genus $g\ge2$ over a number field, $r\ge2$ and $L$ a line bundle
of degree $d$ on $C$. We denote by $X$ the stack of pairs
\eqn{
             (E,\theta),\qquad \theta:\det E\xrightarrow{\sim}L,
}
where $E$ is a geometrically stable vector bundle of rank $r$.
Over a $k$-scheme $T$ we take $E$ on $C\times T$ and pull back
$L$ from $C$. Thus $X$ is a $\mu_r$-gerbe over the stable
moduli scheme $M_C^{\rm s}(r,L)$. Indeed, locally for the fppf
topology we may choose a bundle and an isomorphism of its
determinant with $L$. A scalar $\lambda$ acts on the latter
line by $\lambda^r$. We recall that the stable moduli scheme
is quasi-projective and is projective if $(r,d)=1$, since in
this case semistability implies stability. For the comparison
of the coarse spaces over $\kb$ see
\cite[\S2, Proposition~2.1]{hoffmann12fixed}. The stack $X$ is
smooth, since $H^2(C,\mathcal{E}nd(E))=0$ and the trace splits
in characteristic zero.

\thm{[see~\eqref{th:intro-cohdes-bundles}]\label{th:cohdes-bundles}
Suppose that $(g,r)\ne(2,2)$ or $d$ is odd. Let $U\subseteq X$
be open with $\operatorname{codim}_X(X\setminus U)\ge2$.
\enmt{[(i)]
\item Let $K/k$ be any extension, $B$ a projective curve over
$K$ and $Z\subset B$ a finite closed subscheme. Every
morphism $Z\ra U_K$ extends, up to isomorphism, to a
morphism $B\ra U_K$.
\item For $\sE=\sP,\sQ$ we have
\eqn{
 \rescl{U(k)}=U(A)^{\etBr}=U(A)^{\tetBr_{\sE,\sE,\sM}}
             =U(A)^{\Br}=U(A).
}
In particular $X$ satisfies arithmetic purity.
\item If $(r,d)=1$, then $X$ is a smooth proper geometrically
rationally connected Deligne--Mumford stack satisfying
Conjecture~\ref{conj:stackct}.
}
}
\pf{
For the presentation by extensions on the coarse space
see also Biswas and Sengupta \cite[proof of Proposition~2.1]{bs18bundles}.
For the coarse space with fixed determinant class see
\cite[Lemma~76 and Theorem~77]{cohdesindexing}. We use the
extensions of \cite[\S49, (115)]{cohdesindexing} and give
the dimension estimate of (113) there with $\theta$ fixed.
To interpolate over $B$ we keep this isomorphism in the
family of extensions.

Take a line bundle $J$ on $C$ such that
\eqn{
 L'=L\otimes J^{\otimes r},\qquad D=\deg L',\qquad D/r>2g.
}
On the affine space $W=\operatorname{Ext}^1_C(L',\cO_C^{r-1})$
we have the universal extension
\eq{\label{eq:cohdes-univ-extension}
          0\ra\cO_C^{r-1}\ra E'\ra L'\ra0 .
}
On the stable open $W^{\rm s}$ we obtain a morphism
$p:W^{\rm s}\ra X$ by taking $E=E'\otimes J^{-1}$ with the
isomorphism induced by~\eqref{eq:cohdes-univ-extension}.

We show that $p$ is smooth and surjective on objects over
every field extension of $k$. Over the stack of pairs
$(E',\det E'\simeq L')$ with $H^1(C,E')=0$, the extensions
\eqref{eq:cohdes-univ-extension} form an open in the vector
bundle of $(r-1)$-tuples of sections of $E'$. This open is
defined by independence of the sections at every point of $C$. Indeed the isomorphism of
determinants identifies the quotient with $L'$ and
$\operatorname{Hom}_C(L',\cO_C)=0$.

Let $E'$ be stable over an extension $K/k$. By Serre duality
and the slope inequality we have
\eqn{
             H^1(C_{\bar K},E'_{\bar K}(-x))=0
                           \quad(x\in C(\bar K)).
}
Thus $E'$ is generated by its sections. At a given $x$
dependence imposes two conditions. Varying $x$ we obtain a
proper closed subset of the space of tuples. Since $K$ is
infinite, the complementary open has a $K$-point.

We claim that $W\setminus W^{\rm s}$ has codimension at least
two. We work over $\kb$. If $H^1(C,E')\ne0$, the image of
$H^0(C,L')\ra H^1(C,\cO_C)^{r-1}$ is annihilated by some
$0\ne(\omega_i)\in H^0(C,\omega_C)^{r-1}$. For a given
$(\omega_i)$ this imposes $h^0(C,L')$ independent linear
conditions on $W$. Indeed the dual map is
\eqn{
 H^0(C,L')\longrightarrow H^0(C,L'\otimes\omega_C)^{r-1},\qquad
                 u\mpt(u\omega_i)_i ,
}
which is injective. Varying $[(\omega_i)]$ gives codimension
at least $h^0(C,L')-(r-1)g+1=D-rg+2$.

On the open $H^1(C,E')=0$ we use the smooth morphism above.
For a saturated subbundle $F\subset E'$ of rank $s$, $0<s<r$,
and degree $e$, put $Q=E'/F$. Before fixing the determinant
the stack of such exact sequences has dimension
\aln{
 (s^2+(r-s)^2)(g-1)-\chi(Q^\vee\otimes F)
  &=(r^2-s(r-s))(g-1)-re+sD .
}
Here the relative dimension over the pair $(F,Q)$ is
$\dim\operatorname{Ext}^1(Q,F)-\dim\operatorname{Hom}(Q,F)$.
Fixing the isomorphism $\det E'\simeq L'$ subtracts $g-1$
from this dimension and from $r^2(g-1)$ for the stack of
bundles. Indeed, after base change by the smooth surjection
$N\mpt L'\otimes N^{\otimes r}$ from the degree zero Picard
stack to the degree $D$ Picard stack, tensoring by $N$ gives
the product with the fiber over $L'$. Forgetting $F$ is
representable. Since $H^1(C,Q)=0$, for a destabilizing $F$
we have
\eqn{
 sD/r\le e\le D-(r-s)(g-1),\qquad
 s(r-s)(g-1)+re-sD\ge2 .
}
The last expression is a lower bound for the codimension.
Only finitely many pairs $(s,e)$ occur, and for each pair the
subbundles over $W$ form an open of a relative Quot scheme.
This proves the claim. In particular $X$ is geometrically
integral and $V=p^{-1}(U)$ has complement of codimension at
least two in $W$.

We prove (i), making the base change to $K$ and omitting
the subscript $K$. Lift the given object over $Z$ to $V$.
This is possible over the residue fields by the first assertion
and then over $Z$ by smoothness. Take a sufficiently high power
$N$ of an ample line bundle on $B$ so that $N^{\otimes r}\otimes
\mathcal I_Z$ is generated by its sections and has vanishing
$H^1$. Choose a trivialization of $N|_Z$. Using its $r$-th
power, prescribe the lift as the restriction of a section
\eqn{
                 w\in W\otimes_K H^0(B,N^{\otimes r}).
}
The open $V$ is invariant under homotheties. Indeed, over an
algebraically closed field scaling an extension preserves
the middle term up to isomorphism, and we can correct its
determinant by a scalar. Thus the condition $w(x)\in V$ is
independent of the trivialization at $x$. The prescribed
sections form a nonempty affine space and evaluation at any
geometric point outside $Z$ is surjective by the choice of
$N$. The incidence of $w(x)\notin V$ has codimension at least
two in the product with $B$. Its projection is closed by
properness and has positive codimension since $\dim B=1$.
We can therefore choose $w$ over $K$ avoiding it.

By the K\"unneth formula $w$ defines on $C\times B$ an
extension
\eqn{
 0\ra(\cO_C\boxtimes N^{\otimes r})^{r-1}\ra\mathcal F
   \ra L'\boxtimes\cO_B\ra0 .
}
Put $\mathcal E=\mathcal F\otimes
(J^{-1}\boxtimes N^{\otimes(1-r)})$. We have canonically
\eq{\label{eq:cohdes-det-pencil}
 \det\mathcal E\simeq
 (L'\otimes J^{\otimes(-r)})\boxtimes
 N^{\otimes(r(r-1)+r(1-r))}=L\boxtimes\cO_B .
}
With the chosen trivialization on $Z$, this is the prescribed
isomorphism of determinants. Thus we obtain (i).

For (ii) let $(x_v)\in U(\Ak)$. Fix a model outside finitely
many places and a basic neighborhood given by open conditions
at $S$ and integrality elsewhere. Choose $a\in V(k)$.
Enlarging $S$ if necessary, we may assume $p(a)$ integral
outside $S$, imposing the original integral conditions at
the added places. Lift $x_v$ to $V(k_v)$ for $v\in S$. By
weak approximation on $W$ we can choose $b\in V(k)$ close
enough to these lifts. By (i) there is a morphism
\eqn{
        f:\PP^1_k\ra U,\qquad f(0)\simeq p(a),\quad
                                   f(1)\simeq p(b).
}
Extend $f$ over the integers outside a finite $S'\supseteq S$.
At $S'\setminus S$ the integral conditions hold in a
neighbourhood of $0$ by openness. Take $t\in\PP^1(k)$ close
enough to $1$ at $S$ and to $0$ at $S'\setminus S$. Since
$\PP^1$ is proper, $f(t)$ is integral outside $S'$ and hence
belongs to the given neighbourhood. Apply~\eqref{eq:intro-incl},
Lemma~\ref{lem:cohdes-atlases} and
Theorem~\ref{th:cohdes-comparison}.

Finally assume $(r,d)=1$. The gerbe $X$ is proper since its
band is finite and the coarse space is proper. In (i) take
$U=X$, $Z=\{0,1\}$ and take $N=\cO_{\PP^1}(m)$ with $rm\ge2$. The sections
avoiding the complement of $W^{\rm s}$ form a nonempty open
of an affine space, and evaluation at $0,1$ dominates
$W^{\rm s}\times W^{\rm s}$ after choosing trivializations.
The universal extension and~\eqref{eq:cohdes-det-pencil}
give the family in Definition~\ref{def:stackrc}. This proves
(iii) by (ii).
}

\subsection{Cohomological descent with tensor products}\label{sec:tensor-descent}

In Theorem~\ref{th:cohdes-solvable} an isomorphism of
permutation modules need not preserve the given bases.
For a sheaf of sets $V$ the basis of $\FF_2[V]$ is determined
by the diagonal and the augmentation. We use this observation in
the construction of Lv and Wu \cite[\S\S3--6]{lwcohdes}.
The question of using only the \'etale tensor structure is
raised in \cite[\S31]{cohdesindexing}. For the addition of
quasi-coherent sheaves see \cite[\S26]{cohdesindexing}.

Write $\sD_2(T)=\sD(T,\FF_2)$ with its derived tensor product.
On the category of stacks used in~\eqref{eq:cohdes-def}, or
on all smooth separated Deligne--Mumford stacks of finite type
over $k$, put
\eqn{
 \sH^\otimes(X)=\Fun^{\tu{lax}\,\otimes}(\sD_2(A),\sD_2(X)),
 \qquad t_X=p^*q_*,
 \qquad \sH_0^\otimes(X)=\sH^\otimes(X)_{t_X/}.
}
We take lax symmetric monoidal functors and monoidal natural
transformations. A map $t_X\ra c$ amounts by adjunction to
a monoidal map $q_*\ra p_*c$. For $x:A\ra X$ put
\eqn{
 \ol x_*^\otimes=(x_*,p^*q_*\ra x_*),
}
where the arrow is adjoint to $q^*q_*\ra\id$ under $x^*\dashv x_*$.
We shall also use
\eqn{
 \sH_0^{\otimes,\CC}(X)=\sH_0^\otimes(X)\tm
 \prod_{v\ {\rm complex}}
 \Fun^{\tu{lax}\,\otimes}(\sD_2(k_v),\sD_2(X_{k_v}))_{p_v^*/},
}
where $p_v:X_{k_v}\ra\Spec k_v$. In this case we attach to
$x$ also the direct images of the sections $x_v$ of $p_v$,
with the maps $p_v^*\ra x_{v*}$ given by adjunction.
We denote the resulting object by $\ol x_*^{\otimes,\CC}$.

\lemm{\label{lem:tensor-descent}
In both cases postcomposition induces $f^*\dashv f_*$ for
$f:Y\ra X$, with $f_*\ol y_*^\otimes\simeq\ol{f(y)}_*^\otimes$
and similarly with the complex factors. Smooth base change
holds and for a smooth surjective atlas $u:U\ra X$ we have
\eqn{
 \sH_0^\otimes(X)\xra{\sim}
       \varprojlim_{[n]\in\bDel_s}\sH_0^\otimes(U_n),
 \qquad U_n=U^{\tm_X(n+1)}.
}
The same holds for $\sH_0^{\otimes,\CC}$.
}
\pf{
We recall the adjunction for lax monoidal functors
\cite[Proposition~A and Corollary~C]{hhln}. The inverse image
$f^*$ is symmetric monoidal and its right adjoint $f_*$
is lax symmetric monoidal. Over a map of finite pointed sets
$\rho:I_+\ra J_+$ the adjunction is given by
\eqn{
 \prod_{j\in J}\operatorname{Map}
 \left(f^*\bigotimes_{\rho(i)=j}M_i,N_j\right)
 \simeq
 \prod_{j\in J}\operatorname{Map}
 \left(\bigotimes_{\rho(i)=j}M_i,f_*N_j\right).
}
Both functors preserve inert arrows. We may therefore
postcompose with the adjunction over the category of finite
pointed sets and restrict to functors preserving inert arrows.
For $t_Y\ra d$ the structure map of the direct image is
\eqn{
            t_X\longrightarrow f_*t_Y\longrightarrow f_*d,
}
where the first map is adjoint to $f^*t_X\simeq t_Y$.
Taking fibres in the adjunction on mapping spaces gives the
adjunction on the undercategories. The formula for a point
follows by composition of adjunctions.

The base change map is monoidal, since it is given by the
units, counits and composition of inverse images.
By the formula for the structure map, forgetting the maps
from $t_X$ gives the usual base change map. It is an
equivalence for a smooth change of base by
\cite[Corollary~6.2.10]{lz24enhanced}, since equivalences are
detected on the underlying functors.

By \cite[Theorem~6.2.13(1)]{lz24enhanced},
$\sD_2(X)\simeq\varprojlim_{\bDel}\sD_2(U_n)$.
This is an equivalence of symmetric monoidal categories.
Indeed in arity $r$ we take the $r$-fold products and the
operations are given by the termwise tensor products.
Functors over the category of finite pointed sets from a fixed
source preserve limits in the target. Preservation of inert
arrows can be checked termwise, as can the maps from $t_X$.
It remains to see that $\bDel_s\ra\bDel$ is initial. On the
category of maps $[n]\ra[r]$ with increasing injections as
morphisms, consider the endofunctor
\eqn{
    F:(i_0,\ldots,i_n)\mpt(i_0,\ldots,i_n,r).
}
The inclusions of the first $n+1$ terms and of the last term
give natural transformations to $F$ from the identity and
from the constant functor with value $([0]\ra[r],0\mpt r)$,
respectively. Thus the category is contractible. The same
argument over $k_v$ applies to each additional factor.
}

\defi{\label{def:tensor-transform}
Let $\sE=\sP$ or $\sQ$. Restrict the inverse image functor
to morphisms in $\sE$ as in~\eqref{eq:cohdes-def}.
In $\sH_0^\otimes$ take the smallest
strictly full subfunctor $\sC^{\obs,\otimes}_{\sE}$ containing
$\ol z_*^\otimes$ for $z\in U(\bfA_k)^\obs$ on smooth schemes,
stable under $f^*,f_*$ for $f\in\sE$ and satisfying
semisimplicial {\Cech} descent along $\sE$. Put
\eq{\label{eq:tensor-transform}
 \XA^{\wt{\obs}^{\,\otimes}_{\sE}}=
 \Xk\cup\{x\in\XA\mid\ol x_*^\otimes\in
                  \sC^{\obs,\otimes}_{\sE}(X)\}.
}
We define $\XA^{\wt{\obs}^{\,\otimes,\CC}_{\sE}}$ in the same
way in $\sH_0^{\otimes,\CC}$, using $\ol z_*^{\otimes,\CC}$
for the same $z$ in all factors.

On the category of all smooth separated Deligne--Mumford
stacks of finite type over $k$, drop the atlas condition and
require stability under $f_*$ for every morphism $f$.
We still require stability under $f^*$ and descent only for
$f\in\sE$. We denote the resulting assignments by
$\wt{\obs}^{\,\otimes}_{\sE,\tu{all}}$ and
$\wt{\obs}^{\,\otimes,\CC}_{\sE,\tu{all}}$.
}

Indeed for a strictly full subfunctor stable under inverse
image, descent along $u:U\ra X$ in $\sE$ amounts to
\eqn{
             c\in\sC(X)\quad\Longleftrightarrow\quad
                       u^*c\in\sC(U).
}
This follows from Lemma~\ref{lem:tensor-descent}, since the
projections $U_n\ra U$ belong to $\sE$. Thus we may take
the intersection of all such subfunctors stable also under
direct image and containing the given objects.

\lemm{\label{lem:tensor-atlas}
Suppose the assignment $T\mpt T(\bfA_k)^\obs$ on smooth
schemes is functorial, contains $T(k)$ and is surjective
along the morphisms in $\sE$ between such schemes. For an
$\sE$-atlas $u:U\ra X$ by a scheme put
$P(X)=u(U(\bfA_k)^\obs)$. Then
\eqn{
 P(X)\subseteq\XA^{\wt{\obs}^{\,\otimes}_{\sE}}
 \subseteq\{x\in\XA\mid\exists\, y\in P(X),\
             \ol x_*^\otimes\ra\ol y_*^\otimes\}.
}
The same inclusions hold with the complex factors.
}
\pf{
We give the argument of Lemma~\ref{lem:cohdes-atlas} for the
subcategory of Definition~\ref{def:tensor-transform}. We have
\eqn{
 P(X)=\bigcup_{a:T\ra X}a(T(\bfA_k)^\obs)
}
where $T$ runs through the smooth schemes under consideration.
Indeed $T\tm_X U$ is affine over $T\tm_k U$, hence a scheme,
and $T\tm_X U\ra T$ belongs to $\sE$. Thus $P$ is functorial
and $P(Y)\ra P(X)$ is surjective for $f:Y\ra X$ in $\sE$,
by composing an atlas of $Y$ with $f$.

The first inclusion follows by direct image under $u$. Take
the full subcategory of objects $c$ admitting a map
$c\ra\ol y_*^\otimes$ for some $y\in P(X)$. It contains the
given objects on schemes and is preserved by direct image.
For inverse image take $z\in P(Y)$ above $y$ and use
\eqn{
 f^*c\ra f^*\ol y_*^\otimes\simeq
             f^*f_*\ol z_*^\otimes\ra\ol z_*^\otimes .
}
Conversely a map $f^*c\ra\ol z_*^\otimes$ gives by adjunction
$c\ra\ol{f(z)}_*^\otimes$. This proves descent, hence the
second inclusion by minimality, since $\Xk\subseteq P(X)$.
The proof applies without change to the product of categories.
}

Let $X$ be a smooth separated Deligne--Mumford stack of
finite type over $k$. At each complex place $v$ fix
$\kb\hra k_v$ over $k$ and write $|x_v|$ for the image of
$x_v$ in the topological space of $X_{\kb}$.

\prop{\label{pr:tensor-rigidity}
For $x,y\in\XA$ there is an edge
$\ol x_*^\otimes\ra\ol y_*^\otimes$ if and only if
\eq{\label{eq:tensor-specialization}
 \begin{cases}
  x_v\simeq y_v&\text{for every noncomplex }v,\\
  |y_v|\in\ol{\{|x_v|\}}&\text{for every complex }v.
 \end{cases}
}
There is an equivalence if and only if in the second line
we have $|x_v|=|y_v|$, with the first line unchanged.
In $\sH_0^{\otimes,\CC}(X)$ there is an edge between the two
objects if and only if $x\simeq y$ over $A$.
}
\pf{
As in Lemma~\ref{lem:cohdes-rigidity}, passing to the left
adjoints gives $y^*\ra x^*$ inducing the identity on $q^*$.
This is an oplax monoidal transformation between symmetric
monoidal functors \cite[Corollary~C]{hhln}. In particular on
sheaves it commutes with comultiplications and counits.

Put $K=k_v$. For a representable \'etale $V\ra X$ of finite
type, apply this transformation to $\FF_2[V]$ and restrict to
$\Spec K$. On geometric stalks we obtain a map
\eqn{
 \FF_2[V_{y_v}(\ol K)]\ra\FF_2[V_{x_v}(\ol K)]
}
of $\Gamma_K$-coalgebras. The comultiplication and counit
are given by $[b]\mpt[b]\otimes[b]$ and $[b]\mpt1$.
If the image of $[b]$ is $\sum c_a[a]$, then
\eqn{
                  \sum c_a=1,\qquad c_ac_{a'}=0\quad(a\ne a').
}
Thus we have a map of $\Gamma_K$-sets
$V_{y_v}(\ol K)\ra V_{x_v}(\ol K)$, natural in $V$.

For a noncomplex $v$ take the affine \'etale $V\ra X$ over
$k$ and $\beta\in V_{y_v}(K)$ constructed in the proof of
Lemma~\ref{lem:cohdes-rigidity}. Its image $\alpha$ belongs
to $V_{x_v}(K)$. If their images in $V(K)$ differ, take
$h\in k[V]$ separating them. Since $k$ is dense in $K$ and
the square classes are open in $K^\times$, we can choose
$a,b\in k$ such that $g=ah+b$ satisfies
\eqn{
           g(\beta)\in K^{\times2},\qquad
           g(\alpha)\in K^\times\setminus K^{\times2}.
}
Indeed the corresponding affine interpolation is possible
over $K$. By naturality for the \'etale morphism
$\{t^2=g\ne0\}\ra V$, a rational lift of $\beta$ gives a
rational lift of $\alpha$, a contradiction. Thus the two
images in $V(K)$ agree and $x_v\simeq y_v$.

Suppose $v$ is complex. An open of $X_{\kb}$ containing
$|y_v|$ descends to an open $V\subseteq X_{k'}$ for some
finite $k'/k$ in $\kb$. By naturality for $V\ra X_{k'}$
over $X$ and the normalization we have a commutative square
\eqn{
 \xymatrix{
    V_{y_v}(K)\ar[r]\ar[d]&V_{x_v}(K)\ar[d]\\
    \Hom_k(k',K)\ar@{=}[r]&\Hom_k(k',K).
 }
}
Thus $x_v$ lifts to $V$ for the same embedding as $y_v$.
This proves~\eqref{eq:tensor-specialization}. With the
additional factor over $k_v$ we may take any open of
$X_{k_v}$ containing $y_v$. Since both points are closed
and $k_v$ is algebraically closed, $x_v\simeq y_v$.

Conversely write $\bfA_k=A'\times\prod_{v\ {\rm complex}} k_v$.
Over $\Spec A'$ the scheme of isomorphisms is finite, say
$\Spec B$. The local isomorphisms give a factorization
\eqn{
             B\longrightarrow A'\hra
                         \prod_{v\ {\rm noncomplex}} k_v .
}
Indeed each element of $B$ satisfies a monic polynomial over
$A'$, so its image in the product is integral almost
everywhere. Thus we have an isomorphism over $\Spec A'$.

At a complex place choose an affine \'etale atlas
$W\ra X_{\kb}$ and a lift of $y_v$ with image $b$ in $W$.
Every open neighbourhood of $b$ meets the fibre over $|x_v|$
by openness. This fibre is finite, so $b$ is a specialization
of some $a$ over $|x_v|$. Take a $K$-point of the fibre of
$W$ at $x_v$ over $a$. It lifts to the strict localization
at the given geometric point over $b$. Indeed the strict
henselization is faithfully flat over $\cO_{W,b}$ and the
embedding $\kappa(a)\hra K$ extends to the separable algebraic
residue field above $a$. For the chosen geometric points
$\bar a,\bar b$ we obtain on \'etale stalks the specialization
\eqn{
                        \mathcal F_{\bar b}\ra\mathcal F_{\bar a}.
}
Indeed each pointed \'etale neighbourhood of $b$ receives a
map from the strict localization, giving compatible points
above $a$. The stalk functors are exact and the specialization
is symmetric monoidal and the identity on sheaves from $\kb$.
If $|x_v|=|y_v|$ we can take $a=b$ and a stalk isomorphism.

Pulling back first to $W$ we apply the stalk maps termwise
to complexes. Exactness and tensor compatibility give, on
inverting quasi-isomorphisms, the transformation on inverse
images over $k_v$, compatible with pullback from $k$.
Together with the isomorphism over $\Spec A'$ this gives
$y^*\ra x^*$ over $q^*$ by the finite disjoint decomposition
of $A$. Passing to right adjoints gives the asserted edge.
For an equivalence apply the necessity to both directions
and use that $|X_{\kb}|$ is $T_0$.
}

\thm{[Descent with tensor products, cf.~Theorem~\ref{th:intro-tensor}{\rm(i)}]\label{th:tensor-comparison}
Let $X$ be a smooth separated Deligne--Mumford stack of finite
type over $k$. We have
\aln{
 \XA^{\wt{\etBr}^{\,\otimes}_{\sE,\tu{all}}}&=\XA^\etBr,\qquad
 \XA^{\wt{\clobs_\infty}^{\,\otimes}_{\sE,\tu{all}}}
       =\XA^{\clobs_\infty}\qquad(\sE=\sP,\sQ),\\
 \XA^{\wt{\Br}^{\,\otimes}_{\sP,\tu{all}}}&=\XA^{\Br},\qquad
 \XA^{\wt{\clobs}^{\,\otimes,\CC}_{\sP,\tu{all}}}=\rescl{\Xk}.
}
Whenever $X$ admits a scheme atlas in the indicated family,
we also have
\aln{
 \XA^{\wt{\etBr}^{\,\otimes}_{\sE}}&=\XA^\etBr,\qquad
 \XA^{\wt{\clobs_\infty}^{\,\otimes}_{\sE}}
     =\XA^{\clobs_\infty}\qquad(\sE=\sP,\sQ),\\
 \XA^{\wt{\Br}^{\,\otimes}_{\sP}}&=\XA^{\Br},\qquad
 \XA^{\wt{\clobs}^{\,\otimes,\CC}_{\sP}}=\rescl{\Xk}.
}
In the construction on all these stacks it suffices to
require direct images along $\sE$ and blowups in smooth
centres of positive codimension. The equalities for $\Br$,
$(\etBr)$ and $\clobs_\infty$ hold
also with the complex factors. In particular over a totally real
field the complex factors are unnecessary for $\clobs$.
}
\pf{
Let $P(X)=\XA^\obs$ for one of the indicated assignments.
By Lemma~\ref{lem:cohdes-atlases} and~\eqref{eq:cohdes-infinity-surj},
$P$ is surjective along the morphisms in the corresponding
family. For $\sP$ apply the proof of the lemma to each
projection, which need not have a scheme as source. Moreover
$P$ is functorial for arbitrary morphisms.

Consider first the construction with all direct images. By
\eqref{eq:cohdes-modification}, for every $y\in P(X)$ there is
a $z\in P(U)$ with $g(z)=y$, where $U$ is a smooth
quasi-projective scheme. Thus
\eqn{
              \ol y_*^\otimes\simeq g_*\ol z_*^\otimes
                                  \simeq b_*u_*\ol z_*^\otimes
}
belongs to the subcategory of Definition~\ref{def:tensor-transform}.
Here we use only direct images along $u\in\sP\cap\sQ$ and
the successive blowups. Conversely, the full subcategory of
objects $c$ admitting a map $c\ra\ol y_*^\otimes$ for some
$y\in P(X)$ is stable under all direct images by functoriality.
For $f\in\sE$ we lift $y$ through $P(f)$ and apply the
adjunction as in Lemma~\ref{lem:tensor-atlas}. This proves
stability under inverse images and descent. By minimality
we obtain
\eqn{
 P(X)\subseteq\XA^{\wt{\obs}^{\,\otimes}_{\sE,\tu{all}}}
 \subseteq\{x\in\XA\mid\exists\,y\in P(X),\
                       \ol x_*^\otimes\ra\ol y_*^\otimes\}.
}
With an atlas in $\sE$ we have the same inclusions for the
original construction by Lemma~\ref{lem:tensor-atlas}.
Both arguments apply with the complex factors.

By Proposition~\ref{pr:tensor-rigidity} it remains, when we
omit these factors, to consider the complex places. There
is no condition at such places for $\Br$ and $(\etBr)$
since $\Br\CC=0$ and every twist admits complex lifts.
For $\clobs_\infty$ the specialization
in~\eqref{eq:tensor-specialization} places $x_v$ and $y_v$
on the same geometric connected component. Over this
component the source of $g$ is geometrically integral.
Thus we can join lifts of $x_v$ and $y_v$ by a path.
Such changes preserve $\XA^{\clobs_\infty}$ since the
path components are open.
}

In particular, for both stacks of Theorem~\ref{th:cohdes-solvable}
and $\sE=\sP,\sQ$ we have
\eqn{
 \XA^{\wt{\etBr}^{\,\otimes}_{\sE}}=\XA^\etBr
          \subsetneq\XA^{\tetBr_{\sE,\sE,\sM}} .
}
For every $X$ as in Conjecture~\ref{conj:stackct} its
assertion amounts to
\eqn{
 \XA^{\wt{\clobs}^{\,\otimes,\CC}_{\sP,\tu{all}}}
        =\XA^{\wt{\etBr}^{\,\otimes}_{\sP,\tu{all}}}.
}
Both sides are obtained from assignments on schemes. The
schemes occurring in Definition~\ref{def:tensor-transform}
need not be proper or geometrically rationally connected.

\eg{\label{eg:tensor-complex}
We cannot in general omit the complex factors for $\clobs$,
even for a smooth projective curve. Let
\eqn{
 k=\Q(\sqrt{-5}),\qquad E:\ y^2=x^3-25x,\qquad
 P=(-4,6)\in E(\Q).
}
Then $P$ has infinite order. Indeed $\#E(\FF_3)=4$ and
$\#E(\FF_7)=8$, so rational torsion has order dividing $4$
by reduction away from the residue characteristic. But
$x(2P)=1681/144$. On the other hand, for $z\in E(k)$ we have
$z-\ol z\in E(k)^-$, where the superscript denotes the
anti-invariants under complex conjugation. The change of
variables $(u,w)\mpt(-5u,-5\sqrt{-5}\,w)$ identifies this
subgroup with the rational points of $w^2=u^3-u$. By
Fermat's right triangle theorem, as in Example~\ref{eg:coarse-rc},
these are killed by $2$. Thus $2E(k)\subseteq E(\RR)$.

Take $y,x\in E(\bfA_k)$ with all finite components zero and
complex components $b,a$ respectively, where
\eqn{
 b\in E(\RR)^0,\qquad 2a\notin E(\RR),\qquad a,b\notin E(\kb).
}
Then $y\in\rescl{E(k)}$. Indeed at any finite set of finite
places the prescribed neighbourhoods of zero contain all
multiples of $2mP$ for some $m>0$, since the groups $E(k_v)$
at finite places are profinite. These
multiples are dense in the circle $E(\RR)^0$, and $E$ is
proper. But $x\notin\rescl{E(k)}$ by the condition on $2a$.
Since $a,b$ both lie over the generic point of $E_{\kb}$,
Proposition~\ref{pr:tensor-rigidity} gives
$\ol x_*^\otimes\simeq\ol y_*^\otimes$. Hence
\eqn{
 \rescl{E(k)}\subsetneq E(\bfA_k)^{\wt{\clobs}^{\,\otimes}_{\sP}}
}
by Lemma~\ref{lem:tensor-atlas} and strict fullness.
}

\subsection{Reconstruction from the tensor category of sheaves}
\label{sec:tensor-reconstruction}

Let $T$ be a smooth separated Deligne--Mumford stack of finite
type over $k$. Denote by $T_{\et}$ its small \'etale topos and put
\eqn{
 \sA_T=\sD_2(T)^\heartsuit,\qquad L=\ol{\FF}_2,\qquad
 \sA_{T,L}=\operatorname{Mod}_{L\otimes_{\FF_2}\mathbf1}(\sA_T).
}
We take the standard heart and all sheaves. Thus $\sA_T$ and
$\sA_{T,L}$ are the categories of sheaves of $\FF_2$- and
$L$-vector spaces on $T_{\et}$, respectively. Indeed this
holds on an \'etale scheme atlas and its nerve, and both
descriptions satisfy descent. Tensor products are exact, as
can be checked on stalks. The constant algebra
$L\otimes_{\FF_2}\mathbf1$ is obtained from the unit by scalar
extension, so $\sA_{T,L}$ is determined by $\sA_T$ as a
symmetric monoidal category.

For sheaves of abelian groups Sampietro Christ
\cite[Theorem~V.4]{sc26topoi} assumes that the tensor
functor preserves free coalgebras. See also Remark~I.1
there for coefficients in a field. Over $L$ we can
recognize the free coalgebras by kernels and cokernels.
Their preservation by an exact tensor functor then follows.

\lemm{\label{lem:tensor-topos}
Let $\mathcal T$ be a Grothendieck topos with enough points and let
$\sA$ be its category of sheaves of $L$-vector spaces.
The functor $V\mpt L[V]$ identifies $\mathcal T$ with the
full subcategory of counital cocommutative coalgebras $C$
in $\sA$ for which
\eq{\label{eq:tensor-coalgebra}
 C\xra{\Delta}\ker(1+\tau)\ra
             \ker(1+\tau)/\im(1+\tau)
}
is an isomorphism, where $\tau$ interchanges the two factors
of $C\otimes_L C$.
}
\pf{
For the description of sets by Boolean coalgebras over
$\FF_p$ and the expression for Frobenius by the iterated
diagonal modulo norms, see Nikolaus
\cite[Proposition~4.31, Corollary~4.32 and Theorem~4.33]{nik16padic},
\cite[Proposition~4.8]{nikolausicm}. Over $L$ we use the
invertibility in~\eqref{eq:tensor-coalgebra}.
For $L[V]$ the comultiplication is given by the diagonal
and the counit by $V\ra1$. Conversely take the sheaf of
group-like elements
\eqn{
 G(C)=\{c\in C\mid\Delta c=c\otimes c,\ \ep(c)=1\}.
}
This construction commutes with stalks, being given by
finite limits of sheaves of sets. It suffices to check the
assertions on stalks.

For a vector space with basis $(e_i)$ the target
of~\eqref{eq:tensor-coalgebra} has basis the classes of
$e_i\otimes e_i$, since the off-diagonal invariant sums
are norms. Thus $L[V]$ satisfies the condition and its
group-like elements are precisely $[v]$, $v\in V$.
Conversely suppose $C$ satisfies the condition. For $c\in C$
put
\eqn{
        D=\langle(1\otimes\lambda)\Delta c\mid\lambda\in C^\vee\rangle_L .
}
Then $D$ is finite dimensional and contains $c$ by the counit.
By coassociativity $\Delta D\subseteq D\otimes C$. Hence by
symmetry
\eqn{
             \Delta D\subseteq(D\otimes C)\cap(C\otimes D)=D\otimes D .
}
Thus $D$ is a finite dimensional subcoalgebra.

By naturality~\eqref{eq:tensor-coalgebra} for $D$ is injective,
hence bijective by the dimension computation. If
$\lambda\in D^\vee$ satisfies $\lambda^2=0$, the functional
$\lambda\otimes\lambda$ kills $\im(1+\tau)$ and vanishes
on $\Delta D$. Thus $\lambda(d)^2=0$ for all $d\in D$.
The finite commutative algebra $D^\vee$ is reduced and hence
a product of copies of $L$ since $L$ is algebraically closed.
Dually $D$ is free on its group-like elements. The same holds
for $C$, since every finite set of elements belongs to a
finite dimensional subcoalgebra by taking sums. This proves
that $L[G(C)]\ra C$ and $V\ra G(L[V])$ are isomorphisms.
}

\prop{\label{pr:tensor-topoi}
For Grothendieck topoi $\mathcal T,\mathcal U$ with enough points,
inverse image induces an equivalence from the groupoid of
geometric morphisms $\mathcal U\ra\mathcal T$ to the groupoid
of exact cocontinuous $L$-linear symmetric monoidal functors
$\sA_{\mathcal T,L}\ra\sA_{\mathcal U,L}$ and monoidal
isomorphisms. Here $\sA_{\mathcal T,L}$ denotes the category
of sheaves of $L$-vector spaces on $\mathcal T$ and the
monoidal functors are strong.
}
\pf{
Let $F$ be such a functor. By Lemma~\ref{lem:tensor-topos}
it induces a functor $g:\mathcal T\ra\mathcal U$ with
$F(L[V])\simeq L[gV]$, naturally in $V$. Since the free
module functor preserves colimits and reflects isomorphisms,
$g$ preserves colimits. It preserves the terminal object and
binary products by the unit and the tensor product of
coalgebras. For $u,v:V\ra W$ we have
\eqn{
 L[\operatorname{Eq}(u,v)]
   =\ker\bigl(L[V]\xra{L[(1,u)]-L[(1,v)]} L[V\tm W]\bigr).
}
Indeed on stalks the two graphs over distinct elements of
$V$ have disjoint supports. Applying $F$ shows that $g$
preserves equalizers. Hence $g$ is the inverse image of a
geometric morphism.

Denote also by $g_L$ the induced inverse image on modules.
The isomorphism $F(L[V])\simeq g_L(L[V])$ is natural for
all linear maps $L[V]\ra L[W]$. Indeed pull back along
$V\ra |L[W]|$ the epimorphism
\eqn{
 \coprod_{n\ge0,\,\lambda\in L^n}W^n\ra |L[W]|,\qquad
 (w_i)\mpt\sum_i\lambda_i[w_i],
}
where the bars denote the underlying sheaf of sets. On the
resulting covering family of $V$ the map is a finite linear
combination of maps of sets. The free modules on this family
are jointly epimorphic over $L[V]$, also after applying $F$
or $g_L$. This proves the assertion by $L$-linearity.

Using the functorial presentation
\eqn{
 L[|\ker\ep_M|]\ra L[|M|]\xra{\ep_M}M\ra0
}
we get $F\simeq g_L$ on all modules. The isomorphism is
monoidal by applying the presentation in both variables,
since on free modules it is induced by the product comparison
for $g$. A monoidal isomorphism restricts to the coalgebras
of Lemma~\ref{lem:tensor-topos} and is determined there by
the same presentation. Conversely an isomorphism of inverse
images induces such an isomorphism on modules. These
constructions are inverse to one another and commute with
composition.
}

We say that a geometric morphism $Y_{\et}\ra X_{\et}$ is
pinned if the induced map on the spaces of points of the
locales of subterminal objects sends closed points to closed
points \cite[Definition~2.19]{chw24}. These spaces are $|Y|$
and $|X|$. Indeed subterminal objects correspond to open
substacks by descent from an \'etale atlas, and the underlying
spaces are sober, as one sees on the coarse spaces. We call
a functor as in Proposition~\ref{pr:tensor-topoi} pinned if
the corresponding geometric morphism is pinned.

For an exact cocontinuous symmetric monoidal functor between
the original hearts we define pinning by the map on the
locales of subobjects of the tensor unit. Indeed for either
coefficient field the subobjects of $\mathbf1$ correspond
to open substacks. To a subobject associate the open on
which it contains $1$. The converse is extension by zero
of the unit on the open, as follows on stalks. Exactness
and preservation of colimits give preservation of finite
intersections and arbitrary joins. On extending scalars
to $L$ this map on opens is unchanged. Thus the definition
agrees with the one just given over $L$.

Write $J_{X/k}=X\tm_{X\tm_k X}X$ for the inertia stack,
using the diagonal twice. A morphism $Y\ra J_{X/k}$ is a
pair $(f,\alpha)$ consisting of $f:Y\ra X$ and an automorphism
$\alpha$ of $f$.

\thm{[Reconstruction by tensor functors, cf.~Theorem~\ref{th:intro-reconstruction}{\rm(ii)}]\label{th:tensor-reconstruction}
\label{th:tensor-inertia}
Let $X,Y$ be smooth separated Deligne--Mumford stacks of
finite type over a number field $k$.
\enmt{[(i)]
\item We have equivalences of groupoids
\eq{\label{eq:tensor-reconstruction}
 \Hom_k(Y,X)\simeq
 \Hom^{\tu{pin}}_{k_{\et}}(Y_{\et},X_{\et})\simeq
 \Fun^{\otimes,\tu{pin}}_{L,/k}(\sA_{X,L},\sA_{Y,L})^{\simeq}.
}
On the right we take the functors of Proposition~\ref{pr:tensor-topoi}
with a monoidal isomorphism $Fp_X^*\simeq p_Y^*$ on
$\sA_{\Spec k,L}$ and the monoidal isomorphisms respecting it.
\item We have an equivalence of groupoids
\eq{\label{eq:tensor-inertia}
 \Hom_k(Y,J_{X/k})\xra{\sim}
 \Fun^{\otimes,\tu{pin}}_{\FF_2,/k}(\sA_X,\sA_Y)^{\simeq}.
}
We take the same conditions on functors and isomorphisms as
in~\eqref{eq:tensor-reconstruction}, now over $\FF_2$.
The identity section $X\ra J_{X/k}$ gives the usual inverse
image functors.
}
}
\pf{
(i) The second equivalence follows from Proposition~\ref{pr:tensor-topoi}
applied also to the structural morphisms. For the first we
use the reconstruction theorem of Carlson, Haine and Wolf
\cite[Proposition~2.22 and Corollaries~2.32 and~6.25]{chw24}
for schemes. We explain the passage to stacks in both variables.

Let $T$ vary among smooth separated $k$-schemes of finite
type. Put
\eqn{
 \mathcal F_X(T)=\Hom^{\tu{pin}}_{k_{\et}}(T_{\et},X_{\et}).
}
This is a stack for the \'etale topology. Indeed the values
of the inverse image on all sheaves, the maps between them
and the comparison over $k$ descend to $T_{\et}$. Preservation
of finite limits and colimits of arbitrary small diagrams
is local on $T$. Pinning is local as well, since a closed
point lifts to a closed point on a surjective \'etale atlas
and closed points map to closed points for morphisms of
finite type over $k$.

Choose an affine \'etale atlas $V\ra X$ of finite type.
Then $R=V\tm_X V$ is a smooth separated scheme since the
diagonal of $X$ is finite. Denote by $h_V$ the corresponding
sheaf on $X_{\et}$. We have
\eqn{
 h_V\twoheadrightarrow1,\qquad
 X_{\et}/h_V\simeq V_{\et},\qquad
 X_{\et}/(h_V\tm h_V)\simeq R_{\et}.
}
For $a\in\mathcal F_X(T)$ the lifts to $V_{\et}$ with their
identification over $X_{\et}$ are the sections of $a^*h_V$.
They exist \'etale locally. Every lift is pinned, since every
point of $V$ over a closed point of $X$ is closed. Indeed the
geometric fibre is finite and the closed point has a
representative over a finite extension of $k$. The same
argument applies to $R$. Thus
\eqn{
 \mathcal F_V\ra\mathcal F_X\ \text{is locally surjective},
 \qquad
 \mathcal F_V\tm_{\mathcal F_X}\mathcal F_V\simeq\mathcal F_R .
}
By the theorem for schemes $\mathcal F_V$ and $\mathcal F_R$
are represented by $V$ and $R$. The two presentations agree,
including the composition on the triple product, by naturality.
Hence $X(T)\xra{\sim}\mathcal F_X(T)$ as groupoids.
Applying this to the terms of the nerve of an affine \'etale
atlas of $Y$ and using the same descent of inverse images
on $Y_{\et}$ proves the first equivalence.

(ii) Put $\sigma(a)=a^2$ on $L$. For $(f,\alpha)$ denote also by
$\alpha$ the induced tensor automorphism of $f^*$. It has
finite order. Indeed the orders of the geometric stabilizers
of $X$ are bounded by finiteness of the inertia. A common
multiple of these orders kills $\alpha$ on all geometric
points, hence on $Y$ since the inertia is unramified.
Take the functor
\eq{\label{eq:tensor-frob}
 F_{f,\alpha}(M)=
       \bigl(L\otimes_{\FF_2} f^*M\bigr)^{\sigma\otimes\alpha}.
}
If $\alpha^d=1$, we can replace $L$ by $\FF_{2^d}$ by first
taking invariants under the $d$th power. Hence by finite
Galois descent on stalks the natural map
\eqn{
           L\otimes_{\FF_2} F_{f,\alpha}(M)
              \ra L\otimes_{\FF_2} f^*M
}
is an isomorphism. This proves exactness, preservation of
colimits and the tensor assertion by faithful scalar extension.
On sheaves from $k$ the automorphism is the identity, giving
the required comparison over $k$. The functor is pinned since
on subobjects of $\mathbf1$ it induces the same map as $f^*$.

Let $F$ be a functor on the right of~\eqref{eq:tensor-inertia}.
Applying $F$ to modules over the constant algebra $L$ gives
an $L$-linear functor $F_L$ as in~\eqref{eq:tensor-reconstruction}.
Indeed $F$ preserves the constant algebra with all its scalars
by cocontinuity and the unit constraint, and preserves relative
tensor products by their coequalizer description. In particular
\eqn{
           F_L(L\otimes_{\FF_2}M)\simeq L\otimes_{\FF_2}F(M).
}
By~\eqref{eq:tensor-reconstruction} choose an isomorphism
$\lambda:F_L\xra{\sim}f_L^*$ over $k$. Both sides commute
canonically with the change of scalars by $\sigma$. Conjugating
$\lambda$ by this change of scalars gives another isomorphism
$\sigma\lambda$. On $L\otimes_{\FF_2}M$ it is obtained by
applying $\sigma^{-1}$ on the coefficients of the source and
$\sigma$ on those of the target. Thus
\eqn{
        \lambda(\sigma\lambda)^{-1}\in\Aut_{/k}^{\otimes}(f_L^*)
                          \simeq\Aut_k(f).
}
Let $\alpha$ correspond to this automorphism. Under $\lambda$
the action $\sigma\otimes1$ on $L\otimes_{\FF_2}F(M)$ becomes
$\sigma\otimes\alpha$ on $L\otimes_{\FF_2}f^*M$. Taking fixed
points gives $F\simeq F_{f,\alpha}$ over $k$.

For $F_{f,\alpha}$ the isomorphism on an arbitrary $L$-module
$N$ is given by multiplication
\eqn{
 (\FF_{2^d}\otimes_{\FF_2} f_L^*N)^{\sigma\otimes\alpha}
                      \xra{\sim} f_L^*N.
}
In fact $\FF_{2^d}\otimes_{\FF_2}L$ is a product of $d$
copies of $L$ cyclically permuted by $\sigma\otimes1$.
Projection to the factor of the given embedding is an
isomorphism on the indicated invariants since $\alpha^d=1$.
It is natural and monoidal and gives back $\alpha$ by the
preceding formula.

Replacing $\lambda$ by $u\lambda$ replaces $\alpha$ by
$u\alpha u^{-1}$, since every tensor isomorphism over $k$
between geometric inverse images over $L$ is induced by a
$2$-isomorphism over $k$ and is therefore fixed by $\sigma$.
Finally an isomorphism $F_{f,\alpha}\simeq F_{g,\beta}$ gives
over $L$ an isomorphism $u:f\ra g$ by~\eqref{eq:tensor-reconstruction}.
Its action on inverse images commutes with change of coefficients.
Compatibility
with the two Frobenius actions therefore says exactly that
$u\alpha=\beta u$. Conversely such a $u$ induces an
isomorphism in~\eqref{eq:tensor-frob}. Uniqueness follows
by faithful scalar extension.
}

\rk{
Theorem~\ref{th:tensor-reconstruction} holds with $\FF_2$
replaced by any finite field $\FF_q$,
$L=\ol{\FF}_q$ and $\sigma(a)=a^q$. Indeed, for $p=\tu{char}\,\FF_q$,
replace~\eqref{eq:tensor-coalgebra} by
\eqn{
 C\xra{\Delta^{(p)}} (C^{\otimes p})^{\langle\tau\rangle}
       \ra (C^{\otimes p})^{\langle\tau\rangle}/
                    \im(1+\tau+\cdots+\tau^{p-1}),
}
where $\tau$ acts by cyclic permutation. The orbits on basis
tensors have length $p$ except for the constant tensors.
The proof for $D^\vee$ now uses $\lambda^p=0$ and
$\lambda^{\otimes p}$, giving again $\lambda=0$.
The rest of the argument is unchanged.
}

\eg{\label{rk:tensor-ground-field}
The inertia in~\eqref{eq:tensor-inertia} is necessary.
For $X=B(\Z/2)$ and $Y=\Spec k$ write $h$ for the generator
of $\Z/2$ and $\sigma$ for the Frobenius of $\FF_4$. On
$\Gamma_k$-modules with a commuting action of $\Z/2$ take
\eqn{
             M\mpt(\FF_4\otimes_{\FF_2}M)^{\sigma\otimes h}.
}
This is~\eqref{eq:tensor-frob} for the trivial torsor with
automorphism $h$. The algebra of functions on $\Z/2$ with its translation
action goes to $\FF_4$, whereas any geometric inverse image
of this algebra is split on geometric stalks.
}

\cor{\label{cor:tensor-joint}
For $k$ fixed the symmetric monoidal category $\sA_X$ with
$p_X^*:\sA_{\Spec k}\ra\sA_X$ determines $X$ over $k$.
If $X$ is geometrically integral, it determines also the
relative profinite \'etale homotopy type $PX$ and the
diagram
\eqn{
 X(k)\xra{\delta_X}J_2(X)\ra\XA .
}
Here $\XA$ denotes the restricted product of
Section~\ref{sec:reduction} and we give $J_2(X)$ the topology
of Definition~\ref{def:joint-space}. The same holds for $J_3(X)$
with the topology of Section~\ref{sec:third-topology}.
In particular it determines the closure of the diagonal.
}
\pf{
The formation of $\sA_{X,L}$ and Lemma~\ref{lem:tensor-topos}
recover the small \'etale topos over $k_{\et}$. Already this
recovers the functor on locally constant finite spaces $Q$
over $k$
\eqn{
                   Q\mpt\Gamma(X_{\et},p_X^*Q).
}
Indeed we may take the site of all representable \'etale
morphisms of stacks $T\ra X$, including $\id_X$. It has
finite limits, and scheme charts form a dense subsite.
Its $\infty$-topos of sheaves
of spaces is the $1$-localic $\infty$-topos associated to
the ordinary topos \cite[6.4.5.6--6.4.5.8]{htt}.
Since $Q$ is truncated, hypercompletion does not change its
sections. We thus recover, functorially in $Q$, the spaces
in~\eqref{eq:finite-mapping}
\eqn{
           \operatorname{Map}_k(PX,Q)\simeq
                         \Gamma(X_{\et},p_X^*Q),
}
hence $PX$ and its truncations.

For the arithmetic assertion we use also the first equivalence
in~\eqref{eq:tensor-reconstruction}. An equivalence of the
recovered topoi over $k_{\et}$ is pinned in both directions,
so it comes from an equivalence of stacks over $k$. Thus it
identifies the point groupoids over $k$ and all $k_v$. The
equivalence, an inverse and their isomorphisms spread out
after omitting finitely many places. Consequently they identify
the restricted products, including the integral paths for
each finite test, and the local topologies. Applying
\eqref{eq:joint-space} and~\eqref{eq:joint-stage} and the
construction of Section~\ref{sec:third-topology} gives the
assertion. In particular the local evaluation maps are obtained
from $X$ over $k$, with no reconstruction over the fields $k_v$
required.
}

\rk{
The equivalences~\eqref{eq:tensor-reconstruction} commute with
composition, so the same argument recovers diagrams of stacks
and their $2$-morphisms from the corresponding diagram over
$L$. In particular for a Cartesian square of such stacks
\eqn{
 \xymatrix{
 Y'\ar[r]^g\ar[d]_{f'}&Y\ar[d]^f\\
 X'\ar[r]_h&X
 }
}
we recover, for torsion coefficients, the six operations of
\cite[\S6]{lz24enhanced} on the reconstructed diagram,
including the exchange map
$h^*f_!\xra{\sim}f'_!g^*$ of \cite[Corollary~0.1.2]{lz24enhanced}.
Here we first recover the square over $k$. In the descent
of Definition~\ref{def:tensor-transform} only the ordinary
direct image and its left adjoint with their tensor structures
are used.
}
\par\endgroup

\section{Adelic points and global sections of the \'etale homotopy type}
\label{sec:homotopy}

Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. We keep all the
places of $k$. For a finite \'etale $k$-group $G$ and a morphism
$a:\X\to BG$, the fibre of the twist at $s\in (BG)(k)$ over
an object $x_v$ of $\X$ is the set of isomorphisms
$s_v\xrightarrow{\sim}a(x_v)$, as in Section~\ref{sec:twists}.
For a gerbe banded by a finite commutative $k$-group $M$ we
have a morphism $\X\to B^2M$. The corresponding fibre is
the groupoid of band-preserving equivalences of two gerbes.
We shall keep these choices in taking the closure of the
rational points.

\subsection{The space of adelic points with a global section}

For the constructions and Lemmas~\ref{lem:test-tower},
\ref{lem:joint-limit} and~\ref{lem:joint-base-change}
we allow $\X$ to be disconnected.
When a stack is viewed as a sheaf of spaces, its sections
are groupoids. In particular $(BG)(k)$ in a homotopy fibre
product denotes the groupoid of torsors, whose set of components
was denoted by $BG(k)$ in the introduction.

By a finite space we mean a truncated space with finitely many
components and finite homotopy groups. Let $Q$ be a locally
constant sheaf of finite spaces on $(\Spec k)_{\et}$. Thus $Q$
becomes constant over a finite separable extension. If $Q$ is
$n$-truncated we call it a finite $n$-type over $k$. We use
the same letter for the sheaf on the big \'etale site given by
\eqn{
       T\longmapsto\Gamma(T_{\et},Q|_T),
}
where $Q|_T$ is the inverse image on the small \'etale site
of $T$. In particular a map $a:\X\to Q$ is a section on
$\X_{\et}$, as one sees by descent on an \'etale atlas.
We denote the space of such maps by $Q(\X)$. We have
\eqn{
        \pi_i\bigl((B^rM)(\X)\bigr)=H^{r-i}_{\et}(\X,M)
                    \qquad(0\le i\le r)
}
for $M$ finite commutative and $r\ge1$, with base point zero.
For these coefficients we may equally use the lisse-\'etale
site, by comparison on the terms of the nerve of an \'etale
scheme atlas and descent. Fibre products and limits of spaces
will be taken in the
$\infty$-category of spaces.

We recall the obstruction to lifting a section $s$ of
$\tau_{\le r-1}Q$ on $\X$, for $r\ge2$. The sheaf of lifts to
$\tau_{\le r}Q$ is an $r$-gerbe on $\X_{\et}$ with band $M_s$,
the pullback by $s$ of the local system $\pi_r Q$ on
$\tau_{\le r-1}Q$. Thus it is classified by
\eqn{
                 o_r(s)\in H^{r+1}_{\et}(\X,M_s)
}
by \cite[Corollary~7.2.2.27 and Remark~7.2.2.28]{htt}.
If $o_r(s)=0$, a choice of lift identifies the space of lifts
with $\Gamma(\X_{\et},B^r M_s)$. Both the obstruction and the
action on the lifts commute with pullback. In particular
the coefficients here need not be constant on $\X$.

Let $P\X$ be the relative profinite \'etale homotopy type, in
the following sense. It is the pro-object in locally constant
sheaves of finite spaces over $k$ given by
\eq{\label{eq:finite-mapping}
 \operatorname{Map}_k(P\X,Q)\simeq Q(\X).
}
We put $P_n\X=\tau_{\le n}P\X$, characterized by the same
formula for finite $n$-types, and $P_\infty\X=P\X$.
For a presentation $(Q_i)$ of
$P\X$ the left hand side of~\eqref{eq:finite-mapping} is
$\varinjlim_i\operatorname{Map}_k(Q_i,Q)$. In particular for
an \'etale hypercover $U_\bu\to\X$ we have
\eqn{
 \operatorname{Map}_k(P_2\X,Q)
  \simeq\lim_{[j]\in\bDel,\ j\le3}Q(U_j)
}
for $Q$ a finite $2$-type. Indeed truncated sheaves satisfy
hyperdescent. For a cosimplicial space of $n$-types the
totalization is computed in degrees $\le n+1$. In degree
$j>n+1$ the map from the boundary of the $j$-simplex to the
simplex induces an equivalence on mapping into any $n$-type.
Apply this to the term of degree $j$ and to its matching object
in the totalization tower.

\lemm{\label{lem:test-tower}
There is a tower $\cdots\to Q_2\to Q_1\to Q_0=*$ with compatible
$a_i:\X\to Q_i$ satisfying~\eqref{eq:finite-mapping}. The tower
$(\tau_{\le2}Q_i)$ represents $P_2\X$.
}
\pf{
To choose the adelic lifts successively we first prove
countability. In a minimal Kan model of a finite space there
are only finitely many simplices with a given boundary, by
finiteness of the homotopy groups. Thus the model is finite
in each degree. For an $n$-type we may take its
$(n+1)$-coskeleton. Hence there are countably many possibilities
up to equivalence for the geometric fibre.

The spaces $Q(\X)$ have countably many components and countable
homotopy groups. It suffices by descent to check this on the
terms of the nerve of a quasi-compact \'etale scheme atlas.
These are schemes of finite type since the diagonal is finite.
Their small \'etale sites have countable bases of quasi-compact
charts with finite covering families, since $k$ is countable.
Sections of a locally constant finite groupoid and their
isomorphisms are given by finite descent data on this basis.
For finite locally constant abelian coefficients $M$ use
\cite[01H0]{sp}. In degree $j$ we may refine a hypercover
through degree $j+1$ by finite families of the above charts,
since the successive matching objects are quasi-compact. Thus
on each term $U_i$ of the nerve we have
\eqn{
                   \#H^j_{\et}(U_i,M)\le\aleph_0.
}
The assertion for $Q$ follows by lifting sections successively
along the Postnikov tower.

Let $F$ and $T$ be finite spaces with $T$ an $n$-type.
For the above model of $F$ we have
\eqn{
       \operatorname{Map}(F,T)\simeq
       \operatorname{Map}(\operatorname{sk}_{n+1} F,T).
}
Since the skeleton is finite, this is a finite $n$-type and
its formation by finite limits commutes with inverse image.
Thus the internal mapping object between locally constant
sheaves of finite spaces is locally constant with finite
fibres. This gives countability for $\operatorname{Map}_k(Q_i,Q)$
as well. The forms of $F$ are classified by
$\pi_0\bigl((B\Aut(F))(k)\bigr)$, where $\Aut(F)$ is the space
of self-equivalences of $F$. Taking $\X=\Spec k$ gives
countably many such forms.

Suppose $a_i$ given. For every $Q$ and $r\ge0$ consider the
squares
\eqn{
 \xymatrix{
 \partial\Delta^r\ar[r]\ar[d]&\operatorname{Map}_k(Q_i,Q)
                                     \ar[d]^{a_i^*}\\
 \Delta^r\ar[r]&Q(\X).
 }
}
There are countably many up to homotopy, including the homotopy
in the square. A lift after refinement is obtained by taking
\eqn{
          Q_i\times_{Q^{\partial\Delta^r}}Q^{\Delta^r}
}
with the map from $\X$ given by the square. Here the powers
denote mapping spaces with their descent data. This is again
a locally constant sheaf of finite spaces. Enumerate the
squares at each step and deal successively with all pairs
consisting of a step and an index in its enumeration, pulling
the square back to the current step. We may order the pairs by
increasing sum of the two indices, starting with $a_0:\X\to *$.
In the filtered colimit every such square comes from a finite
stage, since the boundary and the simplex are finite. Thus each
homotopy fibre of the comparison map in~\eqref{eq:finite-mapping}
is nonempty by $r=0$, connected by $r=1$ and has trivial
$\pi_{r-1}$ for $r\ge2$. Truncation gives the last assertion.
}

Let $\mathfrak X$ be a model as in Section~\ref{sec:reduction}
over $\cO_{k,S_0}$, and put
$\mathfrak X_S=\mathfrak X\times_{\cO_{k,S_0}}\cO_{k,S}$
for $S\supseteq S_0$. For a locally constant sheaf of finite
spaces $\mathfrak Q$ over $\cO_{k,S_0}$ with generic fibre
$Q$ we have
\eqn{
 \varinjlim_{S\supseteq S_0}\mathfrak Q(\mathfrak X_S)
                     \xrightarrow{\sim} Q(\X).
}
Indeed on a quasi-compact separated \'etale scheme atlas and
its nerve this is immediate for finite sets and groupoids by
descent of finite presentation. For the latter, one spreads
out an \'etale cover trivializing the objects, the isomorphisms
on double intersections and the equality on triple intersections.
Suppose the assertion proved through degree $r-1$, $r\ge2$.
A section at that level descends after enlarging $S$. Passing
to the fibre at this section commutes with the filtered colimit.
Apply \cite[09YQ]{sp} to its band $M_s$ in degree $r+1$
for the obstruction and in degrees $0,\ldots,r$ for the
space of lifts. This proves the assertion on schemes.
The passage to $\mathfrak X$ follows by descent, since the
totalization through the required degree is obtained by finite
limits and cotensors by finite simplicial sets.

In particular every $Q$ has such a model. Apply the formula
over $\Spec k$ to the classifying map to $B\Aut(F)$, where
$F$ is its geometric fibre. Applying it also to the internal
mapping objects gives the same assertion for morphisms and
their homotopies. Thus the category of locally constant sheaves
of finite spaces over $k$ is the filtered colimit of the
corresponding $\infty$-categories over $\cO_{k,S}$, and
likewise for pairs $(Q,a)$ with $a\in Q(\X)$.

We put
\eqn{
 Q(\Ak)=\varinjlim_{S\supseteq S_0}\left(
 \prod_{v\in S}Q(k_v)\times\prod_{v\notin S}\mathfrak Q(\cO_v)\right).
}
Enlarging $S_0$ gives a cofinal system in this formula.
Consequently $Q(\Ak)$ and evaluation at $a$ are functorial
in $Q$ and $(Q,a)$, respectively, independently of the models.
Adelic sections preserve finite limits since products and
filtered colimits of spaces do so. Denote by $\mathbf X(\Ak)$
the analogous space formed with the groupoids of objects of
$\X$, so that
$\pi_0\mathbf X(\Ak)=\X(\Ak)$. Indeed the isomorphisms of two
integral objects over $k_v$ extend over $\cO_v$ by finiteness
of the diagonal.

\defi{\label{def:joint-space}
For $R=P\X$ or $P_2\X$ we put $R(F)=\lim_i Q_i(F)$ for
$F=k,\Ak$, using a presentation $(Q_i)$ of $R$. Indeed the
category of locally constant sheaves of finite spaces is
essentially small and closed under finite limits. Since
$Q\mapsto Q(F)$ preserves finite limits, it is represented
by a pro-object $T_F$ by \cite[Corollary~5.3.5.4]{htt}
applied to the opposite category. Thus
$R(F)\simeq\operatorname{Map}_k(T_F,R)$ is independent of the
presentation and preserves fibre products in $R$. Evaluation
at the $a_i$ gives $\mathbf X(\Ak)\to R(\Ak)$. Put
\eq{\label{eq:joint-space}
 \mathcal J_n(\X)=
 \mathbf X(\Ak)\times^h_{(P_n\X)(\Ak)}(P_n\X)(k),\qquad
 J_n(\X)=\pi_0\mathcal J_n(\X)
 \qquad(n=2,\infty),
}
where $P_\infty=P$. We denote by $\delta_\X:\X(k)\to J_2(\X)$
the diagonal map. An object of $\mathcal J_2(\X)$ consists of
an adelic object, a global section and a path between their
images in $(P_2\X)(\Ak)$.

For $a:\X\to Q$ with $Q$ a finite $2$-type and $s\in Q(k)$ put
$\X_s=\X\times^h_{Q,s}\Spec k$. We give
\eq{\label{eq:joint-stage}
 J_a(\X)=\pi_0\bigl(\mathbf X(\Ak)\times^h_{Q(\Ak)}Q(k)\bigr)
 \simeq\coprod_{[s]\in\pi_0 Q(k)}
          \X_s(\Ak)/\pi_1(Q(k),s)
}
the disjoint union of the quotient topologies. We give $J_2(\X)$
the topology induced by all the maps to $J_a(\X)$.
}

Indeed, the fibre of the projection to $Q(k)$ at $s$ is the
adelic groupoid of $\X_s$, by commutation with finite limits.
Its objects are pairs $(x,\lambda)$ with paths
$\lambda_v:s_v\to a(x_v)$ at all places, integral almost
everywhere. We use this order throughout, so that a path
$u:s\to s'$ acts by $(x,\lambda)\mapsto(x,\lambda u^{-1})$.
In~\eqref{eq:joint-stage} we divide by \emph{global} loops.
A change of $s$ by a path induces an
equivalence of stacks over $\X$, hence a homeomorphism on
adelic points. The morphism $\X_s\to\X$ is \'etale locally a
finite groupoid, possibly empty. Indeed \'etale locally
$Q$ is constant and the sections $a,s$ are represented by
vertices. The paths between these vertices form a finite
$1$-type. Taking relative components thus factors
$\X_s\to\X$ as a finite gerbe followed by a representable
finite \'etale morphism.
A refinement of $a$ induces a continuous map of the corresponding
spaces~\eqref{eq:joint-stage}, by functoriality on the fibres.
In particular it suffices to use a tower as above, since each
$a$ factors through some stage. A neighbourhood of a point
therefore contains the inverse image of a neighbourhood at
one stage.

\lemm{\label{lem:joint-limit}
The spaces $J_a(\X)$ are Hausdorff. For a tower $(a_i:\X\to Q_i)$
representing $P_2\X$, the natural map
\eqn{
                   J_2(\X)\longrightarrow\lim_i J_{a_i}(\X)
}
is a homeomorphism.
}
\pf{
We first note a finiteness property of the global paths.
Fix $s,s'\in Q(k)$ and consider the finite groupoid over $k$
of paths from $s$ to $s'$. The isomorphism classes of its
$k$-objects integral outside a given finite set of places
form a finite set. Indeed there are finitely many choices
in its scheme of components. In each component with such an
object, take one as origin and apply Hermite--Minkowski to
torsors under its finite automorphism group, as in
Section~\ref{sec:twists}.

Let $y=(x,\lambda)$ and $y'=(x',\lambda')$ be adelic objects
of $\X_s$ and $\X_{s'}$, respectively, integral outside $S$.
If a global path $u:s\to s'$ gives $u_*y\simeq y'$, then
$u$ is integral outside $S$, after enlarging $S$ for the models
of the diagram. Indeed at $v\notin S$ an isomorphism
$h:x_v\to x'_v$ underlying this identification extends over
$\cO_v$. Thus
\eqn{
               u_v\simeq (\lambda'_v)^{-1}a(h)\lambda_v
}
is integral. The enlargement depends only on the models.
For $s=s'$ the equivalence relation on any
$K_S(\X_s)\times K_S(\X_s)$ is consequently a finite union
of restrictions of graphs of homeomorphisms. The adelic
space of $\X_s$ is Hausdorff. Indeed the diagonal of $\X_s$
is finite, so the relation of isomorphism on local charts
is closed by the closed map property of finite morphisms
as in the proof of Lemma~\ref{lem:finite-closed}.
Thus the orbit relation is closed, and the quotient map
is open. This proves the first assertion.

Write $\mathcal J_a$ for the homotopy fibre product
in~\eqref{eq:joint-stage}. Between two fixed objects of
$\mathcal J_a$ the set of homotopy classes of paths is
\eqn{
 \coprod_{[u:s\to s']}
  \operatorname{Isom}_{\mathbf X_{s'}(\Ak)}(u_*y,y')/\Aut(u).
}
Here $\mathbf X_{s'}(\Ak)$ denotes the adelic groupoid of
$\X_{s'}$. Only finitely many summands are nonempty. In each,
the isomorphism set is the product of the finite local sets
of isomorphisms, by finiteness of the diagonal, and $\Aut(u)$
is finite. This gives a compact Hausdorff topology on the
set of path classes. Composition with fixed paths and the maps
induced by refinements are continuous, since on each summand
they are given place by place.

For a tower of spaces $Z_{i+1}\xrightarrow{f_i}Z_i$ we have
\eqn{
   \pi_0\bigl(\varprojlim_i Z_i\bigr)
                 \twoheadrightarrow\varprojlim_i\pi_0 Z_i .
}
Indeed in the homotopy equalizer of the identity and the
shift on $\prod_i Z_i$ it suffices to choose representatives
$z_i$ and paths $z_i\to f_i(z_{i+1})$. Apply this first to
$(\mathcal J_{a_i})$. For injectivity suppose two objects
have the same component at every stage. The sets of path
classes between their images are compact Hausdorff and
nonempty, hence have nonempty inverse limit. Applying the
same surjectivity to the tower of path spaces we obtain a
path in the limit, since path spaces with given endpoints
commute with limits. The assertion on the topology follows
from Definition~\ref{def:joint-space}.
}

\subsection{Finite gerbes and the homotopy obstruction}

\lemm{\label{lem:joint-base-change}
Let $E\to Q$ be a morphism of finite $2$-types over $k$ with
$1$-truncated fibres, $a:\X\to Q$ and
$\mathcal Y=\X\times^h_Q E$. We have natural equivalences
\eq{\label{eq:joint-bc}
 P_2\mathcal Y\simeq P_2\X\times^h_Q E,\qquad
 \mathcal J_2(\mathcal Y)\simeq
            \mathcal J_2(\X)\times^h_{Q(k)} E(k).
}
Every finite gerbe over a finite \'etale cover of $\X$ is of
this form. Both formulas hold also with $P_n,\mathcal J_n$
in place of $P_2,\mathcal J_2$ for $2\le n\le\infty$,
using~\eqref{eq:joint-space} at level $n$.
}
\pf{
Let $R$ be a finite $2$-type over $k$. Over $Q$ take the
object $D\to Q$ whose fibre at $q$ is
$\operatorname{Map}(E_q,R)$, i.e., the dependent product of
$E\times R$ along $E\to Q$. It is a finite $2$-type over $k$.
Indeed, after trivializing the data, each fibre is the mapping
space from a finite groupoid to a finite $2$-type. Using the
nerve of the groupoid, only degrees $\le3$ enter the calculation.
The corresponding finite limits commute with inverse image
to the \'etale site of $\X$. Writing
$\operatorname{Map}_{/Q}(\X,D)$ for the fibre of
$D(\X)\to Q(\X)$ at $a$, we have
\aln{
 \operatorname{Map}_k(P_2\X\times^h_Q E,R)
 &\simeq\operatorname{Map}_{/Q}(P_2\X,D)\\
 &\simeq\operatorname{Map}_{/Q}(\X,D)
 \simeq R(\mathcal Y).
}
For the first equivalence factor $a$ through a stage and use
the adjunction at all subsequent stages. Filtered colimits
commute with the fibre over $a$. The second equivalence follows
from~\eqref{eq:finite-mapping}. For the last one take a chart
on which $\mathcal Y$ is a constant groupoid $F$. By descent
along its nerve both sides compute sections of $R^F$ on this
chart. Since
\eqn{
      \mathbf Y(\Ak)\simeq\mathbf X(\Ak)\times^h_{Q(\Ak)}E(\Ak),
}
the assertion on $\mathcal J_2$ follows on taking the fibre
products in~\eqref{eq:joint-space}. For $P_n$ take $R$ a
finite $r$-type with $2\le r\le n$. Then $D$ is a finite
$r$-type, computed through degree $r+1$ on the nerve, and
the same argument applies.

Conversely, a finite gerbe over a finite \'etale cover is
\'etale locally on $\X$ a constant finite groupoid $F$.
On each connected component of $\X$ take $Q=B\Aut(F)$,
where $\Aut(F)$ is the groupoid of self-equivalences with
natural isomorphisms, and $E\to Q$ the universal family with
fibre $F$. Both are finite $2$-types. The sheaf of equivalences
from $F$ to $\mathcal Y$ gives the required map $a$ by descent.
For several components take disjoint unions of the targets
and families.
}

\lemm{\label{lem:joint-lift}
Let $\X$ be geometrically integral and let $a:\X\to Q$ be
as in Definition~\ref{def:joint-space}.
For any $x\in\X(\Ak)^{\EB}$ there exist $s\in Q(k)$, a
geometrically connected component $\mathcal V$ of $\X_s$
defined over $k$, and a lift of $x$ in $\mathcal V(\Ak)^{\EB}$.
If $x\in\rescl{\X(k)}$, we may take the lift in
$\rescl{\mathcal V(k)}$.
}
\pf{
We may replace $Q$ by the component through which $a$ factors,
since $\X$ is geometrically connected. Let $\mathcal H=\tau_{\le1}Q$.
It is a finite gerbe. By Theorem~\ref{th:gerbe-descent} there
are $e\in\mathcal H(k)$ and a lift
\eqn{
 y\in\mathcal Y(\Ak)^{\EB},\qquad
                 \mathcal Y=\X\times_{\mathcal H,e}\Spec k .
}
The scheme of geometric components of $\mathcal Y$ is finite
\'etale over $k$. By Lemma~\ref{lem:finite-components}, at
all noncomplex places $y$ lies in one geometrically connected
component $\mathcal W$ defined over $k$. Since $\mathcal W\to\X$
is finite \'etale and surjective, at the complex places we may
replace $y_v$ by a lift of $x_v$ to $\mathcal W$. We then have
$y\in\mathcal W(\Ak)^{\EB}$. Indeed extend any finite torsor
trivially to the other components. A twist giving a
Brauer--Manin lift before the replacement still gives one
on $\mathcal W$, since Brauer classes on this part of the
twist extend by zero and any new complex point lifts.

The fibre $Q_e$ is a $2$-gerbe with band $M$, the finite
commutative $k$-group obtained from $\pi_2Q$ at $e$. By
$\mathcal W\to Q_e$ and the points $y_v$, its Postnikov
class belongs to
\eqn{
          \ker\left(H^3(k,M)\longrightarrow
                      \prod_{v\ {\rm real}}H^3(k_v,M)\right)=0
}
by \cite[I, Theorem~4.10(c)]{milneadt}. Choose a trivialization
$Q_e\simeq B^2M$. Let $\mathcal G$ be the $M$-gerbe on
$\mathcal W$ given by $\mathcal W\to Q_e$.
By~\eqref{eq:second-D} there is a $\sigma\in H^2(k,M)$
such that $y$ lifts to a point of
$\mathcal G^\sigma(\Ak)^{\EB}$. For an $M$-gerbe $\mathcal F$
over $k$ representing $\sigma$, the fibre in question is
\eqn{
 \mathcal V=\mathcal W\times^h_{Q_e,\sigma}\Spec k
   \simeq\underline{\operatorname{Eq}}^{\,b}_{\mathcal W}
      (\mathcal F_{\mathcal W},\mathcal G)
   \simeq\mathcal G^\sigma .
}
Indeed the paths go from $\mathcal F$ to $\mathcal G$, so
the class is $[\mathcal G]-\sigma_{\mathcal W}$. This is a
gerbe over $\mathcal W$, hence a geometrically connected
component of $\X_s$ for the point $s$ given by $(e,\sigma)$.

For the last assertion $\X(k)\ne\varnothing$, so that
$\mathcal H$ is neutral. By the argument of
Section~\ref{sec:twists} we can take $y\in\rescl{\mathcal Y(k)}$.
Indeed, on each $K_T(\X)$ only finitely many twists are needed
and the image of the rational closure on each twist is closed
by Lemma~\ref{lem:finite-closed}. Every rational point of
$\mathcal Y$ lies in a geometrically connected component
defined over $k$. Taking the closure of this finite union,
we obtain $y\in\rescl{\mathcal W(k)}$ on one such component.
Now apply~\eqref{eq:second-rat} in place of~\eqref{eq:second-D}.
}

For $n\ge2$ let $\X(\Ak)^{h,n}$ be the set of $x\in\X(\Ak)$
such that for each $a:\X\to Q$ to a finite $n$-type there is
an $s\in Q(k)$ with $[a(x_v)]=[s_v]$ in $\pi_0 Q(k_v)$ for
all $v$. We impose no compatibility among these choices.

\thm{[The image in the adelic points, cf.~Theorem~\ref{th:intro-joint}]\label{th:joint-obstruction}
For every smooth separated geometrically integral
Deligne--Mumford stack $\X$ of finite type over a number field
$k$, we have
\eq{\label{eq:joint-image}
 J_\infty(\X)\twoheadrightarrow J_2(\X)
     \twoheadrightarrow\X(\Ak)^{\EB}=\X(\Ak)^{h,n}
                    \qquad(n\ge2).
}
More precisely, at each $a:\X\to Q$ as in
Definition~\ref{def:joint-space}, the image of $J_2(\X)$ in
$J_a(\X)$ is the image in~\eqref{eq:joint-stage} of
\eqn{
               \coprod_{[s]}\ \coprod_{\mathcal V}
                                  \mathcal V(\Ak)^{\EB},
}
where $\mathcal V$ runs through the geometrically connected
components of $\X_s$ defined over $k$.
}

\pf{
First let $x\in\X(\Ak)^{\EB}$. Take a tower of finite $2$-types
as in Lemma~\ref{lem:test-tower}, starting with $Q_0=*$.
Suppose we have chosen $s_i\in Q_i(k)$ and an adelic lift
$x_i$ in the \'etale Brauer--Manin set of a geometrically
connected component $\mathcal V_i$ of $\X_{s_i}$ defined over
$k$. Apply Lemma~\ref{lem:joint-lift} to
\eqn{
 \mathcal V_i\longrightarrow Q_{i+1}\times^h_{Q_i,s_i}\Spec k
}
and $x_i$. We obtain $s_{i+1}$, a path from $s_i$ to its image
and a lift $x_{i+1}$ on a component of $\X_{s_{i+1}}$.
Indeed the fibre just taken is the inverse image of
$\mathcal V_i$ in $\X_{s_{i+1}}$ under the map given by the
path. Thus the lifts are compatible in~\eqref{eq:joint-stage}.
By Lemma~\ref{lem:joint-limit} this gives an element
of $J_2(\X)$ above $x$.

Conversely let an object of $\mathcal J_2(\X)$ be given.
For a finite torsor on $\X$ classified by $a:\X\to BG$, the
global section gives $s\in(BG)(k)$. By Lemma~\ref{lem:joint-base-change}
with $E=\Spec k\xrightarrow{s}BG$, we obtain an object of
$\mathcal J_2(\X_s)$ above the given one. Let $y$ be its
adelic point. For $\alpha\in\Br\X_s[m]$ choose a Kummer lift
$\widetilde\alpha$ and apply~\eqref{eq:finite-mapping} to the
corresponding map $\X_s\to B^2\mu_m$. We obtain
\eqn{
   \beta\in H^2(k,\mu_m),\qquad
   y_v^*\widetilde\alpha=\beta_v\quad\text{for all }v.
}
Hence $y\in\X_s(\Ak)^{\Br}$ by reciprocity. This holds for
every torsor, with the same $y$ for all classes on a given
twist.

For general $a$ and $s$ the same base change identifies the
fibre of $\mathcal J_2(\X)\to Q(k)$ at $s$ with
$\mathcal J_2(\X_s)$. Apply~\eqref{eq:finite-mapping} on $\X_s$
to its finite scheme of geometric components. The global
point of this scheme specifies one component at \emph{all}
places. By~\eqref{eq:joint-bc} for the inclusion of that
component, the object comes from $\mathcal J_2(\mathcal V)$.
Applying the preceding two paragraphs to $\mathcal V$ proves
the assertion on $J_a(\X)$.

We next lift an object of $\mathcal J_2(\X)$ to
$\mathcal J_\infty(\X)$. Use the tower $(Q_i)$ before
truncation. For fixed $i$ and $r\ge2$ put
\eqn{
 L_r=\mathbf X(\Ak)\times^h_{(\tau_{\le r}Q_i)(\Ak)}
                            (\tau_{\le r}Q_i)(k).
}
We show that each homotopy fibre of $L_r\to L_{r-1}$,
$r\ge3$, is nonempty with finitely many components. At a point
$(x,s,\lambda)$ of $L_{r-1}$ put
\eqn{
 F=\tau_{\le r}Q_i\times^h_{\tau_{\le r-1}Q_i,s}\Spec k,
 \qquad M=s^*\pi_r Q_i.
}
Transporting the image of $x$ at level $r$ along $\lambda^{-1}$
gives $z\in F(\Ak)$. The fibre in question is that of
$F(k)\to F(\Ak)$ over $z$. Hence the obstruction in
$H^{r+1}(k,M)$ vanishes by detection at the real places.
Choose a global lift, so that $F\simeq B^r M$. We can
correct the lift to agree with $z$ on components, since
\eqn{
 H^j(k,M)\xrightarrow{\sim}\prod_{v\ {\rm real}}H^j(k_v,M)
                   \qquad(j\ge3)
}
by \cite[I, Theorem~4.10(c)]{milneadt}, and all other local
groups in these degrees vanish. Indeed the trivialization
of $F$ extends outside finitely many places, and there the
integral cohomology in degrees $\ge2$ vanishes by henselian
invariance and cohomological dimension one of the residue
field. In particular the identifying paths can be taken
integral almost everywhere.

With the corrected lift and one such path as origin, the
homotopy sequence of the fibre gives
\eqn{
 \pi_0\bigl(F(k)\times^h_{F(\Ak)}\{z\}\bigr)
   \simeq\coker\left(H^{r-1}(k,M)\longrightarrow
                       \bigoplus_v H^{r-1}(k_v,M)\right).
}
Indeed localization in degree $r$ is injective and the
paths differ by adelic loops modulo global loops. The direct
sum occurs since $r-1\ge2$. For $r>3$ the cokernel is zero.
For $r=3$ Poitou--Tate \cite[I, Theorem~4.10(b)]{milneadt}
identifies it with the finite group
$\Hom(H^0(k,M^D),\Q/\Z)$, where $M^D$ is the Cartier dual.

For each $i$ denote by $F_i$ the fibre over the given
point of $L_2$ of the map $L_r\to L_2$ for $r\ge2$ such that
$Q_i$ is $r$-truncated. Since $Q_i$ is truncated, $F_i$ is nonempty with
finitely many components. Indeed at each step it suffices
to count the components of the fibre over one point of each
component of the base. As $i$ varies, the $F_i$ form a tower.
Since limits commute, the fibre of
$\mathcal J_\infty(\X)\to\mathcal J_2(\X)$ at the given object
is $\varprojlim_i F_i$. By compactness and the homotopy
equalizer argument of Lemma~\ref{lem:joint-limit} we have
\eqn{
       \pi_0\bigl(\varprojlim_i F_i\bigr)
           \twoheadrightarrow\varprojlim_i\pi_0 F_i\ne\varnothing .
}

Finally we have
\eqn{
 \im\bigl(J_\infty(\X)\to\X(\Ak)\bigr)
 \subseteq\X(\Ak)^{h,n}\subseteq\X(\Ak)^{h,2}.
}
Let $x\in\X(\Ak)^{h,2}$ and take a finite torsor classified
by $a:\X\to BG$. The set $I$ of classes of $G$-torsors $P$
over $k$ with $P_v\simeq a(x_v)$ for all $v$ is nonempty
and finite by Section~\ref{sec:twists}. Fix representatives.
The space
\eqn{
        \coprod_{P\in I}\prod_v
             \operatorname{Isom}_G(P_v,a(x_v))
}
is compact for the product of the finite discrete topologies.
Every choice of isomorphisms gives an adelic lift to $\X_P$,
since the isomorphisms extend over $\cO_v$ at the good places.
For each $P$ and $\alpha\in\Br\X_P$ the condition of
orthogonality on that summand, with no condition on the
others, is closed. Indeed all choices give integral lifts
outside a common finite set and the evaluation of $\alpha$
is zero there after enlarging this set.

Take finitely many of these conditions and lift the classes
by Kummer. They give a map
\eqn{
 g:\coprod_{P\in I}\X_P\longrightarrow R=\prod_j B^2\mu_{m_j},
}
using zero on the remaining summands for each class. Take
$E=\coprod_{P\in I}\Spec k\to BG$ given by the $P$ and let
$b:\X\to D$ over $BG$ correspond to $g$ as in
Lemma~\ref{lem:joint-base-change}. Since $x\in\X(\Ak)^{h,2}$,
there are $d\in D(k)$ and paths $d_v\to b(x_v)$ at all
places. The image of $d$ in $BG$ is isomorphic to some
$P\in I$. Fix this isomorphism. Projecting the paths to $BG$
gives a single lift $y$ to $\X_P$. Evaluating $d:E_P\to R$
at the identity of $P$ gives a global value whose localizations
are $g(y_v)$ up to homotopy. Thus all the chosen conditions
hold by reciprocity. Compactness gives one lift orthogonal
to the whole Brauer group of its twist. This proves
$x\in\X(\Ak)^{\EB}$.
}

\subsection{The closure of the diagonal}

We denote by $\mathcal J_2^{\clobs}(\X)$ the full subspace of
$\mathcal J_2(\X)$ on the components in
$\ol{\delta_\X(\X(k))}\subseteq J_2(\X)$. For an object $\xi$
of $\mathcal J_2(\X)$, write $s$ for its global section at
$a:\X\to Q$ and $x_s$ for the resulting adelic point of
$\X_s$. Then
\eq{\label{eq:joint-criterion}
 \xi\in\mathcal J_2^{\clobs}(\X)\quad\Longleftrightarrow\quad
 x_s\in\rescl{\X_s(k)}\quad\text{for every }a:\X\to Q .
}
Here and below $Q$ runs through finite $2$-types. Indeed,
the image of the diagonal in the summand of~\eqref{eq:joint-stage}
at $s$ is the image of $\X_s(k)$. Both $\X_s(k)$ and its
closure are stable under $\pi_1(Q(k),s)$. The quotient map is
open, and taking the saturation of any neighbourhood of $x_s$
therefore gives the equivalence at this stage. It suffices to
use one stage at a time by Definition~\ref{def:joint-space}.

\thm{[Density and finite gerbes, cf.~Theorem~\ref{th:intro-joint}]\label{th:joint-density}
Let $\X$ be as in Theorem~\ref{th:joint-obstruction}.
\enmt{[(i)]
\item Projection maps $\ol{\delta_\X(\X(k))}$ onto
$\rescl{\X(k)}$.
\item For every $\mathcal Y=\X\times^h_Q E$ as in
Lemma~\ref{lem:joint-base-change} we have
\eq{\label{eq:joint-closed-bc}
 \mathcal J_2^{\clobs}(\mathcal Y)\simeq
          \mathcal J_2^{\clobs}(\X)\times^h_{Q(k)}E(k).
}
\item The image of $\delta_\X$ is dense in $J_2(\X)$ if and
only if
\eq{\label{eq:joint-ct}
              \rescl{\mathcal G(k)}=\mathcal G(\Ak)^{\EB}
}
for every finite gerbe $\mathcal G$ over every geometrically
connected finite \'etale cover of $\X$.
}
}

\pf{
(i) One inclusion follows by continuity. For
$x\in\rescl{\X(k)}$, repeat the successive liftings in
Theorem~\ref{th:joint-obstruction}, using the last assertion
of Lemma~\ref{lem:joint-lift} at each step. The resulting
object belongs to $\mathcal J_2^{\clobs}(\X)$
by~\eqref{eq:joint-criterion} applied to this tower.

(ii) By~\eqref{eq:joint-bc} take an object above
$\xi\in\mathcal J_2^{\clobs}(\X)$ given by $t\in E(k)$ and
an identification of its image with $s\in Q(k)$. We have to
verify~\eqref{eq:joint-criterion} for $g:\mathcal Y\to R$.
With $D\to Q$ as in the proof of Lemma~\ref{lem:joint-base-change},
let $b:\X\to D$ correspond to $g$. Write $d$ for the global
value of $\xi$ at $b$. Over $s$ it gives a morphism
$d:E_s\to R$ over $k$. Put $r=d(t)$, using the given
identification. Evaluation gives a morphism
\eqn{
                \X_d\longrightarrow\mathcal Y_r .
}
Indeed a path $d\to b(x)$ gives a path $s\to a(x)$,
by which we transport $t$ to $E_{a(x)}$, and a path
from $d(t)$ to the value of $g$ there. By the same description
over $\Ak$, the morphism sends $x_d$ to the prescribed
adelic lift at $g$. Since $x_d\in\rescl{\X_d(k)}$, we
obtain the assertion by continuity. The reverse inclusion
follows by composing the maps on $\X$ with $\mathcal Y\to\X$.

(iii) If $\delta_\X$ has dense image, then by (ii) the same
is true for $\mathcal G$. Apply (i) and
Theorem~\ref{th:joint-obstruction} to $\mathcal G$.
Conversely, let $\xi\in\mathcal J_2(\X)$. At each $a$,
Theorem~\ref{th:joint-obstruction} gives $x_s$ in the
\'etale Brauer--Manin set of a geometrically connected
component of $\X_s$ defined over $k$. This holds for any
representative, since global loops act by $k$-equivalences
and preserve the \'etale Brauer--Manin sets. This component is a
finite gerbe over a geometrically connected finite \'etale
cover of $\X$. Thus~\eqref{eq:joint-ct} gives
$x_s\in\rescl{\X_s(k)}$. Now apply~\eqref{eq:joint-criterion}.
}

\begingroup
\cohdesnotation
We give the description of both spaces by tensor descent at
the finite stages. Let $a:\X\to Q$ be a finite $2$-type test
and write
\eqn{
       \mathcal J_a(\X)=\mathbf X(\Ak)\times^h_{Q(\Ak)}Q(k).
}
In $\mathcal J_a(\X)$ take the full subspaces
$\mathcal U_a$ and $\mathcal W_a$ given, respectively, by
\eq{\label{eq:tensor-stages}
 x_s\in\mathcal V(\Ak)^{\wt{\etBr}^{\,\otimes}_{\sP,\tu{all}}},
 \qquad
 x_s\in\mathcal V(\Ak)^{\wt{\clobs}^{\,\otimes,\CC}_{\sP,\tu{all}}}
}
for some geometrically connected component $\mathcal V$ of
$\X_s$ defined over $k$. Here $s$ and $x_s$ are obtained
from the given object, including its paths. We retain all
the homotopies in $\mathcal J_a(\X)$.

\cor{\label{cor:tensor-stages}
The spaces $\mathcal U_a$ and $\mathcal W_a$ are stable
under refinement maps. They are the unions of the components
met by $\mathcal J_2(\X)$ and $\mathcal J_2^{\clobs}(\X)$,
respectively. For any tower $(a_i)$ presenting $P_2\X$ as
in Lemma~\ref{lem:test-tower} we have
\eqn{
 \mathcal J_2(\X)\simeq\varprojlim_i\mathcal U_{a_i},
 \qquad
 \mathcal J_2^{\clobs}(\X)\simeq\varprojlim_i\mathcal W_{a_i}.
}
If $\X$ has quasi-projective coarse space we may omit the
subscript $\tu{all}$ throughout~\eqref{eq:tensor-stages}.
}
\pf{
By the description following~\eqref{eq:joint-stage},
$\mathcal V$ is a finite gerbe over a finite \'etale cover
of $\X$. Consider the commutative square with the coarse
space morphisms as vertical arrows
\eqn{
 \xymatrix{
 \mathcal V\ar[r]\ar[d]&\X\ar[d]\\
 V\ar[r]&X.
 }
}
The map $V\to X$ is quasi-finite and separated. It is
universally closed since $\mathcal V\to X$ is proper and
$\mathcal V\to V$ is universally surjective. Thus $V\to X$
is finite. In particular $V$ is quasi-projective if $X$ is.
By Theorem~\ref{th:tensor-comparison} the two conditions
in~\eqref{eq:tensor-stages} are just orthogonality for
\'etale Brauer--Manin and membership in $\rescl{\mathcal V(k)}$.
They are invariant under the global loops in~\eqref{eq:joint-stage}.

For $\mathcal U_a$ the assertion on components follows from
Theorem~\ref{th:joint-obstruction}. For $\mathcal W_a$ one
inclusion follows from~\eqref{eq:joint-criterion}, since
$\X_s(k)$ is the union of the $\mathcal V(k)$ and there are
only finitely many components. Conversely lift
$x_s\in\rescl{\mathcal V(k)}$ to $\mathcal J_2^{\clobs}(\mathcal V)$
by Theorem~\ref{th:joint-density}(i). Its image belongs to
$\mathcal J_2^{\clobs}(\X)$ by continuity. The tautological
path on $\mathcal V\subseteq\X_s$ identifies its image at
$a$ with the given component of $\mathcal J_a(\X)$.
This proves also the compatibility with refinements.

Finally $\mathcal J_2(\X)\simeq\varprojlim_i\mathcal J_{a_i}(\X)$
by~\eqref{eq:joint-space}. The limit of full subspaces given by
unions of components is the full subspace on the objects
satisfying the condition at every stage. For $\mathcal U_{a_i}$
this is automatic, and for $\mathcal W_{a_i}$ it is exactly
\eqref{eq:joint-criterion}.
}
\par\endgroup

\cor{\label{cor:joint-fixed}
Suppose that $\X$ satisfies~\eqref{eq:cover-fin}. The image of
$\delta_\X$ is dense in $J_2(\X)$ if and only if
$\rescl{Z(k)T_\infty^+}=Z(\Ak)$ for all the diagrams
\eqref{eq:torsor-fixed} with $\mathcal B=\X$.
}
\pf{
Apply Theorem~\ref{th:fixed-torsor} to
Theorem~\ref{th:joint-density}(iii).
}

\subsection{Severi--Brauer schemes and descent}

Let $D$ be a $\PGL_d$-torsor on $\X$, $d\ge2$. We take the
associated Severi--Brauer scheme $\mathcal P$ of lines and
an open
\eq{\label{eq:sb-family}
 p:\mathcal V\hra\mathcal P\to\X,\qquad
 \codim_{\mathcal P_{\bar x}}
     (\mathcal P_{\bar x}\setminus\mathcal V_{\bar x})\ge2
}
for every geometric object $\bar x$ of $\X$. Write
$a:\X\to B^2\mu_d$ for the gerbe of lifts of $D$ to $\SL_d$.
Put
\eqn{
 B^2\widehat{\Z}(1)=(B^2\mu_n)_{n\ge1}
}
as a pro-object, with transition maps induced by taking
powers for the divisibility order. For the relation between
the first Chern class and homotopy rational points of a
Severi--Brauer variety over a field see
\cite[Theorem~B]{schmidt15homotopy}.

\prop{\label{pr:joint-sb}
There is a natural equivalence
\eq{\label{eq:joint-sb}
 P_2\mathcal V\simeq
 P_2\X\times^h_{B^2\mu_d}B^2\widehat{\Z}(1),
}
where the two maps are given by $a$ and projection to degree
$d$. If $\mathcal P=\PP_\X(E)$ for a vector bundle $E$, then
$p$ and the Kummer classes of $\cO(-1)$ give
\eq{\label{eq:joint-projective}
         P_2\mathcal V\simeq P_2\X\times B^2\widehat{\Z}(1).
}
These equivalences commute with pullback to smooth separated
Deligne--Mumford stacks of finite type over $k$.
}

\pf{
We first prove~\eqref{eq:joint-projective}. Let
$L=\cO_{\mathcal V}(-1)$ and let $R$ be a finite $2$-type.
The $m$th root gerbes of $L$ give the comparison
\eqn{
   \varinjlim_m (R^{B^2\mu_m})(\X)
   \simeq\varinjlim_m R(\X\times B^2\mu_m)
      \longrightarrow R(\mathcal V).
}
Here $R^{B^2\mu_m}$ is a finite $2$-type by the finite
skeleton argument of Lemma~\ref{lem:test-tower}.

For $\tau_{\le1}R$ the mapping spaces on both sides are
those for $\X$. For $\mathcal V$ use the equivalence on
finite \'etale covers of Proposition~\ref{pr:big-bundle},
also after finite separable extension of $k$, and descent.
For the product use the simple connectedness of $B^2\mu_m$.
Fix such a map from $\X$ and denote the pullback of $\pi_2R$
by $M$. The obstruction to lifting the map to $R$ belongs to
$H^3(\X,M)$. In the composite
\eqn{
        H^3(\X,M)\longrightarrow H^3(\mathcal P,M)
                     \longrightarrow H^3(\mathcal V,M)
}
the first map is injective by the projective bundle formula.
So is the second, since cohomology with support in the
complement vanishes through degree three by purity on an
\'etale atlas as in Lemma~\ref{lem:stack-res}. For
$\X\times B^2\mu_m$ use the zero section. Thus in either
case vanishing after restriction implies vanishing on $\X$.

When the obstruction vanishes, fix a lift on $\X$. Over
$\X_{\et}$ evaluation at zero and subtraction of the value
at zero give
\eqn{
      (B^2M)^{B^2\mu_m}\simeq
        B^2M\times\underline{\Hom}_{\X}(\mu_m,M).
}
Indeed the pointed mapping space between the two geometric
Eilenberg--Mac Lane spaces is discrete and given by the map
on $\pi_2$. The inverse on the second factor is pushout by
the homomorphism. Thus on components the comparison of spaces
of lifts is
\eqn{
 \xymatrix@C=3.2em{
 H^2(\X,M)\oplus\Hom_\X(\mu_m,M)
  \ar[r]^-{\sim}& H^2(\mathcal V,p^*M)\\
 (\alpha,\chi)\ar@{|->}[r]& p^*\alpha+\chi_*c_{1,m}(L),
 }
}
where $c_{1,m}$ is the Kummer class and we have taken $m$
divisible by the exponent of $M$. The arrow is an isomorphism
by the projective bundle formula and purity, since then
$\Hom_\X(\mu_m,M)=H^0(\X,M(-1))$. On $\pi_i$ for $i=1,2$
the map is pullback in degree $2-i$, again an isomorphism.
The comparisons are compatible with divisibility in $m$ by
functoriality of the Kummer sequence. This proves
\eqref{eq:joint-projective}.

Let $\mathcal H\to\X$ be the gerbe of $\SL_d$-lifts. Over
$\mathcal H$ the family has a tautological line $L$ on
$\mathcal V_{\mathcal H}$ on which the relative inertia
$\mu_d$ acts by the standard character. Thus $L^d$ descends
to a line bundle $N$ on $\mathcal V$, and
\eqn{
        \mathcal H\times_\X\mathcal V
             \xrightarrow{\sim}\sqrt[d]{N/\mathcal V}.
}
Indeed $L$ gives the morphism of gerbes and induces the
identity on bands. For every $m$ we obtain a commutative
diagram
\eqn{
 \xymatrix@C=4em{
 \mathcal V\ar[r]^-{c_{1,dm}(N)}\ar[d]_p&
             B^2\mu_{dm}\ar[d]^{[m]}\\
 \X\ar[r]^-a&B^2\mu_d .
 }
}
The homotopy is given by sending a $dm$th root to its $m$th
power and using the above equivalence. The diagrams are
compatible for $m$ ordered by divisibility. By the exact
sequence
\eqn{
       1\to\mu_m\to\mu_{dm}\xrightarrow{[m]}\mu_d\to1
}
the fibre of the right vertical arrow at zero is $B^2\mu_m$.
Given an $\SL_d$-lift, the map to this fibre classifies the
$m$th roots of $L$, since the chosen $d$th root of $N$ is $L$.
Thus the asserted equivalence holds over an \'etale atlas
of $\X$ trivializing $D$ and on each term of its nerve. Since
the comparison map is defined by $N$ before trivializing $D$,
the choices of lifts on the nerve need not be compatible.

To descend this calculation, map both sides into $R$.
On the right at $dm$ use the dependent product along
$B^2\mu_{dm}\to B^2\mu_d$ as in
Lemma~\ref{lem:joint-base-change}. Its fibres are now
$\operatorname{Map}(B^2\mu_m,R)$, still finite $2$-types,
so the same adjunction computes the mapping space by sections
over $\X$. These sections satisfy descent. Totalization
through degree three commutes with the filtered colimit
over $m$, being obtained by finitely many matching limits
and cotensors by finite simplicial sets. This proves
\eqref{eq:joint-sb} and the asserted compatibility.
}

\thm{[Descent at the second truncation, cf.~Theorem~\ref{th:intro-joint-descent}]\label{th:joint-descent}
\label{cor:joint-cech}
Let $p:\mathcal V\to\X$ be a finite composite of morphisms
of the following two kinds between smooth separated
Deligne--Mumford stacks of finite type over $k$.
\enmt{[(a)]
\item A finite gerbe over a finite \'etale cover.
\item An open of a Severi--Brauer scheme as in~\eqref{eq:sb-family}.
}
For any morphism $\mathcal W\to\X$ of such stacks we have
\eq{\label{eq:joint-fibration}
 \mathcal J_2(\mathcal V\times_\X\mathcal W)
 \simeq\mathcal J_2(\mathcal V)\times^h_{\mathcal J_2(\X)}
                                      \mathcal J_2(\mathcal W).
}
Moreover
\eq{\label{eq:joint-saturated}
 \mathcal J_2^{\clobs}(\mathcal V)\simeq
 \mathcal J_2(\mathcal V)\times^h_{\mathcal J_2(\X)}
                                      \mathcal J_2^{\clobs}(\X).
}
For a single morphism of type {\rm(b)}, the image of
$J_2(\mathcal V)\to J_2(\X)$ is the open and closed subset
\eq{\label{eq:joint-split}
 \{\xi\in J_2(\X):a(\xi)=0\text{ in }H^2(k,\mu_d)\}
   =\{\xi:D_{x_v}\text{ is split for all }v\},
}
where $a(\xi)$ is the global class at $a$ and $x$ the adelic
point of $\xi$. In particular, for $p$ in $\sP$ of
Section~\ref{sec:cohdes-notation} this map is surjective,
discarding factors of rank one, which are isomorphisms.

Let $\mathcal V_\bu$ be the \Cech\ nerve of $p$. For
$\mathcal J=\mathcal J_2$ or $\mathcal J_2^{\clobs}$,
the map of spaces
\eq{\label{eq:joint-nerve}
       |\mathcal J(\mathcal V_\bu)|\longrightarrow\mathcal J(\X)
}
identifies the source with the union of the components met
by $\mathcal J(\mathcal V)$. For $p\in\sP$ it is an equivalence
in both cases. In particular, if $\X$ has quasi-projective
coarse space and $u:U\to\X$ is the scheme atlas of
Lemma~\ref{lem:cohdes-atlases}, we have
\eq{\label{eq:joint-atlas-density}
 \ol{\delta_\X(\X(k))}=J_2(\X)\quad\Longleftrightarrow\quad
 \ol{\delta_U(U(k))}=J_2(U).
}
}

\pf{
The assertions~\eqref{eq:joint-fibration}
and~\eqref{eq:joint-saturated} are stable under composition.
For (a) they follow from~\eqref{eq:joint-bc}
and~\eqref{eq:joint-closed-bc}. The proof of the latter
formula uses no connectedness assumption. For (b) we obtain
\eqn{
 P_2(\mathcal V\times_\X\mathcal W)
 \simeq P_2\mathcal V\times^h_{P_2\X}P_2\mathcal W
}
by~\eqref{eq:joint-sb}. Both global and restricted adelic
sections preserve these fibre products, as do the adelic
groupoids of the stacks themselves. Taking the fibre products
in~\eqref{eq:joint-space} proves~\eqref{eq:joint-fibration}.

Suppose first that $\mathcal P=\PP_\X(E)$. Every adelic object
of $\X$ lifts to $\mathcal V$ by Lemma~\ref{lem:integral-lines}.
Choose a frame of the resulting adelic line, integral almost
everywhere. It trivializes the root gerbes of this line
compatibly for all $m$. Together with the zero global classes
this lifts the given object of $\mathcal J_2(\X)$ by
\eqref{eq:joint-projective}.

For~\eqref{eq:joint-saturated}, take an object of
$\mathcal J_2(\mathcal V)$ whose image belongs to
$\mathcal J_2^{\clobs}(\X)$. By~\eqref{eq:joint-projective}
it suffices to check~\eqref{eq:joint-criterion} at the maps
\eqn{
       \mathcal V\longrightarrow Q\times B^2\mu_m
}
given by $b:\X\to Q$ and the $m$th roots of $\cO(-1)$.
Indeed, if $(Q_i)$ represents $P_2\X$, then for every
finite $2$-type $R$ we have
\eqn{
 R(\mathcal V)\simeq\varinjlim_{i,m}
        \operatorname{Map}_k(Q_i\times B^2\mu_m,R).
}
Thus any given morphism to $R$ factors up to homotopy through
one such stage. The induced map of fibres preserves rational
closure by continuity.

Write $(s,t)$ for the global value. The image of
$[t]\in H^2(k,\mu_m)$ in every $H^2(k_v,\mu_m)$ is zero
since a line over $k_v$ has a frame. Thus $[t]=0$ by Kummer
and Brauer--Hasse--Noether. Choose a trivialization of $t$.
The fibre at $(s,t)$ is
\eqn{
 \mathcal R=\sqrt[m]{\cO(-1)/(\mathcal V\times_\X\X_s)}
                     \longrightarrow\X_s ,
}
where $\X_s$ is taken with respect to $b$.

Let $W\subseteq\mathcal R(\Ak)$ be a box about the given
lift. Its projection contains a neighbourhood of $x_s$ in
$\X_s(\Ak)$. Indeed the local projections are open by
smoothness, using scheme charts through local objects as in
Lemma~\ref{lem:finite-closed}. At all sufficiently large
finite places we can lift any integral object by
Lemma~\ref{lem:integral-lines} and take a frame of its line
over $\cO_v$. Since $x_s\in\rescl{\X_s(k)}$, take
$u\in\X_s(k)$ in the projection. The inverse image of $W$
in $\mathcal R_u(\Ak)$ is nonempty, since the isomorphisms
with the localizations of $u$ are integral almost everywhere.

Let $U\subset E_u$ be the inverse image of $\mathcal V_u$
in $E_u\setminus\{0\}$. We have
\eqn{
         \mathcal R_u=[U/\Gm],\qquad w\cdot z=z^m w .
}
Every adelic object lifts to $U(\Ak)$ since line bundles over
fields and discrete valuation rings are trivial. The complement
of $U$ has codimension at least two, including at the vertex
since $d\ge2$. Apply \cite[Proposition~2.1]{wang26positive}
to the inverse image of $W$ in $U(\Ak)$ with the scalar action.
We obtain a rational vector satisfying the finite conditions
and the infinite ones up to a common positive rational scalar.
This scalar is an $m$th power at every infinite place, so
the image of the vector belongs to $W$. This proves
\eqref{eq:joint-criterion} on $\mathcal V$. The other inclusion
in~\eqref{eq:joint-saturated} follows by functoriality.

For general $D$, the localizations of $a(\xi)$ are the classes
of the gerbes of $\SL_d$-lifts of $D_{x_v}$. Over a field
$H^1(-,\SL_d)=1$ and $H^2(-,\mu_d)$ injects into the Brauer
group. By Brauer--Hasse--Noether we have
\eqn{
       H^2(k,\mu_d)\hra\prod_v H^2(k_v,\mu_d).
}
This proves the equality in~\eqref{eq:joint-split}. The set
is open and closed by~\eqref{eq:joint-stage}.

An adelic lift to $\mathcal V$ splits every $D_{x_v}$.
Conversely if $a(\xi)=0$, then $\xi$ lifts to
$\mathcal J_2(\mathcal H)$ by~\eqref{eq:joint-bc}, where
$\mathcal H$ is the gerbe of $\SL_d$-lifts. Over $\mathcal H$
the projective bundle case applies, which proves the image
assertion. If a lift to $\mathcal J_2(\mathcal V)$
has already been given, combine it with the chosen lift to
$\mathcal J_2(\mathcal H)$ by~\eqref{eq:joint-fibration} to
obtain an object of
\eqn{
                   \mathcal J_2(\mathcal V\times_\X\mathcal H).
}
If $\xi\in\mathcal J_2^{\clobs}(\X)$, the lift to
$\mathcal J_2(\mathcal H)$ belongs to
$\mathcal J_2^{\clobs}(\mathcal H)$ by~\eqref{eq:joint-closed-bc}.
Apply the projective bundle case over $\mathcal H$ and
project back to $\mathcal V$. This proves~\eqref{eq:joint-saturated}.

By~\eqref{eq:joint-fibration} the simplicial space for
$\mathcal J_2$ is the \Cech\ nerve of the map of spaces.
The same holds for $\mathcal J_2^{\clobs}$ by
\eqref{eq:joint-saturated}, applied also to the iterated
pullbacks of $p$. Since base change of spaces commutes with
geometric realization, above a point of the target the realization
of the nerve is empty if the fibre is empty and contractible
otherwise, by choosing a point of the fibre. This gives the
assertion. For $p\in\sP$ use surjectivity on components and
\eqref{eq:joint-saturated}.
}

\begingroup
\cohdesnotation
Let $X$ be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$ with quasi-projective
coarse space. For the atlas $U\ra X$ of
Lemma~\ref{lem:cohdes-atlases}, let $U_\bu$ denote its
\Cech\ nerve. In the notation of Section~\ref{sec:cohdes} we have
\aln{
 \im\bigl(\pi_0|\mathcal J_2(U_\bu)|\ra\XA\bigr)
      &=\XA^\etBr\subseteq\XA^{\tetBr_{\sP,\sP,\sM}},\\
 \im\bigl(\pi_0|\mathcal J_2^{\clobs}(U_\bu)|\ra\XA\bigr)
      &=\XA^\clobs\subseteq\XA^{\tclobs_{\sP,\sP,\sM}}.
}
Indeed the equalities follow from~\eqref{eq:joint-nerve}
and Theorems~\ref{th:joint-obstruction} and~\ref{th:joint-density}.
For the inclusions use Lemma~\ref{lem:cohdes-atlas} as in
the proof of Proposition~\ref{pr:cohdes-compare}.
If the geometric stabilizers are abelian, the first inclusion
is an equality, and so is the second if in addition $k$ is
totally real, by Theorem~\ref{th:cohdes-comparison}.
\par\endgroup

\eg{\label{eg:joint-cech}
For the \'etale atlas $\Spec k\to B\mu_2$ we have
$P_2(B\mu_2)=B\mu_2$ by~\eqref{eq:finite-mapping}. Thus
$J_2(B\mu_2)=H^1(k,\mu_2)$, whereas the realization in
\eqref{eq:joint-nerve} meets only the trivial class.
In particular the assertion for $\sP$ fails for arbitrary
smooth atlases.
}

\cor{[cf.~Theorems~\ref{th:intro-joint} and~\ref{th:intro-joint-descent}]\label{cor:joint-two-ct}
Fix a number field $k$. Consider the equality
\eq{\label{eq:joint-variety}
                   \ol{\delta_U(U(k))}=J_2(U)
}
for smooth geometrically integral $k$-varieties $U$.
\enmt{[(i)]
\item The classical conjecture over $k$ is equivalent to
\eqref{eq:joint-variety} for all smooth projective geometrically
rationally connected $U$.
\item Conjecture~\ref{conj:stackct} over $k$ is equivalent to
\eqref{eq:joint-variety} for the following smooth quasi-projective
varieties $U$. Take $\X$ as in Conjecture~\ref{conj:stackct}
with projective coarse space,
$\pi_1^{\et}(\bar\X)=1$ and $\Br\bar\X=0$. For a faithful
bundle $F$ of rank $r\ge1$ on $\X$, take the open of
$\PP_\X((F\oplus\cO)^{\oplus\max(2,r)})$ with trivial
stabilizers. One such $U$ for each $\X$ suffices. We have
$\pi_1^{\et}(\bar U)=1$ and $\Br\bar U=0$.
}
}
\pf{
(i) Such a $\bar U$ has no nontrivial connected finite
\'etale cover. By Theorem~\ref{th:classical-projections}(iii)
the classical conjecture gives~\eqref{eq:joint-ct} for every
finite gerbe over $U$. Apply Theorem~\ref{th:joint-density}(iii).
Conversely take the identity gerbe and use the compatibility
following Conjecture~\ref{conj:stackct}.

(ii) By Proposition~\ref{pr:rc-cover} and
Lemma~\ref{lem:rc-steps}, the stacks $\mathcal G$ in
Theorem~\ref{th:joint-density}(iii) are again as in
Conjecture~\ref{conj:stackct}. Thus the conjecture gives density
in $J_2(\X)$ and hence in $J_2(U)$ by~\eqref{eq:joint-atlas-density}.
Conversely, density in $J_2(U)$
gives density in $J_2(\X)$, hence the conjecture for $\X$.
Now use Theorem~\ref{th:reduction-universal-gerbes}(i).
The assertions on $U$ follow from the construction in
Lemma~\ref{lem:cohdes-atlases} and the projective bundle and
purity arguments of Proposition~\ref{pr:big-bundle} over $\kb$.
}

\clearpage
\part{Higher descent and approximation in families}\label{part:higher}

\section{Base change and descent for the \'etale homotopy type}
\label{sec:joint-families}

Unless otherwise stated, all stacks in this section are smooth
separated Deligne--Mumford stacks of finite type over $k$.
We do not assume that they are connected.

\subsection{The geometric homotopy type}

Put $\Gamma=\Gal(\kb/k)$ and $G_L=\Gal(L/k)$ for each finite
Galois extension $L/k$ in $\kb$. We regard $B\Gamma=(BG_L)_L$ as a profinite space.
Let $\mathcal S_\pi$ be the category of finite spaces and
$\mathcal L(k)$ that of locally constant sheaves of finite
spaces on $(\Spec k)_{\et}$. Write $U$ for the geometric stalk,
also on pro-objects. We denote by $\widehat{\rm Et}(\bar\X)$
the profinite \'etale homotopy type, characterized by sections
of constant finite spaces on $\bar\X_{\et}$. For schemes the
fibre sequence over $B\Gamma$ is due in this generality to
Haine, Holzschuh and Wolf
\cite[Theorem~0.2 and Corollary~0.5]{hhw24fiber}.
For stacks we deduce the fibre sequence from~\eqref{eq:finite-mapping}
and identify the Galois action used to compute adelic sections.

\thm{\label{th:continuous-type}
There are natural equivalences
\eq{\label{eq:continuous-action}
 \mathcal L(k)\simeq\varinjlim_L\operatorname{Fun}(BG_L,\mathcal S_\pi),
 \qquad
 \operatorname{Pro}(\mathcal L(k))\simeq
       \operatorname{Pro}(\mathcal S_\pi)_{/B\Gamma}.
}
Under the second equivalence $P\X$ corresponds to the structural map
$\widehat{\rm Et}(\X)\to\widehat{\rm Et}(\Spec k)=B\Gamma$.
The functor $U$ of taking the fibre at the geometric point is conservative.
For $0\le n\le\infty$ we have
\eq{\label{eq:geometric-type}
             U(P_n\X)\simeq\tau_{\le n}\widehat{\rm Et}(\bar\X)
}
with the continuous Galois action induced by descent.
In particular $(P_n\X)(k)$ is the space of continuous homotopy
fixed points. The analogous assertion holds over $k_v$ by
restriction, and adelically with the restricted products
in Definition~\ref{def:joint-space} taken at each finite stage.
}
\pf{
For a finite space $T$ the constant sheaf with fibre $T$ has
sections over $\kb^H$, $H$ open in $\Gamma$, given by
\eqn{
      \varinjlim_{N\subset H}\operatorname{Map}(B(H/N),T)
}
where $N$ runs through the open normal subgroups of $\Gamma$.
More generally, to a finite $\Gamma$-set $D$ associate
$\varinjlim_N\operatorname{Map}(D_{h(\Gamma/N)},T)$, where
$N$ acts trivially on $D$. These spaces satisfy descent
for finite Galois covers by transitivity
of homotopy fixed points. For a fixed finite group taking
homotopy fixed points commutes with this filtered colimit,
by the bound on totalizations preceding Lemma~\ref{lem:test-tower}.
The map from the constant presheaf is an equivalence on the
geometric stalk, since restriction to $N$ factors through
evaluation at the vertex.

Apply the formula to $B\Aut(T)$, which is finite since $T$ is
finite. Thus every form of $T$ is given by an action of some
$G_L$, including the coherences. For two such forms, trivialize
both over $L$. Descent for their internal mapping space gives
the filtered colimit over $L'\supset L$ of the spaces of
$G_{L'}$-equivariant maps. Indeed on $G_{L'}$ one first takes
homotopy fixed points under $\Gal(L'/L)$ and then under $G_L$.
This proves the first equivalence.

A family $E\to BG_L$ with finite fibre has finite total space.
Send it to $B\Gamma\times_{BG_L}E$ over $B\Gamma$. Mapping
between two such objects amounts, after enlarging $L$ for both,
to taking
\eqn{
 \varinjlim_{L'\supset L}
 \operatorname{Map}_{/BG_{L'}}
       (BG_{L'}\times_{BG_L}E,BG_{L'}\times_{BG_L}E').
}
This follows by mapping into $E'$ over $BG_L$. The same
calculation for an inverse system of sources takes a further
filtered colimit. Taking the limit in the target proves full
faithfulness on pro-objects. Any arrow $A\to B\Gamma$ is the
limit over $B\Gamma$ of pullbacks of finite arrows $A_i\to BG_L$.
Indeed for fixed $L$ the factorizations of $A\to BG_L$ through
finite stages of $A$ are cofinal in the source stages by the
pro-mapping formula, also for finite diagrams of homotopies.
One then uses $\lim_L(B\Gamma\times_{BG_L}A)\simeq A$.
This proves essential surjectivity. A constant finite test
$T$ corresponds to $B\Gamma\times T$. Thus the total space
of the arrow corresponding to $P\X$ corepresents $T(\X)$
on finite spaces by~\eqref{eq:finite-mapping}. The arrow to
the terminal family is induced by $\X\to\Spec k$, which
gives the asserted description over $B\Gamma$.

To prove conservativity, let $V,Q\in\mathcal L(k)$ with $Q$ an
$r$-type and compute sections of $Z=Q^V$ on the \v Cech nerves
of $\Spec L\to\Spec k$. Taking the filtered colimit
over $L$, we obtain in degree $j$
\eqn{
 \varinjlim_L\prod_{G_L^j} Z(L)
   \simeq\varinjlim_L\prod_{G_L^j}\operatorname{Map}(UV,UQ).
}
For this equality first let the field in $Z(L)$ vary
independently, then take the diagonal. Totalization through
degree $r+1$ computes $\operatorname{Map}_k(V,Q)$. For a
pro-object $(V_i)$ we may take $\varinjlim_i$ in each degree.
Thus an equivalence on geometric fibres induces an equivalence
of the spaces of maps into every $Q$.

Finally for a finite space $T$ and $P\X=(Q_i)$ we have
\aln{
 \operatorname{Map}(U(P\X),T)
 &\simeq\varinjlim_i\varinjlim_L
                  \operatorname{Map}_L(Q_i|_L,T)\\
 &\simeq\varinjlim_L\operatorname{Map}_k(P\X,\operatorname{Res}_{L/k}T)
 \simeq\varinjlim_L T(\X_L)\simeq T(\bar\X).
}
Restriction of scalars preserves finite spaces. The last
equivalence follows by continuity on the terms of an \'etale
atlas as in Lemma~\ref{lem:test-tower}. These identifications
commute with the embeddings of the fields and with their
compositions. In particular the action on the right is the
one obtained by pulling back the sections along Galois
automorphisms. Restricting the calculation to finite $n$-types
gives~\eqref{eq:geometric-type} for $P_n$ since restriction
of scalars along $L/k$ preserves $n$-truncated objects.

For $Q$ represented at $L$ its sections over $k$ are
$\varinjlim_{L'\supset L}(UQ)^{hG_{L'}}$. For a pro-object
take the limit of these spaces. Over $k_v$ use the decomposition
group, and at good finite places use the quotient by inertia
for the integral sections, by henselian invariance. This gives
the assertions on sections, including the paths in
\eqref{eq:joint-space}.
}

\prop{\label{pr:hypercover-type}
Let $X$ be a smooth geometrically connected $k$-variety.
For $U_\bu\to X$ an \'etale hypercover by quasi-compact
schemes put $C_U=\pi_0(U_\bu\times_k\kb)$ degreewise.
For each $n<\infty$, the system $(\tau_{\le n}C_U)_U$
of \cite[Definition~9.16]{hs13homotopy}, after inverting
underlying weak equivalences, is isomorphic to the image of
$\tau_{\le n}PX$ in the pro-category of the homotopy category
of finite $n$-types over $k$.
}
\pf{
We recall the generic point argument of
\cite[Corollaries~9.21, 9.22 and Lemma~9.23]{hs13homotopy}.
The geometric generic fibre $W$ of the hypercover is a
contractible Kan complex, finite in each degree. Since
$\bar X$ is normal, $C_U=W/G$ for the absolute Galois group
$G$ of $\kb(X)$. Let $H$ be generated by the stabilizers of
the vertices. It is open and normal. The fundamental group
calculation of loc.\ cit.\ applied to $H$ gives
$\pi_1(W/H)=1$, and $G/H$ acts freely on $W/H$.
The rational chains of $W/H$ are the coinvariants of those
of $W$. Taking coinvariants on discrete rational $H$-modules
is exact by averaging over finite orbits. Thus $W/H$ has
finite integral homology in positive degrees. Its homotopy
groups in positive degrees are finite as well. Indeed,
inductively the lower Postnikov section has finite homology
in positive degrees, as does its loop space. Apply the
homology spectral sequence to the connected cover over $W/H$
with this loop space as fibre, and then Hurewicz.
Thus $\tau_{\le n}C_U$ is a finite $n$-type. More precisely
we may take
\eqn{
       C_{U,n}=\operatorname{cosk}_{n+1}
                          \operatorname{Ex}^{\infty} C_U .
}
By \cite[Lemma~9.14 and Definition~9.15]{hs13homotopy} this
model is strictly bounded. Indeed taking fixed points commutes
with both functors, so the fixed points of every open subgroup
are Kan and $n$-truncated. The open normal subgroup fixing the
$(n+1)$-skeleton of $C_U$ acts trivially on $C_{U,n}$, since
every iterated subdivision of a simplex of dimension at most
$n+1$ still has dimension at most $n+1$.

For a finite $n$-type $Q$ take a fibrant simplicial sheaf $A$
representing it on $(\Spec k)_{\et}$ for the local injective
model structure. For $f:X\to\Spec k$, the inverse image $f^*A$
satisfies the local lifting condition for horns. Indeed its
stalks are Kan complexes, and a filler at a geometric point
is defined on an \'etale neighbourhood since the simplicial
sets in a horn inclusion are finite. Maps of
simplicial sheaves $U_\bu\to f^*A$ are equivariant maps
$C_U\to UA$ by the description of sections of a pulled back
discrete Galois set on each \'etale chart. The same applies
to simplicial homotopies. Every simplicial sheaf on the
field is cofibrant in this model, so that
\eqn{
 \varinjlim_U [\tau_{\le n} C_U,Q]_{\mathcal L(k)}
       \simeq \pi_0 Q(X)
}
by \cite[Theorem~8.6(b)]{dhi04} with the one point simplicial
set. Here one may pass to sheaves by sheafification, and use
quasi-compact terms by refining at each matching object by a
finite covering family. This also applies to common refinements.
The assertion follows from~\eqref{eq:finite-mapping} by Yoneda.
}

\prop{\label{pr:joint-compact}
Inverse images of compact sets under $J_2(\X)\to\X(\Ak)$
are compact. For any tower $(Q_i)$ representing $P_2\X$
the natural map
\eq{\label{eq:matching-pairs}
 J_2(\X)\longrightarrow
 \X(\Ak)\times_{\lim_i\pi_0 Q_i(\Ak)}\lim_i\pi_0 Q_i(k)
}
is surjective.
}
\pf{
Let $K\subset\X(\Ak)$ be compact. Fix $a:\X\to Q$ as in
\eqref{eq:joint-stage}. Only finitely many classes $[s]$ occur
over $K$. Indeed $K\subset K_S(\X)$ for some finite $S$
over which the data spread out. For $\tau_{\le1}Q$ this
follows from Hermite--Minkowski, by choosing one global
object on each component which occurs and considering the
finite schemes of isomorphisms with it. They are unramified
outside a fixed finite set since the local objects are
integral there. Fix such a section $e$ and put
$M=e^*\pi_2Q$. If there is a global lift, the other lifts with
identification over $e$ differ from it by $H^2(k,M)$.
Enlarge $S$ for the chosen lift. Outside $S$ the local identifications over $e$ extend by
finiteness of the isomorphism schemes. Since
\eqn{
                  H^2(\cO_v,\mathfrak M)=0\qquad(v\notin S),
}
the differences are zero there. This gives finiteness
by local finiteness and \cite[I, Theorem~4.10(a)]{milneadt}.

For fixed $s$ we have a factorization
\eqn{
                 \X_s\longrightarrow\X_e\longrightarrow\X
}
where the first map is a gerbe banded by $M$ and the second
is finite \'etale. The action of $H^1(k,M)$
on the lifts factors through $\pi_1(Q(k),s)$ by the fibre
sequence at $e$. By the proof of Lemma~\ref{lem:closed-central}
each orbit above $K$ therefore has a representative in a
fixed $K_{S'}(\X_s)$. On these integral sets inverse images
of compact sets are compact. Indeed the local maps are closed
with finite fibres by the same proof, so this follows by
taking products and imposing the closed condition of lying
over $K$. Thus the inverse image of $K$ in $J_a(\X)$ is a
finite union of compact images. Apply Lemma~\ref{lem:joint-limit}
and take the inverse limit.

Over a pair on the right of~\eqref{eq:matching-pairs} we have
at each stage a nonempty compact space of choices in
$J_{a_i}(\X)$, since the summand for $[s_i]$ is closed and
equality of adelic components gives a path. Their inverse
limit is nonempty by compactness, again giving the assertion
by Lemma~\ref{lem:joint-limit}.
}

\rk{
For $X$ as in Proposition~\ref{pr:hypercover-type} the limits
of components in~\eqref{eq:matching-pairs} are the sets
$X_2(h\Ak)$ and $X_2(hk)$ of Harpaz and Schlank
\cite[Definitions~9.26, 9.33, 9.35, 9.37 and Theorem~9.44]{hs13homotopy}.
Indeed take the strictly bounded model $C_{U,2}$ above.
For the cofinal system of open normal subgroups $N$ acting
trivially on it their formula gives
\eqn{
 \pi_0(C_{U,2}^{h\Gamma})=
 \varinjlim_N\pi_0\bigl(C_{U,2}^{h(\Gamma/N)}\bigr).
}
This is the set of components of the space of sections in
Theorem~\ref{th:continuous-type}. The same argument applies
over the completions.
Outside finitely many places inertia acts trivially at this
stage and their unramified sections are the ones for the
residue field. Passage to the restricted product commutes
with taking components. Evaluation agrees by pullback of the
hypercover along the given points. Now apply
Proposition~\ref{pr:hypercover-type}, since these functors
on components factor through the homotopy category.

In general one cannot interchange $\pi_0$ and the limit
of global sections. Take $k=\Q$, $Q_i=B^2(\Z/3^i)$, $i\ge1$,
with reduction maps. Choose primes $p_i$ with
$v_3(p_i-1)=i$ by Dirichlet's theorem and a surjective
cyclotomic character $a_i$ modulo $p_i$ of order $3^i$.
If $a_i=b_i-\operatorname{red}(b_{i+1})$ for
$b_i\in H^1(\Q,\Z/3^i)$, restrict the first $i$ equations
to inertia at $p_i$ and reduce modulo $3$. The contribution
of $b_{i+1}$ is zero since the $3$-part of the local units
has order $3^i$. Thus $b_1$ is ramified at every $p_i$,
a contradiction. This gives a nonzero element of
$\lim^1_i H^1(\Q,\Z/3^i)$ in the kernel on components.
The same argument works for the restricted products. This
example concerns arbitrary towers of finite tests.
}

\subsection{Base change for geometric fibrations}
\label{sec:geometric-fib}

For a space $B$ write $\widehat B$ for its profinite completion
and $\mathcal L(B)=\operatorname{Fun}(B,\mathcal S_\pi)$.

\lemm{\label{lem:finite-pullback}
Let $p:A\to B$ be a map of spaces, $\pi_0 B$ finite.
Suppose that $\operatorname{Map}(A_b,R)$ is finite for each
homotopy fibre $A_b$ and each finite space $R$. Then for
any $C\to B$ we have
\eqn{
  \widehat{A\times^h_B C}\simeq
                  \widehat A\times^h_{\widehat B}\widehat C .
}
}
\pf{
Choose finite diagrams $A_i\to B_i\leftarrow C_i$ representing
the diagram of completions. One can first take all finite
tests of $B$, then all finite tests of $A,C$ over the given
test of $B$. Products with a further finite test show that
these systems still compute the three completions.

We have $\mathcal L(B)\simeq
\varinjlim_i(\mathcal S_\pi)_{/B_i}$. Indeed on each component
a family with fibre $F$ is classified by a map to $B\Aut(F)$,
which is finite. For full faithfulness take sections of the
internal mapping object of two families at a common stage.
Its total space is finite, so its sections over $B$ are the
filtered colimit of the sections over the refinements of
this stage. This follows by taking the fibre in the mapping
formula for $\widehat B$.

Put $E_i=B\times_{B_i}A_i$. In the ind-category of
$\mathcal L(B)$ we claim that
\eq{\label{eq:fibre-ind}
             \varinjlim_i R^{E_i}\simeq p_*R ,
}
where the exponential is relative to $B$ and $R$ denotes
the constant family. The right hand side belongs to
$\mathcal L(B)$ by hypothesis. For $K\in\mathcal L(B)$, descend
$R^K$ to a family $D_j\to B_j$. We obtain
\aln{
 \varinjlim_i\operatorname{Map}_{/B}(K,R^{E_i})
 &\simeq\varinjlim_i\operatorname{Map}_{/B}(E_i,R^K)\\
 &\simeq\varinjlim_{i\ge j}\operatorname{Map}_{/B_j}(A_i,D_j)
 \simeq\operatorname{Map}_{/B}(A,R^K)
 \simeq\operatorname{Map}_{/B}(K,p_*R).
}
In the second line the base varies as well. Indeed, for
fixed $i\ge j$ the sections over $E_i$ are
computed over $B_l\times_{B_i}A_i$, $l\ge i$, by applying
the preceding sections formula to the family of maps from
$E_i$ to $R^K$. Now take the diagonal in $(i,l)$. This proves
\eqref{eq:fibre-ind}. Pull it back to $C$ and map from the
terminal family in the ind-category. By the same calculation,
first refining $C$ and then taking the diagonal, we obtain
\eqn{
 \varinjlim_i\operatorname{Map}(C_i\times_{B_i}A_i,R)
 \simeq\Gamma(C,(p_*R)|_C)
 \simeq\operatorname{Map}(C\times_B A,R).
}
This proves the lemma.
}

We adapt the definition of a geometric fibration in
Holzschuh, Schmidt and Stix \cite[Definition~1.2]{hss26quasi}
to stacks. For schemes the assertion on $P$ below is given
by their Theorems~A and~B.

Let $p:\mathcal Y\to\X$ be a morphism of smooth separated
Deligne--Mumford stacks of finite type over $k$. We call $p$
a \emph{geometric fibration} if, \'etale locally on $\X$, it
is the restriction of a smooth proper morphism
$\mathcal Y'\to\X$ of such stacks to
\eqn{
                 \mathcal Y'\setminus\bigcup_{i=1}^s D_i .
}
Here $D_i$ are closed substacks of pure codimensions $c_i>0$,
and for $I\subseteq\{1,\ldots,s\}$ each nonempty
$\bigcap_{i\in I}D_i$ is smooth over $\X$ of codimension
$\sum_{i\in I}c_i$ in $\mathcal Y'$. We allow $s=0$.
Neither the proper morphism nor $p$ need be representable.

\thm{[cf.~Theorem~\ref{th:intro-two-evaluation}]\label{th:proper-homotopy}
Let $p:\mathcal Y\to\X$ be a geometric fibration, and let
$\mathcal W\to\X$ be any morphism. Write
$\mathcal Y_{\mathcal W}=\mathcal Y\times_\X\mathcal W$.
Then
\eq{\label{eq:proper-homotopy}
 P\mathcal Y_{\mathcal W}\simeq
 P\mathcal Y\times^h_{P\X}P\mathcal W,\qquad
 \mathcal J_\infty(\mathcal Y_{\mathcal W})\simeq
 \mathcal J_\infty(\mathcal Y)\times^h_{\mathcal J_\infty(\X)}
                                \mathcal J_\infty(\mathcal W).
}
In particular $p$ need not be representable. For $n<\infty$
and $P_n=\tau_{\le n}P$ we have
\eq{\label{eq:one-higher}
 P_n\mathcal Y_{\mathcal W}\simeq
 \tau_{\le n}(P_{n+1}\mathcal Y\times^h_{P_{n+1}\X}
                                           P_{n+1}\mathcal W).
}
}
\pf{
By Theorem~\ref{th:continuous-type} it suffices for the
first assertion to work over $\kb$. Choose $\kb\hra\C$.
By \cite[Corollary~5.14]{carchedietale} the type to be
completed is the homotopy type of the associated analytic
stack. Here extension from $\kb$ to $\C$ does not change
finite tests. On smooth scheme charts this follows for
finite covers by \cite[Expos\'e~XIII, Proposition~4.6]{sga1}
with $Y=\Spec\C$ and a smooth compactification with normal
crossings boundary by resolution in characteristic zero,
for finite local coefficients by \cite[0F0B]{sp}, and then
by successive Postnikov lifting. Use descent on an \'etale
scheme atlas for the stack.

Before completion, take a scheme chart of $\X$ on which the
compactification exists. Over this chart the differentiable
stack associated to $\mathcal Y'$ is locally a product,
simultaneously with the $D_i$.
Indeed in the argument preceding Proposition~\ref{pr:central}
choose lifts of the coordinate vector fields tangent to all
the $D_i$. On an orbifold chart at a point, relative local
equations of the $D_i$ through that point have independent
relative differentials by the hypothesis on the intersections.
Complete the equations to relative coordinates, lift keeping
these coordinates fixed and average over the finite chart
group. Both the projection and tangency are preserved by
averaging. Glue by a smooth partition of unity and multiply
by a cutoff from the base, as in that argument. The resulting
fields have compact support on the proper family. Their
flows preserve each $D_i$ by uniqueness, so the product
description restricts to $\mathcal Y$.
Hence on a sufficiently small open of the chart we obtain
the required homotopy pullback by taking products of nerves.
It remains to descend first along the open covering and then
along the \'etale atlas. The analytic atlases admit local
sections, so the realizations of their nerves compute the
homotopy types. For a diagram of spaces
$B_i$ with colimit $B$, spaces over $B$ are the same as
compatible spaces over the $B_i$ with Cartesian transition
squares, since
\eqn{
 \operatorname{Fun}(B,\mathcal S)
       \simeq\lim_i\operatorname{Fun}(B_i,\mathcal S)
}
for the category $\mathcal S$ of spaces. The total space is
the colimit of the total spaces. Apply this to the atlas
nerve and its pullback to $\mathcal W$. The local products
identify the homotopy fibres with the geometric analytic
fibres and the transition maps on fibres with equivalences.

For each such fibre the mapping space to a finite $r$-type
is finite. Indeed take a quasi-compact separated \'etale
scheme atlas. The terms of its nerve have the homotopy type
of finite CW complexes, and only degrees $\le r+1$ enter
the totalization. The same argument shows that mapping out
of the homotopy type of any of our analytic stacks commutes
with filtered colimits of uniformly truncated spaces.
Lemma~\ref{lem:finite-pullback} now applies.
The formula for $\mathcal J_\infty$ follows by taking the
limits in~\eqref{eq:joint-space}. Finally the $n$-type of
a homotopy pullback of spaces is unchanged if the three
terms are first truncated at $n+1$, by the homotopy exact
sequence. Apply this at the finite stages.
}

\subsubsection{Evaluation on the second homotopy group}
\label{sec:two-evaluation}

For $n=2$ we shall replace $n+1$ by $n$ in~\eqref{eq:one-higher}.
It suffices to show that the boundary from the third homotopy
group of the base to the second homotopy group of the fibre
vanishes. We first consider a family of self-maps of the fibre
parametrized by a sphere.

Let $F$ be a connected smooth separated Deligne--Mumford stack
of finite type over $\C$, $Z$ the homotopy type of its analytic stack and
$\widehat Z$ its profinite completion. Write $S=S^2$ with a
base point and a generator $u\in H^2(S,\Z)$. Consider a map
of profinite spaces
\eq{\label{eq:two-action}
            a:\widehat S\times\widehat Z\longrightarrow\widehat Z,
                  \qquad a|_{\{*\}\times\widehat Z}\simeq 1 .
}
For $z\in Z$ write $a_z$ for its restriction at $z$.
We do not assume that $a$ comes from a map of spaces before
completion.

\lemm{\label{lem:two-derivation}
For $R=\Z/m$, write $a^*y=1\times y+u\times D_a y$.
Then $D_a$ is a derivation of degree $-2$ and commutes
with changes of coefficients, Bocksteins and, for prime
coefficients, the Steenrod operations. If $e$ is the
exponent of $H^3(Z,\Z)_{\rm tors}$, then
\eqn{
                e\,a_z^*H^2(Z,\Z/m)=0
                \qquad(m\ge1).
}
}
\pf{
The product on the left in~\eqref{eq:two-action} is
$\widehat{S\times Z}$ by Lemma~\ref{lem:finite-pullback}.
Pullback on cohomology with finite coefficients is thus
defined by finite Eilenberg--Mac Lane spaces. The formula
for $D_a$ follows from K\"unneth and the given restriction.
The Leibniz rule follows from $u^2=0$. For the operations
apply naturality and the Cartan formula, since all positive
operations vanish on $u$. Equivalently, for prime
coefficients the operations on the cohomology of the
$E_\infty$-algebra of cochains are computed on the finite
stages. Indeed the filtered colimit of the cochains on the
stages of $\widehat Z$ maps to the cochains on $Z$ by an
equivalence, as is seen on cohomology in each degree.
The same applies to $S\times Z$.

The integral cohomology of $Z$ is finitely generated in
each degree by the spectral sequence of an atlas as in
Theorem~\ref{th:proper-homotopy}. Its rational cohomology
is bounded. Indeed the map to the coarse space induces
an isomorphism with rational coefficients by the local
finite quotient description and averaging. The coarse
space has finite cohomological dimension. For a prime
$\ell$ take the inverse limit degreewise for $m=\ell^s$ and invert
$\ell$. The coefficient sequence and finite generation
identify the resulting ring with
$H^*(Z,\Z)\otimes\Q_\ell$. If $h$ of degree two is nonzero
in this ring and $j$ is least with $h^j=0$, then
\eqn{
                    0=j h^{j-1}D_a h,\qquad D_a h\in\Q_\ell .
}
Thus $D_a h=0$. Since $H^0(Z,\Z_\ell)$ is torsion free,
$D_a$ kills reductions of integral classes of degree two.
Now $eH^2(Z,\Z/m)$ consists of such reductions.
}

For the remaining torsion we use complex $K$-theory with
finite coefficients. We recall the twist
by line bundles, cf.~\cite[Definition~2.12, Example~2.13
and the proof of Proposition~2.19]{aw14twisted}. Write $L=BU(1)=B^2\Z$,
with group law given by tensor product. Let $KU/q$ be
the cofibre of multiplication by $q$ on the periodic
complex $K$-theory spectrum $KU$, taken in $KU$-modules.
Put
\eqn{
                U_j=\tau_{\le j}\Omega^\infty(KU/q).
}
Tensoring by lines gives $L\to GL_1(KU)$ and hence
an action on $U_j$ by additive equivalences. In particular
this construction does not require a ring structure on
$KU/q$. By Bott periodicity, $\pi_i U_j$ is $\Z/q$ for
even $0\le i\le j$ and zero otherwise, and we have an
$L$-equivariant equivalence
\eq{\label{eq:two-bott}
                \Omega^2 U_j\simeq U_{j-2}\qquad (j\ge2).
}
Indeed multiplication by the Bott element is $KU$-linear.
We take this element to be the reduced class of the line
of degree one on $S$.

For $n\ge1$ consider the homotopy quotient
\eq{\label{eq:two-ku}
 C_j=(B^2\Z\times U_j)/\!/L\longrightarrow
                   B^2\Z/\!/L\simeq B^2(\Z/n),
 \qquad
 \lambda(w,E)=(w+n\lambda,\lambda\otimes E).
}
The map $B^2\Z/\!/L\to BL=B^3\Z$ classifies the integral
Bockstein for $\Z/n$, up to the choice of sign. In fact
its fibre sequence is that of multiplication by $n$ on
$B^2\Z$. Thus $C_j$ is the pullback of $U_j/\!/L$ along
this Bockstein. The base and fibre of~\eqref{eq:two-ku}
are finite spaces, hence so is $C_j$.

\thm{[Evaluation on the second homotopy group, cf.~Theorem~\ref{th:intro-two-evaluation}]\label{th:two-evaluation}
For every $a$ as in~\eqref{eq:two-action} and $z\in Z$ the
class of $a_z$ in $\pi_2\widehat Z$ is zero.
}
\pf{
First we show that
\eq{\label{eq:two-character}
                a_z^*x=0\qquad(x\in H^2(Z,\Z/n)).
}
We may take $n=\ell^b$ for a prime $\ell$. Regard $x$ as
a map to $B^2(\Z/n)$. For each $q$ and $j$ put
\eqn{
 R_j=\im\bigl(\pi_0\Gamma(Z,x^*C_j)
             \xrightarrow{\ \mathrm{rank}\ }\Z/q\bigr).
}
By fibrewise addition this is a subgroup, and $R_{j+1}\subseteq R_j$.

There is an integer $N>0$, independent of $q,j$, whose
reduction belongs to all $R_j$. Indeed by comparison $x$
defines a $\mu_n$-gerbe on $F$, after fixing a primitive
$n$th root of unity. Its analytification is an orbispace
with bounded orders of stabilizers. Its coarse space is
second countable, locally compact and Hausdorff, and locally
a quotient of a ball by a finite linear group. Such quotients
have covering dimension at most $2\dim F$ by triangulation.
By the countable closed sum theorem for metrizable spaces
the same bound holds globally, using a countable cover by
compact neighbourhoods in these charts. Thus every open
cover admits a locally finite refinement with finite-dimensional
nerve. By \cite[Theorem~1.1]{pardon22orbispaces} we obtain
a complex vector bundle whose fibres are positive
multiples of the regular representations. Take its summand
of weight one for the central $\mu_n$ and let $N$ be its
rank. The projective frame bundle descends to the analytic
stack of $F$. On $Z$ the class of its gerbe of unitary lifts
is the image of $x$ under the integral Bockstein. Indeed on
a trivialization the scalar cocycle is the given $\mu_n$-cocycle
included in $U(1)$. We may take the dual bundle for the
opposite sign convention. Equivalently the central extension
by $U(1)$ gives
\eqn{
        BU(N)/\!/L\simeq BPU(N)\longrightarrow BL .
}
The map $BU(N)\to\Omega^\infty KU$ taking the class of a
bundle is equivariant for tensoring with lines. Indeed
tensoring distributes over direct sums, so the action and
the map to the group completion are compatible, including
the coherences. Passing to the homotopy quotients and
reducing modulo $q$ gives the
required section after truncation.

Let $e$ be as in Lemma~\ref{lem:two-derivation} and take
\eqn{
             q=\ell^m,\qquad m>b+v_\ell(e)+v_\ell(N).
}
Choose $j\ge4$ with $R_j=R_{j-2}$ by stabilization, and a
section of rank $r=\ell^v$ generating $R_j$, so $v\le v_\ell(N)$.
Write $f:Z\to C_{j,r}$ for the resulting map to the rank
$r$ component. The homotopy sequence of the quotient gives
\eqn{
 \pi_1 C_{j,r}=1,\qquad
 \pi_2 C_{j,r}=(\Z\oplus\Z/q)/\langle(n,r)\rangle .
}
Indeed the orbit map of $L$ at rank $r$ acts on $\pi_2$
by $(n,r)$, since the class of a line minus one on $S$
is its degree times the Bott element. In particular
\eqn{
                  (d,c)\longmapsto rd-nc\bmod q
}
defines a class $\psi\in H^2(C_{j,r},\Z/q)$ by Hurewicz.

Since $C_{j,r}$ is finite, the composite of $a$ with the
map induced by $f$ gives a map $S\times Z\to C_{j,r}$.
Its projection represents $1\times x+d u\times1$, where
$d\in\Z$ lifts $a_z^*x$ in $\Z/n$. Translate the first
coordinate $w$ in~\eqref{eq:two-ku} by the negative of
the class $du$ on $S$. This commutes with the $L$-action.
The resulting map projects to $\operatorname{pr}_Z^*x$
up to homotopy. Choose this homotopy, and regard the map
as a family of sections of $x^*C_j$ parametrized by $S$.
Subtract the section at the base point of $S$. We obtain
a section of the associated family with fibre $\Omega^2 U_j$,
hence by~\eqref{eq:two-bott} a section of $x^*C_{j-2}$.
Let $c$ be its rank. Then
\eqn{
                    c\in R_{j-2}=r(\Z/q).
}
On $S\times\{z\}$ the original map represents $(d,c)$ in
the above presentation of $\pi_2 C_{j,r}$. Indeed the
translation subtracts $(d,0)$, and the based family in the
fibre represents $c$ by Bott periodicity. The choice of
homotopy over this sphere has no effect since
$H^1(S,\Z/n)=0$.

Applying Lemma~\ref{lem:two-derivation} to $f^*\psi$ gives
\eqn{
                 e(rd-nc)=0\quad\text{in }\Z/q.
}
Writing $c=rt$, we obtain
$\ell^{m-v_\ell(e)-v}\mid d-nt$. Thus $n\mid d$, proving
\eqref{eq:two-character}.

Finally let $Z\to Q$ be a test with $Q$ a connected finite
$2$-type. Pull back its universal cover to $Z$ and take
a connected component $Z'$ through a lift of $z$. This is
the homotopy type of a finite \'etale cover of $F$ by
comparison. The map $a$ lifts on $\widehat S\times\widehat Z'$
with the identity on the base slice, since restriction
along this slice is an equivalence on finite covers.
Here the profinite completion of the pulled back cover is
the pullback of the finite cover by Lemma~\ref{lem:finite-pullback}.

The lift to the universal cover of $Q$ is tested by classes
of degree two with finite abelian coefficients. Applying
\eqref{eq:two-character} on $Z'$ shows that $a_z$ maps to
zero in $\pi_2 Q$. These tests detect $\pi_2\widehat Z$.
}

\cor{\label{cor:two-gottlieb}
Theorem~\ref{th:two-evaluation} holds also for every connected
finite CW complex $Z$. If $\pi_1 Z$ is finite, its second
Gottlieb group is zero, i.e.,
\eqn{
 \ev_{z*}:\pi_2(\operatorname{Map}(Z,Z),1)\longrightarrow\pi_2(Z,z)
                   \quad\text{is zero}.
}
}
\pf{
For the definition see \cite[\S1]{gottlieb69evaluation}.
For the ordinary evaluation subgroup see
\cite[p.~49, after Corollary~13.3]{gottlieb72}, where
Gottlieb applies Weingram's theorem \cite{weingram71}.
We deduce the assertion here from the profinite one.
In the proof of Theorem~\ref{th:two-evaluation} the existence
of a $PU(N)$-bundle representing the integral Bockstein of $x$
follows for finite CW complexes from Serre's theorem
\cite[p.~1116]{aw14twisted}. This applies also to every finite
cover, so the rest of the proof carries over.

If $\pi_1 Z$ is finite, lift a family $S\times Z\to Z$
restricting to the identity to the universal cover $\widetilde Z$,
with the identity on the base slice. Complete this family
and apply~\eqref{eq:two-character} on $\widetilde Z$.
Indeed $\pi_2 Z=H_2(\widetilde Z,\Z)$ is finitely generated
by Hurewicz and finiteness of the cover, hence detected by
$H^2(\widetilde Z,\Z/n)$ for all $n$.
}

The finiteness hypothesis on the complex is essential.
Indeed on $B^2(\Z/n)$ addition realizes every element of
$\Z/n$ by evaluation.

\thm{[Base change for the second type, cf.~Theorem~\ref{th:intro-two-evaluation}]\label{th:proper-two}
Let $p:\mathcal Y\to\X$ be a geometric fibration as in
Section~\ref{sec:geometric-fib}.
For every morphism $\mathcal W\to\X$ of such stacks we have
\aln{
 P_2(\mathcal Y\times_\X\mathcal W)
    &\simeq P_2\mathcal Y\times^h_{P_2\X}P_2\mathcal W,\\
 \mathcal J_2(\mathcal Y\times_\X\mathcal W)
    &\simeq\mathcal J_2(\mathcal Y)
               \times^h_{\mathcal J_2(\X)}\mathcal J_2(\mathcal W).
}
No finiteness assumption on the geometric fundamental groups
is needed. In particular, for a geometric fibre $F$ at $\bar x$
and $\bar y\in F$ we have
\eq{\label{eq:proper-boundary}
 0\longrightarrow\pi_2\widehat{\rm Et}(F,\bar y)
       \longrightarrow\pi_2\widehat{\rm Et}(\ol{\mathcal Y},\bar y)
       \longrightarrow\pi_2\widehat{\rm Et}(\bar\X,\bar x).
}
}
\pf{
We work geometrically by Theorem~\ref{th:continuous-type}.
Write $Y,X,W$ for the geometric profinite types. By
Theorem~\ref{th:proper-homotopy} the profinite homotopy fibre
$Z_\infty$ of $Y\to X$ at $\bar x$ is the completion of the
analytic type of $F$. We claim that the boundary
\eqn{
               \partial:\pi_3(X,\bar x)\longrightarrow
                                      \pi_2(Z_\infty,\bar y)
}
vanishes. In fact it is induced by the orbit map of the
loop action $\Omega_{\bar x}X\times Z_\infty\to Z_\infty$ at $\bar y$.
This is the usual description of the boundary by concatenation
of paths in the homotopy fibre, applied at the finite stages.
A class of $\pi_3(X,\bar x)$ is represented by a pointed
map $\widehat S\to\Omega_{\bar x}X$. Indeed we may use
countable towers as in Lemma~\ref{lem:test-tower}, and
compatible components of the pointed mapping spaces lift to
a point of the limit. The resulting action on the component
of $\bar y$ is as in~\eqref{eq:two-action}. Apply
Theorem~\ref{th:two-evaluation} to this component. This
also proves~\eqref{eq:proper-boundary} by exactness.

We pass to the second truncation. On each component of $X$
represent the diagram by a tower $Y_i\to X_i\leftarrow W_i$
of finite spaces with $X_i$
connected. Put
\aln{
 A_i&=\tau_{\le2}(Y_i\times^h_{X_i}W_i),\\
 B_i&=\tau_{\le2}Y_i\times^h_{\tau_{\le2}X_i}\tau_{\le2}W_i .
}
By the homotopy exact sequence $A_i\to B_i$ induces
isomorphisms on $\pi_0,\pi_1$ and an epimorphism on $\pi_2$.
Its kernel on $\pi_2$ is the image of $\pi_3 X_i$, with
base points understood. In particular this kernel is a
quotient of the image of the boundary for $Y_i\to X_i$,
by fixing the point on $W_i$.

Fix $i$. We show that after refinement the kernels map to
zero at level $i$ simultaneously at all base points. Write
$x_i$ for the image of $\bar x$ and put
$Z_i=\operatorname{fib}_{x_i}(Y_i\to X_i)$. Choose compatible
points representing the finitely many components of $Z_\infty$.
Since $\partial=0$, by compactness of the finite groups in
the tower we may take $j\ge i$ such that at each of these points
\eqn{
 \pi_3(X_j,x_j)\xrightarrow{\partial_j}\pi_2 Z_j
                  \longrightarrow\pi_2 Z_i
 \quad\text{is zero}.
}
Applying the same argument to the finite sets of components,
we may further refine so that every component of the fibre
maps into one of the chosen components at $j$. Transport first
to the chosen point on the connected base and then within
the fibre at $j$. The assertion follows by naturality of the
boundary.

For a finite $2$-type $R$, pullback from $B_i$ to $A_i$
on maps to $R$ is an equivalence onto the components
annihilating these kernels. Indeed the fibres are of the
form $B^2K$ for the indicated kernels $K$. The constant
maps $R\to\operatorname{Map}(B^2K,R)$ give an equivalence
onto the components trivial on $\pi_2$, as follows by
pointed mapping into the universal covers of the components
of $R$. Take sections over $B_i$. By uniform vanishing
the comparison is an equivalence on passing to the filtered
colimit. This proves the assertion for $P_2$. The second
formula follows from~\eqref{eq:joint-space}, since the
groupoids of adelic objects preserve the given fibre product
by spreading out and taking the filtered colimit of products.
}

For schemes see \cite[Corollary~2.31]{hhw24basechange} in
the proper case and \cite[Theorem~7.7]{hss26quasi} for
geometric fibrations.

\lemm{\label{lem:two-stalk}
Let $p:\mathcal Y\to\X$ be as in Theorem~\ref{th:proper-two}.
For any finite $n$-type $R$ over $k$, $p_*R$ is locally
constant with finite stalks on the small \'etale site and
its formation commutes with base change among our stacks.
}
\pf{
We check the stalk formula on a scheme chart $S$ of $\X$.
We may pass to $\kb$. Indeed pointed \'etale neighbourhoods
over $\kb$ descend to finite extensions of $k$, and sections
with values in a finite $n$-type commute with this passage
to the limit as in Lemma~\ref{lem:test-tower}. We now take
$S$ connected over $\kb$ and $R$ constant.

Fix $\kb\hra\C$. By the local products in the proof of
Theorem~\ref{th:proper-homotopy}, the analytic direct image
of $R$ is a local system with fibre $L=R(F)$, where $F$
is a geometric fibre. Indeed on small contractible opens we
take maps from the analytic fibre to $R$. Since $L$ is a
finite $n$-type, comparison for $B\Aut(L)$ gives a locally
constant \'etale sheaf $A$ on $S$ inducing this local system.

For every quasi-compact separated \'etale scheme $T\to S$
we have, functorially in $T$,
\eqn{
 \Gamma(T,A)\simeq\Gamma(T^{\rm an},A^{\rm an})
 \simeq\Gamma(\mathcal Y_T^{\rm an},R)
 \simeq\Gamma(\mathcal Y_T,R).
}
Here analytification includes extension to $\C$. For the
first equivalence take the fibre of the comparison for
the universal $L$-family over $B\Aut(L)$ at the classifying
map. Both spaces in this family are finite. For the last
use comparison on the atlas nerve. Thus $A\simeq p_*R$.
Restriction to a complex point identifies the stalk map
with evaluation of the analytic local system on the fibre.
This tests every geometric stalk, since the algebraic
closure of each residue field embeds in $\C$ over $\kb$
and finite tests are invariant under algebraically closed
extensions. Apply the stalk formula on both bases.

At a closed point of a scheme chart over $k$ lift the identity
of $L$ to a section with values in $\operatorname{Map}(L,R)$
on the inverse image of an \'etale neighbourhood, by the
stalk formula. We may take the neighbourhood geometrically
connected over a finite extension splitting $R$. By adjunction
we obtain $\underline L\to p_*R$. It is an equivalence
over $\kb$ by local constancy there, hence on the neighbourhood
by the stalk formula. Such neighbourhoods cover the chart.
}

\cor{\label{cor:two-extension}
Let $p:\mathcal Y\to\X$ be a geometric fibration with $\bar\X$
connected, $F$ the fibre at $\bar x\in\X(\kb)$ and $R$ a
finite $2$-type over $\kb$. There are a finite gerbe
$\mathcal D$ over a connected finite \'etale cover of $\bar\X$
and a lift of $\bar x$ to $\mathcal D$ such that restriction
\eq{\label{eq:two-extension}
                R(\mathcal Y_{\mathcal D})\longrightarrow R(F)
}
admits a section in spaces. More precisely, $p_{\mathcal D*}R$
is constant with fibre $R(F)$. One may use the same
$\mathcal D$ for finitely many $R$.

In particular, given a finite abelian group $M$, we may
choose $\mathcal D$ such that $H^2(\mathcal Y_{\mathcal D},M)
\to H^2(F,M)$ is surjective. For $p_{\mathcal D}$ the
differentials $d_2^{0,2}$ and $d_3^{0,2}$ of the Leray
spectral sequence with coefficients in $M$ are then zero.
}
\pf{
First let $T$ be a finite $2$-type and $t\in T(F)$.
Represent $U(P_2\mathcal Y)\to U(P_2\X)$ by a tower
$A_i\to Q_i$ of finite $2$-types. Write $q_i$ for the
image of $\bar x$. By Theorem~\ref{th:proper-two} over
$\kb$ we have
\eqn{
 \tau_{\le2}\widehat{\rm Et}(F)
             \simeq\lim_i(A_i\times^h_{Q_i}\{q_i\}).
}
Thus $t$ factors up to homotopy through one of the terms
on the right. Put $\mathcal D'=\bar\X\times^h_{Q_i}\{q_i\}$.
The natural map
\eqn{
 \mathcal Y_{\mathcal D'}\longrightarrow A_i\times^h_{Q_i}\{q_i\}
}
gives an extension of $t$. Take the component of $\mathcal D'$
through the lift given by the constant path. By the description
following~\eqref{eq:joint-stage} this component is a finite
gerbe over a connected finite \'etale cover of $\bar\X$.

Now $R(F)$ is a finite $2$-type by the atlas argument in
Theorem~\ref{th:proper-homotopy}. Take
$T=\operatorname{Map}(R(F),R)$, again a finite $2$-type
since a finite space has a model finite in each degree.
By adjunction
\eqn{
            T(F)\simeq\operatorname{Map}(R(F),R(F)).
}
Apply the preceding argument to the identity. Its extension
gives the required section. For finitely many tests take
the product of the corresponding $T$ and the tuple of
identities.

By adjunction the extension of the identity gives a map
\eqn{
              \underline{R(F)}\longrightarrow p_{\mathcal D*}R
}
from the constant sheaf. It is an equivalence at the
chosen point by Lemma~\ref{lem:two-stalk}. It is an
equivalence everywhere. Indeed, after embedding $\kb$ in
$\C$, the maps on the fibres are identified up to homotopy
on each analytic local product in the proof of
Theorem~\ref{th:proper-homotopy}, by restriction of the same
section with values in $\operatorname{Map}(R(F),R)$.
Use comparison for finite spaces and connectedness of
$\mathcal D$. This checks every geometric stalk, since on
a chart the algebraic closure of the residue field of any
point embeds in $\C$ over $\kb$.

For $R=B^2M$ we obtain in particular the constancy of
$R^2p_{\mathcal D*}M$ by taking components. Its global
sections inject into the stalk at the chosen point.
Surjectivity onto that stalk implies surjectivity of
the edge map.
}

\eg{\label{eg:two-gerbe}
A finite \'etale cover alone does not suffice in
Corollary~\ref{cor:two-extension}, even for a family of
projective spaces over an algebraic space. Let $n\ge2$,
$m=n^2$ and embed $G=\PGL_n$ in $\GL_m$ by conjugation
on the space of matrices. Let $U$ be the open of injections
$k^m\to k^{m+2}$ and $H\subset G$ the stabilizer of a line
in $k^n$. Consider
\eqn{
           p:\mathcal Y=[U/H]\longrightarrow\X=[U/G].
}
The actions are free and proper, since $U$ is a $\GL_m$-torsor
over the Grassmannian and both subgroups are closed. Thus
$\X$ and $\mathcal Y$ are smooth separated algebraic spaces.
The morphism $p$ is smooth proper with geometric fibre
$F=\PP^{n-1}_{\kb}$.

Take analytic homotopy groups after embedding $\kb$ in $\C$.
The complement of $U$ has codimension three. By general
position with respect to the rank strata, $U(\C)$ is
$4$-connected. Indeed a disk of dimension at most five
bounding a sphere in $U(\C)$ can be moved off all these
strata relative to its boundary. The torsor sequences give
\eqn{
 \pi_1\mathcal Y=\pi_1\X=1,\qquad
 \pi_2\mathcal Y=\pi_1 H=\Z,\qquad
 \pi_2\X=\pi_1 G=\Z/n .
}
Here a Levi subgroup of $H$ consists of the classes of
$\operatorname{diag}(1,A)$ with $A\in\GL_{n-1}$. On fundamental
groups its inclusion in $G$ gives reduction modulo $n$ by
the determinant, since scalars have determinant the $n$th
power. Thus $\pi_2 F\to\pi_2\mathcal Y$ is multiplication
by $n$ up to sign. By comparison and Hurewicz,
\eqn{
      H^2(\ol{\mathcal Y},\mu_n)\longrightarrow H^2(F,\mu_n)
                       \quad\text{is zero}.
}
Since $H^1(F,\mu_n)=0$ and $\bar\X$ is simply connected,
$d_3^{0,2}$ for $\bar p$ is injective on $\Z/n$.
Every connected finite \'etale cover of $\bar\X$ is trivial.

More precisely, let $\mathcal D\to\bar\X$ be a finite gerbe
with geometric group $A$. Write $d$ for the order of the
image of the boundary $\pi_2\X\to A$ for this gerbe.
Since $\pi_2(BA)=0$, the exact sequence for the pullback
gerbe over $\ol{\mathcal Y}$ identifies
\eqn{
 \pi_2(\mathcal Y_{\mathcal D})
   =\ker\bigl(\Z\longrightarrow\Z/n\longrightarrow A\bigr)
   =d\Z\subseteq\pi_2\mathcal Y .
}
The image of $\pi_2 F$ is still $n\Z$. Hence evaluation on
a generator of $\pi_2 F$ of any class in
$H^2(\mathcal Y_{\mathcal D},\mu_n)$ belongs to
$(n/d)(\Z/n)$, after choosing a primitive root of unity.
If the hyperplane class extends modulo $n$, then $d=n$.
In particular $n$ divides $|A|$. This bound is attained by
the $\mu_n$-gerbe $[\bar U/\SL_n]\to\bar\X$. The standard
representation makes the pulled-back family the projective
bundle of a vector bundle and gives the required class.
}

\lemm{\label{lem:descend-3}
Let $R$ be a finite $3$-type over $k$. The map
\eqn{
             \operatorname{Map}_k(P_2\X,R)\longrightarrow R(\X)
}
is an equivalence onto a union of components. A section belongs
to this union if its pullback does so on a finite gerbe over a
surjective finite \'etale cover of $\X$.
}
\pf{
Given two maps on the left, represent them on a common
finite stage $Q$. Their paths over $Q$ form a finite $2$-type
over $k$, since the fibres are $2$-truncated. Apply
\eqref{eq:finite-mapping} to this object and to $Q$, and
take the fibre over the given map to $Q$. This proves the
assertion on paths.

Let $\mathcal D\to\X$ be as in the statement and $\mathcal D_\bu$
its nerve. Write $\mathcal D=\X\times_Q E$ as in
Lemma~\ref{lem:joint-base-change}, using the universal family
with nonempty fibre, so that $E\to Q$ is surjective on
geometric components. Then
\eqn{
  \operatorname{Map}_k(P_2\X,R)
      \simeq\lim_{[j]\in\bDel}\operatorname{Map}_k(P_2\mathcal D_j,R).
}
Indeed the lemma identifies the terms with those of the
\Cech\ diagram using $E\to Q$ over $P_2\X$. Apply descent
at each finite stage over $Q$ and commute the filtered
colimit with totalization through degree four. Descent also
holds for $R(\X)$ since $\mathcal D\to\X$ has \'etale local
sections. If a section factors on $\mathcal D$, it factors
in every degree. The first assertion gives the compatibility
of the lifts, proving the lemma.
}

We next consider direct images. For a presentation $(Q_i)$
of $P_2\X$ put
\eq{\label{eq:two-families}
 \mathcal L_2(P_2\X)=
 \varinjlim_i\bigl(\mathcal L(k)_{\le2}\bigr)_{/Q_i},
}
where $\mathcal L(k)_{\le2}$ consists of finite $2$-types
over $k$ and the transition functors are pullbacks. We
identify this category with a full subcategory of sheaves
of spaces on $\X_{\et}$ by pullback along $\X\to Q_i$.
Indeed for two families over $Q_i$ the relative mapping
object has total space a finite $2$-type. Apply
\eqref{eq:finite-mapping} to it and to $Q_i$ and take the
fibre at the given map to $Q_i$. We obtain the filtered
colimit formula for the space of maps. In particular the
subcategory is independent of the presentation. It is
closed under finite limits, since terminal objects and
pullbacks can be taken at a common stage.

\thm{[Direct images of families of finite two-types, cf.~Theorem~\ref{th:intro-two-evaluation}]\label{th:two-direct}
Let $p:\mathcal Y\to\X$ be as in Theorem~\ref{th:proper-two}.
Inverse and direct image on the small \'etale sites induce
an adjunction
\eqn{
 p^*:\mathcal L_2(P_2\X)\ \rightleftarrows\
             \mathcal L_2(P_2\mathcal Y):p_* .
}
For every Cartesian square as in that theorem we have
\eqn{
 \xymatrix{
 \mathcal Y_{\mathcal W}\ar[r]^{g'}\ar[d]_{p'}&
                    \mathcal Y\ar[d]^p\\
 \mathcal W\ar[r]^g&\X
 }
 \qquad
        g^*p_* A\xra{\sim}p'_*g'^* A
           \qquad(A\in\mathcal L_2(P_2\mathcal Y)).
}
}
\pf{
It suffices to treat the direct image of a finite $2$-type
$R$ over $k$. Indeed a family $E\to Q$ pulled back along
$a:\mathcal Y\to Q$ gives $A=*\times^h_Q E$ on $\mathcal Y_{\et}$,
where the section of $Q$ is $a$. Thus
\eqn{
                 p_* A\simeq *\times^h_{p_*Q}p_*E .
}
Once $p_*R$ belongs to $\mathcal L_2(P_2\X)$, the formula
and Lemma~\ref{lem:two-stalk} give both assertions.

Work first over $\kb$ on one connected component of
$\bar\X$. Use $F,\mathcal D$ of Corollary~\ref{cor:two-extension}
for the geometric fibre of $R$, still denoted by $R$.
This gives
$p_{\mathcal D*}R\simeq\underline{R(F)}$.

After a finite extension of $k$ splitting $R$ we may
descend $\mathcal D$ together with the extended section,
enlarging the extension by continuity as in
Lemma~\ref{lem:test-tower}. The resulting map is still an
equivalence, as can be checked on geometric stalks. Do this
for all geometric components over a common finite extension
$k'/k$. The union of the resulting covers of $\X_{k'}$ is
finite \'etale and surjective over $\X$. On the gerbe over
this cover $p_*R$ is constant on each component by
Lemma~\ref{lem:two-stalk}.

Thus $p_*R$ is locally constant and is classified by a map
from $\X$ to the disjoint union of the $B\Aut(L)$ for its
distinct geometric fibre types $L$. This is a finite $3$-type.
On the gerbe the map factors through the finite set of
geometric components. By Lemma~\ref{lem:descend-3} it
factors on $\X$ through a finite stage of $P_2\X$.
Pulling back the universal family to this stage gives
the assertion.
}

\subsection{Descent for finite higher types}
\label{sec:higher-descent}

For $n\ge2$ denote by $\mathcal L_n(P_n\X)$ the category
of~\eqref{eq:two-families} with $n$ in place of $2$. Thus
its objects are the pullbacks of families $E\to Q$ of finite
$n$-types over $k$ along maps $\X\to Q$. The same proof
identifies it with a full subcategory of sheaves of spaces
on $\X_{\et}$, closed under finite limits. Write
$\mathcal L_n(\X)$ for the category of all locally constant
sheaves of finite $n$-types on $\X_{\et}$. In this subsection
write $\pi_i(\bar\X,\bar x)$ for the homotopy groups of
$\widehat{\rm Et}(\bar\X)$.

\lemm{\label{lem:higher-classifier}
Let $A\in\mathcal L_n(\X)$ with fibre $L$ at $\bar x$.
On the component containing $\bar x$ denote the classifying
map of $A$ by $a:\X\to B\Aut(L)$, where we regard $L$ as a
constant space. Then $A$ belongs to $\mathcal L_n(P_n\X)$
if and only if at each geometric base point the map
\eq{\label{eq:higher-classifier}
 a_*:\pi_{n+1}(\bar\X,\bar x)\longrightarrow
       \pi_n(\Aut(L),1)
}
is zero. In all cases $A$ is pulled back from a family
with $n$-truncated fibres at a finite stage of $P_{n+1}\X$.
}
\pf{
The space $B\Aut(L)$ is a finite $(n+1)$-type, which gives
the last assertion by~\eqref{eq:finite-mapping}. A family
over a finite $n$-type has classifying map factoring
through that type, so necessity follows.

Conversely, represent $a$ at a finite stage of
$P_{n+1}\X$. After refinement the map on geometric
$\pi_{n+1}$ is zero at every point of this stage. Indeed
at the images of a fixed base point the images of the
groups in the tower stabilize at the image of their
inverse limit, by finiteness. Do this for one point on
each geometric component. After a further refinement all
components map into the chosen components by the same
argument on $\pi_0$. Transport within these components
gives the assertion.

For the resulting stage $Q$ write $p:Q\to\tau_{\le n}Q$
for the truncation. Consider the unit
\eqn{
 B\Aut(L)\longrightarrow p_*p^*B\Aut(L)
}
for the constant family on $\tau_{\le n}Q$. The geometric
fibres of $p$ are of the form $B^{n+1}M$. By pointed
Postnikov lifting, maps from such a fibre to an $(n+1)$-type
which kill $\pi_{n+1}$ are constant up to homotopy, and
evaluation identifies the space of these maps with the
target. Thus the unit identifies its source with the
corresponding union of components. This condition on
sections can be checked on geometric stalks. Hence the map
$Q\to B\Aut(L)$ factors through $\tau_{\le n}Q$ over $k$.
The pullback of the universal family to $\tau_{\le n}Q$
has total space a finite $n$-type.
}

Let $p:\mathcal Y\to\X$ be as in Theorem~\ref{th:proper-two}.
For $F=\mathcal Y_{\bar x}$ and $z\in F$ write
\eq{\label{eq:higher-boundary}
 \partial_z:\pi_{n+1}(\bar\X,\bar x)\longrightarrow\pi_n(F,z)
}
for the boundary of Theorem~\ref{th:proper-homotopy}.
We allow disconnected fibres.

\begingroup
\cohdesnotation
We use semisimplicial \Cech\ descent in the sense of
\cite[Definition~4.10]{lwcohdes}. Put
$\sC_n(\X)=\mathcal L_n(P_n\X)$ with inverse image as
transition functor.

For schemes, local constancy and base change for the direct
image of a constant finite space follow from
\cite[Theorem~7.7]{hss26quasi}. We determine when the direct
image descends to $P_n\X$.

\thm{[Descent and the boundary, cf.~Theorem~\ref{th:intro-higher-descent}]\label{th:higher-direct}
\label{th:higher-cech}
For a finite $n$-type $R$ over $k$ we have
$p_*R\in\mathcal L_n(\X)$. More precisely,
\eq{\label{eq:higher-individual}
 p_*R\in\mathcal L_n(P_n\X)
 \quad\Longleftrightarrow\quad
 t_*\partial_z=0
 \quad\text{for all }\bar x,\ z\in F,\ t\in R(F).
}
The following assertions are equivalent.
\enmt{[(i)]
\item All the maps~\eqref{eq:higher-boundary} are zero.
\item For every $g:\mathcal W\to\X$ as in Theorem~\ref{th:proper-two},
\eq{\label{eq:higher-bc}
 P_n\mathcal Y_{\mathcal W}\xra{\sim}
           P_n\mathcal Y\times^h_{P_n\X}P_n\mathcal W .
}
\item For every finite $n$-type $R$ over $k$,
$p_*R\in\mathcal L_n(P_n\X)$.
\item We have an adjunction
\eqn{
 p^*:\mathcal L_n(P_n\X)\ \rightleftarrows\
               \mathcal L_n(P_n\mathcal Y):p_*
}
induced by inverse and direct image, with
$g^*p_*\simeq p'_*g'^*$ as in Theorem~\ref{th:two-direct}.
}
Under these conditions~\eqref{eq:higher-bc} holds also
for $\mathcal J_n$. Without {\rm(i)}, direct image of
an object of $\mathcal L_n(P_n\mathcal Y)$ still commutes
with base change and belongs to $\mathcal L_n(\X)$.

If $p$ is surjective with geometrically connected fibres,
then for its semisimplicial \Cech\ nerve the functor
\eq{\label{eq:higher-cech}
      \sC_n(\X)\longrightarrow
          \varprojlim_{j\in\bDel_s}\sC_n(\mathcal Y_j)
}
is fully faithful. It is an equivalence if and only if
{\rm(i)} holds.
}
\pf{
By Lemma~\ref{lem:two-stalk}, $p_*R$ is locally constant
with geometric stalk $L=R(F)$ and commutes with base change.

Write $a$ for the classifying map of $p_*R$. For
$\alpha\in\pi_{n+1}(\bar\X,\bar x)$ we claim that
\eq{\label{eq:higher-evaluation}
      ((a_*\alpha)(t))(z)=-t_*\partial_z\alpha
                         \quad\text{in }\pi_n(R,t(z)).
}
Here the left side denotes successive evaluations of
homotopy groups at $t\in L$ and $z\in F$, using the loop
action for the identification in~\eqref{eq:higher-classifier}.
Work geometrically. Let $E$ over $X=\widehat{\rm Et}(\bar\X)$
be the pullback of the universal family with fibre $L$
by $a$. The counit gives a pairing
\eqn{
       \widehat{\rm Et}(\ol{\mathcal Y})\times^h_X E
                                  \longrightarrow R
}
whose restriction to the fibre is $(z,t)\mapsto t(z)$.
Indeed the adjoint of the counit is a section on
$\ol{\mathcal Y}$ of the family with fibre
$\operatorname{Map}(L,R)$ pulled back from $X$. This
family is obtained from the action of $\Aut(L)$ by
precomposition. Its total space over $B\Aut(L)$ is finite,
so~\eqref{eq:finite-mapping} applied over $B\Aut(L)$ gives
the section on profinite types. Evaluation gives the
pairing. The identification of the internal mapping object
can be checked after trivialization, since for an
$n$-truncated target only the finite $(n+1)$-skeleton of
a degreewise finite model of $L$ is needed.

By naturality of the boundary, the pair consisting of
$\partial_z\alpha$ and the boundary for $E$ at $t$ maps
to zero under this pairing, viewed as a map to the constant
family over $X$. The latter boundary is evaluation at $t$
of $a_*\alpha$ by the loop action. Adding the maps on
$\pi_n$ of the two factors gives~\eqref{eq:higher-evaluation}.
For an $n$-type $T$, taking $n$-fold loops at $f$ gives
\eqn{
 \pi_n(\operatorname{Map}(V,T),f)
       = H^0(V,f^*\pi_n T).
}
Thus a class is determined by its evaluations at all points
of $V$, since $f^*\pi_n T$ is discrete. Apply this first to
$L=R(F)$, using
comparison with the analytic fibre, and then to
$\Aut(L)\subseteq\operatorname{Map}(L,L)$ at the identity.
Lemma~\ref{lem:higher-classifier} gives~\eqref{eq:higher-individual}.

If a boundary is nonzero at $z$, its image is nonzero
at a finite stage of $\tau_{\le n}\widehat{\rm Et}(F)$.
Take that stage as a constant $n$-type over $k$ and use
the structural map on $F$. Thus~\eqref{eq:higher-individual}
gives the equivalence of {\rm(i)} and {\rm(iii)}. For a family
on $\mathcal Y$ defined by finite $n$-types $Q,E'$ we have,
as in Theorem~\ref{th:two-direct},
\eqn{
 A=*\times^h_Q E',\qquad p_*A=*\times^h_{p_*Q}p_*E'.
}
This gives the assertion on direct images without assuming
{\rm(i)}, as well as the equivalence of {\rm(iii)} and {\rm(iv)}.

In {\rm(ii)} take for $\mathcal W$ a point over a finite
extension of $k$ on each geometric component of $\X$. At
a geometric point above it the fibre of
$P_n\mathcal Y\to P_n\X$ has $\pi_n$ injecting into that
of the source, since $\pi_{n+1}(P_n\X)=0$. Thus
$\pi_n(F,z)\to\pi_n(\ol{\mathcal Y},z)$ is injective.
Transport along paths on the geometric base identifies
the fibres and their boundary maps, giving {\rm(i)} at
every geometric point.

Conversely, in the towers of finite diagrams used in the proof of
Theorem~\ref{th:proper-two}, replace $2$ by $n$. At each stage
the comparison
\eqn{
 \tau_{\le n}(Y_i\times^h_{X_i} W_i)
 \longrightarrow
 \tau_{\le n}Y_i\times^h_{\tau_{\le n}X_i}\tau_{\le n}W_i
}
induces isomorphisms below degree $n$ and a surjection in
degree $n$ with kernel the image of $\pi_{n+1}$ of the base.
This kernel is a quotient
of the image of the boundary for the first arrow of the
diagram. Under {\rm(i)} the two refinements in that proof
kill these images uniformly, since the homotopy fibre has
finitely many components. On maps to a finite $n$-type
the comparison is an equivalence onto the components
annihilating the kernels, by the same argument with $B^nM$
as in Lemma~\ref{lem:higher-classifier}. Passing to the
filtered colimit gives {\rm(ii)}. Now use~\eqref{eq:joint-space}.

It remains to prove the assertion on~\eqref{eq:higher-cech}.
For $\mathcal L_n$ we have descent since $p$ admits \'etale
local sections. Indeed, over a scheme chart of $\X$ take
a scheme atlas of the source. The composite is a smooth
surjection of schemes, hence admits sections \'etale
locally. On each member of this covering the augmented
nerve is split. Apply \'etale descent to the
members and their intersections, commuting the two limits.
Here we may use the full nerve since $\bDel_s\to\bDel$
is initial as in Lemma~\ref{lem:tensor-descent}.
Thus~\eqref{eq:higher-cech} is fully faithful and the
right hand side identifies with the full subcategory of
$A\in\mathcal L_n(\X)$ with $p^*A\in\sC_n(\mathcal Y)$.
Indeed membership in degree zero suffices by the projections.

If the boundaries vanish, the map
\eqn{
 \pi_{n+1}(\ol{\mathcal Y},z)\to\pi_{n+1}(\bar\X,\bar x)
}
is surjective. Apply Lemma~\ref{lem:higher-classifier}.
Conversely take $A=p_*R$
for any finite $n$-type $R$. The projection
$\mathcal Y\times_\X\mathcal Y\to\mathcal Y$ has a
section, so the boundary at the section vanishes, hence
also at every point by connectedness of the fibres.
By base change and~\eqref{eq:higher-individual},
$p^*A\in\sC_n(\mathcal Y)$. Essential surjectivity now gives
{\rm(iii)}.
}

We now drop the assumption that $p$ is a geometric fibration.
Let $p:\mathcal Y\ra\X$ be a smooth surjection of smooth
separated Deligne--Mumford stacks of finite type over $k$.
For a geometric point $x$ of $\bar\X$ put
\eq{\label{eq:higher-images}
 N_x(p)=\ol{\sum_{y,\gamma}
   \gamma_*p_*\pi_{n+1}(\ol{\mathcal Y},y)}
                      \ \subseteq\ \pi_{n+1}(\bar\X,x).
}
Here $y$ runs through the geometric points of $\ol{\mathcal Y}$
and $\gamma$ through paths from $p(y)$ to $x$ in the geometric
profinite type. The closure is taken in the profinite group.

\thm{[cf.~Theorem~\ref{th:intro-higher-descent}]\label{th:higher-images}
The functor~\eqref{eq:higher-cech} is fully faithful.
It is an equivalence if and only if
\eqn{
                  N_x(p)=\pi_{n+1}(\bar\X,x)
}
for one $x$ on each geometric component of $\X$.
The same assertions hold for the limit over a smooth
hypercover $\mathcal Y_\bu\ra\X$ with $\mathcal Y_0=\mathcal Y$
and augmentation $p$ in degree zero.
}
\pf{
As in the proof of Theorem~\ref{th:higher-direct}, the
limit identifies with the full subcategory of
$A\in\mathcal L_n(\X)$ for which $p^*A\in\sC_n(\mathcal Y)$.
Indeed the matching maps of the hypercover admit sections
\'etale locally. The sheaf of spaces of objects and
equivalences of $\mathcal L_n$ is locally the disjoint union
of the $B\Aut(L)$ for finite $n$-types $L$, hence is
$(n+1)$-truncated. The sheaves of maps are $n$-truncated.
Both satisfy hyperdescent. The projections to degree zero
then give the assertion for the full subcategories.
By Lemma~\ref{lem:higher-classifier}, the condition on $p^*A$
is that the homomorphism~\eqref{eq:higher-classifier}
vanish on $N_x(p)$. This proves sufficiency.

Conversely take $\alpha\notin N_x(p)$. By
\eqref{eq:geometric-type} and Lemma~\ref{lem:test-tower}
take a finite stage $Q_i$ of $P_{n+1}\X$ at which the
image $\alpha_i$ does not belong to the image $N_i$ of
$N_x(p)$. We work first on geometric stalks, with base
points given by $x$. The group $N_i$ is stable under
the image of $\pi_1(\bar\X,x)$. By stabilization in the finite
group $\pi_1 Q_i$ we may take $j\ge i$ such that
\eqn{
 \im(\pi_1 Q_j\to\pi_1 Q_i)
   =\im(\pi_1(\bar\X,x)\to\pi_1 Q_i).
}
If $T$
is the pointed component of $Q_j$, the inverse image $N'$
of $N_i$ in $M=\pi_{n+1}T$ is therefore a sub-local system
on $\tau_{\le n}T$.

Push out the last Postnikov fibration of $T$ along
$M\ra M/N'$. More precisely, take the image of its class
in $H^{n+2}(\tau_{\le n}T,M/N')$ and the corresponding
gerbe $T'$ as before~\eqref{eq:finite-mapping}. Extension
of the band gives $T\ra T'$ over $\tau_{\le n}T$, inducing
the quotient on $\pi_{n+1}$. Pull the family
$*\ra T'$ back to the chosen component of $\bar\X$.
Its fibre is the finite $n$-type $\Omega T'$. The
classifying map of this family on $T'$ is injective on
$\pi_{n+1}$, since after looping it acts by translations
on $\Omega T'$ and we may evaluate at the identity.
Thus the family detects $\alpha$ and kills $N_x(p)$.

Over a finite Galois extension $l/k$ we may split the two
finite stages and the components of $\X$, and use the
above map out of the constant component $T$ there.
Take the terminal family on the other components. The
direct image along $\X_l\ra\X$ is locally constant with
finite $n$-type fibres. Geometrically it is the product
of the conjugate families. Each factor kills the images
in~\eqref{eq:higher-images} by Galois equivariance of $p$.
The product still detects $\alpha$, by evaluation at a
tuple of points with the identity in the chosen factor
and projection to that factor. This gives an object of
the limit which cannot come from $\sC_n(\X)$.
}

\cor{[cf.~Theorem~\ref{th:intro-higher-descent}]\label{cor:higher-lw}
On smooth separated Deligne--Mumford stacks of finite type
admitting a vector bundle faithful on all geometric
stabilizers, $\sC_n$ with representable transition maps
is determined up to equivalence by its restriction to
algebraic spaces and semisimplicial \Cech\ descent along
finite composites of projections $V\hra E\ra X$, where $E$
is a vector bundle on $X$ and $V$ is open with complement
of codimension at least
\eqn{
                   c=\left\lceil\frac{n+2}{2}\right\rceil
}
in every geometric fibre. The bound for descent along all
such projections is optimal for every $n\ge2$. For even $n$
it is optimal already for trivial vector bundles over
$\PP^{n/2}$ with the deleted locus smooth and surjective
over the base with geometrically integral fibres.
}
\pf{
Apply \cite[Lemma~4.11 and Corollary~4.18]{lwcohdes}.
For $\wt\sC$ take the same stacks without smoothness and
for $\sC$ the full subcategory of algebraic spaces. Both
are stable under pullback. For the first, given faithful bundles $V_i$ on $X_i$ over $Z$,
use $p_1^*V_1\oplus p_2^*V_2$ on $X_1\times_Z X_2$, where
$p_i$ are the projections. Indeed for each geometric object $x$
of the fibre product we have
\eqn{
              \Aut(x)\hookrightarrow
                 \Aut(p_1x)\times\Aut(p_2x).
} Take $\wt\sM$ to be the smooth
maps, $\wt\sF$ the representable maps and $\wt\sE$ the
composites of the indicated opens of vector bundles.
These classes have the required stability properties and
$\wt\sF$ is representable in $\sC$. For a faithful bundle
$V$, the free locus of $V^{\oplus c}$ is an algebraic
space giving the required atlas. Indeed the nonidentity
part of inertia is finite and each nonidentity element
has fixed subspace of codimension at least $c$ on the
sum.

On smooth objects the geometric map $V\to X$ induces an
equivalence on $P_n$. Moreover for every finite $(n+1)$-type
$Q$ we have an injection
\eqn{
          \pi_0 Q(\bar X)\hra\pi_0 Q(\bar V).
}
Indeed the complement in $E$ has complex codimension at
least $c$. On each term of the nerve of a smooth scheme
atlas of $X$, the analytic map to the vector bundle is
$(2c-1)$-connected, i.e. its homotopy fibres are
$(2c-2)$-connected. Indeed by relative transversality to
a smooth stratification of the complement a disk of dimension
$\le 2c-1$ can be moved off all strata relative to its
boundary. The vector bundle retracts to the base. The same
connectivity holds on realization since maps of a given
connectivity are closed under colimits in the arrow
category of spaces, by orthogonality to truncated maps.
As $2c-1\ge n+1$, restriction
on maps to an $n$-type is an equivalence. For an $(n+1)$-type
it is a monomorphism of spaces, by applying the lifting
property to its diagonal. Now use comparison. These
assertions are preserved by composition.

If $A\in\mathcal L_n(X)$ pulls back to $\sC_n(V)$, the
classifying map on each geometric component of $V$ factors
through $P_n\bar V$. By the equivalence it comes from
$P_n\bar X$. The injection for $Q=B\Aut(L)$, with $L$ the
fibre, identifies this factorization on $\bar X$ with the
classifying map of $A$. By Lemma~\ref{lem:higher-classifier}
we have $A\in\sC_n(X)$. This proves descent as in the proof
of Theorem~\ref{th:higher-direct}.
For $\mathcal L_n$ use \'etale local sections as in the
proof of~\eqref{eq:higher-cech}. The cited corollary therefore
applies to the inclusion $\sC_n\subseteq\mathcal L_n$.

Let $n=2r-1$, $r\ge2$. Take the tautological bundle $E$
on $X=\operatorname{Gr}(r,2r)$ and delete its zero section,
of codimension $r=c-1$. Taking the span of a nonzero vector
gives the factorization
\eqn{
 V\longrightarrow\operatorname{Fl}(1,r;2r)\xrightarrow{p}X .
}
Choose a prime $\ell>r$.
By Theorem~\ref{th:steenrod-flag} below,
$A=p_*R_{r,\ell}$ does not belong to $\sC_n(X)$, whereas
$p^*A$ belongs to $\sC_n(\operatorname{Fl}(1,r;2r))$ by the
diagonal section as in the proof of Theorem~\ref{th:higher-direct}.
Thus $A|_V\in\sC_n(V)$. Its descent datum cannot be effective
in $\sC_n$, by descent in $\mathcal L_n$.

Let $n=2r$, $r\ge1$. Take $X=\PP^r$ with coordinates
$[s:x]$, $x=(x_1,\ldots,x_r)$, and
$E=X\tm\A^r_u\tm\A^r_y$. Put
\eqn{
       s'=s+\sum u_i x_i,\qquad z=x-s'y,\qquad
       V=E\setminus\{z=0\}.
}
On $z=0$ we have $s'\ne0$ and $y=x/s'$. Thus the deleted
locus is isomorphic over $X$ to the open $s'\ne0$ in
$X\tm\A^r_u$. It is smooth and surjective with geometrically
integral fibres of codimension $r=c-1$ in the fibres of $E$.

The projection $V\ra X$ is homotopic over $\C$ to
$[s':z]$, by multiplying $u,y$ by a parameter in the two
successive elementary transformations. On $V$ we may
further deform $[s':z]$ to $[0:z]$. The inclusion
$\PP^{r-1}\hra\PP^r$ induces zero on geometric $\pi_{2r+1}$.
Indeed for $r\ge2$ use the Hopf fibrations and the null
homotopic inclusion $S^{2r-1}\hra S^{2r+1}$, and for $r=1$
the source is a point. These computations pass to profinite
completion by \cite[Theorem~3.14]{quick11completion} for
the projective spaces. The target group is $\widehat\Z$.
Now apply Theorem~\ref{th:higher-images}.
}
\par\endgroup

\eg{\label{eg:higher-flag}
Take the projection
\eqn{
 p:Y=\operatorname{Fl}(1,2;4)\longrightarrow
                 X=\operatorname{Gr}(2,4)
}
with fibre $F=\PP^1$. The other projection makes $Y$ a
projective plane bundle over $\PP^3$. Thus
$\pi_3(\bar Y)=0$ by the projective bundle case of
Theorem~\ref{th:third-descent}, applied also to $\PP^3$
over the point. By~\eqref{eq:projective-three} the boundary
\eqn{
      \pi_4(\bar X)\longrightarrow\pi_3(\bar F)
                            =\widehat{\Z}(2)
}
is surjective. Hence both~\eqref{eq:higher-bc} over a
point and essential surjectivity in~\eqref{eq:higher-cech}
fail for $n=3$. An explicit object of the descent category
which does not come from $\mathcal L_3(P_3X)$ is given by
the pullbacks of $p_*E_2$, where
\eqn{
 E_2=\operatorname{fib}_0
 (B^2\mu_2\xrightarrow{\,a\mapsto a\cup a\,}B^4\mu_2^{\otimes2}).
}
Indeed the map from $\bar F$ to $E_2$ in the proof of
Theorem~\ref{th:joint-line} induces reduction modulo two
on $\pi_3$. Apply~\eqref{eq:higher-individual}. In contrast,
for $R=B^3M$ with $M$ finite abelian, the geometric maps
$\bar F\to R$ are null homotopic by $H^3(\bar F,M)=0$,
so $p_*R$ belongs to $\mathcal L_3(P_3X)$.
}

\subsubsection{Steenrod operations and the boundary}

To test~\eqref{eq:higher-individual}, let $F$ be a geometric
fibre and put $Z=\widehat{\rm Et}(F)$. For $\alpha\in\pi_n Z$
write $Z_\alpha$ for the result of
attaching an $(n+1)$-cell along $\alpha$, using the homotopy
pushout with $*$ over $\widehat{S^n}$. A representative
exists by the tower argument of Theorem~\ref{th:proper-two}.
Cohomology of this pushout with finite coefficients has
the usual exact sequence, by mapping to finite
Eilenberg--Mac Lane spaces.

\thm{[cf.~Theorem~\ref{th:intro-steenrod}]\label{th:steenrod-cochains}
Let $p$ be as in Theorem~\ref{th:higher-direct}.
Then {\rm(i)} of that theorem is equivalent to the following.
For every geometric fibre $F$, $z\in F$ and
$\alpha\in\im\partial_z$, lift a representative of $\alpha$
to each pointed connected finite \'etale cover $(F',z')$
of the component of $z$. For every prime $\ell$ the map
\eqn{
 C^*(F',\ol{\FF}_\ell)\longrightarrow C^*(S^n,\ol{\FF}_\ell)
}
induced by the lift agrees in the homotopy category of
$E_\infty$-algebras with the map induced by the constant
map at $z'$. If the geometric fibres are simply connected
it suffices to take $F'=F$.
}
\pf{
We use singular cochains after comparison. For $V=S^n$,
the analytic type of $F'$ or a finite space, the natural map
\eqn{
 C^*(V,\FF_\ell)\otimes_{\FF_\ell}\ol{\FF}_\ell
       \longrightarrow C^*(V,\ol{\FF}_\ell)
}
is an equivalence of $E_\infty$-algebras. Indeed
$H_i(V,\FF_\ell)$ is finite dimensional for each $i$, by
the atlas spectral sequence of Theorem~\ref{th:proper-homotopy}
for $F'$ and a degreewise finite model for a finite space.
Thus the assertion follows by duality over $\FF_\ell$.
Since extension of scalars commutes with filtered colimits,
the calculation of Lemma~\ref{lem:two-derivation} identifies
these cochains with the filtered colimit of those on the
finite stages of $\widehat V$. In particular the map on
cochains is defined for the lifted map of profinite spaces.

Since $n\ge2$, the space of pointed lifts is contractible.
A zero class gives a null homotopy on every cover, by
the tower argument of Theorem~\ref{th:proper-two} applied
to paths between pointed maps. The path components at
each finite stage form a finite set.

Conversely, take a finite $n$-type detecting a nonzero
$\alpha$. As in Theorem~\ref{th:two-evaluation}, pull
back the universal cover of its component and take $F'$
through $z'$. We obtain a map from $F'$ to a simply
connected finite $n$-type detecting the lift. Such a type
is a product of its primary factors. Indeed induct on
the Postnikov tower, splitting each band into its primary
parts. In cohomology with $\ell$-primary coefficients the
other factors are acyclic in positive degrees by averaging
for finite groups and the path fibrations of the successive
Eilenberg--Mac Lane spaces. Thus each primary component
of the Postnikov invariant comes from the corresponding
factor.

Choose an $\ell$-primary factor $T$ detecting the lift. Then
the composite $S^n\to T$ is not null homotopic. By the Main
Theorem of \cite{mandell01ct} it is distinguished from a constant map
by cochains over $\ol{\FF}_\ell$. Indeed $T$ is nilpotent,
$\ell$-complete and of finite $\ell$-type by its finite
Postnikov tower. Replace $S^n$ by its $\ell$-completion,
which has the same mod $\ell$ cohomology and the same maps
to $T$. Precomposing the two cochain maps in the statement
with the map from $C^*(T,\ol{\FF}_\ell)$ proves the claim.
}

\prop{\label{pr:operation-cone}
Let $A$ be a finite $(n-1)$-type, $M$ a finite abelian
group and $\theta:A\to B^{n+1}M$. Put $R=\operatorname{fib}_0\theta$.
Suppose $\alpha$ pairs trivially with $H^n(Z,M)$.
For a map $u:Z\to A$ with $\theta(u)=0$ in cohomology
let $\widetilde u$ denote its extension to $Z_\alpha$.
For every lift $t:Z\to R$ of $u$ we have
\eqn{
       t_*\alpha=0\quad\Longleftrightarrow\quad
       \theta(\widetilde u)=0\quad\text{in }H^{n+1}(Z_\alpha,M).
}
}
\pf{
Restriction on maps to $A$ is an equivalence, since
evaluation $\operatorname{Map}(S^n,A)\to A$ is an equivalence.
The vanishing on the right gives an extension of some lift
of $u$. Two lifts differ by a class in $H^n(Z,M)$, which
extends to $Z_\alpha$ by the hypothesis and the exact
sequence. Thus the given lift extends. This is equivalent
to the vanishing on the left.
}

For a simply connected geometric fibre these tests together
with cohomology in degree $n$ detect every nonzero boundary.
Indeed choose a finite $n$-type detecting the given element,
as in Theorem~\ref{th:higher-direct}. The map lifts to
the universal cover of the component of this type, since
$\pi_1 Z=1$. This finite simply connected $n$-type is the
fibre of its last Postnikov invariant as in the proposition.
If $A$ is a product of Eilenberg--Mac Lane spaces we obtain
ordinary cohomology operations. In general the map to $A$
includes the choices of lifts through the preceding stages.

For $r\ge2$, $m\ge2$ put
\eq{\label{eq:power-test}
 R_{r,m}=\operatorname{fib}_0
       (B^2(\Z/m)\xrightarrow{\,x\mapsto x^r\,}B^{2r}(\Z/m)).
}
We take constant coefficients. For $m=r=\ell$ prime the
operation is $\mathrm{Sq}^2$ if $\ell=2$ and the Steenrod
reduced power $\mathcal P^1$ otherwise. More generally for
$r=\ell^a$ and $m=\ell$, it is the composite of the top
operations on the successive powers of $x$. These are
operations on the cohomology of the $E_\infty$-algebra of
cochains as in Lemma~\ref{lem:two-derivation}.

\thm{[Steenrod operations for flag bundles, cf.~Theorem~\ref{th:intro-steenrod}]\label{th:steenrod-flag}
Let $n=2r-1$ and let
\eqn{
 p:Y=\operatorname{Fl}(1,r;2r)\longrightarrow
             X=\operatorname{Gr}(r,2r)
}
forget the line. On choosing an embedding $\kb\hra\C$ and
generators we have
\eq{\label{eq:flag-factorial}
 \im\bigl(\pi_{2r}(\bar X)\longrightarrow
             \pi_{2r-1}(\PP^{r-1}_{\kb})\bigr)
           =(r-1)!\widehat{\Z}\subseteq\widehat{\Z}.
}
Consequently
\eqn{
          p_*R_{r,m}\in\mathcal L_n(P_n X)
                \quad\Longleftrightarrow\quad m\mid(r-1)! .
}
In particular for a prime $\ell$ the least $s\ge1$ for which
$R_{r,\ell^s}$ detects failure of descent is
$1+v_\ell((r-1)!)$. No finite $n$-type whose $\pi_n$ at every
point is killed by $\ell^{s-1}$ detects this failure.
}
\pf{
We first compute the boundary over $\C$. The classifying
map of the tautological bundle induces an isomorphism
\eqn{
          \pi_{2r}(X(\C))\xra{\sim}\pi_{2r}(BU(r)).
}
Indeed its homotopy fibre is the space of $r$-frames
in $\C^{2r}$, which is $2r$-connected by successively
forgetting the last vector of an orthonormal frame.
The inclusions $U(j)\to U(j+1)$ have quotient $S^{2j+1}$.
Thus $BU(r)\to BU$ induces isomorphisms through degree
$2r$. By Bott periodicity a generator on $S^{2r}$
has top Chern number $\pm(r-1)!$
\cite[Theorem~9.6 and Corollary~9.8, p.~308]{husemoller94}.
Indeed its reduced Chern character is a generator and
the lower Chern classes vanish. The boundary of the unit
sphere bundle on this generator has degree the Euler
number, equal to the top Chern number. Passing to lines
composes with the Hopf projection
$S^{2r-1}\to\PP^{r-1}(\C)$, an isomorphism on $\pi_{2r-1}$.

We pass to profinite completion. For $j\ge2$ we have
\eqn{
          \widehat{B^j\Z}\simeq B^j\widehat{\Z}.
}
Thus the only nonzero homotopy group is in degree $j$.
For $j=2$ use
$\PP^\infty(\C)$, computing each truncation on a sufficiently
large projective space by cellular approximation and
Theorem~\ref{th:third-descent}. For $j>2$ use
Lemma~\ref{lem:finite-pullback} on the loop space square
of $B^j\Z$. Its loop space $B^{j-1}\Z$ has finite type,
and the completion of a connected space is connected.
Thus the assertion follows by induction.

Through degree $2r$ the Postnikov tower of $X(\C)$
has only the fibres $B^{2i}\Z$, $1\le i\le r$, by the
stable range above and Bott periodicity. For
$\PP^{r-1}(\C)$ through degree $2r-1$ the fibres are
$B^2\Z$ and $B^{2r-1}\Z$ by the Hopf fibration.
At each step Lemma~\ref{lem:finite-pullback} preserves the
fibre sequence on completion. The homotopy exact sequence
therefore gives the completed groups in the indicated
degrees. Truncating first does not change the finite
tests up to that degree. By naturality and comparison,
the ordinary calculation gives~\eqref{eq:flag-factorial}.

Every degree two class modulo $m$ on the fibre lifts to
$R_{r,m}$. For the hyperplane class the induced map on
$\pi_n$ takes a generator to a generator of $\Z/m$.
Indeed attaching a cell along the Hopf projection gives
$\PP^r(\C)$, on which the $r$th power of the extended
hyperplane class generates $H^{2r}(-,\Z/m)$. Apply
Proposition~\ref{pr:operation-cone} also after reduction
to every prime dividing $m$, using $H^n(\PP^{r-1}(\C),\Z/m)=0$.
Completion preserves this attaching square by its mapping
property. Since $\pi_n R_{r,m}=\Z/m$, the assertions now
follow from~\eqref{eq:higher-individual}.
}

\cor{[cf.~Theorem~\ref{th:intro-steenrod}]\label{cor:steenrod-cone}
Take $r>\ell$ with $\ell$ prime and put $v=v_\ell((r-1)!)$.
Let $C$ be obtained from $\PP^{r-1}(\C)$ by attaching a
$2r$-cell along $(r-1)!$ times the Hopf map. Then $C$ and
$\PP^{r-1}(\C)\vee S^{2r}$ have isomorphic mod $\ell$
cohomology as unstable algebras over the Steenrod algebra,
but their $E_\infty$-algebras of cochains over
$\ol{\FF}_\ell$ are not equivalent.
}
\pf{
Write $h$ for the integral hyperplane class extended over
the cell and $b$ for the top generator with suitable sign.
The map $C\to\PP^r(\C)$ which is the identity on the
hyperplane and has relative degree $(r-1)!$ on the cell
gives
\eqn{
                     h^r=(r-1)!\,b .
}
Modulo $\ell$ this power is zero.
All classes below the top are powers of $h$, hence their
operations agree by naturality from $\PP^\infty(\C)$ and
the Cartan formula. On the top class all positive operations
vanish.

Modulo $\ell^{v+1}$ the $r$th power of any lift of the
mod $\ell$ hyperplane class is the image of the nonzero
class $((r-1)!/\ell^v)b\bmod\ell$ under multiplication
by $\ell^v$ from $\Z/\ell$ to $\Z/\ell^{v+1}$. This map
is injective in degree $2r$ by the cellular cochain complex,
since there are no odd cells. On the wedge every degree
two class has zero $r$th power. Thus the two $\ell$-completions have
different cohomology rings with these coefficients, by
the coefficient sequences and mod $\ell$ comparison.
An equivalence of the $E_\infty$-algebras would give an
equivalence of the $\ell$-completions by
\cite[Main Theorem]{mandell01ct}, since both complexes
are simply connected and of finite type.
}

\thm{[cf.~Theorem~\ref{th:intro-steenrod}]\label{th:steenrod-sphere}
Let $n=2r$ and let $p:E^\circ\to\X$ be the complement of
the zero section of a vector bundle of rank $r$ on a smooth
separated Deligne--Mumford stack of finite type over $k$.
If $r$ is odd, the equivalent conditions of
Theorem~\ref{th:higher-direct} hold for $p$.

If $r$ is even take $E$ to be the tautological hyperplane
bundle on $\X=\operatorname{Gr}(r,r+1)\simeq\PP^r$. Then
the boundary
\eqn{
 \pi_{2r+1}(\bar\X)\longrightarrow
       \pi_{2r}(\A^r_{\kb}\setminus\{0\})
}
is nonzero. For the finite $2r$-type
\eqn{
 R=\operatorname{fib}_0\bigl(B^{2r-1}\FF_2
             \xrightarrow{\mathrm{Sq}^2}B^{2r+1}\FF_2\bigr)
}
we have $p_*R\notin\mathcal L_{2r}(P_{2r}\X)$.
}
\pf{
The zero section and the hyperplane at infinity in
$\PP(E\oplus\cO)$ are disjoint, so $p$ is a geometric
fibration. For $r=1$ apply Theorem~\ref{th:proper-two}.
Suppose $r\ge2$. On the homotopy type of the analytic
stack over $\C$, $p$ is the pullback up to homotopy of
\eqn{
          S^{2r-1}\longrightarrow BU(r-1)\longrightarrow BU(r).
}
Indeed the frame bundle on the atlas nerve gives the
classifying map, and the associated punctured vector bundle
has fibre homotopy equivalent to the unit sphere. Realize
the nerve as in the proof of Theorem~\ref{th:proper-homotopy}.
By Lemma~\ref{lem:finite-pullback} this square remains
Cartesian after profinite completion. For the sphere and
the classifying spaces we may complete the ordinary homotopy
groups by \cite[Theorem~3.14]{quick11completion}, since the
spaces are simply connected of finite type. We do not need
this assertion for the base stack.

In the fibre sequence
\eqn{
        S^{2r+1}\xrightarrow{h} BU(r)\longrightarrow BU(r+1)
}
the last space has trivial $\pi_{2r+1}$ by Bott periodicity.
Thus $h$ is surjective on $\pi_{2r+1}$. It classifies the
hyperplanes $x^\perp$ for $x\in S^{2r+1}\subset\C^{r+1}$,
so factors through $\operatorname{Gr}(r,r+1)(\C)$. The
pullback sphere bundle is the projection
\eqn{
       S^{2r-1}\longrightarrow V_2(\C^{r+1})
                        \longrightarrow S^{2r+1}
}
of orthonormal two-frames onto the first vector. If $r$ is
odd a compatible quaternionic structure $J$ on $\C^{r+1}$
gives the section $x\mapsto(x,Jx)$. Thus the universal
boundary vanishes, also after completion. By comparison
and pullback this proves the first assertion.

Write $a,b$ for the mod $2$ classes on the Stiefel manifold
restricting to the generator on the fibre and pulled back
from the generator on the base, respectively. We have
\eqn{
                  \mathrm{Sq}^2 a=(r-1)b
}
as in \cite[Proposition~6(b)]{ht84stiefel}. We recall
the calculation for two-frames. For $(z,L)\in S^1\times
\PP^r(\C)$ act on the first two coordinate vectors by the
unitary transformation equal to $z$ on $L$ and to $1$ on
$L^\perp$. This pulls $b$ back to $u h_0^r$, where $u,h_0$
are the generators in degrees one and two on the factors.
Indeed the first vector takes every value $y\ne e_1$
exactly once with smooth inverse, since $L=\C(y-e_1)$
and $z$ is then determined by projection onto $L$.
Restricting to lines in $e_1^\perp$ and using the second
vector gives $u h_0^{r-1}$ for the pullback of $a$.
Now apply the Cartan formula.

Let $r$ be even. Put $\alpha=\partial(1)$ for this sphere
bundle. Trivialize it over the characteristic disc of the
top cell of $S^{2r+1}$. A constant section in this
trivialization attaches the disc to the fibre by $\alpha$,
up to sign. Hence we have a map
\eqn{
 S^{2r-1}\cup_\alpha D^{2r+1}\longrightarrow V_2(\C^{r+1})
}
pulling $a,b$ back to the two generators. The nonzero
square therefore detects $\alpha$ by
Proposition~\ref{pr:operation-cone}, since
$H^{2r}(S^{2r-1},\FF_2)=0$. The detection persists after
completion, as $R$ is finite. Since $h$ factors through the
Grassmannian, apply~\eqref{eq:higher-individual} to $p$.
}

\subsection{Iterated bar constructions and descent}

To compute the group in~\eqref{eq:higher-images} we compare
iterated bar constructions with cochains on iterated loop spaces.
For the calculation in degree zero with $\FF_\ell$-coefficients
see Fresse \cite[Theorem~4 and the discussion following it
in the arXiv version]{fresse10bar}. For the coalgebra structure
see Ginot, Tradler and Zeinalian
\cite[Corollary~8.10, Remark~8.11 and Theorem~8.37]{gtz14higher}.
For Hopf invariants obtained from $E_n$-algebras see
Wierstra \cite{wierstra20hopf}.
We shall compute also the group in degree one, taking the
colimit over pointed finite covers and using coefficients
of prime power order.

Let $R=\Z/\ell^b$ for a prime $\ell$ and $b\ge1$. For a
pointed connected profinite space $(Z,z)$ put
\eqn{
 A_R(Z,z)=\varinjlim_{(Z',z')} C^*(Z',R),
}
where the colimit is over the pointed connected finite covers.
For a profinite space we take the filtered colimit of the
cochains on its finite stages. The lifts of $z$ give the
augmentations. For $Z=\widehat{\rm Et}(\bar\X)$ we take the component
of $z$ and write also $A_R(\bar\X,z)$. The covers can be taken
to be finite \'etale covers by comparison on $1$-types.

For an augmented $E_n$-algebra $A$ over $R$ let $B^n A$ be
its $n$-fold bar construction. Here $B A=R\otimes_A R$
includes the coaugmentation, and all tensor products are
derived. At each step we use the two-sided bar construction
in augmented $E_{n-1}$-algebras, decreasing the index by
one, by Dunn additivity \cite[Theorem~5.1.2.2]{ha}.
At the last step we take the underlying complexes.
For $D=B^{n-1}A$ the coproduct on $B^n A$ is given by
\eqn{
 R\otimes_D R\simeq R\otimes_D D\otimes_D R
   \longrightarrow R\otimes_D R\otimes_D R
   \simeq B^n A\otimes_R B^n A ,
}
using the augmentation of $D$. Write $\operatorname{Prim}H^1$
for the kernel on $H^1$ of the difference of this map and
the sum of the two maps given by the coaugmentation.

\thm{[Primitive classes and continuous characters, cf.~Theorem~\ref{th:intro-en}]\label{th:bar-characters}
For $n\ge2$ there are natural isomorphisms
\al{
 H^0 B^n A_R(Z,z)&\simeq
       \operatorname{Cont}(\pi_n(Z,z)_\ell,R),\notag\\
 \operatorname{Prim}H^1 B^n A_R(Z,z)&\simeq
       \Hom_{\rm cont}(\pi_{n+1}(Z,z),R).
                                      \label{eq:bar-characters}
}
Here the subscript $\ell$ denotes the maximal pro-$\ell$
quotient. In particular both groups with their functoriality
are determined by the augmented $E_n$-algebras. The
isomorphisms commute with transport along paths.
}
\pf{
We may take the finite stages $Z_i$ pointed and connected.
Indeed the images in each $\pi_0 Z_i$ stabilize at the
component of the base point, since $Z$ is connected.
Let $T_i$ be the fibre of $Z_i\to\tau_{\le1}Z_i$ at the
base point. Then
\eq{\label{eq:bar-covers}
          A_R(Z,z)\simeq\varinjlim_i C^*(T_i,R).
}
Indeed the pullbacks to $Z$ of the covers $T_i\to Z_i$
dominate every pointed connected finite cover, by factoring
its classifying map through a finite stage. In taking their
colimit of cochains we may pass to the pointed components.
For fixed $i$ the image of $\pi_1 Z_j$ in $\pi_1 Z_i$ is
the image of $\pi_1 Z$ for $j$ sufficiently large, so that
the transition map then lands in the pointed component.
Before taking components the cochains are computed on
$Z_j\times^h_{\tau_{\le1}Z_i}*$, $j\ge i$. Taking $i=j$
is cofinal. This proves~\eqref{eq:bar-covers}. In degrees
$d\ge2$ the system $(T_i)$ has homotopy group $\pi_d Z$.

Each $T_i$ is a product of its primary factors, by the
Postnikov argument in Theorem~\ref{th:steenrod-cochains}.
Projection to the $\ell$-primary factor induces an equivalence
on $R$-cochains. The projection is functorial, since the
other factors are acyclic for finite $\ell$-primary
coefficients and we can test maps one Postnikov stage at a
time. We may therefore work with a pointed $\ell$-finite
space $T$.

The natural comparison
\eq{\label{eq:bar-loops}
 B^n C^*(T,R)\longrightarrow C^*(\Omega^n T,R)
}
is an equivalence. For $\FF_\ell$ apply
\cite[Corollary~1.1.10]{lur11dag13} successively to the
homotopy pullbacks of the base point by itself. The spaces
have finitely many components and the fibre cohomology is
finite dimensional in each degree. The fundamental group
of each component is a finite $\ell$-group, so each such
module has a filtration with trivial one-dimensional
quotients. For $R$ reduce the comparison modulo $\ell$.
Indeed $C^*(W,R)\simeq C^*(W,\Z)\otimes_\Z R$ for any
space $W$, since $R$ is perfect over $\Z$. The bar
construction commutes with extension of scalars, and
tensoring over $R$ with $\FF_\ell$ is conservative by the
finite filtration of $R$.

Under~\eqref{eq:bar-loops} the coproduct is pullback by loop
multiplication. Indeed, for $W=\Omega^{n-1}T$, the middle face
\eqn{
 *\times_W^h *\times_W^h *\longrightarrow *\times_W^h *
}
composes the two paths. The same comparison identifies
its pullback with insertion of the augmentation in the
displayed coproduct. Here the exterior product for the
two loop spaces is an equivalence by the same reduction
and K\"unneth over $\FF_\ell$. This argument also describes
the natural comparison map for an arbitrary pointed space
without asserting that it is then an equivalence.

Put $G=\Omega^n T$. A primitive class in $H^1(G,R)$ is
invariant under left and right translations, by restriction
to a point in either variable. Conversely these invariances
give primitivity by restriction to each product of two
components, since in degree one a class on such a product
is determined by the two restrictions. Any class on the
identity component extends uniquely by left translation
to a left invariant class. The choice of translating point
in a component is immaterial, and right invariance follows
from homotopy commutativity since $n\ge2$. Hence
\eqn{
 \operatorname{Prim}H^1(G,R)
 \simeq H^1(G^0,R)=\Hom(\pi_{n+1}T,R).
}
In degree zero we have all functions on $\pi_n T$.
Now bar constructions and tensor products commute with
filtered colimits, as is seen on the simplicial terms.
Filtered colimits are exact, so the kernels defining
primitive classes commute with them as well. Passing to
the limit of the finite groups gives~\eqref{eq:bar-characters}.
Indeed images in each finite group stabilize, and every
continuous character factors through such an image.
Precomposing with a transition map onto the stable image
gives a character of the whole group at a later stage.
Finally a path transports the chosen points on the covers
and gives the corresponding homotopy of augmentations.
All the comparisons above respect this transport.
}

\prop{\label{pr:bar-relative}
Put $A=A_R(Z,z)$ and $A_0=A_R(\tau_{\le n}Z,z)$ with $n\ge2$.
The $n$-fold cohomology suspension gives a natural isomorphism
\eq{\label{eq:bar-relative}
 H^{n+2}\operatorname{fib}(A_0\to A)
             \xrightarrow{\ \sim\ }\operatorname{Prim}H^1 B^n A .
}
In particular the comparison itself is given by the map
of augmented $E_n$-algebras $A_0\to A$.
}
\pf{
For an augmented algebra $D$ put $\bar D=\operatorname{fib}(D\to R)$.
The first skeleton of the two-sided bar construction gives
$\bar D[1]\to\ol{B D}$. Indeed after removing the degenerate
edge the term in simplicial degree one is $\bar D$, and both
ends map to zero. Both augmentations have target $R$ and
the map on $R$ is the identity. Thus passing to the
augmentation ideals preserves the relative fibre.
Iterating on $A_0\to A$ and taking fibres
gives a map
\eqn{
 \operatorname{fib}(A_0\to A)[n]\longrightarrow
                     \operatorname{fib}(B^n A_0\to B^n A).
}
The cohomology in degree two on the right is $H^1 B^n A$,
since $B^n A_0$ has cohomology only in degree zero. In fact
in~\eqref{eq:bar-covers} the stages for $A_0$ can be taken
to be $\tau_{\le n}T_i$, whose $n$-fold loop spaces are
discrete. As in the proof of Theorem~\ref{th:bar-characters}
we may pass to their $\ell$-primary factors.

At a simply connected $\ell$-finite stage $T$ put
$T_0=\tau_{\le n}T$. Under~\eqref{eq:bar-loops} the map just
constructed is the iterated suspension on the pair $(T_0,T)$.
Indeed on the first skeleton the comparison uses the universal
path between the two projections from $*\times_T^h *$,
i.e., evaluation on $S^1\times\Omega T$ relative to the ends
of the interval. Iteration uses evaluation on $S^n$.
This suspension is primitive by pinching $S^n$ into two
spheres, which adds the two pullbacks. This argument applies
also to the relative class, since the connecting isomorphism
in degree two used above is natural, also on products.

The fibre $F$ of $T\to T_0$ is $n$-connected. As in the
relative Hurewicz calculation, restriction gives
\eqn{
 H^{n+2}(T_0,T;R)\simeq H^{n+1}(F,R)
                         \simeq\Hom(\pi_{n+1}T,R).
}
Indeed the first possible relative cohomology of the fibres
is in degree $n+2$ and $T_0$ is simply connected.
On $\Omega^n F$, the identity component of $\Omega^n T$,
the suspended class evaluates on a loop by evaluating
the original character on its adjoint sphere. This identifies
the map with the isomorphism on primitives in
Theorem~\ref{th:bar-characters}. Passing to the filtered
colimit proves~\eqref{eq:bar-relative}.
}

\cor{[cf.~Theorem~\ref{th:intro-en}]\label{cor:bar-descent}
For $p$ as in Theorem~\ref{th:higher-images}, descent in
\eqref{eq:higher-cech} is equivalent to injectivity of
\eq{\label{eq:bar-descent}
 \operatorname{Prim} H^1 B^n A_{\FF_\ell}(\bar\X,x)
 \longrightarrow
 \prod_{y,\gamma}
 \operatorname{Prim} H^1 B^n A_{\FF_\ell}(\ol{\mathcal Y},y)
}
for every prime $\ell$ and one point $x$ on each geometric
component. Here the paths are as in~\eqref{eq:higher-images}.
For a smooth hypercover it suffices to use its augmentation
in degree zero.
}
\pf{
By~\eqref{eq:bar-characters} the kernel is the group of
continuous characters of $\pi_{n+1}(\bar\X,x)/N_x(p)$
with values in $\FF_\ell$. A nonzero profinite abelian
group has a quotient of prime order. Apply
Theorem~\ref{th:higher-images}.
}

\eg{\label{eg:bar-covers}
One cannot in general omit the covers in $A_R$. Let $H=\SL_2$,
let $V\subset H$ be the big cell and let $\X=[H/(\Z/2)]$
for the action by inversion. For an odd prime $\ell$ take
\eqn{
 H\times V\longrightarrow H\longrightarrow\X,
                    \qquad(g,v)\longmapsto g^\ell v .
}
This is a smooth surjection. Indeed the second variable
gives smoothness and the powers are dense, since every
regular semisimple element is a power geometrically.
On geometric $\pi_3$ it gives multiplication by $\ell$
on $\widehat\Z$, since $H(\C)\simeq S^3$ and
$V\simeq\A^2\times\Gm$. Transport acts by signs. Thus
descent fails for $n=2$.

If we omit the covers, the maps in~\eqref{eq:bar-descent}
are injective at every prime. Indeed inversion acts on $H^3$
by $-1$, so for every odd prime $q$ averaging gives
$C^*(\bar\X,\FF_q)\simeq\FF_q$. At $2$ write $C^*$ for
geometric cochains with coefficients in $\FF_2$. By
\cite[Corollary~1.1.10]{lur11dag13} applied over $B(\Z/2)$,
\eqn{
 C^*(H)\simeq C^*(\X)\otimes_{C^*(B(\Z/2))}\FF_2 .
}
On augmented commutative algebras $B^2$ is double suspension,
so preserves pushouts. By~\eqref{eq:bar-loops} we have
$B^2 C^*(B(\Z/2))\simeq\FF_2$. Hence restriction to $H$
induces an equivalence after applying $B^2$. Now restrict
further along $g\mapsto(g,1)$ in $H\times V$. The resulting
map on $H$ is the $\ell$th power map, which induces an
isomorphism on $\operatorname{Prim}H^1 B^2 C^*(H)$ by
Theorem~\ref{th:bar-characters}, since $H$ is simply connected
and $\ell$ is odd.
}

\thm{[Detection by $E_n$-cochains, cf.~Theorem~\ref{th:intro-en}]\label{th:finite-en}
In Theorem~\ref{th:steenrod-cochains} we may replace
$E_\infty$ by $E_n$ and $\ol{\FF}_\ell$ by $\FF_\ell$.
More precisely, a class $\alpha\in\pi_n(Z,z)$ is zero
if and only if for every prime $\ell$ and every pointed
connected finite cover $Z'\to Z$ the lifted map
\eqn{
              C^*(Z',\FF_\ell)\to C^*(S^n,\FF_\ell)
}
agrees with the constant map in the homotopy category of
$E_n$-algebras. Here $Z$ is a connected profinite space
presented by a tower of finite spaces, and we take a pointed
representative $\widehat{S^n}\to Z$.
}
\pf{
It suffices to compare the maps in augmented algebras.
Indeed evaluation at the base point of the sphere gives a
map of mapping spaces with a section given by constant maps.
If a path to the
constant map projects to a loop at the augmentation, compose
the path with the reverse loop lifted by the section.
This gives agreement in the homotopy fibre, as required.

Take $R=\FF_\ell$. Apply $H^0 B^n$ to the lifted maps and
pass to the colimit over the covers. Compose with
\eqref{eq:bar-loops} for the sphere and evaluate at the
identity map in $\Omega^n S^n$. Under Theorem~\ref{th:bar-characters}
we obtain evaluation of functions on $\pi_n(Z,z)_\ell$
at the image of $\alpha$. Indeed this follows at each
finite stage $T_i$ of~\eqref{eq:bar-covers} by naturality,
using $S^n\to T_i$ representing the lifted class there.
For the constant map we obtain evaluation at zero.
Continuous functions to $\FF_\ell$ separate points, so
agreement for all $\ell$ implies $\alpha=0$. Conversely
a zero class gives null homotopic lifts. Here representatives
and paths can be computed on the finite stages as in
Theorem~\ref{th:steenrod-cochains}.
}

\lemm{\label{lem:degree-en}
If $\alpha\in\ell\pi_n(Z,z)$, all the tests of
Theorem~\ref{th:finite-en} at $\ell$ give the constant
map on restriction to $E_{n-1}$, even in augmented algebras
and after extension to $\ol{\FF}_\ell$.
}
\pf{
On every pointed cover a representative factors up to
homotopy through a map of degree $\ell$ on the sphere.
Write it as the $(n-1)$-fold suspension of the map of
degree $\ell$ on $S^1$. By the natural equivalence of
Heuts and Land \cite[Corollary~2.12 and proof of
Theorem~4.1]{hl24formality}, the augmented $E_{n-1}$-algebra
of cochains on such a suspension is functorially the
trivial extension by the shifted reduced cochains of the
original pointed space. On the reduced cochains of $S^1$
the degree $\ell$ map is zero over $\FF_\ell$, which
proves the assertion.
}

\thm{[Sharpness for $n\ge3$, cf.~Theorem~\ref{th:intro-en}]\label{th:sharp-en}
For every $n\ge3$ there is a Zariski locally trivial fibration
$Y\to X$ of smooth geometrically integral varieties over $\Q$
with geometrically simply connected fibre $F$ such that
\eqn{
  0\ne\im\bigl(\partial:\pi_{n+1}(\bar X)\to\pi_n(\bar F)\bigr)
                   \subseteq\bigcap_{\ell\ {\rm prime}}\ell\pi_n(\bar F).
}
Thus in Theorem~\ref{th:finite-en} one cannot replace $E_n$
by $E_{n-1}$, even using all primes and all finite \'etale
covers of the fibres.
}
\pf{
All the fibrations below are geometric fibrations, by taking
a smooth compactification of the fibre with normal crossings
boundary on each trivializing open. We compute on complex
points, omitting base points. The bases and fibres are simply
connected and have the homotopy type of finite CW complexes.
The computations therefore pass to the geometric profinite
types by \cite[Corollary~5.14]{carchedietale} and
\cite[Theorem~3.14]{quick11completion}, with the same
boundaries by Theorem~\ref{th:proper-homotopy}. The groups
$\pi_n F$ in the examples are finite. By
Lemma~\ref{lem:degree-en} all the $E_{n-1}$ tests of
Theorem~\ref{th:steenrod-cochains} then give the constant
map, whereas descent fails by Theorem~\ref{th:higher-direct}.

We shall use two constructions. Let $P_r$ be the space of
$r$-frames in $\A^{2r}$ and $X_r$ the complement of the zero
section of the determinant of the tautological bundle on
$\operatorname{Gr}(r,2r)$. Taking the exterior product gives
a Zariski locally trivial $\SL_r$-torsor $P_r\to X_r$.
As in the proof of Theorem~\ref{th:steenrod-flag}, $P_r(\C)$
is $2r$-connected. For a left $\SL_r$-action on $F$ the
boundary for $P_r\times^{\SL_r}F\to X_r$ in degree $2\le j\le 2r$
is the composite
\eqn{
 \pi_j X_r\xrightarrow{\ \sim\ }\pi_{j-1}\SL_r
                     \longrightarrow\pi_{j-1}F ,
}
by the map of fibrations given by a point of $F$. The last
map is induced by its orbit map.

We also use the first column
\eqn{
              \SL_{r+1}\longrightarrow\A^{r+1}\setminus0.
}
It is locally trivial on the coordinate opens by completion
to a basis of determinant one. Its fibre retracts onto
$\mathrm{SU}(r)$, and on maximal compact subgroups we obtain
$\mathrm{SU}(r+1)\to S^{2r+1}$. For $r\ge2$ its boundary
in degree $2r+1$ is, up to sign,
\eq{\label{eq:sharp-column}
              \Z\longrightarrow\pi_{2r}\mathrm{SU}(r)=\Z/r! .
}
Indeed $\pi_{2r}\mathrm{SU}(r+1)=0$ by stability and Bott
periodicity. The image on $\pi_{2r+1}$ in $\Z$ is $r!\Z$,
by the top Chern number of a generator on $S^{2r+2}$
\cite[Theorem~9.6 and Corollary~9.8, p.~308]{husemoller94}.

\smallskip
\noindent\emph{Odd $n=2r-1$.}
Fix a prime $p$ and take $G=\SL_{p^2r}$. Let $L\subset G$
be the image of $\SL_r$ by the diagonal embedding with
$p^2$ blocks. Take $F=G/L$. It is simply connected and
\eqn{
        \pi_n F=\coker(\pi_n L\to\pi_n G)=\Z/p^2 .
}
Indeed $\pi_{n-1}L=0$ and both groups in the cokernel
are stable infinite cyclic groups. Block sum gives
multiplication by $p^2$. Let $\SL_r$ act on $F$ on the left
via the embedding with $p$ blocks and an identity block.
The orbit of $1L$ gives multiplication by $p$ followed by
reduction modulo $p^2$. Thus for the bundle associated to
$P_r$ the boundary has image $p\Z/p^2$.

\smallskip
\noindent\emph{Even $n=2r\ge8$.}
Pull the first column fibration back by
\eqn{
  (x_0,\ldots,x_r)\longmapsto(x_0^d,x_1,\ldots,x_r),
                      \qquad d=\prod_{\ell\mid r!,\ \ell\ {\rm prime}}\ell .
}
On the sphere this map has degree $d$, by the local degree
at the origin of the corresponding finite map of affine spaces.
By~\eqref{eq:sharp-column} the image is $d\Z/r!$, nonzero
since $4\mid r!$.

\smallskip
\noindent\emph{The case $n=6$.}
Use instead the first column $\mathrm{Sp}_4\to\A^4\setminus0$
of the split symplectic group and take $d=6$. Locally one
can complete the column to a symplectic basis, by choosing
a vector pairing to one with it and then a symplectic frame
of the orthogonal complement. The stabilizer is an extension
of $\SL_2$ by a unipotent group. On compact groups we obtain
$\mathrm{Sp}(1)\to\mathrm{Sp}(2)\to S^7$.
Now $\pi_6\mathrm{Sp}(2)=0$ by stability and Bott periodicity,
and $\pi_6\mathrm{Sp}(1)=\pi_6 S^3=\Z/12$
\cite[p.~339]{hatcherat}. Hence the image is $6\Z/12$.

\smallskip
\noindent\emph{The case $n=4$.}
We construct a simply connected smooth affine $F$ with
an $\SL_2$-action for which the orbit map gives
\eqn{
              \Z/2=\pi_4\SL_2\hra\pi_4 F=\Z/4 .
}
The bundle associated to $P_2$ then gives the assertion,
since $\pi_5 X_2\to\pi_4\SL_2$ is onto by $4$-connectedness
of $P_2$.
We first construct a simply connected smooth affine variety
$W$ with $H_2(W,\Z)=\Z/2$ and a morphism
$f:W\to\A^2\setminus0$ pulling a generator of $H^3(S^3,\Z)$
back to a nonzero torsion class. We use integral coefficients
in what follows.

Let $D$ be the variety of symmetric $3$ by $3$ matrices of
determinant one. Under $g\mapsto g\,{}^tg$ we have
$D=\SL_3/\mathrm{SO}_3$. Passing to compact groups identifies
the inclusion of $D$ in $\SL_3$ up to homotopy with
\eqn{
 i:M=\mathrm{SU}(3)/\mathrm{SO}(3)\longrightarrow\mathrm{SU}(3),
                         \qquad [g]\longmapsto g\,{}^tg .
}
Indeed the inclusions of the compact groups give equivalences
on the total spaces and fibres of the quotient maps.
The oriented closed $5$-manifold $M$ is simply connected
and $H_2(M)=\pi_2 M=\Z/2$ by the homotopy sequence. Thus
$H^3(M)=\Z/2$ by duality.

We claim that $i^*$ is an isomorphism on $H^5$. Write
$q:\mathrm{SU}(3)\to M$ for the quotient. The first column
fibration gives generators $x_3,x_5$ of the integral exterior
cohomology algebra of $\mathrm{SU}(3)$, with $x_5$ pulled
back from $S^5$. The integral of $x_3$ over $\mathrm{SO}(3)$
is $\pm2$. Indeed after the double cover by $\mathrm{SU}(2)$
the representation is $\Sym^2$ of the standard one. The
induced map on $\pi_3$ is multiplication by $4$, as follows
by clutching on $S^4$ and computing $c_2$ with Chern roots
$2x,0,-2x$ in place of $x,-x$. By integration along the fibre,
\eqn{
                q^*H^5(M)=2\Z x_5 .
}
Since $x_5$ is primitive by degree and transposition is
inversion followed by conjugation, both of which act by
$-1$ on $x_5$, we have
\eqn{
                   q^*i^*x_5=(iq)^*x_5=2x_5 .
}
For conjugation use the first column on $S^5$. This proves
the claim.

If $i^*x_3=0$, then $i$ lifts to the homotopy fibre of
$x_3:\mathrm{SU}(3)\to K(\Z,3)$. This fibre is $4$-connected
since $\pi_4\mathrm{SU}(3)=0$. By Hurewicz its image on
$H_5$ consists of spherical classes, which are divisible by
two by~\eqref{eq:sharp-column} for $r=2$. This contradicts
the claim. Thus $i^*x_3\ne0$.

For $A\in D$ put $u=Ae_3$ and take
\eqn{
 W=\{(A,b,c)\in D\times(\A^3)^\vee\times\A^2:
       b(e_3)=b(u)=1,\ c_1u_1+c_2u_2=1\}.
}
This is an affine space bundle over the open where
$(u_1,u_2)\ne0$. The complement in $D$ has codimension two,
so $\pi_1$ and $\pi_2$ are unchanged by general position.
The torsion in $H^3$ is unchanged by the universal coefficient
theorem. Now $T=1+(e_3-u)b$ has determinant one, deforms
to $1$ by scaling $e_3-u$, and $TA$ fixes $e_3$. Take for
$f$ the first column of the upper left $2$ by $2$ block of
$TA$. This block lies in $\SL_2$. The stabilizer of $e_3$
retracts to this $\SL_2$, whose inclusion in $\SL_3$ induces
an isomorphism on $H^3$, as does its first column map to
$\A^2\setminus0$. Thus $f$ has the required property.

Embed $W$ as a closed subvariety of an affine space $V$ with
ideal $I$. Take the deformation to the normal cone
\eqn{
 B=\Spec\Q[V][t,I/t],\qquad
 h=(t,\wt f_1,\wt f_2):B\longrightarrow\A^3\setminus0,
}
where the $\wt f_i$ are polynomial extensions to $V$.
The morphism $t$ is smooth, with $B_0=N_{W/V}$ and
$B\setminus B_0=V\times\Gm$, as is seen in local smooth
coordinates for the embedding. Thus $B$ is simply connected.
Indeed the fundamental group of the complement is generated
by a meridian of $B_0$ and surjects onto $\pi_1 B$.
The Thom isomorphism for $B_0$ identifies the boundary
$H_2(B,B\setminus B_0)\to H_1(B\setminus B_0)$ with the
isomorphism taking a normal disc to this meridian. Hence
\eqn{
 H_2(B)=H_3(B)=0,\qquad \pi_4 B=H_4(B)=H_2(W)=\Z/2 .
}
By naturality of the Thom isomorphism, pullback by $h$
in degree five identifies with pullback by $f$ in degree
three. Indeed the inverse image of the first coordinate
hyperplane is $B_0$ with multiplicity one and the restriction
is $f$ composed with the bundle projection. The complements
on both sides have the homotopy type of a circle.
Thus $h^*x_5$ is nonzero torsion, writing also $x_5$ for
the generator on $S^5$.

Take $F$ to be the pullback by $h$ of the first column
$\SL_3\to\A^3\setminus0$. It is simply connected. Let
$\SL_2$ act by right multiplication by the inverse in the
last two coordinates. The orbit map to the fibre is a
homotopy equivalence, since the quotient of the first column
stabilizer by this $\SL_2$ is an affine plane. Since
$h_*:\pi_5 B\to\pi_5 S^5$ vanishes by torsion of $h^*x_5$,
we obtain
\eqn{
         0\longrightarrow\Z/2\longrightarrow\pi_4 F
                    \longrightarrow\Z/2\longrightarrow0 .
}
Suppose it splits. An element of order two lifting the
generator of $\pi_4 B$ then extends to a map $N\to F$,
where $N=S^4\cup_2 e^5$. Its composite with $F\to B$
induces an isomorphism on $H_4$, hence on torsion in $H^5$.
Thus $N\to B\to S^5$ is nonzero on $H^5$. But this map
lifts to $\mathrm{SU}(3)$ up to homotopy. By the cofibre
sequence defining $N$ we have
$[N,Z]_*=\pi_5 Z/2$ for $Z=\mathrm{SU}(3),S^5$, since
$\pi_4 Z=0$. The induced map between these quotients is
zero by~\eqref{eq:sharp-column}. This contradiction proves
the assertion.
}

\subsection{Truncation of the space of sections}

For $n\ge2$ take $P_n=\tau_{\le n}P$ in~\eqref{eq:joint-space}.
The image in the adelic points is already obtained for $n=2$.
If we retain the paths identifying the localizations of the
global section with the adelic evaluations, we obtain the
following truncation bound.

\thm{[Truncation of the space of sections, cf.~Theorem~\ref{th:intro-joint-three}]\label{th:joint-truncation}
For each $j\ge0$ the natural map induces an equivalence
\eq{\label{eq:joint-truncation}
    \tau_{\le j}\mathcal J_\infty(\X)
          \xrightarrow{\ \sim\ }\tau_{\le j}\mathcal J_{j+3}(\X).
}
In particular $J_\infty(\X)\to J_3(\X)$ is bijective.
}
\pf{
Use a tower $(Q_i)$ representing $P\X$. At a fixed stage
consider $L_r\to L_{r-1}$ in the proof of
Theorem~\ref{th:joint-obstruction}. For $r\ge3$ its fibre
over a prescribed point is nonempty. With an origin it is
the fibre of $B^rM(k)\to B^rM(\Ak)$ at zero, in the notation
of that proof. For $0\le h\le r-3$ localization in degree
$r-h$ is injective, whence
\eqn{
 \pi_h\operatorname{fib}(L_r\to L_{r-1})\simeq
 \coker\left(H^{r-h-1}(k,M)\to\bigoplus_v H^{r-h-1}(k_v,M)\right).
}
Thus the group is zero for $h<r-3$ and finite for $h=r-3$
by Poitou--Tate. In particular the fibre of the composite
from the full test to its $(j+3)$-truncation is $j$-connected
and its $(j+1)$st homotopy group is finite, by the homotopy
sequence at each step. We include the identity map when the
test is already $(j+3)$-truncated.

Take the inverse limit of these fibres over the images of
a point of $\mathcal J_{j+3}(\X)$. It is nonempty by the
tower argument of Lemma~\ref{lem:joint-limit}. It remains
$j$-connected. Indeed for $0\le h\le j$ the possible
$\lim^1$ of the groups in degree $h+1$ is trivial by
finiteness. Equivalently, in the homotopy equalizer of
the identity and the shift, the equations on the finite
groups can be solved for any finite initial segment, hence
simultaneously by compactness. This proves~\eqref{eq:joint-truncation}.
}

\prop{\label{pr:joint-three-fibre}
Let $\xi=(x,s,\lambda)\in\mathcal J_2(\X)$. Write
$P_3\X=(Q_i)$ and $M_i=s_i^*\pi_3Q_i$ for the band of
$Q_i$ at the image $s_i$ of $s$ in the second truncation.
Then the set of components of the homotopy fibre over $\xi$
of $\mathcal J_3(\X)\to\mathcal J_2(\X)$ is a torsor under
\eq{\label{eq:joint-defect}
       \lim_i\Hom(H^0(k,M_i^D),\Q/\Z).
}
The fibre of $J_3(\X)\to J_2(\X)$ over $[\xi]$ is its
quotient by the action of $\pi_1(\mathcal J_2(\X),\xi)$.
}
\pf{
Take a tower and choose one lift by the Postnikov argument
in the proof of Theorem~\ref{th:joint-obstruction}, which
applies to the prescribed section also for disconnected
stacks. At each stage this
choice identifies the relative fibre with
\eqn{
          K_i=\operatorname{fib}_0
                    (B^3M_i(k)\longrightarrow B^3M_i(\Ak)).
}
These identifications respect the coefficient maps. Indeed
the chosen lifts give origins on the two sides and identify
them along the chosen adelic paths. Pointed maps between
third Eilenberg--Mac Lane spaces are given by the maps of
their bands, with discrete mapping space, as follows by
Hurewicz on geometric stalks. Thus the calculation in
Theorem~\ref{th:joint-obstruction} gives the terms of
\eqref{eq:joint-defect} at each stage.

We check injectivity on passing to the limit of components.
Writing $P^1(k,M_i)$ for the restricted product of local
cohomology groups as in Lemma~\ref{lem:closed-central}, we
have an exact sequence
\eqn{
 0\to P^1(k,M_i)/\im H^1(k,M_i)\to\pi_1 K_i\to
 \ker\bigl(H^2(k,M_i)\to\textstyle\bigoplus_v H^2(k_v,M_i)\bigr)
 \to0 .
}
The last group is finite. The first is compact Hausdorff.
Indeed the global image meets every set $U_S$ in the proof
of Lemma~\ref{lem:closed-central} in a finite set by
Hermite--Minkowski, hence is closed. A single compact $U_{S'}$
surjects onto the quotient by that proof. Give the middle
group the topology of the finitely many translates of the
first. The transition maps are continuous by the maps on
local cohomology. Thus $\lim^1_i\pi_1 K_i$ is trivial by
compactness, using the equations for the shift as above.
Translation in the $K_i$ gives the assertion at all components.
The last assertion is the homotopy exact sequence.
}

\thm{[The projective line, cf.~Theorem~\ref{th:intro-joint-three}]\label{th:joint-line}
Every fibre of $J_\infty(\PP^1)\to J_2(\PP^1)$ has cardinality
$|\mu(k)|$, where $\mu(k)$ is the group of roots of unity
in $k$.
}
\pf{
For $m\ge1$ put $D_m=\mu_m^{\otimes2}$ and
\eqn{
      E_m=\operatorname{fib}_0
              (B^2\mu_m\xrightarrow{\,a\mapsto a\cup a\,}B^4D_m).
}
For the transition maps under divisibility take reduction
in both factors. We first show that
\eq{\label{eq:projective-three}
              P_3\PP^1\simeq(E_m)_m .
}
The class $h=c_1(\cO(1))$ gives compatible maps to $B^2\mu_m$,
with trivialization at $u\in\PP^1(k)$. Its square is zero
by the projective bundle formula. We can choose compatible
null homotopies along a cofinal tower, relative to $u$.
Indeed the differences of such homotopies up to homotopy
are in
\eqn{
 \ker(H^3(\PP^1,D_m)\to H^3(k,D_m))\simeq H^1(k,\mu_m)
}
by the same formula, with surjective transition maps by
Kummer. As for $h$, choose compatible $m$th root gerbes
using the powers of roots and a trivialization of the line
bundle at $u$.

By Theorem~\ref{th:continuous-type} and complex comparison
we can test the resulting map on the geometric $3$-type of
$S^2$. Identify the roots of unity compatibly over $\C$ and
write $B_m=B^2(\Z/m)$, $B=B^2\Z=\PP^\infty(\C)$. For a finite
abelian group $A$ the fibration
$B\xrightarrow{[m]}B\to B_m$ gives
\eqn{
 H^2(B_m,A)=A[m],\qquad H^3(B_m,A)=A/mA,\qquad
             H^4(B_m,A)\hra H^4(B,A)=A .
}
Indeed the restriction in degree two is multiplication by
$m$ and the terms giving incoming differentials at $(4,0)$
vanish by $H^1(B_m,A)=0$ and the vanishing of odd cohomology
of $B$. For $m\mid l$ the transition on $H^3$ is multiplication
by $l/m$ by the map of the two fibrations. The transgression
for $B^3(\Z/m)\to UE_m\to B_m$ sends a character
$\Z/m\to A$ to the pushout of the square of the universal
class. Its pullback to $B$ is the value of the character
at $1$ times the square of the generator. Hence this
transgression is injective, and
\eqn{
  H^2(UE_m,A)=A[m],\qquad H^3(UE_m,A)=A/mA .
}
Every class of $H^4(B_m,A)$ dies on $UE_l$ for $l$ divisible
by $m$ and the exponent of $A$. Indeed its pullback to
$B_l$ is such a transgression, as we can check by the
injection into $H^4(B,A)$.

It follows that the filtered colimit of mapping spaces
from $UE_m$ to any finite $3$-type $R$ agrees with the
mapping space from $S^2$. For the first truncation use
simple connectedness. Over a fixed vertex of $R$ the
assertion for the second truncation follows from the
calculation of $H^2$ and the isomorphisms in lower degrees.
A map to the second truncation factors, after refinement,
through $B_m$, by the calculation of $H^2$. Its obstruction
to lifting to $R$ therefore vanishes after a further
refinement by the calculation in degree four. For the space
of lifts compare $H^i(-,\pi_3 R)$ for $0\le i\le3$,
using $\varinjlim_m A/mA=0$ with the indicated transition
maps. The coefficients are constant since all sources
are simply connected. This proves~\eqref{eq:projective-three}.

Put $w=|\mu(k)|$. In Proposition~\ref{pr:joint-three-fibre}
the bands are $D_m$. The group $H^0(k,D_m^D)$ has order
$\gcd(m,w)$, since the character on $D_m^D$ is the inverse
cyclotomic character. The maps on these invariants are
injective for divisibility and hence are isomorphisms for
$m$ divisible by $w$. Thus the relative components are
already distinguished at $m=w$ and there are $w$ of them.

It remains to see that they are distinct in $J_3(\PP^1)$.
At level $w$ the global class of the second truncation in
$H^2(k,\mu_w)$ is locally zero, since $h$ evaluates to zero
at each local point. It is zero by Brauer--Hasse--Noether.
Use zero as representative. A global lift $t$ to $E_w$
can be translated to zero by a section of $B^3D_w$.
For $K=k$ or $k_v$ we have
\eqn{
 0\to H^2(K,D_w)\to\pi_1(E_w(K),t)\to H^1(K,\mu_w).
}
Indeed the cup square induces zero on $\pi_2$ at zero,
since the reduced class of a family over $S^2$ squares
to zero. Using the same $t$, two relative components at
this level differ by adelic loops from $\bigoplus_v H^2(k_v,D_w)$
modulo global ones. If they agree in the absolute space
at level $E_w$, these loops come from a global loop at $t$,
since the adelic point of $\PP^1$ has no automorphisms.
The projection of this loop in $H^1(k,\mu_w)$ is locally
zero, hence zero by Chebotarev since $\mu_w$ is constant.
By the exact sequence the loop comes from $H^2(k,D_w)$.
Thus the two relative components agree. Apply
Theorem~\ref{th:joint-truncation} to finish the proof.
}

\prop{\label{pr:joint-higher-lift}
Let $p:\mathcal Y\to\X$ be a morphism. Over $\kb$ we write
$P$ for the geometric profinite \'etale homotopy type.
Suppose that for each $\bar x\in\X(\kb)$ the map
\eq{\label{eq:joint-fibre-trunc}
 \tau_{\le2}\bigl(P\bar{\mathcal Y}\times^h_{P\bar\X}\{\bar x\}\bigr)
 \longrightarrow
 P_2\bar{\mathcal Y}\times^h_{P_2\bar\X}\{\bar x\}
}
is an equivalence. This holds for every smooth proper $p$
by Theorems~\ref{th:proper-homotopy} and~\ref{th:proper-two}.
More generally it suffices that the two pullback formulas
hold over points of $\X$ defined over finite extensions of
$k$. Then
\eq{\label{eq:joint-higher-lift}
 \mathcal J_\infty(\mathcal Y)\longrightarrow
 \mathcal J_\infty(\X)\times^h_{\mathcal J_2(\X)}
                                      \mathcal J_2(\mathcal Y)
}
is surjective on components.
}
\pf{
Let $\xi=(x,s,\lambda)$ belong to $\mathcal J_\infty(\X)$
and let $s_2$ be the truncation of $s$. In pro-objects over
$k$ put
\eqn{
       V=P\mathcal Y\times_{P\X,s}*,
       \qquad W=P_2\mathcal Y\times_{P_2\X,s_2}* .
}
Then $\tau_{\le2}V\to W$ is an equivalence. To see this
apply $U$ of Theorem~\ref{th:continuous-type}. The geometric
section $U(s)$ is joined by a path to the image of a geometric
point of $\X$. Indeed the pro-set of geometric components of
$P\X$ is the finite set $\pi_0(\bar\X)$ by testing against
finite sets. Choose a point in the given component over a
finite extension. At each finite stage the space of paths
is nonempty with finitely many components, so compatible
paths exist by the tower argument. Transport along this
path and apply~\eqref{eq:joint-fibre-trunc}. When both
pullback formulas hold, the two sides of~\eqref{eq:joint-fibre-trunc}
are the second type of the geometric fibre at $\bar x$.

Fix the adelic lift $y$ of $x$, including the identification
over $x$, supplied by a point of the right hand side of
\eqref{eq:joint-higher-lift}. Transport along $\lambda$ gives
$z\in V(\Ak)$. We are given a point of
$W(k)\times^h_{W(\Ak)}\{z_2\}$ and seek a lift to
$V(k)\times^h_{V(\Ak)}\{z\}$. Represent $V$ by a tower of
finite tests, taking common refinements of the two towers
for $P\mathcal Y$ and $P\X$ over the successive base tests.
At each stage the calculation for $L_r$ above applies with
the fixed $z$ in place of the evaluation of $x$. Thus above
the prescribed second stage the fibre is nonempty with
finitely many components. Passing to the limit as in
Theorem~\ref{th:joint-obstruction} gives the required lift.
}

\subsection{The topology on the third truncation}\label{sec:third-topology}

For a morphism $a:\X\to Q$ to a finite $n$-type, $n\ge3$,
we again use~\eqref{eq:joint-stage}. For $s\in Q(k)$ the
fibre $\X_s$ is a sheaf of spaces. We define the topology
on the components of its adelic sections as follows.

For $K=k_v$ take an \'etale scheme chart $U\to\X_K$ through
a given object, as in Lemma~\ref{lem:finite-closed}. Near
$u\in U(K)$ we may identify $a|_U$ with the constant section
$a(u)$, after passing to an \'etale neighbourhood with a
specified lifting of $u$. In fact over the henselization
the restriction of sections of a locally constant sheaf of
finite spaces to the residue field is an equivalence. For
finite sets use \cite[04GK]{sp}, and for finite abelian
coefficients use Galois descent from the strict henselization,
which is acyclic by \cite[03QO]{sp}. This gives the assertion
by successive Postnikov lifting. The identification descends
to a neighbourhood by the continuity argument following
Lemma~\ref{lem:test-tower}, using \cite[09YQ]{sp}.

Take on this chart the product of the local topology and the
finite discrete set
\eqn{
            \pi_0\operatorname{Path}_{Q(K)}(s_v,a(u)).
}
Finiteness follows from local finiteness of cohomology with
finite coefficients, applied to the successive bands. Give
$\pi_0\X_s(K)$ the quotient topology from all these charts.
On the fibre product of two charts the change of path classes
is locally constant by the same argument applied to the path
between the two trivializations. The projections of the
relation are open by \'etaleness. The relation is closed since
the diagonal of $\X$ is finite. Indeed over two charts the
isomorphisms form a scheme finite over their product, and
the condition on the two path classes is open and closed
there. Thus the quotient is Hausdorff. The map to $\X(K)$
is open and closed with finite fibres, as one sees on each
chart, taking all path classes over a given object. These
topologies agree with the previous ones for $n=2$ and are
functorial. In particular maps between path spaces over the
same $\X$ are open locally on $K$-points, by the description
on a common chart.

Use the same construction at a good place over $\cO_v$,
trivializing at the closed point of a chart through an
integral object. The integral components embed as an open
subset of the local ones. Indeed isomorphisms of the underlying
objects extend by finiteness of the diagonal. For the paths
use a splitting of
$\Gal(\ol{k_v}/k_v)\to\Gal(\ol{\kappa_v}/\kappa_v)\simeq\widehat\Z$
obtained by lifting Frobenius, where $\kappa_v$ is the residue
field. Restriction back along the splitting recovers the
integral path classes since all the data are unramified.
This also applies to a homotopy with prescribed integral
boundary. Openness follows on the integral charts as in
Lemma~\ref{lem:finite-closed}.

We write $\X_s(\Ak)$ for the restricted product of these
component sets. It is the set of components of the adelic
space of $\X_s$, by the same argument as
in Definition~\ref{def:joint-space}. The quotient and
disjoint union in~\eqref{eq:joint-stage} define the topology
on $J_a(\X)$. Denote by $\delta_{n,\X}:\X(k)\to J_n(\X)$ the
diagonal, so that $\delta_{2,\X}=\delta_\X$. Give $J_3(\X)$
the topology induced by the finite $3$-types and $J_\infty(\X)$
the topology transported by Theorem~\ref{th:joint-truncation}.
We write $\rho_\X:J_3(\X)\to J_2(\X)$ for the projection.

\lemm{\label{lem:third-stage}
Put $a_j=\tau_{\le j}a$. The space $J_a(\X)$ is Hausdorff,
$J_a(\X)\to J_{a_3}(\X)$ is a homeomorphism and
$J_{a_3}(\X)\to J_{a_2}(\X)$ is an open and closed surjection
with finite fibres.
}
\pf{
As in Lemma~\ref{lem:joint-limit}, only finitely many classes
of global paths between two given sections can identify
points in prescribed integral sets $K_S$. Indeed such paths
are integral outside a fixed finite set. Apply the finiteness
argument of Proposition~\ref{pr:joint-compact} to the second
truncation of the sheaf of paths between the two sections.
For a fixed first truncation the differences in degree two
belong to
\eqn{
 \ker\Bigl(H^2(k,M)\longrightarrow\prod_{v\notin S'}H^2(k_v,M)\Bigr)
}
for a finite module $M$ and a fixed finite set $S'$.
In higher degrees the difference groups are finite by
detection at the real places. This proves Hausdorffness
as in that lemma.

The maps from one truncation to the preceding one are open.
On the summand for a fixed global section this follows from
the chart description and integral lifting outside $S$. In
passing from $j-1$ to $j$, $j\ge3$, the obstruction to
lifting an integral path with given endpoints belongs to
$H^j(\cO_v,\mathfrak M)=0$ for the corresponding band.
The quotient maps are open. The assertions on the sets of
components, including finiteness of the fibres, follow from
the calculation of $L_j\to L_{j-1}$ in the proof of
Theorem~\ref{th:joint-obstruction}.

We check closedness for $j=3$. Fix a global section $s_2$
at $a_2$. Up to equivalence over $s_2$ there are only
finitely many global lifts $s$, since the group of differences
is $H^3(k,M)$ with $M=s_2^*\pi_3Q$. Write $Z=\X_{s_2}$.
For each $s$ the map
\eqn{
                        \X_s(\Ak)\longrightarrow Z(\Ak)
}
has open and closed image. Indeed the obstruction for a
given local object lies in $H^3(k_v,M)$, hence only the real
places occur, and integral lifting holds at the good places.
Over each point of the image the group
$\bigoplus_v H^2(k_v,M)$ acts transitively on the lifts,
by first fixing identifications with the given point of $Z$.
The image of $H^2(k,M)$ acts by global loops at $s$ and
has finite index by Poitou--Tate. A closed subset pulled
back from $J_{a_3}(\X)$ is stable under these global loops.
Its saturation for the displayed map is therefore a finite
union of translates of a closed set. Since the map is open
and its image closed, the image of the subset is closed.
Taking the finite union over $s$ gives the inverse image
on $Z(\Ak)$ of the required image in $J_{a_2}(\X)$. Here
an identification at $s_2$ is absorbed by transporting the
global lift along it. This proves closedness.
}

\thm{[Topology at the third truncation, cf.~Theorem~\ref{th:intro-joint-three}]\label{th:third-topology}
For a tower $(a_i:\X\to Q_i)$ representing $P_3\X$ we have
a homeomorphism
\eqn{
                     J_3(\X)\xrightarrow{\ \sim\ }\lim_i J_{a_i}(\X).
}
The map $\rho_\X$ is an open and closed surjection with
compact fibres. Inverse images of compact subsets of $\X(\Ak)$
in $J_3(\X)$ are compact. In particular
\eq{\label{eq:third-projection}
 \rho_\X\bigl(\ol{\delta_{3,\X}(\X(k))}\bigr)
                          =\ol{\delta_\X(\X(k))}.
}
}
\pf{
Put $b_i=\tau_{\le2}a_i$. Surjectivity onto the inverse limit
follows from the argument for towers of spaces in
Lemma~\ref{lem:joint-limit}. For injectivity let $u,u'$ have
images in the same component at every $a_i$. Write $P_a$ for
the space of paths between their images in $\mathcal J_a(\X)$.
We claim that
\eqn{
        C_i=\im\bigl(\pi_0P_{a_i}\longrightarrow\pi_0P_{b_i}\bigr)
}
is a nonempty compact subset of the space of path classes
in Lemma~\ref{lem:joint-limit}.

Indeed only finitely many global path classes at $a_i$ can
occur, by the proof of Lemma~\ref{lem:third-stage}. For each
of these, the identifications of its projection with a fixed
global path at $b_i$ form a finite set up to homotopy, since
the sheaf of isomorphisms between the two paths in the
finite groupoid is finite \'etale. With such an
identification fixed the lifting conditions are closed
conditions on the finite local isomorphism sets in the proof
of Lemma~\ref{lem:joint-limit}. Local lifts suffice since
integral boundary data admit integral lifts at the good places
by the splitting above. Taking the image in the quotient by
the finite automorphism group gives the assertion.

The transition maps carry $C_{i+1}$ into $C_i$. Hence
$\lim_i C_i\ne\varnothing$. Applying the tower argument to
the path spaces gives a path in
$\mathcal J_2(\X)$. After transport along this path the two
objects agree on relative components at every stage, hence
in the homotopy fibre by Proposition~\ref{pr:joint-three-fibre}.
This proves injectivity. The topology is the limit topology
since every finite test factors at some stage. By
Lemma~\ref{lem:third-stage} the projections at the finite
stages are closed with compact fibres. Their inverse limit
has the same property. Indeed it is a closed subspace of the
product over $J_2(\X)$ of their pullbacks to $J_2(\X)$, and
one applies the product argument of Lemma~\ref{lem:finite-closed}.
Now use Proposition~\ref{pr:joint-compact}. Closedness and
continuity give~\eqref{eq:third-projection}.

For openness fix $i$ and an object $\xi$ of $\mathcal J_2(\X)$.
Write $M_l$ for its bands as in
Proposition~\ref{pr:joint-three-fibre}. The image of the
relative components at $l\ge i$ in those at $i$ is a coset,
after choosing an origin, of the annihilator of
\eq{\label{eq:third-stable}
     \ker\bigl(H^0(k,M_i^D)\longrightarrow H^0(k,M_l^D)\bigr).
}
This follows by duality of finite groups. The kernel depends
only on the image of $M_l\to M_i$. The latter stabilizes
for $l\ge j$ with $j$ independent of $\xi$. In fact take a
geometric point on each geometric component of $\X$ and
stabilize the images on $\pi_3$ at these finitely many points.
The geometric section of $P_2\X$ underlying $\xi$ is joined
to one of them by a path, as in the proof of
Proposition~\ref{pr:joint-higher-lift}. Transport identifies
the systems of bands on geometric stalks, giving the assertion.

Consequently the images of the relative components stabilize
at $j$ and give the image from the limit, by finiteness.
For an open $W\subset J_{a_i}(\X)$, the image by $\rho_\X$
of its inverse image is therefore the pullback from
$J_{b_j}(\X)$ of the image of
\eqn{
                 W\times_{J_{a_i}(\X)} J_{a_j}(\X).
}
Indeed over a prescribed object at $b_j$ we may transport
a representative at $a_j$ along the identifying path before
using stabilization. Apply Lemma~\ref{lem:third-stage}.
}

In particular~\eqref{eq:joint-criterion} holds for
$\delta_{3,\X}$ with arbitrary finite types as tests. Indeed
use Lemma~\ref{lem:third-stage} and the open quotient in
\eqref{eq:joint-stage}.

\subsubsection{Finiteness of the third obstruction}

\lemm{\label{lem:third-weight}
Let $\mathcal Y$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over a number field $K$
with $\pi_1^{\et}(\bar{\mathcal Y})=1$. Put
$B=\widehat{\rm Et}(\bar{\mathcal Y})$. For every $d\ge1$ the group
\eq{\label{eq:third-bounded}
 \sum_{[L:K]\le d}
 \Hom_{\rm cont}(\pi_3 B,\Q/\Z(1))^{\Gal(\kb/L)}
}
is finite, where $L$ runs through the extensions of $K$ in
$\kb$. Here we take $\kb$ also as an algebraic closure of $K$.
}
\pf{
Since $B$ is simply connected, the action on its higher homotopy
groups is independent of paths. Put $A_\ell=\Q_\ell/\Z_\ell$,
$P=\pi_2 B$ and $D_\ell=\Hom_{\rm cont}(\pi_3 B,A_\ell)$.
We first consider the untwisted groups. The third Postnikov
fibration gives an exact sequence
\eq{\label{eq:third-weight}
 H^3(B,A_\ell)\longrightarrow D_\ell\longrightarrow
                  H^4(B^2P,A_\ell).
}
Indeed take the fibres over the first truncations of pointed
connected finite stages of $B$. They still represent $B$.
Use the low degree sequences of the third truncations with
finite coefficients and take filtered colimits. Similarly
$\Hom_{\rm cont}(P,A_\ell)=H^2(B,A_\ell)$.

For $i=2,3$ we claim that $H^i(B,A_\ell)$ is cofinitely
generated over $\Z_\ell$ and, for $i=2$, is divisible for
almost all $\ell$.
Moreover at a good finite place $v$ of $K$, of norm $q$ and
residue characteristic $p$, there are nonzero $f_i\in\Z[t]$
independent of $\ell\ne p$ such that
\eq{\label{eq:third-polynomial}
 f_i(F_v)H^i(B,A_\ell)=0,\qquad
     |\alpha|\ge q^{i/2}\quad(f_i(\alpha)=0),
}
where $F_v$ is a lift of geometric Frobenius.

In fact by Lemma~\ref{lem:cohdes-atlases}, off a closed substack
of codimension at least two we may use the open $U$ of a
projective bundle with complement of codimension at least
three, $U$ a smooth quasi-projective variety. Here we remove
the images of the centres of the nontrivial blowups. By purity
and the projective bundle formula
\eqn{
       H^i(B,A_\ell)\longrightarrow H^i(\bar U,A_\ell)
}
is injective for $i=2,3$ and is a split injection for $i=2$.
For $U$ use comparison with singular cohomology. In each
degree the $\Z_\ell$-cohomology is finitely generated and its
torsion is killed by one integer independent of $\ell$, since
$U(\C)$ has finite CW type. Now use
\eqn{
 0\to H^i(\bar U,\Z_\ell)\otimes A_\ell
 \to H^i(\bar U,A_\ell)\to H^{i+1}(\bar U,\Z_\ell)_{\rm tors}\to0.
}

Take a smooth projective compactification of $U$ with strict
normal crossings boundary \cite{wlo05}. We can extend $K$
finitely throughout the proof, replacing $L$ by its compositum
with the new field. Take $v$ of good reduction for the
compactification and all boundary strata. For rational
$\ell$-adic coefficients the assertion on the polynomials
follows by smooth proper base change and
\cite[Th\'eor\`eme~1.6]{deligne74weil} for smooth projective
varieties. Removing successively the boundary components,
use the exact sequence for a smooth divisor $E\subset V$
\eqn{
 H^i(\bar V,\Q_\ell)\to H^i(\overline{V\setminus E},\Q_\ell)
                  \to H^{i-1}(\bar E,\Q_\ell)(-1).
}
The roots contributed by the last term have absolute value
at least $q^{(i+1)/2}$, by induction on the number of
components. Multiplying the polynomial for $U$ by the common
torsion exponent in degree $i+1$ gives~\eqref{eq:third-polynomial}.

Write $P_\ell$ for the pro-$\ell$ part of $P$, $T_\ell$ for its
torsion and $R_\ell=P_\ell/T_\ell$. Thus $R_\ell$ is finite
free over $\Z_\ell$, $T_\ell$ is finite and $T_\ell=0$ for
almost all $\ell$. We have a natural injection with finite
cokernel
\eq{\label{eq:third-quadratic}
 \operatorname{Sym}^2_{\Z_\ell}(R_\ell^*)\otimes A_\ell
    \longrightarrow H^4(B^2P,A_\ell),\qquad
 R_\ell^*=\Hom_{\rm cont}(R_\ell,\Z_\ell).
}
It is an isomorphism if $T_\ell=0$. To see this, the parts
prime to $\ell$ may be omitted by the path fibration and
the vanishing of their positive group cohomology. For
$R_\ell=\Z_\ell^r$ use, as in Theorem~\ref{th:joint-line},
\eqn{
 B^2\Z^r\xrightarrow{\ell^a} B^2\Z^r\to B^2(\Z/\ell^a)^r.
}
Pullback in degree four with coefficients $\Z/\ell^b$ from
the base to the middle term is injective by the same spectral
sequence. For $a\ge b$ it is surjective since it is so in
degree two and the products generate. Taking colimits gives
the assertion by cup product. Finally split $P_\ell\to R_\ell$
as profinite groups. The positive integral homology groups
of $B^2T_\ell$ are finite, by finite type and the path
fibration with rational coefficients. In the spectral sequence
of the product with $B^2R_\ell$ the terms in total degree four
of positive fibre degree are therefore finite. Indeed take
filtered colimits over the finite quotients of $R_\ell$.
Only degrees at most two on the base occur in these terms
since $H^1(B^2T_\ell,A_\ell)=0$, and in these degrees the
cohomology with finite coefficients is finite. This proves
\eqref{eq:third-quadratic}. The map itself is independent of
the splitting.

By~\eqref{eq:third-polynomial}, $f_2(F_v)$ annihilates
$R_\ell^*$, by taking Tate modules. Thus on the left
of~\eqref{eq:third-quadratic} we may use a polynomial whose
roots are products of two roots of $f_2$. Indeed take the
characteristic polynomial of the tensor square of a companion
matrix of the monic associate of $f_2$ over $\Q$, and clear
denominators. The tensor module over $\Q_\ell$ is a quotient
of a sum of copies of that tensor square as a Frobenius
module. Multiply also by the orders of the finitely many
nonzero cokernels in~\eqref{eq:third-quadratic}.
By~\eqref{eq:third-weight} every $D_\ell$ is cofinitely
generated and there is one nonzero $f\in\Z[t]$ annihilating
$D_\ell$ at $F_v$ for all $\ell\ne p$, all of whose roots
have absolute value strictly greater than $q$.

Put $m=d!$. Since $F_v$ permutes the embeddings of each
$L$, every character in~\eqref{eq:third-bounded} is fixed by
$F_v^m$. The corresponding element of the untwisted group
$D_\ell$, $\ell\ne p$, is therefore killed by both $f(F_v)$
and $F_v^m-q^m$, hence by the nonzero integer
\eqn{
                     \operatorname{Res}_t(f(t),t^m-q^m).
}
Using a second good place of different residue
characteristic gives a common exponent for all $\ell$.
Cofinite generation now proves the lemma.
}

\thm{[Finiteness of the third obstruction, cf.~Theorem~\ref{th:intro-third-finite}]\label{th:third-finite}
Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ with
$\Pi=\pi_1^{\et}(\bar\X)$ finite. Fix $d\ge1$.
For $[l:k]\le d$ the cardinalities of all fibres of
$\rho_{\X_l}:J_3(\X_l)\to J_2(\X_l)$ are bounded by a constant
depending only on $\X$ and $d$. The same bound holds for the
relative components before dividing by loops.

More precisely, there exists a single finite
$3$-type test $a:\X\to Q$ over $k$ such that, putting
$b:\X\to B=\tau_{\le2}Q$, we have
\eq{\label{eq:third-recovery}
 J_3(\X_l)\xra{\sim}
 \pi_0\bigl(\mathcal J_2(\X_l)
      \times^h_{\mathcal J_{b_l}(\X_l)}
                      \mathcal J_{a_l}(\X_l)\bigr)
                  \qquad([l:k]\le d).
}
The map is bijective also on relative components over every
object of $\mathcal J_2(\X_l)$. We can take a tower
$(b_h:\X\to B_h)$ representing $P_2\X$ over $B$ such that
for the induced tests $c_h:\X\to B_h\times^h_B Q$ we have
a homeomorphism
\eq{\label{eq:third-one-tower}
            J_3(\X_l)\xra{\sim}\lim_h J_{(c_h)_l}(\X_l).
}
On a dense open of $J_2(\X)$ the map $\rho_\X$ is a finite
covering.

For arbitrary $\Pi$ put $\Delta=\pi_1^{\et}(\X,\bar x)$ and
$D=\Hom_{\rm cont}(\pi_3(\bar\X,\bar x),\Q/\Z(1))$. Let
$C_d\subseteq D$ be the $\Delta$-submodule generated by
\eqn{
 D_s^{\Gamma_l},\qquad [l:k]\le d,\qquad
                \xi=(x,s,\lambda)\in\mathcal J_2(\X_l),
}
using all $l\subseteq\kb$ and transport to $\bar x$.
Here $D_s$ denotes $D$ with the action of
$\Gamma_l=\Gal(\kb/l)$ given by $s$.
In forming $C_d$ one may restrict $[\xi]$ for each $l$
to any dense subset of $J_2(\X_l)$.
All the conclusions hold if $C_d$ is finite. Conversely,
finiteness of $C_d$ is necessary even for a single finite
test inducing injections on the relative components for
all these objects.
}
\pf{
First let $\Pi$ be finite. Take a finite extension $K/k$
over which the pointed geometric
universal cover $\mathcal Y\to\X_K$ is defined with a rational
base point. This is possible by finite presentation. By
Lemma~\ref{lem:joint-base-change} it induces an isomorphism
on geometric $\pi_3$. Use the action of $\Gal(\kb/K)$ given
by this point on $D$.

Take $\xi=(x,s,\lambda)\in\mathcal J_2(\X_l)$. By
Theorem~\ref{th:continuous-type} and transport to the base
point, $s$ induces a section of the arithmetic fundamental
group over $l$. The action on the third homotopy group is
obtained by this section, since its band is a local system.
Over $Kl$ the two sections differ by a cocycle in $\Pi$.
They agree over some $L/Kl$ of degree at most $|\Pi|$.
Indeed take the stabilizer of the identity in $\Pi$ for the
action twisted by the cocycle. Thus, writing
$D_s$ for $D$ with the action given by $s$, all the groups
\eqn{
 \varinjlim_h H^0(l,M_h^D)=D_s^{\Gal(\kb/l)}
}
are contained in the one finite subgroup $C\subset D$ of
Lemma~\ref{lem:third-weight} for $\mathcal Y/K$ and $d|\Pi|$.
Here $M_h$ are the bands in Proposition~\ref{pr:joint-three-fibre}
over $l$. The equality follows by taking continuous characters
at the finite stages. Invariants commute with these filtered
colimits since the orbit of each representative is finite.
The same argument works for all choices of transport.
Conjugation permutes the fields, sections and adelic data,
so $C_d\subseteq C$.

For arbitrary $\Pi$ the displayed colimit still computes
$D_s^{\Gamma_l}$. Take $\chi\in D_s^{\Gamma_l}$. Its
$\Delta$-orbit generates a finite module $A$, since $\chi$
is represented at a finite stage. Let $F$ be the image of
$\Delta$ in $\Aut(A)$. The test $\X\to BF$ classifying this
quotient has locally constant global value in $H^1(l,F)$
on $J_2(\X_l)$ by~\eqref{eq:joint-stage}. Thus on any dense
subset we find a section inducing the same homomorphism
$\Gamma_l\to F$ up to conjugation by $F$. Its invariants
in $A$ contain a $\Delta$-translate of $\chi$. This proves
the assertion on dense subsets.

For a finite $3$-type test $a:\X\to Q$ let $I_a$
be the pullback of the third band by $\tau_{\le2}a$.
On relative components the map on differences is dual to
\eqn{
 H^0(l,s^*I_a^D)\longrightarrow D_s^{\Gamma_l}
}
by Proposition~\ref{pr:joint-three-fibre}. Thus injectivity
on relative components implies surjectivity here, since
$\Q/\Z$ is an injective cogenerator. After transport every
such character belongs to the finite $\Delta$-submodule
$\im((I_a^D)_{\bar x}\to D)$. This proves necessity.

Suppose now that $C_d$ is finite. Proposition~\ref{pr:joint-three-fibre}
gives the bound $|C_d|$.

Take a tower $(Q_h)$ for $P_3\X$ over $k$ and put
$B_h=\tau_{\le2}Q_h$. Choose $i$ such that the image of
the dual of the third band at the geometric base point
contains $C_d$. Indeed each character factors through the
image at a finite stage and extends to the whole band
there by divisibility. As in~\eqref{eq:third-stable} choose $j\ge i$
such that the image of $\pi_3 Q_j\to\pi_3 Q_i$ at this
point is the stable image. Put $B=B_j$ and let $I$ be the
image local system on $B$ of the map
\eqn{
               \pi_3 Q_j\longrightarrow(\pi_3 Q_i)|_B .
}
Push out $Q_j\to B$ along the surjection of bands onto $I$.
Indeed this Postnikov fibration is a torsor under
$B^3(\pi_3 Q_j)$ over $B$. Locally a choice of origin
identifies it with its group and two choices differ by
translation, since a pointed self-equivalence inducing the
identity on the band is unique up to contractible choice.
Extending the group to $B^3 I$ gives a finite $3$-type
$Q\to B$ with second truncation $B$ and a map $Q_j\to Q$.
Take the resulting test $a$.

On the geometric stalk $\pi_3\widehat{\rm Et}(\bar\X)\to I$
is onto by stabilization. Hence $I^D$ injects into $D$ with
image containing $C_d$. After transport to any $s$ as above
we obtain
\eqn{
      H^0(l,s^*I^D)\xra{\sim}D_s^{\Gal(\kb/l)}.
}
Here we also write $s$ for its image in $B(l)$. By duality
this gives the bijection on relative components. Taking
orbits under the same group of loops in $\mathcal J_2(\X_l)$
gives~\eqref{eq:third-recovery}. In particular the path in
the homotopy pullback is retained before taking components.

For~\eqref{eq:third-one-tower} the tower
$(B_h)_l$, $h\ge j$, represents $P_2\X_l$ by~\eqref{eq:geometric-type}
and conservativity. Since global and adelic sections preserve
finite limits, so does $a_l\mpt\mathcal J_{a_l}(\X_l)$ in
spaces over $\mathbf X_l(\A_l)$ by base change along evaluation.
Applying this to $B_h\times^h_B Q$ and taking the limit gives
the homotopy pullback in~\eqref{eq:third-recovery},
\eqn{
 \lim_{h\ge j}\mathcal J_{(c_h)_l}(\X_l)
 \simeq\mathcal J_2(\X_l)\times^h_{\mathcal J_{b_l}(\X_l)}
                             \mathcal J_{a_l}(\X_l).
}
Its components surject onto the limit of components by
the tower argument of Lemma~\ref{lem:joint-limit}.
For injectivity use the
compact sets of path classes at $(b_h)_l$ lifting to paths
between the two given objects at $(c_h)_l$, as in
Theorem~\ref{th:third-topology}. We obtain a path in
$\mathcal J_2(\X_l)$ lifting at every stage. After transport
the two objects agree on relative components, since the
relative fibres of this tower are constant, given by
$\mathcal J_{a_l}(\X_l)\to\mathcal J_{b_l}(\X_l)$.
This proves bijectivity. Over every compact adelic subset
the continuous bijection is a homeomorphism by compactness
in Theorem~\ref{th:third-topology} and Hausdorffness in
Lemma~\ref{lem:third-stage}. This suffices since the target
is first countable, being a countable limit of open
quotients of the adelic charts in~\eqref{eq:joint-stage}.
Indeed a convergent sequence together with its limit has
compact adelic projection.

By Theorem~\ref{th:third-topology} the map $\rho_\X$ is open
and closed between Hausdorff spaces. The loci where the
fibre has at least $r$ points are open, by taking disjoint
open neighbourhoods of $r$ lifts. Remove the boundaries of
these finitely many distinct opens. The degree is then
locally constant. Shrinking about a point of the base, the
disjoint neighbourhoods of all its lifts each map openly
and bijectively onto the neighbourhood of the point.
}

\cor{\label{cor:third-density-test}
Suppose $\delta_\X(U)$ is dense in $J_2(\X)$ for some
$U\subseteq\X(k)$. At $u\in U$ write $M_i$ for the bands
of Proposition~\ref{pr:joint-three-fibre} at $\delta_\X(u)$.
Suppose for each $u$ there is a morphism
$f:(\mathcal V,v)\to(\X,u)$ over $k$ with $v\in\mathcal V(k)$
and
\eqn{
 \rho_{\mathcal V}^{-1}(\delta_{2,\mathcal V}(v))
    \subseteq\ol{\delta_{3,\mathcal V}(\mathcal V(k))},
}
such that
\eqn{
 \varinjlim_i H^0(k,M_i^D)\longrightarrow
                      \varinjlim_j H^0(k,N_j^D)
}
is injective, where $N_j$ are the corresponding bands at
$v$. Then $\delta_{3,\X}$ has dense image. In particular
it suffices that the group on the left vanish for every
$u\in U$.
}
\pf{
The map is given by pullback of characters on the third
homotopy groups at the two points. Taking the dual with
values in $\Q/\Z$ gives a surjection, since $\Q/\Z$ is
injective. With the diagonal lifts as origins this is the
map on relative components in
Proposition~\ref{pr:joint-three-fibre}. Thus every point
over $\delta_\X(u)$ is the image of a point over
$\delta_{2,\mathcal V}(v)$, hence belongs to
$\ol{\delta_{3,\X}(\X(k))}$. The union of these
fibres is dense by openness in Theorem~\ref{th:third-topology}.
For the last assertion take $\mathcal V=\Spec k$.
}

\subsubsection{The relative class and the action of loops}

Let $\X$ be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$. Fix a geometric
point $\bar x$, write $\Delta=\pi_1^{\et}(\X,\bar x)$ and put
$T_j=\pi_j(\bar\X,\bar x)$ for $j\ge2$. Consider the discrete
$\Delta$-module
\eq{\label{eq:third-character-module}
 D=\Hom_{\rm cont}(T_3,\Q/\Z(1)),\qquad
 D[\ell^b]=\operatorname{Prim}H^1B^2 A_{\Z/\ell^b}(\bar\X,\bar x)
                                \otimes_{\Z/\ell^b}\mu_{\ell^b}.
}
The second equality follows from Theorem~\ref{th:bar-characters},
compatibly with transport. We shall compute the action of loops
in Proposition~\ref{pr:joint-three-fibre}. For Poitou--Tate
duality in the homotopy fibre of localization
compare \cite[Lemma~3.13 and Examples~3.16 and~3.27]{pri20reciprocity}.

For a finite abelian local system $I$ on $P_1\X$ we use relative
cohomology for the map $P\X\to P_2\X$, with coefficients
pulled back from $P_1\X$. Thus a class of degree four is
represented by a section of $B^4 I$ over $P_2\X$ together
with a null homotopy on $P\X$. We take the filtered colimit
over finite stages carrying $I$.

\lemm{\label{lem:relative-third-class}
We have natural identifications
\eq{\label{eq:relative-third-class}
 H^j(P_2\X,P\X;I)=
 \begin{cases}
  0 & j<4,\\
  \Hom_{\Delta,\rm cont}(T_3,I_{\bar x}) & j=4 .
 \end{cases}
}
In particular the space of the above pairs is discrete up to
equivalence.
}
\pf{
At a finite stage $Q$ put $B=\tau_{\le2}Q$. Over a geometric
point of $B$ the fibre $F$ of $Q\to B$ is $2$-connected.
The fibre of the map on cochains from the point to $F$
has no cohomology below degree four and in degree four gives
\eqn{
           H^3(F,I)=\Hom(\pi_3 Q,I)
}
at this point by Hurewicz. Taking sections over $B$ therefore
gives in degree four the morphisms of local systems from
$\pi_3 Q$ to $I$. Equivalently, the sheaf of pairs in degree
four has discrete fibres with these values. This description
commutes with pullback. On passing to the colimit the morphisms
are the continuous equivariant homomorphisms in
\eqref{eq:relative-third-class}. Indeed a map to a finite group
factors through the stable image at a finite stage. Take a
higher stage at which the images on components and on the
first and third homotopy groups have stabilized. Precomposing
with the map from its third homotopy group to the stable
image gives the required equivariant homomorphism. Here we use
Theorem~\ref{th:continuous-type}, or equivalently apply the
calculation to finite spaces over the $BG_L$ there.
Two maps agreeing on the limit agree after refinement by the
same stabilization.
}

In particular for $R=\Z/\ell^b$ and a local system $I$ killed
by $\ell^b$ we have
\eqn{
 H^4(P_2\X,P\X;I)\simeq
 \left(\operatorname{Prim} H^1 B^2 A_R(\bar\X,\bar x)
                        \otimes_R I_{\bar x}\right)^\Delta
}
when $I_{\bar x}$ is free over $R$. Indeed on the geometric
universal cover this is~\eqref{eq:bar-relative} for $n=2$,
and~\eqref{eq:relative-third-class} takes the invariants.
For arbitrary $I$ decompose its geometric stalk into cyclic
groups of prime power order. Use the coefficient ring
$\Z/\ell^a$ for each summand of order $\ell^a$ and the
natural identification with $\Hom_{\rm cont}(T_3,I_{\bar x})$
on the direct sum before taking invariants.

Let $C$ run through the finite $\Delta$-submodules of $D$.
They exhaust $D$ since each character has finite order and
finite orbit, being represented at a finite stage.
Put $I=C^D$, the Cartier dual viewed
as a local system on $P_1\X$. Evaluation $T_3\to I_{\bar x}$
is surjective by duality. Denote the corresponding relative
class by
\eqn{
              \kappa_C\in H^4(P_2\X,P\X;I).
}
We work over $k$. Over a finite extension $l/k$ we take
the restriction of the same class.
For $\xi=(x,s,\lambda)\in\mathcal J_2(\X)$
put $I_s=s^*I$ and
\eqn{
 K_{C,s}=\operatorname{fib}_0\bigl(B^4 I_s(k)\to B^4 I_s(\Ak)\bigr),
       \qquad G_{C,s}=H^0(k,I_s^D)^\vee .
}
Evaluation at $s$ gives a section of $B^4 I_s$ over $k$.
Its adelic image has a path to zero, first by $\lambda$ and
then by the null homotopy in $\kappa_C$ evaluated at $x$.
This defines a point $a_C(\xi)\in K_{C,s}$. These points are
functorial in paths of $\xi$, with transport on $I_s$.

\thm{[cf.~Theorem~\ref{th:intro-third-loops}]\label{th:third-loop-class}
The space $K_{C,s}$ is connected with $\pi_1 K_{C,s}=G_{C,s}$. Over
$\mathcal J_2(\X)$ the relative components of $\mathcal J_3(\X)$
form the torsor
\eq{\label{eq:relative-third-paths}
      \xi\longmapsto
      \lim_C\pi_0\operatorname{Path}_{K_{C,s}}(0,a_C(\xi))
}
under $G_s=(D_s^\Gamma)^\vee$. Choosing a compatible
family $p$ of path classes and putting $t_\gamma=\gamma(p)-p$,
we have
\eq{\label{eq:third-affine-loops}
 \rho_\X^{-1}([\xi])\simeq
 G_s/\bigl(g\sim\gamma_*g+t_\gamma,\quad
             \gamma\in\pi_1(\mathcal J_2(\X),\xi)\bigr).
}
If $C_d$ of Theorem~\ref{th:third-finite} is finite, we
may use the single class $\kappa_{C_d}$ over all extensions
of degree at most $d$.
}
\pf{
Localization in degrees three and four is an isomorphism
onto the sum at the real places. Hence $K_{C,s}$ is connected
and Poitou--Tate identifies its fundamental group with
$G_{C,s}$ as in the proof of Theorem~\ref{th:joint-obstruction}.

Represent $\kappa_C$ at a finite stage by $b:\X\to B$ and a
section $h$ of $B^4 I$ on the finite $2$-type $B$, with a
null homotopy on $\X$. Let $Q\to B$ be the space of paths
from zero to $h$ in $B^4 I$. The null homotopy gives a test
$\X\to Q$. Its map on geometric third homotopy groups is
evaluation, by restriction to the fibre used in
Lemma~\ref{lem:relative-third-class}. We use the transgression
sign corresponding to paths from zero to $h$.

Over $\xi$ a lift at this test consists of a global path
from zero to $h(s)$ and an identification of its localization
with the path prescribed by $x$ and $\lambda$. This is
precisely a path from zero to $a_C(\xi)$ in $K_{C,s}$.

For $C\subseteq C'$ the map $(C')^D\to C^D$ carries
$\kappa_{C'}$ to $\kappa_C$ compatibly with composition,
by discreteness in Lemma~\ref{lem:relative-third-class}.
Thus the maps to these path torsors are compatible.
By Proposition~\ref{pr:joint-three-fibre} the map on differences
from the full relative components to those at this test is
dual to
\eqn{
        H^0(k,I_s^D)= C_s^\Gamma\hookrightarrow D_s^\Gamma ,
}
where $C_s$ denotes $C$ with the action given by $s$.
Since $\bigcup_C C_s^\Gamma=D_s^\Gamma$, on passing to
the limit the map on differences is an isomorphism
$G_s\simeq\lim_C G_{C,s}$. This proves the bijection
in~\eqref{eq:relative-third-paths}, compatibly with paths.
Taking orbits on this limit gives~\eqref{eq:third-affine-loops}.
Changing $p$ changes $t$ by a coboundary. Over $l$ with
$[l:k]\le d$ the same proof works with $C_d$ alone when
it is finite, since $(C_d)_s^{\Gamma_l}=D_s^{\Gamma_l}$.
}

Suppose now that $\pi_1^{\et}(\bar\X)=1$. Thus $T_j$ is a
$\Gamma$-module independently of paths. Take $d=1$ and
suppose $J_2(\X)\ne\varnothing$. Then $C_1=D^\Gamma$,
we write $\kappa=\kappa_{C_1}$, and the
action in~\eqref{eq:third-affine-loops} is by translations.
For each real place $v$ choose a complex conjugation $c_v$.
Put
\eq{\label{eq:third-real-characters}
 C_\X^+=\{\chi\in D^\Gamma:
      \chi([u,c_vu])=0\text{ for all }u\in T_2,\ v\text{ real}\},
}
where the brackets denote Whitehead products. This group is
independent of the choices. We identify $\mu_2$ with
$\frac12\Z/\Z$.

\prop{\label{pr:third-real-norm}
For a real place $v$ the boundary map
\eqn{
 H^0(k_v,T_2)=\pi_2((P_2\X)(k_v),s_v)
 \longrightarrow\pi_1(\mathcal J_2(\X),\xi)
 \xrightarrow{\ t\ }(D^\Gamma)^\vee
}
takes $u+c_vu$ to the character
$\chi\mapsto\chi([u,c_vu])$. In particular the action on
$J_3(\X)$ of Lemma~\ref{lem:third-translations} factors
through $(C_\X^+)^\vee$.
}
\pf{
Put $c=c_v$. Take $\chi$ killed by $m$ and push $\kappa$
out to $\mu_m$ by $\chi$. By~\eqref{eq:relative-third-paths}
the pairing of the translation with $\chi$ is obtained by
applying the local class of degree four to the given sphere
and taking the invariant in $H^2(\R,\mu_m)$. Indeed the
sphere changes the identifying adelic path just at $v$,
and the boundary from $\pi_2 B^4\mu_m(\Ak)$ to the fundamental
group of the localization fibre is the map used in
Poitou--Tate. Transport by $\lambda_v$ allows us to base
the sphere at $x_v$.

Write $S=S^2$. Give $S\times S$ the involution interchanging
the factors. We have an equivariant map of pairs
\eqn{
       (S\times S,S\vee S)\longrightarrow
              (P_2\bar\X,P\bar\X)
}
in the sense of homotopy coherent actions, with base point
given by $x_v$. On the wedge take $u$ and its conjugate,
using that the wedge is induced from one sphere. The
extension to the product on the second type is unique up
to contractible choice, since the product is obtained by
attaching a $4$-cell. Indeed restriction of the pointed
mapping spaces into a $2$-type is an equivalence, hence so
is restriction on homotopy fixed points. One may make this
construction at the finite stages and pass to the limit.
On the fixed diagonal we obtain the required sphere since
its geometric class is $u+cu$.

The relative equivariant class on this pair is determined
by its geometric value, since relative cohomology vanishes
below degree four. This value is $a=\chi([u,cu])$ up to
sign by the attaching map of the top cell. It belongs to
$\mu_m^c$ since the Whitehead product in these degrees is
symmetric. The smash product $S\wedge S$ is the one-point
compactification of the sum of a trivial real plane and two
copies of the sign representation. The diagonal is the
inclusion of the fixed plane. By the Thom isomorphism the
restriction of the integral Thom class is the product of
the generator on $S$ and the Euler class of the sign plane.
The latter is the generator of $H^2(\langle c\rangle,\Z)$,
being the first Chern class of the nontrivial complex
character. Changing coefficients by $1\mapsto a$ gives
$a$ in
\eqn{
 H^2(\R,\mu_m)=\mu_m^c/(1+c)\mu_m=\mu_m^c .
}
Its invariant is $0$ or $1/2$, independently of the sign.
This proves the formula. The translations obtained in this
way fix every absolute component. Their common annihilator
is~\eqref{eq:third-real-characters}, proving the last assertion.
}

\thm{[cf.~Theorem~\ref{th:intro-third-loops}]\label{th:third-loop-bound}
Assume in addition~\eqref{eq:cover-fin}. Put
$e=\exp\Br\bar\X$ and let $N$ be a common multiple of the
exponents of the geometric stabilizers. For
$L=T_2/T_{2,\mathrm{tors}}$ put $\epsilon=1$ if $L^{c_v}=0$
at every real place, and $\epsilon=2$ otherwise. Put
$\epsilon^+=1$ if
\eq{\label{eq:third-norm-condition}
             L^{c_v}=(1+c_v)L\qquad(v\text{ real}),
}
and $\epsilon^+=2$ otherwise. Let $H_\xi$ be the subgroup
of translations in~\eqref{eq:third-affine-loops} and
$B=(C_\X^+)^\perp\subseteq(D^\Gamma)^\vee$. Then
\eqn{
 B\subseteq H_\xi,\qquad \epsilon eN H_\xi=0,\qquad
                 \epsilon^+ eN(H_\xi/B)=0 .
}
In particular, if $\gcd(\epsilon^+ eN,|C_\X^+|)=1$, then
$\rho_\X$ is a finite covering, a torsor under
$(C_\X^+)^\vee$. This applies to algebraic spaces with
$\Br\bar\X=0$ satisfying~\eqref{eq:third-norm-condition}.
Over a totally imaginary field the degree under the
coprimality hypothesis is $|D^\Gamma|$.
}
\pf{
By Kummer and Hurewicz we have an exact sequence
\eqn{
 0\to(\Br\bar\X)^D\to T_2\to
 L=\Hom(\Pic\bar\X,\widehat\Z(1))\to0 .
}
Indeed take the direct limit in the Kummer sequences to
compute $\Hom_{\rm cont}(T_2,\Q/\Z(1))$, then dualize.
The Picard group is a lattice by simple connectedness
and~\eqref{eq:cover-fin}.

For a profinite module $T$ here put
\eqn{
 R(T)=\operatorname{fib}_0
       \bigl(B^2T(k)\to B^2T(\Ak)\bigr),
}
using inverse limits over the finite quotients. A loop at
$\xi$ raised to the $N$th power comes from $\pi_1 R(T_2)$.
Indeed its projection to $\mathbf X(\Ak)$ is trivial on
path classes. The fibre at $x$ is identified with $R(T_2)$
by $s$ and $\lambda$. Indeed at each stage of the pointed
second type take the fibre over the image of $s$ in the
first truncation. Since $P_1\X=*$ this gives the same
pro-object, now represented by pointed simply connected
$2$-types, hence $(P_2\X,s)\simeq B^2T_2$. Multiplication
by $e$ on $T_2$ factors through the equivariant map
$j:L\to T_2$ sending an element to $e$ times any lift.

We claim that localization on $H^1(k,L)$ is injective.
We may pass to a finite extension splitting $\Pic\bar\X$,
since $L$ has no invariants there. It suffices to consider
$\Z_\ell(1)$. For a locally trivial continuous cocycle $z$
and the cyclotomic character $\chi_\ell$ we have
\eqn{
       z(g)\in(\chi_\ell(g)-1)\Z_\ell\qquad(g\in\Gamma).
}
Indeed this is a closed conjugacy invariant condition and
holds by Chebotarev on each finite quotient through which
the data modulo $\ell^a$ factor. Thus $z$ factors through
the cyclotomic image. Subtract a coboundary to make it zero
at one element of character different from one. Commutativity
then gives $z=0$.

Consequently $\pi_1 R(L)$ is generated by the images of
$\prod_{v\mid\infty}H^0(k_v,L)$. In fact $\pi_1 B^2L(k)$
is continuous $H^1$ since the degree zero groups at finite
stages are finite. Adelic $\pi_2$ is the product of the
local invariants, since unramified invariants agree with
local invariants at good places at each stage. At finite
places they vanish in the limit by the cyclotomic action.
After mapping back to $T_2$ the translations from complex
places vanish and those from real places are killed by two,
by the local $H^2$ calculation in
Proposition~\ref{pr:third-real-norm}. This gives the bound
for $H_\xi$. By the same proposition the translations
of norms generate $B$ at every $\xi$. In particular $B\subseteq H_\xi$. Under~\eqref{eq:third-norm-condition}
we have $j(L^{c_v})\subseteq(1+c_v)T_2$. Thus
\eqn{
                        eNH_\xi\subseteq B\subseteq H_\xi,
}
which proves the second bound.

Since $H_\xi/B$ is a subgroup of $(C_\X^+)^\vee$,
coprimality gives $H_\xi=B$ for every $\xi$. The induced action
on each fibre is simply transitive. It is continuous by
Lemma~\ref{lem:third-translations}. Since $\rho_\X$ is open
by Theorem~\ref{th:third-topology}, disjoint translates of
a sufficiently small open about a lift give the covering.
For the variety in Theorem~\ref{th:intro-third-loops} use
geometric simple connectedness and Lemma~\ref{lem:rc-fin}.
Under either archimedean hypothesis the real invariants
of $T_2$ vanish, so $C_X^+=D^\Gamma$.
}

\eg{\label{eg:third-real-blowup}
Let $K/k$ be a quadratic extension and let $X$ be the blowup
of $\Res_{K/k}\PP^1$ at the rational point $\infty$.
This is a smooth projective $k$-rational surface.
Put $w_F=|\mu(F)|$ for a number field $F$. Over every
$\xi\in\mathcal J_2(X)$ there are $w_K^2w_k$ relative
components. If some real place becomes complex in $K$,
the fibre of $\rho_X$ has $w_K^2w_k/2$ elements.

Indeed $\bar X$ is the blowup of $\PP^1\times\PP^1$ at
one point. Write $x,y$ for the ruling classes and $d$ for
the exceptional class. Its geometric Brauer group is zero.
In particular $T_2$ is the dual of this Picard lattice
twisted by $\widehat\Z(1)$. By~\eqref{eq:relative-third-class}
over $\kb$ and $H^3(\bar X,\Q/\Z(1))=0$, $D$ is the kernel of
\eqn{
 H^4(P_2\bar X,\Q/\Z(1))\to H^4(\bar X,\Q/\Z(1)).
}
By~\eqref{eq:third-quadratic} the source is the sum of six
copies of $\Q/\Z(-1)$ indexed by the quadratic monomials.
Products here are taken at finite level before passing to
the limit. Since $xy=-d^2$ is the class of a point, the
kernel has the five summands
\eqn{
                  x^2,\quad y^2,\quad xd,\quad yd,\quad xy+d^2 .
}
On the Picard lattice the nontrivial element of $\Gal(K/k)$
interchanges $x,y$ and fixes $d$. Each of the first two pairs
therefore contributes $|\bigl(\Q/\Z(-1)\bigr)^{\Gamma_K}|=w_K$
to the order of the invariant group, and the last summand
contributes $w_k$.

At a real place split in $K$ the invariants of $T_2$ vanish.
At a real place becoming complex, choose a generator of
$\widehat\Z(1)$ and let $u$ be dual to $x$. Then $c_vu$ is
minus the vector dual to $y$ and $u+c_vu$ generates the
invariants topologically. In the calculation on
$S^2\times S^2$ in Proposition~\ref{pr:third-real-norm}
only the mixed term $xy$ evaluates nontrivially on the top
cell, with coefficient $-1$. Thus the translation is
nonzero on the character of order two in the last summand,
and zero on both pairs. It is the same at every such place.
Theorem~\ref{th:third-loop-bound} gives the result.

For $k=\Q$, $K=\Q(\sqrt{-1})$ the two cardinalities are
$32$ and $16$. On $X^r$ they are $32^r$ and $16^r$ by
the product formulas of Theorems~\ref{th:proper-homotopy}
and~\ref{th:proper-two}, using also
Theorem~\ref{th:joint-truncation}. The diagonal is dense in
$J_3(X^r)$ by Theorem~\ref{th:third-retract}.
}

\eg{\label{eg:third-swap}
The degree in Theorem~\ref{th:third-finite} need not be
locally constant everywhere, even for a proper geometrically
rationally connected stack. Take a totally imaginary $k$,
$Y=\PP^1\times\PP^1$ and $\X=[Y/(\Z/2)]$ with the two
factors interchanged. Use Corollary~\ref{cor:rc-quotient}
for rational connectedness. Put $w=|\mu(k)|$. Consider the image
in $J_2(\X)$ of a diagonal rational point $(u,u)$ of $Y$.
The relative components there form the product of two sets
of $w$ elements by Proposition~\ref{pr:joint-three-fibre},
Theorem~\ref{th:joint-line} and the finite \'etale cover $Y$.
The swap fixes the diagonal lift and interchanges the two
factors. The absolute fibre has $w(w+1)/2$ elements.

Indeed $\mathcal J_2(Y)$ over $\mathcal J_2(\X)$ amounts to
a trivialization of the global $\Z/2$-torsor by
\eqref{eq:joint-bc}. Loops preserving it lift to
$\mathcal J_2(Y)$ and act trivially by
Theorem~\ref{th:third-loop-bound} on $Y$, since the relative
components are identified by the cover. The remaining loops
are represented modulo this kernel by the swap. Now vary the
point at one complex place off the diagonal, keeping the global
section and all other data fixed on $Y$. At this place the
path class on the second type of $Y$ is unique. The images
approach the original point by the local charts
of~\eqref{eq:joint-stage}. Every loop now preserves the
global trivialization, since at that place the object has
trivial automorphism group. Thus nearby fibres have $w^2$
elements.
}

\subsubsection{Descent for the higher truncations}

For $n=3,\infty$ denote by $\mathcal J_n^{\clobs}(\X)$ the
full subspace on $\ol{\delta_{n,\X}(\X(k))}$. We use the
notation of~\eqref{eq:sb-family}.

\thm{[Descent at higher truncations, cf.~Theorem~\ref{th:intro-joint-descent}]\label{th:third-descent}
\label{cor:third-cech}
Let $d\ge c\ge3$. In~\eqref{eq:sb-family} suppose that
the codimension in each geometric fibre is at least $c$.
For $2\le n\le 2c-2$ we have, compatibly with base change
to smooth separated Deligne--Mumford stacks,
\al{
 P_n\mathcal V&\simeq
 P_n\X\times^h_{B^2\mu_d}B^2\widehat{\Z}(1),\notag\\
 \mathcal J_n(\mathcal V)&\simeq
 \mathcal J_n(\X)\times^h_{\mathcal J_2(\X)}
                       \mathcal J_2(\mathcal V).\label{eq:joint-range}
}
In the projective bundle case the first formula is
$P_n\mathcal V\simeq P_n\X\times B^2\widehat{\Z}(1)$.
In particular~\eqref{eq:joint-fibration} holds for
$\mathcal J_n$ in this range.

For $n=3,\infty$ we have
\eq{\label{eq:third-saturated}
 \mathcal J_n^{\clobs}(\mathcal V)\simeq
 \mathcal J_n(\mathcal V)\times^h_{\mathcal J_n(\X)}
                          \mathcal J_n^{\clobs}(\X).
}
The image of $J_n(\mathcal V)$ in $J_n(\X)$ is the inverse
image of~\eqref{eq:joint-split}. Formula~\eqref{eq:third-saturated}
holds also for a finite gerbe over a finite \'etale cover.
In this last case, writing $q:\mathcal V\to\X$ for the
projection, we have for $n=2,3,\infty$ and $A\subseteq\X(k)$
\eqn{
 \ol{\delta_{n,\mathcal V}(q^{-1}A)}
       =q_*^{-1}\bigl(\ol{\delta_{n,\X}(A)}\bigr),
}
where $q^{-1}A$ denotes the full inverse image in $\mathcal V(k)$.

Let $p:\mathcal V\to\X$ be a composite of the projections~\eqref{eq:cohdes-P}
of ranks at least three with complements of fibrewise
codimension at least three. Then for $n=2,3,\infty$
\eq{\label{eq:third-atlas-density}
 \ol{\delta_{n,\X}(\X(k))}=J_n(\X)
 \quad\Longleftrightarrow\quad
 \ol{\delta_{n,\mathcal V}(\mathcal V(k))}=J_n(\mathcal V).
}
For $n=2,3$ the \Cech\ nerve of $p$ computes both
$\mathcal J_n(\X)$ and $\mathcal J_n^{\clobs}(\X)$ by
geometric realization.
}

\pf{
We first prove the assertion on $P_n$. By purity on an
\'etale atlas cohomology with support in the complement
of $\mathcal V$ in $\mathcal P$ vanishes in degrees $<2c$
for finite locally constant coefficients. Indeed stratify
the complement by smooth locally closed substacks and use
localization. Thus restriction is an isomorphism through
degree $2c-2$ and injective in degree $2c-1$. Together with
purity for finite covers, successive Postnikov lifting gives
$P_n\mathcal V\simeq P_n\mathcal P$.

Let $\mathcal P=\PP_\X(E)$. We check the map given by the
projection and the roots of $\cO(-1)$ over $\kb$ by
Theorem~\ref{th:continuous-type}. As in the proof of
Theorem~\ref{th:proper-homotopy} we may use analytic homotopy
types and finite tests. Write $B$ for the analytic homotopy
type of $\X$. The map
\eqn{
        \mathcal P^{\rm an}\longrightarrow B\times K(\Z,2)
}
given by the first Chern class on the second factor induces
an equivalence through degree $2d-2$. Indeed on each fibre
it is $\mathbf{CP}^{d-1}\to\mathbf{CP}^\infty$ up to sign,
with homotopy fibre $S^{2d-1}$. The projective bundle is a
homotopy fibration by local triviality on charts and descent
as in~\eqref{eq:proper-homotopy}.

Choose compatible generators of the roots of unity. The Kummer
classes correspond to reduction of the Chern class modulo
$m$. For any finite local system $M$ of abelian groups on $B$
we have
\eqn{
 \varinjlim_m H^j(B\times K(\Z/m,2),M)
         \xrightarrow{\sim}H^j(B\times K(\Z,2),M).
}
Indeed the fibre of the reduction map on the second factor
is $K(\Z,2)$, with transition from $ml$ to $m$ given by
multiplication by $l$. In the Serre spectral sequences the
positive rows die in the colimit, since the map on the row
of degree $2i>0$ is induced by multiplication by $l^i$ on
$M$, and the odd rows vanish. The assertion follows in each
total degree. All local systems come from $B$ and the maps
induce isomorphisms on fundamental groups. By Postnikov
lifting this computes maps to all finite $n$-types. In this
calculation one can complete $B$ first, since for a finite
$n$-type $R$ the space $R^{K(\Z/m,2)}$ is again a finite
$n$-type. This proves the projective bundle formula.

For $\mathcal P$ arbitrary use the line bundle $N$ and the
diagram in the proof of Proposition~\ref{pr:joint-sb}. After
trivializing $D$ the map is the one just considered. The
same descent applies since $\operatorname{Map}(B^2\mu_m,R)$
is a finite $n$-type and totalization through degree $n+1$
suffices. Thus
\eqn{
        P_n\mathcal V\simeq P_n\X\times^h_{P_2\X}P_2\mathcal V .
}
Taking global and adelic sections gives~\eqref{eq:joint-range}
by~\eqref{eq:joint-space}. This also proves the assertions
on base change and on the image, using
Theorems~\ref{th:joint-descent} and~\ref{th:joint-truncation}.

It remains to prove~\eqref{eq:third-saturated} for $n=3$.
For a finite gerbe over a finite \'etale cover, use the proof
of Theorem~\ref{th:joint-density}(ii) with $R$ a finite
$3$-type. The dependent product $D$ is a finite $3$-type,
evaluation on the fibres is continuous by the path charts
of Section~\ref{sec:third-topology}, and the criterion
following Theorem~\ref{th:third-topology} applies.
For $n=2,3$ the same proof works with $A$ in place of
$\X(k)$. Indeed the global loops preserve the inverse image
of $A$ on each test fibre, and the evaluation
$\X_d\to\mathcal V_r$ is over $\X$. Hence the approximating
rational objects obtained by evaluation still lie over $A$.
The assertion for $n=\infty$ follows by truncation.

In the projective bundle case we again use the tests
$b:\X\to Q$ together with the $m$th roots of $\cO(-1)$,
now with $Q$ a finite $3$-type. They suffice by the first
formula of the theorem. As in Theorem~\ref{th:joint-descent}
the global value in $B^2\mu_m(k)$ is trivial by
Brauer--Hasse--Noether. Hence we have to approximate in
\eqn{
 \mathcal R=\sqrt[m]{\cO(-1)/(\mathcal V\times_\X\X_s)}
                  \longrightarrow\X_s,\qquad s\in Q(k).
}
Although $\X_s$ need no longer be a stack in groupoids,
the projection of a box about the given lift contains a
neighbourhood of $x_s$. On the charts of
Section~\ref{sec:third-topology} we keep the discrete path
class fixed and use openness of the smooth projection of
the root gerbe over the projective open. At all good places
apply Lemma~\ref{lem:integral-lines} and take an integral frame.
Since $x_s\in\rescl{\X_s(k)}$, take $u\in\X_s(k)$ in this
neighbourhood. At almost all places the identifications
with $u_v$ can be taken integral, by finiteness of the
diagonal of $\X$ and the splitting on unramified path
classes in Section~\ref{sec:third-topology}. Thus the box
pulls back to a nonempty open in the adelic points of
$\mathcal R_u$. This fibre is the same quotient of an open of
$E_u$ by $\Gm$ acting with weight $m$ as in
Theorem~\ref{th:joint-descent}. The argument there using
\cite[Proposition~2.1]{wang26positive} gives a rational point
in the box.

Finally, for a general $D$ lift to the gerbe of $\SL_d$-lifts
as in the proof of~\eqref{eq:joint-saturated}. This is possible by
\eqref{eq:joint-bc} since the global class of the gerbe
vanishes. The lift belongs to the closure by the finite
gerbe case. By base change we can combine it with the given
object on $\mathcal V$, apply the projective bundle case and
project back. The reverse inclusion follows by functoriality.

For a composite of the indicated projections, surjectivity
and~\eqref{eq:joint-saturated} for $n=2$, respectively
\eqref{eq:third-saturated} for $n=3,\infty$, give
\eqref{eq:third-atlas-density}. For $n=2,3$, apply the proof
of~\eqref{eq:joint-nerve}, using~\eqref{eq:joint-fibration}
and~\eqref{eq:joint-range} also on the iterated pullbacks.
}

\subsection{Torsors and cohomological descent}

\thm{[Descent by torsors, cf.~Theorem~\ref{th:intro-joint-torsors}]\label{th:joint-torsors}
Let $p:\mathcal Y\to\X$ be a torsor under a linear algebraic
$k$-group $G$. For every $\mathcal W\to\X$ and $n=2,\infty$
we have
\eqn{
 P_n\mathcal Y_{\mathcal W}\simeq
        P_n\mathcal Y\times^h_{P_n\X}P_n\mathcal W
}
and the same formula for $\mathcal J_n$. Moreover
\eq{\label{eq:joint-twists}
       \coprod_{\sigma\in H^1(k,G)} J_n(\mathcal Y_\sigma)
                        \longrightarrow J_n(\X)
}
is surjective. More generally, for a morphism
$\X\to\mathcal G$ to an affine gerbe of finite type over $k$,
the $J_n(\X_\eta)$, $\eta\in\mathcal G(k)$, cover $J_n(\X)$.
}
\pf{
For $P$ apply the proof of Theorem~\ref{th:proper-homotopy}.
On analytic charts a torsor is locally a product and its
fibre $G(\C)$ has finite CW type, so
Lemma~\ref{lem:finite-pullback} applies. For $P_2$ factor
through $\mathcal Y/G^\circ$.
By Lemma~\ref{lem:joint-base-change} we may assume $G$ connected.
Choose a Levi subgroup $L$ of $G$, let $S$ be the simply
connected cover of $L^{\rm der}$ and $T$ the connected centre
of $L$. Put
\eqn{
 G_m=G\times_{L}(S\times T),\qquad
 \mathcal Z_m=[\mathcal Y/G_m]\qquad (m\ge1),
}
using $G\to G/R_uG\simeq L$ and $(s,t)\mapsto\bar s t^m$.
Here $G_m\to G$ is a central isogeny and $\mathcal Z_m\to\X$
is the gerbe of liftings along it. For $m\mid d$ the transition
$G_d\to G_m$ uses $[d/m]$ on $T$. We claim that
\eq{\label{eq:joint-isogenies}
                  P_2\mathcal Y\simeq\lim_m P_2\mathcal Z_m .
}

By Theorem~\ref{th:continuous-type} and the comparison used in
Theorem~\ref{th:proper-homotopy} we can check this on complex
homotopy types. For a finite $2$-type $R$ we have
\eqn{
 \varinjlim_m\operatorname{Map}(G_m(\C)^j,R)
                     \xrightarrow{\ \sim\ }R
}
by restriction to the identities. Indeed, as spaces we have
\eqn{
      G_m(\C)\simeq (R_uG)(\C)\times S(\C)\times(\C^*)^{\dim T}.
}
The unipotent factor is contractible. The first two homotopy
groups of $S(\C)$ vanish by simple connectedness and Cartan's
theorem on $\pi_2$ of Lie groups. On the torus, after taking
a suitable power, every pointed map to $\tau_{\le1}R$ is
null homotopic. The remaining pointed map to $B^2\pi_2(R,r)$
is killed by another power, by the cohomology of a product
of circles. The same argument for the iterated loop spaces
of $R$ proves the assertion on all homotopy groups.

Mapping out of the homotopy type of $\mathcal Y(\C)$
commutes with this filtered colimit of $2$-types by the
atlas argument in the proof of Theorem~\ref{th:proper-homotopy}.
In degree $j$ of the nerve of $\mathcal Y\to\mathcal Z_m$
we obtain the constant value $\operatorname{Map}(\mathcal Y(\C),R)$
in the colimit. Identity sections give a map of cosimplicial
spaces. The nerve computes sections since the torsor has
local sections, and totalization through degree three commutes
with the colimit. This proves~\eqref{eq:joint-isogenies}.
The construction commutes with base change to $\mathcal W$.
Apply Lemma~\ref{lem:joint-base-change} to each $\mathcal Z_m$
and take limits. Formula~\eqref{eq:joint-space} gives the
assertion on $\mathcal J_2$.

By Proposition~\ref{pr:joint-higher-lift} applied to each
twist, it suffices to prove~\eqref{eq:joint-twists} for $n=2$.
Fix $\xi\in J_2(\X)$ above $x\in\X(\Ak)$. The test
$\X\to\pi_0(\bar\X)$, with the natural descent to $k$, shows
that $\xi$ lies on one geometrically connected component
defined over $k$. We work on this component. For a tower
$(a_i)$ as in Lemma~\ref{lem:joint-limit}, represent the
image of $\xi$ at $a_i$ by
\eqn{
 x_i\in\mathcal V_i(\Ak)^{\EB},\qquad
             \mathcal V_i\subset\X_{s_i},
}
as in Theorem~\ref{th:joint-obstruction}. By
Lemma~\ref{lem:all-torsors} applied over $\mathcal V_i$,
$x_i$ lifts to the \'etale Brauer--Manin set of
$\mathcal Y_\sigma\times_\X\mathcal V_i$ for some $\sigma$.
We may take the lift on a geometrically connected component
defined over $k$. Indeed each geometric component surjects
onto $\bar{\mathcal V}_i$, by factoring out the connected
group first. Apply Lemma~\ref{lem:finite-components} and
replace only the complex lifts over the prescribed $x_i$,
as in Lemma~\ref{lem:joint-lift}.

Only finitely many $\sigma$ can occur, since their localizations
are prescribed by $x$ and the fibres of localization are
finite by \cite[Th\'eor\`eme~7.1]{bs64coh}. For a fixed such
twist let $H$ be its acting group and choose an adelic lift
$y$ of $x$. Every other lift is $yh$ for $h\in H(\Ak)$.
Indeed choose identifications of their projections with the
same objects at $x$ and use the torsor law. The identifications
are integral almost everywhere by finiteness of the diagonal.
By \cite[Theorem~5.1]{bor63adele} and finiteness of the group
of archimedean components there is a compact $K\subset H(\Ak)$
with
\eqn{
                   H(\Ak)=K H(k_\infty)^+H(k),
}
where $H(k_\infty)^+$ is the identity component at infinity.
Here one moves this component past the finitely many double
coset representatives by normality. Translate the lift on
$\mathcal Y_\sigma\times_\X\mathcal V_i$ first by a rational
element and then along an archimedean path so that its
projection belongs to $yK$. The rational translation may
change the chosen component. The path preserves the
\'etale Brauer--Manin condition by lifting it to a fixed
twisted finite torsor as in Proposition~\ref{pr:root-intersection}.
Neither operation changes $x_i$.

By Theorem~\ref{th:joint-obstruction} the resulting point
lifts to $J_2$ of this component. Its projection to
$J_2(\mathcal Y_\sigma)$ agrees with $\xi$ at $a_i$ by
\eqref{eq:joint-bc}. By Proposition~\ref{pr:joint-compact}
the inverse images of the $yK$ form a finite union of compact
spaces in the source of~\eqref{eq:joint-twists}. Agreement
at $a_i$ cuts out nested nonempty closed subsets there,
by Lemma~\ref{lem:joint-limit}. A point of their intersection
lifts $\xi$. Finally if $J_2(\X)$ is nonempty,
Theorems~\ref{th:joint-obstruction} and~\ref{th:gerbe-descent}
on the chosen component imply $\mathcal G(k)\ne\varnothing$.
Choose an object and apply~\eqref{eq:joint-twists}.
}

\cor{[Hypercovers, cf.~Theorem~\ref{th:intro-joint-torsors}]\label{cor:joint-hypercovers}
Let $\mathcal J=\mathcal J_2$. On the category of stacks
considered in this section take the topology generated by
the following families of smooth maps to $\X$.
\enmt{[(a)]
\item The families of twists in~\eqref{eq:joint-twists}.
\item The morphisms in $\sP$ and the quasi-torsorial morphisms
in $\sQ$ of Section~\ref{sec:cohdes-notation}.
}
For any hypercover $U_\bu\to\X$ for this topology, with
$U_j=\coprod_\alpha U_{j,\alpha}$ a coproduct of representable
presheaves, we have
\eq{\label{eq:joint-hypercover}
 \left|[j]\longmapsto\coprod_\alpha\mathcal J(U_{j,\alpha})\right|
                       \simeq\mathcal J(\X).
}
For $\mathcal J=\mathcal J_\infty$ the same assertion holds
for (a), $\sQ$ and projective bundles. For
$\mathcal J=\mathcal J_2^{\clobs}$ it holds for $\sP$ and
the families in (a) with $G$ finite.

Let $3\le n<\infty$ and $2c-2\ge n$. For $\mathcal J_n$
and $\mathcal J_n^{\clobs}$ the assertion holds for the
topology generated by
\enmt{[(i)]
\item the families in {\rm(a)} with $G$ finite,
\item the maps~\eqref{eq:cohdes-P} of rank at least $c$ with
complement of codimension at least $c$ in each geometric fibre.
}
Here for $n>3$ we take the full subspace on the components
corresponding to $\ol{\delta_{3,\X}(\X(k))}$ by
Theorem~\ref{th:joint-truncation}. For the same topology
and $\mathcal J=\mathcal J_\infty,\mathcal J_\infty^{\clobs}$,
\eqref{eq:joint-hypercover} induces an equivalence after
$\tau_{\le 2c-5}$.
}
\pf{
Consider the families of smooth morphisms $(V_i\to\X)$
satisfying~\eqref{eq:joint-fibration} with $\mathcal J$ for
each member and such that
\eqn{
        \coprod_i\pi_0\mathcal J(V_i)\longrightarrow\pi_0\mathcal J(\X)
}
is surjective. These two properties are preserved by composition
and pullback. Indeed all the squares for a pulled
back member are Cartesian by the two successive applications
of the formula over $\X$. Surjectivity on components is
preserved by pullback of spaces. Thus these families give a
pretopology. For $\mathcal J_2$ it contains (a) and $\sP$
by Theorems~\ref{th:joint-torsors} and~\ref{th:joint-descent}.
Every member of $\sQ$ is refined by the family of leaves
of a torsor tree by \cite[Definition~6.7]{lwcohdes}, hence
is a cover for the resulting topology. For $\mathcal J_\infty$
use Theorem~\ref{th:joint-torsors} and, for projective bundles,
Theorem~\ref{th:proper-homotopy} and
Proposition~\ref{pr:joint-higher-lift}. For
$\mathcal J_2^{\clobs}$ use~\eqref{eq:joint-saturated} also
after base change for $\sP$ and for each finite torsor twist.
Surjectivity for the latter follows from~\eqref{eq:joint-twists}
since every lift of a point of the closure belongs to the
closure by~\eqref{eq:joint-saturated}.
For {\rm(i)} and {\rm(ii)} use Lemma~\ref{lem:joint-base-change}
and~\eqref{eq:joint-range}. For {\rm(i)} we have surjectivity
by~\eqref{eq:joint-twists} at the full type and
Theorem~\ref{th:joint-truncation}. For {\rm(ii)} use
\eqref{eq:joint-range} and Theorem~\ref{th:joint-descent}.
By~\eqref{eq:third-saturated} the same argument applies to
the full subspaces indicated in the statement, since for
$n\ge3$ membership is tested at the third stage.

For each truncated space $D$ the presheaf
$\operatorname{Map}(\mathcal J(-),D)$ is a sheaf for this
pretopology. Indeed, as in the proof of~\eqref{eq:joint-nerve},
the \Cech\ diagram computes maps out of the nerve of
$\coprod_i\mathcal J(V_i)\to\mathcal J(\X)$. A truncated sheaf is
hypercomplete, so apply \cite[Corollary~6.5.3.13]{htt}.
This proves~\eqref{eq:joint-hypercover} on mapping to every
truncated $D$, hence in spaces.

For the last assertion take $n=2c-2$ and apply
Theorem~\ref{th:joint-truncation} termwise. The equivalence
on truncations restricts to the indicated unions of components.
Mapping into any $(2c-5)$-truncated space therefore gives the
same limit for the full type and for $n=2c-2$.
}

\rk{
For $\mathcal J_2^{\clobs}$ we cannot include all members
of $\sQ$. Indeed for $V\to\PP^1$ in Example~\ref{eg:frames-R}
the image on adelic points of the realization is contained
in $\PP^1(k)$, whereas $\mathcal J_2^{\clobs}(\PP^1)$ maps
onto $\PP^1(\Ak)$ by Theorem~\ref{th:joint-density}(i).
}

\cor{[Descent from schemes, cf.~Theorem~\ref{th:intro-joint-torsors}]\label{cor:joint-schemes}
Suppose $\X$ has quasi-projective coarse space. For every
$2\le n\le\infty$ and $\mathcal J=\mathcal J_n$ or
$\mathcal J_n^{\clobs}$ we have
\eq{\label{eq:joint-schemes}
          \varinjlim_{T\to\X}\mathcal J(T)\simeq\mathcal J(\X).
}
Here $T$ runs through smooth separated schemes of finite
type over $k$ over $\X$, with their morphisms over $\X$.
We may restrict to quasi-projective $T$.
}
\pf{
Suppose first that $n$ is finite. Take $c\ge3$ with
$2c-2\ge n$ and choose $u:U\to\X$ as in
Lemma~\ref{lem:cohdes-atlases} with this bound on the rank
and the codimensions. Write $U_\bu$ for the nerve of $u$.
Apply Corollary~\ref{cor:joint-hypercovers} to
$T\times_\X U\to T$ and interchange the colimit and
realization. In degree $j$ the functor
$T\mapsto T\times_\X U_j$ to schemes over $U_j$ is right
adjoint to composition with $U_j\to\X$, hence final.
The fibre products are smooth over $T$ and finite over
$T\times_k U_j$ since the diagonal of $\X$ is finite.
Also $U_j$ is finite over $U^{j+1}$. Thus both functors
preserve quasi-projectivity. The terminal object $U_j$
gives $\mathcal J(U_j)$ in degree $j$. Apply
Corollary~\ref{cor:joint-hypercovers} once more.

For the full type map both sides of~\eqref{eq:joint-schemes}
to a $j$-truncated space. By Theorem~\ref{th:joint-truncation}
this gives the same comparison as for $n=j+3$, also for
the full subspaces on the closures. This proves the assertion
for all $j$, hence the equivalence.
}

\subsection{The closure of the diagonal over a base}

As Example~\ref{eg:frames-R} shows, one cannot in general
prescribe the frames at infinity together with all the finite
conditions. We allow the frames to vary along paths at infinity
in the fibres of a fixed morphism. On the base this gives
the ordinary closure of the diagonal.

Let $\mathcal B$ be a smooth separated Deligne--Mumford stack
of finite type over $k$. For $Z\to\mathcal B$ in this category
write $Z(k)_{\mathcal B,\infty}\subseteq Z(\Ak)$ for the
following set. Take $z\in Z(k)$ with image $b\in\mathcal B(k)$.
Keep $z_v$ at all finite places. At each infinite place
allow its image to vary along paths in the fibre $Z_b(k_v)$,
starting at $z_v$ with its given identification over $b_v$.
Take the union over $z$. Here a path may be a finite chain
of paths in $T(k_v)$ for schemes $T$ of finite type over
$k_v$ mapping to $Z_b$, with isomorphisms at the common
endpoints. We forget the identifications on mapping to $Z(\Ak)$.

\defi{\label{def:vertical-closure}
Let $\mathcal J_2^{\clobs/\mathcal B}(Z)$ be the full subspace
of $\mathcal J_2(Z)$ on the components $\xi$ satisfying
\eq{\label{eq:vertical-test}
              z_s\in\rescl{Z_s(k)_{\mathcal B,\infty}}
            \qquad\text{for every }a:Z\to Q,
}
where $Q$ is a finite $2$-type over $k$ and $s,z_s$ are
the data of $\xi$ at $a$ as in~\eqref{eq:joint-stage}.
We write $J_2^{\clobs/\mathcal B}(Z)$ for its set of components.
}

Global loops at $s$ act by equivalences over $Z$, so
\eqref{eq:vertical-test} is independent of the representative
and defines a closed subset of $J_2(Z)$ by the quotient
topology. A morphism over $\mathcal B$ takes a chain in a
fibre to a chain in the same fibre over $\mathcal B$. Applying
this to the induced maps of test fibres gives functoriality
and shows that it suffices to use a cofinal system of tests.
For $Z=\mathcal B$ we have
\eqn{
   J_2^{\clobs/\mathcal B}(\mathcal B)
                =\ol{\delta_{\mathcal B}(\mathcal B(k))}.
}
Indeed the fibres of $\mathcal B_s\to\mathcal B$ are finite
groupoids. Along a path their isomorphism classes are locally
constant, as one sees by taking the finite \'etale scheme
of isomorphisms with the object at any given point of the
path. Now apply~\eqref{eq:joint-criterion}.

For a linear algebraic $k$-group $G$ let $S$ be the simply
connected cover of the derived group of a Levi subgroup of
$G^\circ$. Write $S=S_c\times S_o$, where $S_c$ is the
product of the $k$-almost simple factors $H$ for which
$\prod_{v\mid\infty}H(k_v)$ is compact. Write $\A_{k,f}$
for the finite ad\`eles. The action of $S_c$ on a $G$-torsor
$\mathcal Y$ induces an action of $S_c(\A_{k,f})$ on
$J_2(\mathcal Y)$ by taking the identity at infinity.
Indeed $P_2 S_c=*$ by Theorem~\ref{th:continuous-type} and
the calculation in Theorem~\ref{th:joint-torsors}.
Thus $\mathcal J_2(S_c)=S_c(\Ak)$ and we apply
Theorem~\ref{th:joint-torsors} to the product with $S_c$.

\thm{[Torsors and the closure over a base, cf.~Theorem~\ref{th:intro-vertical}]\label{th:vertical-torsors}
Let $\X\to\mathcal B$ be given and let $p:\mathcal Y\to\X$
be a $G$-torsor. For $\sigma\in H^1(k,G)$ write
$p_\sigma:\mathcal Y_\sigma\to\X$ for the twist and
$G_\sigma$ for the corresponding inner form of $G$.
Then
\eq{\label{eq:vertical-torsors}
 p_*^{-1}J_2^{\clobs/\mathcal B}(\X)
       = J_2^{\clobs/\mathcal B}(\mathcal Y)\,S_c(\A_{k,f}).
}
One may replace $S_c(\A_{k,f})$ on the right by a fixed
compact subset depending only on $S_c$.

For each $\xi\in J_2(\X)$ there is a unique class
$\sigma\in H^1(k,G)$ such that $\xi$ lifts to
$J_2(\mathcal Y_\sigma)$. Moreover
\eq{\label{eq:vertical-twists}
 J_2^{\clobs/\mathcal B}(\X)=
 \coprod_{\sigma\in H^1(k,G)}
   p_{\sigma,*}\bigl(J_2^{\clobs/\mathcal B}(\mathcal Y_\sigma)\bigr).
}
Uniqueness holds also for $J_\infty$. For $n=2,3,\infty$
the map~\eqref{eq:joint-twists} is open. In particular the
twisting class is locally constant on $J_n(\X)$.
}

\pf{
First, for a finite gerbe over a finite \'etale cover
$f:Z'\to Z$ over $\mathcal B$ we have
\eq{\label{eq:vertical-finite}
 J_2^{\clobs/\mathcal B}(Z')
                 =f_*^{-1}J_2^{\clobs/\mathcal B}(Z).
}
Indeed for any test on $Z'$ the proof of
Theorem~\ref{th:joint-density}(ii) gives a test on $Z$ and
an evaluation morphism $Z_d\to Z'_r$ sending the prescribed
lift to that on $Z'_r$. This morphism is over $\mathcal B$,
so it preserves the sets in~\eqref{eq:vertical-test} before
taking closures. Factoring $p$ through $\mathcal Y/G^\circ$,
we may therefore assume $G$ connected.

We use the groups $G_a$ and the gerbes $\mathcal Z_a$ of
\eqref{eq:joint-isogenies}. Write $N=R_uG$, so that
\eqn{
 G_a=N\rtimes(S\times T),\qquad
 \mathcal Z_a=[\mathcal Y/G_a].
}
For $a\mid d$ the homomorphism $G_d\to G_a$ is the identity
on $N,S$ and $[d/a]$ on $T$. By \cite[Theorem~5.1]{bor63adele}
take a compact subset $K\subset S_c(\A_{k,f})$ such that
\eqn{
                 K=K^{-1},\qquad S_c(\A_{k,f})=K S_c(k).
}

Let $\eta$ belong to the left hand side of
\eqref{eq:vertical-torsors}. By~\eqref{eq:joint-isogenies}
a test $f:\mathcal Y\to Q$ factors up to homotopy through
some $\mathcal Z_a$. Fix this homotopy and let $s\in Q(k)$
be the value of the global section of $\eta$ at $f$.
For $a\mid d$ we have
\eqn{
 \mathcal Y_s=\mathcal Y\times_{\mathcal Z_a}(\mathcal Z_a)_s,
 \qquad
 q_d:\mathcal Y_s\longrightarrow(\mathcal Z_d)_s
                     =[\mathcal Y_s/G_d].
}
Here the action on $\mathcal Y_s$ is through $G_a$.
Indeed formation of the quotient by $G_d$ commutes with
base change along $(\mathcal Z_a)_s\to\mathcal Z_a$. In particular the
action of $S_c(\A_{k,f})$ on this lift is the ordinary
translation via $S_c\to G_a$. To check this, the action
map from $\mathcal Y\times S_c$ to $\mathcal Y$ and the
projection have canonically isomorphic composites to
$\mathcal Z_a$. Restriction at the identity gives the
identity isomorphism. Since $P_2S_c=*$, this is the
identification on the test given by the product formula.

Let $y_s$ be the prescribed adelic lift on $\mathcal Y_s$.
We show that
\eq{\label{eq:vertical-stage}
 y_s\in\rescl{\mathcal Y_s(k)_{\mathcal B,\infty}}\,K .
}
We adapt the proof of Theorem~\ref{th:one-equivalence} to
this test. Given a basic neighbourhood $\Omega$ of $y_s$,
take a smaller one $\Omega'$ and a compact open subgroup
$K_a\subset G_a(\A_{k,f})$ with $\Omega' K_a\subseteq\Omega$.
Take compact open subgroups $K_N,K_o,K_T$ of the finite
adelic groups of $N,S_o,T$, respectively, with
$K_N K_o K_T\subset K_a$. Choose $m$ satisfying
\eqref{eq:torus-power} for $K_T$, and let $e$ be the degree
of a splitting field of $T$. Put
\eqn{
                     d=ame .
}
The image of $\eta$ on $\mathcal Z_d$ satisfies
\eqref{eq:vertical-test} by~\eqref{eq:vertical-finite},
since $\mathcal Z_d\to\X$ is a finite gerbe. Apply this
to the test induced from $\mathcal Z_a$. The image
$q_d(\Omega')$ is open by smoothness and Lang's theorem
for the connected group $G_d$ at almost all places.
We obtain $z\in(\mathcal Z_d)_s(k)$ whose localizations,
after paths over $\mathcal B$ at infinity, agree with
$q_d(u)$ for some $u\in\Omega'$.

The $G_d$-torsor of $z$ is everywhere locally trivial.
At infinity we use that the class of a torsor under a
smooth linear group is constant along a path. Indeed each
twist has open image by smoothness. Moreover any such path
lifts from a prescribed lift at its starting point. On
each scheme in the definition of a path use local analytic
sections and subdivide the interval, translating successive
sections by constant elements of the group to agree at the
joints. This applies also to a singular parameter scheme
since a smooth map is locally \'etale over an affine space
over the base.

Consider the diagram
\eqn{
 \xymatrix@C=2.4em{
  \mathcal Y_s\ar[r]^{q_d}\ar[ddr]_{q_a}\ar[dr]^-{q_{am}}&
       (\mathcal Z_d)_s\ar[d] & G_d\ar[d]^{(1,1,[e])}\\
  &(\mathcal Z_{am})_s\ar[d]&G_{am}\ar[d]^{(1,1,[m])}\\
  &(\mathcal Z_a)_s&G_a .
 }
}
The $S$-class of the torsor at $z$ is trivial by the Hasse
principle \cite[Theorem~6.6]{pr94}. Restriction and
corestriction kill its $T$-class under $[e]$. Thus at level
$am$ its image in $H^1(k,S\times T)$ is trivial. Since
$H^1(k,N)=1$, the image of $z$ on $(\mathcal Z_{am})_s$
lifts to $w\in\mathcal Y_s(k)$. Lift the paths at infinity
from $w$ at this level. The resulting
$w'\in\mathcal Y_s(k)_{\mathcal B,\infty}$
satisfies
\eqn{
              w'=u g,\qquad
     g\in\im\bigl(G_{am}(\Ak)\to G_a(\Ak)\bigr).
}
Indeed the local identifications extend integrally almost
everywhere by finiteness of the diagonal. In particular
the $T$-component of $g$ is an $m$th power for the action
on $\mathcal Y_s$.

There is $\gamma\in G_a(k)$ such that
\eqn{
           (g\gamma)_f\in K_a K,\qquad
           (g\gamma)_\infty\in G_a(k_\infty)^+ .
}
Indeed, multiply on the right by a rational point of $S_c$
to put the finite $S_c$-component in $K$. By~\eqref{eq:torus-power}
we can put the torus component in $K_T T_\infty^+$ by a
rational translation. For $S_o$ use strong approximation
off infinity \cite[Theorem~3.1 and its consequence for
semisimple groups]{raplyon} to put the finite component in
$K_o$. Write the resulting finite component as $n l$, where
$n\in N(\A_{k,f})$ and $l\in K_o K_T K$. Then
\eqn{
                n l n_0=n(l n_0 l^{-1})l\in K_a K
}
for some $n_0\in N(k)$, since $l N(k)l^{-1}$ is dense in
$N(\A_{k,f})$ and we can require $n(l n_0 l^{-1})\in K_N$.
Here $N$ is split unipotent. At infinity $N$ and $S$ are
connected on local points, for $S$ by
\cite[Theorem~1.1]{cartanconn}.

Translate $w'$ by $\gamma$. At infinity we can join the
result to $u_\infty$ by paths in the group. Thus the paths
now start at $w\gamma$ and remain over the same object of
$\mathcal B$. Since $\Omega' K_a\subseteq\Omega$, we obtain
\eqn{
       \Omega K\cap\mathcal Y_s(k)_{\mathcal B,\infty}
                     \ne\varnothing .
}
For a closed set $C\subseteq\mathcal Y_s(\Ak)$, the set
$CK$ is closed. Indeed it is the projection of the closed
set of pairs $(t,h)$ with $h\in K$ and $th^{-1}\in C$,
and $K$ is compact. Taking $C=\rescl{\mathcal Y_s(k)_{\mathcal B,\infty}}$
and using $K=K^{-1}$ proves~\eqref{eq:vertical-stage}.

For each $f$ the set of $h\in K$ such that $\eta h$
satisfies~\eqref{eq:vertical-test} at $f$ is therefore
nonempty and closed. A product of finitely many tests
refines each of them, so these sets have nonempty intersection.
This proves the inclusion from left to right with $K$.
The other inclusion follows by functoriality since the
action is over $\X$.

Apply~\eqref{eq:vertical-torsors} to a torsor $P$ over
$\mathcal B=\Spec k$. If $J_2(P)\ne\varnothing$, then
$P(k)\ne\varnothing$, by taking the constant test on $P$.
Suppose $\xi$ lifts to the twists by $P_1$ and $P_2$.
Choose an identification between the images of the lifts in
$\mathcal J_2(\X)$. By Theorem~\ref{th:joint-torsors} this
gives an object of $\mathcal J_2(\mathcal Y_{P_1}\times_\X
\mathcal Y_{P_2})$. Composition of the two trivializations
with the same fibre of $\mathcal Y$ induces a morphism
\eqn{
 \mathcal Y_{P_1}\times_\X\mathcal Y_{P_2}
        \longrightarrow\underline{\operatorname{Isom}}_G(P_1,P_2).
}
The target is a torsor under an inner form of $G$, so the
preceding argument gives a rational isomorphism. This proves
uniqueness. Existence follows from~\eqref{eq:joint-twists},
also for $J_\infty$, where uniqueness follows by truncation.
For $\xi$ in~\eqref{eq:vertical-twists}, apply
\eqref{eq:vertical-torsors} on its unique twist and translate
the lift without changing $\xi$.

To prove openness we may use $J_3=J_\infty$. Let $C\subset J_n(\X)$
be compact. We shall lift $C$ to a compact subset of the source
of~\eqref{eq:joint-twists}. Its image in $\X(\Ak)$ is contained
in a single $K_S(\X)$ such that both the torsor and the sequence
\eqn{
                  1\to G^\circ\to G\to G/G^\circ\to1
}
extend outside $S$. Only finitely many twists occur over $C$.
Indeed their images in $H^1(k,G/G^\circ)$ are unramified outside $S$, hence form
a finite set. At $v\notin S$ the class of an integral torsor
is determined by its component torsor, by Lang's theorem
on the residue field and smoothness of the isomorphism
scheme. At $S$ the local cohomology sets are finite.
Apply \cite[Th\'eor\`eme~7.1]{bs64coh}.

Fix one such twist and write $H=G_\sigma$. Its adelic image
is closed. Indeed local liftability is open and closed by
smoothness of all twists. At good places every integral
object admitting a local lift admits an integral lift, by
extending the section of the component torsor by finiteness
and applying Lang's theorem and Hensel's lemma. Thus for
the projection $\rho:J_n(\X)\to\X(\Ak)$ the set
\eqn{
        \rho(C)\cap p_\sigma\bigl(\mathcal Y_\sigma(\Ak)\bigr)
}
is compact. We lift it to a compact subset of
$\mathcal Y_\sigma(\Ak)$. At a fixed place use
relatively compact neighbourhoods of lifts on scheme
charts, openness and a finite subcover. At all good places
take the integral sets. These are compact by the restriction
of scalars argument of Lemma~\ref{lem:finite-closed}. One
unramified extension at each place suffices for all integral
objects, since the geometric fibres of a fixed affine
\'etale atlas have bounded cardinality, so one can take
the factorial of this bound for the degree.

As in Theorem~\ref{th:joint-torsors} every adelic lift can
therefore be moved into a fixed compact set by $H(k)$ and
$H(k_\infty)^+$. These translations lift to $J_n(H)$.
Indeed paths from the identity at infinity preserve the
\'etale Brauer--Manin condition on $H^\circ$, so apply
Theorem~\ref{th:joint-obstruction}. They act over $J_n(\X)$
by the product formula of Theorem~\ref{th:joint-torsors}.
Taking the inverse images of the resulting compact sets by
Proposition~\ref{pr:joint-compact} and
Theorem~\ref{th:third-topology}, and restricting over $C$,
proves the assertion.

It follows that~\eqref{eq:joint-twists} is a quotient map.
Indeed it is a quotient over each compact $C$ by Hausdorffness,
and $J_n(\X)$ is first countable by its countable tower of
open quotients of restricted products of local charts.
On each twist, uniqueness and Theorem~\ref{th:joint-torsors}
applied to the torsor isomorphism
\eqn{
 \mathcal Y_\sigma\times H\xra{\sim}
          \mathcal Y_\sigma\times_\X\mathcal Y_\sigma
}
identify the fibres with the orbits of $J_n(H)$.
The translations are homeomorphisms. In fact the product
formula for $J_n$ with $H$ is a homeomorphism, since each
finite test on the product factors through a product of
finite tests by the formula for $P_n$, using $P$ followed
by truncation for $n=3$. At a product test the charts and
the open quotients are products. Thus the saturation of
every open set is open, as required.
}

\prop{\label{pr:vertical-image}\label{cor:vertical-images}
For every $Z\to\mathcal B$ as in
Definition~\ref{def:vertical-closure}, projection induces
a surjection
\eqn{
 J_2^{\clobs/\mathcal B}(Z)
       \longrightarrow\rescl{Z(k)_{\mathcal B,\infty}}.
}
For an arbitrary $G$-torsor over $\X\to\mathcal B$ we have
\eq{\label{eq:vertical-adelic}
 \rescl{\X(k)_{\mathcal B,\infty}}=
   \bigcup_{\sigma\in H^1(k,G)}
       p_\sigma\bigl(\rescl{\mathcal Y_\sigma(k)_{\mathcal B,\infty}}\bigr).
}
In particular
\eqn{
 \rescl{\X(k)}=\bigcup_{\sigma\in H^1(k,G)}
       p_\sigma\bigl(\rescl{\mathcal Y_\sigma(k)
                                    G_\sigma(k_\infty)^+}\bigr),
}
where the superscript $+$ denotes the identity component
of $G_\sigma(k_\infty)=\prod_{v\mid\infty}G_\sigma(k_v)$.
}
\pf{
The constant test gives the inclusion. The image is closed
by Proposition~\ref{pr:joint-compact}, since the source is
closed in $J_2(Z)$ and $Z(\Ak)$ is first countable and
Hausdorff. Indeed a convergent sequence together with its
limit is compact. First countability follows from the boxes
of Section~\ref{sec:reduction}, using the open local charts
of Lemma~\ref{lem:finite-closed}.

Take a rational point $z$ and paths as in the definition of
$Z(k)_{\mathcal B,\infty}$. For a test $a:Z\to Q$ put $s=a(z)$.
We lift the paths to $Z_s$ starting at the canonical
rational lift of $z$. Let $T\to Z$ be a scheme parametrizing
a part of a path. The factorization by relative components
\eqn{
             T\times_Z Z_s\longrightarrow
             \pi_0(T\times_Z Z_s/T)\longrightarrow T
}
is a finite gerbe followed by a finite \'etale morphism
of schemes. For the latter the paths lift by the covering
property over the image, which is open and closed.

Near each local point of its base the gerbe becomes
isomorphic to the constant gerbe with its fibre after an
\'etale base change admitting a local analytic section.
Indeed the stack of equivalences with that fibre has the
identity over the given point. It is \'etale locally the
stack of equivalences of finite groupoids, so we can take
an \'etale scheme chart through the identity as in the
proof of Lemma~\ref{lem:closed-central}. Subdivide the path
and use these trivializations, identifying the lifts at common
endpoints by the given isomorphisms.

For each stage of a tower representing $P_2Z$, take the
classes in~\eqref{eq:joint-stage} obtained in this way,
keeping the canonical lift at the finite places. These
nonempty sets are finite since the fibres at the infinite
places are finite on isomorphism classes. They form an
inverse system by functoriality of the lifts. A point of
its inverse limit gives the required element by
Lemma~\ref{lem:joint-limit} and~\eqref{eq:vertical-test}.

Applying this surjectivity to the twists in~\eqref{eq:vertical-twists}
gives~\eqref{eq:vertical-adelic}. For $\mathcal B=\X$ the
fibre through a rational point of $\mathcal Y_\sigma$ is a trivial
torsor under $G_\sigma$, so its paths at infinity give
exactly the indicated translates.
}

\thm{[\Cech\ descent for the closure, cf.~Theorem~\ref{th:intro-vertical}]\label{th:vertical-cech}
For a linear $k$-group $G$ the following conditions are
equivalent.
\enmt{[(i)]
\item For each $\sigma\in H^1(k,G)$ every $k$-almost simple
factor of the simply connected cover of the derived group
of a Levi subgroup of $G_\sigma^\circ$ is noncompact at
some infinite place.
\item For every $G$-torsor $\mathcal Y\to\X$ over every
$\mathcal B$ as above, the family of twists satisfies
\Cech\ descent for $\mathcal J_2^{\clobs/\mathcal B}$.
More precisely, for the nerve $V_\bu$ of the family,
\eq{\label{eq:vertical-cech}
     |\mathcal J_2^{\clobs/\mathcal B}(V_\bu)|
                      \xra{\sim}\mathcal J_2^{\clobs/\mathcal B}(\X),
}
where in each degree we take the coproduct over the
tuples of twists.
\item For one embedding $G\hra\SL_d$, the map
\eqref{eq:vertical-cech} is injective on components for
$\SL_d\to\SL_d/G$ over $\mathcal B=\Spec k$.
}
}

\pf{
Under {\rm(i)}, on each twist the subspace in
Definition~\ref{def:vertical-closure} is the full inverse
image of the corresponding subspace of the base by
Theorem~\ref{th:vertical-torsors}. This holds after any
base change in our category. Thus the formula for
$\mathcal J_2$ in Theorem~\ref{th:joint-torsors} restricts
to the same Cartesian formula for
$\mathcal J_2^{\clobs/\mathcal B}$. By~\eqref{eq:vertical-twists}
the family is surjective on components. Taking the nerve
gives {\rm(ii)}. An embedding as in {\rm(iii)} exists by
adjoining the inverse determinant to a faithful representation.

Suppose {\rm(i)} fails for $\sigma$. Write $H=G_\sigma$ and
let $S_0$ be a $k$-almost simple factor as in {\rm(i)}
compact at every infinite place. Its adjoint group $A$ is
a quotient of $H^\circ$ through the reductive quotient.
Since $A$ is affine and $A(k_\infty)$ is compact, for
each compact $K\subset A(\A_{k,f})$ we have
\eqn{
             \#\bigl(A(k)\cap(K\times A(k_\infty))\bigr)<\infty .
}
Thus $A(k)$ is closed and discrete in $A(\A_{k,f})$. Choose
$h\in S_0(\A_{k,f})$ trivial except at one place, with
nontrivial image in $A$ there. Such an element exists
since $S_0\to A$ is an \'etale isogeny and $\dim A>0$.
Its image is not rational since it is trivial at all other
finite places. Its image in $H(\A_{k,f})$
does not belong to the closure of $H(k)$. Otherwise in
approximating it we could require membership in $H^\circ$
at one finite place, hence over $k$, and project to $A$.

The twist $Y_\sigma$ of $\SL_d$ is a trivial left
$\SL_d$-torsor since $H^1(k,\SL_d)=1$. Hence
\eqn{
 J_2^{\clobs/\Spec k}(Y_\sigma)
          =J_2(Y_\sigma)=Y_\sigma(\Ak).
}
Indeed $P_2Y_\sigma=*$, so the constant test suffices in
\eqref{eq:vertical-test}. We use strong approximation off
infinity and connectedness at infinity. Take $y\in Y_\sigma(k)$.
The vertices $y$ and $yh$, with $h_\infty=1$, have the same
image in $J_2(\SL_d/G)$, by the action of $S_0$ over
$\SL_d/G$ and $P_2 S_0=*$.

No edge can join distinct twists since their fibre product
has no rational point, as seen by mapping to the scheme of
isomorphisms of the twisting torsors. On
$Y_\sigma\times_{\SL_d/G}Y_\sigma=Y_\sigma\times H$
project to $H$ and use the constant test. The two endpoints
of any edge differ at the finite places by an element of
the closure of $H(k)$ in $H(\A_{k,f})$. The same is true
of any finite chain of edges since this closure is a
subgroup. Thus the vertices are distinct on components
of the realization, contrary to {\rm(iii)}.
}

\eg{\label{eg:compact-cech}
Let $D$ be the Hamilton quaternion algebra over $\Q$.
Take $G=\SL_1(D)$ in the preceding proof. Already the
trivial twist shows the failure of~\eqref{eq:vertical-cech}.
For $G=\GL_1(D)$ the same holds and $H^1(\Q,G)=1$ by
Hilbert 90, so that a single quasi-torsorial morphism suffices.
}

\cor{\label{cor:vertical-quotient}
For $p:\mathcal Y\to\X$ as in Theorem~\ref{th:vertical-torsors}
let $S_{\sigma,c}$ be the product defined there for $G_\sigma$.
Write $\mathcal L_\sigma\subseteq\mathcal J_2(\mathcal Y_\sigma)$
for the full subspace on
\eqn{
        J_2^{\clobs/\mathcal B}(\mathcal Y_\sigma)
                                      S_{\sigma,c}(\A_{k,f}).
}
Then for every linear $G$ we have
\eq{\label{eq:vertical-quotient}
 \coprod_{\sigma\in H^1(k,G)}
      (\mathcal L_\sigma)_{h\mathcal J_2(G_\sigma)}
             \simeq\mathcal J_2^{\clobs/\mathcal B}(\X),
}
where the subscript denotes homotopy orbits. In particular
for $\mathcal B=\X$ the right hand side is
$\mathcal J_2^{\clobs}(\X)$.
}
\pf{
Theorem~\ref{th:joint-torsors} applied to $G_\sigma\to\Spec k$
shows that $\mathcal J_2$ preserves products with $G_\sigma$.
Thus $\mathcal J_2(G_\sigma)$ acts on
$\mathcal J_2(\mathcal Y_\sigma)$. The action preserves
$\mathcal L_\sigma$ since the latter is the full inverse
image of $\mathcal J_2^{\clobs/\mathcal B}(\X)$ by
\eqref{eq:vertical-torsors}. The nerve of the map from
$\coprod_\sigma\mathcal L_\sigma$ to this subspace has
no terms involving two distinct twists by uniqueness.
On the $\sigma$-summand in degree $j$ we obtain
\eqn{
             \mathcal L_\sigma\times\mathcal J_2(G_\sigma)^j
}
by the Cartesian formula of Theorem~\ref{th:joint-torsors}
and the torsor law. The face and degeneracy maps are those
of the action. Now apply~\eqref{eq:vertical-twists} and
realize this nerve.
}

\cor{\label{cor:vertical-hypercovers}
On the category over $\mathcal B$ take the topology generated
by $\sP$ and the families of twists of torsors under the
groups satisfying Theorem~\ref{th:vertical-cech}{\rm(i)}.
Then~\eqref{eq:joint-hypercover} holds for
$\mathcal J=\mathcal J_2^{\clobs/\mathcal B}$. In particular,
for a hypercover $U_\bu\to\mathcal B$ in this topology,
\eqn{
 \left|[j]\longmapsto
       \coprod_\alpha\mathcal J_2^{\clobs/\mathcal B}(U_{j,\alpha})\right|
                 \simeq\mathcal J_2^{\clobs}(\mathcal B).
}
This applies to the nerve of a quasi-torsorial morphism
whose torsor tree uses only such groups.
}
\pf{
By the proof of Corollary~\ref{cor:joint-hypercovers} and
Theorem~\ref{th:vertical-cech} it suffices to prove
\eqref{eq:joint-saturated} with $\clobs/\mathcal B$ in
place of $\clobs$ for $\mathcal V\to\X$ as
in~\eqref{eq:cohdes-P}. Assume that the rank is at least
two. As in the proof of Theorem~\ref{th:joint-descent} we
need only consider the root gerbes
\eqn{
 \mathcal R=\sqrt[m]{\cO(-1)/(\mathcal V\times_\X\X_s)}
                      \longrightarrow\X_s.
}
Given a box about the prescribed adelic lift to $\mathcal R$,
its projection contains a neighbourhood of $x_s$ by
Lemma~\ref{lem:integral-lines} and smoothness. By
\eqref{eq:vertical-test} take $u\in\X_s(k)$ and paths over
$\mathcal B$ at infinity from $u$ into this projection.
Over $u$ write $\mathcal R_u=[U/\Gm]$ with
$U\subset E_u$ as in that proof. At the finite places lift
the conditions in the box to $U$, using integral frames
almost everywhere. By \cite[Proposition~2.1]{wang26positive}
there is a rational vector in $U$ satisfying these conditions.

At each infinite place take an object in the box over the
endpoint of the path and choose a frame. We can join the
rational vector to this frame over the path. Indeed on
each scheme representing a part of the path we have an
open of a vector bundle and hence local sections through
any prescribed vector.

Each fibre on local points is path connected. For two points in it, the lines joining them
to a common general point miss the complement, since the
cones from the two points over this complement have
codimension at least one. Subdivide the interval, joining
successive sections in the common fibre, also at the given
isomorphisms. These extra paths still lie over the fixed
object of $\mathcal B$. Passing to $\mathcal R$ proves
\eqref{eq:vertical-test} and hence the assertion.
}

\begingroup
\cohdesnotation
We return to the notation of Section~\ref{sec:cohdes-notation}.
Take $\mathcal B=\Spec k$ and put
\eqn{
      X(\Ak)^{\clobs_\infty}=
                       \rescl{X(k)_{\Spec k,\infty}}.
}
For a smooth separated scheme $U$ of finite type over $k$
this amounts to taking the inverse image of the closure of
$U(k)$ in
\eqn{
     U(\A_{k,f})\times\prod_{v\mid\infty}\pi_0(U(k_v)),
}
where $\pi_0$ denotes the set of connected components for
the analytic topology. Indeed these components are open
and path connected. We use the assignment
$U\mpt U(\bfA_k)^{\clobs_\infty}$ in~\eqref{eq:cohdes-def}.

\thm{[Connected components at infinity, cf.~Theorem~\ref{th:intro-cohdes-infinity}]\label{th:cohdes-infinity}
For every quasi-torsorial morphism $f:Y\ra X$ between smooth
separated Deligne--Mumford stacks of finite type over $k$,
\eq{\label{eq:cohdes-infinity-surj}
      f\bigl(Y(\Ak)^{\clobs_\infty}\bigr)=X(\Ak)^{\clobs_\infty}.
}
The same holds for $f\in\sP$. Let $\sE=\sP$ or $\sQ$.
If $X$ is geometrically integral, admits a scheme atlas in
$\sE$ and its local automorphism groups satisfy the hypothesis
of Proposition~\ref{pr:cohdes-compare}, then
\eq{\label{eq:cohdes-infinity}
 \XA^{\wt{\clobs_\infty}_{\sE,\sE,\sM}}=\XA^{\clobs_\infty}.
}
}
\pf{
For $f\in\sQ$ use~\eqref{eq:vertical-adelic} successively
at the vertices of the torsor tree of
\cite[Definition~6.7]{lwcohdes}. The map from each leaf
factors through $Y$, and the assignment is functorial.
For $f\in\sP$ apply Proposition~\ref{pr:vertical-image}
and the surjectivity on components in the proof of
Corollary~\ref{cor:vertical-hypercovers}.

For $\sE=\sQ,\sP$ take a scheme atlas $u:U\ra X$ in $\sE$.
We have
\eqn{
 \XA^{\clobs_\infty}=u\bigl(U(\bfA_k)^{\clobs_\infty}\bigr)
                 \subseteq\XA^{\wt{\clobs_\infty}_{\sE,\sE,\sM}}
}
by~\eqref{eq:cohdes-infinity-surj} and
Lemma~\ref{lem:cohdes-atlas}. Indeed the surjectivity
hypothesis of that lemma on schemes follows from
\eqref{eq:cohdes-infinity-surj}.
Conversely for $x$ in the last set we obtain an edge
$\ol x_*\ra\ol y_*$ with $y\in\XA^{\clobs_\infty}$ by
\eqref{eq:cohdes-edge}. Then $x_v\simeq y_v$ at every
noncomplex place by Lemma~\ref{lem:cohdes-rigidity} and
Corollary~\ref{cor:cohdes-nilpotent}.
At a complex place any two points of $X(k_v)$ lift to $U(k_v)$
for $g:U\ra X$ in~\eqref{eq:cohdes-modification} and can be
joined there by a path since $U$ is geometrically integral.
Thus the complex components are arbitrary already in
$X(k)_{\Spec k,\infty}$ whenever this set is nonempty,
and the same is true in its closure. This gives the
reverse inclusion.
}
\par\endgroup

\subsection{The third truncation and metaplectic extensions}

Let $Z\to\mathcal B$ be as in Definition~\ref{def:vertical-closure}.
To describe transport at infinity, take $z\in Z(k)$ with image
$b\in\mathcal B(k)$ and a chain of paths in $Z_b$ at each
infinite place as in that definition.
For a finite $n$-type test $a:Z\to Q$, put $s=a(z)$.
On each parameter scheme $T\to Z_b$ at $v\mid\infty$ the sets
\eqn{
           \pi_0\operatorname{Path}_{Q(k_v)}(s_v,a(t)),
                        \qquad t\in T(k_v),
}
form a finite local system. Indeed the henselian argument of
Section~\ref{sec:third-topology} applies to $T$, with no
smoothness assumption. The changes of trivialization are
locally constant on path classes. Starting with the identity,
transport these classes along the chain, applying $a$ to the
specified isomorphisms in $Z_b$ at the joints. At the finite
places keep the diagonal lift. Take the class in
\eqref{eq:joint-stage} only after this transport. The classes
are compatible under maps of tests, so for $n=2,3$ they give
a point of $J_n(Z)$ by Lemma~\ref{lem:joint-limit} and
Theorem~\ref{th:third-topology}.

\defi{\label{def:vertical-three}
For $n=2,3$ let $R_n^{\mathcal B}(Z)$ be the set of points
so obtained. Put
\eqn{
 J_3^{\clobs/\mathcal B}(Z)=\ol{R_3^{\mathcal B}(Z)},\qquad
 J_\infty^{\clobs/\mathcal B}(Z)=J_3^{\clobs/\mathcal B}(Z)
}
under Theorem~\ref{th:joint-truncation}. Write
$\mathcal J_n^{\clobs/\mathcal B}(Z)$ for the full subspace
on these components for $n=3,\infty$.
}

For $Z=\mathcal B$ we obtain the ordinary closure of the
diagonal. Indeed on each parameter scheme the given
identification $\iota:t\xrightarrow{\sim} b_v$ makes
the transported class equal to $[a(\iota)^{-1}]$.
This holds also at the joints since the isomorphisms
are over $b_v$. At the endpoint $\iota$ gives an
isomorphism with the diagonal lift, even if it is a
nontrivial automorphism of $b_v$.

We have
\eq{\label{eq:vertical-three-projection}
 \rho_Z\bigl(J_3^{\clobs/\mathcal B}(Z)\bigr)
       =\ol{R_2^{\mathcal B}(Z)}=J_2^{\clobs/\mathcal B}(Z).
}
The first equality follows from closedness and continuity
of $\rho_Z$. For the second, at a $2$-type test the transport
is realized by chains in $Z_s$. Indeed subdivide the paths
and lift to the \'etale neighbourhoods trivializing $a$,
using local analytic sections. Under the trivialization
choose a constant representative of the path class.
Equality of classes gives the isomorphisms at the joints.
Conversely a chain in $Z_s$ transports the class of its
initial rational lift along the projected chain. This lift
identifies $s$ with $a(z)$ over $k$. Thus the image of
$R_2^{\mathcal B}(Z)$ at the test consists precisely of the
images of $Z_s(k)_{\mathcal B,\infty}$ as $s$ varies.
Apply the open quotient in~\eqref{eq:joint-stage} and take
products of finitely many tests.

For a linear group $G$ put $D(G)=J_3^{\clobs/\Spec k}(G)$.
This is a subgroup of $J_3(G)$, and for a right action on
$Z$ over $\mathcal B$ we have
\eqn{
     J_3^{\clobs/\mathcal B}(Z)D(G)=J_3^{\clobs/\mathcal B}(Z).
}
Indeed transport is functorial, and chains on $Z_b$ and $G$
give chains on $Z_b\times G$ by varying one factor at a time.
Use the homeomorphism for products with $G$ in the proof of
Theorem~\ref{th:vertical-torsors}.

\subsubsection{The third homotopy group and metaplectic extensions}

For an absolutely almost simple simply connected group $S$,
Deligne \cite[\S6.3 and (6.4.5)--(6.4.8)]{del96central}
constructed a central extension of $S(\Ak)$ by the roots
of unity in $k$, split over $S(k)$. For the construction
from an \'etale class on $BS$ see also Zhao
\cite[\S2.2.2 of the arXiv version]{zhao25metaplectic}.
Prasad and Rapinchuk \cite[\S\S8.2--8.3]{pr96metaplectic}
detect the order of Deligne's class at a split place and,
under the hypotheses of their \S8 with $S(k)$ perfect, prove
universality among topological central extensions split over
$S(k)$. We shall identify the adelic extension obtained from
the third truncation and describe the change of kernel for
arbitrary finite \'etale coefficients.

\lemm{\label{lem:vertical-simple}
Let $S$ be simply connected semisimple, $I$ the set of
simple factors of $\bar S$ and $k_i$ the fixed field of
the stabilizer of $i\in I$ in $\Gamma$. We have a central
extension
\eqn{
  1\longrightarrow K\longrightarrow J_3(S)
            \xrightarrow{\rho_S} S(\Ak)\longrightarrow 1,
 \qquad
 K^\vee=\bigoplus_{i\in\Gamma\backslash I}
                        H^0(k_i,\Q/\Z(-1)),
}
where $\vee$ denotes the $\Q/\Z$-dual and we take one
representative of each orbit. If $S_c=1$, then $D(S)=J_3(S)$.
}
\pf{
Put $D_m=\mu_m^{\otimes2}$ and $M_m=\bigoplus_{i\in I}D_m$
with the permutation action on the indices. Pointing at the
identity, we have
\eq{\label{eq:vertical-simple-type}
                     P_3S\simeq (B^3M_m)_m .
}
Indeed $P_2S=*$ by the proof of Theorem~\ref{th:joint-torsors}.
Thus in a pointed tower for $P_3S$ we may replace each term
by the fibre over the base point of its second truncation,
since finite limits are computed levelwise. These fibres
are third Eilenberg--Mac Lane spaces, with pointed maps
given by the maps of bands as in
Proposition~\ref{pr:joint-three-fibre}.

For each factor take a long root homomorphism
$\SL_2\to\bar S_i$ over $\kb$. Over $\C$ it induces an
isomorphism
\eqn{
           \pi_3(\SL_2(\C))\xra{\sim}\pi_3(\bar S_i(\C)).
}
Indeed we may take compatible compact forms, which are
deformation retracts, and the long root $\mathrm{SU}(2)$
represents a generator by Bott's theorem
\cite[Remark~B.8(c) in the arXiv version]{neebwockel09}.
Since the first two homotopy groups vanish, Hurewicz and
comparison give an isomorphism on the third bands by testing
against all finite abelian groups. For $\SL_2$ the first
column map to $\A^2\setminus\{0\}$ is a torsor under the
additive group. The Mayer--Vietoris boundary of $(x)\cup(y)$
on the two coordinate opens identifies its third band with
$(D_m)_m$ by the residue calculation
\eqref{eq:third-coordinates} below with $r=d=1$.
This identification is defined over $k$.

Long root homomorphisms in one factor are conjugate over $\kb$, by
transitivity of the Weyl group on long roots and conjugacy
of the choices of root vectors by the torus. Inner conjugation
acts trivially on the band by connectedness over $\C$.
Thus the identifications descend with precisely the indicated
action by Theorem~\ref{th:continuous-type}, proving
\eqref{eq:vertical-simple-type}.

Multiplication induces addition on the bands, by restriction
to the two factors. Thus left and right translation give
the same action of the kernel on each fibre, by the
calculation of differences in
Proposition~\ref{pr:joint-three-fibre}. Since
$\mathcal J_2(S)=S(\Ak)$ is $0$-truncated, there is no
further action of loops. We obtain
\eqn{
 K=\lim_m H^0(k,M_m^D)^\vee
   =\left(\bigoplus_{i\in\Gamma\backslash I}
                       H^0(k_i,\Q/\Z(-1))\right)^\vee .
}
Indeed a $\Gamma$-invariant tuple is determined on each orbit
by its value at $i$, fixed by $\Gal(\kb/k_i)$. The direct
limit of the $D_m^D$ is $\Q/\Z(-1)$. Each summand has order
$|\mu(k_i)|$ since the inverse cyclotomic character modulo
$m$ is trivial exactly when $\mu_m\subset k_i$.

Suppose $S_c=1$. By~\eqref{eq:vertical-three-projection}
and Theorem~\ref{th:vertical-torsors} applied over $\Spec k$,
$D(S)$ maps onto $S(\Ak)$. Hence $J_3(S)=D(S)K$ and
$J_3(S)/D(S)$ is a finite abelian group. Take $m$ sufficiently
divisible that $K\to H^0(k,M_m^D)^\vee$ is injective.
By Chebotarev take a finite place $v\nmid m$ split completely
in a finite extension over which $S$ splits and which
contains $\mu_m$. Write $F=k_v$.
In each factor choose a long root $\SL_2$ over $F$.
Its upper and lower unipotent groups give homomorphisms
\eqn{
                         F^+\longrightarrow J_3(S).
}
Indeed take the identity section globally and the identity
lift away from $v$. At $v$ use the path in $(P_3S)(F)$
from the identity given by the pointed affine line, whose
relative type is trivial. This is compatible with addition by the same
assertion for the affine plane. Since $F^+$ is divisible
both images lie in $D(S)$.

For $x,y\in F^*$ take two products of these lifts, with
successive left elementary matrices giving the first columns
\aln{
 &(1,0)\longrightarrow(1,y)\longrightarrow(x,y),\\
 &(1,0)\longrightarrow(1,1)\longrightarrow(x,1)
                                      \longrightarrow(x,y).
}
The two matrices differ by right multiplication by an upper
unipotent matrix. Append its lift to one product to make the
matrices equal. This last path has constant first column.
The quotient of the two lifts now belongs to $K\cap D(S)$.
At level $m$ its class is the image of
$\pm(x)\cup(y)\in H^2(F,D_m)$ in the chosen summand at $v$.
Indeed on this $\SL_2$ the pointed test in
\eqref{eq:vertical-simple-type} is the indicated
Mayer--Vietoris class in that summand, by its map of bands.
The path of a product may be taken by concatenating
the translated paths of the factors. Each step follows an
affine line in the open where the fixed coordinate is nonzero,
so it preserves the trivialization of the Mayer--Vietoris
class there by homotopy invariance. The two trivializations
differ by the symbol on the intersection. It vanishes at
$(1,y),(1,1),(x,1)$, leaving just the change at $(x,y)$.

Taking a uniformizer and a unit gives all of $H^2(F,D_m)$
by the residue isomorphism used in
Lemma~\ref{lem:third-coordinates} below. The map
$H^2(F,M_m)\to H^0(k,M_m^D)^\vee$ in the calculation of
$K$ is surjective by local duality, since restriction on
invariants is injective. Varying the factor proves
$K\subset D(S)$, as required.
}

Put
\eqn{
 L=\pi_3(\bar S,1)(-1)=\bigoplus_{i\in I}\widehat{\Z}(1).
}
We take continuous coinvariants. By Lemma~\ref{lem:vertical-simple}
we have $K=L_\Gamma$, since the dual of the latter group is
$(L^\vee)^\Gamma$. For a finite $\Gamma$-module $A$ and a
rigidified morphism $\mu:BS\to B^4A(1)$, denote by $E_\mu$
the adelic extension of Zhao
\cite[\S\S2.1--2.2 of the arXiv version]{zhao25metaplectic}.
The rigidification is at the trivial torsor. We use paths
from $0$ to the value of $\Omega\mu$ to describe the torsors
of lifts, as in~\eqref{eq:joint-stage}.

\thm{[The metaplectic extension, cf.~Theorem~\ref{th:intro-metaplectic}]\label{th:metaplectic-pushout}
Let $S$ be simply connected semisimple over $k$. Looping
induces an equivalence with a discrete space
\eqn{
 \operatorname{Map}_*(BS,B^4A(1))\xra{\sim}
                  \Hom_{\Gamma,\rm cont}(L,A),\qquad
 \mu\longmapsto u=\pi_3(\Omega\mu)(-1).
}
We have a pushout of central extensions of topological groups
\eq{\label{eq:metaplectic-pushout}
 \xymatrix{
  1\ar[r]& K\ar[r]\ar[d]_{u_\Gamma}&
      J_3(S)\ar[r]\ar[d]&S(\Ak)\ar[r]\ar@{=}[d]&1\\
  1\ar[r]& A_\Gamma\ar[r]&E_\mu\ar[r]&S(\Ak)\ar[r]&1 .
 }
}
It takes $\delta_{3,S}$ to the canonical splitting over $S(k)$.
For fixed $A$, two such extensions are isomorphic over $S(\Ak)$
by an isomorphism inducing the identity on $A_\Gamma$ if and
only if the two maps $u_\Gamma$ coincide. In particular, for
constant $A$ the isomorphism classes obtained in this way are
parametrized by $\Hom(K,A)$. Taking $A=K$ and $u:L\to K$ the
quotient gives $J_3(S)$ itself.
}

\pf{
For the classification by quadratic forms see
\cite[Proposition~5.1.11 and Remark~5.1.12 of the arXiv version]{zhao25metaplectic}.
We describe the classification by the loop map in order to
compare the two extensions. Put $M=A(1)$. For $p\ge1$ apply
\eqref{eq:vertical-simple-type} to $S^p$. The space of
pointed maps $S^p\to B^3M$ is discrete, and restriction to
the $p$ factors identifies it with
$\Hom_{\Gamma,\rm cont}(L,A)^p$. Indeed at each stage the
pointed mapping space between the third Eilenberg--Mac Lane
spaces is the discrete group of maps of bands, and we take
the filtered colimit.

Use the nerve of $\Spec k\to BS$, with terms $S^p$ pointed
at the identity tuples. The spectral sequence for cohomology
relative to the base point has first page
\eqn{
 E_1^{p,q}=H^q(S^p,1;M)\quad\Longrightarrow\quad
                         H^{p+q}(BS,*;M).
}
Indeed take the fibre of restriction to the constant nerve
of the point term by term. Column zero and rows $q<3$
vanish. In bidegree $(1,3)$ the first differential is
$\operatorname{pr}_2^*-m_S^*+\operatorname{pr}_1^*$, where
$m_S$ denotes multiplication. It vanishes by restriction to
the two factors. Thus in degree four the edge map is an
isomorphism, and the lower relative groups vanish. The edge
map evaluates on the $1$-simplices with their two ends
trivialized, i.e. it is looping. This proves the first
assertion.

Write $a=\Omega\mu:S\to B^3M$. For each $v$ put
\eqn{
 E_v=\{(g,[\lambda]):g\in S(k_v),\
        \lambda:0\to a(g)\text{ in }(B^3M)(k_v)\}.
}
The map $g\mapsto[a(g)]$ to $H^3(k_v,M)$ is zero. Only
the real places need consideration. There it is locally
constant by Section~\ref{sec:third-topology}, and $S(k_v)$
is connected by \cite[Theorem~1.1]{cartanconn}. Thus $E_v$
is an extension of $S(k_v)$ by $H^2(k_v,M)$. The product
of the two paths to $a(g)$ and $a(h)$ is their sum followed
by the identification $a(g)+a(h)\simeq a(gh)$ given by
looping. This is the local construction of
\cite[(2.4) and \S2.1.6]{zhao25metaplectic} before change
of kernel. Indeed a point $b$ of the neutral component
of $(B^3M)(k_v)$ corresponds to the right torsor of paths
$0\to b$ under loops at $0$, acting by precomposition.
Its local sections are given by trivializations
on \'etale neighbourhoods as in \cite[\S2.1.4]{zhao25metaplectic},
precisely the charts of Section~\ref{sec:third-topology}.
Outside finitely many places we use the unique integral path
class over each integral point, since $H^j(\cO_v,M)=0$
for $j=2,3$.

By injectivity of localization in degree three, the only
global component occurring in~\eqref{eq:joint-stage} is zero.
Hence as topological groups
\eqn{
 J_a(S)=\left(\prod_v' E_v\right)\big/\im H^2(k,M).
}
Indeed the global loops act by translation by their localizations.
By Poitou--Tate we have an exact sequence
\eqn{
 H^2(k,M)\longrightarrow\bigoplus_v H^2(k_v,M)
   \longrightarrow H^0(k,M^D)^\vee=A_\Gamma\longrightarrow0 .
}
The second map is the sum of the local duality maps followed
by passage to global
coinvariants. At a real place it uses the inclusion
$\widehat H^{-1}(k_v,A)\hra A_{\Gamma_v}$, and at a complex
place the local group in degree two is zero. This gives
exactly the pushout of \cite[(2.11)--(2.13)]{zhao25metaplectic}
on each open subgroup with integrality imposed away from a
finite set containing the bad and infinite places. Thus
$J_a(S)=E_\mu$. At a rational point the diagonal lift,
written with global section zero, is given by the
localizations of any global path to $a(g)$. This is the
splitting in (2.13) of loc.\ cit.

The map $J_3(S)\to J_a(S)$ respects multiplication. Indeed
the identification $a(g)+a(h)\simeq a(gh)$ induced by
addition on the third bands agrees with that given by looping,
by discreteness of the pointed mapping space for $S\times_k S$.
On kernels the map
is $u_\Gamma$ by functoriality of~\eqref{eq:joint-defect}.
This proves~\eqref{eq:metaplectic-pushout} algebraically.
The continuous bijection from the pushout to $E_\mu$ is a
homeomorphism over each compact neighbourhood in $S(\Ak)$
by Theorem~\ref{th:third-topology} and Lemma~\ref{lem:third-stage}.

Finally every homomorphism from $J_3(S)$ to a finite abelian
group kills $K$. Indeed the products of the lifted unipotents
at a split place in the proof of Lemma~\ref{lem:vertical-simple}
generate a subgroup containing $K$, independently of $S_c$,
and the additive groups are divisible. Given an isomorphism
of the indicated extensions, the two maps from $J_3(S)$ to
the same extension differ by a homomorphism to $A_\Gamma$.
Their restrictions to $K$ therefore coincide. The converse
and the assertions for constant coefficients follow from
the pushout.
}

\cor{[cf.~Theorem~\ref{th:intro-metaplectic}]\label{cor:deligne-three}
Write $S=\prod_i\Res_{k_i/k}S_i$ with $S_i$ absolutely
almost simple and simply connected over $k_i$. Under the
identification $S(\Ak)=\prod_i S_i(\A_{k_i})$ we have
isomorphisms
\eqn{
 K\simeq\prod_i\mu(k_i),\qquad
 J_3(S)\simeq\prod_i E_{\rm Del}(S_i/k_i)
}
of the kernels and of the topological central extensions,
compatible with the rational splittings. Here $E_{\rm Del}$
denotes the extension of \cite[(6.4.8)]{del96central}.
}
\pf{
Suppose first that $S$ is absolutely almost simple.
Put $m=|\mu(k)|$ and take $A=\mu_m$, a constant module.
By \cite[(1.10.1), Theorem~3.5 and \S3.6]{del96central}
we have a canonical generator
\eqn{
 c\in H^4(BS,*;\mu_m^{\otimes2})\simeq\Z/m.
}
By Theorem~\ref{th:metaplectic-pushout} it gives a map
$u_\Gamma:K\to\mu_m$ of order $m$. Since $L\simeq
\widehat{\Z}(1)$ and $|K|=m$ by Lemma~\ref{lem:vertical-simple},
this map is an isomorphism.

It remains to identify $E_c$ with the extension of Deligne.
We recall the comparison in \cite[\S2]{zhao25metaplectic}.
Write $c_3+c_2+c_1+c_0$ for a representative of $c$ as in
\cite[\S2.4]{del96central}. Over $g\in S(k_v)$ a path from
$0$ to $(\Omega c)(g)$ is given up to homotopy by a cochain
$a$ with $da=c_3(g)$, modulo coboundaries. With the signs of
loc.\ cit.\ the product over $g,h$ is given by
\eqn{
                 (a,b)\longmapsto a+b+c_2(g,h).
}
These are (2.4.4) and (2.4.5) of loc.\ cit. The local sections
in \S2.9 there are given by the same trivializations on
\'etale neighbourhoods, and the splittings in \S5.12 are
given by the unique integral path classes at the good places.
For $n=m$ the map in (6.3.1)--(6.3.2) is the sum of the
local invariant maps with coefficients in $\mu_m$, since
$\mu_m\subset k$. Thus the pushout of the restricted product
is $E_c$. In (6.4.5)--(6.4.8) the lift of $g\in S(k)$ is
obtained by localizing a global $a$ with $da=c_3(g)$, just
as in the proof of Theorem~\ref{th:metaplectic-pushout}.

In general put $m_i=|\mu(k_i)|$ and
\eqn{
 A=\bigoplus_i\operatorname{Ind}_{k_i}^k\mu_{m_i},\qquad
 M_i=\mu_{m_i}^{\otimes 2},\qquad
 M=A(1)\simeq\bigoplus_i\operatorname{Ind}_{k_i}^k M_i.
}
By Shapiro's lemma take the class in $H^4(BS,*;M)$
corresponding to the pullbacks of the generators
$c_i\in H^4(BS_i,*;M_i)$ by $BS_{k_i}\to BS_i$.
On $L=\bigoplus_i\operatorname{Ind}_{k_i}^k\widehat{\Z}(1)$
its loop map is the sum of the induced maps for $c_i$, as
one sees by restriction to the geometric factors. Thus it
induces an isomorphism on coinvariants. At $v$ the same
adjunction identifies the paths with tuples of paths for
$S_i$ at the places above $v$, compatibly with products
and the integral splittings. Shapiro's isomorphisms give
the commutative diagram
\eqn{
 \xymatrix{
 H^2(k,M)\ar[r]\ar[d]_{\sim}
      &\displaystyle\bigoplus_v H^2(k_v,M)\ar[d]^{\sim}\\
 \displaystyle\bigoplus_i H^2(k_i,M_i)\ar[r]
      &\displaystyle\bigoplus_i\bigoplus_w H^2(k_{i,w},M_i),
 }
}
where the horizontal maps are localization and the summand
at $v$ on the right corresponds to the summands at $w\mid v$.
By local duality and $\inv_v\Cor_{k_{i,w}/k_v}=\inv_w$
on Brauer groups, the induced map on cokernels is the
canonical isomorphism
\eqn{
                 A_\Gamma\xra{\sim}\bigoplus_i\mu(k_i).
}
Thus the quotients by the global classes in
Theorem~\ref{th:metaplectic-pushout} give the asserted
isomorphism of extensions. It preserves the rational
splittings since localization of global paths commutes
with the same adjunction.
}

\thm{[The closure at the third truncation, cf.~Theorem~\ref{th:intro-vertical}]\label{th:vertical-three}
\label{cor:vertical-three-cech}
In the notation of Theorem~\ref{th:vertical-torsors},
for $n=3,\infty$ we have
\eq{\label{eq:vertical-three}
 p_*^{-1}J_n^{\clobs/\mathcal B}(\X)
    =J_n^{\clobs/\mathcal B}(\mathcal Y)\,
                   \rho_{S_c}^{-1}\bigl(S_c(\A_{k,f})\bigr),
}
where we take the identity at infinity. We may replace
$S_c(\A_{k,f})$ by the fixed compact subset of
Theorem~\ref{th:vertical-torsors}. Moreover
\eq{\label{eq:vertical-three-twists}
 J_n^{\clobs/\mathcal B}(\X)=
 \coprod_{\sigma\in H^1(k,G)}
    p_{\sigma,*}\bigl(J_n^{\clobs/\mathcal B}(\mathcal Y_\sigma)\bigr).
}

Theorem~\ref{th:vertical-cech} holds with
$\mathcal J_\infty^{\clobs/\mathcal B}$ in place of
$\mathcal J_2^{\clobs/\mathcal B}$. The same holds for
Corollary~\ref{cor:vertical-quotient} with $\mathcal J_\infty$
and the action in~\eqref{eq:vertical-three}.
}
\pf{
It suffices to take $n=3$. Write $K_c\subset S_c(\A_{k,f})$
for the compact set and put $L_c=\rho_{S_c}^{-1}(K_c)$,
compact by Theorem~\ref{th:third-topology}. We claim
\eqn{
                         J_3(G)=D(G)L_c .
}
After projection by $\rho_G$ this follows from
\eqref{eq:vertical-three-projection} and
Theorem~\ref{th:vertical-torsors} for $G\to\Spec k$.
Moreover $\ker\rho_S\to\ker\rho_G$ is surjective. Indeed
$S\to G$ induces an isomorphism on third bands at the
identity. We may pass to $G^\circ$, discard the contractible
unipotent radical and use the finite \'etale isogeny from
$S\times T$ to the Levi subgroup as in the proof of
Theorem~\ref{th:joint-torsors}. A finite \'etale cover
preserves the higher bands and the torus has none, as is
seen by taking all power covers. Apply
Proposition~\ref{pr:joint-three-fibre} at the identity and
then take the quotient by loops. The contribution of
$S_o$ lies in $D(G)$ by Lemma~\ref{lem:vertical-simple}
and commutes with $L_c$. That of $S_c$ is absorbed in
$L_c$, proving the claim.

Every element of $R_3^{\mathcal B}(\X)$ lifts to
$R_3^{\mathcal B}(\mathcal Y_\sigma)$ on its unique twist.
Indeed choose the twist on which the initial rational point
lifts rationally and lift the chains from this point as
in Theorem~\ref{th:vertical-torsors}. Transport commutes with
projection. Thus for points in the image of $p_*$ we may
use $\mathcal Y$ itself by uniqueness. The fibres of $p_*$
are $J_3(G)$-orbits, so
\eqn{
 p_*^{-1}R_3^{\mathcal B}(\X)
                  \subseteq J_3^{\clobs/\mathcal B}(\mathcal Y)L_c .
}
The right hand side is closed by compactness of $L_c$.
Since $p_*$ is open, taking closures gives the required
inclusion. The reverse inclusion holds for the whole group
in~\eqref{eq:vertical-three} since the action is over $\X$.
Apply this formula to the unique twist of each point to
obtain~\eqref{eq:vertical-three-twists}.

The Cartesian formula for $\mathcal J_\infty$ in
Theorem~\ref{th:joint-torsors} and~\eqref{eq:vertical-three}
give the quotient formula and the implication from {\rm(i)}
to {\rm(ii)} in Theorem~\ref{th:vertical-cech} at $n=\infty$.
For the converse take
$y,h$ as in the proof of Theorem~\ref{th:vertical-cech}
and lift $h$ to $J_3(S_0)$ by Theorem~\ref{th:third-topology}.
By Lemma~\ref{lem:vertical-simple} for $\SL_d$, the diagonal
of $y$ and its translate by this lift both belong to
$J_\infty^{\clobs/\Spec k}(Y_\sigma)$. They have the same
image on the base. Any chain of edges joining them would
project by~\eqref{eq:vertical-three-projection} to a chain
joining the two vertices excluded in that proof.
}

\subsubsection{The two obstruction spaces of a single torsor}

Let $\X$ and $a:\X\to\mathcal H$ be as in
Theorem~\ref{th:single-torsor}. For an open $\mathcal V\subseteq\X$
with complement of codimension at least two and $\eta\in\mathcal H(k)$
put
\eqn{
 W_\eta=\mathcal V\times_{\mathcal H,\eta}\Spec k,\qquad
 H_\eta=\Aut(\eta),\qquad
 \Delta_\eta=\rescl{H_\eta(k)H_\eta(k_\infty)^+}
                        \subseteq H_\eta(\Ak).
}
Here $H_\eta(k_\infty)^+$ denotes the identity component at
infinity. The gerbe $\mathcal H$ and the groups are independent
of the open. Let $S_\eta$ be the simply connected cover of
the derived group of $H_\eta^\circ$. Write $\pi_3$ for the
third homotopy group of the geometric profinite type.
Put
\eq{\label{eq:single-third-band}
 C_\eta=\coker\bigl(\pi_3 S_\eta\to\pi_3 W_\eta\bigr),
 \qquad
 K_\eta=\Hom_{\rm cont}(C_\eta,\Q/\Z(1))^\Gamma .
}
The map is induced by the orbit of any geometric point of
$W_\eta$. It is independent of the point, since $\bar W_\eta$
is connected and simply connected by~\eqref{eq:trivial-Y}
and purity. In particular it is Galois equivariant.

\thm{[see~\eqref{th:intro-single-joint}]\label{th:single-joint}
There is a finite covering $E_\eta\to W_\eta(\Ak)$, a torsor
under a quotient of $K_\eta^\vee$, with an action of
$\Delta_\eta$ lifting
its action on $W_\eta(\Ak)$. With the quotient topologies
we have a commutative diagram
\eq{\label{eq:single-joint}
 \xymatrix@C=3em{
 \displaystyle\coprod_{[\eta]} E_\eta/\Delta_\eta
       \ar[r]^-{\sim}\ar[d]& J_3(\mathcal V)\ar[d]^{\rho_{\mathcal V}}\\
 \displaystyle\coprod_{[\eta]} W_\eta(\Ak)/\Delta_\eta
       \ar[r]^-{\sim}& J_2(\mathcal V)
 }
}
whose horizontal maps are homeomorphisms. Here $[\eta]$
runs through the isomorphism classes in $\mathcal H(k)$.
There is a natural lift $e_\eta:W_\eta(k)\to E_\eta$.
The inverse images of the closures of the diagonals in the
two rows, before taking the quotients, are respectively
\eq{\label{eq:single-closures}
 \ol{e_\eta(W_\eta(k))\Delta_\eta}\ \subseteq E_\eta,
 \qquad
 \rescl{W_\eta(k)H_\eta(k_\infty)^+}\ \subseteq W_\eta(\Ak).
}
In particular density at the second truncation is equivalent
to the equality
$\rescl{W_\eta(k)H_\eta(k_\infty)^+}=W_\eta(\Ak)$
for every $\eta$. If $\mathcal V$ is an algebraic space,
$\rho_{\mathcal V}$ is a finite covering of constant degree
on each nonempty summand. If $K_\eta=0$ for every $\eta$ with
$W_\eta(\Ak)\ne\varnothing$, the same criterion holds for
the full type.
}
\pf{
If $\mathcal H(k)$ is empty, both spaces vanish by
Theorem~\ref{th:joint-torsors}. Otherwise the $W_\eta$
are all the twists of any one of them. Fix $\eta$ and
write $W,H,S,\Delta$ for $W_\eta,H_\eta,S_\eta,\Delta_\eta$.
By~\eqref{eq:trivial-Y}, purity and Kummer we have
$H^2(\bar W,\mu_m)=0$ for every $m$. Thus $P_2W=*$ by
simple connectedness and Theorem~\ref{th:continuous-type}.
In particular $\mathcal J_2(W)=W(\Ak)$ is $0$-truncated, and $J_2(W)=W(\Ak)$ with
its restricted product topology, by the constant test.

The image of $J_2(H)$ in $H(\Ak)$ equals $\Delta$. Indeed
$S_c=1$ by the calculation with the frame groups in the
proof of Theorem~\ref{th:one-equivalence}. It uses only
that the adjoint factors are inner forms of $\PGL_{n_i}$
over their fields of definition with $n_i\ge3$. Apply
Theorem~\ref{th:vertical-torsors} to $H\to\Spec k$ and
Proposition~\ref{pr:vertical-image}. The image of $J_3(H)$
is the same by Theorem~\ref{th:third-topology}.
By the open orbit maps of Theorem~\ref{th:vertical-torsors}
we obtain the bottom row of~\eqref{eq:single-joint} and
\eqn{
       J_3(\mathcal V)\simeq
             \coprod_{[\eta]} J_3(W_\eta)/J_3(H_\eta).
}

Suppose $W(\Ak)\ne\varnothing$. Since $P_2W=*$, its third
type has a global section by Theorem~\ref{th:joint-obstruction}.
As in~\eqref{eq:vertical-simple-type} we may therefore use
a tower of pointed third Eilenberg--Mac Lane spaces.
Proposition~\ref{pr:joint-three-fibre} gives on each fibre
of $\rho_W$ a simply transitive action of
\eqn{
       A_W=\bigl(\Hom_{\rm cont}(\pi_3 W,\Q/\Z(1))^\Gamma\bigr)^\vee.
}
There is no quotient by loops. This group is finite by
Lemma~\ref{lem:third-weight}. It acts by homeomorphisms.
Indeed at each pointed stage $B^3M$ its action is given
by translation of the adelic paths by classes in
$\bigoplus_v H^2(k_v,M)$ modulo global classes, as in
Proposition~\ref{pr:joint-three-fibre}. These translations
are continuous by the topology of~\eqref{eq:joint-stage}.
Since $\rho_W$ is open, the free action of this finite group
makes it a covering.

Put $N=\ker(J_3(H)\to\Delta)$. We claim that $N$ acts on
$J_3(W)$ through a fixed subgroup of translations in $A_W$.
Indeed its elements belong to $J_3(H^\circ)$, as we see by
projection to the finite component group. Choose the above
section $w_0$ as origin of $P_3W$. In these coordinates the
action on third types has the form
\eqn{
      P_3W\times P_3H^\circ\to P_3W,\qquad
               (w,h)\longmapsto w+\phi(h),\qquad
                \phi(h)=w_0 h .
}
To check this at a pointed stage of the target subtract the
value at $w_0$. The remaining family of pointed maps out of
$P_3W$ is constant in $h$. Indeed their geometric mapping
space is discrete, by the pointed calculation in
Proposition~\ref{pr:joint-three-fibre} and passage to a
filtered colimit. The parameter is geometrically connected
and the value at $1$ is the projection of $w$. This gives
the formula over $k$ compatibly at all stages, relative to
$h=1$ with the given identity of the action there. For an
element of $N$ the adelic point of $H$ is $1$. Thus only
the image by $\phi$ of its global section and identifying
path is added to the section and path for $W$. This gives
the asserted translation, independent of the adelic point
of $W$.

Let $B_W\subseteq A_W$ be the image of $N$. Already
$\ker\rho_H\subseteq N$ acts through the image in $A_W$
of $\ker\rho_S$, by the proof of Theorem~\ref{th:vertical-three}.
By functoriality in Proposition~\ref{pr:joint-three-fibre}
the dual of the quotient by this latter image is
\eqn{
 \ker\bigl(
 \Hom_{\rm cont}(\pi_3 W,\Q/\Z(1))^\Gamma
 \to\Hom_{\rm cont}(\pi_3 S,\Q/\Z(1))^\Gamma\bigr)=K_\eta.
}
Thus $A_W/B_W$ is a quotient of $K_\eta^\vee$. We take
\eqn{
                  E_\eta=J_3(W)/N=J_3(W)/B_W.
}
The action of $J_3(H)$ descends to a continuous action of
$\Delta$ on $E_\eta$. Indeed $J_3(H)\to\Delta$ is a quotient
map since inverse images of compact sets are compact by
Theorem~\ref{th:third-topology} and $\Delta$ is first
countable. It is therefore open, being a homomorphism of
topological groups. This proves~\eqref{eq:single-joint}.

Take $e_\eta$ induced by $\delta_{3,W}$. A rational point
of $\mathcal V$ lifts rationally on the twist given by its
image in $\mathcal H(k)$. By uniqueness this is the only
summand containing its diagonal in either row. Thus the
inverse images of the diagonals are the $\Delta$-orbits
of $e_\eta(W(k))$ and $W(k)$, respectively. Both quotient
maps are open, so the assertion follows on taking closures,
since $W(k)H(k)=W(k)$.

If $\mathcal V$ is an algebraic space, the action of
$\Delta$ on $W(\Ak)$ is free by the torsor law. It follows
that the fibres of $\rho_{\mathcal V}$ on this summand
all have cardinality $|A_W/B_W|$. Apply openness as in
Theorem~\ref{th:third-finite}.
}

\subsection{Descent across a closed substack}

Let $j:U\hra Y$ be a dense open immersion and $p:V\to Y$
a smooth morphism. Put $D=Y\setminus U$ and $V_U=V\times_Y U$.
For a locally constant sheaf $Q$ of finite $n$-types on
$Y_{\et}$ we write $Q(T)$ for the space of sections of its
inverse image on $T_{\et}$.

\thm{[see~\eqref{th:intro-excision}]\label{th:boundary-descent}
Let $n\ge1$.
For $y\in D$ of codimension $c$ in $Y$ with $2c\le n+1$,
assume that $V_{\bar y}$ is nonempty. For $2c\le n$ assume
in addition that $V_{\bar y}$ is connected and
\eqn{
         H^i(V_{\bar y},\Z/m)=0\qquad(1\le i\le n-2c,\ m\ge1).
}
Then the natural map
\eq{\label{eq:boundary-descent}
 Q(Y)\xra{\sim} Q(U)\times^h_{Q(V_U)} Q(V)
}
is an equivalence. In particular the square
\eqn{
 \xymatrix{
 P_n V_U\ar[r]\ar[d]&P_n V\ar[d]\\
 P_n U\ar[r]&P_n Y
 }
}
is a pushout in pro-objects in finite $n$-types over $k$.
}

\pf{
By descent on the nerve of an \'etale scheme atlas of $Y$
we may suppose that $Y$ is a scheme. The hypotheses
are preserved under \'etale base change. We first consider
the case of a locally constant sheaf of finite groupoids.
Restriction to a dense open of a smooth stack is fully
faithful on sections of such a sheaf, since the sheaves of
isomorphisms are finite \'etale and a section extends uniquely
on each normal scheme chart.

Restriction is an equivalence if the complement has
codimension at least two. Indeed, \'etale
locally we have a disjoint union of classifying stacks of
finite groups. Extend the torsors by purity of the branch
locus \cite[0BMB]{sp} and their descent data by full faithfulness.

The image of $U\amalg V\to Y$ misses a closed subset of
codimension at least two. On $V\times_Y V$ the given
identification over $V_U$ induces an isomorphism between
the two pullbacks over $U$. It extends uniquely by full
faithfulness since $V\times_Y V$ is smooth over $Y$.
The cocycle condition holds by the same argument. Smooth
surjections have \'etale local sections. Descent over the
image and extension across its complement give
\eqref{eq:boundary-descent} in this case.

For any finite locally constant abelian sheaf $A$ on $Y$,
we claim that
\eq{\label{eq:boundary-supports}
 H^i_D(Y,A)\longrightarrow H^i_{p^{-1}D}(V,p^*A)
 \quad\text{is bijective for }i\le n
 \text{ and injective for }i=n+1.
}
Filter the supports by codimension in $Y$, using on $V$
the inverse images of the same closed sets. In total degree
$i$ the map on the terms of the first page in codimension
$c$ is
\eqn{
 \bigoplus_{y\in D\cap Y^{(c)}} H^{i-2c}(k(y),A_y(-c))
 \longrightarrow
 \bigoplus_{y\in D\cap Y^{(c)}} H^{i-2c}(V_y,A_y(-c)).
}
Here $Y^{(c)}$ denotes the set of points of codimension $c$.
Indeed take the filtered colimit of the localization sequences
for closed sets $Z'\subset Z\subset D$ of codimensions at
least $c+1,c$, respectively. After increasing $Z'$ we may
take $Z\setminus Z'$ smooth of pure codimension $c$ and
apply purity for smooth pairs
\cite[Expos\'e~XVI, Th\'eor\`eme~3.7]{sga4iii} on $Y\setminus Z'$
and on every term of the nerve of a quasi-compact separated
\'etale scheme atlas of $V\setminus p^{-1}Z'$. The purity
isomorphisms commute with smooth pullback, hence give the
comparison on $V$ by descent for cohomology with supports.
Taking the colimit over the opens of the closures of the $y$
gives the displayed map by continuity of \'etale cohomology
\cite[09YQ]{sp}. Indeed we may restrict a fixed atlas of $V$
and in each total degree only finitely many terms of its
nerve occur.

For $2c\le n$, Hochschild--Serre gives an isomorphism in
degrees at most $n-2c$ on each summand and an injection
in degree $n+1-2c$. Indeed row zero is unchanged and rows
$1,\ldots,n-2c$ vanish. For $2c=n+1$ we need only injectivity
in degree zero, which follows from nonemptiness. Thus
each graded piece of the cone of the comparison of the
two filtered complexes has zero cohomology through degree
$n$. The filtration is finite, giving~\eqref{eq:boundary-supports}.

Suppose now that~\eqref{eq:boundary-descent} holds for
$\tau_{\le r-1}Q$, $2\le r\le n$. Fix a section $b$ of this
truncation on $Y$ and a lift to $\tau_{\le r}Q$ on $U$.
Put $A=b^*\pi_r Q$. The obstruction to lifting $b$ with
the prescribed identification on $U$ belongs to
$H^{r+1}_D(Y,A)$. Indeed it is the pullback of the Postnikov
class with its given nullhomotopy on $U$. If it vanishes,
a choice of lift identifies the space of lifts with
\eqn{
 \operatorname{fib}\bigl((B^rA)(Y)\to(B^rA)(U)\bigr),
 \qquad \pi_i=H_D^{r-i}(Y,A)\quad(0\le i\le r).
}
The same holds on $V$ with the pulled back data.
By~\eqref{eq:boundary-supports} the obstruction vanishes
if it vanishes on $V$ and the map on the spaces of lifts
is an equivalence. This proves~\eqref{eq:boundary-descent}
by induction. For $Q$ pulled back from $k$ apply
\eqref{eq:finite-mapping}.
}

\rk{\label{rk:boundary-low}
For $n=2$ only the geometric generic fibres over the divisors
in $D$ occur. They must be nonempty and connected. For $n=3$
we require in addition that their $H^1(-,\Z/m)$ vanish for
all $m$ and that $V_y\ne\varnothing$ at the points of $D$
of codimension two in $Y$. No properness of $p$ is required.
}

\eg{\label{eg:boundary-sharp}
Let $Y=\A^c$, $D=\{0\}$, $c\ge1$, and $Q=B^n(\Z/2)$.
If $j=n-2c\ge0$, put
\eqn{
           V=Y\times F,\qquad
           F=(z_0^2+\cdots+z_j^2=1)\subset\A^{j+1}.
}
For $j=0$ the fibre has two components. For $j>0$
its only nonzero reduced geometric cohomology is in
degree $j$. Indeed $F(\C)$ retracts onto the real sphere
by writing $z=x+iy$, $x\cdot y=0$, $|x|^2=1+|y|^2$ and
contracting $y$ while keeping the direction of $x$ fixed.
Apply comparison. The generator of $H^j(\bar F,\Z/2)$
for $j>0$ lifts to $F$ by Hochschild--Serre. The only
possible differential has target in row zero and vanishes
since $F(k)\ne\varnothing$. Thus in degree $n$ the map
\eqref{eq:boundary-supports} is not surjective, by purity.
This contradicts the equivalence on fibres over zero
required by~\eqref{eq:boundary-descent}.

For $2c=n+1$ take $V=U$. The map in
\eqref{eq:boundary-descent} is then restriction to $U$.
It fails to be surjective on components, since
$H^{n+1}_D(Y,\Z/2)=\Z/2$ maps to zero in $H^{n+1}(Y,\Z/2)$.
Indeed restriction from $Y$ to any $k$-point outside $D$
is an isomorphism by homotopy invariance.
}

\prop{\label{pr:boundary-pic}
Let $U$ be a smooth geometrically integral $k$-variety
and $Y$ a smooth projective compactification. Suppose that
$\pi_1^{\et}(\bar U)=1$, $\Br\bar U=0$ and $\Pic\bar U$
is a lattice. Let $E$ be the set of prime divisors of
$\bar Y$ in $\bar Y\setminus\bar U$. Then the following
are equivalent.
\enmt{[(i)]
\item $P_2U\to P_2Y$ admits a retraction over $k$.
\item The exact sequence of Galois modules
\eq{\label{eq:boundary-pic}
 0\longrightarrow\Z[E]\longrightarrow\Pic\bar Y
        \longrightarrow\Pic\bar U\longrightarrow0
}
splits.
}
}

\pf{
The geometric units on $U$ are constant. Indeed modulo
constants they form a subgroup of $\Z[E]$ and are divisible
by Kummer and simple connectedness. This gives exactness
in~\eqref{eq:boundary-pic}. Also $\pi_1^{\et}(\bar Y)=1$
and $\Br\bar Y=0$ by restriction to $\bar U$.

Suppose {\rm(i)} holds. Taking geometric fibres as in
Theorem~\ref{th:continuous-type} and applying $H^2(-,\mu_m)$
gives a Galois equivariant splitting modulo $m$ for every
$m$, by Kummer. Choose a finite quotient $G$ through which
the action on~\eqref{eq:boundary-pic} factors and put
$B=\Hom_\Z(\Pic\bar U,\Z[E])$. The extension class belongs
to $H^1(G,B)$. Its reduction in $H^1(G,B/mB)$ vanishes.
Taking $m=|G|$ gives {\rm(ii)}, since $mH^1(G,B)=0$.

Conversely, fix a splitting in {\rm(ii)}. For $a:U\to Q$
with $Q$ a finite $2$-type over $k$, consider on $(\Spec k)_{\et}$
the sheaf of spaces
\eqn{
               K\longmapsto
  \operatorname{fib}_{a_K}\bigl(Q(Y_K)\to Q(U_K)\bigr).
}
Its geometric stalk is the corresponding fibre over $\kb$
by continuity. Choose $u\in U(\kb)$ and evaluate on both
sides at $u$. We may compute the fibre on based mapping
spaces with value $a(u)$ at $u$. For $T=\bar U,\bar Y$ these
spaces are discrete, with sets of components
\eqn{
        H^2(T,A)=\Pic T\otimes_\Z A(-1),\qquad
                         A=\pi_2(Q_{\kb},a(u)).
}
Indeed the based map to the first truncation is uniquely
trivial by simple connectedness. The remaining based maps
are to $B^2 A$ and have no higher homotopy by the vanishing
of $H^1(T,A)$ and reduced $H^0(T,A)$. The displayed formula
follows by Kummer for cyclic coefficients and additivity.

Thus the sheaf of extensions with the prescribed identification
on $U$ is a sheaf of sets. Tensoring the fixed splitting with
$A(-1)$ selects an element of its geometric stalk. This
selection is independent of $u$. Indeed transport along a
geometric path in $\bar U$ identifies the two coefficient
groups, and the splitting is natural in this identification.
It is therefore Galois equivariant, so the selected element
descends to $k$. The same naturality gives compatibility
with all maps of tests. Taking the limit over the stages
of $P_2U$ gives a map $P_2Y\to P_2U$ with the required
identification on $P_2U$. There is no further choice of
coherences since the extension spaces are discrete.
}

\subsubsection{Lifting along modifications}

\thm{[Lifting along modifications, cf.~Theorem~\ref{th:intro-joint-modification}{\rm(i)}]\label{th:joint-modification}
Let $q:\mathcal V\to\mathcal M$ be a morphism of smooth
separated geometrically integral Deligne--Mumford stacks of
finite type over $k$. Suppose $q$ is an isomorphism over an
open $\mathcal W\subseteq\mathcal M$ whose complement in
$\mathcal M$ has codimension at least two. Then $q$ satisfies
\eqref{eq:joint-fibre-trunc}. For $n=2,3,\infty$ the map
\eq{\label{eq:root-prescribed}
 \mathcal J_n(\mathcal V)\longrightarrow
 \mathcal J_n(\mathcal M)\times^h_{\mathbf M(\Ak)}
                                      \mathbf V(\Ak)
}
is surjective on components, where $\mathbf M(\Ak)$ and
$\mathbf V(\Ak)$ are the adelic groupoids.
}

\pf{
First let $n=2$. For an adelic object $x$ of $\mathcal M$
and a finite $2$-type test $a:\mathcal M\to Q$ put
\eqn{
 F_a(x)=\operatorname{fib}_x\bigl(\mathcal J_a(\mathcal M)
                                      \to\mathbf M(\Ak)\bigr).
}
An object consists of $s\in Q(k)$ and paths $s_v\to a(x_v)$
integral almost everywhere. We use the following consequences of
Lemma~\ref{lem:joint-limit} and Proposition~\ref{pr:joint-compact}.
\enmt{[(a)]
\item $\pi_0F_a(x)$ is compact Hausdorff, with continuous
maps under refinements.
\item For a tower $(a_i)$ representing $P_2\mathcal M$ the
components of the fibre at $x$ of $\mathcal J_2(\mathcal M)$
are $\lim_i\pi_0 F_{a_i}(x)$.
}
Indeed the possible $[s]$ form a finite set by the argument
over the compact set $\{x\}$. For each $s$ we have the
restricted product of the finite local sets of path classes,
modulo global loops at $s$. On each integral box only
finitely many global loop classes identify two points by
Hermite--Minkowski as in Lemma~\ref{lem:joint-limit}, now
with the underlying isomorphism of $x$ fixed to be the
identity. Thus the quotient is Hausdorff. The argument with
$H^1(k,s^*\pi_2 Q)$ in Proposition~\ref{pr:joint-compact}
puts representatives in one compact integral box. Prescribing
the identification over $x$ does not affect integrality since
isomorphisms of integral underlying objects extend by
finiteness of the diagonal. This proves (a). The path classes
between two objects are compact as in Lemma~\ref{lem:joint-limit},
by fixing the underlying isomorphism there. Its tower argument
gives (b).

Fix $\xi\in\mathcal J_2(\mathcal M)$ over $x$ and an adelic
object $y$ of $\mathcal V$ with $q(y)\simeq x$. At $a$ the
paths of $\xi$ give an adelic object $x_s$ of a geometrically
connected component $\mathcal T\subseteq\mathcal M_s$ defined
over $k$, with $x_s\in\mathcal T(\Ak)^{\EB}$ by
Theorem~\ref{th:joint-obstruction}. Pairing it with $y$ gives
\eqn{
 y_s\in(\mathcal T\times_{\mathcal M}\mathcal V)(\Ak)^{\EB}.
}
Indeed $\mathcal T$ is a finite gerbe over a finite \'etale
cover of $\mathcal M$. Thus the pullback is smooth and
geometrically integral, since its open over $\mathcal W$ is
so and dense by smoothness over $\mathcal V$. The complement
of this open in $\mathcal T$ still has codimension at least
two. As in Lemma~\ref{lem:blowup}, purity on $\mathcal T$
and restriction to the common open give an equivalence on
finite \'etale covers and an isomorphism on Brauer groups,
also after finite \'etale base change. This proves the
assertion by pairing with the lifts on each twist. All
identifications used in forming the pairs are integral
almost everywhere by the finite diagonal.

Lift $y_s$ by Theorem~\ref{th:joint-obstruction} and project
to $\mathcal J_2(\mathcal V)$, keeping the identification
over $y$. Its image in $\pi_0 F_a(x)$ is the prescribed
component by the tautological path on $\mathcal M_s$.
By (a) and (b) for $\mathcal V$ the components over $y$ form
a compact space. The conditions just imposed are closed and
any finitely many can be imposed at once by taking the
product of the tests. By (b) for $\mathcal M$ this gives
\eqref{eq:root-prescribed} for $n=2$.

We next claim that the inclusion of $\mathcal W$ induces
an isomorphism on geometric second types and a surjection
on geometric $\pi_3$. The first assertion follows by purity
as in Theorem~\ref{th:third-descent}. To see the second, fix
a geometric point in $\mathcal W$. For $Z=\ol{\mathcal W}$
or $\ol{\mathcal M}$ put
\eqn{
             B_Z=PZ\times^h_{P_1 Z}* .
}
These simply connected pro-spaces have the same higher
homotopy groups as $PZ$. Indeed in a system of pointed
finite stages take the fibres over the first truncations.
Equivalently $B_Z$ is the inverse limit of the types of the
connected pointed finite Galois covers of $Z$, by
Lemma~\ref{lem:joint-base-change} applied to the finite
quotients of $\pi_1 Z$. The covers correspond by purity.
On each such cover restriction is an isomorphism in degree
two and injective in degree three for every finite constant
abelian group $A$, by purity with supports. Taking filtered
colimits gives the same assertion on $B_Z$. Moreover the
map on second types of the $B_Z$ is an equivalence, by the
fibre description.

For $B=B_Z$ the third Postnikov fibration gives
\eqn{
 H^3(\tau_{\le2}B,A)\to H^3(B,A)\to
 \Hom_{\rm cont}(\pi_3 B,A)\to H^4(\tau_{\le2}B,A).
}
Indeed use the simply connected stages above and take the
filtered colimit of the low degree sequences. The first and
last terms are unchanged under restriction and the second
maps injectively. Thus restriction on continuous characters
is injective, proving the claim.

As $\mathcal W\to\mathcal M$ factors through $\mathcal V$,
$q$ induces surjections on geometric $\pi_2$ and $\pi_3$.
It induces an isomorphism on $\pi_1$ by the argument with
finite covers above. The homotopy sequences therefore give
\eqref{eq:joint-fibre-trunc}. Indeed the two fibres there are
connected and simply connected and their second homotopy
groups are both the kernel on $\pi_2$. One may take the
sequences on a common system of pointed finite stages,
using exactness of inverse limits of finite groups.

Now apply Proposition~\ref{pr:joint-higher-lift} to the
lift at $n=2$. This gives~\eqref{eq:root-prescribed} for
$n=\infty$. For $n=3$ lift the given component to the full
type by Theorem~\ref{th:joint-truncation}, transport the
adelic identification along the chosen path and truncate
the resulting lift.
}

\cor{[Approximation after modification, cf.~Theorem~\ref{th:intro-joint-modification}{\rm(i)}]\label{cor:joint-modification}
For every smooth separated geometrically integral
Deligne--Mumford stack $\X$ of finite type over $k$ there
exists a morphism $g:U\to\X$ from a smooth geometrically
integral quasi-projective $k$-variety such that
\eq{\label{eq:joint-modification}
 g_*J_n(U)=J_n(\X),\qquad
 g_*\bigl(\ol{\delta_{n,U}(U(k))}\bigr)
                   =\ol{\delta_{n,\X}(\X(k))}
                     \quad(n=2,3,\infty).
}
We may take the same $g$ as in~\eqref{eq:cohdes-modification}
with rank and codimensions at least three. In the first
equality we may prescribe the adelic lift with its
identification over $\X$.
}
\pf{
Write $g=bu$ as in Lemma~\ref{lem:cohdes-atlases}.
For $b$ apply Theorem~\ref{th:joint-modification} at each
blowup and use Lemma~\ref{lem:blowup} for adelic surjectivity.
For $u$ a frame of the prescribed adelic line gives the lift
for $n=2$ as in Theorem~\ref{th:joint-descent}. For $n=3$
use~\eqref{eq:joint-range} and for $n=\infty$ use
Theorem~\ref{th:joint-truncation}, transporting identifications
as above. This proves the first equality.

For $u$ the second equality now follows from
\eqref{eq:joint-saturated} and~\eqref{eq:third-saturated}.

For $b$ every rational object lifts. Let
$\delta_{n,\X}(x_i)$ converge to $\xi$ in $J_n(\X)$ and
denote the projection to $\X(\Ak)$ by $p$. Then
\eqn{
           K=\{p(\xi)\}\cup\{p(\delta_{n,\X}(x_i)):i\ge1\}
}
is compact.
The inverse image of $K$ under $b$ on ad\`eles is compact by the
proof of Lemma~\ref{lem:cohdes-atlases}. Thus any sequence
of diagonal lifts has a cluster point by
Proposition~\ref{pr:joint-compact} and
Theorem~\ref{th:third-topology}. This suffices since these
spaces are Hausdorff and first countable by the local
charts, open quotients and countable towers of
Lemma~\ref{lem:joint-limit} and Section~\ref{sec:third-topology}.
}

\subsubsection{The second and third types in the reduction to root stacks}

In~\eqref{eq:root-diagram} the morphism
$\mathcal R_m\to\mathcal P$ extends $U\to\mathcal P$.
Thus for the root stack the splitting corresponding to
\eqref{eq:boundary-pic} is given by pullback.
For an arbitrary fundamental group we consider the prime
divisors on all finite covers. Take $q,\mathcal W$ as
in Theorem~\ref{th:joint-modification} and fix a geometric
point of $\mathcal W$. Let $\mathcal M_i$ run through the
connected pointed finite \'etale Galois covers of $\mathcal M$
over $k$, with group $G_i$. Put
$\mathcal V_i=\mathcal V\times_{\mathcal M}\mathcal M_i$
and similarly for $\mathcal W_i$. Let $I_i$ be the finite
$G_i$-set of prime divisors of $\mathcal V_i$ outside
$\mathcal W_i$, taken over $k$. For $j$ dominating $i$ the
pullback of $D\in I_i$ is the sum of the $D'\in I_j$ over
$D$, each with multiplicity one.

\prop{[The second homotopy type, cf.~Theorem~\ref{th:intro-joint-modification}{\rm(i)}]\leavevmode\label{pr:modification-type}
We have a natural equivalence
\eq{\label{eq:root-second-twisted}
 P_2\mathcal V\simeq\varprojlim_{i,d}
 \left(P_2\mathcal M\times^h_{BG_i}
                  [(B^2\mu_d)^{I_i}/G_i]\right).
}
The maps to $BG_i$ are given by $\mathcal M_i$ and by the
quotient, respectively. The transition maps on the powers
of $B^2\mu_d$ are addition along $I_j\to I_i$ and the usual
power maps for divisibility in $d$. In particular $P_2q$
admits a section.

If $\pi_1^{\et}(\ol{\mathcal M})=1$, let $I$ be the finite
\'etale $k$-scheme of geometric prime divisors of
$\mathcal V\setminus\mathcal W$ and put $T=\Res_{I/k}\Gm$.
Then $q$ and the Kummer classes of the reduced divisors give
\eq{\label{eq:root-second}
             P_2\mathcal V\simeq P_2\mathcal M\times
                          (B^2 T[d])_{d\ge1}.
}
}
\pf{
On $\mathcal V_i$ take the $d$th roots of the tuple
$(\cO(D))_{D\in I_i}$. This tuple is $G_i$-equivariant.
The tensor product identifications under refinement preserve
the canonical sections, hence are compatible with composition.
Taking tensor products and powers of roots gives the map
to the right hand side of~\eqref{eq:root-second-twisted}.
The zero sections are compatible as well.

We test the map against a finite $2$-type $R$ over $k$,
as in Proposition~\ref{pr:joint-sb}. Let $T_{i,d}$ denote
the finite locally constant sheaf on $\mathcal M$ obtained
by descent of $\mu_d^{I_i}$ along $\mathcal M_i$. At $(i,d)$
the mapping space on the right is the space of sections of
$R^{B^2 T_{i,d}}$ on $\mathcal M$. Indeed use the dependent
product over $BG_i$ as in Lemma~\ref{lem:joint-base-change}.
The map on sections is evaluation at the tuple of root
gerbes, of class $\beta_{i,d}\in H^2(\mathcal V,q^*T_{i,d})$.
We take the filtered colimit of these mapping spaces over
$(i,d)$.

For $\tau_{\le1}R$ the comparison is an equivalence, by
simple connectedness of $B^2 T_{i,d}$ on geometric stalks
and the equivalence on finite covers for $q$. Fix a section
of $\tau_{\le1}R$ on $\mathcal M$ and write $A$ for the
pullback of $\pi_2 R$. The obstruction in $H^3(\mathcal M,A)$
is detected on $\mathcal V$ by restriction to $\mathcal W$
and purity, and on the right by the zero section. If it
vanishes, choose a lift on $\mathcal M$. We have
\eqn{
 (B^2 A)^{B^2 T_{i,d}}\simeq B^2 A\times
                   \underline{\Hom}(T_{i,d},A)
}
by evaluation at zero and subtraction, as in the proof of
\eqref{eq:joint-projective}. Thus on components of the
spaces of lifts we have to show that
\eqn{
 \xymatrix@C=2.5em{
 H^2(\mathcal M,A)\oplus\Hom_{\mathcal M}(T_{i,d},A)
        \ar[r]& H^2(\mathcal V,q^*A)\\
 (\alpha,\chi)\ar@{|->}[r]&q^*\alpha+\chi_*\beta_{i,d}
 }
}
is an isomorphism for sufficiently divisible $d$ and
sufficiently large $i$. In degrees one and zero the assertion
is the isomorphism on cohomology by the equivalence on
finite covers.

Put $Z=\mathcal V\setminus\mathcal W$. Take disjoint smooth
dense opens $D^\circ$ of the prime divisors of $Z$ avoiding
the other components. By localization and purity we have
\aln{
 H^2(\mathcal V,q^*A)&=q^*H^2(\mathcal M,A)
                   \oplus H^2_Z(\mathcal V,q^*A),\\
 H^2_Z(\mathcal V,q^*A)&=\bigoplus_D H^0(D^\circ,q^*A(-1)).
}
Indeed restriction from $\mathcal M$ to $\mathcal W$ is an
isomorphism in degrees one and two. Thus restriction from
$\mathcal V$ to $\mathcal W$ is surjective in degree one and
split surjective in degree two. For the second equality we
may remove codimension at least two by purity on an atlas.

Take $dA=0$ and $\mathcal M_i$ trivializing
$A(-1)=\underline{\Hom}(\mu_d,A)$. The connected components
over the $D^\circ$ on $\mathcal V_i$ are indexed by $I_i$.
By descent the last sum therefore identifies with
\eqn{
 \Hom_{G_i}\bigl(\Z[I_i],H^0(\mathcal M_i,A(-1))\bigr)
                   =\Hom_{\mathcal M}(T_{i,d},A).
}
The tuple defining
$\beta_{i,d}$ is canonically trivialized over $\mathcal W$.
Under purity its class with supports on $\mathcal V_i$
has at each divisor the corresponding inclusion of $\mu_d$
into $\mu_d^{I_i}$, by the divisor formula for Kummer.
Hence the identification is precisely $\chi\mpt\chi_*\beta_{i,d}$
in ordinary cohomology. This proves~\eqref{eq:root-second-twisted}
and the assertion on the section follows by taking zero.

If $\ol{\mathcal M}$ is simply connected, all the covers
come from $k$ by~\eqref{eq:arith-pi}. Over any finite
Galois extension splitting the geometric divisors, the
tuples above are indexed by $I(\kb)$ with its Galois action.
Thus $T_{i,d}$ is the pullback of $T[d]$ for all such
covers and we obtain~\eqref{eq:root-second}.
}

\thm{[Reduction to root stacks, cf.~Theorem~\ref{th:intro-root-joint}{\rm(ii)}]\label{th:root-joint}
Let $\X$ be as in Conjecture~\ref{conj:stackct}.
\enmt{[(i)]
\item If $\X$ has projective coarse space, the morphism $f_m$ of
Theorem~\ref{th:root-model} induces surjections
\eqn{
                  J_n(\mathcal R_m)\longrightarrow J_n(\X)
                          \qquad(n=2,3,\infty).
}
We may prescribe the adelic object of $\mathcal R_m$ above
the given adelic object of $\X$, including the identification.
This holds also for separate orders $m_i$ divisible by $e_i$.
\item For $n=2$ or $3$ fixed, the equality
\eq{\label{eq:root-joint-density}
                 \ol{\delta_{n,\X}(\X(k))}=J_n(\X)
}
for all $\X$ as in Conjecture~\ref{conj:stackct} over $k$
is equivalent to the same equality for the root stacks
in Theorem~\ref{th:root-reduction}(iv). It suffices to take
$U$ containing $W$ as in that theorem. For fixed $m\ge1$
the equivalence holds with order $m$ on the right and
stabilizer exponents dividing $m$ on the geometric universal
cover on the left.
}
}
\pf{
(i) For the projection $\mathcal P\to\X$ the assertion for
$n=2$ follows by~\eqref{eq:joint-projective}, using a frame
of the given adelic line. For $n=\infty$ apply
Proposition~\ref{pr:joint-higher-lift}, using
Theorem~\ref{th:proper-homotopy} and~\eqref{eq:joint-projective}
over geometric points. Truncate as in the proof of
Theorem~\ref{th:joint-modification} for $n=3$. Now $g_m$ in
\eqref{eq:root-diagram} is an isomorphism over $U$ and the
complement of $U$ in $\mathcal P$ has codimension at least
two. Thus Theorem~\ref{th:joint-modification} gives the
assertion for $g_m$, also with separate orders. Adelic
lifts exist by Lemma~\ref{lem:integral-lines} for $U\to\X$.

(ii) Let $\xi\in J_n(\X)$. We show that it comes from one
of the indicated root stacks. If $n=3$, lift $\xi$ to
$J_\infty(\X)$ by Theorem~\ref{th:joint-truncation} and
work with the full type. By Theorems~\ref{th:joint-obstruction}
and~\ref{th:universal} a form of the geometric universal
cover exists and is a torsor under a finite group. By
\eqref{eq:joint-twists} we can lift $\xi$ to a twist of
this cover. We may therefore assume $\bar\X$ simply connected.
By Theorem~\ref{th:joint-modification} we may further take
the blowups of Lemma~\ref{lem:cohdes-atlases} to make the
coarse space projective. In the fixed order case all
stabilizer exponents on the chosen cover divide $m$, and
the blowups are representable.

Use the construction in the proof of
Theorem~\ref{th:root-reduction} with $c\ge3$ and rank at
least three. In the unrestricted case take $m$ divisible
by the stabilizer exponents on the resulting stack.
Lift $\xi$ first to the open scheme $U$ by
Theorems~\ref{th:joint-descent}, \ref{th:third-descent}
and~\ref{th:joint-truncation}. Apply
Theorem~\ref{th:joint-torsors} to the morphism
$U\to\mathcal H$ of Theorem~\ref{th:single-torsor}. Thus
for some $\eta\in\mathcal H(k)$ the component lifts to
$W=U\times_{\mathcal H,\eta}\Spec k$. Take this torsor in
the construction of $Y'$ and $\mathcal R'_m$ in
Theorem~\ref{th:root-reduction}. The composite
\eqn{
  W\hra U'\hra\mathcal R'_m\longrightarrow
           \mathcal R_m\longrightarrow\X
}
agrees on $W$ with $W\to U\to\X$. Hence the image of the
lift on $\mathcal R'_m$ has the prescribed component on
the original stack, after truncating if necessary.

The maps on $J_n$ are continuous by pullback of finite
tests and commute with the diagonals. Thus density on the
root stacks implies~\eqref{eq:root-joint-density}. The
converse follows by restriction.
}

\section{Rational approximation in families}\label{sec:families-density}

Unless otherwise stated, we work with smooth separated
Deligne--Mumford stacks of finite type over $k$. For a smooth
morphism $p:\mathcal Y\to\X$ we consider the map
\eqn{
               J_2(\mathcal Y)\longrightarrow J_2(\X).
}
We give criteria for lifting a given point, also with prescribed
adelic lift, and for the inverse image of the closure of the
diagonal to coincide with the closure of the diagonal. In
Section~\ref{sec:third-family} we prove a corresponding
assertion on closures retaining the paths at the third
truncation.

\subsection{The second homotopy type of a family}

Let $p:\mathcal Y\to\X$ be smooth and proper with $\X$
geometrically connected. We shall express Theorem~\ref{th:proper-two}
in terms of restriction of gerbes and construct a tower of
finite tests for the relative second type.

Assume that each geometric fibre $F$ is nonempty, connected
and satisfies
\eq{\label{eq:relative-sc}
 \pi_1^{\et}(F)=1,\qquad \Pic F\text{ is finitely generated},
                 \qquad \Br F\text{ is finite}.
}
In particular we may take geometrically simply connected
rationally connected fibres by Lemma~\ref{lem:rc-fin}.
Put $r=\rank\Pic F$, $b=\exp\Br F$, with $b=1$ if $\Br F=0$.

\lemm{\label{lem:fibre-lattice}
For any finite $2$-type $R$ over $k$, formation of $p_*R$
on the small \'etale site commutes with base change. The
sheaves $R^2p_*\mu_m$ are finite locally constant. The sheaf
$R^1p_*\Gm$ is locally constant with stalk $\Pic F$, free of
rank $r$ and trivialized by a finite \'etale cover. In
particular $r$ and $b$ are independent of $F$.
}
\pf{
The first assertion follows from Lemma~\ref{lem:two-stalk}.
For the second apply Theorem~\ref{th:two-direct} to
$R=B^2\mu_m$ and take components of $p_*R$.

By Kummer and simple connectedness $\Pic F$ is torsion free.
Moreover
\eq{\label{eq:relative-kummer}
  0\to\Pic F/m\to H^2(F,\mu_m)\to(\Br F)[m]\to0 .
}
For two fibres take a prime dividing neither order of the
Brauer groups. The ranks agree by the exact sequence.
Taking all prime powers gives equality of the elementary
divisors of the Brauer groups.

Pass to a finite \'etale cover trivializing $R^2p_*\mu_3$.
On any connected chart of this cover the geometric generic
Picard group has trivial Galois action. Indeed the image is
finite and acts trivially modulo three by~\eqref{eq:relative-kummer},
so use the argument in Theorem~\ref{th:finite-second}.

Locally for the \'etale topology $p$ has a section. On such
a chart every invariant generic line bundle descends by
Hochschild--Serre, since the section splits pullback on
the Brauer group. The line bundle on the generic fibre
extends over a dense open of the chart by finite presentation,
using an \'etale presentation of the total stack to spread
out the bundle and its descent datum. It then extends to
the whole stack over the chart by the surjectivity on
Picard groups in the proof of Lemma~\ref{lem:stack-res}.
Two extensions differ by a pullback from the base, since
vertical prime divisors are the pullbacks of prime divisors
on the chart by smoothness and geometric integrality.

Extend a basis in this way. On each fibre, local constancy of
$R^2p_*\mu_m$ and~\eqref{eq:relative-kummer} give injections
\eqn{
             (\Z/m)^r\hra\Pic F/m\hra H^2(F,\mu_m)
                 \qquad (m\ge1).
}
Thus the homomorphism of lattices is an isomorphism since
the ranks agree. These extensions
give a basis of $R^1p_*\Gm$ on the chart by the assertion on
vertical divisors applied also after \'etale localization.
The change of basis matrices agree with the identifications
of the Kummer images modulo every $m$. On a
normal connected scheme chart a locally constant lattice
injects on sections into its generic fibre, and generic
invariants extend over the chart by the preceding construction
and uniqueness. Thus it is constant on each such chart
after the indicated cover. On a connected normal stack the
same argument applies at the generic residual gerbe, since
the sections on a scheme atlas agree on the relation if
they agree generically. The action there is finite and trivial
modulo three, hence trivial. This proves the lemma.
}

Fix $\bar x\in\X(\kb)$ and put $F=\mathcal Y_{\bar x}$.
Consider the following condition. There exist a finite gerbe
$\mathcal D$ over a finite \'etale cover of $\bar\X$ and a
lift of $\bar x$ to $\mathcal D$ such that
\eq{\label{eq:extend-b}
             H^2(\mathcal Y_{\mathcal D},\mu_b)
                      \longrightarrow H^2(F,\mu_b)
                    \quad\text{is surjective}.
}
We allow the identity for both maps.

Put
\eqn{
 M_m=R^2p_*\mu_m,\qquad
 C_m=\underline{\Hom}(M_m,\mu_m).
}
The stalks of $C_m$ are the groups of~\eqref{eq:finite-universal}.
For $m\mid d$ we have an epimorphism $C_d\to C_m$ dual to
the inclusion $M_m\to M_d$. Write $\alpha_m$ for the section
of $R^2p_*p^*C_m$ corresponding to the identity by
\eqref{eq:finite-universal}. These sections are compatible.

\lemm{\label{lem:extend-all}
If~\eqref{eq:extend-b} holds, then for each $m$ there is
a $\mathcal D$ as above, connected, trivializing $C_m$,
over which $\alpha_m$ lifts to $H^2(\mathcal Y_{\mathcal D},C_m)$.
In particular~\eqref{eq:extend-b} is independent of $\bar x$.
It holds if $\Br F=0$ or if $\bar p$ has a section.
}
\pf{
Split the Picard lattice over a finite \'etale cover of
$\bar\X$. By Leray the obstructions to extending a basis
are in $H^2(-,\Gm)$ on this cover since $p_*\Gm=\Gm$.
Indeed \'etale locally choose a section of $p$. Every unit
agrees with the pullback of its restriction along the section
on each proper connected geometric fibre, hence everywhere
by reducedness on a smooth atlas.

These obstruction classes are torsion by
\cite[Theorem~B.12]{lllz26descent}.
Take the fibre product of the finite gerbes given by Kummer
lifts of these finitely many classes. The basis now extends.

For $b\mid d$, the images of $\Pic F/d$ and $H^2(F,\mu_b)$
generate $H^2(F,\mu_d)$ by~\eqref{eq:relative-kummer}.
Take the fibre product with the cover in~\eqref{eq:extend-b},
and further split $C_d$ by a finite \'etale cover of $\bar\X$.
Take the connected component through a lift of $\bar x$.
It is again a finite gerbe over a finite \'etale cover, by
taking relative components. All classes of $H^2(F,\mu_d)$
now extend. For $c\mid d$ take $\beta\in H^2(F,\mu_c)$.
Choose $\gamma\in H^2(\mathcal Y_{\mathcal D},\mu_d)$ lifting
the image of $\beta$ in the lower left
group of the commutative square
\eqn{
 \xymatrix{
 H^2(\mathcal Y_{\mathcal D},\mu_d)\ar[r]\ar[d]&
 H^2(\mathcal Y_{\mathcal D},\mu_{d/c})\ar[d]\\
 H^2(F,\mu_d)\ar[r]&H^2(F,\mu_{d/c}).
 }
}
The image of $\gamma$ in the upper right group restricts
to zero at $\bar x$, hence on all geometric fibres by
Lemma~\ref{lem:fibre-lattice}. It comes from
$H^2(\mathcal D,\mu_{d/c})$ by Leray since $R^1p_*\mu_{d/c}=0$.
Kill this class by its finite gerbe. The coefficient sequence
then lifts $\gamma$ to a class with coefficients $\mu_c$
restricting to $\beta$. Here the additional gerbe over
$\mathcal D$ is still a finite gerbe over its finite \'etale
base. Indeed a composite of finite gerbes is locally nonempty
and locally connected, and the automorphism groups are
extensions of finite groups. Taking $d$ divisible by $bm$,
apply this to the cyclic factors of the split $C_m$. The
class obtained restricts to $\alpha_m$ everywhere by local
constancy. For a section of $\bar p$ the obstruction to
lifting $\alpha_b$ in $H^3(\bar\X,C_b)$ vanishes by the
splitting of pullback. Splitting $C_b$ and applying the
characters gives~\eqref{eq:extend-b}. For $b=1$ the
condition is vacuous.
}

\rk{\label{rk:trace-degree}
For $p$ representable by schemes of relative dimension $d$,
it also suffices to have
$c\in H^{2d}(\ol{\mathcal Y},\mu_b^{\otimes d})$ with
$\bar p_*c$ a unit modulo $b$. Indeed cup product with $c$
followed by trace splits pullback on $H^3(\bar\X,C_b)$ up
to this unit. The trace and projection formula for smooth
proper schemes apply on \'etale charts and commute with base
change. For a smooth variety as base we can take the class
of the closure of a zero-cycle of degree prime to $b$ on
the generic fibre of $\bar p$.
}

For each $m$ let $\mathcal H_m$ on $\X_{\et}$ be the fibre
\eq{\label{eq:relative-two-gerbe}
 \xymatrix{
 \mathcal H_m\ar[r]\ar[d]&p_*B^2p^*C_m\ar[d]\\
 \ast\ar[r]^-{-\alpha_m}&R^2p_*p^*C_m .
 }
}
It is a torsor under $B^2 C_m$, since the fibre at zero
is $B^2 C_m$ by connectedness and $R^1p_*p^*C_m=0$.
Evaluation identifies $p^*\mathcal H_m$ with $B^2p^* C_m$,
as it is equivariant for the identity on this group. Taking
the inverse image of zero gives compatible maps
\eq{\label{eq:relative-evaluation}
                  \mathcal Y\longrightarrow\mathcal H_m
                               \longrightarrow\X .
}
Here a sheaf on $\X_{\et}$ is viewed over $\X$ by taking
sections after inverse image to each chart over $\X$.
With an origin in $\mathcal H_m$ the first map represents
the negative of the chosen origin evaluated on $\mathcal Y$.
Thus on a geometric fibre it has type $1_{C_m}$.

\thm{[The relative second type, cf.~Theorem~\ref{th:intro-joint-fibres}]\label{th:relative-two}
Under~\eqref{eq:relative-sc} the following assertions are
equivalent and all three hold.
\enmt{[(i)]
\item Condition~\eqref{eq:extend-b} holds at $\bar x$.
\item For every $\mathcal W\to\X$ we have
\eq{\label{eq:relative-two}
 P_2\mathcal Y_{\mathcal W}\simeq
                 P_2\mathcal Y\times^h_{P_2\X}P_2\mathcal W .
}
\item For $F=\mathcal Y_{\bar x}$ we have
\eqn{
 \tau_{\le2}\widehat{\rm Et}(F)
   \simeq U(P_2\mathcal Y)\times^h_{U(P_2\X)}\{\bar x\}
}
by the natural map.
}
We also have~\eqref{eq:joint-fibration} for $p$.
More precisely each $\mathcal H_m$ descends to a family
$E_m\to Q$ of finite $2$-types at a finite stage $\X\to Q$
of $P_2\X$. Writing $\mathcal H'_m=P_2\X\times_Q E_m$, we have
\eq{\label{eq:relative-tower}
                   P_2\mathcal Y\simeq\lim_m\mathcal H'_m
                               \quad\text{over }P_2\X .
}
}
\pf{
By Theorem~\ref{th:proper-two}, (ii) holds. It implies (iii)
by taking a point over a finite extension defining $\bar x$
and then the corresponding geometric
component in Theorem~\ref{th:continuous-type}. The deduction
of (i) from (iii) is the argument of
Corollary~\ref{cor:two-extension} with $R=B^2\mu_b$.

Assume (i). Consider any finite string
$\mathcal H_d\to\cdots\to\mathcal H_m$ for divisibility.
Locally for the \'etale topology this is a fixed diagram $D$
of finite $2$-types, since one may split $C_d$ and choose
an origin at the largest level, using its images at the
other levels. The space of self-equivalences of $D$ is
a finite $2$-type, by taking the mapping spaces at the
vertices and the homotopies on successive arrows. Thus the
diagram is classified by a map
\eqn{
                  \X\longrightarrow B\Aut(D)
}
to a finite $3$-type. By Lemma~\ref{lem:extend-all} it is
constant on a finite gerbe over a finite \'etale cover of
$\bar\X$. These data descend to a finite extension of $k$
by continuity as in Lemma~\ref{lem:test-tower}, including
the chosen origin. Composing the cover with extension of
the ground field gives such a cover over $k$. Apply
Lemma~\ref{lem:descend-3}. Pullback of the universal diagram
to a finite stage $Q$ gives $E_d\to\cdots\to E_m$ over $Q$
as asserted. We may keep the bands and their maps in these
diagrams, since the pointed coefficient groups are finite
local systems. The assertion on paths in
Lemma~\ref{lem:descend-3} gives independence on refinement.
In particular on a cofinal divisibility tower the successive
arrows descend compatibly. One can choose the stages
successively, refining to identify the preceding finite
string at each step.

Let $R$ be a finite $2$-type over $k$ and let $m$ kill all
its second geometric homotopy groups. Over $Q$ take the
dependent product $D_m$ with fibre $\operatorname{Map}((E_m)_q,R)$.
It is a finite $2$-type, by the same finite skeleton argument
as in Lemma~\ref{lem:test-tower}. Evaluation in
\eqref{eq:relative-evaluation} gives on $\X_{\et}$ an
equivalence
\eq{\label{eq:relative-tests}
                      D_m|_\X\xrightarrow{\ \sim\ }p_*R .
}
Indeed on a geometric fibre it induces
\eqn{
         \operatorname{Map}(B^2 C_m(F),R)\longrightarrow R(F)
}
by Lemma~\ref{lem:fibre-lattice}. Both sources of maps are
connected and simply connected. For $\tau_{\le1}R$ evaluation
at a point is therefore an equivalence on both sides. Over
a constant value $z$ the lift spaces, with origin the constant
lift, have homotopy groups in degrees $i=0,1,2$ given by
$H^{2-i}(-,\pi_2(R,z))$. The comparison in degree two of
cohomology is~\eqref{eq:finite-universal} by the type of
\eqref{eq:relative-evaluation}. The other two follow from
simple connectedness and connectedness.

After any base change to $\mathcal W$ the same calculation
and the dependent product adjunction give
\aln{
 \operatorname{Map}_k(P_2\mathcal W\times_{P_2\X}\mathcal H'_m,R)
 &\simeq\operatorname{Map}_{/Q}(P_2\mathcal W,D_m)\\
 &\simeq\Gamma(\mathcal W_{\et},D_m|_{\mathcal W})
 \simeq R(\mathcal Y_{\mathcal W}).
}
These are the maps induced by evaluation, so are compatible
for all sufficiently divisible $m$. Taking the filtered
colimit gives~\eqref{eq:relative-tower} for $\mathcal W=\X$
and~\eqref{eq:relative-two} in general. Now
apply~\eqref{eq:joint-space}.
}

\subsubsection{Restriction to a geometric fibre}\label{sec:extendible}

Under~\eqref{eq:relative-sc} all the classes extend by
Theorem~\ref{th:relative-two} and Lemma~\ref{lem:extend-all}.
For the families in Section~\ref{sec:second-open} a class
which extends over the open of proper fibres need not extend
over the whole base. We therefore compute with the subgroup
of classes which extend.
In the notation of Lemma~\ref{lem:fibre-lattice} put
\eqn{
 I_m(F)=\bigcup_{\mathcal D}
 \im\bigl(H^2(\mathcal Y_{\mathcal D},\mu_m)
                           \longrightarrow H^2(F,\mu_m)\bigr),
}
where $\mathcal D$ runs through finite gerbes over finite
\'etale covers of $\bar\X$ with a lift of $\bar x$.
Write $\Br_{\rm ext}F$ for the image of $I_b(F)$ in $\Br F$
and put
\eq{\label{eq:residual-brauer}
       T_F=\Br F/\Br_{\rm ext}F,\qquad c=\exp\Br_{\rm ext}F .
}
The exponent of the zero group is one. In the smooth proper
case Corollary~\ref{cor:two-extension} gives, for every $m$,
\eq{\label{eq:proper-all-classes}
 I_m(F)=M_m(F),\qquad \Br_{\rm ext}F=\Br F,\qquad
 T_F=0,\qquad c=b .
}
If the geometric second type of the base is trivial, the
classes extend on the original geometric family by
Theorem~\ref{th:proper-two}.

\lemm{\label{lem:extendible}
The $I_m(F)$ form a finite local subsystem $I_m$ of $M_m$
on $\X$. For every $m$ we have
\eq{\label{eq:extendible}
 0\longrightarrow\Pic F/m\longrightarrow I_m(F)
                 \longrightarrow(\Br_{\rm ext}F)[m]\longrightarrow0 .
}
In particular the groups $\Br_{\rm ext}F$ and $T_F$ form
finite local systems. For $m\mid d$ the inclusion $M_m\to M_d$
identifies $I_m$ with $I_d[m]$.
}
\pf{
Taking fibre products and connected components through the
chosen points shows that the union is a subgroup attained
on one $\mathcal D$. Such a connected $\mathcal D$ lies over
a connected finite \'etale cover, and its fundamental group
surjects onto that of the cover. Thus an \'etale path on
$\bar\X$ starting at $\bar x$ lifts, with an appropriate
choice of the other endpoint, to $\mathcal D$. The restriction
of an extending class is transported to the restriction at
this endpoint by Lemma~\ref{lem:fibre-lattice}. The inverse
path gives equality. The construction also commutes with
Galois conjugation, so gives a subsystem on $\X$.

The argument with the Picard lattice in
Lemma~\ref{lem:extend-all} gives $\Pic F/m\subset I_m(F)$.
By the coefficient change in the same proof a class of
$M_m(F)$ whose image extends with coefficients $\mu_d$ extends
with coefficients $\mu_m$ after a further finite gerbe.
This gives $I_m=I_d[m]$. For $b\mid d$ every class in $M_d(F)$
is the sum of one from $M_b(F)$ and a Kummer class. The
assertion on the image in $\Br F$ follows first for such $d$.
For arbitrary $m$ take $d$ divisible by $bm$. The inclusion
$M_m(F)\to M_d(F)$ induces the inclusion on Brauer torsion.
Thus every lift in $M_m(F)$ of a class of
$(\Br_{\rm ext}F)[m]$ maps into $I_d(F)$ and hence belongs
to $I_m(F)$. This proves~\eqref{eq:extendible}.
}

Put $A_m=\underline{\Hom}(I_m,\mu_m)$. Push out
$\mathcal H_m$ of~\eqref{eq:relative-two-gerbe} by
$B^2 C_m\to B^2 A_m$ and denote the resulting torsor
by $\mathcal H_m^{\rm ext}$. We have compatible morphisms
\eqn{
 \mathcal Y\longrightarrow\mathcal H_m
         \longrightarrow\mathcal H_m^{\rm ext}\longrightarrow\X .
}

\thm{\label{th:extendible-type}
The families $\mathcal H_m^{\rm ext}$ descend compatibly to
$P_2\X$. Denote the descended families by $H'_m$. Then
\eq{\label{eq:extendible-tower}
                  P_2\mathcal Y\simeq\lim_m H'_m
                                   \quad\text{over }P_2\X .
}
For an arbitrary base change $\mathcal W\to\X$, the pullback
of this tower computes $P_2\mathcal Y_{\mathcal W}$ if and
only if the groups $I_m(F)$ are unchanged on each geometric
component of the base after base change.
}
\pf{
For the first assertion it suffices as in the proof of
Theorem~\ref{th:relative-two} to trivialize each finite string
over a finite gerbe over a finite \'etale cover of $\bar\X$.
Split $A_d$ at the largest level of the string and decompose
it into cyclic groups. For a factor $\mu_j$, $j\mid d$,
the corresponding class of $H^2(F,\mu_j)$ maps into $I_d(F)$
by duality. It thus extends by Lemma~\ref{lem:extendible}.
Take a common refinement. The negative of the resulting
lift of the projected type gives an origin of
$\mathcal H_d^{\rm ext}$. Indeed the fibre construction
in~\eqref{eq:relative-two-gerbe} with coefficients $A_d$
and the projected type is the pushout, as one sees by the
equivariant map from $\mathcal H_d$. Its images trivialize
the other terms. Apply Lemma~\ref{lem:descend-3}.

For a finite $2$-type $R$ with $m\pi_2 R=0$, write
$H'_m=P_2\X\times_Q E_m$ at a finite stage and form the
dependent product $D_m$ as in~\eqref{eq:relative-tests}.
This time
\eqn{
                      D_m|_\X\longrightarrow p_*R
}
is an equivalence onto a union of components on each stalk.
Indeed over a geometric point the map over a fixed first
Postnikov section is induced on components by
\eqn{
 \Hom(A_m(F),\pi_2(R,z))\hookrightarrow
                 \Hom(C_m(F),\pi_2(R,z)).
}
On higher homotopy groups it is an isomorphism by simple
connectedness and connectedness, as in~\eqref{eq:relative-tests}.

Every section on $\X$ of $p_*R$ belongs to this union.
Indeed work first over $\kb$. Its image in $\tau_{\le1}R$
comes from $\bar\X$, by proper base change and simple
connectedness of the fibres. After a finite \'etale cover
of $\bar\X$ we may trivialize this section, choosing a
constant lift $z$ to $R$. We obtain a class on the pullback
of $\ol{\mathcal Y}$ with coefficients in $\pi_2(R,z)$.
Each pushout by a character to $\mu_m$ restricts to a
class in $I_m(F)$. By duality this says precisely that the
fibre homomorphism factors through $A_m(F)$.

This proves the claim on stalks, hence over $k$ by descent,
since the space of factorizations of a section is either
empty or contractible.
Thus~\eqref{eq:extendible-tower} follows by the same adjunction
and filtered colimit as in Theorem~\ref{th:relative-two}.

After base change the groups $I_m(F)$ can only increase.
If they agree, the preceding calculation applies without
change. Conversely take the geometric fibre of the two
towers over the same geometric point of $P_2\mathcal W$.
With an origin given by a point of $F$, these are towers
of double classifying spaces with groups dual to the two
systems of $I_d(F)$. The characters of their second homotopy
groups with values in $\mu_m$ recover $I_m(F)$ in each case,
by $I_d(F)[m]=I_m(F)$ for $m\mid d$. The comparison induces
the inclusion, proving necessity.
}

\subsection{The image and the closure at the second truncation}

Keep~\eqref{eq:relative-sc} and use the families of
Theorem~\ref{th:extendible-type}. For $m\mid d$ choose a common
stage $a:\X\to Q$ and write
\eqn{
 \xymatrix{
 \mathcal Y\ar[r]\ar[dr]_p&E_d\ar[r]&E_m\ar[d]\\
 &\X\ar[r]^-a&Q .
 }
}
Let $\xi\in\mathcal J_2(\X)$ with image $s\in Q(k)$
and adelic point $x_s$ of $\X_s$. For $t_m\in(E_m)_s(k)$ put
\eq{\label{eq:relative-level}
 Z_m(t_m)=\mathcal Y\times^h_{E_m,t_m}\Spec k
                 \longrightarrow\X_s .
}
This is a gerbe over $\mathcal Y_{\X_s}$ banded by the pullback
of $(A_m)_s$ over $k$. Here and below we include the band
in the finite stage. On each geometric fibre of $p$ its
type is the quotient $C_m(F)\to A_m(F)$.
For $t_d$ over $t_m$ the projection $Z_d(t_d)\to Z_m(t_m)$
is a gerbe banded by the kernel of $(A_d)_s\to(A_m)_s$.
Refining $Q$ and transporting
the $t_m$ pulls back these stacks along the induced map of
the path stacks of $\X$.

Write $L_m(\xi)$ for the space of triples consisting of
$t_m\in(E_m)_s(k)$, an adelic object of $Z_m(t_m)$ and an
identification of its image with $x_s$. In particular all
isomorphisms in the definition are retained. We have
\eq{\label{eq:joint-relative-limit}
 \operatorname{fib}_\xi
 \bigl(\mathcal J_2(\mathcal Y)\to\mathcal J_2(\X)\bigr)
                             \simeq\lim_m L_m(\xi).
}
Indeed substitute~\eqref{eq:extendible-tower} in
\eqref{eq:joint-space} and commute the limits. At each stage
the path at $Q$ of $\xi$ gives precisely the identification
over $x_s$ in the definition of $L_m(\xi)$.

\lemm{\label{lem:extendible-fibres}
Let $V_j\to F$ be a geometric fibre of $Z_j(t_j)$ over the
corresponding point of $\X_s$. For $c\mid j$ we have
\eqn{
 \pi_1^{\et}(V_j)=1,\quad
 \Pic F\xrightarrow{\ \sim\ }j\Pic V_j,\quad
 T_F\xrightarrow{\ \sim\ }\Br V_j .
}
For $c\mid m\mid d$, every pushout of $V_d\to V_m$ by
a character of its band has trivial Brauer class on $V_m$.
}
\pf{
The character map of $V_j\to F$ with values in $\mu_j$
is the inclusion $I_j(F)\to M_j(F)$. As in the proof of
Proposition~\ref{pr:universal-m}, injectivity gives simple
connectedness and surjectivity of $\Br F\to\Br V_j$.
Indeed the image of the centre of the group of a composite
gerbe must be all of $A_j(F)$, since otherwise a nonzero
character would belong to the kernel of this inclusion.
The weight sequence identifies the kernel on Brauer groups
with $\Br_{\rm ext}F$ by~\eqref{eq:extendible}. All Kummer
classes of line bundles belong to $I_j(F)$, so their $j$th
roots exist on $V_j$. Conversely the $j$th power of every
line bundle there has weight zero, proving the Picard assertion.

The character group of the band of $V_d\to V_m$ is
$I_d(F)/I_m(F)$. As $c\mid m$, every coset has a representative
in $\Pic F/d$ by~\eqref{eq:extendible}. The pushout by this
representative over $F$, pulled back to $V_m$, is the pushout
of $V_d\to V_m$ by the given character. This follows by
pulling back $V_d\to F$ and using the diagonal over $V_m$.
Its Brauer class is zero by Kummer.
}

Let $\Delta$ be the image of $\pi_1^{\et}(\X)$ on $\Pic F$
and put
\eq{\label{eq:relative-exponent}
             e=\mathop{\rm lcm}_{H\subseteq\Delta}
                       \exp H^1(H,\Pic F),\qquad N=ce .
}
Here $H$ runs through the subgroups of $\Delta$. Put
$t=r-\rank(\Pic F)^\Delta$. By Lemma~\ref{lem:pic-exponent}
and restriction and corestriction,
\eqn{
             e\mid\gcd\bigl(|\Delta|,d(t)\bigr).
}
In particular $N$ divides the level in~\eqref{eq:uniform-level}
with $s=0$. If $\dim F>0$, then $t\le r-1$. Indeed over
the generic residual gerbe of $\X$ choose a finite splitting
field and on the resulting fibre take a nonzero effective
divisor, for example the closure on the stack of the pullback
of a prime divisor on a smooth dense open of the coarse space.
It is Cartier by regularity. Summing its
finite orbit gives a nonzero invariant class, since a
nonzero effective divisor cannot be principal on a proper
geometrically integral stack. The monodromy on the generic
residual gerbe has image $\Delta$ by normality.
For $g_j:Z_j(t_j)\to\X_s$ denote by $\Br_1(Z_j/\X_s)$ the
classes on $Z_j=Z_j(t_j)$ restricting to zero on every
geometric fibre.

\lemm{\label{lem:kill-edge}
Suppose $c\mid m$, $me\mid d$ and
$t_d$ lies above $t_m$. For $Z_j=Z_j(t_j)$, $j=m,d$, we have
\eqn{
          \im(\Br_1(Z_m/\X_s)\to\Br Z_d)
                \subseteq\im(\Br\X_s\to\Br Z_d).
}
}
\pf{
Write $g_j:Z_j\to\X_s$ and $p_s:\mathcal Y_{\X_s}\to\X_s$.
By Lemma~\ref{lem:extendible-fibres} the geometric fibres of
$g_j$ are simply connected, have finite Brauer group and
have Picard lattice of rank $r$. Moreover
\eqn{
 R^1p_{s*}\Gm\xrightarrow{\ \sim\ }R^1g_{j*}\Gm,\qquad
                         L\longmapsto q_j^*L/j ,
}
where $q_j:Z_j\to\mathcal Y_{\X_s}$. Indeed both sheaves
have the indicated geometric stalks by Lemma~\ref{lem:fibre-lattice}
on each connected component, and pullback identifies the
first with $j$ times the second. Thus pullback from $Z_m$
to $Z_d$ is multiplication by $d/m$ in these identifications.

Every class of $\Br_1(Z_j/\X_s)$ has zero image in $R^2g_{j*}\Gm$.
In fact take a Kummer lift. On a geometric fibre it is the
class of a line bundle, which extends \'etale locally by the
same lemma. Subtract its Kummer class and apply proper base
change. Hence Leray gives an exact sequence
\eqn{
 \Br\X_s\longrightarrow\Br_1(Z_j/\X_s)\longrightarrow
                           H^1(\X_s,R^1g_{j*}\Gm).
}
Here $g_{j*}\Gm=\Gm$. The last group is killed by $e$.
Indeed on each connected component the finite monodromy
group is a subgroup of $\Delta$, and on the connected cover
splitting the lattice we have $H^1(-,\Z)=0$ by normality,
as in the generic point argument for
Lemma~\ref{lem:fibre-lattice}. Inflation and restriction give
the assertion. Functoriality of the sequence proves the lemma.
}

\thm{[The image at a finite level, cf.~Theorem~\ref{th:intro-joint-fibres}]\label{th:relative-image}
\label{th:relative-density}
Assume~\eqref{eq:relative-sc}.
\enmt{[(i)]
\item For $N=ce$ as in~\eqref{eq:relative-exponent} we have
\eq{\label{eq:relative-image}
  \im\bigl(J_2(\mathcal Y)\to J_2(\X)\bigr)
                 =\{[\xi]:L_N(\xi)\ne\varnothing\}.
}
This subset is open. It is also closed if $p$ is representable
by schemes. More precisely, for every multiple $m$ of $c$,
\eq{\label{eq:finite-prescribed}
 \im\bigl(\pi_0\lim_j L_j(\xi)\to\pi_0L_m(\xi)\bigr)
    =\im\bigl(\pi_0L_{me}(\xi)\to\pi_0L_m(\xi)\bigr).
}
\item Suppose for every $u\in\X(k)$ that
\eq{\label{eq:rational-fibre-density}
        \ol{\delta_{\mathcal Y_u}(\mathcal Y_u(k))}
                          =J_2(\mathcal Y_u).
}
Then
\eq{\label{eq:relative-saturation}
 \ol{\delta_{\mathcal Y}(\mathcal Y(k))}
        =p_*^{-1}\bigl(\ol{\delta_\X(\X(k))}\bigr)
                         \quad\text{in }J_2(\mathcal Y).
}
In particular density on $\X$ implies density on $\mathcal Y$.
If all the fibres at rational objects are smooth projective
geometrically rationally connected varieties, the classical
conjecture over $k$ suffices for~\eqref{eq:rational-fibre-density}.
}
}
\pf{
(i) It suffices to prove~\eqref{eq:finite-prescribed}, since
the case $m=c$ gives~\eqref{eq:relative-image} by
\eqref{eq:joint-relative-limit}. Take a cofinal tower
$m_0,m_1=em_0,m_2,\ldots$ under divisibility with $c\mid m_0$ and
$em_i\mid m_{i+1}$. Suppose given a point at level $m=m_i$
and a lift at $d=m_{i+1}$. We shall lift the point at $m$
to $l=m_{i+2}$, allowing the lift at $d$ to change.

Choose a common stage $Q$ for the three levels. Write $z_m$
and $z_d$ for the adelic points of $Z_m(t_m)$ and $Z_d(t_d)$
over $x_s$. The fibre of $(E_l)_s\to(E_m)_s$ at $t_m$ is
a $2$-gerbe banded by
\eqn{
                  A=\ker((A_l)_s\to(A_m)_s).
}
Indeed after choosing an origin it is the fibre of the
map of double classifying spaces of this epimorphism.
It has local sections by evaluating at $z_m$, so its class
is zero in $H^3(k,A)$ by \cite[I, Theorem~4.10(c)]{milneadt}.
Choose a section $t_l^0$. Let $\beta\in H^2(Z_m(t_m),A)$
be the class of $Z_l(t_l^0)$ over $Z_m(t_m)$. Then
\eqn{
       (\beta(z_{m,v}))_v\in\bigoplus_v H^2(k_v,A)
}
since integral evaluations vanish at the good places.
For each $k$-character $\chi:A\to\Gm$ we have
$\chi_*\beta\in\Br_1(Z_m(t_m)/\X_s)$ by
Lemma~\ref{lem:extendible-fibres}. Thus its pullback to
$Z_d(t_d)$ comes from a class
$\gamma_\chi\in\Br\X_s$ by Lemma~\ref{lem:kill-edge}. Thus
\eqn{
 \sum_v\operatorname{inv}_v\chi_*\beta(z_{m,v})
       =\sum_v\operatorname{inv}_v\gamma_\chi(x_{s,v})=0 .
}
For the last equality use Theorem~\ref{th:joint-obstruction}
at $a$. Indeed the entire orbit of the chosen representative
satisfies the Brauer--Manin condition since the global loops
act by $k$-equivalences.
By Poitou--Tate \cite[I, Theorem~4.10]{milneadt} the local
classes are the images of one $\sigma\in H^2(k,A)$.
Replace $t_l^0$ by its translate by $\sigma$. The class
of the gerbe of lifts changes by $-\sigma$ as in the proof
of Lemma~\ref{lem:joint-lift}. Hence $z_m$ lifts everywhere,
integrally almost everywhere by $H^2(\cO_v,\mathfrak A)=0$.
This gives a point at level $l$ over the prescribed point
at $m$, including the identifications in $L_m(\xi)$.

Start with a point at $em_0$ and its prescribed projection
at $m_0$. At each step project the new point at $l$ to level
$d$ and retain its lift at $l$ for the next step. This fixes
one more level at each step. The compatible components give
a point of the limit since for a tower of spaces the map
\eqn{
        \pi_0\lim_i L_{m_i}(\xi)\longrightarrow
                    \lim_i\pi_0 L_{m_i}(\xi)
}
is surjective.
This proves~\eqref{eq:finite-prescribed} and~\eqref{eq:relative-image}.

For openness consider the summand at $s$ in~\eqref{eq:joint-stage}
at the stage carrying $E_N$. Each map
\eqn{
                Z_N(t_N)(\Ak)\longrightarrow\X_s(\Ak)
}
is open by smoothness on local charts and the following
integral lifting property.
Outside a fixed finite set every integral object lifts integrally.
Indeed the geometric fibres are smooth and integral, so apply
Lemma~\ref{lem:uniform-objects}
on residue fields and then Hensel's lemma. For a stack as base,
stratify it as in Lemma~\ref{lem:split-frobenius}, take the
frame bundles of the finite \'etale atlases and stratify
these algebraic spaces by schemes. Every residue field object
lifts to one of these schemes by Hilbert 90, and the finitely
many stratifications spread out. This gives uniformity in
the base object. The union over $t_N$ is invariant under
global loops, giving openness in $J_2(\X)$.

Suppose $p$ is representable by schemes. We prove closedness
simultaneously for the maps
\eqn{
                  J_n(\mathcal Y)\longrightarrow J_n(\X)
                                \qquad(n=2,3).
}
The map on adelic points is closed with compact fibres by
the proof of Lemma~\ref{lem:finite-closed}. Indeed on a local
scheme chart we now have a proper morphism of schemes, so
the map on local points is closed with compact fibres.
The valuative criterion gives the same inverse image formula
for integral sets after spreading out. Thus the inverse image
of a compact subset of $J_n(\X)$ is a closed subset of the
inverse image in $J_n(\mathcal Y)$ of a compact subset of
$\mathcal Y(\Ak)$. It is compact by
Proposition~\ref{pr:joint-compact} and
Theorem~\ref{th:third-topology}. This proves closedness since
$J_n(\X)$ is Hausdorff and first countable. Indeed the local
charts have countable neighbourhood bases, the restricted
products are over countably many places, the quotient maps
at each stage are open and we have a countable tower. A
convergent sequence together with its limit is compact.

(ii) Let $\eta\in\mathcal J_2(\mathcal Y)$ have image
$\xi\in\mathcal J_2^{\clobs}(\X)$. By~\eqref{eq:joint-criterion}
it suffices to approximate its adelic lift for each finite
test on $\mathcal Y$. By the proof of Theorem~\ref{th:extendible-type}
the test factors through $\mathcal Y\to E_m$ at some finite
stage with $c\mid m$. Indeed take $m$ killing the second
homotopy groups of the target and factor the resulting
map to the dependent product through a further base stage.
Set $d=me$ with $e$ as in~\eqref{eq:relative-exponent} and take a common refinement
for $m,d$. With the notation of~\eqref{eq:relative-level}
we obtain
\eqn{
             z_d\in Z_d(t_d)(\Ak)\longmapsto
             z_m\in Z_m(t_m)(\Ak)\longmapsto x_s\in\X_s(\Ak).
}
Let $\Omega$ be a neighbourhood of $z_m$. The image in
$\X_s(\Ak)$ of its inverse image in $Z_d(t_d)(\Ak)$ contains
a neighbourhood of $x_s$, by the openness argument in (i).
Since $x_s\in\rescl{\X_s(k)}$, choose a rational object $u'$ in
this image, with projection $u\in\X(k)$. Identifying the
local projections with $u'$ gives an adelic point on the
fibre at $u'$, since these identifications extend integrally
almost everywhere by finiteness of the diagonal.

Write $V_j=Z_j(t_j)_{u'}$ for $j=m,d$. The point just
obtained on $V_d$ projects into $\Omega$ on $V_m$. By
Lemma~\ref{lem:extendible-fibres} and functoriality of
pullback from $\mathcal Y_u$ we have
\eqn{
 \pi_1^{\et}(\bar V_m)=1,\qquad \Br\bar V_m\simeq T_{\bar u}
                   \quad\text{as Galois modules}.
}
Thus by~\eqref{eq:proper-all-classes} every Brauer class
on $V_m$ is algebraic. Its pullback to $V_d$ is constant by
Hochschild--Serre. Indeed the map on the geometric Picard
lattices is multiplication by $e$ as in Lemma~\ref{lem:kill-edge},
and the Galois image on the lattice is a subgroup of $\Delta$.
By reciprocity the projected point belongs to $V_m(\Ak)^{\Br}$.
This is $V_m(\Ak)^{\EB}$ since $V_m$ is geometrically simply
connected. By~\eqref{eq:rational-fibre-density} and
Theorem~\ref{th:joint-density}(iii) it can be approximated
by $V_m(k)$. This gives a rational point in $\Omega$ and
proves the required inclusion. The other follows by
continuity. For the last assertion use
Corollary~\ref{cor:joint-two-ct}(i).
}

\subsection{The second type over a dense open}\label{sec:second-open}

Let $p:\mathcal Y\to\X$ be a smooth surjection of smooth
separated geometrically integral Deligne--Mumford stacks of
finite type over $k$ with geometrically integral fibres.
Let $j:U\hra\X$ be a dense open. Suppose that over $U$
we have
\eq{\label{eq:open-model}
 \xymatrix{
 \mathcal Y_U\ar@{^{(}->}[r]\ar[dr]_{p_U}
                  &\mathcal Y^+\ar[d]^{p^+}\\
                  &U
 }
}
where $p^+$ is smooth proper with geometric fibres satisfying
\eqref{eq:relative-sc}, and the open immersion has complement
of codimension at least two in each geometric fibre. It
may be the identity. We assume that
\eq{\label{eq:open-lattice}
 R^1p^+_*\Gm\text{ on }\bar U\text{ is split by the restriction
 of a finite \'etale cover of }\bar\X .
}
In particular this holds for Picard rank one. Indeed the
finite action preserves the nonzero invariant class constructed
after~\eqref{eq:relative-exponent} in positive dimension.

For a geometric fibre $F$ of $p$ over $U$ use the notation
$M_m(F)$, $I_m(F)$, $\Br_{\rm ext}F$ and $T_F$ of
Section~\ref{sec:extendible}. By purity we may compute the
Picard group, Brauer group and second cohomology of $F$
on its completion in~\eqref{eq:open-model}. In defining
$I_m(F)$ we take finite gerbes over finite \'etale covers
of $\bar\X$ and classes on the pullback of the whole of
$\ol{\mathcal Y}$. Thus extension over $U$ alone does not
suffice.

\thm{[The second type over a dense open, cf.~Theorem~\ref{th:intro-open-two}]\label{th:open-two}
Under~\eqref{eq:open-model} and~\eqref{eq:open-lattice}
let $A\subseteq U(k)$ and $A'=\mathcal Y(k)\cap p^{-1}(A)$.
Assume for every $u\in A$ that
\eqn{
 T_{\bar u}^{\Gamma_k}=0,\qquad
 \ol{\delta_{\mathcal Y_u}(\mathcal Y_u(k))}
                                      =J_2(\mathcal Y_u).
}
Then
\eq{\label{eq:open-two}
 \ol{\delta_{\mathcal Y}(A')}
     =p_*^{-1}\bigl(\ol{\delta_\X(A)}\bigr)
                         \quad\text{in }J_2(\mathcal Y).
}
In particular, if $\delta_\X(A)$ is dense, we have
$\rescl{\mathcal Y(k)}=\mathcal Y(\Ak)^{\EB}$ and the same
equality for every finite gerbe over a geometrically connected
finite \'etale cover of $\mathcal Y$.
}

We give the descent argument across $\X\setminus U$. For
finite locally constant coefficients $L$ on $\X$ we have
\eq{\label{eq:open-sheaf}
 L\xra{\sim}p_*p^*L,\qquad R^1p_*p^*L=0,\qquad
 R^2p_*p^*L\hra j_*R^2p_{U*}p_U^*L .
}
Indeed over $U$ use Lemma~\ref{lem:fibre-lattice} and
purity on the total space after each \'etale localization.
For $p_*$ use smoothness and connectedness of the fibres.
Work on an \'etale chart on which $p$ has a section.
A class of degree one or two whose image in the corresponding
higher direct image over $U$ vanishes is pulled back from
$U$ there, by Leray. Subtract the pullback of its restriction
by the section. The difference comes from cohomology with
supports in the complement of $\mathcal Y_U$. By
\eqref{eq:boundary-supports} with $n=2$ it too is pulled back
from the base. Sheafifying gives~\eqref{eq:open-sheaf}.

\lemm{\label{lem:open-extendible}
The groups $I_m(F)$ over $U$ extend to a finite locally
constant subsheaf $I_m\subseteq R^2p_*\mu_m$ on $\X$.
The assertions of Lemma~\ref{lem:extendible} hold over $U$,
and $I_d[m]=I_m$ on $\X$ for $m\mid d$.
}
\pf{
As in Lemma~\ref{lem:extendible} take a connected finite
gerbe over a connected finite \'etale cover of $\bar\X$
on which a set of generators extends. Over $U$ the images
are sections of the pullback of $M_m=R^2p^+_*\mu_m$.
They are constant on the gerbe fibres and hence descend
to the cover. After a Galois refinement include the deck
transforms. By path transport their values span $I_m(F)$
at every point, and all relations at one point hold
everywhere on the connected cover. Thus they define a
constant group on the cover which descends to $\bar\X$.

To map this group into $R^2p_*\mu_m$, take \'etale local
objects of the gerbe and pull back the extending classes. The sections agree on overlaps and
satisfy all the relations by~\eqref{eq:open-sheaf}.
Their map is injective at every stalk by restriction to
the dense open. The construction descends to $k$ by
Galois invariance and uniqueness, since the sections and
the cover are defined over a finite extension.

We next consider the Picard groups. Work on the splitting
cover in~\eqref{eq:open-lattice}. A basis on the geometric
generic fibre extends to sections of $R^1p_*\Gm$.
Indeed on an \'etale chart admitting a section of $p$ each
generic class descends by Hochschild--Serre, and the line
bundle extends by regularity as in Lemma~\ref{lem:fibre-lattice}.
Two such extensions differ by a pullback locally on the base,
since each vertical prime divisor is the pullback of a
prime divisor with multiplicity one. This proves descent
of the sections, which restrict to the prescribed basis
on the open by Lemma~\ref{lem:fibre-lattice}.

Moreover $p_*\Gm=\Gm$. Indeed a unit is constant on the
geometric generic fibre by simple connectedness, and we
may compare it with its value on a local section.
The obstructions in Leray therefore belong to $H^2(-,\Gm)$
on the cover. Kill them by finite gerbes as in
Lemma~\ref{lem:extend-all}. Thus $\Pic F/m\subseteq I_m(F)$.

For $m\mid d$ let a class with coefficients $\mu_d$ extend
a fibre class coming from $\mu_m$. Its reduction with
coefficients $\mu_{d/m}$ is zero on the prescribed fibre,
hence on the whole connected open as a section of the
higher direct image. By~\eqref{eq:open-sheaf} it is zero
as a section everywhere, so the reduction comes from
the base by Leray. Here~\eqref{eq:open-sheaf} applies also
after the finite gerbe, as can be checked on \'etale charts.
Kill this class by its gerbe and apply the coefficient sequence
\eqn{
                1\to\mu_m\to\mu_d\to\mu_{d/m}\to1 .
}
Thus $I_d[m]=I_m$ over $U$, hence on $\X$.
Now apply the last paragraph of the proof of
Lemma~\ref{lem:extendible} to obtain~\eqref{eq:extendible}.
}

\lemm{\label{lem:open-tests}
Put $A_m=\underline{\Hom}(I_m,\mu_m)$. There are compatible
families $\mathcal H_m^{\rm ext}$ over $\X$, torsors under
$B^2A_m$, with evaluation maps from $\mathcal Y$. They
descend to $P_2\X$ and give~\eqref{eq:extendible-tower}.
Over $U$ the type of evaluation on a geometric fibre is
the quotient $C_m(F)\to A_m(F)$.
}
\pf{
By~\eqref{eq:open-sheaf} we have
\eqn{
 R^2p_*p^*A_m\simeq
          \underline{\Hom}(I_m,R^2p_*\mu_m).
}
Indeed decompose $I_m$ locally into cyclic groups and use
the coefficient sequence and $R^1p_*\mu_j=0$ for $j\mid m$.
Use the inclusion on the right in place of $\alpha_m$
in~\eqref{eq:relative-two-gerbe}. The fibre at its negative
has the required action and evaluation by~\eqref{eq:open-sheaf}.
Over a finite gerbe over a finite \'etale cover of $\bar\X$
the inclusion lifts to a cohomology class. To see this
split $I_m$, lift each cyclic factor of order $j$ using
$I_m[j]=I_j$ and take a common refinement. The equality of
sections may be checked over $U$ by~\eqref{eq:open-sheaf}.
Thus the proof of Theorem~\ref{th:extendible-type} using
Lemma~\ref{lem:descend-3} gives compatible descent of each
finite string to a finite stage of $P_2\X$.

We verify the mapping property since $p$ need not be proper.
Let $R$ be a finite $2$-type over $k$ with $m\pi_2 R=0$.
Evaluation gives a map of sheaves of spaces on $\X$
\eqn{
       \underline{\operatorname{Map}}(\mathcal H_m^{\rm ext},R)
                                  \longrightarrow p_*R .
}
For a finite groupoid in place of $R$ both sides are the
given groupoid sheaf. Indeed over $U$ use simple connectedness,
proper base change for $p^+$ and purity. Over $\X$ work
locally with a section of $p$ and compare a finite torsor
with the pullback of its restriction by the section, using
full faithfulness on the dense open. On geometric stalks
choose an origin for $\mathcal H_m^{\rm ext}$ and a lift
$z$ of the value at the first truncation. With
$L=\pi_2(R,z)$ the comparison on the components of the lift
spaces is induced by
\eqn{
        \underline{\Hom}(A_m,L)\longrightarrow R^2p_*p^*L .
}
This is injective by the description of the type over
$U$ and local constancy of the source. In degrees one and
two of homotopy it is an isomorphism by~\eqref{eq:open-sheaf}.
Thus the map is an equivalence onto a union of components
on every stalk.

Every global section of $p_*R$ belongs to this union.
Indeed after a finite \'etale cover of $\bar\X$ its first
truncation is constant. Choose a constant lift to $R$.
Push out the resulting degree two class by each character
of $L$ to $\mu_m$. On a geometric fibre over $U$ all the
restrictions belong to $I_m(F)$ by definition. Hence the
class factors there through $A_m$ by duality. On the
cover the resulting homomorphism extends across the
complement by full faithfulness for finite \'etale covers.
Equality with the original section of $R^2p_*p^*L$ follows
from~\eqref{eq:open-sheaf}. This proves the assertion on
all stalks. Now apply the dependent product adjunction of
Theorem~\ref{th:relative-two} and take the filtered colimit
as in Theorem~\ref{th:extendible-type}.
}

\pf{[Proof of Theorem~\ref{th:open-two}]
Fix $\eta\in\mathcal J_2(\mathcal Y)$ over a point in
$\ol{\delta_\X(A)}$. The criterion~\eqref{eq:joint-criterion}
holds with $A$ in place of $\X(k)$ and all rational lifts
of elements of $A$ in place of $\X_s(k)$. Indeed this set
of lifts is still stable under the global loops at $s$.
We use the same observation for $A'$.

Let $b=\exp\Br F$ over $U$, and let $e$ be given by
\eqref{eq:relative-exponent} for $p^+$. By
Lemma~\ref{lem:open-tests} a prescribed finite test factors
at a level $m$ divisible by $b$, over a finite stage of
$P_2\X$. Refining the base stage to carry also $d=me$, write
the adelic lifts of $\eta$ as in~\eqref{eq:relative-level},
\eqn{
        z_d\in Z_d(t_d)(\Ak)\longmapsto
        z_m\in Z_m(t_m)(\Ak)\longmapsto x_s\in\X_s(\Ak).
}
Let $\Omega$ be an open neighbourhood of $z_m$. The image in
$\X_s(\Ak)$ of its inverse image at level $d$ contains a
neighbourhood of $x_s$. Indeed $Z_d(t_d)\to\X_s$ is smooth surjective with
geometrically integral fibres, being a finite gerbe over
the pullback of $p$. The proof of openness in
Theorem~\ref{th:relative-image}(i) applies also at the places
where the reduction lies outside $U$. Here one needs
integral lifts on the given model of $\mathcal Y$, which
follow from Lemmas~\ref{lem:uniform-objects} and~\ref{lem:res-lift}.

Choose a rational lift $u'$ in this image above $u\in A$.
Choose local identifications with $u'$. They extend integrally
almost everywhere by finiteness of the diagonal. This gives
an ad\`ele on $V_d=Z_d(t_d)_{u'}$ whose projection to
$V_m=Z_m(t_m)_{u'}$ maps into $\Omega$.
By Lemma~\ref{lem:extendible-fibres},
\eqn{
          \pi_1^{\et}(\bar V_m)=1,\qquad
          \Br\bar V_m=T_{\bar u}.
}
Indeed the proof only uses the type on this fibre and
\eqref{eq:extendible}. Geometric units are constant, and
in the identifications with $\Pic F$ the map on Picard
groups is multiplication by $e$. The image of $\Gamma_k$
on $\Pic F$ is a subgroup of $\Delta$, so $e$ kills
$H^1(k,\Pic\bar V_m)$ by inflation and restriction.
Since $T_{\bar u}^{\Gamma_k}=0$, Hochschild--Serre gives
\eqn{
              \im(\Br V_m\to\Br V_d)\subseteq\Br_0 V_d .
}
Consequently the ad\`ele on $V_m$ is orthogonal to $\Br V_m$.
As $\bar V_m$ is simply connected, this is the \'etale
Brauer--Manin condition. By Theorem~\ref{th:joint-density}(iii)
on $\mathcal Y_u$ we may approximate by $V_m(k)$.
These points project into $A'$. This proves~\eqref{eq:open-two},
the other inclusion being immediate. Apply
Theorem~\ref{th:joint-density}(iii) on $\mathcal Y$ to finish.
}

\lemm{\label{lem:joint-open-parameters}
Let $\X$ be geometrically integral and suppose that
$\delta_\X$ has dense image. Then so does its restriction
to $U(k)$ for every dense open $U$ of $\X$.

Suppose in addition that $\X$ satisfies~\eqref{eq:cover-fin}
and has quasi-projective coarse space. In the notation of
Theorem~\ref{th:single-joint} with $\mathcal V=\X$, let
$A\subseteq U(k)$. It suffices for density of $\delta_\X(A)$
that for each $\eta$ with $W_\eta(\Ak)\ne\varnothing$ the
inverse image of $A$ contain a Hilbert subset of $W_\eta(k)$.
}
\pf{
Take a nonempty open of $J_2(\X)$ given by a finite test
and a rational object whose diagonal belongs to it. At
the corresponding $s$ it gives a rational lift on a
geometrically connected component $\mathcal V$ of $\X_s$.
At an infinite place move this lift along a short path in
a smooth local chart into the inverse image of $U$, keeping
the open condition.

The resulting ad\`ele still belongs to
$\mathcal V(\Ak)^{\EB}$. Indeed for each finite torsor take
a twist with a rational lift and lift the path from there.
On the chart this is path lifting for a finite \'etale map.
Every Brauer evaluation is constant along the lifted path.
By Theorem~\ref{th:joint-obstruction} the given open thus
remains nonempty after imposing $U$ at this place. Apply
density again.

For the second assertion take a nonempty open in the inverse
image in $W_\eta(\Ak)$ of the prescribed open of $J_2(\X)$,
choosing $\eta$ by~\eqref{eq:single-joint}. By the argument in
the proof of Theorem~\ref{th:fib-stack}, impose the Hilbert
conditions by open conditions at additional finite places
inside the prescribed integral sets. Namely for each Galois
closure prescribe the Frobenius classes, one place for
each conjugacy class, using Lemma~\ref{lem:frame-frob}
as there. Impose also the open of definition at one place.
By~\eqref{eq:single-closures} this smaller open contains a
point of $W_\eta(k)H_\eta(k_\infty)^+$. The translation at
infinity changes neither the finite local conditions nor
the image in $J_2(\X)$.
}

\thm{[Arithmetic purity in a family, cf.~Theorem~\ref{th:intro-open-two}]\label{th:open-two-purity}
Let $p$ be as in~\eqref{eq:open-model}, \eqref{eq:open-lattice}.
If $\X$ satisfies~\eqref{eq:cover-fin}, so does $\mathcal Y$.
Suppose further that $\X$ satisfies~\eqref{eq:property-P} and
that for every $u\in U(k)$
\eqn{
 T_{\bar u}^{\Gamma_k}=0,\qquad
             \mathcal Y_u\text{ satisfies \eqref{eq:property-P}} .
}
Then $\mathcal Y$ satisfies~\eqref{eq:property-P}.
If $\X$ has quasi-projective coarse space, it suffices to
impose the two fibre conditions for $u\in A$ as in the second
assertion of Lemma~\ref{lem:joint-open-parameters}.
The conclusions hold also on any smooth separated geometrically
integral Deligne--Mumford stack of finite type containing
$\mathcal Y$ as an open with complement of codimension at
least two.
}
\pf{
For finiteness work over $\kb$. The comparison for groupoids
in Lemma~\ref{lem:open-tests} identifies the fundamental
groups. Thus after pullback to the universal cover of the
base we have the universal cover of the total space. Denote
these covers by the same letters. The Picard lattice on $U$
is now constant by~\eqref{eq:open-lattice}. For a geometric
generic fibre $F$, the argument with line bundles in
Lemma~\ref{lem:open-extendible} gives an exact sequence
\eqn{
 \Pic\X\longrightarrow\Pic\mathcal Y\longrightarrow\Pic F
                       \longrightarrow H^2(\X,\Gm).
}
Indeed a bundle trivial on $F$ has trivial relative class
over $U$ by the lattice description. It is pulled back from
$U$ there by Leray. Extend the latter bundle by
Lemma~\ref{lem:stack-res} and use vertical divisors. For
the last map use the extension of sections of the lattice
and the edge sequence of Leray. Thus $\Pic\mathcal Y$ is
finitely generated and its image in $\Pic F$ has finite
index $h$ by torsion of $H^2(\X,\Gm)$.
By Leray and~\eqref{eq:open-sheaf},
\eqn{
 H^2(\mathcal Y,\mu_m)/p^*H^2(\X,\mu_m)
                                      \hra H^2(F,\mu_m).
}
Modulo the Kummer images of line bundles on $\mathcal Y$
the order of the image is at most $h|\Br F|$. Thus
$|(\Br\mathcal Y)[m]|\le|\Br\X|h|\Br F|$ for all $m$,
as required.

Let $V\subseteq\mathcal Y$ have complement of codimension
at least two. The open $\X'=p(V)$ has complement of codimension
at least two by smooth surjectivity of $p$. Over a dense
open $U'\subseteq U\cap\X'$ the complement of $V$ has fibre
codimension at least two. For $V\to\X'$ the groups $I_m$
over $U'$ are unchanged. Indeed finite gerbes over finite
\'etale covers extend from $\X'$ by Lemma~\ref{lem:big-P},
and restriction on $H^2(-,\mu_m)$ is an isomorphism by
purity also after pullback to such a gerbe. The lattice
condition is preserved by restriction. By Lemma~\ref{lem:big-P}
and Theorem~\ref{th:joint-density}(iii) the diagonals on
$\X'$ and on the $V_u$ for $u\in U'(k)$ satisfying the
two fibre conditions are dense at the second truncation.
In the Hilbert case take $A\cap U'(k)$. For $\X'$ we may
use the same morphism
to $\mathcal H$ by Theorem~\ref{th:single-joint}. Its twists
are the inverse images of $\X'$ in the $W_\eta$. Restriction
to the inverse image of $U'$ preserves the Hilbert conditions
since the covers remain connected on dense opens.
Now Lemma~\ref{lem:joint-open-parameters} and
Theorem~\ref{th:open-two} give
\eqn{
                  \ol{\delta_V(V(k))}=J_2(V).
}

Let $\mathcal D$ be a finite gerbe over a geometrically
connected finite \'etale cover of $\mathcal Y$. Given an
open $\mathcal D'$ with complement of codimension at least
two, take $V$ to be the complement of the image of
$\mathcal D\setminus\mathcal D'$. This image is closed of
codimension at least two, as is seen \'etale locally.
Theorem~\ref{th:joint-density}(iii) gives the required
equality on $\mathcal D_V$. By Lemma~\ref{lem:big-P},
$\mathcal D_V(\Ak)^{\EB}$ has dense image in
$\mathcal D'(\Ak)^{\EB}$. This proves~\eqref{eq:property-P}.
The last assertion follows from the same lemma.
}

\cor{\label{cor:open-two-gerbe}
Let $\mathcal Y\xra{q}\mathcal G\xra{g}\X$ be a factorization
of $p$ with $g$ a finite gerbe. Assume that $q$ satisfies
the geometric hypotheses of Theorem~\ref{th:open-two} over
$\mathcal G$, with open $g^{-1}U$. Let $A\subseteq U(k)$.
Suppose that $T_{\bar t}^{\Gamma_k}=0$ for $q$ at every
$t\in\mathcal G(k)$ over $A$, and that the diagonal is
dense in $J_2(\mathcal Y_u)$ for $u\in A$, where
$\mathcal Y_u$ is the fibre of $p$. Then~\eqref{eq:open-two}
holds for $p$.
}
\pf{
Put $D=\mathcal G(k)\cap g^{-1}A$. We have
\eqn{
   \ol{\delta_{\mathcal G}(D)}
                  =g_*^{-1}\bigl(\ol{\delta_\X(A)}\bigr).
}
Indeed in the proof of Theorem~\ref{th:joint-density}(ii)
the map $\X_d\to\mathcal G_r$ is over $\X$. It takes
rational lifts of $A$ to rational lifts of $D$, so the same
proof gives this equality by~\eqref{eq:joint-criterion}.
For $t\in D$ with image $u$, the map
$\mathcal Y_t\to\mathcal Y_u$ is representable finite
\'etale, being pulled back from the object of the finite
gerbe at $u$. The diagonal on $\mathcal Y_t$ is therefore
dense at the second truncation by~\eqref{eq:joint-saturated}.
Apply Theorem~\ref{th:open-two} to $q$ and $D$.
}

\cor{[Families of complete intersections, cf.~Theorem~\ref{th:intro-open-two}]\label{cor:open-two-ci}
Let $\mathcal M\to\X$ be a flat projective surjection
representable by schemes between smooth proper Deligne--Mumford
stacks, with geometrically integral fibres.
Assume that $\X$ is geometrically rationally connected
and satisfies~\eqref{eq:property-P}. Suppose the geometric
generic fibre is one of the following varieties.
\enmt{[(i)]
\item A smooth quadric of dimension at least three.
\item A smooth complete intersection of multidegree
$(d_1,\ldots,d_c)$ in $\PP^n$ with $n-c\ge3$,
$n\ge\sum_i d_i$ and $n\ge N(d_1,\ldots,d_c)$ as in
Theorem~\ref{th:ci}.
}
Then $\mathcal M$ is geometrically rationally connected and
satisfies~\eqref{eq:property-P} and Conjecture~\ref{conj:stackct}.
The same holds for $[\mathcal M/H]$ for any action over $\X$
of a finite \'etale $k$-group $H$. We may insert any number
of these morphisms, including the quotients, in the towers
of Corollary~\ref{cor:curve-towers}.
}
\pf{
Since $\X$ is geometrically integral, flatness and geometric
integrality of the fibres give geometric integrality of
$\mathcal M$. Let $\mathcal Y$ be the relative smooth locus. It meets
every geometric fibre in a dense open by flatness, geometric
integrality and characteristic zero. Its complement has
codimension at least two in $\mathcal M$, since the generic
fibre is smooth and the fibres have constant dimension.
After shrinking a dense open $U$ of $\X$ all geometric
fibres over $U$ are of the indicated form, by spreading
out the equations and the isomorphism on an atlas as in
Corollary~\ref{cor:curve-towers}. By the calculation in
Lemma~\ref{lem:ci-cover} each such geometric fibre $F$ satisfies
\eqn{
           \pi_1^{\et}(F)=1,\qquad \Pic F\simeq\Z,\qquad \Br F=0 .
}
Indeed the Picard group is finitely generated by Lemma~\ref{lem:rc-fin},
and the hyperplane class generates $H^2(-,\mu_m)$ for
every $m$. Thus~\eqref{eq:open-lattice} holds and $T_F=0$.
For $u\in U(k)$ the fibre satisfies~\eqref{eq:property-P}
by Theorem~\ref{th:ci} in {\rm(ii)}. In {\rm(i)} it is a
flag variety, since the geometric quadric is homogeneous
under its connected automorphism group, which descends
and acts transitively on the form geometrically. Apply
Theorem~\ref{th:flag-tower}, also to the covers and gerbes.
Now use Lemma~\ref{lem:rc-fin} on $\X$ and
Theorem~\ref{th:open-two-purity}.

For rational connectedness take the family of rational
curves on $\bar\X$ in Definition~\ref{def:stackrc} and pull
the morphism back to the line over a geometric generic point
$\bar\eta$ of the parameter scheme. We obtain a Cartesian square
\eqn{
 \xymatrix{
 M_{\bar\eta}\ar[r]\ar[d]&\ol{\mathcal M}\ar[d]\\
 \PP^1_{\bar\eta}\ar[r]&\bar\X .
 }
}
The scheme $M_{\bar\eta}$ is integral by flatness and
geometric integrality of the fibres and is projective over
the line. Take a projective resolution which is an isomorphism
over the relative smooth locus. Its general fibres are
rationally connected, so the resolution is rationally
connected by \cite[Corollary~1.3]{ghs}.
As in Proposition~\ref{pr:ghs-gerbe}, spread out a family
of rational curves with dominant two-point evaluation after
a generically finite base change and shrinking. The relative
square of the pullback to the lines dominates
$\ol{\mathcal M}^{\,2}$ by evaluation at the two original
marks. Composing gives Definition~\ref{def:stackrc} for
$\mathcal M$.

For the quotient use the Cartesian square
\eqn{
 \xymatrix{
 \mathcal M\ar[r]\ar[d]&[\mathcal M/H]\ar[d]\\
 \X\ar[r]&\X\times BH .
 }
}
The new base is a finite gerbe over $\X$, so is geometrically
rationally connected and satisfies~\eqref{eq:property-P} by
the proof of Corollary~\ref{cor:curve-towers}. The right
arrow is representable and projective. Indeed the norm of
a relatively ample line bundle along the upper finite
\'etale map pulls back geometrically to the tensor product
of the translates and is relatively ample. After the lower
base change the right arrow is the original family, hence
it is flat with the same geometric fibres. Apply the first
assertion. The result on towers follows by induction.
}

\eg{\label{eg:open-quadric-pencil}
Take $\X=\mathcal P(1,e)$, $e>1$, and pairwise distinct
$a_0,\ldots,a_n\in k^\times$, $n\ge4$. In
$\X\times\PP^n$ take the hypersurface
\eqn{
             \sum_{i=0}^n (x^e-a_i y)z_i^2=0 .
}
The base satisfies~\eqref{eq:property-P} by
Theorem~\ref{th:flag-tower}. The fibres have rank at least
$n$ and the family is flat, being a relative effective
Cartier divisor. At the vertex of a singular fibre the
derivative with respect to $y$ on the chart $x=1$ is
$-a_i$ in the chart $z_i=1$, where $x^e=a_i y$.
Thus the total stack is smooth. Over $x=0$ the geometric
stabilizer is $\mu_e$. Corollary~\ref{cor:open-two-ci}
applies to the total stack, including the singular fibres.
It applies also to its quotient by the involution
$z_0\mapsto-z_0$ fixing the other coordinates. On a smooth
geometric fibre the stabilizer in this quotient contains
$\mu_2$ along the hyperplane section $z_0=0$.
}

\subsection{Approximation by rational curves through one or two points}

Let $Y_1,Y_2$ be smooth proper geometrically integral
Deligne--Mumford stacks over $k$ and $D_i\subsetneq Y_i$
closed substacks. Put
\eqn{
             B=(Y_1\times Y_2)\setminus(D_1\times D_2).
}
We have $P_2B\simeq P_2Y_1\times P_2Y_2$. At a good place
an integral pair on $Y_1\times Y_2$ is integral on $B$ if
and only if the two reductions do not belong simultaneously
to $D_1,D_2$.

\prop{\label{pr:joint-pairs}
Suppose both $Y_i$ satisfy~\eqref{eq:cover-fin} and
$\ol{\delta_{Y_i}(Y_i(k))}=J_2(Y_i)$. Then
\eqn{
                      \ol{\delta_B(B(k))}=J_2(B).
}
In particular the classical conjecture over $k$ suffices
when the $Y_i$ are projective geometrically rationally
connected varieties.
}

\pf{
The assertion on $P_2$ follows from
Theorem~\ref{th:proper-homotopy} over $\Spec k$ and purity.
Indeed finite \'etale covers are unchanged, and for finite
locally constant abelian coefficients restriction induces
isomorphisms through degree two and an injection in degree
three. Apply Postnikov lifting. Thus in~\eqref{eq:joint-criterion}
it suffices to take the restrictions of products of two
finite tests on the $Y_i$.

Fix $\xi\in\mathcal J_2(B)$ and such a test. By
Theorem~\ref{th:joint-obstruction}, on each factor the adelic
lift lies in the \'etale Brauer--Manin set of a finite gerbe
over a geometrically connected finite \'etale cover of $Y_i$.
By Theorem~\ref{th:universal} lift further to
$w_i\in\mathcal W_i(\Ak)^{\Br}$ on a form of its geometric
universal cover. Here the geometric fundamental group of the
gerbe is finite, and $\mathcal W_i$ is again a finite gerbe
over a geometrically connected finite \'etale cover of $Y_i$,
by taking the orbits of the relative inertia as in
Theorem~\ref{th:intrinsic-gerbes}. Hence
\eqn{
       \rescl{\mathcal W_i(k)}=\mathcal W_i(\Ak)^{\Br}
}
by Theorem~\ref{th:joint-density}(iii) and simple connectedness.
Moreover $\Br\mathcal W_i/\Br_0\mathcal W_i$ is finite.
Indeed over $\kb$ the preceding gerbe is over the universal
cover of $\bar Y_i$, since any connected finite \'etale cover
of its base pulls back to a connected cover. In Leray for
$\Gm$ the higher direct images in degrees one and two are
finite locally constant, as is seen on a trivialization
by group cohomology. Thus~\eqref{eq:cover-fin} gives finite
generation of $\Pic\ol{\mathcal W_i}$ and finiteness of
$\Br\ol{\mathcal W_i}$. The Picard group is torsion free by
simple connectedness. Apply Hochschild--Serre.

Pull the given neighbourhood of the adelic lift back to the
open over $B$ of $\mathcal W_1\times\mathcal W_2$. Take a
smaller basic neighbourhood. Enlarge $S$ so that representatives
of the Brauer groups modulo constants extend over the models
outside $S$. By Lemmas~\ref{lem:uniform-objects} and~\ref{lem:res-lift}
we may also suppose that at each $v\notin S$ there exists an
integral object of $\mathcal W_2$ reducing outside the inverse
image of $D_2$.

Approximate $w_1$ at $S$ by a rational object integral elsewhere
and mapping into $Y_1\setminus D_1$, imposing this dense open
at one place by Lemma~\ref{lem:open-univ}. There are only
finitely many $v\notin S$ where it reduces over $D_1$.
At these places replace $w_{2,v}$ by the integral objects just
chosen. This preserves orthogonality since all representatives
evaluate trivially on integral objects there. Approximate the
modified $w_2$, imposing these additional open conditions
and integrality elsewhere. The pair maps to the required
rational lift over $B$. For the last assertion apply
Corollary~\ref{cor:joint-two-ct}(i).
}

\cor{[see~\eqref{cor:intro-pair-evaluation}]\leavevmode\label{cor:pair-evaluation}
Assume the classical conjecture over $k$. Let $Y$ be a smooth
projective geometrically integral, geometrically rationally
connected variety, $U\subset Y$ a dense open and
\eqn{
 B=Y^2\setminus((Y\setminus U)\times(Y\setminus U)).
}
Suppose $p:M\to B$ is smooth projective with nonempty
geometrically integral, geometrically rationally connected
fibres. Assume the following.
\enmt{[(i)]
\item The pullback of $p$ to the diagonal $U\to B$ has a
rational section.
\item For a dense open $M^0\subset p^{-1}(U^2)$ there is a map
$F:\PP^1\times M^0\to U$ with $(F_0,F_1)=p|_{M^0}$.
}
Then
\eqn{
                   \rescl{U(k)}=U(\Ak)^{\EB}=U(\Ak)^{\Br}.
}
In particular, if $U$ is the open in
Theorem~\ref{th:scheme-reduction}, these hypotheses imply
Conjecture~\ref{conj:stackct} for the corresponding stack.
}

\pf{
By Proposition~\ref{pr:joint-pairs} and
Theorem~\ref{th:relative-image}(ii), $\delta_M$ has dense
image in $J_2(M)$, using Corollary~\ref{cor:joint-two-ct}(i)
on the rational fibres. The variety $B$ is geometrically
simply connected by purity, and so is $M$ by
the homotopy sequence of $p$. Hence
\eqn{
                       \rescl{M(k)}=M(\Ak)^{\Br}
}
by Theorem~\ref{th:joint-density}.

Take $x\in U(\Ak)^{\Br}$. The section in (i) is defined
on an open $U'\subset U$ containing all codimension one
points by properness. Its pullback on Brauer groups thus
takes values in $\Br U$ by purity. At every $v$ take
a point $m_v$ in the closure of the graph of this section
on local points above $x_v$. Such a point exists by density
of $U'(k_v)$ in $U(k_v)$ and properness over $U$. Local
constancy shows that the evaluation of any class in $\Br M$
at $m_v$ is the evaluation of its pullback at $x_v$.
Properness of $p$ gives integrality at almost all places.
Thus $(m_v)\in M(\Ak)^{\Br}$.

Prescribe on the first projection the given neighbourhoods
of $x_v$ at $S$ and on the pair integrality in $B$ elsewhere.
By approximation on $M$ we may take $m\in M^0(k)$ with these
properties, requiring the dense open at one place. For every
$v\notin S$ at least one of $F_0(m),F_1(m)$ is integral on
$U$. Apply weak approximation to the parameter of $F(-,m)$
as in the observation preceding
Corollary~\ref{cor:disjoint-reductions}.
}

\subsubsection{Rational curves through one point}

At a boundary point we shall use a smooth model of an open
of the space of curves. We first prove a specialization lemma
uniform in the point of the base.

\lemm{\label{lem:boundary-characters}
Let $L\to D$ be a smooth morphism of separated schemes of
finite type over $k$ with geometrically integral fibres,
$\sigma:D\to L$ a section and $V\subseteq L$ an open
meeting every geometric fibre. Fix $n>0$. Spread out
these data over $\cO_{k,S}$. After enlarging $S$, for every
$v\notin S$ and every $b\in D(\F_v)$ there is
$z\in V_b(\F_v)$ such that
\eqn{
 z^*\chi=\sigma(b)^*\chi\quad\text{in }H^1(\F_v,\Z/n)
                   \qquad(\chi\in H^1(L_b,\Z/n)).
}
Here $\F_v$ is the residue field and we use the same letters
for the models.
}

\pf{
We may assume that $n$ is invertible. In relative dimension
zero use the section. Otherwise at the generic point of
each irreducible component of $D_{\rm red}$ choose a smooth
geometrically integral curve through the section meeting
$V$. Indeed in an affine neighbourhood of the section
we may apply Bertini successively over the infinite residue
field of the generic point. At each cut take a general
hypersurface of sufficiently large degree through the marked
point, smooth there, with geometrically integral intersection
not contained in the complement of $V$.

Spread out the curve, its marked point, its map to $L$ and
its smooth projective completion. By shrinking the base the
genus is constant and the complement of the inverse image
of $V$ in the completion is finite over the base, including
the points omitted from the curve. By Noetherian induction
we thus obtain finitely many strata. Spreading out this
stratification and enlarging $S$, for every $b$ as above
there is such a curve $C$ over $\F_v$, with marked point $o$
above $\sigma(b)$, genus $g$ and at most $r$ geometric points
outside the inverse image of $V$ in its completion, with
$g,r$ bounded independently of $v,b$.

Subtract from each character on $C$ the pullback of its
value at $o$. We have an injection
\eqn{
 \ker\bigl(H^1(C,\Z/n)\xrightarrow{o^*}H^1(\F_v,\Z/n)\bigr)
                   \hra H^1(\bar C,\Z/n).
}
Thus the group of characters trivial at $o$ has order at most
$n^{2g+r}$. Let $C'\to C$ be the connected finite \'etale cover
given by their common kernel. Its group embeds in the dual of
this group of characters, so its degree is bounded and prime
to the characteristic. It splits over $o$ and hence
is geometrically connected. By tame Riemann--Hurwitz the
genus of its smooth completion is bounded, as is the number
of points off the inverse image of $V$. The Weil bound
gives an $\F_v$-point in this inverse image for all
sufficiently large $\abs{\F_v}$. Its image in $V_b$ has
the asserted property.
}

Let $Y$ be a smooth geometrically integral $k$-variety,
$j:U\hra Y$ a dense open and $D=Y\setminus U$. Suppose given
a smooth separated morphism $p:L\to Y$ of finite type with
geometrically integral fibres and a section $\sigma$. Let
$V\subseteq L$ be an open meeting every geometric fibre.
Suppose that $L_U$ is open in a smooth projective family
$M\to U$ with geometrically integral, geometrically rationally
connected fibres. Take a dense open $M^0\subseteq V_U$ and
morphisms
\eq{\label{eq:one-point-data}
 F:\PP^1\times M^0\to U,\qquad e:V\to U,\qquad
           F_0=p|_{M^0},\quad F_1=e|_{M^0}.
}
By extending $F_1$ to $V$ we can move the reduction of a
point of $U$ off $D$. Compare \cite[Lemmas~3.1 and~3.4]{zha26dp}.
For $J_2$ we must in addition transport the local paths.

\thm{[Rational curves through one point, cf.~Theorem~\ref{th:intro-one-point}]\label{th:one-point}
Suppose first that $M_y^0\ne\varnothing$ and $\mathrm{CT}(M_y/k)$
for every $y\in U(k)$. Then
\eq{\label{eq:one-point-closure}
                 \rescl{U(k)}=j^{-1}\rescl{Y(k)}.
}
If $M^0=V_U$, we have in addition
\eq{\label{eq:one-point-joint}
 \ol{\delta_U(U(k))}
             =j_*^{-1}\bigl(\ol{\delta_Y(Y(k))}\bigr)
                          \quad\text{in }J_2(U).
}

Suppose now that $Y$ is projective and geometrically
rationally connected. Under the classical conjecture over $k$,
for any dense open $M^0\subseteq V_U$ as in~\eqref{eq:one-point-data}
we have
\eqn{
 \ol{\delta_U(U(k))}=J_2(U),\qquad
             \rescl{U(k)}=U(\Ak)^{\EB}=U(\Ak)^{\Br}.
}
}

\pf{
Take $n$ killing $\Br M_y/\Br_0 M_y$ for every $y\in U(k)$.
Indeed stratify $U$ by smooth integral locally closed
subvarieties. A stratum with a rational point is geometrically
integral. Apply Lemma~\ref{lem:exp} over a dense open of each
such stratum and proceed by Noetherian induction on the
complement. Take a common multiple of the resulting bounds.

We first show how to choose the curve.
Spread out the data away from a finite set $S$ of places,
enlarging it for Lemma~\ref{lem:boundary-characters} on $Y$.
Let $y\in U(k)$ be integral on $Y$ outside $S$ and suppose
$M_y^0\ne\varnothing$ and $\mathrm{CT}(M_y/k)$. For any
finite set $T$ of places outside $S$ there is an
$m\in M_y^0(k)$ integral on $V$ at every $v\in T$.

Fix $v\in T$ and denote the reduction by $b$. Pulling back
$L$ along $y:\Spec\cO_v\to Y$ gives a smooth $\cO_v$-scheme
$\mathfrak L$ with special fibre $L_b$. Each $\alpha\in\Br M_y$
may be normalized to vanish at $\sigma(y)$, so that $n\alpha=0$.
A Kummer lift on the generic fibre of $\mathfrak L$ has
boundary in
\eqn{
             H^3_{L_b}(\mathfrak L,\mu_n)=H^1(L_b,\Z/n).
}
Indeed on the trait the purity isomorphism in degree two
is given by the valuation of a uniformizer, and this
calculation pulls back by smooth base change
\cite[0EYU]{sp}. Thus the boundary commutes with evaluation
on integral sections, since the uniformizer pulls back to
the same uniformizer. Its value at $\sigma(b)$ is zero.
By Lemma~\ref{lem:boundary-characters} there is a single
$z\in V_b(\F_v)$ where all these boundaries vanish.
Lift $z$ by Hensel's lemma. The resulting $m_v\in L_y(k_v)$
is integral on $V$ and every normalized class vanishes
there by $\Br\cO_v=0$. Take $\sigma(y)$ at the remaining
places. We obtain $(m_v)_v\in M_y(\Ak)^{\Br}$.
By $\mathrm{CT}(M_y/k)$ we obtain the claimed $m$, imposing
the open $M_y^0$ at one place by smoothness.

Take $x\in U(\Ak)$ with $j(x)\in\rescl{Y(k)}$. Given a basic
neighbourhood, enlarge $S$ as above, retaining integrality
on $U$ at the added places. Choose $y\in Y(k)$ meeting the
conditions at $S$ and integral on $Y$ elsewhere. In
particular $y\in U(k)$. Take
\eqn{
 T=\{v\notin S:\text{the reduction of }y\text{ belongs to }D\}.
}
This set is finite. For $m$ as above,
$F_1(m)$ is integral on $U$ at $T$ and $F_0(m)=y$ is integral
on $U$ outside $S\cup T$. Apply weak approximation on
$\PP^1$ as before Corollary~\ref{cor:disjoint-reductions}.
This gives~\eqref{eq:one-point-closure} since the reverse
inclusion follows by continuity.

Suppose now $M^0=V_U$. Let $\xi\in\mathcal J_2(U)$ with
$j_*\xi$ in the closure of the diagonal. Fix $a:U\to Q$
for a finite $2$-type over $k$ and write $s\in Q(k)$ and
$x_s\in U_s(\Ak)$ for the data of $\xi$ at $a$. By
\eqref{eq:joint-criterion} it suffices to approximate $x_s$
by points of $U_s(k)$. On $\A^1\times V_U$ the section
$aF$ is pulled back from its restriction at zero, with
the identification fixed there. Indeed projection induces
an equivalence on sections of $Q$ by homotopy invariance
for finite \'etale covers and finite locally constant
coefficients, followed by Postnikov lifting. Evaluation
at one gives a path
\eqn{
                  \lambda:p^*a\simeq e^*a\quad\text{on }V_U .
}
Apply Theorem~\ref{th:boundary-descent} with $n=2$ to
$V\to Y$. We obtain $b\in Q(Y)$ restricting to $a$ and
a path $p^*b\simeq e^*a$ on $V$ restricting to $\lambda$,
with the indicated identifications. In particular we have
\eqn{
             U_s\simeq Y_s\times_Y U,\qquad
             Y_s\times_Y V\xra{\sim}U_s\times_{U,e} V
}
over $U$ and $V$, respectively.

Spread out these morphisms before choosing $y$. In a given
basic neighbourhood of $x_s$ enlarge $S$ as above. Since
$j_*\xi$ is in the closure, \eqref{eq:joint-criterion}
on $Y$ at $b$ gives $y'\in Y_s(k)$ approximating $x_s$
at $S$ and integral on $Y_s$ elsewhere. Its image $y$
belongs to $U(k)$. Define $T$ by the same formula and
choose $m$ as in the first part. The path over $\A^1$
gives a lift of $F(-,m)|_{\A^1}$
to $U_s$ starting at $y'$. At one its value is integral
on $U_s$ at $T$, by the isomorphism over $V$ and integrality
of $m$ there.

We check that after replacing $t$ by $t^N$ for some $N>0$
this lift extends to $\PP^1$. Put $h=aF(-,m)$. The path
at zero from $s$ to $h(0)$ identifies their first truncations
on $\PP^1$, since $\pi_1^{\et}(\PP^1)=\Gal(\kb/k)$.
With this identification, the difference between $h$ and
the constant section $s$ belongs to
\eqn{
 \ker[H^2(\PP^1,A)\xrightarrow{0^*}H^2(k,A)]
                  =H^0(k,A(-1)),\qquad A=s^*\pi_2 Q.
}
By the projective bundle formula $t\mapsto t^N$ acts by
$N$ on this group. Take $N$ killing $A$. We obtain a path
on $\PP^1$ and may adjust it at zero by a constant loop
in $H^1(k,A)$. Its restriction to $\A^1$ then agrees with
the prescribed path after pullback, by homotopy invariance.
Since $0,1$ are fixed, both lifted endpoints are preserved.

The resulting morphism $\PP^1\to U_s$ extends over the
models away from finitely many places. Approximate $1$ at
$T$, and $0$ at $S$ and at the remaining places of bad
reduction of the morphism. This proves~\eqref{eq:one-point-joint}
by weak approximation, the other inclusion being functorial.

Finally for $Y$ projective and geometrically rationally
connected, use $\mathrm{CT}(Y/k)$ and
\eqref{eq:one-point-closure} together with
\eqn{
 \rescl{U(k)}\subseteq U(\Ak)^{\EB}
       \subseteq U(\Ak)^{\Br}\subseteq j^{-1}(Y(\Ak)^{\Br}).
}
If $M^0$ is only assumed dense, take a dense open of $U$
over which $M_y^0$ is nonempty. In the first part of the
proof we may require $y$ to belong to this open. Indeed
$Y(\Ak)^{\Br}$ is open since $\Br Y/\Br_0Y$ is finite.
Move one local point into the open, retaining the prescribed
conditions and orthogonality, before applying $\mathrm{CT}(Y/k)$.

For density in $J_2(U)$ take $\xi\in\mathcal J_2(U)$.
Then $U(k)\ne\varnothing$ by the equality just proved
and Theorem~\ref{th:joint-obstruction}. By the retraction
of Corollary~\ref{cor:one-point-retraction} below,
$\pi_1^{\et}(\bar U)=1$ since $\pi_1^{\et}(\bar Y)=1$.
Thus in~\eqref{eq:joint-criterion} it suffices to consider
\eqn{
                 a:U\longrightarrow B^2A,\qquad NA=0,
}
with $A$ a finite commutative $k$-group. Indeed the first
truncation of any test is constant, by the equivalence on
finite \'etale covers with $\Spec k$. The value of the test
at a rational point gives an origin in the fibre over
this constant first truncation. The test thus factors through
such a $B^2A$. Write $s,x_s$ for the data of $\xi$ at $a$.

Let $W$ be the reduced closure in $L$ of $V_U\setminus M^0$.
In formal coordinates $z_1,\ldots,z_h$ along $\sigma$, write
local generators of its ideal as
\eqn{
                 f_i=\sum_\nu a_{i,\nu}z^\nu .
}
Such coordinates exist locally on $Y$ by smoothness and
the section. The coefficients generate a coherent ideal
$I$ on $Y$. Indeed it is the smallest ideal modulo which
the completed ideal of $W$ vanishes, hence is independent
of the coordinates and generators. It is nonzero since
the generic fibre of $L$ is integral and meets $M^0$.

Principalize $I$ by a sequence of blowups in smooth centres
$q:Y'\to Y$ as in \cite[Theorem~1.0.1]{wlo05}. Let $B$ be
the reduced divisor of $I\cO_{Y'}$ and $W'$ the closure
in $L'=L\times_Y Y'$ of the inverse image of $W$ over
$Y'\setminus B$. At any point of $Y'$ write
\eqn{
 I\cO_{Y'}=(g),\qquad \frac{f_i}{g}=\sum_\nu\frac{a_{i,\nu}}{g}z^\nu
}
in the local ring and the completion along the section,
respectively. By faithful flatness of this completion the
functions $f_i/g$ are regular near the section there. They
vanish on $W'$ where defined near the section, since $g$
is a unit off $B$.
Some $a_{i,\nu}/g$ is a unit, so the corresponding function
does not vanish identically on the fibre. Thus $W'$ contains
no geometric fibre of $L'$. By geometric integrality
$V'=(V\times_Y Y')\setminus W'$ meets every geometric fibre.

Put $U'=q^{-1}U$, $D'=Y'\setminus U'$ and let $E$ be the
union of the components of $B$ meeting $U'$. Write $p':V'\to Y'$
for the projection and $e':V'\to U$ for the map induced by $e$.
Over $U'\setminus E$ the map $V'\to V$ factors through $M^0$.
Apply Theorem~\ref{th:boundary-descent} to $U'\subseteq Y'$
and $V'\setminus (p')^{-1}E\to Y'$. Indeed $E$ contains no
generic point of a divisor in $D'$. As above, using the
homotopy given by $F$ on $\A^1$, we obtain
\eqn{
 b:Y'\to B^2A,\qquad b|_{U'}\simeq q^*a,\qquad
 \lambda:(p')^*b\simeq (e')^*a\quad\text{off }Z=(p')^{-1}E .
}

We compute the obstruction to extending $\lambda$ over $Z$.
Take one geometric prime divisor $E_i$ in each Galois orbit
of components of $E$, with field of definition $l_i$, and
put $Z_i=(p')^{-1}E_i$ over $l_i$. For a divisor $Z_i$
write $\partial Z_i$ for its class with supports and
coefficients $\mu_N$, normalized to be the boundary of
the Kummer class of a local equation. We take the boundary
of a loop to be the zero class with this loop as its
trivialization. Then
\eqn{
 ((e')^*a-(p')^*b,\lambda)
   =\sum_i\Cor_{l_i/k}\alpha_{i*}(\partial Z_i)
                      \quad\text{in }H^2_Z(V',A)
}
for $\alpha_i:\mu_N\to A$ over $l_i$. Indeed
the $Z_i$ are geometrically integral by smoothness and
geometric integrality of the fibres. Removing the singular
loci and pairwise intersections of the geometric components
does not change $H^2_Z$ by purity. On the remaining smooth
divisors purity identifies this group with
$\bigoplus_i\Hom_{l_i}(\mu_N,A)$, as in
\eqref{eq:boundary-supports}. The boundary of a local equation
is a generator at the generic point by the valuation formula.

Spread out the data and this equality away from $S$, using
continuity on $V'$ and $V'\setminus Z$. Include in $S$ the
places dividing $N$ and those ramified in the $l_i$.
Let $v\notin S$, $y\in(U'\setminus E)(k)$ and
$m\in V'(\cO_v)$ over $y$. Suppose given an integral lift
of $y$ to $Y'_s$ for the test $b$. Transport it by
$\lambda(m)$ to a lift of $e'(m)$ to $U_s$. Its difference
from an integral lift there is
\eqn{
   \sum_i\sum_{w\mid v}\Cor_{l_{i,w}/k_v}\alpha_{i*}(f_{i,w})
           \quad\text{in } H^1(k_v,A)/H^1(\cO_v,A),
}
where $f_{i,w}$ generates the ideal $y^*E_i$ in $\cO_w$
and parentheses denote Kummer classes. Indeed integral
lifts exist since $H^2(\cO_v,A)=0$. The quotient identifies
with cohomology in degree two supported at the closed point
of the trait, taking a path from zero as trivialization.
The pullback of a local equation of $Z_i$ along $m$ is
$f_{i,w}$ up to a unit. Thus the formula follows by
functoriality of the boundary. This calculation commutes with
corestriction since the extensions are unramified outside $S$.

By Theorem~\ref{th:joint-obstruction}, $x_s\in U_s(\Ak)^{\EB}$.
It lifts to the \'etale Brauer--Manin set of $Y'_s|_{U'}$
by Lemma~\ref{lem:blowup}, since on $U_s$ the blowups
are pulled back by the smooth map $U_s\to U$. Its image
in $Y'_s(\Ak)$ therefore belongs to $Y'_s(\Ak)^{\EB}$.
The variety $Y'$ is smooth projective, geometrically rationally
connected and geometrically simply connected. Apply
Theorem~\ref{th:intrinsic-gerbes} to the $A$-gerbe
$Y'_s\to Y'$ with $m=N$. We obtain a lift
$z\in\mathcal R(\Ak)^{\EB}$ on a universal $N$-gerbe
$\mathcal R$ over $Y'$. By Proposition~\ref{pr:universal-m}
and Lemmas~\ref{lem:rc-steps} and~\ref{lem:rc-fin},
$\mathcal R$ is geometrically simply connected with finite
geometric Brauer group and Picard lattice. Thus
$\Br\mathcal R/\Br_0\mathcal R$ is finite by Hochschild--Serre,
and by Theorem~\ref{th:classical-projections}{\rm(iii)}
\eqn{
       \rescl{\mathcal R(k)}=\mathcal R(\Ak)^{\EB}
                             =\mathcal R(\Ak)^{\Br}.
}

Fix a basic neighbourhood of $x_s$. Enlarge $S$ for its
conditions, for integrality of $z$ and for the
extension of representatives of $\Br\mathcal R/\Br_0\mathcal R$.
Use Lemma~\ref{lem:boundary-characters} for $L'\to Y'$ and
$V'$ with the same $n$ as above. We may also assume that
every integral point of $Y'$ outside $S$ lifts integrally
to $\mathcal R$ by Lemmas~\ref{lem:uniform-objects}
and~\ref{lem:res-lift}.

For each $l_i$ take a ray modulus over $S$, including the
real places, for which elements congruent to one are local
$N$th powers above $S$. In every ray class choose a prime
$w$ of residue degree one over $k$, with all the underlying
places $v$ distinct and outside $S$. Their norms may be
taken arbitrarily large by Chebotarev in the ray class field
\cite[Theorem~VII.13.4]{neukirch_alnt}, since the primes of
relative degree greater than one have density zero in $l_i$.
At $v$ require that $y$ reduce to a smooth point of the
component $E_i$ specified by $w$, off $D'$ and the other
geometric components of $E$, and impose
\eqn{
                        \ord_w(f_{i,w})=1.
}
These are nonempty open conditions by Lang--Weil and
smoothness, since $l_{i,w}=k_v$. In particular all other
orders above $v$ are zero.

Replace $z_v$ at these places by integral lifts satisfying
the conditions. This preserves Brauer orthogonality since
the chosen representatives vanish on integral objects there.
Approximate the resulting ad\`ele by an object of
$\mathcal R(k)$ integral outside $S$, retaining these
conditions and the given ones on $U_s$ at $S$. We may impose
the inverse image of $U'\setminus E$ at one place of $S$
by smoothness. Write $y_s\in Y'_s(k)$ for its image and
$y\in(U'\setminus E)(k)$ for the projection. Let $T$ be
the finite set of places outside $S$ where $y$ reduces
into $D'$. It is disjoint from the auxiliary places.
For each $i$ take the auxiliary prime $w_i$ in the inverse
ray class of
\eqn{
          I_i=\prod_{v\in T}\prod_{w\mid v}
                              \mathfrak p_w^{\ord_w(f_{i,w})}.
}
Choose $c_i\in l_i^*$ congruent to one for the modulus with
$(c_i)=I_i\mathfrak p_{w_i}$. Adjoin the places below the
$w_i$ to $T$ to obtain $T'$.

By the first part applied to $L'\to Y'$ choose
$m\in V'_y(k)$ integral on $V'$ at $T'$. Indeed $V'_y$
is a nonempty open of $M_{q(y)}$ contained in $M^0_{q(y)}$,
and $\mathrm{CT}(M_{q(y)}/k)$ holds by hypothesis.
Lift $F(-,m)$ starting at $y_s$ as above, using $t\mapsto t^N$,
and add to its path from $s$ the constant loop
\eqn{
                 -\sum_i\Cor_{l_i/k}\alpha_{i*}(c_i)
                                   \in H^1(k,A).
}
This loop is trivial at $S$ and integral outside $S\cup T'$.
For $v\in T'$ and $w\mid v$ the quotient $c_i/f_{i,w}$
is a unit, by the choice of $I_i$ and the conditions at the
auxiliary places. Thus the loop cancels the differences
computed above and the value at one is integral on $U_s$
at $T'$. The value at zero satisfies the
given conditions at $S$ and is integral on $U_s$ outside
$S\cup T'$. Weak approximation on $\PP^1$ as before gives
a rational point in the prescribed neighbourhood of $x_s$.
This proves density by~\eqref{eq:joint-criterion}.
}

\cor{\label{cor:one-point-retraction}
Under~\eqref{eq:one-point-data}, for any dense open
$M^0\subseteq V_U$, the map $P_2U\to P_2Y$ admits a
retraction over $k$ and $\Br Y\to\Br U$ is an isomorphism.
Neither assertion requires the conjecture on the fibres.
}

\pf{
Put $V'=V\setminus\ol{V_U\setminus M^0}$, so $V'_U=M^0$.
Over the generic point of each divisor in $D$ the fibre of
$V'$ is a nonempty open of the geometrically integral fibre
of $V$. Indeed the closure removed has no component over
$D$, whereas the inverse image of the divisor has codimension
one in $V$. On $M^0$ the maps $p$ and $e$ to $U$ agree on
second types by the homotopy $F|_{\A^1\times M^0}$. Thus
the identity of $U$ and $e|_{V'}$ give the retraction by
the pushout of Theorem~\ref{th:boundary-descent}.
In particular $H^2(Y,\mu_m)\to H^2(U,\mu_m)$ is surjective
for every $m$. Apply Kummer and injectivity of restriction
on Brauer groups by regularity.
}

\subsubsection{A root stack over a restriction of scalars}

Let $l/k$ be a quadratic extension, $n\ge1$ and $q$ a
nondegenerate hermitian form on $l^{n+1}$. Put
\eqn{
 P=\Res_{l/k}\PP^n_l,\qquad D=(q=0)\subset P,\qquad
 \X=\sqrt[2]{(P,D)} .
}
Here $q(z)$ denotes the value of the form at $(z,z)$.
Over $\kb$ the divisor $D$ is a smooth incidence divisor
of bidegree $(1,1)$. Write $R$ for its reduced inverse
image on $\X$.

\prop{[see~\eqref{pr:intro-hermitian-root}]\label{pr:hermitian-root}
The stack $\X$ is geometrically rationally connected with
$\pi_1^{\et}(\bar\X)=1$ and $\Br\bar\X=0$. It satisfies
\eqref{eq:property-P}.

Let $U$ be the open with trivial stabilizers in
$\mathcal P=\PP_\X((\cO\oplus\cO(R))^{\oplus r})$, $r\ge2$.
For any smooth projective compactification $j:U\hra Y$
we have
\eqn{
 \ol{\delta_U(U(k))}=J_2(U),\qquad
 \rescl{U(k)}=U(\Ak)^{\Br}
       \subsetneq j^{-1}\rescl{Y(k)}=U(\Ak).
}
Neither a retraction of $P_2U\to P_2Y$ nor a family
as in~\eqref{eq:one-point-data} exists.
}

\pf{
The complement of $\bar D$ in $\bar P$ is an affine
$n$-space bundle over $\PP^n$. It is simply connected and
has trivial Brauer group. The same holds for $\bar\X$ by
restriction to this dense open. Write $A,B$ for the two
hyperplane classes. The weight at the generic point of
$R$ gives
\eqn{
 \Pic\bar\X=\langle A,B,R\mid 2R=A+B\rangle
       =\Z R\oplus\Z(A-R).
}
Indeed after subtracting a multiple of $R$ the bundle has
trivial stabilizer action and descends to $\bar P$.
The nontrivial element of $\Gal(l/k)$ negates $A-R$. Put
$T=\Gm\times\ker(N_{l/k}:\Res_{l/k}\Gm\to\Gm)$.

Consider
\eqn{
 W=(q(z)=t^2)\subset\Res_{l/k}\A_l^{n+1}\times\A^1,
 \qquad (\lambda,h)(z,t)=(\lambda hz,\lambda t),
}
where we omit the locus on which either of the two
geometric vectors comprising $z$ is zero. Then $W\to\X$
is a universal $T$-torsor. Indeed the changes of frames
of $z,t$ are pairs $(a,\lambda)$ with $N_{l/k}(a)=\lambda^2$,
equivalently $a=\lambda h$. This gives the quotient
description of the root stack, and over $\kb$ the characters
$\lambda$ and the first component of $h$ correspond up to
sign to $R$ and $A-R$. All universal torsors are twists of
this one, since the geometric units are constant. They are
given by
\eqn{
            W_c=(c q(z)=t^2),\qquad c\in k^*/N_{l/k}(l^*),
}
with the same open condition, by the norm sequence and
Hilbert 90. Indeed multiplication of $z$ by an element of
norm $c$ identifies $W_c$ with $W$ over the torsor of
such elements. In this presentation the identification of
the square of the root with $\cO(D)$ is multiplied by
$c^{-1}$, since $c^{-1}t^2=q(z)$.

Quotienting $W_c$ by the scalar factor gives an open of
the smooth projective quadric $Q_c$ of dimension $2n+1$
defined by the same equation. The deleted set consists
geometrically of two linear spaces of dimension $n$.
For $c=1$ this open maps smoothly and surjectively to $\X$.
A general deformation of a very free curve on $\bar Q_1$
avoids the deleted set by smoothness of evaluation and
the codimension bound. The pullback of $T_{\bar\X}$ is
a quotient of the ample tangent bundle along this curve.
Apply Proposition~\ref{pr:veryfree}.

By Theorem~\ref{th:flag-tower}, $Q_c$ satisfies
\eqref{eq:property-P}. Its geometric Picard group is
generated by $\cO(1)$ and its geometric Brauer group is zero.
Apply Theorem~\ref{th:fixed-torsor} first to $Q_c$ with
the punctured cone as universal torsor. For every $T$-invariant
open $W_c^0\subseteq W_c$ with complement of codimension
at least two we obtain
\eqn{
       \rescl{W_c^0(k)(\Gm)_\infty^+}=W_c^0(\Ak).
}
Indeed this open is scalar invariant and still has complement
of codimension at least two in the punctured cone. Since
$(\Gm)_\infty^+\subseteq T_\infty^+$, a second application of
the same theorem to $\X$ gives~\eqref{eq:property-P}.

Over $R$ the nonfree locus in each fibre of $\mathcal P$
consists of two projective eigenspaces of codimension $r$.
Thus $\delta_U(U(k))$ is dense in $J_2(U)$ by
Theorems~\ref{th:joint-density} and~\ref{th:joint-descent}.
We have $\pi_1^{\et}(\bar U)=1$, $\Br\bar U=0$ and
$\Pic\bar U=\Pic\bar\X\oplus\Z[\cO(1)]$ by purity and the
projective bundle formula. Hence
$\rescl{U(k)}=U(\Ak)^{\Br}$ and
\eqn{
           H^1(k,\Pic\bar U)=\Z/2,\qquad
           H^1(k,\Pic\bar Y)=0 .
}
Indeed $Y$ is $k$-rational since $P$ is and $\mathcal P$
is generically a projective bundle over $P$. Thus
$\Br Y=\Br_0 Y$ and $Y$ satisfies weak approximation.
By Hochschild--Serre, using $H^3(k,\Gm)=0$ and constancy
of geometric units, $\Br U/\Br_0 U=\Z/2$.
Apply Proposition~\ref{pr:boundary-pic} and
Corollary~\ref{cor:one-point-retraction}.

To see the strict inclusion, write $l=k(\sqrt d)$ and
on the chart $z_0=1$ take the quaternion algebra
$(d,q(z))$. It defines a class on $\X$. Indeed the prime
divisor at infinity has residue field containing $l$.
Near the generic point of $D$ the class extends as the
cup product of $d$ with the $\mu_2$-torsor of the chart
adjoining $\sqrt{q(z)}$ on the root stack. Now use
Lemma~\ref{lem:stack-res} and pull back to $U$.

Take a rational point above the affine chart off $D$ and
choose a sufficiently large unramified inert place $v$ at
which $q$ at this point is a unit. By Lang--Weil there is
a smooth residue point on $D$ in this chart. By Hensel's
lemma we may lift it with $q(z)$ a uniformizer. Change the
given point at $v$ to any point above this lift, which is
possible since the fibre is a projective space. The sum
of invariants changes by $1/2$.
}

\rk{
For $r=2$ this is the scheme atlas of
Corollary~\ref{cor:joint-two-ct}(ii) with $F=\cO(R)$.
For odd $r\ge3$ the coarse space of $\mathcal P$ has
Gorenstein terminal singularities in codimension $r+1$.
Indeed the nontrivial stabilizer acts by $-1$ on $r+1$
normal directions and trivially on the remaining directions.
Apply the determinant and discrepancy calculation in
Theorem~\ref{th:scheme-reduction}.
}

\subsection{Lifting a prescribed global section}

Assume~\eqref{eq:relative-sc}. Let $\xi=(x,s,\lambda)$
be an object of $\mathcal J_\infty(\X)$ and $\xi_2$ its
second truncation. Pull the diagram
$\mathcal H_m\to\mathcal H_m^{\rm ext}$ back along $s$ and
denote the resulting arrow of finite $2$-types over $k$ by
\eqn{
                        H_m^+(s)\longrightarrow H_m^-(s).
}
Indeed each finite string of these arrows with its coefficient
groups is classified by a finite $3$-type as in the proof of
Theorem~\ref{th:relative-two}. Thus the diagram is defined
over $P\X$ by~\eqref{eq:finite-mapping}. The second family
is pulled back from $P_2\X$ by Theorem~\ref{th:extendible-type}.
We may classify the diagram on $P\X$ with this pullback as
its second family. Indeed apply~\eqref{eq:finite-mapping}
to the classifying maps and take the fibre over the
prescribed second family.

Put $V=P\mathcal Y\times_{P\X,s}*$. For an adelic lift $y$
of $x$ with an identification over $x$, denote by $z(y)$
the point of $V(\Ak)$ given by $\lambda$. Write
$z_m^\pm(y)$ for its images in $H_m^\pm(s)(\Ak)$ under
evaluation. Let $L_m^\pm(\xi)$ be the space of triples
\eqn{
        (y,t,\rho),\qquad t\in H_m^\pm(s)(k),\qquad
                    \rho:t_{\Ak}\xrightarrow{\sim}z_m^\pm(y),
}
where the identification over $x$ is included in $y$.
In particular $L_m^-(\xi)=L_m(\xi_2)$ by~\eqref{eq:relative-level}.
By~\eqref{eq:proper-all-classes}, the two systems agree,
including the evaluations.

\thm{[Lifting a global section, cf.~Theorem~\ref{th:intro-joint-fibres}]\label{th:full-relative-image}
Keep $b=\exp\Br F$ and $e$ as in~\eqref{eq:relative-exponent}.
\enmt{[(i)]
\item We have
\eq{\label{eq:full-relative-image}
 [\xi]\in\im(J_\infty(\mathcal Y)\to J_\infty(\X))
                 \quad\Longleftrightarrow\quad
                        L_{be}^+(\xi)\ne\varnothing .
}
The condition on the right is determined by $\xi_2$ at
one finite $2$-type under $\X$.
\item Given a lift $\eta$ of $\xi_2$ to $\mathcal J_2(\mathcal Y)$,
the pair $(\xi,\eta)$ with its identification lifts
through~\eqref{eq:joint-higher-lift}.
}
}
\pf{
We have
\eqn{
            \tau_{\le2}V\simeq\lim_m H_m^+(s).
}
Indeed the map is induced by~\eqref{eq:relative-evaluation}.
By Theorem~\ref{th:continuous-type} we can forget the action
and transport the geometric section to a geometric point as
in Proposition~\ref{pr:joint-higher-lift}. By
Theorem~\ref{th:proper-homotopy} we are then computing the
geometric second type of $F$. The assertion follows from
\eqref{eq:finite-universal} by mapping to finite $2$-types,
as in the proof of~\eqref{eq:relative-tests}. Consequently
\eqn{
 \operatorname{fib}_\xi
 \bigl(\mathcal J_\infty(\mathcal Y)\to\mathcal J_\infty(\X)\bigr)
                       \longrightarrow\lim_m L_m^+(\xi)
}
is surjective on components. In fact for a prescribed $y$
the target uses the second truncation of $V$ with the fixed
adelic point given by $z(y)$. Apply the Postnikov lifting
argument of Proposition~\ref{pr:joint-higher-lift} to $V$.

By~\eqref{eq:proper-all-classes} and the construction of
the evaluation maps we have
\eq{\label{eq:plus-minus-levels}
          L_m^+(\xi)\simeq L_m^-(\xi)=L_m(\xi_2).
}
Thus the target of the preceding map is the homotopy fibre
over $\xi_2$ by~\eqref{eq:joint-relative-limit}. This proves
(ii). Its nonemptiness is determined by level $be$ over
a finite stage of $P_2\X$ by Theorem~\ref{th:relative-image}(i),
since $c=b$. This proves (i).
}

\subsubsection{Families with finite geometric fundamental groups}

We now let $p:\mathcal Y\to\X$ be smooth and proper, with
$\X$ geometrically connected and with nonempty connected
geometric fibres $F$ satisfying~\eqref{eq:cover-fin}. This
includes all rationally connected geometric fibres by
Lemma~\ref{lem:rc-fin}. Write $\widetilde F$ for the universal
cover of $F$ and put
\eqn{
r=\rank\Pic\widetilde F,\qquad b=\exp\Br\widetilde F .
}

\lemm{\label{lem:relative-pi}
There is a factorization, compatible with base change,
\eq{\label{eq:relative-pi}
          \mathcal Y\xrightarrow{q}\mathcal G
                           \xrightarrow{g}\X
}
with $g$ a finite gerbe and $q$ smooth proper with geometric
fibres $\widetilde F$. For every $T\to\X$ a section of
$\mathcal G_T$ is a representable finite \'etale cover of
$\mathcal Y_T$ which is universal on the geometric fibres.
}
\pf{
Take for $\mathcal G$ the stack of the indicated covers with
their isomorphisms. On a connected smooth scheme chart of
$\X$ the geometric fundamental groups of the fibres are
isomorphic. Indeed after extension to $\C$ this follows from
the local product in the proof of Theorem~\ref{th:proper-homotopy}
and comparison of finite covers on each geometric component.
The components are Galois conjugate. This applies at arbitrary
geometric points by taking algebraic closures of the residue
fields, embedding them over $k$ into $\C$ and using invariance
under extension of algebraically closed fields as in
Lemma~\ref{lem:sc-special}.

Let $R$ be the strict henselization of the chart at a geometric
point $\bar x$. By the proper base change argument at the
beginning of the proof of Lemma~\ref{lem:family-cover},
\eqn{
 \operatorname{FinEt}(\mathcal Y_R)\xra{\sim}
                     \operatorname{FinEt}(\mathcal Y_{\bar x}).
}
Thus a universal cover of $\mathcal Y_{\bar x}$ extends to a
finite \'etale cover over an \'etale neighbourhood of $\bar x$.
By the same proof the sheaf of relative connected components
of this cover is finite \'etale. After shrinking, the geometric
fibres of the cover are therefore connected. Its degree is the
common order of the geometric fibre fundamental groups, so
the cover is universal on each geometric fibre.
For two such covers the sheaf of isomorphisms is finite
\'etale and surjective over the base. It is the direct image
of the finite \'etale sheaf of isomorphisms on the total space.
Its stalks are the sets of isomorphisms of universal covers
by proper base change. They have the same nonzero cardinality.
Locally extend all these isomorphisms at a point. They remain
distinct after shrinking by properness applied to their
equalizers, so they trivialize the sheaf. This argument also
works over an arbitrary $T$ by proper base change for finite
covers. Thus $\mathcal G$ is a finite gerbe.

For $y\in\mathcal Y(T)$ the groupoid of universal covers
with a lifting of $y$ is locally nonempty, and any two such
objects are uniquely isomorphic. Indeed evaluation on a chosen
lifting gives an isomorphism from the sheaf of isomorphisms
to the fibre of the second cover at $y$, as may be checked
on geometric fibres. Forgetting the lifting defines $q$ by
descent. If $T\to\mathcal G$ corresponds to $V\to\mathcal Y_T$,
the same evaluation identifies
$\mathcal Y\times_{\mathcal G}T$ with $V$. This gives the
remaining assertions.
}

Fix $\bar x\in\X(\kb)$ and $\bar g\in\mathcal G_{\bar x}(\kb)$.
We use the following form of~\eqref{eq:extend-b}. For some
finite gerbe $\mathcal D$ over a finite \'etale cover of
$\ol{\mathcal G}$ and a point over $\bar g$, the map
\eq{\label{eq:extend-universal}
 H^2(\mathcal Y\times_{\mathcal G}\mathcal D,\mu_b)
               \longrightarrow H^2(\widetilde F,\mu_b)
}
is surjective. Here $\widetilde F=\mathcal Y_{\bar g}$.

\thm{[Families with finite fundamental groups, cf.~Theorem~\ref{th:intro-joint-fibres}]\label{th:relative-general}
Let $p$ be as above. Use~\eqref{eq:residual-brauer} and
\eqref{eq:relative-exponent} for $q:\mathcal Y\to\mathcal G$.
\enmt{[(i)]
\item The maps~\eqref{eq:relative-two} and~\eqref{eq:joint-fibration}
are equivalences for every $\mathcal W\to\X$. The restriction
in~\eqref{eq:extend-universal} is surjective for a suitable
$\mathcal D$. For $q$ we have $T_{\widetilde F}=0$.
\item The image of $J_2(\mathcal Y)$ in $J_2(\X)$ is open.
It consists of those $[\xi]$ admitting a lift $\xi'$ to
$\mathcal J_2(\mathcal G)$ with $L_N(\xi')\ne\varnothing$
for $q$. Both requirements can be tested at a single finite
stage of $P_2\X$. The image of $J_\infty(\mathcal Y)$ in
$J_\infty(\X)$ is the inverse image of this open under
truncation.
\item If~\eqref{eq:rational-fibre-density} holds for $p$, then
\eqref{eq:relative-saturation} holds.
}
}
\pf{
(i) Apply Theorem~\ref{th:proper-two} to $p$ and
Theorem~\ref{th:relative-two} to $q$. Now
use~\eqref{eq:proper-all-classes}.

(ii) The description of the image
follows from Theorem~\ref{th:relative-image}(i). Write
$\mathcal G=\X\times_{Q_0}D_0$ by
Lemma~\ref{lem:joint-base-change}. Then
\eqn{
          P_2\mathcal G=P_2\X\times_{Q_0}D_0 .
}
Thus the finite stage of $P_2\mathcal G$ for $E_N$ in the
proof of Theorem~\ref{th:relative-image}(i) factors through
$D=Q\times_{Q_0}D_0$ for a finite refinement $\X\to Q$.
Pull $E_N$ back to $D$. At $s\in Q(k)$ one first takes
$t\in D_s(k)$ and then $t_N\in(E_N)_t(k)$. The path stack
$\mathcal G_t$ identifies with $\X_s$ by the Cartesian
description of $\mathcal G$. Hence it suffices that the
prescribed $x_s$ lift to one of the $Z_N(t_N)$ over $\X_s$.
The union of these images is open by the openness argument
in Theorem~\ref{th:relative-image}(i).

For the full type we have
\eqn{
  P\mathcal G\simeq P\X\times_{Q_0}D_0,\qquad
  \mathcal J_\infty(\mathcal G)\simeq
               \mathcal J_\infty(\X)\times^h_{Q_0(k)}D_0(k).
}
Indeed apply Lemma~\ref{lem:joint-base-change} to $g$ at
both truncations. Thus a point of $\mathcal J_\infty(\X)$
and a lift of its second truncation to $\mathcal J_2(\mathcal G)$
give a lift to $\mathcal J_\infty(\mathcal G)$ with the
prescribed second truncation. Apply
Theorem~\ref{th:full-relative-image}(ii) to $q$.
This proves the last assertion of (ii).

(iii) For $t\in\mathcal G(k)$ above $u\in\X(k)$ the map
$\mathcal Y_t\to\mathcal Y_u$ is finite \'etale.
By~\eqref{eq:joint-saturated} for this map, density passes
from $\mathcal Y_u$ to $\mathcal Y_t$. Apply
Theorem~\ref{th:relative-image}(ii) to $q$ and then
\eqref{eq:joint-saturated} to $g$.
}

\cor{\label{cor:relative-stack-ct}
Let the geometric fibres of $p$ be rationally connected.
Suppose that the diagonal is dense in $J_2(\X)$ and in
$J_2(\mathcal Y_u)$ for each $u\in\X(k)$. Then
\eqn{
             \rescl{\mathcal Y(k)}=\mathcal Y(\Ak)^{\EB}.
}
The same equality holds for every finite gerbe over every
geometrically connected finite \'etale cover of $\mathcal Y$.
}
\pf{
Apply Lemma~\ref{lem:rc-fin} and
Theorems~\ref{th:relative-general} and~\ref{th:joint-density}.
}

\cor{\label{cor:relative-hypercover}
In Corollary~\ref{cor:joint-hypercovers} one may add the
following covering families for $\mathcal J_n$, $n=2,\infty$.
Take any family of smooth proper morphisms $p_i:\mathcal Y_i\to\X$
such that
\eqn{
            J_n(\X)=\bigcup_i p_{i,*}J_n(\mathcal Y_i).
} For $\mathcal J_2^{\clobs}$
one may add such families at $n=2$ if the $p_i$ are as in
Theorem~\ref{th:relative-general} and satisfy
\eqref{eq:rational-fibre-density}. For a single such morphism,
even without the covering assumption, the realization of its
\Cech\ nerve after applying the respective functor is the
union of the components met by the morphism.
}
\pf{
For $\mathcal J_2$ and $\mathcal J_\infty$ use
Theorems~\ref{th:proper-two} and~\ref{th:proper-homotopy}.
For $\mathcal J_2^{\clobs}$ the additional hypotheses on
geometric and rational fibres are preserved by base change.
Only geometric components defined over $k$ contribute to
the closure, by the test of geometric components. Thus
Theorem~\ref{th:relative-general}(iii) on each such component
gives the same base change formula on the full subspaces
of the closures. Apply the proofs of
\eqref{eq:joint-nerve} and Corollary~\ref{cor:joint-hypercovers}.
}

\subsection{Prescribing the adelic lift}

\prop{\label{pr:relative-prescribed}
Let $\X$ be geometrically connected and $p:\mathcal Y\to\X$
smooth proper with nonempty connected geometric fibres $F$
satisfying~\eqref{eq:relative-sc} and $\Br_{\rm ext}F=0$.
Let $\Delta$ be the monodromy group of $R^1p_*\Gm$ on $\Pic F$.
Suppose
\eq{\label{eq:relative-pic-vanish}
               H^1(H,\Pic F)=0\qquad(H\subseteq\Delta).
}
Then the natural map
\eqn{
 J_2(\mathcal Y)\longrightarrow
       J_2(\X)\times_{\X(\Ak)}\mathcal Y(\Ak)
}
is surjective. In particular
\eqn{
             \mathcal Y(\Ak)^{\EB}
                        =p^{-1}\bigl(\X(\Ak)^{\EB}\bigr).
}
If~\eqref{eq:rational-fibre-density} holds, we also have
\eq{\label{eq:relative-adelic-closure}
             \rescl{\mathcal Y(k)}
                        =p^{-1}\bigl(\rescl{\X(k)}\bigr).
}
}
\pf{
Here $c=e=1$. At level one the coefficient group is zero,
so a point of $L_1(\xi)$ is just an adelic lift with an
identification over the adelic point of $\xi$. Apply
\eqref{eq:finite-prescribed} with $m=1$ and
\eqref{eq:joint-relative-limit}.
This proves surjectivity. For the two equalities apply
Theorem~\ref{th:joint-obstruction} and, respectively,
Theorems~\ref{th:joint-density}(i) and~\ref{th:relative-image}(ii).
}

\cor{[Flag bundles and gerbes, cf.~Theorem~\ref{th:intro-joint-fibres}]\label{cor:relative-flags}
Let $p:\mathcal Y\to\X$ be smooth proper with $\X$ geometrically
integral. Suppose that every geometric fibre is connected
and admits a connected finite \'etale cover which is a finite
gerbe over a flag variety. Then~\eqref{eq:joint-fibration}
and~\eqref{eq:relative-saturation} hold. If $p$ is a flag
bundle, then
\eqn{
  \mathcal Y(\Ak)^{\EB}=p^{-1}\bigl(\X(\Ak)^{\EB}\bigr),
  \qquad \rescl{\mathcal Y(k)}=p^{-1}\bigl(\rescl{\X(k)}\bigr).
}
}
\pf{
By the proof of Corollary~\ref{cor:geometric-flag} the
geometric universal cover $\widetilde F$ is a finite gerbe
over a flag variety $B$. Its band is given by a constant
abelian group $A$. Indeed the relative inertia is finite
\'etale over the simply connected total stack, hence constant,
and the conjugation action on it is trivial.

We show that $\Br\widetilde F=0$ by the last argument of
Proposition~\ref{pr:universal-m}. Represent a Brauer class
by a $\mu_n$-gerbe over $\widetilde F$. Since $B$ is simply
connected, the composite over $B$ has constant band given
by a central extension
\eqn{
                   1\to\mu_n\to J\to A\to1 .
}
The class of $\widetilde F$
comes from $H^2(B,Z(J))$ by evaluation on the gerbe of
band-preserving equivalences from $BJ$. If $Z(J)\to A$
were not surjective, a nonzero character of $A$ trivial
on its image would kill the class in $H^2(B,\mu_m)$ for
some $m$. This would give a $\mu_m$-torsor on
$\widetilde F$ inducing that character on inertia,
contrary to simple connectedness. Hence $J$ is abelian
and the inclusion of $\mu_n$ in $\Gm$ extends to $J$.
Pushing out gives the required class from $\Br B=0$.

For $u\in\X(k)$ every finite gerbe over a geometrically
connected finite \'etale cover of $\mathcal Y_u$ satisfies
the geometric hypothesis of Corollary~\ref{cor:geometric-flag}.
Indeed pull it back to $\widetilde F$ and compose the two
gerbes over $B$. Thus~\eqref{eq:rational-fibre-density} holds
by Theorem~\ref{th:joint-density}(iii). Apply
Theorem~\ref{th:relative-general}.

For a flag bundle the geometric Picard lattice has a basis
of fundamental weights for the simply connected presentation
of the flag variety, indexed by the omitted simple roots.
These are the primitive generators of the extremal rays of
the nef cone, so the transition automorphisms permute them.
Thus~\eqref{eq:relative-pic-vanish} follows by Shapiro's lemma.
Apply Proposition~\ref{pr:relative-prescribed}.
}

\eg{\label{eg:relative-quadrics}
For a smooth family of projective quadrics of relative
dimension at least two, including \'etale forms with no
chosen polarization, the two equalities in
Corollary~\ref{cor:relative-flags} hold. In dimension two
the two rulings may be interchanged by monodromy.
In particular $\rescl{\X(k)}=\X(\Ak)^{\EB}$ implies
$\rescl{\mathcal Y(k)}=\mathcal Y(\Ak)^{\EB}$.
}

\subsection{The second and third truncations in smooth proper families}\label{sec:third-family}

By the finiteness in~\eqref{eq:third-stable} we can retain
the paths at the third truncation in a family. We first take
$p:\mathcal Y\to\X$ as in~\eqref{eq:relative-sc}, with
$\X$ geometrically connected. We use the full sheaf
$M_m=R^2p_*\mu_m$, hence the families $\mathcal H_m$
of~\eqref{eq:relative-evaluation}.

\lemm{\label{lem:relative-third-tower}
There is a tower of locally constant finite $3$-types $D_i$
on $\X_{\et}$, with compatible sections on $\mathcal Y$, such
that
\eq{\label{eq:relative-third-tower}
 \tau_{\le2}D_i=\mathcal H_{m_i},\qquad
       \tau_{\le3}(P\mathcal Y\times_{P\X,s}*)\simeq (D_i(s))_i
}
for every section $s$ of $P\X$ over $k$. We may take
$b\mid m_1$, $em_i\mid m_{i+1}$ with $(m_i)$ cofinal for
divisibility. The maps on the second truncations, including
the evaluations on $\mathcal Y$, are the usual ones.
For each locally constant finite $3$-type $R$ on $\X_{\et}$,
\eq{\label{eq:relative-third-tests}
 \varinjlim_i\operatorname{Map}_{\X}(D_i,R)
                \xrightarrow{\ \sim\ }\Gamma(\mathcal Y_{\et},p^*R).
}
Here $D_i(s)$ denotes pullback along $s$ of the family over
$P\X$ corresponding to $D_i$.
}
\pf{
Represent $P\mathcal Y\to P\X$ by a tower $A_i\to B_i$ of
finite types over $k$, taking successive common refinements
as in Lemma~\ref{lem:finite-pullback}. We recall that locally
constant sheaves of finite spaces on $\X_{\et}$ are obtained
by pullback of finite families over the $B_i$. Indeed classify a family with geometric fibre $L$ by the map
to $B\Aut(L)$ and use~\eqref{eq:finite-mapping}.

For maps between two such families use the internal mapping object at a common stage.
Its total space is finite, so taking the fibre in
\eqref{eq:finite-mapping} gives the filtered colimit formula
for its sections. This proves the assertion also for diagrams
of finitely many successive arrows. In particular evaluation
at $s$ is defined by pullback at the successive stages and
preserves finite limits and fibrewise truncations.

Let $C_i$ be the pullback to $\X$ of the relative third
truncation $C'_i$ of $A_i$ over $B_i$. If $R$ descends to
$R_j\to B_j$, then
\aln{
 \varinjlim_i\operatorname{Map}_{\X}(C_i,R)
 &\simeq\varinjlim_{l\ge i\ge j}
    \operatorname{Map}_{/B_j}(B_l\times_{B_i}C'_i,R_j)\\
 &\simeq\varinjlim_{i\ge j}
                  \operatorname{Map}_{/B_j}(A_i,R_j)
 \simeq\Gamma(\mathcal Y_{\et},p^*R).
}
For the second equivalence take the diagonal and use the
relative truncation, since $R_j$ has $3$-truncated fibres.
The last equivalence is~\eqref{eq:finite-mapping} over $B_j$.
Pulling back $C'_i$ by $s_i$ gives the second assertion of
\eqref{eq:relative-third-tower} for $(C_i)$ since relative
truncation commutes with base change.

Write $T_i=\tau_{\le2}C_i$. For any finite locally constant
$2$-type $T$ on $\X$ we have
\eqn{
 \operatorname{Map}_{\X}(\mathcal H_m,T)
    \xrightarrow{\ \sim\ }\Gamma(\mathcal Y_{\et},p^*T)
}
whenever $m$ kills the geometric second homotopy groups of
$T$. Indeed the comparison of internal mapping objects
in~\eqref{eq:relative-tests} is local on $\X$ and applies
after trivializing $T$ and $\mathcal H_m$. Choose $m_i$
as in the statement, divisible also by $i!$ and killing
the second homotopy groups of $T_i$. The evaluations now
give compatible maps $\mathcal H_{m_i}\to T_i$ under
$\mathcal Y$. The space of choices at each stage, including
the homotopy on $\mathcal Y$, is contractible by the last
equivalence. The same holds for the compatibilities, by
using $m_l$ for $l\ge i$.

These maps give an equivalence of pro-objects. Indeed both
towers give the same mapping formula for all $T$, by the
calculation for $C_i$ and the last equivalence. Thus
\eqn{
                  D_i=C_i\times_{T_i}\mathcal H_{m_i}
}
gives a pro-object equivalent to $(C_i)$, since finite
limits of pro-objects are computed levelwise on a common
indexing category. This remains so after evaluation at $s$.
The fibres of $C_i\to T_i$ are $2$-connected, proving the
assertion on the second truncations.
}

Let $\xi=(x,s,\lambda)\in\mathcal J_\infty(\X)$. Define
$L_i^{(3)}(\xi)$ as $L_{m_i}^+(\xi)$ with $D_i(s)$ in
place of $H_{m_i}^+(s)$. Thus we keep the adelic lift $y$
with its identification over $x$, a section of $D_i(s)$
over $k$ and a path from it adelically to the evaluation
at $y$ transported by $\lambda$. We have
\eqn{
                  L_i^{(3)}(\xi)\longrightarrow L_{m_i}^+(\xi).
}
In particular the adelic object and its identification
are unchanged by this map.

\prop{\label{pr:relative-third-finite}
For each $i$ there is a $j\ge i$, independent of $\xi$, such
that the image in $\pi_0L_i^{(3)}(\xi)$ of the homotopy fibre
of $\mathcal J_\infty(\mathcal Y)\to\mathcal J_\infty(\X)$
at $\xi$ is
\eq{\label{eq:relative-third-finite}
         \im\bigl(\pi_0 L_{j+1}^{(3)}(\xi)
                             \to\pi_0 L_i^{(3)}(\xi)\bigr).
}
}
\pf{
By Lemma~\ref{lem:relative-third-tower} this homotopy fibre
maps onto the components of $\lim_l L_l^{(3)}(\xi)$. Indeed
fix $y$ with its identification. For
$V=P\mathcal Y\times_{P\X,s}*$ the limit uses $\tau_{\le3}V$
and the image of $z(y)$ in the notation of
Theorem~\ref{th:full-relative-image}. Apply the Postnikov
lifting argument of that theorem above degree three.

Each $D_l$ has connected simply connected geometric fibres.
Hence $\pi_3D_l$ is a finite local system on $\X$, independent
of the choice of base point in the fibre. Take $j\ge i$
so that the images of $\pi_3D_l\to\pi_3D_i$ stabilize for
$l\ge j$. It suffices to do this at one geometric point of
$\X$. This choice works after evaluation at any $s$, since
these are maps of finite local systems.

Given a point of $L_{j+1}^{(3)}(\xi)$, we first extend its
second truncation at $j$ to a point of $\lim_l L_{m_l}^+(\xi)$.
In fact~\eqref{eq:plus-minus-levels} and
\eqref{eq:finite-prescribed} give, for $b\mid m$,
\eqn{
 \im\bigl(\pi_0\lim_d L_d^+(\xi)\to\pi_0 L_m^+(\xi)\bigr)
   =\im\bigl(\pi_0 L_{me}^+(\xi)\to\pi_0 L_m^+(\xi)\bigr).
}
Use $m=m_j$ and $em_j\mid m_{j+1}$. Choose the identification
at $j$ and transport the given third truncation at $j$
along it.

Above the chosen compatible second truncations the relative
components at $l$ form a torsor under
\eqn{
              \Hom(H^0(k,(\pi_3D_l(s))^D),\Q/\Z)
}
by the calculation in the proof of
Theorem~\ref{th:joint-obstruction}. The maps are equivariant
for the coefficient maps, as in
Proposition~\ref{pr:joint-three-fibre}. Their images at $i$
therefore stabilize at $j$ by~\eqref{eq:third-stable}.
The transported point gives a component at $i$ in this
stable image. Choose compatible relative components over
it by finiteness, then a point of the limit of the homotopy
fibres by the tower argument of Lemma~\ref{lem:joint-limit}.
Its image at $i$ agrees with the prescribed component.
This proves~\eqref{eq:relative-third-finite}.
}

\thm{[The closure of the diagonal in a family, cf.~Theorem~\ref{th:intro-third-family}]\label{th:third-family}
Let $p:\mathcal Y\to\X$ be smooth proper with $\X$
geometrically connected and with nonempty connected
geometric fibres satisfying~\eqref{eq:cover-fin}. For $n=2,3$
the map $p_*:J_n(\mathcal Y)\to J_n(\X)$ is open. It is
also closed with compact fibres if $p$ is representable by
schemes.

Let $A\subseteq\X(k)$ and put $A'=\mathcal Y(k)\cap p^{-1}(A)$.
Suppose that for every $u\in A$
\eq{\label{eq:third-fibre-density}
        \ol{\delta_{n,\mathcal Y_u}(\mathcal Y_u(k))}
                                      =J_n(\mathcal Y_u).
}
Then
\eq{\label{eq:third-family}
 \ol{\delta_{n,\mathcal Y}(A')}
     =p_*^{-1}\bigl(\ol{\delta_{n,\X}(A)}\bigr).
}
}
\pf{
We first prove openness in the simply connected case
\eqref{eq:relative-sc}. Take $\eta\in\mathcal J_\infty(\mathcal Y)$
with image $\xi$ on $\X$. It suffices to consider a
neighbourhood of $[\eta]$ given by a test
$\mathcal Y\to R$ with $R$ a finite $3$-type. By
\eqref{eq:relative-third-tests} this test factors through
$D_i$ for some $i$. Choose $j$ as in
Proposition~\ref{pr:relative-third-finite}. We have a diagram
\eqn{
 \xymatrix{
 \mathcal Y\ar[r]\ar[dr]_p&E_{j+1}\ar[r]&E_i\ar[r]\ar[d]&R\\
 &\X\ar[r]^-a&Q
 }
}
where $E_{j+1}\to E_i$ over $Q$ pulls back to
$D_{j+1}\to D_i$ on $\X$. We may take $Q$ a finite $4$-type.
Indeed the diagram of $3$-types is classified by the
classifying space of its self-equivalences, a finite
$4$-type. To carry the map to $R$ use also the dependent
product with fibre $\operatorname{Map}((E_i)_q,R)$, as in
the proof of Theorem~\ref{th:relative-two}. Its total space
is still a finite $4$-type.

Write $s_0\in Q(k)$ and $t\in(E_{j+1})_{s_0}(k)$ for the
resulting global objects. In the notation of
Section~\ref{sec:third-topology} we obtain
\eq{\label{eq:third-path-map}
                 \mathcal Y_t(\Ak)\longrightarrow\X_{s_0}(\Ak).
}
We show that this map is open. At $v$ use the charts of
that section. Identify the two finite diagrams with their
values at the given objects. On a neighbourhood a path then
projects to a fixed path class, and the map on the underlying
charts is open by smoothness. Indeed pull back to a chart of
$\X$ through the image, choose a chart of the pullback
through the given lift with its identification, and
trivialize the two sections and their compatibility on
these charts. On each fixed path class the resulting map
is the smooth map on local points. This also proves the
assertion when $p$ is not representable.

Outside a fixed finite set every integral object of
$\X_{s_0}$ lifts integrally. Indeed the underlying object of
$\X$ lifts to $\mathcal Y$ by the uniform lifting argument
in Theorem~\ref{th:relative-image}(i). Transport by the given
integral path leaves two sections of the same finite
$3$-type over $\cO_v$ with connected simply connected
geometric fibre. They are joined by an integral path since
the obstructions belong to $H^2$ and $H^3$ of $\cO_v$ with
finite locally constant coefficients of invertible order.
This proves the assertion on restricted products.

Take in $\mathcal Y_t(\Ak)$ the inverse image of the
prescribed neighbourhood at $R$. Its image
by~\eqref{eq:third-path-map} gives an open neighbourhood at
$a$ after quotienting by the global loops. Pull it back to
$J_3(\X)$ using Lemma~\ref{lem:third-stage}. For each point
there, choose a representative in $\mathcal J_\infty(\X)$.
After transport along the identification at $a$, the lift
just obtained gives a point of $L_{j+1}^{(3)}$ over this
representative. The identification of the adelic projection
with the prescribed object is part of this point. By
Proposition~\ref{pr:relative-third-finite} its component at
$i$ comes from the full homotopy fibre. The resulting lift
therefore belongs to the given neighbourhood at $R$.
This proves openness.

For a finite gerbe $g:\mathcal G\to\X$, write
$\mathcal G=\X\times_{Q_0}D_0$ as in the proof of
Theorem~\ref{th:relative-general}. By the description of the
dependent product there, a test on $\mathcal G$ factors
through the top arrow of the Cartesian square
\eqn{
 \xymatrix{
 \mathcal G\ar[r]\ar[d]_g& Q\times_{Q_0}D_0\ar[d]\\
 \X\ar[r]& Q
 }
}
for a finite refinement $\X\to Q$ of $\X\to Q_0$.
For a global point $t$ of the refined family over $s_0\in Q(k)$
we have
$\mathcal G_t\simeq\X_{s_0}$. Moreover every point on $\X$
with its identification at $s_0$ lifts using $t$, by
\eqref{eq:joint-bc} for the full type. Thus the image of
an open set on the summand at $t$ is obtained from the
same open set on $\X_{s_0}(\Ak)$ by the open quotient at
$s_0$ and pullback to $J_3(\X)$. This proves openness for
$g$. Apply the factorization~\eqref{eq:relative-pi} to deduce
openness for $p$ in general.

For $n=2$ use the commutative diagram
\eqn{
 \xymatrix{
 J_3(\mathcal Y)\ar[d]_{\rho_{\mathcal Y}}\ar[r]^{p_*}&J_3(\X)\ar[d]^{\rho_\X}\\
 J_2(\mathcal Y)\ar[r]^{p_*}&J_2(\X)
 }
}
whose vertical arrows are open surjections by
Theorem~\ref{th:third-topology}.
For closedness and compactness of the fibres use the last
paragraph of the proof of Theorem~\ref{th:relative-image}(i),
which only uses properness and representability by schemes.

One inclusion in~\eqref{eq:third-family} follows by continuity.
Conversely let $W$ be an open neighbourhood of a point on
the right. By openness, $p_*(W)$ contains $\delta_{n,\X}(u)$
for some $u\in A$. For $n=2$ choose an identification over
this object in $\mathcal J_2(\X)$. Since
$\mathcal J_2(\Spec k)=*$, Theorem~\ref{th:proper-two}
gives a point of $J_2(\mathcal Y_u)$ with image in $W$.
For $n=3$ use Theorem~\ref{th:joint-truncation} on components
and choose the identification in $\mathcal J_\infty(\X)$.
Apply Theorem~\ref{th:proper-homotopy} and truncate.
Thus in either case the inverse image of $W$ in
$J_n(\mathcal Y_u)$ is nonempty and open. It contains the
image of a rational object by~\eqref{eq:third-fibre-density}.
}

\cor{\label{cor:third-stack-ct}
Let $p$ be as in Theorem~\ref{th:third-family}. Suppose that
$\delta_\X$ has dense image in $J_2(\X)$ and that
\eqref{eq:rational-fibre-density} holds for every $u\in\X(k)$.
Then $\delta_{\mathcal Y}$ has dense image. In particular
\eqn{
              \rescl{\mathcal Y(k)}=\mathcal Y(\Ak)^{\EB}
}
and the same equality holds on every finite gerbe over a
geometrically connected finite \'etale cover of $\mathcal Y$.
If the rational fibres are smooth projective geometrically
rationally connected varieties, the classical conjecture
over $k$ suffices for the hypothesis on these fibres.
}
\pf{
Apply~\eqref{eq:third-family} with $A=\X(k)$ and $n=2$.
The assertions follow from
Theorem~\ref{th:joint-density} and
Corollary~\ref{cor:joint-two-ct}(i).
}

\subsubsection{The image of the third homotopy group of a fibre}

For a rational object $y$ of a stack $Z$ write
\eqn{
 C(Z,y)=\Hom_{\rm cont}
       (\pi_3(\bar Z,\bar y),\Q/\Z(1))^{\Gamma},
 \qquad C(Z,y)^\vee=\Hom(C(Z,y),\Q/\Z).
}
The action is given by $y$. Before dividing by loops, the
components over $\delta_{2,Z}(y)$ are identified with
$C(Z,y)^\vee$ by Proposition~\ref{pr:joint-three-fibre},
with origin $\delta_{3,Z}(y)$. Indeed continuous characters
are computed at the finite stages and taking invariants
commutes with their filtered colimit, as in the proof of
Theorem~\ref{th:third-finite}. This identification is
functorial for pointed maps. Indeed the diagonal lifts
give compatible origins at every stage. A pointed map
induces the corresponding homomorphism of the third bands,
and the Poitou--Tate pairing used in~\eqref{eq:joint-defect}
is functorial for these homomorphisms.

\thm{[cf.~\eqref{th:intro-third-image}]\label{th:third-image}
\label{th:third-intersection}\leavevmode
\enmt{[(i)]
\item Let $p:\mathcal Y\to\X$ be smooth proper with $\X$
geometrically connected and with nonempty connected
geometric fibres satisfying~\eqref{eq:cover-fin}. Let
$A\subseteq\X(k)$ and $A'=\mathcal Y(k)\cap p^{-1}(A)$.
For each $u\in A$ put $F=\mathcal Y_u$ and let
$i:F\to\mathcal Y$ be the projection. Assume there is a
subset $V_u\subseteq F(k)$ with dense image in $J_2(F)$
such that for every $y\in V_u$ the restriction
\eq{\label{eq:third-image}
              C(\mathcal Y,i(y))\longrightarrow C(F,y)
}
is zero. Then~\eqref{eq:third-family} holds for $n=3$.
In particular the vanishing holds if the boundary
$\pi_4(\bar\X,\bar u)\to\pi_3(\bar F,\bar y)$ is surjective.
\item Let $p_i:\mathcal Y\to\X_i$, $1\le i\le r$, be as in
Theorem~\ref{th:third-family}, with the diagonal dense in
$J_3$ of every fibre at a rational object. Suppose that
$V\subseteq\mathcal Y(k)$ has dense image in $J_2(\mathcal Y)$
and that for every $y\in V$ we have
\eq{\label{eq:third-intersection}
 \bigcap_{i=1}^r\im\bigl(C(\X_i,p_i(y))
                 \xrightarrow{p_i^*} C(\mathcal Y,y)\bigr)=0 .
}
Then the diagonal is dense in $J_3(\mathcal Y)$.
}
}
\pf{
(i) The last assertion follows by exactness. By duality the
whole fibre of $\rho_F$ over $\delta_{2,F}(y)$ maps to
$\delta_{3,\mathcal Y}(i(y))$. Indeed the map on relative
components is dual to~\eqref{eq:third-image}, and passing
to orbits preserves the assertion. Since $\rho_F$ is open,
the union of these fibres is dense. Hence
\eqn{
           i_* J_3(F)\subseteq
                  \ol{\delta_{3,\mathcal Y}(i(V_u))}.
}
Here we write $i(V_u)$ for the image on rational objects.

Let $W$ be an open neighbourhood of a point of the right
hand side of~\eqref{eq:third-family} for $n=3$. By openness
in Theorem~\ref{th:third-family}, $p_*W$ contains
$\delta_{3,\X}(u)$ for some $u\in A$. Choose a lift in
$W$ and an identification over $u$ in $\mathcal J_\infty(\X)$
using Theorem~\ref{th:joint-truncation}. By
Theorem~\ref{th:proper-homotopy} the lift belongs to
$i_*J_3(F)$. Thus $W$ meets $\delta_{3,\mathcal Y}(A')$.
The other inclusion follows by continuity.

(ii) Put $D=\ol{\delta_{3,\mathcal Y}(\mathcal Y(k))}$. By
Theorem~\ref{th:third-family} with $A=\X_i(k)$, $D$ is
a union of fibres of each $p_{i*}$ on $J_3$.
Fix $y\in V$ and put $C=C(\mathcal Y,y)$,
$C_i=\im p_i^*\subseteq C$. Take the inverse image of $D$
in the relative components $C^\vee$ over $\delta_{2,\mathcal Y}(y)$.
It contains zero and is stable under addition of the
annihilator of each $C_i$. Indeed such an addition preserves
the image over $\delta_{2,\X_i}(p_i(y))$ even before taking
orbits by loops.

These annihilators sum to $C^\vee$. In fact
$C\to\bigoplus_i C/C_i$ is injective by~\eqref{eq:third-intersection},
so its dual is surjective by divisibility of $\Q/\Z$.
Thus $D$ contains the whole fibre over each $\delta_{2,\mathcal Y}(y)$.
Use the openness of $\rho_{\mathcal Y}$.
}

In Example~\ref{eg:higher-flag} every fibre
of $\rho_{\PP^1}$ has $|\mu(k)|$ elements by
Theorem~\ref{th:joint-line}, all with the same image in
$J_3(Y)$ since $\pi_3(\bar Y)=0$.

\subsection{Density at the third truncation}\label{sec:third-purity}

\subsubsection{Approximation by several pointed morphisms}

Let $\X$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ with
$\pi_1^{\et}(\bar\X)=1$. The identification of the third
homotopy groups at two geometric points by transport is
independent of the path. Put
\eqn{
 C_\X=\Hom_{\rm cont}\bigl(\pi_3(\bar\X),\Q/\Z(1)\bigr)^\Gamma,
 \qquad G_\X=\Hom(C_\X,\Q/\Z).
}
Thus $C_\X=C(\X,x)$ for every $x\in\X(k)$. These groups
are finite by Lemma~\ref{lem:third-weight}.

\lemm{\label{lem:third-translations}
There is a continuous action of $G_\X$ on $J_3(\X)$
whose orbits are the fibres of $\rho_\X$. At $x\in\X(k)$
it is induced by translation on the relative components
of Proposition~\ref{pr:joint-three-fibre}.
}
\pf{
Take a tower $(Q_i)$ for $P_3\X$. We may suppose
$\tau_{\le1}Q_i=*$ for all $i$. Indeed $P_1\X=*$ by
\eqref{eq:geometric-type} and conservativity. The resulting
compatible sections of $\tau_{\le1}Q_i$ give the tower
$Q_i\times^h_{\tau_{\le1}Q_i}*$ representing the same
pro-object, since finite limits of pro-objects are computed
levelwise. Its terms have the required first truncation.

Put $B_i=\tau_{\le2}Q_i$. The third band on $B_i$ comes
from a finite $k$-module $M_i$ since local systems of finite
abelian groups are classified by $1$-types. Thus $Q_i\to B_i$
is a torsor under the pullback of $B^3 M_i$.
On the summand of~\eqref{eq:joint-stage} for a fixed global
section, add to the local paths loops in $B^3M_i$, given
on components by $\bigoplus_v H^2(k_v,M_i)$. This commutes
with change of global section by a path, since the action
is defined on the whole torsor. Global loops in $B^3M_i$
act trivially on the quotient. We thus obtain an action of
\eqn{
 \operatorname{coker}\left(H^2(k,M_i)\longrightarrow
              \bigoplus_v H^2(k_v,M_i)\right)
                =H^0(k,M_i^D)^\vee
}
by Poitou--Tate. Translation is a homeomorphism by the path
charts of Section~\ref{sec:third-topology}, since we change
paths at only finitely many places. The actions are compatible
with passage to a lower stage. Indeed after choosing origins
on the Postnikov fibres a pointed map between them is induced
by the map of bands, as in Proposition~\ref{pr:joint-three-fibre}.

Now $\varinjlim_i H^0(k,M_i^D)=C_\X$ as in the proof of
Theorem~\ref{th:third-finite}. Take inverse limits and apply
Theorem~\ref{th:third-topology}. On relative components this
is the action of~\eqref{eq:joint-defect}. It is transitive
there, hence also on passing to the quotient by loops.
}

\thm{[cf.~Theorem~\ref{th:intro-third-sources}]\label{th:third-sources}
Let $\mathcal U\subseteq\X$ be a dense open. Let
$K_1,\ldots,K_t\subseteq C_\X$ be subgroups such that
\eqn{
          C_\X^+\cap\bigcap_i K_i=0
}
with $C_\X^+$ as in~\eqref{eq:third-real-characters}.
Suppose that for each $x\in\mathcal U(k)$
and each $i$ there is a pointed morphism over $k$
\eqn{
                 f:(\mathcal V,v)\longrightarrow(\X,x)
}
from a smooth separated geometrically integral Deligne--Mumford
stack of finite type such that
\eqn{
 \rho_{\mathcal V}^{-1}(\delta_{2,\mathcal V}(v))
       \subseteq\ol{\delta_{3,\mathcal V}(\mathcal V(k))},
 \qquad
 \ker\bigl(f^*:C_\X\longrightarrow C(\mathcal V,v)\bigr)
                                      \subseteq K_i.
}
Then
\eq{\label{eq:third-sources}
 \ol{\delta_{3,\X}(\mathcal U(k))}
              =\rho_\X^{-1}\bigl(\ol{\delta_{2,\X}(\mathcal U(k))}\bigr).
}
In particular if $\delta_{2,\X}$ has dense image, so does
$\delta_{3,\X}$.
}
\pf{
Write $D$ for the left hand side. By functoriality of
\eqref{eq:joint-defect}, with origins at the two diagonal
lifts, the image on relative components is the annihilator
of $\ker f^*$. Thus
\eqn{
           \delta_{3,\X}(x)+K_i^\perp\subseteq D .
}
Indeed any such translate is the image of a point of
$J_3(\mathcal V)$ over $\delta_{2,\mathcal V}(v)$. In
approximating this point we may require membership in
$f^{-1}\mathcal U$ at one place, an open condition satisfied
by $v$. The rational objects obtained then map to
$\mathcal U(k)$.

Since $K_i$ is independent of $x$, Lemma~\ref{lem:third-translations}
gives $D+K_i^\perp=D$. By Proposition~\ref{pr:third-real-norm},
$(C_\X^+)^\perp$ acts trivially. Together with the
$K_i^\perp$ it generates $G_\X$ by duality. Hence $D$ is
a union of fibres of $\rho_\X$.
Its image is the closure on the right by closedness and
continuity of $\rho_\X$ (Theorem~\ref{th:third-topology}).
For the last assertion use Lemma~\ref{lem:joint-open-parameters}.
}

\subsubsection{A criterion using $E_2$-cochains}

We drop the assumption of simple connectedness. Let $Z$
be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$. For $z\in Z(k)$
put
\eq{\label{eq:bar-three}
 D_\ell(Z,z)=
 \left(\operatorname{Prim}H^1 B^2 A_{\FF_\ell}(\bar Z,\bar z)
                       \otimes_{\FF_\ell}\mu_\ell\right)^\Gamma .
}
The action of $\Gamma$ is given by $z$. By
Theorem~\ref{th:bar-characters}, functorially for pointed
morphisms,
\eqn{
 D_\ell(Z,z)=C(Z,z)[\ell],\qquad
 C(Z,z)[\ell^b]=
 \left(\operatorname{Prim}H^1 B^2 A_{\Z/\ell^b}(\bar Z,\bar z)
                      \otimes_{\Z/\ell^b}\mu_{\ell^b}\right)^\Gamma .
}
By divisibility of $\Q/\Z$ we have
$D_\ell(Z,z)^\vee=C(Z,z)^\vee/\ell C(Z,z)^\vee$.

\thm{[cf.~Theorem~\ref{th:intro-bar-three}]\label{th:bar-three}
Let $\X$ be smooth, separated, geometrically integral and
Deligne--Mumford of finite type over $k$, and let
$\mathcal U\subseteq\X$ be a dense open. For each
$x\in\mathcal U(k)$ take a family of pointed morphisms
$f:(Z,z)\to(\X,x)$ over $k$ with $Z$ as above. Suppose that
\eqn{
 \rho_Z^{-1}(\delta_{2,Z}(z))
                   \subseteq\ol{\delta_{3,Z}(Z(k))}
}
for each of these morphisms and that for each prime $\ell$
\eq{\label{eq:bar-three-union}
 D_\ell(\X,x)^\vee
    =\ol{\bigcup_f\im\bigl(D_\ell(Z,z)^\vee\to D_\ell(\X,x)^\vee\bigr)}.
}
Here the dual has the topology of pointwise convergence,
so it suffices to cover the dual of each finite dimensional
subspace by restriction. Then
\eqn{
 \ol{\delta_{3,\X}(\mathcal U(k))}
       =\rho_\X^{-1}\bigl(\ol{\delta_{2,\X}(\mathcal U(k))}\bigr).
}
The same equality holds on every finite gerbe over a finite
\'etale cover, with the inverse image of $\mathcal U$.
In particular, if the diagonal is dense in $J_2(\X)$, it
is dense in $J_3$ and $J_\infty$ on all these stacks.

More generally, we may replace~\eqref{eq:bar-three-union}
by the following condition. Let $\mathcal W\to\X$ be a
geometrically connected finite \'etale cover and put
$\mathcal U'=\mathcal U\times_\X\mathcal W$. For each $\ell$
take any finite dimensional space $E$ of continuous characters
\eqn{
       \pi_3(\ol{\mathcal W},\bar w_*)\longrightarrow\mu_\ell
}
invariant under $\pi_1^{\et}(\mathcal W,\bar w_*)$, with its
usual action on $\mu_\ell$. We consider only $E$ annihilating
$[u,c_vu]$ at every $w\in\mathcal U'(k)$ as
in~\eqref{eq:third-real-characters}, using the action given
by $w$. Transport of these characters is independent of
the geometric path. At $w$ over $x$ we have
\eqn{
 E\subseteq D_\ell(\mathcal W,w)\simeq D_\ell(\X,x),\qquad
 V=E^\vee,\qquad L_f(w)=\im(D_\ell(Z,z)^\vee\to V).
}
Put $K=\ol{\delta_{2,\mathcal W}(\mathcal U'(k))}$. We require
a dense union of relatively open subsets $O$ of $K$, on
each of which there is a complete flag
\eqn{
                0=V_0\subset V_1\subset\cdots\subset V_r=V
}
such that for every $w\in\mathcal U'(k)$ with
$\delta_{2,\mathcal W}(w)\in O$ and each $1\le j\le r$ there
is an $f$ at its image with
\eq{\label{eq:bar-three-flag}
              L_f(w)\cap(V_j\setminus V_{j-1})\ne\varnothing .
}
If $\pi_1^{\et}(\bar\X)$ is finite, it suffices to use the
forms of the geometric universal cover and
$E=C_{\mathcal W}^+[\ell]$.
}
\pf{
A pointed finite \'etale cover induces isomorphisms on
$\pi_j$ for $j\ge2$, hence on $D_\ell$. Thus projecting
\eqref{eq:bar-three-union} to $V$ gives
\eqref{eq:bar-three-flag} for every flag.

Fix $x_0\in\mathcal U(k)$, a point $\eta$ of $J_3(\X)$
over $\delta_{2,\X}(x_0)$ and an identification at the
second truncation. By Theorem~\ref{th:third-topology} it
suffices to approximate $\eta$ at one finite $3$-type test
$a:\X\to Q$ at a time. Put
\eqn{
 T=\tau_{\le1}Q,\qquad s=a_{\le1}(x_0),\qquad
 R=Q\times^h_{T,s}* .
}
Take for $(\mathcal W,w_0)$ the component of
$\X\times^h_{T,s}*$ through the indicated lift of $x_0$.
It is finite \'etale over $\X$, and geometrically connected
since it has a rational object. We obtain a test
$b:\mathcal W\to R$ with $\bar R$ simply connected.
By~\eqref{eq:joint-bc} the chosen identification gives a
lift of $\eta$ over $\delta_{2,\mathcal W}(w_0)$. When
$\pi_1^{\et}(\bar\X)$ is finite we may instead use the
pointed cover corresponding to the image of the section
of $\pi_1^{\et}(\X)$ given by $x_0$. This subgroup is open
of index $|\pi_1^{\et}(\bar\X)|$ and meets the geometric
group trivially. The cover dominates the preceding pointed
cover and the same lifting argument applies.

The third band of $R$ comes from a finite $k$-module $M$.
Put $H=H^0(k,M^D)$ and let $C$ be its image under
\eqn{
 H\xrightarrow{b^*}
 \Hom_{\rm cont}(\pi_3(\ol{\mathcal W},\bar w_0),\Q/\Z(1)).
}
These characters are invariant under $\pi_1^{\et}(\mathcal W)$
since $\pi_1(\bar R)=1$. As in the finite stage calculation
in Lemma~\ref{lem:third-translations}, $H^\vee$ acts
continuously on $J_b(\mathcal W)$ by addition to the local
paths. Write $\delta_b$ for the diagonal at this test.
For every $w\in\mathcal U'(k)$ the image in $J_b(\mathcal W)$
of the fibre over $\delta_{2,\mathcal W}(w)$ is
\eqn{
                        \delta_b(w)+C^\vee .
}
Indeed on relative components the map on differences is
dual to $H\to C(\mathcal W,w)$ by
Proposition~\ref{pr:joint-three-fibre}. Its image is
$C^\vee$ by divisibility of $\Q/\Z$. Passing to absolute
components gives the formula.

Let $C^+\subseteq C$ consist of the characters annihilating
the real brackets above. Their values on these brackets
can be computed at $w_0$. In fact the subgroup
$b_*\pi_2(\ol{\mathcal W},\bar w)\subseteq\pi_2\bar R$
is independent of $w$ by geometric transport, and $b_*$
commutes with the action given by $w$. At each real place
apply the proof of Proposition~\ref{pr:third-real-norm} to
the pointed test $(R,b(w))$. The sphere
$b_*u+c_v b_*u$ changes the local identifying path at
$\tau_{\le2}R$ by a loop in the joint space at that stage.
Its translation pairs with $\chi\in H$ as
$\chi([b_*u,c_v b_*u])$. Thus these translations generate
$B=(C^+)^\perp\subseteq C^\vee$ and fix $\delta_b(w)$.

Consider the closure
\eqn{
 D=\ol{\{(\delta_{2,\mathcal W}(w),\delta_b(w)):
                      w\in\mathcal U'(k)\}}
             \subseteq K\times J_b(\mathcal W).
}
Write $d_w$ for the displayed pair. Translation on the
second factor by $B$ fixes $D$ pointwise, since
$J_b(\mathcal W)$ is Hausdorff by Lemma~\ref{lem:third-stage}.
Thus on the union of the translates of $D$ we have an action of
$G=C^\vee/B=(C^+)^\vee$. For each $f$ at the image of $w$
we have
\eqn{
               d_w+\im\bigl(C(Z,z)^\vee\to G\bigr)\subseteq D .
}
Indeed take the component of $Z\times_\X\mathcal W$ through
$(z,w)$ with the prescribed identification. The hypothesis
on the fibre at $z$ passes to this pointed cover by
\eqref{eq:third-saturated}. Its pointed character group
is unchanged. Apply functoriality on relative components
and require the approximating objects to map into
$\mathcal U'$ at one place, as in the proof of
Theorem~\ref{th:third-sources}.

For $\ell\mid |G|$ take $E=C^+[\ell]$. Then
$V=G_\ell/\ell G_\ell$ for the $\ell$-primary part $G_\ell$
of $G$. The image in $V$ of the $\ell$-primary part of
the preceding subgroup is $L_f(w)$ by duality. In the
universal cover case project the flag for
$(C_{\mathcal W}^+[\ell])^\vee$ to $V$ and omit repetitions.
At each jump every vector in the corresponding layer
projects outside the preceding subspace.

Intersect the dense open unions in the hypothesis for
these finitely many primes. Let $y$ belong to the resulting
dense open subset of $K$. Fix $\ell$, an $O$ containing $y$
and its flag. For each $d\in D$ above $y$ and each $j$
there exists $g\in G_\ell$ with
\eqn{
       \bar g\in V_j\setminus V_{j-1},\qquad
                              d+\langle g\rangle\subseteq D .
}
Indeed this is a closed condition on $d$, being a finite
union of closed conditions. It holds for the $d_w$ above $O$.

Take $h\in G_\ell$ and write $d+h=d_i+\ell^i h_i$,
starting with $d_0=d$, $h_0=h$. For $j=r,\ldots,1$, given
$\bar h_i\in V_j$, choose
$g$ as above at $d_i$ and an integer $a$ such that
$\bar h_i-a\bar g\in V_{j-1}$. Replace
\eqn{
             (d_i,h_i)\quad\text{by}\quad
             (d_i+\ell^i a g,h_i-a g).
}
The first component remains in $D$ above $y$, and the sum
$d_i+\ell^i h_i$ is unchanged. After these $r$ steps
$h_i$ is divisible by $\ell$, giving $d_{i+1}$ and $h_{i+1}$.
Since $G_\ell$ is finite, $d+h\in D$. Applying this to each
prime gives $d+G\subseteq D$.

For $y$ in this dense open and in
$\delta_{2,\mathcal W}(\mathcal U'(k))$ the whole fibre
of $\rho_{\mathcal W}$ therefore maps into $D$ under
$(\rho_{\mathcal W},b_*)$. By openness of $\rho_{\mathcal W}$
and closedness of $D$ the same holds over $K$. In particular
the lift of $\eta$ maps into $D$. Projecting to $J_a(\X)$
proves the desired approximation. Now use openness of
$\rho_\X$ once more to pass from the rational second
diagonals to their closure. The reverse inclusion follows
by continuity.

For finite gerbes over finite \'etale covers apply
Theorem~\ref{th:third-descent} to $\mathcal U(k)$ at both
truncations. The density assertion follows from
Lemma~\ref{lem:joint-open-parameters} and
Theorem~\ref{th:joint-truncation}. For
Theorem~\ref{th:intro-bar-three} apply
Theorem~\ref{th:third-retract} to $Z$ itself and dualize
the indicated injection.
}

\rk{
Already in dimension two the two lines spanned by $e_1$ and
$e_2+a e_1$, with $a$ varying with the point, satisfy
\eqref{eq:bar-three-flag} for $V_1=\FF_\ell e_1$ without
covering the plane. Pointwise generation alone does not
suffice for the argument with translations. Indeed in
$\FF_\ell^2\setminus\{0\}$ the lines through any one point
and avoiding zero have directions spanning $\FF_\ell^2$.
}

\cor{[cf.~Theorem~\ref{th:intro-bar-three}]\label{cor:third-moving}
Keep $\X$ and $\mathcal U$ as in Theorem~\ref{th:bar-three}.
Take a collection of smooth proper morphisms
$p_i:B_i\to\X$ as in Theorem~\ref{th:third-family}.
On a nonempty open $B_i^\circ\subseteq B_i$ suppose given
\eqn{
 \xymatrix{
 Z_i\ar[d]_{q_i}\ar[r]^{h_i}&\X\\
 B_i^\circ\ar@/^1pc/[u]^{s_i}\ar[ur]_{p_i}
 }
 \qquad q_i s_i=\id,\qquad h_i s_i\simeq p_i|_{B_i^\circ},
}
where $q_i$ is a geometric fibration with nonempty connected
geometric fibres. Put $F_b=(Z_i)_b$. Suppose for each $i$
and $x\in\mathcal U(k)$ with $J_2((B_i)_x)\ne\varnothing$
and $(B_i^\circ)_x\ne\varnothing$ there is a
$b\in(B_i^\circ)_x(k)$ such that
\eqn{
 \rho_{F_b}^{-1}(\delta_{2,F_b}(s_i(b)))
                    \subseteq\ol{\delta_{3,F_b}(F_b(k))}.
}
For each prime $\ell$ let $A_\ell\subseteq\mathcal U(k)$
have dense image in $\delta_{2,\X}(\mathcal U(k))$. If
for every $x\in A_\ell$
\eq{\label{eq:third-moving}
 \bigcap_{i,b}\ker\bigl(D_\ell(\X,x)\xrightarrow{h_i^*}
                        D_\ell(F_b,s_i(b))\bigr)=0,
}
where $b$ ranges over all of $(B_i^\circ)_x(k)$, the
conclusions of Theorem~\ref{th:bar-three} hold.
}
\pf{
Fix $\mathcal W,\ell,E$ as in that theorem. By
Theorem~\ref{th:third-descent} for $n=2$ the rational lifts
of $A_\ell$ have dense second diagonal in $K$. Let $w_0$
be such a lift of $x_0$. By duality choose a basis of $V$ from
the union of the images at $w_0$. Consider one of its elements
coming from $b_0$ over $x_0$ for the index $i$.
By Theorem~\ref{th:third-family}, $p_{i*}J_2(B_i)$ is a
neighbourhood of $\delta_{2,\X}(x_0)$. We may require at
one place that the underlying local object lie in the open
$p_i(B_i^\circ)$. If $\delta_{2,\X}(x)$ belongs to this
neighbourhood, $J_2((B_i)_x)$ is nonempty by
Theorem~\ref{th:proper-two}, and $(B_i^\circ)_x$ is nonempty.
Thus for $x\in\mathcal U(k)$ we may choose
$b\in(B_i^\circ)_x(k)$ satisfying the hypothesis at $s_i(b)$.

We check that the chosen basis element is still in the
image for $b$ at any $w$ above $x$. On geometric homotopy
groups the image of $\pi_3(\bar F_b)$ in $\pi_3(\bar\X)$ is
\eqn{
 h_{i*}\ker\bigl(\pi_3(\bar Z_i,s_i(\bar b))\to
                       \pi_3(\ol{B_i^\circ},\bar b)\bigr)
}
by Theorem~\ref{th:proper-homotopy}. The stack
$B_i^\circ\times_\X\mathcal W$ is geometrically connected.
Indeed $B_i\times_\X\mathcal W$ is geometrically integral
by smoothness and connectedness of the geometric fibres over
$\mathcal W$, and the indicated open is nonempty.
A geometric path from
$(b_0,w_0)$ to $(b,w)$ transports the displayed kernel by
$s_i$ and its image by $h_i s_i\simeq p_i$. The characters
in $E$ are fixed by the geometric fundamental group of
$\mathcal W$. Hence the annihilator in $E$ is unchanged,
since vanishing on this image is tested geometrically.
This also explains why we may use every $b_0$ in
\eqref{eq:third-moving}.

Pull the finitely many neighbourhoods back to $J_2(\mathcal W)$
and intersect them. The flag of the chosen basis now satisfies
\eqref{eq:bar-three-flag}.
}

For example take $Z_i=\PP^1\times B_i^\circ$ with the zero
section and $h_i$ a family of rational curves through the
prescribed point. The condition on $F_b$ holds by
Theorem~\ref{th:third-weighted}. If the parameter fibres
$(B_i)_x$ are smooth projective geometrically rationally
connected varieties, it suffices to assume the classical
conjecture for these fibres. Indeed an object of $J_2((B_i)_x)$
gives a Brauer--Manin point by Theorem~\ref{th:joint-obstruction}.
At one finite place we may move its component into the given
nonempty open by the local charts and the openness of
the Brauer--Manin set. Approximation gives the required $b$.

\subsubsection{Third cohomology and transport at infinity}

Let $Z$ be a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$ with
$P_2\bar Z=*$ and $z_0\in Z(k)$. Put
\eqn{
             C(Z)=H^3(\bar Z,\Q/\Z(1))^\Gamma .
}
By the calculation with the third Postnikov fibration
in Lemma~\ref{lem:third-weight}, this is the group of
Galois invariant continuous characters of $\pi_3\bar Z$
with values in $\Q/\Z(1)$. In particular it is finite.
For any $m$ divisible by its exponent,
\eqn{
             C(Z)=H^3(\bar Z,\mu_m)^\Gamma
}
since $H^2(\bar Z,\Q/\Z(1))=0$. Let $M$ be the Cartier
dual of the constant group $C(Z)$. Evaluation gives a
quotient $\pi_3\bar Z\to M$, by duality. There is a unique
class
\eq{\label{eq:third-evaluation}
 \alpha_Z\in H^3(Z,M),\qquad z_0^*\alpha_Z=0,
}
inducing this quotient. Indeed in Hochschild--Serre rows
one and two vanish and row zero survives by $z_0$.
We fix a representative and a trivialization at $z_0$.

\lemm{\label{lem:third-evaluation}
The test $\alpha_Z:Z\to B^3M$ induces a homeomorphism
$J_3(Z)\simeq J_{\alpha_Z}(Z)$ over $Z(\Ak)$. For an adelic
object $z$ put
\eqn{
 J_3(Z;z)=\pi_0\operatorname{fib}_z
                  \bigl(\mathcal J_3(Z)\to\mathbf Z(\Ak)\bigr).
}
It is a torsor under $C(Z)^\vee$. For a morphism $h:Z'\to Z$
between such stacks, the image of $J_3(Z';z')$ in
$J_3(Z;h(z'))$ is a coset of the annihilator of
$\ker(C(Z)\to C(Z'))$. If $Z$ is a variety,
$\rho_Z:J_3(Z)\to Z(\Ak)$ is a finite covering.
}
\pf{
By Theorem~\ref{th:continuous-type} we have $P_2Z=*$,
so $\mathcal J_2(Z)=\mathbf Z(\Ak)$. On the homotopy
fibres the map of Proposition~\ref{pr:joint-three-fibre}
at the test $\alpha_Z$ is given on differences by the
dual of the isomorphism $H^0(k,M^D)\to C(Z)$. This proves
the assertions on relative components, since the map on
differences is independent of the origins. The bijection
is equivariant for $\Aut(z)$. Taking orbits gives bijectivity
on components. Apply Theorem~\ref{th:third-topology} and
Lemma~\ref{lem:third-stage} over compact adelic subsets for
the homeomorphism, as each ad\`ele has a compact neighbourhood.
For a variety the automorphism groups are trivial. The last
argument of Theorem~\ref{th:third-finite} applies everywhere
since the cardinality is constant.
}

For a right action of a linear group $G$ on $Z$ consider
the equality
\eq{\label{eq:third-orbit}
 \ol{\delta_{3,Z}(Z(k))\,R_3^{\Spec k}(G)}=J_3(Z).
}
Here we use Definition~\ref{def:vertical-three} and the
product formula in the proof of Theorem~\ref{th:vertical-torsors}.
Absorbing $G(k)$ into $Z(k)$, we may use just the paths
in $G(k_v)$ starting at $1$ for $v\mid\infty$, keeping the
identity at the finite places. On a representative take
transport on the orbit of the given local object, before
dividing by automorphisms. This is the action of the
corresponding element of $R_3^{\Spec k}(G)$ by functoriality
of transport in Definition~\ref{def:vertical-three}.

To compare paths at a finite place, let $\alpha$ be a class
of degree three with finite coefficients $M$, together with
a nullhomotopy off a smooth divisor $D$. They give a class
with supports, hence by purity
a class $\beta$ of degree one on $D$ with coefficients
$M(-1)$. Spread out the pair, the classes and the homotopy,
with the order of $M$ invertible. At a good place $v$ let
$z$ be an integral point meeting $D$ to order one. The
difference of the given path at $z_v$ and the integral path
has image $\pm\beta(\bar z)$ under
\eq{\label{eq:third-trait}
          H^2(k_v,M)\xra{\sim}H^1(\kappa_v,M(-1)).
}
The sign depends only on the order of subtraction.
Indeed the integral path class is unique since the integral
cohomology vanishes in degrees two and three. Work on
an \'etale chart through the residue object as in
Lemma~\ref{lem:res-lift} and lift the trait to it. In a henselian
neighbourhood of $\bar z$ lift the degree one class and
cup with the Kummer class of a local equation of $D$.
Its boundary is the given class with supports by the
normalization of purity for a divisor
\cite[Expos\'e~XVI, Th\'eor\`eme~3.7]{sga4iii}.
The equation has valuation one on the trait, giving the
assertion by the residue formula as in
Lemma~\ref{lem:third-coordinates} below.

\subsection{Smooth morphisms trivial over a dense open}

Let $B$ be a smooth geometrically integral variety over $k$,
$W,Y$ smooth separated geometrically integral Deligne--Mumford
stacks of finite type over $k$ and $f:W\to B$ a smooth
surjection with geometrically integral fibres. For a dense
open $U\subseteq B$ write $B^\circ$ for the complement of a
closed subset of $B\setminus U$ of codimension at least two
in $B$ such that $D=B^\circ\setminus U$ is a smooth divisor,
possibly empty. Take reduced structures and put $E=W\times_B D$.
Suppose that
\eq{\label{eq:third-product}
 W_U\simeq Y\times U\quad\text{over }U,\qquad
 P_2\bar Y=P_2\bar B=*,\qquad Y(k),U(k)\ne\varnothing .
}
We fix $y_0\in Y(k)$ and $t_0\in U(k)$. Put
$i_t:Y\to W$, $y\mapsto(y,t)$ for $t\in U(k)$.
We allow $W$ to be nonproper over $B$.

\thm{\label{th:third-product}
Suppose~\eqref{eq:third-product} holds. Let $G,H$ be linear
$k$-groups acting on $B,Y$, respectively. Suppose $G\times H$
acts on $W$, $f$ is $G$-equivariant and $H$ acts over $B$
by the given action on $Y$ over $U$. If~\eqref{eq:third-orbit}
holds for $(B,G)$ and $(Y,H)$, it holds for $(W,G\times H)$.
In particular we may take both groups trivial.
}

We first compute the residues in degree one on the geometric
fibres over $D$.

\lemm{\label{lem:third-residues}
We have $P_2\bar W=*$ and $f^*:C(B)\to C(W)$ is injective.
Put
\eqn{
 C_1=\ker\bigl(i_t^*:C(W)\to C(Y)\bigr),\qquad
 C_2=f^*C(B)\subseteq C_1 .
}
These groups are independent of $t$. For $m$ sufficiently
divisible there are finitely many $d_j\in D(\kb)$ and an
injection
\eq{\label{eq:third-residues}
              C_1/C_2\hra\bigoplus_j H^1(W_{d_j},\Z/m).
}
For $\chi\in C_1$ let $\alpha_\chi\in H^3(W,\mu_m)$ be its
normalized class at $(y_0,t_0)$. On $W_U$ we have
\eq{\label{eq:third-horizontal}
           \alpha_\chi|_{W_U}\simeq f^*\gamma_\chi,\qquad
           \gamma_\chi=\alpha_\chi|_{\{y_0\}\times U}.
}
Locally for the \'etale topology choose a section $\sigma$
of $f$ near $d_j$. The $j$th map in~\eqref{eq:third-residues}
is restriction to $W_{d_j}$ of the purity class of
$\alpha_\chi-f^*\sigma^*\alpha_\chi$ with the trivialization
off $E$ given by~\eqref{eq:third-horizontal} and $\sigma$.
}
\pf{
Work first over $\kb$. Any finite \'etale cover of $W$
comes over $U$ from $U$ by simple connectedness of $Y$
and the product formula. This cover of $U$ extends across
$D$, as may be checked on \'etale neighbourhoods admitting
a section of $f$. Indeed pull back the original cover by
the section and use full faithfulness of restriction on
finite \'etale covers of normal stacks, checked on an atlas.
Across $B\setminus B^\circ$ use purity of the branch locus.
Thus the cover is trivial by simple connectedness of $B$.

For $g:V\to L$ over $\kb$ write
\eqn{
 K(g,A)=\operatorname{Cone}\bigl(R\Gamma(L,A)
                                   \to R\Gamma(V,A)\bigr).
}
Suppress bars in this calculation. Let $A=B\setminus B^\circ$
and write $f^\circ$ for the restriction over $B^\circ$.
The map
\eqn{
 H^i K(f,\mu_m)\longrightarrow H^i K(f^\circ,\mu_m)
}
is bijective for $i\le2$ and injective for $i=3$. Indeed the
two complexes with supports for $A$ and $f^{-1}A$ vanish
in degrees below four by purity. In degree four pullback
is injective. After omitting strata of codimension at least
three this is pullback on $H^0$ of the codimension two
strata with coefficients $\Z/m(-1)$, by smooth base change
for purity. Now use surjectivity of $f$. Thus the cone
of the pullback with supports vanishes through degree three.
Purity on stacks here and below follows on an \'etale atlas
by descent, as in Lemma~\ref{lem:stack-res}.

Localization over $B^\circ$ and purity give a triangle
\eqn{
 K(f_D,\Z/m)[-2]\longrightarrow K(f^\circ,\mu_m)
      \longrightarrow K(f_U,\mu_m)\longrightarrow K(f_D,\Z/m)[-1].
}
Here we use compatibility of purity with smooth pullback
as in~\eqref{eq:boundary-supports}. Since $(f_D)_*\Z/m=\Z/m$
by smoothness and geometric connectedness, the first term
has no cohomology below degree three, and in degree three
we have $H^0(D,R^1(f_D)_*\Z/m)$. For the third term the
product formula and the section $y_0$ give
\eqn{
 H^a K(f_U,\mu_m)=0\ (a\le2),\qquad
 H^3 K(f_U,\mu_m)=H^3(Y,\mu_m).
}
Indeed the first two positive rows of Leray vanish and
the third is constant by smooth base change. In particular
$H^2(W,\mu_m)=0$ for every $m$, proving the assertion on
the second type. We have an injection on third cohomology
from $B$ to $W$ and an exact sequence
\eq{\label{eq:third-relative-gysin}
 0\to H^0(D,R^1(f_D)_*\Z/m)\to H^3 K(f^\circ,\mu_m)
                          \to H^3(Y,\mu_m).
}
The map from $H^3(W,\mu_m)$ to the last term is restriction
at any $t$. Taking Galois invariants in the resulting
sequence, with $m$ divisible by the exponents of the three
character groups, embeds $C_1/C_2$ into the first term
after zero in~\eqref{eq:third-relative-gysin}. Indeed the
preimage in $H^3(B,\mu_m)$ of an invariant class in its
image is invariant by injectivity.

To identify the map, apply the same Leray argument over
$k$ to the projection $Y\times U\to U$. This gives
\eqref{eq:third-horizontal}, since the geometric restriction
vanishes. In an \'etale neighbourhood admitting a section
$\sigma$ the representative in the cone is obtained by
subtracting the pullback of the restriction along $\sigma$,
\eqn{
                 \alpha_\chi-f^*\sigma^*\alpha_\chi .
}
On $W_U$ take the given homotopy minus its pullback by
$\sigma f$. By purity the resulting class with supports
gives a degree one class on $E$, modulo classes from $D$. Indeed the
section splits the pullback maps in the localization
triangles, so passage to their cones gives precisely this
description. Restriction to a geometric fibre kills the
ambiguity from the base.

It remains to show that finitely many restrictions suffice.
For geometric generic points $\bar\eta$ of the components
of $D$ we have an injection
\eqn{
 H^0(D,R^1(f_D)_*\Z/m)\longrightarrow
                  \prod_{\bar\eta}H^1(W_{\bar\eta},\Z/m).
}
Indeed, \'etale locally on $D$ represent a section in the
kernel by a torsor and subtract the pullback of its restriction
along a local section. The resulting torsor is trivial on
the generic fibre by Hochschild--Serre.
It is then trivial by normality, since a rational section
of a finite \'etale cover extends on a normal atlas and the
extensions agree.

A nonzero restriction to a geometric generic fibre remains
nonzero at some $\kb$-point. Indeed spread out a connected
component of
the cover of degree greater than one over that fibre,
after a finite extension of the function field, and use
geometric integrality after shrinking.
Apply this to the finitely many nonzero elements of
$C_1/C_2$.
}

\pf{[Proof of Theorem~\ref{th:third-product}]
The map $f_*:J_3(W)\to J_3(B)$ is open. Indeed the map on
adeles is open by smoothness and integral surjectivity at
almost all places. For the latter spread out $f$ with
smooth geometrically integral nonempty fibres and apply
Lemmas~\ref{lem:uniform-objects} and~\ref{lem:res-lift}.
By Theorem~\ref{th:third-topology} and
Lemma~\ref{lem:third-evaluation} we have a commutative diagram
\eqn{
 \xymatrix{
 J_3(W)\ar[r]^{f_*}\ar[d]_{\rho_W}& J_3(B)\ar[d]^{\rho_B}\\
 J_2(W)\ar[r]^{f_*}&J_2(B)
 }
}
in which $\rho_W$ is open and $\rho_B$ is a covering. The
assertion follows by restricting to an open sheet of the latter.

Choose $m$ as in Lemma~\ref{lem:third-residues}. Take the
tests $\alpha_W,\alpha_B$ normalized at $(y_0,t_0)$ and $t_0$.
The pullback of the latter is the pushout of the former by
the dual of $f^*:C(B)\hra C(W)$, by uniqueness in
\eqref{eq:third-evaluation}. Fix this identification and
the homotopies~\eqref{eq:third-horizontal}. Put
\eqn{
              L_j=\im\bigl(C_1\to H^1(W_{d_j},\Z/m)\bigr).
}
Evaluation gives a geometrically connected $L_j^\vee$-cover
of this fibre, since the image of the geometric fundamental
group has trivial annihilator. Choose a finite Galois extension
of $k$ defining the $d_j$, the pointed \'etale neighbourhoods
with their sections, the covers with their actions and the
identifications of the restricted purity classes with the
corresponding pushouts of the covers.

Take a nonempty open in $J_3(W)$. Choose in its inverse
image at $\alpha_W$ a basic open with prescribed conditions
at a finite set $S$ containing the infinite places, with
integral conditions elsewhere. Increase $S$ for all the
above data. For each $j$ take a different sufficiently
large finite place $v_j\notin S$ split in the chosen field,
and fix a place above it. At $v_j$ impose the additional
condition on the image in $B$ that it reduce to $d_j$
and meet $D$ to order one. This is possible by smoothness,
the existence of integral lifts and uniqueness of the
integral path class at $\alpha_W$.

Apply~\eqref{eq:third-orbit} for $(B,G)$ to the open image
of these conditions. We obtain a point of $J_3(W)$ whose
image is a translate of $\delta_{3,B}(t)$ along paths from
the identity in $G$ at infinity, with $t\in U(k)$. For the
last condition we may impose $U$ at one further finite place.
Keep all the choices of integral lifts at the $v_j$ over
this same $t$, with their integral paths. By the comparison of the two tests they all give the same
image in $J_3(B)$.

Translate back by the same paths on $W$, keeping the global
section and the finite paths of each representative. Thus
we have points $\zeta\in J_3(W)$ over $\delta_{3,B}(t)$,
each in the translate of the original open by the same
element of $R_3^{\Spec k}(G)$.

Fix the adelic object of this representative. It is
$i_t(a)$ with $a\in\mathbf Y(\Ak)$ since $t$ is integral
in $U$ almost everywhere. Write $\tilde\zeta$ for the
corresponding element of $J_3(W;i_t(a))$ and take
$\eta\in J_3(Y;a)$. By Lemma~\ref{lem:third-evaluation}
\eqn{
 d_t(\tilde\zeta)=(\tilde\zeta-i_{t,*}\eta)|_{C_1}
                                    \in(C_1/C_2)^\vee
}
is independent of $\eta$ and vanishes precisely when
$\tilde\zeta\in i_{t,*}J_3(Y;a)$. The restriction to $C_2$
is zero since $f i_t$ is constant at $t$ and $B$ is a variety.
We make this calculation before taking the orbits under
$\Aut(a)$. In fact $\Aut(i_t(a))=\Aut(a)$ and the test
at any $\chi\in C_1$ is constant on this fibre
by~\eqref{eq:third-horizontal}.

We compute the change of $d_t(\tilde\zeta)(\chi)$, $\chi\in C_1$,
on changing the lift at $v_j$. By~\eqref{eq:third-horizontal}
the path at $\alpha_\chi$ for $i_{t,*}\eta$ is given by
comparison with the constant $\gamma_\chi(t)$, independently
of the lift of $a$ to $J_3(Y)$. We can use the same global
identification throughout, since $t$ and the global section
are fixed. At $v_j$ lift $t$ to the chosen \'etale neighbourhood
by Hensel's lemma. Subtract $f^*\sigma^*\alpha_\chi$ from
$\alpha_\chi$. Its contribution to the difference cancels
since $\sigma(t)$ is fixed. Now~\eqref{eq:third-trait}
and Lemma~\ref{lem:third-residues} give for the change
\eqn{
 \pm\bigl(\chi_j(\operatorname{Frob}_{z'})
                  -\chi_j(\operatorname{Frob}_z)\bigr)\in\Q/\Z,
}
where $\chi_j\in L_j$ is the image of $\chi$, $z,z'$ are the
two residue points on the reduction of $W_{d_j}$, and we
use $\Z/m\hra\Q/\Z$, $1\mapsto 1/m$. Indeed the map from
the local path differences to the group of global differences
is dual to restriction on characters by Poitou--Tate
\cite[I, Theorem~4.10(b)]{milneadt}.

All the elements of $L_j^\vee$ occur as Frobenius values.
Twist the cover over the residue field by the required
element. To apply Lemma~\ref{lem:uniform-objects} to all
the twists, embed $L_j^\vee$ into $\GL_N$ and twist the
cover by $\GL_N\to\GL_N/L_j^\vee$ over the chosen field of
definition. This gives a smooth family with geometrically
integral fibres. Over the residue field every twist occurs
by Hilbert 90. Lift the resulting residue objects at the
fixed $t$ by Lemma~\ref{lem:res-lift}. Dualizing
\eqref{eq:third-residues}, we can therefore choose the
lifts simultaneously so that $d_t(\tilde\zeta)=0$.

Now $i_{t,*}^{-1}$ of the translated open is nonempty.
Apply~\eqref{eq:third-orbit} to $(Y,H)$ and use
$H$-equivariance of $i_t$. Translating back by the paths
in $G$ proves the assertion.
}

\subsubsection{The one-point argument at the third truncation}

\thm{[cf.~Theorem~\ref{th:intro-one-point-three}]\label{th:one-point-three}
Keep the notation of~\eqref{eq:one-point-data} and suppose
$M^0=V_U$. Let $Y$ be quasi-projective and
satisfy~\eqref{eq:cover-fin}, for example smooth projective
and geometrically rationally connected. Assume that
$\mathrm{CT}(M_y/k)$ holds for $y$ in the $k$-points of a
dense open of $U$. Then
\eqn{
 \ol{\delta_{3,Y}(Y(k))}=J_3(Y)
 \quad\Longrightarrow\quad
 \ol{\delta_{3,U}(U(k))}=J_3(U).
}
The assertion holds also for $J_\infty$ and the conclusion
passes to finite gerbes over finite \'etale covers of $U$.
}

\pf{
We use the curves of Theorem~\ref{th:one-point}, as in
\cite[Lemmas~3.1 and~3.4]{zha26dp}. To treat the additional
obstruction in codimension two on $L$, we vary the reductions
of the parameter of the curve without changing the Brauer
evaluations on $M_y$.

Take $\xi\in\mathcal J_3(U)$. We may suppose that $\bar Y$
is simply connected. Indeed the image of $\xi$ gives a point
of $Y(\Ak)^{\EB}$. By Theorems~\ref{th:universal} and
\ref{th:joint-torsors}, applied also to the restriction of
the torsor to $U$, and Theorem~\ref{th:joint-truncation},
$\xi$ lifts on a twist of the geometric universal cover.
Density on the twist follows from~\eqref{eq:third-saturated}.

The data pull back to the twist. In fact the two pullbacks
of the cover to $V$ by $p$ and $je$ are isomorphic on $V_U$
by $F$ and homotopy invariance for finite \'etale covers of
$\PP^1\times V_U$. The isomorphism extends over $V$ by
normality. This lifts $e$ compatibly with the lift of $F$
given by its value at zero. The rational fibres of the new
family are the original $M_y$ at their images. Now $\bar U$
is simply connected by Corollary~\ref{cor:one-point-retraction}.

It suffices to use tests $a:U\to Q$ with
\eqn{
    \tau_{\le1}Q=*,\qquad B=\tau_{\le2}Q,\qquad
    Q\to B\ \text{a torsor under }B^3P,\qquad P^D\ \text{constant},
}
where $P$ is a finite $k$-module and $P^D$ its Cartier dual.
Indeed use Theorem~\ref{th:third-finite} with $d=1$.
We may make the stages geometrically simply connected as
in Lemma~\ref{lem:third-translations}. In the proof of
\eqref{eq:third-recovery} the stable band $I$ then comes
from $k$. Push out once more by the quotient dual to
$H^0(k,I^D)\hra I^D$, where the source is constant.
This does not change the group of invariant characters.
Thus the same proof gives~\eqref{eq:third-one-tower} for
these tests. We take all refinements $B_h$ of the second
stage from the same tower with $\tau_{\le1}Q_h=*$, using
$B_h\times^h_B Q$ after the pushout.

Write $s\in Q(k)$ for the value of $\xi$ and prescribe
a basic neighbourhood of its lift in $U_s(\Ak)$.
As in~\eqref{eq:joint-criterion}, the quotient in
\eqref{eq:joint-stage} is open and the rational lifts are
stable under global loops. Hence it suffices to find a
$k$-point of $U_s$ in this neighbourhood.

Put $L^\circ=L_U\cup V$ and $Z=L\setminus L^\circ$.
On $L^\circ$ glue $p^*a$ on $L_U$ to $e^*a$ on $V$ by
the path on $V_U$ given by $F|_{\A^1\times V_U}$ as in
Theorem~\ref{th:one-point}. Denote the resulting test by
$\tilde a$. Since $V$ meets each geometric fibre of $p$,
$Z$ has codimension at least two. The projection of
$\tilde a$ to $B$ extends to $L$ by purity. The obstruction
to lifting this extension to $Q$ with its given lift on
$L^\circ$ is
\eq{\label{eq:one-point-support}
 \omega\in H^4_Z(L,P)\hra
          \bigoplus_i H^0(Z_i^\circ,P(-2)),
}
where the $Z_i^\circ$ are disjoint smooth dense opens of the
geometric components of codimension two of $Z$. Indeed this
is the relative Postnikov class as in the proof of
Theorem~\ref{th:boundary-descent}. Remove a closed subset
of $Z$ of codimension at least three in $L$, then apply
purity and take geometric restrictions in degree zero.
In particular there are no further conditions on the
discarded strata.

Let $A\subseteq P^D$ consist of the characters killing
$\omega$, put $P_0=A^D$ and $N=\ker(P\to P_0)$.
Here and below the dual of a finite group scheme is the
Cartier dual. The image of $\omega$ with coefficients in
$P_0$ is zero by~\eqref{eq:one-point-support}. Thus on
pushing out $Q$ to $Q_0$ by $P\to P_0$ we obtain
\eqn{
 \tilde a_0:L\to Q_0,\qquad b_0=\sigma^*\tilde a_0:Y\to Q_0,
 \qquad b_0|_U\simeq a_0,
}
where $a_0,s_0$ are the images of $a,s$.
The morphism $Q\to Q_0$ is a $B^3N$-torsor.

We describe the residue of~\eqref{eq:one-point-support}.
Each $Z_i^\circ$ dominates a divisor of $\bar Y$ in $\bar D$
since it has positive codimension in the fibres of $p$.
Choose finitely many $d_j\in D(\kb)$ in the smooth locus
of the divisorial part, outside the other components, such
that each $Z_i^\circ$ meets some $L_{d_j}$ transversely
in $L_{D_{\rm sm}}$. Indeed shrink the $Z_i^\circ$ to the
smooth loci over the corresponding smooth boundary divisors
by generic smoothness, then take points in their images.
We use a finite Galois extension over which these choices
are defined. Near $d_j$ take an \'etale local section
$\tau$ of $V\to Y$. Shrink this neighbourhood so that $D$
is smooth there. In the following local calculation we write
$Y,L,V,D$ for their restrictions to this \'etale neighbourhood.
Compare $\tilde a$ with
$p^*\tau^*\tilde a$, using the given identification over
$U$. On the second stages the identification extends over
$L$. Indeed the obstruction to extending the path belongs to
\eqn{
 H^2_{L_D}(L,\pi_2 B)=H^0(L_D,(\pi_2 B)(-1))
}
and vanishes on $\tau$. Restriction by $\tau$ on the right
is injective by geometric connectedness of the fibres.
With this identification the difference on $V$ with its
trivialization over $V_U$ gives a class in
\eqn{
        H^3_{V_D}(V,P)=H^1(V_D,P(-1)).
}
Write $\beta_j\in H^1(V_{d_j},P(-1))$ for its restriction.
The residues at the transverse intersections with the
$Z_i^\circ$ are the corresponding components of $\omega$,
up to sign. Indeed in the localization sequence for
$Z\subseteq L_D\subseteq L$ the boundary of this difference
is the obstruction to extending the lift, since the
reference lift $p^*\tau^*\tilde a$ already extends.
The boundary is the divisor residue on the smooth part
by purity, compatibly with transverse restriction. Moreover
the image of $\beta_j$ with coefficients in $P_0(-1)$
extends over $L_{d_j}$, by using $\tilde a_0$ on $L$ in the
same comparison.

Fix $n$ divisible by the exponent of $P$ and killing
$\Br M_y/\Br_0M_y$ as in Theorem~\ref{th:one-point}.
For $\chi\in P^D$ write $\chi\beta_j$ for the induced
$\Z/n$-character, using $\mu_n(-1)=\Z/n$. Put
\eqn{
 A_j=\{\chi\in P^D:\chi\beta_j
           \text{ comes from } H^1(L_{d_j},\Z/n)\}.
}
The residue computation gives $\bigcap_j A_j=A$.

Let $v$ be a sufficiently large place split in a fixed
sufficiently large finite Galois extension of $k$. Fix a
place above $v$ and denote the reduction of $d_j$ by $b$.
For $z\in V_b(\F_v)$ impose
\eq{\label{eq:one-point-match}
       z^*\gamma=\sigma(b)^*\gamma
       \quad\text{for every }\gamma\in H^1(L_b,\Z/n).
}
Starting at any such $z$, the possible changes of
$\beta_j(\operatorname{Frob}_z)$ on replacing $z$ by $z'$
still satisfying~\eqref{eq:one-point-match} give exactly
\eqn{
 A_j^\perp\ \subseteq\
 \Hom(P^D,\Q/\Z)=P(-1),
}
where $\Z/n\hra\Q/\Z$ by $1\mapsto 1/n$.
Indeed on $V_{d_j}$ take the subgroup of $H^1(-,\Z/n)$
generated by the $\chi\beta_j$ and the restrictions from
$L_{d_j}$. The corresponding cover with group dual to this
finite subgroup is connected by duality. Spread it out
with its action and a point above a chosen geometric base
point, extending the field of definition if needed. Its
reductions remain geometrically connected. The geometric
$H^1(L_{d_j},\Z/n)$ also specializes isomorphically at
these places. For example compactify $L_{d_j}$ smoothly
with normal crossings boundary in characteristic zero and
spread out. Use smooth proper base change and localization
in degrees one and two, where the boundary contribution
is the sum of the copies of $\Z/n(-1)$ for the geometric
boundary divisors. Thus matching the geometric generators
matches every arithmetic character, since constants cancel
in the differences by Hochschild--Serre. Every element of
the group of the cover occurs as Frobenius by twisting
and Lang--Weil, as in Theorem~\ref{th:third-product}.
Differences of values of the chosen characters are the
values on differences of these Frobenius elements.
The annihilator of the subgroup coming from $L_{d_j}$
therefore has the asserted image by duality. An initial
$z$ exists by Lemma~\ref{lem:boundary-characters}.

To choose the rational point of $Y$, take $S$ containing the
infinite places and the places of the given conditions.
Enlarge $S$ as in Theorem~\ref{th:one-point} for the models,
the tests and the paths above, retaining integrality at the
added places. At $S$ impose on $Y_{s_0}$ for $b_0$ the
images of the prescribed neighbourhoods on $U_s$. They
are open by the path charts of
Section~\ref{sec:third-topology}. Elsewhere require integrality on
$Y_{s_0}$.

At distinct sufficiently large split places $v_j\notin S$ we
may impose on the image in $Y$ the additional conditions
\eqn{
                y\bmod v_j=d_j\bmod v_j,\qquad
                \ord_{v_j} y^*D=1 .
}
Indeed the open of $J_3(Y)$ defined before imposing these
conditions contains the image of $\xi$. By~\eqref{eq:single-joint}
its inverse image in some $E_\eta$ is a nonempty open. This
projects to an open of $W_\eta(\Ak)$ since $E_\eta$ is a
covering. In a basic open in this image impose at one
place of $S$ the dense open where $\mathrm{CT}(M_y/k)$
holds for the rational points, using smoothness of
$W_\eta\to Y$. Outside the resulting
finite set of places every integral point of $Y$ lifts to
an integral point of $W_\eta$, after omitting finitely
many further places. In fact this is a torsor under a
connected group by Theorem~\ref{th:single-torsor} and
$\pi_1^{\et}(\bar Y)=1$. Apply Lang's theorem on the
residue field and smooth lifting. Thus we may now choose
the places $v_j$ and impose the stated conditions by
smoothness of $Y$ and $D$ near $d_j$.

By density on $Y$ and the open quotient~\eqref{eq:joint-stage}
we obtain $y\in U(k)$ and a global path $t_0$ satisfying the
prescribed conditions. We lift $t_0$ in the diagram
\eqn{
 \xymatrix{
 s\ar@{-->}[r]^t\ar[d]&a(y)\ar[d]\\
 s_0\ar[r]_{t_0}&b_0(y)=a_0(y).
 }
}
A lift with an identification of its projection with $t_0$
is a point of a $B^2N$-torsor. It exists locally at $S$,
with the required approximation, by the choice of $t_0$.
The obstruction in $H^3(k,N)$ is detected
at the real places, so fix a global lift $t$.

Put $T=\{v\notin S:y\bmod v\in D\}$, which contains the
$v_j$. Outside $S\cup T$ take integral lifts of $t_0$.
Indeed a path integral up to homotopy may be represented
integrally, and $H^3(\cO_v,N)=0$. For $v\in T$ put
$b=y\bmod v$. Choose $z\in V_b(\F_v)$ satisfying
\eqref{eq:one-point-match} and lift it to an integral
point $m_v$ of $V$ above $y$. We require a local lift of
$t_0$ whose transport by the gluing path at $m_v$ is
integral over $e(m_v)$. To see this, put
$\mathfrak L=L\times_{Y,y}\Spec\cO_v$ using the models.
On $\mathfrak L$ compare $\tilde a_0$ and $p^*b_0$,
identified on the generic fibre. On the second stages
the identification extends by purity as before, using
$\sigma$ and the connectedness of $L_b$. The difference
with supports is in
\eqn{
       H^3_{L_b}(\mathfrak L,P_0)=H^1(L_b,P_0(-1)).
}
It is zero at $\sigma(b)$ since the identification there
is the identity. Thus it is zero at $z$ by
\eqref{eq:one-point-match}, since $P_0(-1)$ is a sum of
cyclic constant modules of orders dividing $n$. Purity
commutes with evaluation on the integral section as in
Theorem~\ref{th:one-point}. Hence the transported path at
$Q_0$ is integral. Lift integrally at $e(m_v)$ as above
and transport back on the generic fibre. This works for
arbitrary orders of intersection with $D$, including
reduction to its singular locus.

The differences of the local lifts from $t$ now give
\eqn{
 (c_v)\in\bigoplus_v H^2(k_v,N),\qquad
 c\in\operatorname{coker}\left(H^2(k,N)\to
                     \bigoplus_v H^2(k_v,N)\right)=(N^D)^\vee
}
by Poitou--Tate \cite[I, Theorem~4.10(b)]{milneadt}, where
$(\ )^\vee=\Hom(-,\Q/\Z)$. Indeed $N^D=P^D/A$ is constant
and the integral class of a lift is unique at good places
since $H^2(\cO_v,N)=0$. The global lift is integral almost
everywhere.

We compute the change at $v=v_j$ on replacing $z$ by $z'$
as above. It suffices to compute in $H^2(k_v,P)$ since
$H^2(k_v,N)\to H^2(k_v,P)$ is injective by local duality
and the surjection on invariant characters. We spell out
the comparison before dividing by global loops.
Transport the endpoint of the path $t$ both to $e(m_v)$
and to $e(\tau(y))$, lifting $y$ to the chosen \'etale
neighbourhood by Hensel's lemma. For the lower path at $y$ take the projection to $B$ of
the integral path $t_0$ at $b_0(y)$. Transport it to both
points by the extended second-stage identification on
$\mathfrak L$. This gives an integral lower path also at
$e(\tau(y))$, without imposing~\eqref{eq:one-point-match}
on $\tau$. The identification between the two transported
lower paths is the one used to define $\beta_j$, by the
uniqueness below.
For each of the two paths the obstruction to extending
it with this integral lower path is in
\eqn{
 H^3_{\F_v}(\cO_v,P)=H^2(k_v,P)=H^1(\F_v,P(-1)).
}
It is the difference from an integral lift, up to sign,
by localization, since $H^i(\cO_v,P)=0$ for $i=2,3$.
The integral lower path is unique up to homotopy with
the given identification on the generic fibre. Indeed
$H^1_{\F_v}(\cO_v,\pi_2 B)=0$. This also makes the
two comparisons on the second stages compatible with the
ones coming from $Q_0$. Thus the obstruction for $e(m_v)$
is precisely the image of $c_v$, up to sign,
using the integral lift chosen at $Q_0$ and then at $Q$.
Subtract the obstruction for $e(\tau(y))$. By additivity
of the difference between lifts of a Postnikov stage, this
is the class with supports of the comparison of the two
endpoints, with its given identification on the generic
fibre. The common path $t$ cancels. Since the order of
intersection is one, the residue formula
\eqref{eq:third-trait} gives $\pm\beta_j(\operatorname{Frob}_z)$.
Thus the change of $c_v$ in $H^2(k_v,P)$ is
\eqn{
          \pm\bigl(\beta_j(\operatorname{Frob}_{z'})
                     -\beta_j(\operatorname{Frob}_z)\bigr).
}
The map to $(N^D)^\vee$ in Poitou--Tate is the dual of
restriction on characters, so these variations of $c$
give the subgroups $A_j^\perp$ of
$A^\perp=(N^D)^\vee$. They generate this group. Choose
the reductions simultaneously to give $c=0$ and change
$t$ by a class of $H^2(k,N)$ to realize the chosen local
lifts on components.

Take the resulting $m_v$ at $T$ and $\sigma(y)$ elsewhere.
This ad\`ele of $M_y$ is orthogonal to $\Br M_y$ by
\eqref{eq:one-point-match} and the calculation with
boundaries of normalized classes in Theorem~\ref{th:one-point}.
Apply $\mathrm{CT}(M_y/k)$ to obtain $m\in V_y(k)$ close
to the $m_v$ at $T$. The transported lift at $e(m)$ is
still integral there by the path charts. At $S$ the lift at
$y$ has the required values, and outside $S\cup T$ it is
integral.

Finally $t$ gives a lift of $F(-,m)$ on $\A^1$ to $U_s$.
It extends over $\PP^1$ after a power map. For the second
stage use the proof of Theorem~\ref{th:one-point}. Having
identified the second stages relative to zero, the
remaining difference belongs to
\eqn{
 \ker\bigl(H^3(\PP^1,P)\to H^3(k,P)\bigr)=H^1(k,P(-1)).
}
A further power map of degree killing $P$ kills this
difference by the projective bundle formula. Adjust the
path at zero by a constant loop. Homotopy invariance on
$\A^1$ preserves the given lift there after pullback,
in particular at $0,1$. Weak approximation on $\PP^1$
as in Theorem~\ref{th:one-point} proves the assertion.
For the last statements apply Theorem~\ref{th:joint-truncation}
and~\eqref{eq:third-saturated}.
}

\subsubsection{Passage to a stack as base}

\thm{[see~\eqref{th:intro-third-product}]\label{th:third-stack-product}
\label{cor:second-stack-product}
Let $f:\mathcal W\to\mathcal B$ be a smooth surjection of
smooth separated geometrically integral Deligne--Mumford
stacks of finite type over $k$, with geometrically integral
fibres. Suppose that over a dense open
$\mathcal U\subseteq\mathcal B$ we have
\eq{\label{eq:third-open-product}
             \mathcal W_{\mathcal U}\simeq Y\times\mathcal U
                         \quad\text{over }\mathcal U .
}
Here $Y$ is a smooth separated geometrically integral
Deligne--Mumford stack of finite type over $k$. Suppose it
satisfies one of the following conditions.
\enmt{[(i)]
\item $P_2\bar Y=*$.
\item $\pi_1^{\et}(\bar Y)=1$, $\Pic\bar Y$ is finitely
generated and $\Br\bar Y$ is finite. There is an open
immersion $Y\subseteq Y^+$ into a smooth separated
geometrically integral Deligne--Mumford stack of finite
type with complement of codimension at least two, such
that the projection in~\eqref{eq:third-open-product} followed
by $Y\to Y^+$ extends over an open of $\mathcal W$ with
complement of codimension at least two.
}
In {\rm(ii)} one allows $Y^+=Y$. The extension is automatic
if $Y^+$ is a proper variety.
\enmt{[(a)]
\item Suppose $\mathcal B$ has quasi-projective coarse
space and satisfies~\eqref{eq:cover-fin}. If the diagonals
are dense in $J_3(\mathcal B)$ and $J_3(Y)$, then
\eqn{
             \ol{\delta_{3,\mathcal W}(\mathcal W(k))}
                             =J_3(\mathcal W).
}
The same conclusion holds at the full type and for every
finite gerbe over a finite \'etale cover of $\mathcal W$.
In particular
\eqn{
              \rescl{\mathcal W(k)}=\mathcal W(\Ak)^{\EB}.
}
\item If $\delta_Y$ has dense image in $J_2(Y)$, then for
every $A\subseteq\mathcal U(k)$ we have
\eqn{
 \ol{\delta_{\mathcal W}(\mathcal W(k)\cap f^{-1}A)}
          = f_*^{-1}\bigl(\ol{\delta_{\mathcal B}(A)}\bigr)
                                \quad\text{in }J_2(\mathcal W).
}
In particular density of $\delta_{\mathcal B}$ suffices
for density of $\delta_{\mathcal W}$.
}
}
\pf{
For the extension assertion apply the valuative criterion
at points of codimension one of an \'etale atlas and use
separatedness to descend the extensions. In particular,
for the varieties $Y$ in~\eqref{th:intro-third-product}
we have {\rm(ii)} by geometric simple connectedness and
Lemma~\ref{lem:rc-fin}. The same lemma gives~\eqref{eq:cover-fin}
for the bases in that theorem.

(a) Take $\xi\in J_3(\mathcal W)$. We first treat {\rm(ii)}.
Put $m=\exp\Br\bar Y$, $C=C_m(Y)$ as in
Definition~\ref{def:universal-m}. The stack $Y$ has local
objects at every place. Indeed we may move each local
object of $\mathcal W$ into $\mathcal W_{\mathcal U}$
on a smooth local chart. By Proposition~\ref{pr:universal-m}
choose a universal $m$-gerbe classified by $a:Y\to B^2C$.
Let $V\subseteq\mathcal W$ be an open as in {\rm(ii)}
containing $\mathcal W_{\mathcal U}$ and let $p:V\to Y^+$
be the extension. By purity
\eqn{
 H^2(Y^+,C)\xra{\sim}H^2(Y,C),\qquad
 H^2(\mathcal W,C)\xra{\sim} H^2(V,C).
}
Extend $a$ to $a^+$ on $Y^+$ and choose $c:\mathcal W\to B^2C$
extending $a^+p$, with the identifications on the two opens.
Let $s\in B^2C(k)$ be the image of the global section of
$\xi$ at $c$. Put
\eqn{
 \mathcal R^+=Y^+\times^h_{B^2C,s}\Spec k,\qquad
 \mathcal R=\mathcal R^+|_Y,\qquad
 \mathcal D=\mathcal W\times^h_{B^2C,s}\Spec k .
}
By Lemma~\ref{lem:joint-base-change}, $\xi$ lifts to
$J_3(\mathcal D)$. Using the same $s$ gives
$\mathcal D_V=V\times_{Y^+}\mathcal R^+$. Now $\mathcal R$ is
still a universal $m$-gerbe, so
\eqn{
 \pi_1^{\et}(\ol{\mathcal R})=1,\qquad
 \Br\ol{\mathcal R}=0,\qquad
 \Pic\ol{\mathcal R}\ \text{is a lattice}
}
by Proposition~\ref{pr:universal-m} and Kummer. The diagonal
is dense in $J_3(\mathcal R)$ by~\eqref{eq:third-saturated}.

Take the geometric torsor of frames of a basis of
$\Pic\ol{\mathcal R}$. The geometric units are constant by
simple connectedness, as in Lemma~\ref{lem:pic-atlas}.
Thus the comparisons have constant defects and
Proposition~\ref{pr:geometric-torsor} gives a morphism
$\mathcal R\to\mathcal T$ to a gerbe banded by the Picard
torus $T$. We extend this morphism first to $\mathcal R^+$
and then, by composition on $\mathcal D_V$, to $\mathcal D$
as in the commutative diagram
\eqn{
 \xymatrix{
 \mathcal R\ar@{^{(}->}[r]\ar[dr]&
 \mathcal R^+\ar@{-->}[d]&
 \mathcal D_V\ar[l]\ar@{^{(}->}[d]\\
 &\mathcal T&\mathcal D\ar@{-->}[l] .
 }
}
Indeed over a finite splitting field of the gerbe and the
torus one has a tuple of line bundles.
Restriction to either open is an equivalence on the groupoids
of line bundles by regularity and codimension at least two,
as is seen on an \'etale atlas. Hence the
descent isomorphisms extend uniquely and satisfy the cocycle
condition. In case {\rm(i)} take $\mathcal D=\mathcal W$,
$\mathcal R=Y$, $\mathcal T=\Spec k$ and $T=1$.

Take $\mathcal B\to\mathcal H$ as in
Theorem~\ref{th:single-torsor}. Apply Theorems~\ref{th:joint-torsors}
and~\ref{th:joint-truncation} to
$\mathcal D\to\mathcal H\times\mathcal T$. We obtain
$(\eta,\tau)\in\mathcal H(k)\times\mathcal T(k)$ and a lift
of $\xi$ to $J_3(W)$, where
\eqn{
 B=\mathcal B\times_{\mathcal H,\eta}\Spec k,\quad
 Z=\mathcal R\times_{\mathcal T,\tau}\Spec k,\quad
 W=\mathcal D\times_{\mathcal H\times\mathcal T,(\eta,\tau)}\Spec k .
}
Write $U=B\times_{\mathcal B}\mathcal U$ and $G=\Aut(\eta)$.
The map $W\to B$ is smooth surjective with geometrically
integral fibres. Over the original fibres we have only
taken a finite gerbe and a torus torsor. Moreover
\eqn{
              W_U=Z\times U,\qquad P_2\bar B=P_2\bar Z=* .
}
Indeed $B$ is a variety satisfying~\eqref{eq:trivial-Y}
geometrically. For $Z$ in {\rm(ii)} use
Lemma~\ref{lem:pic-atlas} on $\ol{\mathcal R}$ and Kummer.
The actions of $G$ and $T$ on $W$ commute and are over
$\mathcal W$. The first covers the action on $B$, and the
second is over $B$ and induces the action on $Z$ over $U$.

For $B\to\mathcal B$ and $Z\to\mathcal R$ apply
Theorem~\ref{th:vertical-three} relative to $\mathcal B$
and $\mathcal R$, respectively. In both cases $S_c=1$,
for $G$ by the calculation in Theorem~\ref{th:single-joint}.
Since the two base diagonals are dense, we obtain
\eqref{eq:third-orbit} for $(B,G)$ and $(Z,T)$. Indeed in
the fibre over the image of a rational lift the torsor
is trivialized by that lift. A chain starting there is
therefore transport by paths from the identity in the group.

The lift of $\xi$ gives $J_3(B)\ne\varnothing$.
Since $P_2\bar B=*$, we have a surjection
\eqn{
                    J_3(B)\longrightarrow J_2(B)=B(\Ak).
}
Imposing $U$ at one finite place gives $U(k)\ne\varnothing$
by~\eqref{eq:third-orbit}. Moving local objects of $W$ into
$W_U$ gives local objects of $Z$ everywhere, hence an ad\`ele
by Lemmas~\ref{lem:uniform-objects} and~\ref{lem:res-lift}.
Thus $J_3(Z)\ne\varnothing$ by $P_2\bar Z=*$ and
Theorem~\ref{th:third-topology}, so $Z(k)\ne\varnothing$.

Theorem~\ref{th:third-product} now gives~\eqref{eq:third-orbit}
for $(W,G\times T)$. The transported paths project to the
diagonal on $\mathcal W$ by Definition~\ref{def:vertical-three}.
This gives the assertion for $\xi$. Apply
Theorem~\ref{th:joint-truncation} and~\eqref{eq:third-saturated},
then Theorems~\ref{th:joint-obstruction} and~\ref{th:joint-density}
for the last assertions.

(b) In {\rm(ii)} the assertion follows from Theorem~\ref{th:open-two}
when $Y^+$ is proper. All classes in $H^2(\bar Y,\mu_m)$
extend to $\ol{\mathcal W}$ by the projection and the two
purity isomorphisms used in (a), so $T_F=0$.

For arbitrary $Y^+$ the comparison for finite groupoids
over $\mathcal U$ follows by K\"unneth
for the fundamental group in characteristic zero,
and the higher direct images with finite coefficients are
pulled back from $k$ by smooth base change \cite[0EYU]{sp}.
Both assertions can be checked on scheme charts, using the
nerve of an atlas of $Y$. Thus~\eqref{eq:open-sheaf} holds.

Here $I_m=M_m$ on $\mathcal U$ by the same extension of
classes, and the whole system is pulled back from $k$.
In particular we need no extension of a relative Picard
lattice in Lemma~\ref{lem:open-extendible}. The relations
between the extending sections hold on the whole base by
\eqref{eq:open-sheaf}. Hence Lemma~\ref{lem:open-tests} and
the proof of Theorem~\ref{th:open-two} apply, with $\Delta$
the Galois image on $\Pic\bar Y$ in~\eqref{eq:relative-exponent}.
Geometric units on $Y$ are constant by simple connectedness.

In {\rm(i)} we have $H^i(\bar Y,\Z/m)=0$ for $i=1,2$.
By Postnikov lifting over $\mathcal U$ and then
Theorem~\ref{th:boundary-descent} we obtain successively
\eqn{
       P_2\mathcal W_{\mathcal U}\simeq P_2\mathcal U,\qquad
       P_2\mathcal W\simeq P_2\mathcal B.
}
At any test on $\mathcal B$
the projection $\mathcal W_s(\Ak)\to\mathcal B_s(\Ak)$
is open as in Theorem~\ref{th:open-two}. Choose a rational
lift over $A$ in the image of the prescribed neighbourhood.
On the fibre use density in $J_2(Y)=Y(\Ak)$. This proves
the formula by~\eqref{eq:joint-criterion}. The last assertion
follows from Lemma~\ref{lem:joint-open-parameters}.
}

\subsection{Complements of cones, retract rational varieties and quotients}

\lemm{\label{lem:third-cone}
Let $Z\subseteq\A^N$ be a closed cone of codimension at least
two and $V=\A^N\setminus Z$. Then~\eqref{eq:third-orbit}
holds for $V$ with the scalar action of $\Gm$.
}
\pf{
We use the lattice argument of Lemma~\ref{lem:weighted-density}.
Here we must also prescribe the adelic paths. If $Z$ is
empty, use affine homotopy invariance and approximation in
a translate of a full lattice, up to positive scaling at
infinity. Otherwise $P_2\bar V=*$ by purity. Use $M,m$
as in~\eqref{eq:third-evaluation}. Let $Z_i$ be the geometric
components of codimension two. After removing the singular
loci, the pairwise intersections and the components of
higher codimension, localization gives
\eq{\label{eq:third-cone-residue}
          H^3(\bar V,M)\xra{\sim}\bigoplus_i M(-2).
}
Indeed the sets removed from affine space have codimension
at least three, so its cohomology in degrees three and four
is unchanged. The images of the residue maps
$r_i:\Z/m(2)\to M$ of $\alpha_V$ generate $M$, since any
character killing them all gives the zero geometric class.

Take a general $k$-direction $e$ outside $Z$ and write the
projection along it as $(b,y)\mapsto b$, with $e=(0,1)$.
The projection on $Z$ is finite, by a homogeneous equation
vanishing on $Z$ and monic in $y$. The $Z_i$ map birationally
onto distinct hypersurfaces $D_i$. Indeed consider
\eqn{
 \Bigl(\bigcup_i Z_i\Bigr)^2\setminus\Delta\longrightarrow
           \PP^{N-1},\qquad (u,v)\longmapsto [u-v].
}
The source has dimension at most $2N-4$. Hence the general
fibre is empty or has dimension at most $N-3$. The assertion
follows since $\dim Z_i=N-2$ and the characteristic is
zero. For $N=2$ we have just the vertex.

Let $D$ be the image of $Z$. Remove from
the base the images of the other components, the singular
locus of $D_i$ and the locus where $Z_i\to D_i$ is not an
isomorphism. Over the resulting dense open of $D_i$ the
deleted set is the graph $y=g_i(b)$.

Normalize at $e$. Over $b\notin D$ we have a trivialization
of $\alpha_V$ by the two lines
\eq{\label{eq:third-contraction}
              (b,y)\longrightarrow(b,1)\longrightarrow(0,1).
}
The second stays in $V$ by homogeneity. Here a line gives a
homotopy by affine homotopy invariance, using the inverse of
pullback on mapping spaces, compatibly with restriction.
On the indicated open of $D_i$ the trivialization gives
a degree one residue $\beta_i$ on the complement of the
graph in $D_i\times\A^1$. Its residue at the graph is
$\pm r_i$. Indeed use localization for the nested supports
\eqn{
             Z_i\subset D_i\times\A^1\subset\A^N
}
on this open. The boundary of the class with supports
defined by the trivialization is the boundary of $\alpha_V$
at $Z_i$, by forgetting the trivialization. Under purity
for the two smooth immersions the former boundary is the
residue of $\beta_i$. Thus on each punctured line there
$\beta_i$ is, up to a constant and sign, the pushout of
the Kummer class of $y-g_i(b)$ by $r_i(-1)$.

Take a basic open at the test $\alpha_V$ with conditions
at $S$ containing infinity, the places dividing $m$ and
the exceptions for these data, and integrality elsewhere.
At $S$ we may suppose $b_v\notin D$ by local density
and the charts of Section~\ref{sec:third-topology}.
The global section is zero up to equivalence since
localization in degree three is injective and only the
real places contribute. Use zero as representative.
In~\eqref{eq:third-contraction} the prescribed path
differences at $S$ are now fixed classes in $H^2(k_v,M)$
after shrinking.

For each $i$ choose a distinct sufficiently large place
$w_i\notin S$ split in an extension defining the components
and splitting the coefficients and $\mu_m$. Prescribe
integral $b$ meeting the good part of $D_i$ simply there,
using Lang--Weil and smoothness. At fixed such $b$, vary
the nonzero residue of $y-g_i(b)$. By~\eqref{eq:third-trait}
the changes of the differences between the integral paths
and~\eqref{eq:third-contraction} fill the image of
\eqn{
 H^1(\kappa_{w_i},\mu_m)\xrightarrow{r_i(-1)}
       H^1(\kappa_{w_i},M(-1))\simeq H^2(k_{w_i},M).
}
Their images in $C(V)^\vee$ together generate that group.
Indeed their common annihilator is zero by local duality
and~\eqref{eq:third-cone-residue}.

Take $b\in k^{N-1}$ outside $D$, integral off $S$, satisfying
these congruences and the finite conditions at $S$.
Using a translate of a full lattice, we may further require
\eqn{
                     b=Tb_v+O(1)\qquad(v\mid\infty)
}
for a sufficiently large positive $T$.
At the finitely many contacts with $D$ outside $S$, choose
the residue of $y$ avoiding the deleted set. The number of
forbidden residues is bounded by finiteness of the projection,
so we include all small exceptions in the initial $S$.
At each contact other than the $w_i$ fix a lift of this
residue and a small ball about it on which the path difference
is constant. Choose the residues at the $w_i$ last so that
the tuple of path differences, including those at $S$, has
zero total pairing, and fix such balls there too.
At the other good places off the contacts
\eqref{eq:third-contraction} is integral.

Choose an integer $q>1$ sufficiently close to $1$ at the
finite places of $S$ and at all these contacts. Replace $b$
by $q^a b$, $a\ge1$. The old conditions and path differences
persist in fixed finite balls for $y$ since all $q^a$ remain
close to $1$ there. Homogeneity shows that the only new
contacts can be over $q$. There require $y\equiv1$ modulo
the maximal ideal. Both lines in~\eqref{eq:third-contraction}
lie in $V$ on the generic fibre and reduce identically to
$e$ on the special fibre. Thus they give the integral path.
Take $y$ in the fixed finite balls, integral outside $S$,
with $y=Tq^a y_v+O(1)$ at infinity, uniformly in $a$.
After scaling back by $Tq^a$ we have
\eqn{
   \frac{q^a b}{Tq^a}=b_v+O(1/T),\qquad
   \frac{y}{Tq^a}=y_v+O(1/(Tq^a)).
}
The first bound is independent of $q,a$, so we may take
first $T$ and finally $a$ sufficiently large. Since the
trivialization varies continuously along
positive scaling, we obtain the prescribed approximation
at infinity after transport. The tuple of differences is
the localization of one global loop by Poitou--Tate.
This loop leaves the diagonal component unchanged, proving
the assertion.
}

\thm{[cf.~Theorem~\ref{th:intro-joint-three}]\label{th:positive-three}
Suppose $\X$ admits a geometric presentation~\eqref{eq:positive}
satisfying {\rm(i)} and {\rm(ii)} of Section~\ref{sec:positive}.
Let $\mathcal V\subseteq\X$ be an open with complement of
codimension at least two. Then
\eq{\label{eq:positive-three}
        \ol{\delta_{n,\mathcal V}(\mathcal V(k))}=J_n(\mathcal V)
                              \qquad(n=2,3,\infty).
}
The same holds for every finite gerbe over a finite \'etale
cover of $\mathcal V$. In particular the assertions hold for
all the forms in Corollary~\ref{cor:toric-forms}.

For a given $\mathcal V$ it suffices, whenever
$J_3(\mathcal V)\ne\varnothing$, that there be a torsor
over $\mathcal V$ under a linear $k$-group whose geometric
presentation satisfies~\eqref{eq:positive} and {\rm(i)}.
}
\pf{
For ordinary adelic approximation with positive weights see
Wang \cite[Proposition~2.1]{wang26positive}. To prescribe the
paths we first extend Lemma~\ref{lem:third-cone} to a
$\Gm$-action with arbitrary positive weights $a_1,\ldots,a_N$.
Let $W\subseteq\A^N$ be a stable open with complement of
codimension at least two. Consider
\eqn{
 \Phi:\prod_{i=1}^N\A^{a_i}\longrightarrow\A^N,\qquad
             x_i=\prod_{j=1}^{a_i}t_{ij}.
}
Each factor is flat over the affine line since its coordinate
ring is torsion free over $k[x_i]$. Thus $\Phi$ is flat.
It takes ordinary scalar multiplication to the given action.
Consequently $\Phi^{-1}W$ is the complement of a cone of
codimension at least two. The section $t_{i1}=x_i$, $t_{ij}=1$
for $j>1$ gives a lift of every point of $J_3(W)$ to
$J_3(\Phi^{-1}W)$. Apply Lemma~\ref{lem:third-cone} there
and project by $\Phi$. By functoriality of transport in
Definition~\ref{def:vertical-three} we obtain~\eqref{eq:third-orbit}
for $W$. Only $\Phi$ need be equivariant.

Take $\xi\in J_3(\mathcal V)$ and a torsor $q:Y\to\mathcal V$
as in the last assertion. Under the first hypotheses the
adelic image of $\xi$ belongs to $\X(\Ak)^{\EB}$ by
Theorem~\ref{th:joint-obstruction}. Thus we may restrict
the torsor of Theorem~\ref{th:positive} to $\mathcal V$.
The removed set still has codimension at least two by
smoothness. By
Theorems~\ref{th:joint-truncation} and~\ref{th:joint-torsors},
$\xi$ lifts to $J_3(W)$ for the total space $W$ of some
twist of $q$. By Lemma~\ref{lem:positive-affine} this is an open as above for
a central $k$-cocharacter of the twisted group. Its orbit
paths project to constant paths on $\mathcal V$, with the
identifications given by the torsor action. Hence
\eqref{eq:third-orbit} gives $\xi\in
\ol{\delta_{3,\mathcal V}(\mathcal V(k))}$. For $N=0$ this
is immediate. Now apply Theorems~\ref{th:third-topology}
and~\ref{th:joint-truncation}, \eqref{eq:joint-closed-bc}
and~\eqref{eq:third-saturated}.
}

\subsubsection{Retract rational varieties}

\thm{[Retract rational varieties, cf.~Theorem~\ref{th:intro-third-retract}]\label{th:third-retract}
Let $X$ be a smooth proper geometrically integral variety.
Suppose there are rational maps over $k$
\eqn{
          X\dashrightarrow\PP^n\dashrightarrow X
}
with composite the identity. Denote the second map by $h$.
Let $V\subseteq X$ be a nonempty open containing the
image by $h$ of the generic point of every prime divisor
of $\PP^n$. Then
\eq{\label{eq:third-retract}
             \ol{\delta_{3,V}(V(k))}=J_3(V).
}
In particular we can take $V=X$. There is a finite set
of closed points of $X$ such that we can take any open
containing them with complement of codimension at least
two.

More generally, if $\pi:X\to\PP^n$ is a succession of
blowups in smooth centres, \eqref{eq:third-retract} holds
whenever $\pi(X\setminus V)$ has codimension at least two.
All these assertions hold for every finite gerbe over a
finite \'etale cover of $V$, also for $J_\infty$.
}
\pf{
We first prove the assertion for blowups. We use the
frames of Theorem~\ref{th:retract-gerbes}, keeping only
those exceptional divisors which meet $V$. The assertion
is immediate if $n=0$. Omit blowups of divisors and let
$E_i$ run through the geometric exceptional prime divisors
on $X$ meeting $V$. Denote their finite \'etale index scheme
by $I$ and put $T=\Res_{I/k}\Gm$.

On $V$ take the
$\Gm\times T$-torsor $W$ of frames of $\pi^*\cO(-1)$
and the $\cO(-E_i)$. The first frame gives a nonzero vector
$a$, and pairing the other frames with the canonical
sections gives the scalars $t_i$ as in that proof.

Let $D_0\subset\PP^n$ be the union of the images of the
centres and $\pi(X\setminus V)$. Delete from $V$ the
singular loci and pairwise intersections of the $E_i$
and the closure of the part of $\pi^{-1}(D_0)$ off the
exceptional union. These deletions have codimension at
least two. Write $V^*$ for the remaining open and $W^*$
for its inverse image. Put
\eqn{
 Y=\A^{n+1}\setminus\bigl(\{0\}\cup\operatorname{Cone}(D_0)\bigr),
 \qquad
 B=\Res_{I/k}\A^1\setminus\bigcup_{i\ne j}\{t_i=t_j=0\}.
}
The map $f:W^*\to B$ given by $t$ satisfies
\eqref{eq:third-product} with $U=T$. Indeed we have
\eqn{
 W^*_T=Y\times T,\qquad
 (W^*)_{t_i=0}=F_i\times\prod_{j\ne i}\Gm
}
over a splitting field in the second formula. Here $F_i$
is the variety of the two frames of $\pi^*\cO(-1)$ and
$\cO(-E_i)$ over $E_i\cap V^*$. It is geometrically integral.
The equation $t_i$ has order one along this smooth stratum
and the other coordinates are free, giving smoothness of
$f$. The complement of $T$ in $B$ is a smooth divisor
and both $B$ and $Y$ have trivial geometric second type.

Apply Lemma~\ref{lem:third-cone} to $B$ and $Y$. The two
scalar actions lift to the simultaneous scaling of the
exceptional frames and the scaling of the first frame.
Theorem~\ref{th:third-product} gives~\eqref{eq:third-orbit}
on $W^*$ for these actions. They are over $V^*$ and the
corresponding paths therefore project to the diagonal by
Definition~\ref{def:vertical-three}. By Hilbert 90 and
Theorems~\ref{th:joint-torsors} and~\ref{th:joint-truncation},
$J_3(W^*)\to J_3(V^*)$ is onto. Thus the diagonal on
$V^*$ is dense.

To pass to $V$, purity gives $P_2\bar W=*$ and an injection
$C(W)\hra C(W^*)$. By Lemma~\ref{lem:third-evaluation}
the image of $J_3(W^*)$ in $J_3(W)$ contains every fibre
over $W^*(\Ak)$. This adelic set is dense in $W(\Ak)$ by
smoothness and existence of integral points at almost all
places by Lang--Weil. Apply openness of $\rho_W$ and project
by the surjection $J_3(W)\to J_3(V)$. This proves
\eqref{eq:third-retract} in this case.

For a general retraction resolve the two maps as in
Theorem~\ref{th:retract-gerbes} to obtain
\eqn{
 \xymatrix@C=3em{
 X'\ar[r]^g\ar[dr]_b & X_1\ar[d]^p\ar[r]^\pi &\PP^n\ar@{-->}[dl]^h\\
 &X&
 }
}
with $b,\pi$ successions of blowups in smooth centres,
$pg=b$ and $p=h\pi$ as rational maps. If necessary first
make $X$ projective by such blowups and compose the maps
back to $X$. The rational section persists since the
modification is an isomorphism on a dense open.
By properness $h$ is defined at the generic point of
every divisor. Since $\pi$ is an isomorphism there,
$\pi(X_1\setminus p^{-1}V)$ has codimension at least two.
We just proved density on $p^{-1}V$. On restricting the
diagram over $V$, the map $b_*$ is surjective on $J_3$
by Theorem~\ref{th:joint-modification} and adelic lifting
through each blowup, as in Corollary~\ref{cor:joint-modification}.
Thus $p_*$ is surjective and we obtain~\eqref{eq:third-retract}.

On the domain of definition of $h$, any divisor with image
of codimension at least two is contained in the nonsmooth
locus of $h$, by the dimension formula. This locus is
proper by generic smoothness. Take one closed point on
the closure of the image of each such divisor. This gives
the assertion on the finite set. Finally apply
\eqref{eq:third-saturated} for finite gerbes and finite
\'etale covers and Theorem~\ref{th:joint-truncation}.
}

\subsubsection{Compactifications of homogeneous spaces}

\prop{\label{pr:third-compactification}
Let $X$ be a smooth proper geometrically integral variety
and $W\to X$ a torsor under a connected linear group $T$.
Suppose every twist $W_\sigma$ with $J_3(W_\sigma)$ nonempty
is retract rational. Then the diagonal is dense in $J_3(X)$.
}
\pf{
By Theorems~\ref{th:joint-torsors} and~\ref{th:joint-truncation}
we have
\eqn{
 J_3(X)=\bigcup_{\sigma\in H^1(k,T)}p_{\sigma,*}J_3(W_\sigma).
}
Take a smooth compactification $X_\sigma$ of $W_\sigma$
over $X$. Indeed, embed its structure group $T_\sigma$ in
$\GL_d$, take the closure of $T_\sigma$ in the projectivization
of $\operatorname{Mat}_d\oplus k$ for the left action and
form the associated bundle. Resolve away from $W_\sigma$
\cite[Theorem~1.0.2]{wlo05}. Each map in the union factors
through $J_3(X_\sigma)$. For the nonempty terms apply
Theorem~\ref{th:third-retract} to $X_\sigma$ and project to $X$.
}

\thm{[Compactifications of homogeneous spaces, cf.~Theorem~\ref{th:intro-third-retract}(ii)]\label{th:third-homogeneous}
Let $X$ be a smooth proper compactification of a homogeneous
space $U$ of a connected linear $k$-group $G$. Put
$S=(G/R_uG)^{\rm der}$ and let $H$ be the stabilizer of a
geometric point of $U$. Suppose that
\enmt{[(i)]
\item $S$ is simply connected and retract rational, and
is special in the sense that $H^1(F,S)=1$ for every field
extension $F/k$,
\item $H/R_uH$ is diagonalizable.
}
Then for $n=3,\infty$ we have
\eqn{
                   \ol{\delta_{n,X}(X(k))}=J_n(X).
}
The same holds for every finite gerbe over a finite \'etale
cover of $X$. In particular we may take $G$ a torus or
$G=\SL_d$ with $H$ connected solvable or finite abelian.
}
\pf{
We follow Harpaz and Wittenberg
\cite[Corollaires~3.2 and~5.4]{hw20homogeneous} in fibering
a universal torsor over a quasi-trivial torus. Here we allow
nonconstant units on $\bar U$ and a unipotent radical in $H$.

Suppose $J_3(X)\ne\varnothing$. Since $\bar X$ is unirational,
$\Pic\bar X$ is a lattice by Lemma~\ref{lem:rc-fin}, simple
connectedness and Kummer. Put $\widehat T=\Pic\bar X$.
By Theorem~\ref{th:joint-obstruction} and
Proposition~\ref{pr:geometric-torsor} a universal torsor
$W\to X$ under $T$ exists, as in the proof of
Theorem~\ref{th:fixed-torsor}. Indeed the comparisons of
the geometric frames have constant defects. Each twist
is again universal. By Proposition~\ref{pr:third-compactification}
it suffices to prove that every such $W$ is retract rational.

Write $R=(G/R_uG)/S$, $N=\ker(G\to R)$ and $I$ for the
finite \'etale scheme of geometric prime divisors in
$X\setminus U$. Put $Q=\Res_{I/k}\Gm$. We construct a map
\eq{\label{eq:third-quasi-trivial}
                    W_U\longrightarrow Q .
}
By the frame calculation in Lemma~\ref{lem:pic-atlas},
$\Pic\bar W=0$ and $\kb[W]^\times=\kb^\times$.
The divisor sequence gives
\eqn{
 \kb[W_U]^\times/\kb^\times\xra{\sim}\Z[I(\kb)]=\widehat Q ,
}
as the inverse image of each geometric boundary divisor
is integral. Choose functions giving this basis over the
respective fields of definition, by Hilbert 90. Their
conjugates give~\eqref{eq:third-quasi-trivial}.

By Levi decomposition $N$ is the semidirect product of
$R_uG$ by $S$. Thus $N$ is special and retract rational.
Moreover $\Pic\bar N=0$ and its geometric units are constant,
by \cite[proof of Lemma~2.1]{cdx19comparing} for $S$,
since $R_uG$ is an affine space. Hence $\Pic\bar G=0$ and
$\kb[G]^\times/\kb^\times=\widehat R$. Indeed the torsor
$\bar G\to\bar R$ is trivial over a dense open and its
translates. A divisor is principal on the generic fibre
by the same calculation over $\kb(R)$, and the vertical
prime divisors are pulled back from $\bar R$.

Pull back $\bar W_U$ along $\bar G\to\bar U$ and trivialize
the resulting $\bar T$-torsor. The descent datum is given
by a homomorphism $\lambda:H\to\bar T$. In fact for a
character of $\bar T$ the corresponding unit on $\bar G\times H$
has class in $\widehat R$ locally constant in $h\in H$,
by Rosenlicht's lemma on each connected component.
The cocycle condition makes this a homomorphism from
$\pi_0(H)$ to $\widehat R$, hence zero. Thus the unit
depends only on $h$. The same argument for line bundles
gives an exact sequence
\eqn{
      \widehat R\longrightarrow\widehat H\longrightarrow
                          \Pic\bar U\longrightarrow0 .
}
Here a character $\chi$ gives the quotient by
$(g,u)h=(gh,\chi(h)u)$, with the same convention for
$\lambda$. The first map is restriction, corresponding to
changes of trivialization. The composite from $\widehat T$ by
$\widehat\lambda$ to $\Pic\bar U$ is restriction of the
type, hence surjective. Consequently the characters of
$\bar R\times\bar T$ restrict onto $\widehat H$ and by
{\rm(ii)} the kernel of
\eqn{
             H\longrightarrow\bar R\times\bar T,\qquad
             h\longmapsto(\bar h,\lambda(h))
}
is $R_uH$, where $\bar h$ denotes the image in $\bar R$.

Up to translation, \eqref{eq:third-quasi-trivial} over
$\kb$ is therefore the projection
\eqn{
 \bar W_U=(\bar G\times\bar T)/H\longrightarrow
             (\bar R\times\bar T)/\operatorname{im}(H).
}
Indeed the units modulo constants on the left are precisely
the characters on the right. The left action of $\bar N$
on $\bar W_U$ descends to $k$. It is the unique lift of
the action on $\bar U$ commuting with $\bar T$, since two
lifts differ by a map $\bar N\times\bar U\to\bar T$ trivial
on $\{1\}\times\bar U$, and $\bar N$ has only constant
units. Thus the generic fibre $P$ over $F=k(Q)$ is
homogeneous under $N_F$ with unipotent geometric stabilizer.

We recall why $P(F)\ne\varnothing$. Take $z\in P(L)$ for
a finite Galois extension $L/F$ with group $\Delta$. We have
an exact sequence
\eqn{
 1\to N_z(L)\to
 \{(g,\sigma)\in N(L)\rtimes\Delta:g\sigma(z)=z\}
 \to\Delta\to1 .
}
Indeed $H^1(L,N_z)=1$ since $N_z$ is split unipotent.
The sequence splits by induction on the lower central series
of $N_z(L)$, as its successive quotients are uniquely divisible
abelian groups and have vanishing higher $\Delta$-cohomology.
The splitting gives an $N$-cocycle, trivial by $H^1(F,N)=1$.
Thus a translate of $z$ is defined over $F$.

The stabilizer of this point is split unipotent. The orbit
map $N_F\to P$ therefore admits a rational section, which
we can choose in the domain of a retraction of $N_F$ since
its generic fibre is an affine space. Thus $P$ is retract
rational over $F$. Spreading the two rational maps over $Q$
gives a retraction from $Q\times\PP^a$ to $W_U$ for some $a$.
Since $Q$ is rational, this proves the assertion on $W$.
Finish as in Theorem~\ref{th:third-retract}.
}

\subsubsection{Weighted projective stacks}

We first consider the punctured plane. In the proof of
Lemma~\ref{lem:weighted-density} we imposed the congruence
$x_1\equiv1$ at all prime divisors of the first coordinate
outside $S$. To prescribe a path at the third truncation we
shall change this congruence at one place.

\lemm{\label{lem:third-coordinates}
Let $x,y_1,\ldots,y_r$ be the coordinates on $\A^{r+1}$,
$1\le d\le r$, and put
\eqn{
 U=\A^{r+1}\setminus\bigcup_{i=1}^d\{x=y_i=0\},\qquad
                    \mathcal V=[U/\Gm],
}
with arbitrary positive integral weights. Then
$\delta_{3,\mathcal V}$ has dense image.
}
\pf{
Write $D_m=\mu_m^{\otimes2}$. On $\A^2\setminus\{0\}$ take
the class in $H^3(-,D_m)$ given by the Mayer--Vietoris
boundary of $(x)\cup(y)$ for the covering by $D(x),D(y)$.
Here $(x),(y)$ are the Kummer classes. Thus the class comes
with null homotopies on the two opens whose difference on
their intersection is $(x)\cup(y)$, with the order fixed
by this convention. Let $\alpha_i$ be the pullback under the
projection to $(x,y_i)$ and put
\eqn{
                \alpha=(\alpha_i)_{1\le i\le d}:
                         U\longrightarrow B^3(D_m^d).
}
These classes and the indicated paths are defined also
over $\cO_{k,S}$ for $m$ invertible there.

We have $P_2U=*$ by purity and homotopy invariance, as one
sees over $\C$ by general position and comparison. For a
finite $k$-module $M$ killed by $m$ we have
\eq{\label{eq:third-coordinates}
 H^3(U,M)=H^3(k,M)\oplus
       \bigoplus_{i=1}^d\Hom_k(D_m,M),
 \qquad (\chi_i)_i\longmapsto\sum_i\chi_{i*}\alpha_i
}
on the second summand. Indeed remove first the pairwise
intersections of the deleted subspaces, of codimension at
least three. By purity for smooth pairs
\cite[Expos\'e~XVI, Th\'eor\`eme~3.7]{sga4iii}, applied to
a smooth stratification, this does not change cohomology in degrees
three and four. Localization gives the indicated residues
in degree three, and $H^4(\A^{r+1},M)\to H^4(U,M)$ is
injective by a rational point. The residue of $\alpha_i$
on the $i$th subspace is a generator, since the two
successive boundaries of $(x)\cup(y_i)$ along $x,y_i$ give
$1$ up to sign. It is zero on the other subspaces.
This proves~\eqref{eq:third-coordinates}.

Let $a:\mathcal V\to R$ be a finite $3$-type test. Its
pullback to $U$ factors through $\alpha$ for $m$ sufficiently
divisible. Indeed its second truncation is constant, and
evaluation at a rational point gives an origin in the
fibre of $R\to\tau_{\le2}R$ at that value. Thus we have a
class in $H^3(U,M)$ with $M$ the corresponding third homotopy
group. Apply~\eqref{eq:third-coordinates} and translate by
the constant summand. Fix such a factorization, including
the homotopy on $U$.

By Theorem~\ref{th:joint-torsors} and $H^1(k,\Gm)=0$ a
given point of $J_3(\mathcal V)$ lifts to $J_3(U)$. At
$\alpha$ its global class is zero. Indeed every local
evaluation is zero by the two trivializations, and
localization in degree three is injective. Use zero as
representative. We are given $z_v\in U(k_v)$ with paths from
zero to $\alpha(z_v)$, integral almost everywhere. It suffices
to approximate their images at $a$. Take a finite set $S$
containing the infinite places, those dividing $m$ and
the exceptional places for the paths, the neighbourhood
and the models of the factorization. Write $z_v=(x_v,y_{i,v})$.
By the chart description in Section~\ref{sec:third-topology}
we may perturb these vectors and paths at $S$ so that
$x_v\ne0$. Relative to the trivialization on $D(x)$ the
prescribed paths there differ by
\eqn{
                         c_v\in H^2(k_v,D_m^d).
}
Shrink the coordinate neighbourhoods so that we may use
the same $c_v$. At infinity we may also apply any positive
real scalar by the weighted action. Indeed along this
orbit the quotient objects are identified by the action.
After this identification the path classes at $a$ vary
locally constantly by the chart description, hence are
constant on $\R_{>0}$.

Take a finite place $w\notin S$. For a uniformizer $\pi$ the map
\eqn{
 (\cO_w^*)^d\to H^2(k_w,D_m^d),\qquad
       (u_i)\longmapsto ((\pi)\cup(u_i))_i
}
is surjective. Indeed $w\nmid m$, so the residue map gives
\eqn{
 H^2(k_w,D_m)\xra{\sim}H^1(\kappa_w,\mu_m)
                   =\kappa_w^*/\kappa_w^{*m}
}
by localization and the cohomological dimension of the
finite residue field $\kappa_w$. The residue of
$(\pi)\cup(u_i)$ is the class of $\bar u_i$ up to sign.
The symbol of two units is zero.
Moreover the map from $H^2(k_w,D_m^d)$ to
$\Hom(H^0(k,(D_m^d)^D),\Q/\Z)$ is surjective by local
duality, since the dual map on invariants is injective.
Choose the residues of the $u_i$ so that the tuple
\eq{\label{eq:third-symbol}
       (c_v)_{v\in S},\qquad ((\pi)\cup(u_i))_i\text{ at }w,
                    \qquad 0\text{ elsewhere}
}
is in the image of $H^2(k,D_m^d)$ by Poitou--Tate
\cite[I, Theorem~4.10(b)]{milneadt}. Here the sign of the
symbol is taken for the change from the $x$-trivialization
to the $y_i$-trivialization.

We use the lattice argument of Lemma~\ref{lem:weighted-density}.
Let $a_0,a_i$ be the weights of $x,y_i$. In choosing the
first coordinate $b$ impose also $b\equiv\pi\bmod\pi^2$
at $w$. The finite conditions still give a translate of a
full lattice. Thus $b$ can be taken integral outside $S$,
in the prescribed finite balls and with
$T^{-a_0}b$ in the prescribed infinite neighbourhoods for
some large $T>0$. Choose a rational integer $q>1$ prime
to $w$ and sufficiently close to $1$ at the finite places
of $S$ to preserve the balls for $b$. Put
\eqn{
                  x=q^N b,\qquad T_N=Tq^{N/a_0}.
}
For $i\le d$ impose $y_i\equiv u_i$ at $w$ and $y_i\equiv1$
at every other prime divisor of $qb$ outside $S$, modulo
the maximal ideals. For all $i$ choose $y_i$ integral
outside $S$ in the prescribed finite balls and satisfying
\eqn{
             y_i=T_N^{a_i}y_{i,v}+O(1)\qquad(v\mid\infty).
}
The errors are bounded independently of $N$ since the
cosets are fixed. Take $N$ sufficiently large.

The resulting rational vector belongs to $U(\cO_{k,S})$.
Translate its global path on $D(x)$ by a class giving
\eqref{eq:third-symbol}. At $S$ this gives the required
approximation. At every prime divisor of $x$ outside $S$
the translated path agrees up to homotopy with the integral
paths on $D(y_i)$ for $i\le d$, by the transition symbol
and $\ord_w(x)=1$. Elsewhere outside $S$ the original path
on $D(x)$ is integral. Translation by a global class does
not change the point in $J_\alpha(U)$. Mapping to $J_a(\mathcal V)$
proves the assertion.
}

\thm{[Weighted projective stacks, cf.~Theorem~\ref{th:intro-joint-three}]\label{th:third-weighted}
Let $\X$ be geometrically integral with finite geometric
fundamental group. Suppose its geometric universal cover is
a product of positive-dimensional weighted projective stacks.
Then
\eqn{
                     \ol{\delta_{3,\X}(\X(k))}=J_3(\X).
}
In particular this holds for every smooth proper geometrically
rationally connected Deligne--Mumford curve over $k$.
}
\pf{
For a split weighted projective line apply
Lemma~\ref{lem:third-coordinates} with $r=d=1$. For a split
weighted projective stack of dimension $r\ge2$ its atlas
$\A^{r+1}\setminus\{0\}$ has trivial third type by complex
comparison with $S^{2r+1}$. Thus the pullback of every
finite $3$-type test to the atlas is constant up to homotopy.
Lift to the atlas by Theorem~\ref{th:joint-torsors}. Use
the vectors in Lemma~\ref{lem:weighted-density} to approximate
this adelic lift at the finite places, and at infinity up
to positive scaling. As in Lemma~\ref{lem:third-coordinates}
the chosen homotopy to the constant test gives integral paths
off a fixed finite set and positive scaling does not change
the projected path classes.

For a finite extension $l/k$ and such a stack $\mathcal P$
over $l$ we have a natural homeomorphism
\eqn{
         J_3(\Res_{l/k}\mathcal P)\xrightarrow{\ \sim\ }
                                      J_3(\mathcal P)
}
with the right hand side taken over $l$. In fact the
evaluation over $l$ gives
$P_3(\Res_{l/k}\mathcal P)\simeq\Res_{l/k}P_3\mathcal P$,
where on the right we take the product over the embeddings
with its Galois action at each finite stage. On geometric
stalks this is the product formula of
Theorem~\ref{th:proper-homotopy}, followed by truncation.
Use Theorem~\ref{th:continuous-type} and base change to $l$,
which on finite tests is adjunction with restriction of scalars.
For these stages global sections agree by adjunction and
local sections are products over the places above $v$,
also integrally at the good places. The same holds for the
charts of the path spaces, giving the homeomorphism and
compatibility with the diagonal. Density on products now
follows by applying Theorem~\ref{th:third-family} successively
to the projections.

If $J_3(\X)$ is nonempty, Theorems~\ref{th:joint-obstruction}
and~\ref{th:universal} give a form of the universal cover
which is a finite \'etale torsor. By Theorem~\ref{th:joint-torsors}
every point of $J_3(\X)$ lifts to a twist of this cover.
The twist has adelic points, hence is a product of Weil
restrictions as above by Corollary~\ref{cor:weighted-products}.
This proves density. For curves use Theorem~\ref{th:rc-pi}
and Propositions~\ref{pr:rc-cover} and~\ref{pr:sc-curve}.
}

\cor{\label{cor:third-towers}
Let $\X$ be obtained from $\Spec k$ by a tower of smooth
proper morphisms with nonempty connected geometric fibres
satisfying~\eqref{eq:cover-fin}. Suppose that each fibre
over a rational object at each step is of one of the
following forms.
\enmt{[(i)]
\item It admits a presentation as in Theorem~\ref{th:positive},
in particular if its geometric universal cover is a product
of positive-dimensional weighted projective stacks.
\item It is a smooth proper retract rational variety, a
compactification as in Theorem~\ref{th:third-homogeneous},
or a finite gerbe over either of these varieties.
}
Then $\delta_{3,\X}$ has dense image. If
$p:\mathcal Y\to\X$ is as in Theorem~\ref{th:third-family}
with~\eqref{eq:rational-fibre-density} on its rational
fibres, then $\delta_{\mathcal Y}$ has dense image.
}
\pf{
Apply Theorems~\ref{th:positive-three}, \ref{th:third-retract}
and~\ref{th:third-homogeneous} to the rational fibres.
Use Theorem~\ref{th:third-family} inductively and then
Corollary~\ref{cor:third-stack-ct}.
}

\cor{\label{cor:third-sections}
Let $\mathcal B$ be as in Theorem~\ref{th:third-stack-product}(a)
with dense diagonal in $J_3(\mathcal B)$. Suppose it contains
a dense open which is a scheme. Let $E$ be a vector bundle
of rank $r+1$ on $\mathcal B$, $r\ge2$, and let
$s_1,\ldots,s_d$ be sections of $\PP(E)\to\mathcal B$,
where $d\le r+2$, in linear general position at the generic
point. Put
\eqn{
        \mathcal W=\PP(E)\setminus\bigcup_{i=1}^d s_i(\mathcal B).
}
Then the diagonal is dense in $J_3(\mathcal W)$ and in
$J_3$ of every finite gerbe over $\mathcal W$.
}
\pf{
Complete the given points to a projective frame over
$k(\mathcal B)$. After shrinking the base this identifies
the complement with a product with $Y=\PP^r\setminus F$,
where $F$ consists of $d$ rational points of the standard
frame. By Theorem~\ref{th:third-retract} the diagonal is
dense in $J_3(Y)$. Apply Theorem~\ref{th:third-stack-product}(a)
under hypothesis {\rm(ii)} with $Y^+=\PP^r$, using purity for
the fundamental group and the Picard and Brauer groups. The geometric fibres
are integral even where the sections coincide.
}

\eg{\label{eg:third-collision}
The conclusion~\eqref{eq:third-family} for $n=3$ can fail
for an open of a projective bundle as in~\eqref{eq:sb-family},
even when all its rational fibres satisfy
\eqref{eq:third-fibre-density}. Take
\eqn{
 p:V=(\PP^2\times\A^1)\setminus(Z_1\cup Z_2)\longrightarrow\A^1,
 \qquad Z_1(t)=[0:0:1],\qquad Z_2(t)=[t:0:1].
}
Each rational fibre is a plane with one or two rational
points deleted. After a linear change of coordinates it
satisfies Lemma~\ref{lem:third-coordinates}, with $r=2$
and all weights one.

Put $M=\mu_2^{\otimes2}$. There is a class
\eqn{
       \alpha\in H^3(V,M),\qquad
       \partial_{Z_1}\alpha=1,\quad\partial_{Z_2}\alpha=-1,
                        \qquad \alpha|_{V_0}=0 .
}
Indeed remove the intersection of the sections, of codimension
three. The two Gysin classes in $H^4(\PP^2\times\A^1,M)$
are equal, by restriction to $t=1$ and the equality of
the classes of the two rational points. Thus the residues
lift by localization and purity. On $V_0$ the class extends
to $\PP^2$ since the Gysin map of a rational point in
degree four is injective by the projective bundle formula.
Subtract the pullback of this extension. Fix a null homotopy
on $V_0$ and view $\alpha$ as a test $a:V\to B^3M$.

Let $u\in V_0(k)$. We claim that the relative components
over $\delta_V(u)$ map onto
\eq{\label{eq:third-collision}
       \Hom(H^0(k,M^D),\Q/\Z)=\Z/2
}
at the test $a$, using the diagonal lift as origin. In
fact, take a tower representing $P_3V$ refining $a$. At each
stage the geometric map on $\pi_3$ to $M$ is surjective.
To see this, in the fibre at $1$ take the complement of a
line through $Z_2(1)$ missing $Z_1(1)$. This gives a punctured
affine plane in $V$ on which the residue of $\alpha$ at
the puncture is $1$, by transversality. Over $\C$ the
restriction therefore gives the nonzero class on $S^3$.
Its map on $\pi_3$ factors through that of every geometric
stage by comparison. Transport to $u$ along a geometric path.
Consequently the map on dual invariants from $H^0(k,M^D)$
is injective at every stage. The claim follows from
Proposition~\ref{pr:joint-three-fibre} and finiteness.
At $a$ the two components remain distinct in $J_a(V)$,
since $V$ is a scheme and the second truncation of the
test is trivial.

Choose the lift with nonzero image in~\eqref{eq:third-collision}.
It lies over $\delta_{3,\A^1}(0)$ since $P\A^1=*$.
If it belonged to $\ol{\delta_{3,V}(V(k))}$, it would be
approximated by points of $V_0(k)$ since $k$ is discrete
in $\Ak$. The inclusion $V_0(\Ak)\to V(\Ak)$ is a closed
embedding, as one sees by imposing $t=0$ also on the integral
models. Over $V_0(\Ak)$ the chosen null homotopy gives a
continuous section of $J_a(V)\to V(\Ak)$ containing the
diagonal image of $V_0(k)$. Its image is closed by
Hausdorffness and at $u$ it gives the zero component.
This is a contradiction. In particular
\eqn{
 \ol{\delta_{3,V}(V(k))}
    \subsetneq\rho_V^{-1}\bigl(\ol{\delta_V(V(k))}\bigr)
       =p_*^{-1}\bigl(\ol{\delta_{3,\A^1}(k)}\bigr).
}
The last equality follows from~\eqref{eq:joint-saturated}
in Theorem~\ref{th:joint-descent} and $P\A^1=*$.

On the other hand, let $\mathcal B=\mathcal P(1,e)$ with
coordinates $x,y$ of weights $1,e$, where $e\ge2$. In
$\PP^2\times\mathcal B$ take the two sections
\eqn{
                    [0:0:1],\qquad [y:0:x^e].
}
The diagonal of their complement is dense at the third
truncation by Theorem~\ref{th:third-weighted} and
Corollary~\ref{cor:third-sections}. Its restriction to
$x\ne0$ is the above $V$ with $t=y/x^e$. The stabilizer
over $x=0$ is $\mu_e$. On removing this fibre the base
becomes $\A^1$, whose diagonal is closed and not dense
in $J_3(\A^1)=\Ak$.
}

\subsection{Complete intersections at the third truncation}

\thm{[Complete intersections, cf.~Theorem~\ref{th:intro-third-ci}]\label{th:third-ci}
After increasing the effective bound $N(d_1,\ldots,d_c)$
in Theorem~\ref{th:ci}, under the hypotheses of that theorem
we have
\eqn{
          \ol{\delta_{j,\mathcal V}(\mathcal V(k))}
                     =J_j(\mathcal V),\qquad j=3,\infty ,
}
for every open $\mathcal V\subseteq\mathcal M$ with complement
of codimension at least two. The same holds after any
succession of finite gerbes and representable finite \'etale
covers of $\mathcal V$.
}

\pf{
We apply the construction in the proof of \cite[Theorem~6.4]{zha26ci}
twice, taking a conic in the space of conics through two points
of $X$. The resulting rational surface gives the surjection on
third homotopy groups in Corollary~\ref{cor:third-density-test}.

We first treat a smooth complete intersection
$X\subset\PP^n_k$ of the given multidegree. Write
$U=X\setminus E$ with $\codim_X E\ge2$, taking $E$ reduced.
For the empty multidegree use Theorem~\ref{th:third-retract}.
Otherwise put
\eqn{
        a=n-c,\qquad i=n+1-\sum_{j=1}^c d_j .
}
We take $a\ge5$. Let $M_{x,x'}$ be the Hilbert scheme of
conics in $X$ through two distinct points $x,x'$. For general
$(x,x')\in X^2$, by Pan's theorem in the form of
\cite[Theorem~4.2 and Remark~4.3]{zha26ci}, it is a smooth
complete intersection in $\PP^{n-2}$ of multidegree
\eqn{
 \left(\coprod_{j=1}^c(1,1,2,2,\ldots,d_j-1,d_j-1,d_j)\right)
                                    \setminus(1,1,2),
}
where we remove the indicated entries with multiplicity.
Its dimension is $m=2i-a-1$. After eliminating the remaining
linear equations write $\mathbf e$ for its multidegree
in $\PP^{n-2c}$. Take $n$ large enough for
Theorem~\ref{th:ci}, for $m\ge3$ and for
\cite[Theorem~6.4]{zha26ci} both for the given multidegree
in $\PP^n$ and, if nonempty, for $\mathbf e$ in $\PP^{n-2c}$.
We use the uniform bound of \cite[Theorem~6.2]{zha26ci}
in each case.

Work first over $\kb$. We claim that for general $(x,x')$
and a general smooth $1$-free conic $C$ on $M=M_{x,x'}$,
the universal conic over $C$,
\eqn{
                 C\xleftarrow{p} S\xrightarrow{g} X ,
}
meets $E$ only over the smooth fibres of $p$. More precisely,
$g^{-1}E$ is finite, and $g$ meets each codimension two
component of $E$ transversely at smooth points away from
the other components. Here a smooth conic $B$ is $1$-free
if $H^1(B,N_{B/X}\otimes\cO_X(-1)|_B)=0$, and similarly on $M$.
Thus the summands of the normal bundle on $\PP^1$ have degrees at
least one. The existence of smooth $1$-free conics follows
from \cite[Theorem~4.4]{zha26ci} applied to $X$ and to $M$,
and is clear for projective space.

We consider also the reducible conics in the incidence
calculation. We may suppose that $x,x'\in U$, that the line
$xx'$ is not contained in $X$, that all smooth conics
through $x,x'$ are $1$-free and that every line through
either point is free. Indeed stratify the reduced incidence
of smooth conics with two distinct marked points into smooth
locally closed subschemes. By generic smoothness, over a
dense open of $X^2$ the evaluation on each stratum is smooth.
Thus for each such conic $B$ the map
\eqn{
        H^0(B,N_{B/X})\longrightarrow
            N_{B/X,x}\oplus N_{B/X,x'}
}
is onto, by taking the differential modulo the tangents
to $B$ at the two points. This gives the assertion on the
summands. The same argument with one marked point on a
line gives nonnegative degrees for its normal bundle.

Take a smooth stratification of $E$ with the open smooth
parts of its codimension two components as top strata.
For smooth $1$-free conics with three marks $x,x',z$,
evaluation at $z$ is smooth by
\cite[Corollary~3.6 and Lemma~3.7]{zha26ci}, since the
other marks vary freely. Impose $z\in Z$ for a stratum
$Z$ and apply generic smoothness to the projection to
$(x,x')$. Thus for general $(x,x')$, in the universal
curve over the open $M^{\rm sm}$ of smooth conics in $M$,
the inverse image of $Z$ is empty or smooth of codimension
$\codim_X Z$. Indeed the incidence with three marks before
imposing $Z$ has dimension $a+2i$, by the normal bundle
calculation, and $m+1=2i-a$.

A singular conic through $x,x'$ consists of two distinct
lines meeting at a point, one through $x$ and the other
through $x'$. A free line varies in a smooth family of
dimension $a+i-3$ by its normal bundle. The family of
ordered pairs of such lines marked at their intersection
is open in the fibre product over $X$ of the two universal
lines. Both maps to $X$ are smooth. Adding marks $x,x'$ on
the respective lines and $z$ on either line, we obtain a
smooth family of dimension
\eqn{
                  2(a+i-2)-a+3=a+2i-1 .
}
Evaluation at $z$ is smooth, as we see by first projecting
to the line carrying $z$ with its marks. Imposing $z\in E$
and taking the fibre over a general $(x,x')$ leaves dimension
at most $2i-a-3=m-2$. Thus the locus in $M$ of singular
conics meeting $E$ has codimension at least two.

Now the universal family of smooth $1$-free conics on $M$
has smooth evaluation to $M$. Hence a general such $C$
avoids this last locus and meets the dense open $M^{\rm sm}$.
Pull the universal curve over
$M^{\rm sm}$ and the inverse images of the strata $Z$ back
by this evaluation. By smoothness the codimensions are
unchanged. By generic smoothness over the parameter space
of $C$, we obtain on $S$ smooth inverse images of the same
codimensions, or empty inverse images. This argument applies
on each component of the parameter space. In particular
$g^{-1}E$ is finite and reduced and avoids the strata of
codimension greater than two.

By flatness and geometric integrality of the generic conic,
$S$ is integral. Its image has dimension two since the conics
are distinct. Let $E_j$ be a component of $E$ of codimension
two. Over $\C$, by Lefschetz and the degree of $E_j$, its
class in $H^4(X,\Z)=\Z h^2$ is a positive multiple of $h^2$,
where $h$ is the hyperplane class. Thus
\eqn{
            [E_j]\cdot g_*[S]>0 .
}
In particular $g(S)$ meets every such component.

We now work over $k$. By Theorem~\ref{th:ci} applied
to the finite gerbes over $X$, simple connectedness of
$\bar X$ and Lemmas~\ref{lem:rc-fin} and~\ref{lem:big-P},
$U$ satisfies~\eqref{eq:property-P}. By
Theorem~\ref{th:joint-density}(iii) we have
\eqn{
                   \ol{\delta_{2,U}(U(k))}=J_2(U).
}
We may assume $J_2(U)\ne\varnothing$.

Recall the choices in \cite[proof of Theorem~6.4,
{\rm(AP1)--(AP6)}]{zha26ci}. For $x\in X(k)$ in prescribed
dense real opens as in {\rm(AP4)}, the second point $x'$
can be chosen in nonempty real opens depending on $x$.
There is no real condition for a totally imaginary field.
For any dense Zariski open $O\subset X^2$ we may further
require
\eqn{
                 x\in\mathrm{pr}_1(O),\qquad x'\in O_x(k)
}
by weak approximation for the second point. For this pair,
{\rm(AP2)--(AP5)} give a smooth complete intersection $M$
with local points everywhere and Zariski dense $k$-points.

The points $x\in U(k)$ satisfying these conditions still
have dense image in $J_2(U)$. Indeed in the proof of
Lemma~\ref{lem:joint-open-parameters} we can move the
local lift by a short path at each real place into the
inverse image of the prescribed dense open, since the
projection of the lift is smooth. The path argument there
preserves the finite test.

Apply the same construction to $M$, which has weak
approximation by {\rm(AP1)} for $\mathbf e$. We may choose
$C$ in the open obtained above. Indeed, with two distinct
marked points this open maps onto a nonempty open of $M^2$
by \cite[Lemma~3.7(ii)]{zha26ci}.
Impose this open condition on the two rational points of
$M$. The conics through them have Zariski dense rational
points by {\rm(AP5)}, so we can take $C$ in the indicated
open. The open conditions used here are defined over $k$,
taking the stratification stable under Galois and shrinking
the opens by their conjugates.

If $M$ is a projective space, take a general plane conic
with a rational point, using linear changes of coordinates
on a fixed split conic.
In either case $C\simeq\PP^1_k$.

Resolve $S$ over $k$ to obtain a smooth projective surface
$W$, without changing the smooth locus. Write $g:W\to X$
for the resulting morphism and put $V=g^{-1}U$. The section
given by $x$ on the smooth fibres gives $w\in V(k)$ over
$x$. We claim that the diagonal is dense in $J_3(V)$.
Indeed, over an open $C^0$ containing the projections of
the finitely many points of $W\setminus V$ we may write
\eqn{
                    W|_{C^0}\simeq\PP^1\times C^0 .
}
The smooth conics have a section, so form a projective
bundle, and the vector bundle is trivial over the semilocal
ring at these projections. Take the birational map
$\PP^2\dashrightarrow\PP^1\times C$ given by two pencils
of lines with distinct centres. Its only contracted line
joins the centres. We may arrange that the image of this
line lies over a point of $C^0(k)$ outside the projections
of $W\setminus V$. Thus the composite $\PP^2\dashrightarrow W$
maps the generic point of each divisor into $V$. Indeed
a divisor mapping over $C\setminus C^0$ still maps there
under $W\to C$, by properness and separatedness. Apply
Theorem~\ref{th:third-retract}.

Finally we show that
\eqn{
                 \pi_3(\bar V,w)\longrightarrow\pi_3(\bar U,x)
}
is onto. Work first on complex points. By general position
$U$ is simply connected and the pair $(X,U)$ is
$3$-connected. Thus
\eqn{
           \pi_4(X,U)\simeq H_4(X,U;\Z)
}
by relative Hurewicz. By excision and the Thom isomorphism
the latter group is generated by small normal four-discs
at the smooth points of the components $E_j$, since strata
of codimension at least three may be discarded in this
degree. Take the discs at points where $g$ meets $E_j$.
Transversality gives a lift of the boundary class of each
disc to $\pi_3(V)$, using the boundary of a small ball in
$W$ at the inverse image. As $\pi_3(X)=0$ by Lefschetz,
these classes generate $\pi_3(U)$. Also $V$ is simply
connected by rationality of $W$ and general position.
Pass to profinite completions by
\cite[Corollary~5.14]{carchedietale} and
\cite[Theorem~3.14]{quick11completion}. This gives the
required injection on characters in
Corollary~\ref{cor:third-density-test}, hence density in
$J_3(U)$.

For $\mathcal V\subseteq\mathcal M$ as in the statement,
suppose $J_3(\mathcal V)$ is nonempty. As in the proof of
Theorem~\ref{th:third-weighted}, Theorems~\ref{th:joint-obstruction}
and~\ref{th:universal} applied to $\mathcal M$ give a form
of its geometric universal cover which is a finite \'etale
torsor. By~\eqref{eq:joint-twists} and
Theorem~\ref{th:joint-truncation} every point of
$J_3(\mathcal V)$ lifts to the restriction of a twist of
this torsor. Such a twist has adelic objects, so by
Lemma~\ref{lem:ci-cover} it is a gerbe of roots of the
hyperplane bundle on an $X$ as above. The inverse image
of $\mathcal V$ is the restriction to an open $U$ as above.
Now use~\eqref{eq:third-saturated} and project to
$\mathcal V$. The assertions for further covers and gerbes
and for $J_\infty$ follow from~\eqref{eq:third-saturated}
and Theorem~\ref{th:joint-truncation}.
}

\subsection{Third homotopy groups and cubic hypersurfaces}

Let $X$ be a smooth projective geometrically integral,
geometrically rationally connected variety over $k$ and
$U=X\setminus E$ with $\codim_X E\ge2$, taking $E$ reduced.
Fix $\kb\hra\C$ and write $H_i$ for integral singular homology. For each
codimension two component of $\bar E$ take a small normal
four-disc at a smooth point away from the other components.
Denote the classes of their boundaries in $\pi_3(U(\C))$
by $b_s$. We omit the base points since $X(\C)$ is simply
connected by \cite[Corollary~4.18]{debarre01}, and so is
$U(\C)$ by general position.

\prop{\label{pr:third-cycles}
There are finitely many morphisms over $\kb$
\eqn{
       u_i:\PP^1\to\bar X,\qquad t_j:T_j\to\bar X
}
with $T_j$ smooth projective surfaces, having the following
properties. Write $a_i$ for the classes of $u_i$ under
$\pi_2(X(\C))\simeq\pi_2(U(\C))$ and let $\eta:S^3\to S^2$
be the Hopf map. We have an exact sequence
\eq{\label{eq:third-cycles}
 0\longrightarrow H^3(\bar X,\Q/\Z(1))
 \longrightarrow\Hom_{\rm cont}(\pi_3(\bar U),\Q/\Z(1))
 \xrightarrow{\rm ev}\prod_{\alpha}\Q/\Z(1),
}
where we evaluate on the images of
\eqn{
        \alpha=a_i\eta,\quad [a_i,a_{i'}]\ (i<i'),\quad b_s .
}
The first group injects into $\prod_j H^3(T_j,\Q/\Z(1))$
by pullback. The same morphisms work for characters of
every finite order.

Let $g:V\to\bar U$ be a morphism of smooth varieties over
$\kb$ with $V(\C)$ simply connected. Then $g$ induces
surjections on the second and
third profinite homotopy groups if and only if
\enmt{[(i)]
\item the image of $H_2(V)$ in $H_2(X)$ contains the
classes of the $u_i$,
\item the image of $H_3(V)$ in $H_3(X)$ contains
$t_{j,*}H_3(T_j)$ for every $j$, and $g_*H_3(V)\subseteq H_3(U)$
contains the classes of all the $b_s$.
}
}

\pf{
Apply Corollary~\ref{cor:cycle-detection} to the identity of $X$.
Let $B\subseteq H_2(X)$ be generated by the classes of the
resulting curves $u_i$. Since $H_1(X)=0$, injectivity in
the corollary gives
\eqn{
 \Hom(H_2(X)/B,\mu_d(\C))=0\qquad(d\ge1)
}
by comparison and universal coefficients. Thus $B=H_2(X)$
by finite generation.
By Tian and Xu \cite[Theorem~1.9]{tx26}, for every $\ell$
the images of the third $\Z_\ell$-homology groups of smooth
projective surfaces over $\kb$ generate that of $\bar X$.
By comparison these groups are the integral homology groups
tensored with $\Z_\ell$. The quotient of $H_3(X)$ by all
the images is finitely generated and vanishes after tensoring
with every $\Z_\ell$, hence is zero. Take finitely many
$t_j$ whose images suffice. By universal coefficients this
gives the assertion on $H^3$, since $\Q/\Z(1)$ is divisible.

General position gives the isomorphism on $\pi_2$. By
Hurewicz the $a_i$ generate $\pi_2(U(\C))$. We have
\eqn{
 H_4(X,U)\longrightarrow H_3(U)\longrightarrow H_3(X)
                 \longrightarrow0 .
}
Indeed we may discard strata of complex codimension at
least three in computing relative homology in degrees
$\le4$. By the Thom isomorphism $H_3(X,U)=0$ and the
four-discs generate $H_4(X,U)$. Moreover Whitehead's
exact sequence \cite{wh50exact} gives
\eqn{
 \Gamma(\pi_2(U(\C)))\longrightarrow\pi_3(U(\C))
                 \longrightarrow H_3(U)\longrightarrow0 .
}
The first map takes the universal quadratic map to
$a\mapsto a\eta$, with cross effect the Whitehead product
up to sign. Thus its image is generated by the indicated
Hopf composites and products, also when $\pi_2$ has torsion.
It follows that the kernel of $\pi_3(U(\C))\to H_3(X)$
is generated by the $\alpha$.

All the spaces in question have finite CW type. For the
simply connected ones the homotopy groups are finitely
generated and the profinite homotopy groups are their
completions by \cite[Corollary~5.14]{carchedietale} and
\cite[Theorem~3.14]{quick11completion}. Taking finite order
characters and using comparison gives~\eqref{eq:third-cycles}.
For $g$ we may likewise check surjectivity before completion.
Conditions {\rm(i)} and {\rm(ii)} say exactly that $g_*$
is surjective on $H_2$ and $H_3$, respectively. Equivalently
it is surjective on $\pi_2$ and $\pi_3$ by Hurewicz and the
two Whitehead sequences, since $\Gamma$ preserves surjections.
}

We give two applications to Theorem~\ref{th:third-sources}.

\cor{[cf.~Theorem~\ref{th:intro-third-sources}]\label{cor:third-degrees}
Let $U\subseteq X$ be as in Proposition~\ref{pr:third-cycles}
and $U^0\subseteq U$ a dense open. For each $x\in U^0(k)$
suppose given finitely many proper dominant generically finite
morphisms $g_i:V_i\to U$ over $k$ of degrees $d_i$ from
smooth geometrically integral varieties. Suppose the
topological fundamental group of $V_i(\C)$ has finite
order $m_i$ and there is
$v_i\in V_i(k)$ over $x$ such that
\eqn{
 \rho_{V_i}^{-1}(\delta_{2,V_i}(v_i))
                        \subseteq\ol{\delta_{3,V_i}(V_i(k))}.
}
If
\eqn{
                 \gcd(\abs{C_U^+},m_1d_1,\ldots,m_sd_s)=1
}
at each $x$, then~\eqref{eq:third-sources} holds for
$(\X,\mathcal U)=(U,U^0)$. In particular we have
Theorem~\ref{th:intro-third-sources}.
}
\pf{
Fix a prime $\ell\mid\abs{C_U^+}$. At each $x$ take $i$ with
$d=m_i d_i$ prime to $\ell$. The composite
\eqn{
 h:\widetilde{V_i(\C)}\longrightarrow V_i(\C)
                            \xrightarrow{g_i} U(\C)
}
from the universal cover is proper of degree $d$. Its image
on integral homology contains $d H_j(U)$ for all $j$.
Indeed use pullback in cohomology with compact supports,
Poincar\'e duality and
the projection formula with the fundamental class. Properness
gives the pullback with compact supports and the pushforward
of the locally finite fundamental class is $d[U]$.

By Hurewicz the image on $\pi_2$ contains $d\pi_2$.
Hence on the image of Whitehead's quadratic functor in
$\pi_3$ it contains the multiples by $d^2$, since
$(d a)\eta=d^2(a\eta)$. The Whitehead sequence in
the proof of Proposition~\ref{pr:third-cycles} gives
\eqn{
 d^3\pi_3(U(\C))\subseteq h_*\pi_3(\widetilde{V_i(\C)})
                       =g_{i,*}\pi_3(V_i(\C)).
}
Indeed after multiplication by $d$ we can lift the homology
class, and multiplication by $d^2$ suffices for the difference.
By naturality of comparison, a character in $\ker g_i^*$
vanishes on the displayed image. Since $\pi_3(U(\C))$
has dense image in $\pi_3(\bar U)$, the kernel on $C_U$
is killed by $d^3$, hence lies in its prime-to-$\ell$
subgroup. The intersection of these subgroups with $C_U^+$
is zero as $\ell$ varies. Apply Theorem~\ref{th:third-sources},
taking the given point $x:\Spec k\to U$ if $C_U^+=0$.
For $U=X$ and $V_i$ smooth projective retract rational,
simple connectedness follows from unirationality and
\cite[Corollary~4.18]{debarre01}, and density follows from
Theorem~\ref{th:third-retract}.
}

\cor{\label{cor:third-curves}
Suppose that $H^3(\bar X,\Q/\Z(1))^\Gamma=0$, e.g.,
$H_3(X)=0$. Let $a_1,\ldots,a_s$ generate a subgroup of
$H_2(X)$ of finite index prime to $\abs{C_X^+}$ and let
$U^0\subseteq X$ be a dense open.
Suppose that through each $x\in U^0(k)$ there are morphisms
from $\PP^1_k$ to $X$ of classes $a_i$ and $a_i+a_j$ for
$i<j$, each taking a rational point to $x$. Then
\eqref{eq:third-sources} holds for $(X,U^0)$. In particular
if the diagonal is dense in $J_2(X)$ it is dense in $J_3(X)$.
}
\pf{
For each indicated class $a$ take the subgroup of $C_X$
annihilating $a\eta$, using Hurewicz. Let $\chi\in C_X^+$
belong to all these subgroups. By the quadratic identity
\eqn{
        (a_i+a_j)\eta-a_i\eta-a_j\eta=\pm[a_i,a_j]
}
it kills the Hopf composites of all classes in the subgroup
generated by the $a_i$. If $m$ is its index, then for every
$b\in H_2(X)$ we have $m^2\chi(b\eta)=\chi((mb)\eta)=0$.
Hence $\chi(b\eta)=0$ by coprimality. By~\eqref{eq:third-cycles}
with $U=X$ the character comes from
$H^3(\bar X,\Q/\Z(1))^\Gamma$, so $\chi=0$.
The subgroup attached to $a$ is the kernel of restriction
along any given map of class $a$, since $\eta$ generates
$\pi_3(\PP^1(\C))$. Apply Theorems~\ref{th:third-weighted}
and~\ref{th:third-sources}.
}

We apply Proposition~\ref{pr:third-cycles} to cubic
hypersurfaces and their finite gerbes.

Let $X\subset\PP^{a+1}_k$ be a smooth cubic hypersurface of
dimension $a\ge3$. Let $U=X\setminus E$ with $E$ reduced
and $\codim_X E\ge2$.
Write $h=\cO_X(1)$. We shall prove that prescribing the
global section and the local paths up to the third truncation
imposes no further condition on the closure of $U(k)$.

\thm{[Cubic hypersurfaces, cf.~Theorem~\ref{th:main-ci}]\label{th:cubic-third}
Let $\mathcal M\to U$ be a composite of finite gerbes and
representable finite \'etale covers, possibly the identity.
For $i=2,3$ write $p_i:J_i(\mathcal M)\to U(\Ak)$ for the
projection. Then
\eq{\label{eq:cubic-third}
 \ol{\delta_{i,\mathcal M}(\mathcal M(k))}
                =p_i^{-1}\bigl(\rescl{U(k)}\bigr).
}
In particular $\mathrm{CT}(X/k)$ is equivalent to
\eqref{eq:property-P} for $X$. Both hold if $a\ge15$,
or if $k$ is totally imaginary and $a\ge10$.
}

We construct a rational variety over $k$ giving simultaneously
a splitting on Picard groups and a surjection on third
geometric homotopy groups.

\lemm{\label{lem:cubic-pointed}
For $u\in U(k)$ there are a smooth projective $k$-rational
fourfold $W$, a birational map $j:\PP^4\dashrightarrow W$
and a morphism $g:(W,w)\to(X,u)$ with $w\in W(k)$ such
that, for $V=g^{-1}U$,
\enmt{[(i)]
\item $\codim_W(W\setminus V)\ge2$ and $j$ maps the generic
point of each prime divisor of $\PP^4$ into $V$,
\item $\Z\to\Pic\bar W$, $1\mapsto g^*h$, has a
$\Gamma_k$-equivariant retraction,
\item $g_*:\pi_3(\bar V,w)\to\pi_3(\bar U,u)$ is surjective
for the profinite \'etale homotopy groups.
}
}

\pf{
First let $a=3$. We use Koll\'ar's secant construction
\cite[Theorem~1 and Lemma~15]{kol02cubic}. Since $X$ is
unirational over $k$, take general $p,q\in X(k)$. For
$r\in X$ write $H_r=T_rX$, $S_r=X\cap H_r$. The tangent
sections $S_p,S_q$ are rational cubic surfaces with a single
ordinary double point, as in the proof of
Theorem~\ref{th:cubic-gerbes}. The third intersection of a
secant with $X$ gives a dominant rational map
\eqn{
             f:S_p\times S_q\dashrightarrow X .
}
Denote by $\iota_z$ the third intersection involution from
$z\in X$. It is birational for every $z$ since projection
from $z$ has separable degree two.

We specify the resolution $f:W_0\to X$. On the open of the
Grassmannian of lines with distinct intersections $x,y$
with $H_p,H_q$, these intersections give coordinates in
$H_p\times H_q$. Restricting the cubic to the line through
$x\in S_p,y\in S_q$ gives
\eqn{
                     st(As+Bt)
}
in homogeneous coordinates $[s:t]$ with endpoints $x,y$.
Thus $A=B=0$ cuts out the Fano surface of lines on $X$
on this open. We work near its generic point, where
$x\ne p$, $y\ne q$. This surface is smooth and geometrically
integral \cite[\S10]{cg72cubic}. Blowing it up resolves $f$
there, and the exceptional line maps isomorphically onto
the corresponding line of $X$ by $[A:B]\mapsto[-B:A]$.
Complete the resolution preserving this open and the
smooth locus where $f$ was defined.

We check that a general fibre of $f$ is geometrically
integral. Fix general $q,z$ and take $z=[1:0]$ with
$H_q=(t=0)$. Write the cubic and the equation of $H_p$ as
\eqn{
 t^2L(v)+tQ(v)+C(v)=0,\qquad \ell(t,v)=0.
}
On $S_q$ we have $\iota_z([0:v])=[-Q(v):L(v)v]$.
A model of the fibre in $H_q$ is
\eqn{
         C(v)=0,\qquad L(v)\ell(0,v)-Q(v)\ell(z)=0 .
}
Indeed on the open of distinct intersections the first
point of the secant is $\iota_z([0:v])$. At the six points
$L=Q=C=0$ the differentials are independent, by the
tangent calculation in Theorem~\ref{th:cubic-gerbes},
and $\ell(z)\ne0$. Elsewhere vary $p$. We may avoid $q$
on the curve and take $p$ outside the closure of
$\iota_z(S_q)$. At a point of the incidence
$\iota_z(y)\in H_p$ the derivative with respect to $p$
is then nonzero. Indeed at a general $p$ the Gauss map
has full rank and the tangent hyperplane to its image
is the hyperplane corresponding to $p$. Generic smoothness
gives smoothness of the curve away from the six points too.
It is geometrically connected by the complete intersection
theorem. Hence it is geometrically integral. The complement
of the open of distinct intersections in $W_0$ has dimension
at most three, and so contributes no component to a general
fibre, which is smooth of pure dimension one. These open
conditions hold for general $p,q$ and then general $z$.

Fix a birational map $\PP^4\dashrightarrow W_0$. For a
general $w\in W_0(k)$ put $z=\iota_u(f(w))$. Then $z$ is
general in $X$, and $\iota_z(f(w))=u$. Blow up the smooth
fibre over $z$ and resolve the remaining indeterminacy of
$\iota_z f$, preserving the smooth domain of definition.
Write $g:W\to X$ for the result, and $j$ for the induced
birational map from $\PP^4$. We keep the point $w$.
In the chart $t=1$ at $z$ the involution is given by
\eqn{
        [-L(v)-Q(v):L(v)v]=[C(v):L(v)v].
}
Since $L=-Q-C$ on $X$, on every exceptional plane of the
blowup over $z$ we get the system
\eqn{
               [C(v):-Q(v)v],\qquad L(v)=0 .
}
It maps the plane birationally onto $S_z$ and has the six
directions of the lines through $z$ as base points.
A general line in the plane thus has degree three for
$g^*h$. On the other hand the exceptional line over a
general member $M$ of the Fano surface has degree two for
$g^*h$. Indeed $\iota_z$ maps $M$ birationally to the
residual conic in $\langle z,M\rangle$, smooth for general
$z,M$ by generic smoothness for projection from a line.
Both computations take place on the open preserved in the
resolution, since the general line in the exceptional plane
avoids the six directions and a general $M$ misses the six
lines through $z$. Both parameter spaces are geometrically
integral over $k$ by the assertion on the fibre of $f$ and
geometric integrality of the Fano surface. The degree of a
geometric line bundle on the members of either family is
constant after shrinking. Taking degrees therefore gives
$\Gamma_k$-invariant homomorphisms
\eqn{
 \lambda_3,\lambda_2:\Pic\bar W\to\Z,\qquad
           \lambda_3(g^*h)=3,\qquad\lambda_2(g^*h)=2 .
}
Thus $\lambda_3-\lambda_2$ is the required retraction.

We verify (i). No line on $X$ through a general $z$ meets
$E$. In fact through a given point the directions of the
lines are cut out in a plane by a conic and a cubic. Where
the conic is nonzero they have no common component, since
otherwise the tangent cubic surface is reducible and $X$
contains a plane, contrary to $\Pic\bar X=\Z h$.

The conic vanishes identically only where the differential
of the finite Gauss map is zero. This locus is finite, since the
restriction of a finite morphism to an integral curve is
nonconstant and in characteristic zero has nonzero differential
at the generic point. Even there the lines sweep out at most
a surface.
Since $\dim E\le1$ the assertion follows.

For $f$ on $W_0$ and on the domain of the rational map
from $\PP^4$, only finitely many prime divisors have image
of codimension at least two, by generic smoothness.
Choose a geometric point $r$ of each such image. For general
$z$ we have
\eqn{
                     \iota_z(r)=\iota_r(z)\in X\setminus E .
}
A divisor mapping onto a surface cannot be mapped into $E$
by the involution either. Indeed $\iota_z$ is an isomorphism
off $S_z$ and contracts $S_z$ to $z\notin E$.

The first exceptional divisor above $z$ dominates $S_z$.
All remaining indeterminacy lies above the six lines or
their directions on the exceptional planes. Its image
under the resolution is contained in these lines, by
closedness of incidence with the line through $z$, whose
direction is defined after the first blowup. This proves (i).

Fix an embedding $\kb\hra\mathbb C$ and use integral singular
homology. We show first that $H_3(W)\to H_3(X)$ is onto.
Take a general smooth ample curve $D$ on the Fano surface
avoiding the six lines through $z$ viewed as points of the
surface. The cylinder map
\eqn{
                    H_1(D,\Z)\longrightarrow H_3(X,\Z)
}
is onto. Indeed weak Lefschetz gives surjectivity on $H_1$
to the Fano surface and the homomorphism on lattices of the
Abel--Jacobi isomorphism is the cylinder map by Clemens and
Griffiths \cite[(2.7), (4.3) and Theorem~11.19]{cg72cubic}.
There is no torsion in $H_3(X,\Z)$ by Lefschetz in degree
two, universal coefficients and Poincar\'e duality.

The family of exceptional lines of $W_0$ above the general
members of $D$ maps by $g$ to the family of residual conics.
Resolve its closure in $W$ to obtain a smooth projective
surface $T$ with maps $b:T\to D$, $a:T\to W$. Then
$(b,ga)_*[T]$ is the conic correspondence with multiplicity
one. Its cylinder map factors through $g_*H_3(W)$, since on
identifying $H_1(D,\Z)$ with $H^1(D,\Z)$ it is the composite
\eqn{
 H^1(D,\Z)\xrightarrow{b^*}H^1(T,\Z)
 \xrightarrow{\mathrm{PD}}H_3(T,\Z)
 \xrightarrow{a_*}H_3(W,\Z)\xrightarrow{g_*}H_3(X,\Z),
}
where $\mathrm{PD}$ denotes Poincar\'e duality.
The sum of the line and conic correspondences is the
restriction to $D\times X$ of the family of planes
$\langle z,M\rangle$ in $D\times\PP^4$. There is no
vertical surface component since $X$ contains no plane.
Its component in $H^1(D,\Z)\otimes H^3(X,\Z)$ is zero
since $H^3(\PP^4,\Z)=0$. Thus the two cylinder maps are
opposites, giving the asserted surjectivity.

For each geometric component of $E$ of codimension two
fix a smooth point $e$ away from the other components.
We may further require $g$ to be smooth at a point above
each $e$. Indeed for general $z$ the point
$\iota_z(e)=\iota_e(z)$ belongs to the open over which $f$
is smooth, and $\iota_z$ is an isomorphism near that point.

For $a>3$ take a general linear $\PP^4$ over $k$ through $u$.
Its section $X'$ is smooth by Bertini and meets $E$ properly.
It meets every geometric component of codimension two
transversely at general points of the intersection. Apply
the construction to $X'$ with $E\cap X'$, choosing the $e$
among these transverse points, and compose with $X'\hra X$.
Then (i) and (ii) still hold, and $H_3(X)=0$ by Lefschetz.

We verify the conditions of Proposition~\ref{pr:third-cycles}.
Take the four-discs there at the points $e$.
For $a>3$ transversality gives
\eqn{
           T_eX'/T_e(E\cap X')\xra{\sim}T_eX/T_e E .
}
We can thus take the discs
in $X'$ and lift them by a local analytic section of the
smooth map to $X'$ near the chosen preimage of $e$.
For $a=3$ take $X'=X$. Thus all the $b_s$ lift. Also
$H_3(V)\to H_3(W)$ is onto by (i) and general position.
This proves the condition on $H_3$. The curves of degrees
two and three give surjectivity on $H_2(W)\to H_2(X)=\Z$,
hence on $H_2(V)\to H_2(X)$ by codimension. Finally $V(\C)$
is simply connected by rationality of $W$ and (i).
This proves (iii).
}

\pf{[Proof of Theorem~\ref{th:cubic-third}]
By~\eqref{eq:joint-saturated} and~\eqref{eq:third-saturated}
it suffices to prove the formula for $U$. For each $u\in U(k)$
take $g,V,w$ as in Lemma~\ref{lem:cubic-pointed}. By (i)
and Theorem~\ref{th:third-retract} the diagonal is dense
in $J_3(V)$ and hence in $J_2(V)$.

Let $Z\to U$ be the frame bundle of $h$. We have
$\Pic\bar U=\Z h$, $\Br\bar U=0$ and $\pi_1^{\et}(\bar U)=1$
by Lefschetz, Kummer and purity. Thus $Z$ is a universal
torsor and $\bar Z$ satisfies~\eqref{eq:trivial-Y} by
Lemma~\ref{lem:pic-atlas} and purity. By Kummer and
Theorem~\ref{th:continuous-type} we have $P_2 Z=*$.
Theorem~\ref{th:joint-torsors} and Hilbert 90 give a
continuous surjection
\eqn{
                Z(\Ak)=J_2(Z)\longrightarrow J_2(U).
}
Let $T$ be the torus with character group $\Pic\bar W$.
Take the universal $T$-torsor on $W$ trivialized at $w$,
and write $R$ for its restriction to $V$. Indeed line
bundles rigidified at $w$ have no automorphisms, so the
bundles of a geometric basis and their tensor products give
the descent datum. Since $W$ is smooth projective rational,
$\bar W$ is simply connected with trivial Brauer group.
By Lemma~\ref{lem:pic-atlas} the geometric universal torsor
satisfies~\eqref{eq:trivial-Y}. By (i) and purity the same
holds for $\bar R$. Thus $P_2R=*$ and $J_2(R)=R(\Ak)$,
as for $Z$.

Pushing out $R$ by the character $g^*h:T\to\Gm$ gives
$g^*Z$, by the type, constancy of the geometric units on
$V$ and Hilbert 90. By (ii) this character has a section
over $k$. In the commutative diagram
\eqn{
 \xymatrix{
 R_w(\Ak)\ar[r]\ar[d]&J_2(R)\ar[r]\ar[d]&J_2(V)\ar[d]\\
 Z_u(\Ak)\ar[r]&J_2(Z)\ar[r]&J_2(U)
 }
}
the left vertical map is thus surjective. It follows that
the image of $Z_u(\Ak)$ in $J_2(U)$ lies in the image of
$J_2(V)$, hence in the closure of the diagonal.

The map $Z(\Ak)\to U(\Ak)$ is open since the line bundle
is locally trivial and integral frames exist over every
integral point outside the fixed bad places. Therefore
all frames above $\rescl{U(k)}$ are in the closure of
the union of the $Z_u(\Ak)$. This proves~\eqref{eq:cubic-third}
for $i=2$, the reverse inclusion being clear by continuity.

At $u$ the character group of
Corollary~\ref{cor:third-density-test} is
\eqn{
 \varinjlim_i H^0(k,M_i^D)
     =\Hom_{\rm cont}
           \bigl(\pi_3(\bar U,u),\Q/\Z(1)\bigr)^{\Gamma_k}.
}
Indeed a continuous character factors through a finite
stage and invariance can be checked at a later stage since
its orbit is finite, as in Theorem~\ref{th:third-finite}.
The same holds at $w$. By (iii) pullback is injective.
By Proposition~\ref{pr:joint-three-fibre} the map on the
components of the homotopy fibres is surjective, hence also
on the fibres of $\rho$ over the diagonal points. Thus the
closure in $J_3(U)$ contains the whole fibre over $\delta_U(u)$.
Since $\rho_U$ is open by Theorem~\ref{th:third-topology},
these fibres for all $u$ are dense over the closure of
$\delta_U(U(k))$. This gives the formula for $i=3$.

Finally $\Br X=\Br_0 X$. If $\mathrm{CT}(X/k)$ holds,
Zhang \cite[Theorem~5.10]{zha26dp} gives
$\rescl{U(k)}=U(\Ak)$ for all the indicated opens.
By~\eqref{eq:cubic-third} with $\mathcal M=U$ and $i=2$,
the diagonal is dense in $J_2(U)$. Every geometrically
connected finite \'etale cover of $X$ is trivial by
Lefschetz. Every open of a finite gerbe over $X$ is pulled
back from an open of $X$, with the same codimension of
the complement. Applying Theorem~\ref{th:joint-density}(iii)
to each $U$ proves~\eqref{eq:property-P}.
Conversely take the identity cover and gerbe and $U=X$.
For the dimension bounds use \cite[Corollary~1]{skinner97}
and \cite[Theorem~1.3]{tianzhang18}, respectively, when
$X(\Ak)\ne\varnothing$.
}

\begingroup
\raggedbottom
\bibliographystyle{amsalpha}
\bibliography{unibib}
\endgroup
\end{document}

%% file: preamble.tex
\usepackage{amsmath,amscd,amssymb,amsthm}
\usepackage{enumerate,mathrsfs,euscript}
\usepackage{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{url,graphicx,ifthen}
\usepackage[all]{xy}
\xyoption{2cell}
\UseAllTwocells
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{refcount,zref-user,zref-abspage}
\usepackage{booktabs,microtype}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{corollary}[equation]{Corollary}
\newtheorem{conjecture}[equation]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{remark}[equation]{Remark}
\newtheorem{example}[equation]{Example}
\newtheorem{construction}[equation]{Construction}
\newtheorem{notation}[equation]{Notation}
\newtheorem{question}[equation]{Question}

\newcommand{\thm}[1]{\begin{theorem}#1\end{theorem}}
\newcommand{\lemm}[1]{\begin{lemma}#1\end{lemma}}
\newcommand{\eg}[1]{\begin{example}#1\end{example}}
\newcommand{\prop}[1]{\begin{proposition}#1\end{proposition}}
\newcommand{\defi}[1]{\begin{definition}#1\end{definition}}
\newcommand{\cor}[1]{\begin{corollary}#1\end{corollary}}
\newcommand{\conj}[1]{\begin{conjecture}#1\end{conjecture}}

\newcommand{\pf}[1]{\begin{proof}#1\end{proof}}

\input{./def.tex}
\let\rank\rk
\renewcommand{\rk}[1]{\begin{remark}#1\end{remark}}

%% file: def.tex
\newcommand{\A}{\mathbf A}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\N}{\mathbf N}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\cA}{\mathcal A}

\newcommand{\cO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\cZ}{\mathcal Z}
\DeclareMathOperator{\Br}{Br}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\Cor}{Cor}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\ev}{ev}

\newcommand{\nr}{\mathrm{nr}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\PP}{\mathbf P}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\abs}[1]{\lvert#1\rvert}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Fun}{Fun}
\newcommand{\Set}{{\sS\tu{et}}}
\newcommand{\Cat}{{\sC\tu{at}}}
\newcommand{\Sch}{{\sS\tu{ch}}}
\newcommand{\Esp}{{\sE\tu{sp}}}
\newcommand{\Chp}{{\sC\tu{hp}}}
\newcommand{\bDel}{{\mathbf{\Delta}}}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\bfA}{\mathbf A}%
\newcommand{\sA}{\mathscr A}
\newcommand{\sB}{\mathscr B}
\newcommand{\sC}{\mathscr C}
\newcommand{\sD}{\mathscr D}
\newcommand{\sE}{\mathscr E}
\newcommand{\sF}{\mathscr F}
\newcommand{\sH}{\mathscr H}
\newcommand{\sM}{\mathscr M}
\newcommand{\sQ}{\mathscr Q}
\newcommand{\sP}{\mathscr P}
\newcommand{\sS}{\mathscr S}
\newcommand{\sT}{\mathscr T}
\newcommand{\La}{\Lambda}
\newcommand{\lam}{\lambda}%
\newcommand{\ep}{\epsilon}%
\newcommand{\tm}{\times}%
\newcommand{\wt}{\widetilde}
\newcommand{\bu}{\bullet}
\newcommand{\ra}{\rightarrow}
\newcommand{\xra}{\xrightarrow}
\newcommand{\hra}{\hookrightarrow}
\newcommand{\mpt}{\mapsto}
\newcommand{\tu}[1]{\text{\upshape #1}}
\newcommand{\op}{{op}}
\newcommand{\liset}{\tu{lis-\'et}}
\newcommand{\cart}{\tu{cart}}
\newcommand{\Cech}{{\v{C}ech}}
\newcommand{\obs}{\tu{obs}}
\newcommand{\tor}{\tu{tor}}
\newcommand{\etBr}{{\et, {\Br}}}
\newcommand{\XA}{X(\bfA_k)}
\newcommand{\YA}{Y(\bfA_k)}
\newcommand{\Xk}{X(k)}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{%
   <5>wncyr5%
   <6>wncyr6%
   <7>wncyr7%
   <8>wncyr8%
   <9>wncyr9%
   <10>wncyr10%
   <11>wncyr10%
   <12>wncyr6%
   <14>wncyr7%
   <17>wncyr8%
   <20>wncyr10%
   <25>wncyr10}{}
\DeclareMathAlphabet{\cyrille}{U}{wncy}{m}{n}
\def\Sha{\cyrille X}

\newcommand{\eq}[1]{\begin{equation}#1\end{equation}}
\newcommand{\eqn}[1]{\begin{equation*}#1\end{equation*}}

\newcommand{\al}[1]{\begin{align}#1\end{align}}
\newcommand{\aln}[1]{\begin{align*}#1\end{align*}}
\newcommand{\algn}[1]{\begin{aligned}#1\end{aligned}}
\newcommand{\spl}[1]{\begin{split}#1\end{split}}
\newcommand{\cs}[1]{\begin{cases}#1\end{cases}}

\newcommand{\pmt}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\ary}[1]{\begin{array}#1\end{array}}

\newcommand{\enmt}[1]{\begin{enumerate}#1\end{enumerate}}

\makeatletter
\def\citet@url@sp{https://stacks.math.columbia.edu/}
\def\citet@bib@sp{sp}
\def\citet@url@kd{https://kerodon.net/}
\def\citet@bib@kd{kerodon}
\newcommand{\citet@tag}[2]{\href{#2tag/#1}{#1}}
\newcommand{\citet@taglist}[2]{%
 \def\@citet@e{}%
 \def\@citet@tag@n{0}
 \@for\@citet@tag:=#1\do{%
  \edef\@citet@tag@n{\the\numexpr\@citet@tag@n + 1}%
 }%
 \def\@citet@tags{%
  \def\@citet@tag@i{0}%
  \@for\@citet@tag:=#1\do{%
   \edef\@citet@tag@i{\the\numexpr\@citet@tag@i + 1}%
   \ifthenelse{\@citet@tag@i > 1}{
    \ifthenelse{\@citet@tag@i = \@citet@tag@n}{
     \citet@seplast%
    }{%
     \citet@sep%
    }%
   }{}%
   \citet@entry{\@citet@tag}{#2}%
  }%
 }%
 \ifthenelse{\@citet@tag@n > 1}{
  \def\@citet@Tag{Tags}%
 }{%
  \def\@citet@Tag{Tag}%
 }%
 \@citet@Tag~\@citet@tags
}
\newcommand{\citet@sep}{, }
\newcommand{\citet@seplast}{ and }
\newcommand{\citet@entry}[2]{\citet@tag{#1}{#2}}
\let\@old@cite\cite
\renewcommand{\cite}[2][]{%
 \def\@citet@detail{\citet@taglist{#1}{\@citet@url}}%
 \ifthenelse{\equal{#2}{sp}}{%
  \def\@citet@url{\citet@url@sp}%
  \def\@citet@bib{\citet@bib@sp}%
 }{\ifthenelse{\equal{#2}{kd}}{%
  \def\@citet@url{\citet@url@kd}%
  \def\@citet@bib{\citet@bib@kd}%
 }{
  \def\@citet@detail{#1}%
  \def\@citet@bib{#2}%
 }}%
 \ifthenelse{\equal{#1}{}}{%
  \@old@cite{\@citet@bib}%
 }{%
  \@old@cite[\@citet@detail]{\@citet@bib}%
 }%
}
\makeatother

%% file: unibib.bib
@article{bpps24,
 author={Berg, Jennifer and Pagano, Carlo and Poonen, Bjorn and Stoll, Michael and Triantafillou, Nicholas and Viray, Bianca and Vogt, Isabel},
 title={{Brauer--Manin} obstructions requiring arbitrarily many {Brauer} classes},
 journal={Bull. Lond. Math. Soc.}, volume={56}, number={5}, year={2024},
 pages={1587--1604}, doi={10.1112/blms.12999},
 url={https://math.mit.edu/~poonen/papers/many_brauer.pdf}
}

@book{cts21,
 author={Colliot-Th{\'e}l{\`e}ne, Jean-Louis and Skorobogatov, Alexei N.},
 title={The {Brauer--Grothendieck} Group},
 series={Ergebnisse der Mathematik und ihrer Grenzgebiete. 3. Folge},
 volume={71}, publisher={Springer}, address={Cham}, year={2021},
 doi={10.1007/978-3-030-74248-5}
}

@article{hw16,
 author={Harpaz, Yonatan and Wittenberg, Olivier},
 title={On the fibration method for zero-cycles and rational points},
 journal={Ann. of Math. (2)}, volume={183}, number={1}, year={2016},
 pages={229--295}, doi={10.4007/annals.2016.183.1.5},
 url={https://arxiv.org/abs/1409.0993}
}

@article{hww22,
 author={Harpaz, Yonatan and Wei, Dasheng and Wittenberg, Olivier},
 title={Rational points on fibrations with few non-split fibres},
 journal={J. Reine Angew. Math.}, volume={791}, year={2022},
 pages={89--133}, doi={10.1515/crelle-2022-0042},
 url={https://arxiv.org/abs/2109.03547}
}

@misc{llz26,
 author={Liang, Yongqi and Liu, Xingyu and Zhang, Hui},
 title={Unramified {Brauer} groups of symmetric products and the {Brauer--Manin} obstructions},
 year={2026}, note={Preprint, arXiv:2601.06872v2, 22 April 2026},
 url={https://arxiv.org/abs/2601.06872}
}

@misc{cz26,
 author={Cao, Yang and Zhou, Lin},
 title={{Brauer--Manin} obstruction for symmetric powers},
 year={2026}, note={Preprint, 16 October 2026, arXiv:2610.23430v1},
 url={https://arxiv.org/abs/2610.23430}
}

@misc{dem26,
 author={Demeio, Julian L.},
 title={Solvable descent and the {Grunwald} problem for solvable groups},
 year={2026}, note={Preprint, arXiv:2604.18099v3, 23 December 2026},
 url={https://arxiv.org/abs/2604.18099v3}
}

@article{hw20homogeneous,
 author={Harpaz, Yonatan and Wittenberg, Olivier},
 title={Z\'ero-cycles sur les espaces homog\`enes et probl\`eme de {Galois} inverse},
 journal={J. Amer. Math. Soc.}, volume={33}, number={3},
 year={2020}, pages={775--805}, url={https://arxiv.org/abs/1802.09605}
}

@article{ghs,
  author={Graber, Tom and Harris, Joe and Starr, Jason},
  title={Families of rationally connected varieties},
  journal={J. Amer. Math. Soc.}, volume={16}, number={1}, year={2003},
  pages={57--67}, doi={10.1090/S0894-0347-02-00402-2}
}

@article{borovoi,
  author={Borovoi, Mikhail},
  title={The {Brauer--Manin} obstructions for homogeneous spaces with connected or abelian stabilizer},
  journal={J. Reine Angew. Math.}, volume={473}, year={1996},
  pages={181--194}
}

@misc{kerodon,
  author       = {Jacob Lurie},
  title        = {Kerodon},
  howpublished = {\url{https://kerodon.net}},
  year         = {2026},
}

@misc{sp,
 author={The {Stacks Project Authors}},
 title={The {Stacks Project}},
 howpublished={\url{https://stacks.math.columbia.edu}},
 year={2026}
}

@misc{nr22,
 author={Nakahara, Masahiro and Roven, Samuel},
 title={Weak approximation on {Ch\^atelet} surfaces},
 year={2022}, eprint={2206.10556}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/2206.10556}, note={Preprint}
}

@misc{sko13notes,
 author={Skorobogatov, Alexei N.},
 title={Arithmetic geometry: rational points},
 year={2013}, note={Lecture notes, 10 December 2013},
 url={https://www.ma.imperial.ac.uk/~anskor/arith_geom_files/TCCnotes.pdf}
}

@misc{wxz25,
 author={Wei, Dasheng and Xu, Jie and Zhu, Yi},
 title={Strong approximation for the intersection of two quadrics},
 year={2025}, eprint={2412.01144}, archivePrefix={arXiv},
 note={Preprint, version 3, 6 November 2025},
 url={https://arxiv.org/abs/2412.01144v3}
}

@article{chenzhang24,
 author={Chen, Sheng and Zhang, Ziyang},
 title={Weak approximation of symmetric products and norm varieties},
 journal={Bull. Lond. Math. Soc.}, volume={56}, number={5}, year={2024},
 pages={1734--1747}, doi={10.1112/blms.13023}
}

@misc{tx26,
 author={Tian, Zhiyu and Xu, Zheng},
 title={Integral {Tate} conjecture for one-cycles and local-global principle
        for rationally connected varieties},
 year={2026}, note={Preprint, arXiv:2612.03876v1},
 url={https://arxiv.org/abs/2612.03876v1}
}

@misc{lh23stackbm,
 author={Lv, Chang and Wu, Han},
 title={The {Brauer--Manin} obstruction on algebraic stacks},
 year={2026},
 note={arXiv:2306.14426v4},
 url={https://arxiv.org/abs/2306.14426v4}
}

@misc{wl24stackdd,
 author={Wu, Han and Lv, Chang},
 title={Iterated descent obstructions for algebraic stacks},
 year={2024},
 note={arXiv:2409.20068v1 (updated manuscript)},
 url={https://arxiv.org/abs/2409.20068v1}
}

@misc{lwz26comparing,
 author={Lv, Chang and Wu, Han and Zhang, Xucheng},
 title={Comparing local-global obstructions on algebraic stacks},
 year={2026},
 note={arXiv:2608.02141v2 (updated manuscript)},
 url={https://arxiv.org/abs/2608.02141v2}
}

@misc{lllz26descent,
 author={Li, Donghao and Liu, Sheng and Lv, Chang and Zhang, Chen},
 title={Descent and {Brauer--Manin} obstructions on {Deligne--Mumford} stacks},
 year={2026},
 note={arXiv:2608.24649v1 (updated manuscript)},
 url={https://arxiv.org/abs/2608.24649v1}
}

@misc{christensen20top,
 author={Christensen, Atticus},
 title={A topology on points on stacks},
 year={2020}, note={Preprint, arXiv:2005.10231},
 url={https://arxiv.org/abs/2005.10231}
}

@book{neukirch_alnt,
 author={Neukirch, J\"urgen}, title={Algebraic Number Theory},
 publisher={Springer}, year={1999}
}

@book{kollar96,
 author={Koll{\'a}r, J{\'a}nos},
 title={Rational Curves on Algebraic Varieties},
 series={Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
 volume={32}, publisher={Springer}, year={1996}
}

@article{olsson06,
 author={Olsson, Martin C.},
 title={Hom-stacks and restriction of scalars},
 journal={Duke Math. J.}, volume={134}, number={1},
 pages={139--164}, year={2006}
}

@book{sga1,
 author={Grothendieck, Alexander and others},
 title={Rev{\^e}tements {\'e}tales et groupe fondamental ({SGA} 1)},
 series={Lecture Notes in Mathematics}, volume={224},
 publisher={Springer}, year={1971}
}

@article{behrendnoohicurves,
 author={Behrend, Kai and Noohi, Behrang},
 title={Uniformization of {Deligne--Mumford} curves},
 journal={J. Reine Angew. Math.}, volume={599}, year={2006},
 pages={111--153}, url={https://arxiv.org/abs/math/0504309}
}

@article{bhargavapoonencurves,
 author={Bhargava, Manjul and Poonen, Bjorn},
 title={The local-global principle for integral points on stacky curves},
 journal={J. Algebraic Geom.}, volume={31}, number={4}, year={2022},
 pages={773--782}, doi={10.1090/jag/796},
 url={https://math.mit.edu/~poonen/papers/stacky.pdf}
}

@misc{santenscurves,
 author={Santens, Tim},
 title={The {Brauer--Manin} obstruction for stacky curves},
 year={2026}, note={Preprint, arXiv:2210.17184v4, 23 September 2026},
 url={https://arxiv.org/abs/2210.17184v4}
}

@book{giraud71,
 author={Giraud, Jean}, title={Cohomologie non ab{\'e}lienne},
 series={Grundlehren der mathematischen Wissenschaften},
 volume={179}, publisher={Springer}, year={1971}
}

@article{harari94,
 author={Harari, David},
 title={M{\'e}thode des fibrations et obstruction de {Manin}},
 journal={Duke Math. J.}, volume={75}, number={1}, year={1994}, pages={221--260},
 url={https://www.imo.universite-paris-saclay.fr/~david.harari/articles/duke.pdf}
}

@article{olssonproper,
 author={Olsson, Martin C.},
 title={On proper coverings of {Artin} stacks},
 journal={Adv. Math.}, volume={198}, number={1}, year={2005},
 pages={93--106}, doi={10.1016/j.aim.2004.08.017}
}

@article{harari97,
 author={Harari, David},
 title={Fl{\`e}ches de sp{\'e}cialisations en cohomologie {\'e}tale et applications arithm{\'e}tiques},
 journal={Bull. Soc. Math. France}, volume={125}, number={2},
 year={1997}, pages={143--166}, doi={10.24033/bsmf.2302},
 url={https://archive.numdam.org/articles/10.24033/bsmf.2302/}
}

@book{milneadt,
 author={Milne, James S.}, title={Arithmetic Duality Theorems},
 edition={Second}, publisher={BookSurge}, year={2006},
 url={https://www.jmilne.org/math/Books/ADTnot.pdf}
}

@book{sga4iii,
 author={Artin, Michael and Grothendieck, Alexander and Verdier, Jean-Louis and others},
 title={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas
        ({SGA} 4), {T}ome 3},
 series={Lecture Notes in Mathematics}, volume={305},
 publisher={Springer}, year={1973}
}

@book{sga4half,
 author={Deligne, Pierre and others},
 title={Cohomologie {\'e}tale ({SGA} $4\frac{1}{2}$)},
 series={Lecture Notes in Mathematics}, volume={569},
 publisher={Springer}, year={1977}
}

@book{debarre01,
 author={Debarre, Olivier}, title={Higher-Dimensional Algebraic Geometry},
 series={Universitext}, publisher={Springer}, year={2001},
 doi={10.1007/978-1-4757-5406-3}
}

@misc{hepworthflows,
 author={Hepworth, Richard},
 title={Morse inequalities for orbifold cohomology},
 year={2007}, note={arXiv:0712.2432}}

@misc{noohifib,
 author={Noohi, Behrang},
 title={Fibrations of topological stacks},
 year={2010}, note={arXiv:1010.1748}}

@misc{noohitop,
 author={Noohi, Behrang},
 title={Foundations of topological stacks {I}},
 year={2005}, note={arXiv:math/0503247}}

@article{carchedietale,
 author={Carchedi, David},
 title={On the {\'e}tale homotopy type of higher stacks},
 journal={Higher Structures}, volume={5}, number={1},
 pages={121--185}, year={2021}}

@book{htt,
    AUTHOR = {Lurie, Jacob},
     TITLE = {Higher topos theory},
    SERIES = {Annals of Mathematics Studies},
    VOLUME = {170},
 PUBLISHER = {Princeton University Press, Princeton, NJ},
      YEAR = {2009},
     PAGES = {xviii+925},
      ISBN = {978-0-691-14049-0; 0-691-14049-9},
   MRCLASS = {18-02 (18B25 18E35 18G30 18G55 55U40)},
  MRNUMBER = {2522659},
MRREVIEWER = {Mark\ Hovey},
       DOI = {10.1515/9781400830558},
       URL = {https://doi.org/10.1515/9781400830558},
}

@misc{schmidt15homotopy,
 author={Schmidt, Johannes},
 title={Homotopy rational points of {Brauer--Severi} varieties},
 year={2015}, note={Preprint, arXiv:1503.08108},
 url={https://arxiv.org/abs/1503.08108}
}

@article{pri20reciprocity,
 author={Pridham, J. P.},
 title={Non-abelian reciprocity laws and higher {Brauer--Manin} obstructions},
 journal={Algebr. Geom. Topol.}, volume={20}, number={2},
 pages={699--756}, year={2020}, doi={10.2140/agt.2020.20.699},
 note={Numbering as in the preprint arXiv:1704.03021},
 url={https://arxiv.org/abs/1704.03021}
}

@article{bor63adele,
 author={Borel, Armand},
 title={Some finiteness properties of adele groups over number fields},
 journal={Publ. Math. Inst. Hautes \'Etudes Sci.},
 volume={16}, year={1963}, pages={5--30}, doi={10.1007/BF02684289}
}

@article{dhi04,
 author={Dugger, Daniel and Hollander, Sharon and Isaksen, Daniel C.},
 title={Hypercovers and simplicial presheaves},
 journal={Math. Proc. Cambridge Philos. Soc.},
 volume={136}, number={1}, year={2004}, pages={9--51},
 doi={10.1017/S0305004103007175}
}

@article{hhw24fiber,
 author={Haine, Peter J. and Holzschuh, Tim and Wolf, Sebastian},
 title={The fundamental fiber sequence in {\'e}tale homotopy theory},
 journal={Int. Math. Res. Not. IMRN},
 year={2024}, number={1}, pages={175--196}, doi={10.1093/imrn/rnad018}
}

@article{hhw24basechange,
 author={Haine, Peter J. and Holzschuh, Tim and Wolf, Sebastian},
 title={Nonabelian basechange theorems and {\'e}tale homotopy theory},
 journal={J. Topol.}, volume={17}, number={4}, year={2024},
 pages={e70009}, doi={10.1112/topo.70009},
 note={Numbering as in the preprint arXiv:2304.00938}
}

@incollection {hs13homotopy,
    AUTHOR = {Harpaz, Yonatan and Schlank, Tomer M.},
     TITLE = {Homotopy obstructions to rational points},
 BOOKTITLE = {Torsors, \'{e}tale homotopy and applications to rational points},
    SERIES = {London Math. Soc. Lecture Note Ser.},
    VOLUME = {405},
     PAGES = {280--413},
 PUBLISHER = {Cambridge Univ. Press, Cambridge},
      YEAR = {2013},
   MRCLASS = {14G25 (14F22)},
  MRNUMBER = {3077173},
MRREVIEWER = {Ulrich Derenthal},
       DOI = {10.1017/CBO9781139525350.010},
       URL = {https://doi.org/10.1017/CBO9781139525350.010},
}

@incollection {hs13descent,
    AUTHOR = {Harari, David and Skorobogatov, Alexei N.},
     TITLE = {Descent theory for open varieties},
 BOOKTITLE = {Torsors, \'{e}tale homotopy and applications to rational points},
    SERIES = {London Math. Soc. Lecture Note Ser.},
    VOLUME = {405},
     PAGES = {250--279},
 PUBLISHER = {Cambridge Univ. Press, Cambridge},
      YEAR = {2013},
  MRNUMBER = {3077172},
      NOTE = {Preprint version, arXiv:1012.1765},
}

@article {noohi04fundamental,
    AUTHOR = {Noohi, B.},
     TITLE = {Fundamental groups of algebraic stacks},
   JOURNAL = {J. Inst. Math. Jussieu},
    VOLUME = {3},
      YEAR = {2004},
    NUMBER = {1},
     PAGES = {69--103},
  MRNUMBER = {2036598},
       DOI = {10.1017/S1474748004000039},
       URL = {https://doi.org/10.1017/S1474748004000039},
}

@article {skorobogatov09descent,
    AUTHOR = {Skorobogatov, Alexei N.},
     TITLE = {Descent obstruction is equivalent to \'{e}tale {B}rauer-{M}anin
              obstruction},
   JOURNAL = {Math. Ann.},
    VOLUME = {344},
      YEAR = {2009},
    NUMBER = {3},
     PAGES = {501--510},
  MRNUMBER = {2501300},
       DOI = {10.1007/s00208-008-0314-4},
       URL = {https://doi.org/10.1007/s00208-008-0314-4},
}

@article {stoll07finite,
    AUTHOR = {Stoll, Michael},
     TITLE = {Finite descent obstructions and rational points on curves},
   JOURNAL = {Algebra Number Theory},
    VOLUME = {1},
      YEAR = {2007},
    NUMBER = {4},
     PAGES = {349--391},
  MRNUMBER = {2368954},
       DOI = {10.2140/ant.2007.1.349},
       URL = {https://doi.org/10.2140/ant.2007.1.349},
}

@article {cdx19comparing,
    AUTHOR = {Cao, Yang and Demarche, Cyril and Xu, Fei},
     TITLE = {Comparing descent obstruction and {B}rauer-{M}anin obstruction
              for open varieties},
   JOURNAL = {Trans. Amer. Math. Soc.},
    VOLUME = {371},
      YEAR = {2019},
    NUMBER = {12},
     PAGES = {8625--8650},
  MRNUMBER = {3955558},
       DOI = {10.1090/tran/7567},
       URL = {https://doi.org/10.1090/tran/7567},
}

@misc{stoll17errata,
 author={Stoll, Michael},
 title={Errata: {Finite} descent obstructions and rational points on curves},
 year={2017}, note={29 March 2017,
 \url{https://msp.org/ant/2007/1-4/ant-v1-n4-x01-Errata-FiniteDescent.pdf}}
}

@article{ps22embedding,
 author={P{\'a}l, Ambrus and Schlank, Tomer M.},
 title={{Brauer--Manin} obstruction to the local--global principle for the
    embedding problem},
 journal={Int. J. Number Theory}, year={2022}, volume={18}, number={7},
 pages={1535--1565}, doi={10.1142/S1793042122500786},
 note={Numbering as in the preprint arXiv:1602.04998v2},
 url={https://arxiv.org/abs/1602.04998v2}
}

@misc{dlmw26classifying,
 author={Dhillon, Ajneet and Lemire, Nicole and Martin, Jonathan and Wang, Yidi},
 title={The {\'e}tale {Brauer--Manin} obstruction for classifying stacks},
 year={2026}, note={Preprint, arXiv:2512.01014v2},
 url={https://arxiv.org/abs/2512.01014v2}
}

@article{lw54,
 author={Lang, Serge and Weil, Andr{\'e}},
 title={Number of points of varieties in finite fields},
 journal={Amer. J. Math.}, volume={76}, number={4},
 year={1954}, pages={819--827}, doi={10.2307/2372655}
}

@article{vistoli89,
 author={Vistoli, Angelo},
 title={Intersection theory on algebraic stacks and on their moduli spaces},
 journal={Invent. Math.}, volume={97}, number={3},
 year={1989}, pages={613--670}, doi={10.1007/BF01388892}
}

@article{aov08,
 author={Abramovich, Dan and Olsson, Martin and Vistoli, Angelo},
 title={Tame stacks in positive characteristic},
 journal={Ann. Inst. Fourier (Grenoble)}, volume={58}, number={4},
 year={2008}, pages={1057--1091}, doi={10.5802/aif.2378},
 url={https://arxiv.org/abs/math/0703310}
}

@article{bls16,
 author={Bergh, Daniel and Lunts, Valery A. and Schn{\"u}rer, Olaf M.},
 title={Geometricity for derived categories of algebraic stacks},
 journal={Selecta Math. (N.S.)}, volume={22}, number={4},
 year={2016}, pages={2535--2568}, doi={10.1007/s00029-016-0280-8},
 url={https://arxiv.org/abs/1601.04465v2}
}

@article{gs17canonical,
 author={Geraschenko, Anton and Satriano, Matthew},
 title={A ``bottom up'' characterization of smooth {Deligne--Mumford} stacks},
 journal={Int. Math. Res. Not. IMRN}, number={21},
 year={2017}, pages={6469--6483}, doi={10.1093/imrn/rnw201},
 url={https://arxiv.org/abs/1503.05478}
}

@misc{oo25faithful,
 author={Olander, Noah and Olsson, Martin},
 title={Gerbes for trigonalizable group schemes},
 year={2025}, note={Preprint, arXiv:\allowbreak 2508.21218v1},
 url={https://arxiv.org/abs/2508.21218v1}
}

@misc{wang26positive,
 author={Wang, Yijin},
 title={The linear positive torsor presentation and arithmetic purity of strong approximation},
 year={2026}, note={Preprint, arXiv:2610.21762v1},
 url={https://arxiv.org/abs/2610.21762v1}
}

@article{linh25types,
 author={Nguyen, Manh Linh},
 title={Nonabelian descent types},
 journal={J. Algebra}, volume={661}, year={2025}, pages={380--429},
 doi={10.1016/j.jalgebra.2024.07.049}, url={https://arxiv.org/abs/2401.00340}
}

@article{fmn10,
 author={Fantechi, Barbara and Mann, Etienne and Nironi, Fabio},
 title={Smooth toric {Deligne--Mumford} stacks},
 journal={J. Reine Angew. Math.}, volume={648}, year={2010},
 pages={201--244}, doi={10.1515/CRELLE.2010.084},
 url={https://arxiv.org/abs/0708.1254}
}

@misc{bcs25,
 author={Bouthier, Alexis and {\v C}esnavi{\v c}ius, K. and Scavia, Federico},
 title={Generically trivial torsors under constant groups},
 year={2025}, note={Preprint, arXiv:2505.00505v1},
 url={https://arxiv.org/abs/2505.00505v1}
}

@article{jr00,
 author={Jolissaint, Paul and Robertson, Guyan},
 title={Simple purely infinite {$C^*$}-algebras and {$n$}-filling actions},
 journal={J. Funct. Anal.}, volume={175}, number={1},
 year={2000}, pages={197--213}, doi={10.1006/jfan.2000.3608},
 url={https://arxiv.org/abs/math/0004052}
}

@book{milneag,
 author={Milne, James S.},
 title={Algebraic Groups. The Theory of Group Schemes of Finite Type over a Field},
 publisher={Cambridge University Press}, year={2017},
 doi={10.1017/9781316711736}
}

@misc{cartanconn,
 author={Conrad, Brian}, title={{Cartan}'s connectedness theorem},
 note={Math 249B, Stanford University},
 url={https://math.stanford.edu/~conrad/249BW16Page/handouts/cartanconn.pdf}
}

@article{ch20pure,
 author={Cao, Yang and Huang, Zhizhong},
 title={Arithmetic purity of strong approximation for semi-simple simply connected groups},
 journal={Compos. Math.}, volume={156}, number={12},
 year={2020}, pages={2628--2649}, doi={10.1112/S0010437X20007617},
 url={https://arxiv.org/abs/1906.06967}
}

@article{clx19arithmetic,
 author={Cao, Yang and Liang, Yongqi and Xu, Fei},
 title={Arithmetic purity of strong approximation for homogeneous spaces},
 journal={J. Math. Pures Appl. (9)}, volume={132},
 year={2019}, pages={334--368}, doi={10.1016/j.matpur.2019.02.018},
 url={https://arxiv.org/abs/1701.07259}
}

@article{bhc62,
 author={Borel, Armand and {Harish-Chandra}},
 title={Arithmetic subgroups of algebraic groups},
 journal={Ann. of Math. (2)}, volume={75}, number={3},
 year={1962}, pages={485--535}, doi={10.2307/1970210}
}

@article{jl15flags,
 author={Javanpeykar, Ariyan and Loughran, Daniel},
 title={Good reduction of algebraic groups and flag varieties},
 journal={Arch. Math. (Basel)}, volume={104}, number={2},
 year={2015}, pages={133--143}, doi={10.1007/s00013-015-0728-7},
 url={https://arxiv.org/abs/1501.04526}
}

@book{pr94,
 author={Platonov, Vladimir and Rapinchuk, Andrei},
 title={Algebraic Groups and Number Theory},
 series={Pure and Applied Mathematics}, volume={139},
 publisher={Academic Press}, year={1994}
}

@article{rr84,
 author={Raghunathan, M. S. and Ramanathan, A.},
 title={Principal bundles on the affine line},
 journal={Proc. Indian Acad. Sci. Math. Sci.}, volume={93},
 year={1984}, pages={137--145}, doi={10.1007/BF02840656}
}

@misc{gillecurves,
 author={Gille, Philippe}, title={Torsors over affine curves},
 note={PCMI lecture notes},
 url={https://math.univ-lyon1.fr/~gille/prenotes/gille_pcmi.pdf}
}

@article{gille09,
 author={Gille, Philippe}, title={Le probl\`eme de {Kneser}--{Tits}},
 journal={Ast\'erisque}, number={326},
 year={2009}, pages={39--81},
 note={S\'eminaire Bourbaki, Exp. No. 983},
 url={https://www.numdam.org/item/AST_2009__326__39_0/}
}

@misc{raplyon,
 author={Rapinchuk, Andrei S.},
 title={Strong approximation for algebraic groups},
 note={Lecture notes, \url{https://uva.theopenscholar.com/files/andrei-rapinchuk/files/lyon.pdf}}
}

@article{bv24,
 author={Bresciani, Giulio and Vistoli, Angelo},
 title={An arithmetic valuative criterion for proper maps of tame algebraic stacks},
 journal={Manuscripta Math.}, volume={173}, pages={1061--1071},
 year={2024}, doi={10.1007/s00229-023-01491-6},
 url={https://arxiv.org/abs/2210.03406}
}

@article{bs64coh,
 author={Borel, Armand and Serre, Jean-Pierre},
 title={Th\'eor\`emes de finitude en cohomologie galoisienne},
 journal={Comment. Math. Helv.}, volume={39}, year={1964}, pages={111--164},
 doi={10.1007/BF02566948}
}

@article{hs02torsors,
 author={Harari, David and Skorobogatov, Alexei N.},
 title={Non-abelian cohomology and rational points},
 journal={Compositio Math.}, year={2002}, volume={130},
 number={3}, pages={241--273}, doi={10.1023/A:1014348315066},
 url={https://www.ma.imperial.ac.uk/~anskor/HS_CM.pdf}
}

@misc{aw26,
 author={Achenjang, Niven and Woo, Katharine},
 title={Prime values of linear forms and a quadratic form: one proof and two arithmetic applications},
 year={2026}, note={Preprint, arXiv:2611.16062},
 url={https://arxiv.org/abs/2611.16062}
}

@misc{zha26dp,
 author={Zhang, Chen},
 title={Arithmetic purity of strong approximation for certain del {Pezzo} varieties},
 year={2026}, note={Preprint, arXiv:2612.19883},
 url={https://arxiv.org/abs/2612.19883}
}

@misc{jeon25tame,
 author={Jeon, Myeong Jae},
 title={Resolution of indeterminacy of rational maps to proper tame stacks},
 year={2025}, note={Preprint, arXiv:2506.14969},
 url={https://arxiv.org/abs/2506.14969}
}

@misc{moerman24darmon,
 author={Moerman, Boaz},
 title={Generalized {Campana} points and adelic approximation on toric varieties},
 year={2024}, note={Preprint, arXiv:2407.03048v3},
 url={https://arxiv.org/abs/2407.03048v3}
}

@article{wlo05,
 author={W{\l}odarczyk, Jaros{\l}aw},
 title={Simple {Hironaka} resolution in characteristic zero},
 journal={J. Amer. Math. Soc.}, volume={18}, number={4}, year={2005},
 pages={779--822}, doi={10.1090/S0894-0347-05-00493-5}
}

@unpublished{lv26sextic,
 author={Lv, Chang},
 title={Weak approximation on sextic norm surfaces and families of quadratic extensions},
 note={Unpublished manuscript},
 year={2026}
}

@article{kmm92,
 author={Koll{\'a}r, J{\'a}nos and Miyaoka, Yoichi and Mori, Shigefumi},
 title={Rational connectedness and boundedness of {Fano} manifolds},
 journal={J. Differential Geom.}, volume={36}, number={3}, year={1992},
 pages={765--779}, doi={10.4310/jdg/1214453188}
}

@misc{zha26ci,
 author={Zhang, Chen},
 title={Arithmetic purity of strong approximation for complete intersections of large dimension},
 year={2026}, note={Preprint, arXiv:2608.27027v3},
 url={https://arxiv.org/abs/2608.27027v3}
}

@article{tianzhang18,
 author={Tian, Zhiyu and Zhang, Letao},
 title={Weak approximation for cubic hypersurfaces and degree $4$ del {Pezzo} surfaces},
 journal={Int. Math. Res. Not. IMRN}, number={3}, year={2018},
 pages={762--784}, doi={10.1093/imrn/rnw254}
}

@article{bv14cubic,
 author={Browning, Tim D. and Vishe, Pankaj},
 title={Cubic hypersurfaces and a version of the circle method for number fields},
 journal={Duke Math. J.}, volume={163}, number={10}, year={2014},
 pages={1825--1883}, doi={10.1215/00127094-2738530}
}

@article{skinner97,
 author={Skinner, Christopher M.},
 title={Forms over number fields and weak approximation},
 journal={Compositio Math.}, volume={106}, number={1}, year={1997},
 pages={11--29}, doi={10.1023/A:1000129818730}
}

@misc{kol07curves,
 author={Koll{\'a}r, J{\'a}nos},
 title={Looking for rational curves on cubic hypersurfaces},
 year={2007}, note={Lecture notes, arXiv:0710.5516},
 url={https://math.nyu.edu/~tschinke/books/finite-fields/final/04_kollar.pdf}
}

@misc{lv21second,
 author={Lv, Chang},
 title={The second descent obstruction and gerbes},
 year={2021},
 note={arXiv:2009.06915v2},
 url={https://arxiv.org/abs/2009.06915v2}
}

@misc{eghrep,
 author={Etingof, Pavel and Golberg, Oleg and Hensel, Sebastian and Liu, Tiankai and Schwendner, Alex and Vaintrob, Dmitry and Yudovina, Elena},
 title={Introduction to representation theory},
 note={Online edition, Theorem~5.22.1},
 url={https://math.mit.edu/~etingof/representationtheorybook.pdf}
}

@incollection{ras02gerbes,
 author={Raskind, Wayne},
 title={Descent on simply connected algebraic surfaces},
 booktitle={Rational and Integral Points on Higher Dimensional Varieties},
 publisher={American Institute of Mathematics},
 year={2004},
 note={Workshop notes, December 2002, \S A.12, joint work with V. Scharaschkin},
 url={https://aimath.org/WWN/qptsurface2/qptsurface2.pdf}
}

@article{hw24sup,
 author={Harpaz, Yonatan and Wittenberg, Olivier},
 title={Supersolvable descent for rational points},
 journal={Algebra Number Theory}, volume={18}, number={4},
 year={2024}, pages={787--814}, doi={10.2140/ant.2024.18.787},
 url={https://arxiv.org/abs/2206.13832}
}

@article{bk19cone,
 author={Bright, Martin and Kok, Ivo},
 title={Failure of strong approximation on an affine cone},
 journal={Involve}, volume={12}, number={2},
 year={2019}, pages={321--327}, doi={10.2140/involve.2019.12.321},
 url={https://arxiv.org/abs/1707.04177}
}

@article{campana10cotangent,
 author={Campana, Fr{\'e}d{\'e}ric},
 title={Birational stability of the cotangent bundle},
 journal={Rend. Sem. Mat. Univ. Politec. Torino},
 volume={68}, number={3}, year={2010}, pages={207--233},
 url={https://seminariomatematico.polito.it/rendiconti/68-3/0.pdf}
}

@misc{chentseng26,
 author={Chen, Jiun-Cheng and Tseng, Hsian-Hua},
 title={klt weak log {Fano} orbifolds are {Campana} rationally connected},
 year={2026}, note={arXiv:2611.15191v2},
 url={https://arxiv.org/abs/2611.15191v2}
}

@article{cs24purity,
 author={{\v C}esnavi{\v c}ius, K{\k e}stutis and Scholze, Peter},
 title={Purity for flat cohomology},
 journal={Ann. of Math. (2)}, volume={199}, number={1},
 year={2024}, pages={51--180}, doi={10.4007/annals.2024.199.1.2},
 url={https://arxiv.org/abs/1912.10932}
}

@unpublished{lv26ct,
 author={Lv, Chang},
 title={{Brauer--Manin} evaluation spectra, symmetric powers of conic bundles and towers of homogeneous spaces},
 note={Unpublished manuscript},
 year={2026}
}

@article{cesnavicius15poitou,
 author={{\v C}esnavi{\v c}ius, K{\k e}stutis},
 title={Poitou--{T}ate without restrictions on the order},
 journal={Math. Res. Lett.}, volume={22}, number={6}, year={2015},
 pages={1621--1666}, doi={10.4310/MRL.2015.v22.n6.a5}
}

@article{alper13good,
 author={Alper, Jarod}, title={Good moduli spaces for {Artin} stacks},
 journal={Ann. Inst. Fourier (Grenoble)}, volume={63}, number={6},
 year={2013}, pages={2349--2402}, url={https://arxiv.org/abs/0804.2242}
}

@misc{hoffmann12fixed,
 author={Hoffmann, Norbert},
 title={The {Picard} group of a coarse moduli space of vector bundles in positive characteristic},
 year={2012}, note={arXiv:1204.4418}, url={https://arxiv.org/abs/1204.4418}
}

@article{lz24enhanced,
  title={Enhanced six operations and base change theorem for higher {A}rtin stacks},
  author={Liu, Yifeng and Zheng, Weizhe},
  journal={arXiv preprint arXiv:\allowbreak 1211.\allowbreak 5948v4},
  year={2024},
  pages={1-188},
  URL = {https://arxiv.org/abs/1211.5948v4},
}

@article{hhln,
 author={Haugseng, Rune and Hebestreit, Fabian and Linskens, Sil and Nuiten, Joost},
 title={Lax monoidal adjunctions, two-variable fibrations and the calculus of mates},
 journal={Proc. London Math. Soc. (3)}, year={2023}, volume={127}, number={4},
 pages={889--957},
 doi={10.1112/plms.12548}, url={https://arxiv.org/abs/2011.08808v5}
}

@misc{chw24,
 author={Carlson, Magnus and Haine, Peter J. and Wolf, Sebastian},
 title={Reconstruction of schemes from their {\'e}tale topoi},
 year={2024}, note={arXiv:2407.19920}, url={https://arxiv.org/abs/2407.19920}
}

@incollection{nikolausicm,
 author={Nikolaus, Thomas},
 title={Frobenius homomorphisms in higher algebra},
 booktitle={Proceedings of the International Congress of Mathematicians 2022},
 publisher={EMS Press}, year={2022}, volume={4}, pages={2826--2854},
 doi={10.4171/ICM2022/159}
}

@misc{cohdesindexing,
 key={Indexing families},
 title={Indexing families, coefficient diagrams, and cohomological obstructions},
 note={Unpublished note, 24 December 2026}
}

@misc{lwcohdes,
 author={Lv, Chang and Wu, Han},
 title={Cohomological descent for obstructions to the local-global principle},
 year={2026},
 note={arXiv:2603.23288v2},
 url={https://arxiv.org/abs/2603.23288v2}
}

@article{sutherland21,
 author={Sutherland, Andrew V.},
 title={Stronger arithmetic equivalence},
 journal={Discrete Anal.}, year={2021},
 pages={Paper No. 23, 23 pp.}, doi={10.19086/da.29452}
}

@article{deligne74weil,
 author={Deligne, Pierre},
 title={La conjecture de {Weil}. {I}},
 journal={Inst. Hautes \'{E}tudes Sci. Publ. Math.},
 number={43}, year={1974}, pages={273--307},
 doi={10.1007/BF02684373}
}

@article{neebwockel09,
 author={Neeb, Karl-Hermann and Wockel, Christoph},
 title={Central extensions of groups of sections},
 journal={Ann. Global Anal. Geom.}, volume={36}, year={2009},
 pages={381--418}, doi={10.1007/s10455-009-9168-6},
 url={https://arxiv.org/abs/0711.3437v2}
}

@article{faltings1983endlichkeitss,
 author={Faltings, Gerd},
 title={Endlichkeitss\"atze f\"ur abelsche {Variet\"aten} \"uber {Zahlk\"orpern}},
 journal={Invent. Math.}, volume={73}, number={3},
 year={1983}, pages={349--366},
 note={Erratum, ibid. \textbf{75} (1984), 381}
}

@article{pardon22orbispaces,
 author={Pardon, John},
 title={Enough vector bundles on orbispaces},
 journal={Compos. Math.}, volume={158}, number={11},
 year={2022}, pages={2046--2081},
 doi={10.1112/S0010437X22007783}
}

@article{aw14twisted,
 author={Antieau, Benjamin and Williams, Ben},
 title={The period-index problem for twisted topological {$K$}-theory},
 journal={Geom. Topol.}, volume={18}, number={2},
 year={2014}, pages={1115--1148},
 doi={10.2140/gt.2014.18.1115}
}

@article{gottlieb69evaluation,
 author={Gottlieb, Daniel Henry},
 title={Evaluation subgroups of homotopy groups},
 journal={Amer. J. Math.}, volume={91}, number={3},
 year={1969}, pages={729--756}
}

@book{husemoller94,
 author={Husemoller, Dale},
 title={Fibre Bundles},
 edition={Third}, series={Graduate Texts in Mathematics}, volume={20},
 publisher={Springer-Verlag}, address={New York}, year={1994}
}

@article{mandell01ct,
 author={Mandell, Michael A.},
 title={{$E_\infty$} algebras and {$p$}-adic homotopy theory},
 journal={Topology}, volume={40}, number={1}, pages={43--94},
 year={2001}, doi={10.1016/S0040-9383(99)00053-1}
}

@misc{dhillon26,
 author={Dhillon, Ajneet},
 title={Adelic points and unramified {Brauer} approximation for classifying stacks},
 year={2026}, note={Preprint, arXiv:2609.02819},
 url={https://arxiv.org/abs/2609.02819}
}

@article{harari07finite,
 author={Harari, David},
 title={Quelques propri\'et\'es d'approximation reli\'ees \`a la cohomologie galoisienne d'un groupe alg\'ebrique fini},
 journal={Bull. Soc. Math. France}, volume={135}, number={4},
 year={2007}, pages={549--564}, doi={10.24033/bsmf.2545}
}

@article{dem17nil,
 author={Demarche, Cyril},
 title={Obstructions de {Brauer--Manin} enti\`eres sur les espaces homog\`enes \`a stabilisateurs finis nilpotents},
 journal={Bull. Soc. Math. France}, volume={145}, number={2},
 year={2017}, pages={225--236}, doi={10.24033/bsmf.2735}
}

@misc{wxz26toric,
 author={Wei, Dasheng and Xu, Fei and Zhu, Yi},
 title={Arithmetic purity of strong approximation for toric varieties with constant global sections},
 year={2026}, note={Preprint, arXiv:2608.28204},
 url={https://arxiv.org/abs/2608.28204}
}

@article{webster07,
 author={Webster, Ben},
 title={Small linearly equivalent {$G$}-sets and a construction of {Beaulieu}},
 journal={J. Algebra}, volume={317}, year={2007}, pages={306--323},
 doi={10.1016/j.jalgebra.2007.07.007}, note={arXiv:math/0610205}
}

@misc{sc26topoi,
 author={{Sampietro Christ}, Julio},
 title={Topoi, abelian group objects and {Tannaka--Krein} duality},
 year={2026}, note={Preprint, arXiv:2612.27565v2},
 url={https://arxiv.org/abs/2612.27565v2}
}

@article{gottlieb72,
 author={Gottlieb, Daniel Henry},
 title={Applications of bundle map theory},
 journal={Trans. Amer. Math. Soc.}, volume={171}, year={1972}, pages={23--50}
}

@article{weingram71,
 author={Weingram, Stephen},
 title={On the incompressibility of certain maps},
 journal={Ann. of Math. (2)}, volume={93}, year={1971}, pages={476--485},
 doi={10.2307/1970885}
}

@article{bs18bundles,
 author={Biswas, Indranil and Sengupta, Tathagata},
 title={{Brauer} group of the moduli spaces of stable vector bundles of fixed determinant over a smooth curve},
 journal={Bull. Sci. Math.}, volume={144}, pages={55--63}, year={2018},
 doi={10.1016/j.bulsci.2018.02.001},
 note={arXiv:1804.02494}
}

@incollection{rs04surfaces,
 author={Raskind, Wayne and Scharaschkin, Victor},
 title={Descent on simply connected surfaces over algebraic number fields},
 booktitle={Arithmetic of Higher-Dimensional Algebraic Varieties},
 series={Progr. Math.}, volume={226}, publisher={Birkh\"auser Boston},
 year={2004}, pages={185--204}, doi={10.1007/978-0-8176-8170-8_12}
}

@article{kol02cubic,
 author={Koll{\'a}r, J{\'a}nos},
 title={Unirationality of cubic hypersurfaces},
 journal={J. Inst. Math. Jussieu}, volume={1}, number={3},
 year={2002}, pages={467--476}, doi={10.1017/S1474748002000117},
 note={arXiv:math/0005146}
}

@article{cg72cubic,
 author={Clemens, C. Herbert and Griffiths, Phillip A.},
 title={The intermediate {Jacobian} of the cubic threefold},
 journal={Ann. of Math. (2)}, volume={95}, year={1972}, pages={281--356}
}

@article{wh50exact,
 author={Whitehead, J. H. C.},
 title={A certain exact sequence},
 journal={Ann. of Math. (2)}, volume={52}, year={1950}, pages={51--110}
}

@incollection{quick11completion,
 author={Quick, Gereon},
 title={Some remarks on profinite completion of spaces},
 booktitle={Galois--Teichm\"uller theory and arithmetic geometry},
 series={Adv. Stud. Pure Math.}, volume={63},
 publisher={Math. Soc. Japan}, address={Tokyo},
 year={2012}, pages={413--448}, note={arXiv:1104.4659}
}

@article{ctx13fibrations,
 author={Colliot-Th{\'e}l{\`e}ne, Jean-Louis and Xu, Fei},
 title={Strong approximation for the total space of certain quadric fibrations},
 journal={Acta Arith.}, volume={157}, number={2},
 year={2013}, pages={169--199}, doi={10.4064/aa157-2-4}
}

@article{mns24quadric,
 author={Mitankin, Vladimir and Nakahara, Masahiro and Streeter, Sam},
 title={Semi-integral {Brauer--Manin} obstruction and quadric orbifold pairs},
 journal={Trans. Amer. Math. Soc.}, volume={377}, number={6},
 year={2024}, pages={4435--4480}, doi={10.1090/tran/9170}
}

@article{lx15approximation,
  AUTHOR = {Liu, Qing and Xu, Fei},
  TITLE = {Very strong approximation for certain algebraic varieties},
  JOURNAL = {Math. Ann.},
  VOLUME = {363},
  NUMBER = {3--4},
  YEAR = {2015},
  PAGES = {701--731},
  DOI = {10.1007/s00208-014-1107-6},
  URL = {https://doi.org/10.1007/s00208-014-1107-6},
}

@article{liang-seq,
  author = {Liang, Yongqi},
  title = {Arithmetic of {$0$}-cycles on varieties defined over number fields},
  journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
  volume = {46},
  number = {1},
  pages = {35--56},
  year = {2013}
}

@article{bn21kummer,
 author={Balestrieri, Francesca and Newton, Rachel},
 title={Arithmetic of rational points and zero-cycles on products of
        {Kummer} varieties and {K3} surfaces},
 journal={Int. Math. Res. Not. IMRN}, year={2021}, number={6},
 pages={4255--4279}, doi={10.1093/imrn/rny303},
 note={arXiv:1805.12538}
}

@misc{nik16padic,
 author={Nikolaus, Thomas},
 title={Rational and $p$-adic homotopy theory},
 year={2016}, note={Lecture notes, Max Planck Institute for Mathematics, Bonn},
 url={https://www.uni-muenster.de/IVV5WS/WebHop/user/nikolaus/Papers/Padic.pdf}
}

@misc{hss26quasi,
 author={Holzschuh, Tim and Schmidt, Alexander and Stix, Jakob},
 title={Quasifibrations in {\'e}tale homotopy theory},
 year={2026}, note={Preprint, arXiv:2611.32721},
 url={https://arxiv.org/abs/2611.32721}
}

@article{del96central,
 author={Deligne, Pierre},
 title={Extensions centrales de groupes alg{\'e}briques simplement
        connexes et cohomologie galoisienne},
 journal={Publ. Math. Inst. Hautes {\'E}tudes Sci.},
 volume={84}, year={1996}, pages={35--89}, doi={10.1007/BF02698835}
}

@misc{zhao25metaplectic,
 author={Zhao, Yifei},
 title={{\'E}tale metaplectic covers of reductive group schemes},
 howpublished={J. Eur. Math. Soc. (JEMS), published online},
 year={2025}, note={arXiv:2204.00610},
 doi={10.4171/JEMS/1596}, url={https://doi.org/10.4171/JEMS/1596}
}

@article{zahid11,
 author={Zahid, Jahan},
 title={Simultaneous zeros of a cubic and quadratic form},
 journal={J. Lond. Math. Soc. (2)}, volume={84}, number={3},
 year={2011}, pages={612--630}, doi={10.1112/jlms/jdr018},
 note={arXiv:1001.1055}
}

@article{pr96metaplectic,
 author={Prasad, Gopal and Rapinchuk, Andrei S.},
 title={Computation of the metaplectic kernel},
 journal={Publ. Math. Inst. Hautes {\'E}tudes Sci.},
 volume={84}, year={1996}, pages={91--187}, doi={10.1007/BF02698836}
}

@article{ht84stiefel,
 author={Hsiang, Wu-Yi and Tomter, Per},
 title={Transformation groups on complex {Stiefel} manifolds},
 journal={Acta Math.}, volume={152}, year={1984},
 pages={107--126}, doi={10.1007/BF02392193}
}

@book{ha,
    AUTHOR = {Lurie, Jacob},
     TITLE = {Higher algebra},
  year={2017},
publisher={available at \url{https://www.math.ias.edu/\textasciitilde lurie/papers/HA.pdf}}
}

@article{fresse10bar,
 author={Fresse, Benoit},
 title={The bar complex of an {$E_\infty$}-algebra},
 journal={Adv. Math.}, volume={223}, number={6}, year={2010},
 pages={2049--2096}, doi={10.1016/j.aim.2009.08.022},
 note={arXiv:math/0601085}
}

@misc{gtz14higher,
 author={Ginot, Gr{\'e}gory and Tradler, Thomas and Zeinalian, Mahmoud},
 title={Higher {Hochschild} cohomology, brane topology and centralizers of
        {$E_n$}-algebra maps},
 year={2014}, note={Preprint, arXiv:1205.7056v2},
 url={https://arxiv.org/abs/1205.7056v2}
}

@article{wierstra20hopf,
 author={Wierstra, Felix},
 title={{$\mathbb E_n$}-{Hopf} invariants},
 journal={Algebr. Geom. Topol.}, volume={20}, number={6},
 year={2020}, pages={2905--2956}, doi={10.2140/agt.2020.20.2905}
}

@misc{hl24formality,
 author={Heuts, Gijs and Land, Markus},
 title={Formality of {$\mathbb E_n$}-algebras and cochains on spheres},
 year={2024}, note={Preprint, arXiv:2407.00790v2},
 url={https://arxiv.org/abs/2407.00790v2}
}

@misc{lur11dag13,
 author={Lurie, Jacob},
 title={Derived algebraic geometry {XIII}: rational and {$p$}-adic homotopy theory},
 year={2011},
 note={\url{https://people.math.harvard.edu/~lurie/papers/DAG-XIII.pdf}}
}

@book{hatcherat,
 author={Hatcher, Allen}, title={Algebraic topology},
 publisher={Cambridge University Press}, address={Cambridge}, year={2002}
}

@misc{oai26sha,
 author={{OpenAI}},
 title={Finiteness of {Tate--Shafarevich} groups of abelian varieties over number fields},
 year={2026},
 note={\href{https://github.com/openai/math/blob/main/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026/paper.pdf}{Preprint, December 19, 2026}},
 url={https://github.com/openai/math/tree/main/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026}
}

@article{gat07,
 author={Gonz{\'a}lez-Avil{\'e}s, Cristian D. and Tan, Ki-Seng},
 title={A generalization of the {Cassels--Tate} dual exact sequence},
 journal={Math. Res. Lett.}, volume={14}, number={2}, year={2007},
 pages={295--302}, doi={10.4310/MRL.2007.v14.n2.a11},
 url={https://arxiv.org/abs/math/0608587}
}

@inproceedings{manin71,
 author={Manin, Yu. I.},
 title={Le groupe de {Brauer--Grothendieck} en g{\'e}om{\'e}trie diophantienne},
 booktitle={Actes du Congr{\`e}s International des Math{\'e}maticiens (Nice, 1970), Tome 1},
 publisher={Gauthier-Villars}, address={Paris}, year={1971}, pages={401--411}
}

@article{creutz20,
 author={Creutz, Brendan},
 title={There are no transcendental {Brauer--Manin} obstructions on abelian varieties},
 journal={Int. Math. Res. Not. IMRN}, year={2020}, number={9}, pages={2684--2697},
 doi={10.1093/imrn/rny098}, url={https://arxiv.org/abs/1711.01541}
}

@book{blr90,
 author={Bosch, Siegfried and L{\"u}tkebohmert, Werner and Raynaud, Michel},
 title={N{\'e}ron models}, series={Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
 volume={21}, publisher={Springer-Verlag}, address={Berlin}, year={1990},
 doi={10.1007/978-3-642-51438-8}
}

@book{fc90,
 author={Faltings, Gerd and Chai, Ching-Li},
 title={Degeneration of abelian varieties},
 series={Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
 volume={22}, publisher={Springer-Verlag}, address={Berlin}, year={1990},
 doi={10.1007/978-3-662-02632-8}
}

@article{ar23gerbes,
 author={Aldrovandi, Ettore and Ramachandran, Niranjan},
 title={Fiber integration of gerbes and {Deligne} line bundles},
 journal={Homology Homotopy Appl.}, volume={25}, number={1}, year={2023},
 pages={21--51}, doi={10.4310/HHA.2023.v25.n1.a2}
}

@misc{kai26,
 author={Kai, Wataru},
 title={Linear patterns of prime elements in number fields},
 year={2026}, note={arXiv:2306.16983v5},
 url={https://arxiv.org/abs/2306.16983v5}
}

@article{ps16jordan,
 author={Prokhorov, Yuri and Shramov, Constantin},
 title={Jordan property for {Cremona} groups},
 journal={Amer. J. Math.}, volume={138}, number={2}, year={2016},
 pages={403--418}, doi={10.1353/ajm.2016.0017},
 url={https://arxiv.org/abs/1211.3563}
}

@article{bir21fano,
 author={Birkar, Caucher},
 title={Singularities of linear systems and boundedness of {Fano} varieties},
 journal={Ann. of Math. (2)}, volume={193}, number={2}, year={2021},
 pages={347--405}, doi={10.4007/annals.2021.193.2.1},
 url={https://arxiv.org/abs/1609.05543}
}

@article{bfms22jordan,
 author={Braun, Lukas and Filipazzi, Stefano and Moraga, Joaqu{\'i}n and Svaldi, Roberto},
 title={The {Jordan} property for local fundamental groups},
 journal={Geom. Topol.}, volume={26}, number={1}, year={2022},
 pages={283--319}, doi={10.2140/gt.2022.26.283},
 url={https://arxiv.org/abs/2006.01253}
}

@article{cd89measure,
 author={Chermak, Andrew and Delgado, Alberto},
 title={A measuring argument for finite groups},
 journal={Proc. Amer. Math. Soc.}, volume={107}, number={4}, year={1989},
 pages={907--914}, doi={10.2307/2047648}
}

@article{cs87descente-ii,
    AUTHOR = {Colliot-Th\'{e}l\`ene, Jean-Louis and Sansuc, Jean-Jacques},
     TITLE = {La descente sur les vari\'{e}t\'{e}s rationnelles. {II}},
   JOURNAL = {Duke Math. J.},
  FJOURNAL = {Duke Mathematical Journal},
    VOLUME = {54},
      YEAR = {1987},
    NUMBER = {2},
     PAGES = {375--492},
      ISSN = {0012-7094},
   MRCLASS = {11G35 (14G25)},
  MRNUMBER = {899402},
MRREVIEWER = {Daniel Coray},
       DOI = {10.1215/S0012-7094-87-05420-2},
       URL = {https://doi.org/10.1215/S0012-7094-87-05420-2},
}

@article{hs03brauer,
 author={Harari, David and Skorobogatov, Alexei N.},
 title={The {Brauer} group of torsors and its arithmetic applications},
 journal={Ann. Inst. Fourier (Grenoble)}, volume={53}, number={7},
 year={2003}, pages={1987--2019}, doi={10.5802/aif.1998},
 url={https://www.numdam.org/articles/10.5802/aif.1998/}
}
